%% file: main.tex
\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}\DeclareFontShape{T1}{lmr}{m}{scit}{<->ssub*lmr/m/sc}{}
\usepackage{textcomp}
\usepackage[french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{paracol}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\input{style}

\begin{document}
\makeatletter\@ifpackagewith{babel}{german}{\shorthandoff{"}}{}\makeatother
\input{cover}
\input{contents}
\pagestyle{reading}
\begingroup\EnterLanguage{or}{en}{Original}{English}
\bookmark[dest=Poincare-or-1,level=0]{AI-transcribed original text}
\input{original}

\clearpage\endgroup
\begingroup\EnterLanguage{en}{or}{English}{Original}\EnModtrue
\bookmark[dest=Poincare-en-1,level=0]{English AI translation}
\input{english}

\clearpage\endgroup
\pagestyle{guide}
\input{appendix}

\end{document}

%% file: style.tex
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Henri Poincaré, Papers on Fuchsian Functions, Uniformization, the Arithmetic of Curves and the Last Geometric Theorem, 1887–1912. Original text with an AI translation into English},
pdfsubject={Seven papers by Henri Poincaré: Fuchsian functions and arithmetic (arithmetic groups from ternary quadratic forms), Fuchsian functions and the equation Δu = e^u, rational points on algebraic curves, uniformization of analytic functions, analytic functions of two variables and conformal representation, modular functions, and the theorem on area-preserving maps of the annulus, in French with a translation into English and all figures drawn anew. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Henri Poincaré},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\AtBeginDocument{\dimen\footins=690pt\relax}
\newcommand{\NoteDisplays}{\abovedisplayskip=5pt plus 2pt\belowdisplayskip=5pt plus 2pt\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=3pt plus 2pt\relax}
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set}}{\patchcmd{\H@@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set (hyperref)}}{\typeout{NOTES: displays NOT set}}}}\makeatother
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed}}{\patchcmd{\H@@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed (hyperref)}}{\typeout{NOTES: floating penalty NOT changed}}}}\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Poincare-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\boldmath\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{or}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{or,en}
\csdef{L@or@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Poincaré}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Poincaré}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\hfil\sffamily\footnotesize\bfseries\color{Ink}\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 5pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}

\newcommand{\PlacePrint}[6]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[14mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3#6}{\ifcsname Vol@#2\endcsname{\scriptsize\csname Vol@#2\endcsname}\,\fi#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NF@place}[3]{\AtKey{\Here-f-#1-#2#3}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}{#3}}}\X}
\newcommand{\NFolio}[2]{\NF@place{#1}{#2}{}}
\newcommand{\NFolioR}[2]{\leavevmode\NF@place{#1}{#2}{r}}
\makeatother
\input{book}
\input{names}

%% file: names.tex
\UnitName{or}{1}{1\enspace Les fonctions fuchsiennes et l’Arithmétique}
\UnitName{or}{2}{2\enspace L’équation \(\Delta u=e^{u}\)}
\UnitName{or}{3}{3\enspace Courbes algébriques et Arithmétique}
\UnitName{or}{4}{4\enspace L’uniformisation}
\UnitName{or}{5}{5\enspace Deux variables et représentation conforme}
\UnitName{or}{6}{6\enspace Fonctions modulaires et fuchsiennes}
\UnitName{or}{7}{7\enspace Un théorème de Géométrie}
\UnitName{en}{1}{1\enspace Fuchsian functions and arithmetic}
\UnitName{en}{2}{2\enspace The equation \(\Delta u=e^{u}\)}
\UnitName{en}{3}{3\enspace Arithmetic of algebraic curves}
\UnitName{en}{4}{4\enspace Uniformization}
\UnitName{en}{5}{5\enspace Two variables, conformal representation}
\UnitName{en}{6}{6\enspace Modular and Fuchsian functions}
\UnitName{en}{7}{7\enspace A theorem of geometry}

%% file: cover.tex
\Drop{cover}{0}{Henri Poincar\'e}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1887 to 1912}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Henri Poincar\'e}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Papers on Fuchsian Functions, Uniformization and the Arithmetic of Curves\par}
\vskip 3.5mm
\noindent{\large\color{Ink}with the last geometric theorem\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large Which Fuchsian groups come from arithmetic, and what does arithmetic give back to them? From how many rational points of a cubic can all others be found? Can every analytic function be written with single-valued functions? When can one surface in the space of two complex variables be mapped onto another? Seven papers in which Poincar\'e opens a subject, thinking aloud. The last is a theorem that he believed for two years, could not prove, and left to ``mathematicians who will no doubt be more fortunate than I''.\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 8pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{or-1}{Original text, AI-transcribed}{French, with the figures drawn anew}
\ReadingChoice{en-1}{English translation}{AI translation of all seven papers}
\endgroup
\vskip 6mm
\noindent\begin{minipage}[t]{.52\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents}\par\smallskip
\Go{en-1}{Fuchsian functions and arithmetic (1887)}\par\smallskip
\Go{en-3}{Rational points on curves (1901)}\par\smallskip
\Go{en-4}{Uniformization (1907)}\par\smallskip
\Go{en-5}{Functions of two variables (1907)}\par\smallskip
\Go{en-7}{The last geometric theorem (1912)}\par
\end{minipage}\hfill
\begin{minipage}[t]{.42\linewidth}
\Series{TO CONSULT}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints}\par\smallskip
\Go{after}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same paper in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

%% file: contents.tex
\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The papers in the order of the years}
\THead
\URow{1}{1}{Les fonctions fuchsiennes et l'Arithmétique}{Fuchsian Functions and Arithmetic}{\emph{J.\ Math.\ Pures Appl.} (4) 3 (1887), pp.~405--464}
\URow{2}{2}{Les fonctions fuchsiennes et l'équation \(\Delta u=e^u\)}{Fuchsian Functions and the Equation \(\Delta u=e^u\)}{\emph{J.\ Math.\ Pures Appl.} (5) 4 (1898), pp.~137--230}
\URow{3}{3}{Sur les propriétés arithmétiques des courbes algébriques}{On the Arithmetic Properties of Algebraic Curves}{\emph{J.\ Math.\ Pures Appl.} (5) 7 (1901), pp.~161--233}
\URow{4}{4}{Sur l'uniformisation des fonctions analytiques}{On the Uniformization of Analytic Functions}{\emph{Acta Math.} 31 (1907), pp.~1--63}
\URow{5}{5}{Les fonctions analytiques de deux variables et la représentation conforme}{Analytic Functions of Two Variables and Conformal Representation}{\emph{Rend.\ Circ.\ Mat.\ Palermo} 23 (1907), pp.~185--220}
\URow{6}{6}{Fonctions modulaires et fonctions fuchsiennes}{Modular Functions and Fuchsian Functions}{\emph{Ann.\ Fac.\ Sci.\ Toulouse} (3) 3 (1911), pp.~125--149}
\URow{7}{7}{Sur un théorème de Géométrie}{On a Theorem of Geometry}{\emph{Rend.\ Circ.\ Mat.\ Palermo} 33 (1912), pp.~375--407}
\ContentsFoot\clearpage

%% file: original.tex
\selectlanguage{french}\frenchspacing\NoAutoSpacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{No. 1}{1. Les fonctions fuchsiennes et l’Arithmétique (1887)}
\Source{\emph{J.\ Math.\ Pures Appl.} (4) 3 (1887), pp.~405--464}
\PaperTitle{\NFolio{PO87}{405}Les fonctions fuchsiennes et l'Arithmétique;}
\Center{Par M. H. POINCARÉ.}
\Head{\HeadMark{1-h1}{I. — Notations et définitions}I. --- Notations et définitions.}
Dans le Mémoire qui va suivre, et qui a pour objet l'étude arithmétique des fonctions fuchsiennes, nous ferons usage d'un système abrégé de notations qui a déjà été assez souvent employé.

Nous désignerons une substitution linéaire quelconque par une seule lettre.

Ainsi soit
\[F(x, y, z)\]
une forme homogène en \(x\), \(y\) et \(z\).

Considérons une substitution linéaire portant sur ces trois variables et définie par le système de neuf coefficients
\[\begin{vmatrix} a_1 & b_1 & c_1 \\ a_2 & b_2 & c_2 \\ a_3 & b_3 & c_3 \end{vmatrix}.\]

Nous désignerons par exemple cette substitution par la lettre \(S\).

Alors la notation
\[F.S\]
désignera la forme
\[F(a_1x+b_1y+c_1z, a_2x+b_2y+c_2z, a_3x+b_3y+c_3z).\]

\NFolio{PO87}{406}Comme \(F.S\) sera aussi une forme homogène en \(x\), \(y\), \(z\), nous pourrons lui appliquer une autre substitution linéraire\Sic{1}
\[S'=\begin{vmatrix} a_1' & b_1' & c_1' \\ a_2' & b_2' & c_2' \\ a_3' & b_3' & c_3' \end{vmatrix}.\]

Nous obtiendrons ainsi la forme
\[F\begin{bmatrix} a_1(a_1'x+b_1'y+c_1'z)+b_1(a_2'x+b_2'y+c_2'z)+c_1(a_3'x+b_3'y+c_3'z) \\ a_2(a_1'x+b_1'y+c_1'z)+b_2(a_2'x+b_2'y+c_2'z)+c_2(a_3'x+b_3'y+c_3'z) \\ a_3(a_1'x+b_1'y+c_1'z)+b_3(a_2'x+b_2'y+c_2'z)+c_3(a_3'x+b_3'y+c_3'z) \end{bmatrix},\]
que nous désignerons par la notation
\[(F.S)S',\]
ou plus simplement
\[F.S.S'.\]

Cela définit en même temps la substitution \(SS'\) et montre que l'on a
\[F(SS')=(FS)S'.\]

Nous allons considérer en particulier la forme quadratique
\[\Phi=Y^2-XZ,\]
dépendant des trois variables indépendantes \(X\), \(Y\) et \(Z\) et les transformées de cette forme quadratique par diverses substitutions linéaires \(S\). Il est aisé de trouver toutes les substitutions linéaires \(S\) qui n'altèrent pas \(\Phi\), c'est-à-dire qui sont telles que
\[\Phi.S=\Phi.\]

Mais il convient d'abord de distinguer ces substitutions en deux sortes.

Une transformation qui n'altère pas une forme quadratique peut \NFolio{PO87}{407}s'écrire
\[\begin{vmatrix} a_1 & b_1 & c_1 \\ a_2 & b_2 & c_2 \\ a_3 & b_3 & c_3 \end{vmatrix}.\]

Formons l'équation en \(S\), du troisième degré
\[\begin{vmatrix} a_1-S & b_1 & c_1 \\ a_2 & b_2-S & c_2 \\ a_3 & b_3 & c_3-S \end{vmatrix}=0,\]
cette équation aura une racine égale à \(+1\), ou une racine égale à \(-1\). Dans le premier cas, la transformation sera dite droite; dans le second cas, elle sera gauche.

Dans ce qui va suivre nous ne nous occuperons que des transformations droites, de déterminant \(+1\). Il est aisé de voir alors que les substitutions semblables droites de la forme \(\Phi\) peuvent s'écrire
\[S=\begin{vmatrix} \delta^2 & -\delta\gamma & \gamma^2 \\ -2\delta\beta & \alpha\delta+\beta\gamma & -2\alpha\gamma \\ \beta^2 & -\alpha\beta & \alpha^2 \end{vmatrix},\]
où \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sont quatre quantités quelconques telles que
\[(\alpha\delta-\beta\gamma)^6=1.\]

Nous n'envisagerons que les substitutions à coefficients réels; nous supposerons donc que \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sont réels, de sorte qu'on devra avoir
\[\alpha\delta-\beta\gamma=\pm 1.\]

Nous rejetterons également les substitutions de déterminant \(-1\), de sorte qu'on aura enfin
\[\alpha\delta-\beta\gamma=1.\]

Nous avons appelé \emph{substitutions fuchsiennes} les substitutions de la \NFolio{PO87}{408}forme
\[\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right),\]
où \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sont des quantités réelles telles que
\[\alpha\delta-\beta\gamma=1.\]

On voit ainsi qu'à la substitution \(S\) correspondra une substitution fuchsienne
\[s=\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right).\]

Si \(S\) et \(S'\) sont deux transformations linéaires qui n'altèrent pas \(\Phi\), et que \(s\) et \(s'\) soient les substitutions fuchsiennes correspondantes, à la transformation \(SS'\) correspondra la substitution fuchsienne \(ss'\).

A tout groupe discontinu de transformations n'altérant pas \(\Phi\) correspondra un groupe fuchsien, et réciproquement.

Soit maintenant \(T\) une transformation linéaire de déterminant quelconque et qui altère \(\Phi\). Posons
\[F=\Phi.T.\]

La forme quadratique \(F\) sera inaltérée par certaines substitutions linéaires de déterminant \(1\), que nous appellerons, pour employer une expression consacrée par l'usage, \emph{transformations semblables de} \(F\).

A toute transformation semblable de \(F\) correspondra une transformation semblable de \(\Phi\).

Si en effet \(S\) est une transformation semblable de \(\Phi\), \(T^{-1}ST\) sera une transformation semblable de \(F\).

Ainsi à tout groupe discontinu de transformations semblables de \(F\) correspondra un groupe de transformations semblables de \(\Phi\), et par conséquent un groupe fuchsien; et réciproquement.

Supposons que \(F\) ait ses coefficients entiers; parmi les transformations semblables de \(F\) nous distinguerons celles dont les coefficients sont entiers. Elles forment un groupe discontinu qui a déjà attiré l'attention de nombreux arithméticiens désireux de parcourir la voie qu'a ouverte M. Hermite.

\NFolio{PO87}{409}A ce groupe discontinu correspondra donc un groupe fuchsien et par conséquent un système de fonctions fuchsiennes. De pareilles fonctions fuchsiennes pourront s'appeler \emph{fonctions fuchsiennes arithmétiques} (Cf. \emph{Bulletin de l'Association française pour l'avancement des Sciences}, t. X, p. 132 et 138, et \emph{Comptes rendus de l'Académie des Sciences}, Note du 29 mars 1886).

Le but du présent travail est l'étude de ces fonctions fuchsiennes arithmétiques et de leurs applications à la théorie des nombres.

Je me propose en particulier d'établir que ces fonctions admettent un théorème qui peut être regardé comme la généralisation du théorème d'addition des fonctions elliptiques, ce qui ne paraît pas avoir lieu pour les fonctions fuchsiennes ordinaires.

Pour compléter ce système de définitions qui me seront nécessaires dans la suite, je vais rappeler ce qu'on doit entendre par \emph{indice} d'un sous-groupe.

On peut trouver dans le groupe principal un certain nombre de substitutions
\[\EqKey{or-eq-32-1}S_1,\quad S_2,\quad \ldots,\quad S_n \tag{1}\]
telles que toute substitution du groupe principal puisse se mettre d'une manière et d'une seule sous la forme
\[T_iS_k,\]
\(T_i\) étant une substitution du sous-groupe et \(S_k\) une substitution du système \Go{or-eq-32-1}{(1)}.

Le nombre des substitutions de ce système (qui peut d'ailleurs être infini) est l'indice du sous-groupe.

Le \emph{groupe commun} à deux groupes \(G\) et \(G'\) est le groupe formé de toutes les substitutions communes à \(G\) et à \(G'\).

Deux groupes sont \emph{commensurables} quand leur groupe commun est pour chacun d'eux un sous-groupe d'indice fini.

On définirait de même le groupe commun à trois groupes ou la commensurabilité de trois groupes.

Voici maintenant quelques propositions qu'on peut déduire immédiatement de ces définitions.

\NFolio{PO87}{410}1° Soient \(G\) et \(G'\) deux groupes quelconques, \(C\) leur groupe commun, soit \(g\) un sous-groupe d'indice fini de \(G\); soit \(c\) le groupe commun à \(g\) et à \(G'\); \(c\) sera un sous-groupe de \(C\); je dis que ce sera un sous-groupe d'indice fini.

Soit \(n\) l'indice du sous-groupe \(g\).

Soient
\[S_1,\quad S_2,\quad \ldots,\quad S_n\]
\(n\) substitutions convenablement choisies dans le groupe \(G\). Toute substitution de \(G\) pourra se mettre sous la forme
\[T_iS_k\quad (k=1, 2, \ldots, n),\]
\(T_i\) étant une substitution de \(g\).

Nous pourrons toujours supposer que \(S_1\) se réduit à la substitution identique
\[S_1=1.\]

Formons le tableau des substitutions de \(C\), c'est-à-dire des substitutions communes à \(G\) et à \(G'\). Nous pourrons les classer en \(n\) classes. Chacune d'elles peut, en effet, se mettre sous la forme \(T_iS_k\) et \(K\Sic{2}\) peut prendre \(n\) valeurs différentes. Il peut arriver toutefois qu'une ou plusieurs des classes ainsi définies ne contienne aucune substitution.

Soient
\[T_1,\quad T_2,\quad \ldots,\quad T_i,\quad \ldots,\quad \text{à l'infini},\]
les substitutions de la première classe qui correspond au cas de \(k=1\) et de
\[S_k=S_1=1.\]

Ce seront par définition les substitutions du sous-groupe \(c\).

Nous pourrons supposer
\[T_1=1.\]

Soient maintenant
\[T_1'S_2,\quad T_2'S_2,\quad \ldots,\quad T_i'S_2,\quad \ldots\]
les substitutions de la seconde classe.

\NFolio{PO87}{411}Je dis que toutes ces substitutions pourront se mettre sous la forme
\[T_iT_1'S_2,\]
\(T_i\) étant une substitution de la première classe, c'est-à-dire du groupe \(c\).

Je dis que l'on aura par exemple
\[T_i'S_2=T_iT_1'S_2,\]
\(T_i\) appartenant à \(c\); cela revient à dire que
\[T_i'T_1'^{-1}\]
appartient à \(c\). En effet, \(T_i'\) et \(T_1'\) appartenant par hypothèse à \(g\), il en est de même de \(T_i'T_1'^{-1}\); de plus, \(T_i'S_2\) et \(T_1'S_2\) appartenant à \(G'\), il en sera encore de même de
\[T_i'S_2(T_1'S_2)^{-1}=T_i'T_1'^{-1}.\]

Cette dernière substitution faisant partie à la fois de \(g\) et de \(G'\) fera partie du groupe commun \(c\).

Ainsi le Tableau des substitutions du groupe \(C\) réparties en \(n\) classes pourra s'écrire
\[\begin{array}{lllll} T_1, & T_2 & \ldots, & T_i & \ldots, \\ T_1'S_2, & T_2T_1'S_2, & \ldots, & T_iT_1'S_2, & \ldots, \\ T_1''S_3, & T_2T_1''S_3, & \ldots, & T_iT_1''S_3, & \ldots, \\ \ldots, & \ldots, & \ldots, & \ldots, & \ldots, \\ T^{(n)}\Sic{3}S_n, & T_2T_1^{(n)}S_n, & \ldots, & T_iT_1^{(n)}S_n, & \ldots, \end{array}\]
quelques-unes des classes pouvant manquer.

Par conséquent l'indice de \(c\) par rapport à \(C\) est au plus égal à l'indice de \(g\) par rapport à \(G\).

2° Si \(g\) et \(g'\) sont deux sous-groupes d'indice fini de \(G\) et de \(G'\), leur groupe commun sera un sous-groupe d'indice fini par rapport au groupe commun de \(G\) et de \(G'\).

Cette proposition se déduit immédiatement de la précédente.

\NFolio{PO87}{412}3° Si \(g\) et \(g'\) sont deux sous-groupes d'indice fini par rapport à un même groupe \(G\), leur groupe commun sera encore un sous-groupe d'indice fini de \(G\).

4° Si deux groupes \(G\) et \(G'\) sont commensurables à un même troisième \(G''\), ils seront commensurables entre eux, et les trois groupes seront encore commensurables entre eux.

Soient en effet \(C_1\), \(C_2\) et \(C_3\) les groupes communs, respectivement à \(G'\) et à \(G''\), à \(G''\) et à \(G\), et enfin à \(G\) et à \(G'\).

Soit enfin \(c\) le groupe commun aux trois groupes \(G\), \(G'\) et \(G''\); \(c\) sera évidemment aussi le groupe commun à deux quelconques des trois groupes \(C_1\), \(C_2\) et \(C_3\).

Par hypothèse, les indices de \(C_1\) par rapport à \(G'\) et à \(G''\), et de \(C_2\) par rapport à \(G\) et à \(G''\), sont finis.

Je dis que \(c\) est un sous-groupe d'indice fini de \(G''\); c'est en effet le groupe commun à \(C_1\) et à \(C_2\), sous-groupes d'indice fini de \(G''\).

Je dis également que \(c\) est un sous-groupe d'indice fini de \(G'\); en effet, \(c\) est le groupe commun à \(G'\) et à \(C_2\); \(C_2\) est un sous-groupe d'indice fini de \(G''\). Donc l'indice\Sic{4} \(c\) par rapport au groupe commun à \(G'\) et à \(G''\), c'est-à-dire par rapport à \(C_1\), est fini. Or l'indice de \(C_1\) par rapport à \(G'\) est lui-même fini. Donc l'indice de \(c\) par rapport à \(G'\) est encore fini.

Rien ne distingue d'ailleurs \(G\) de \(G'\). Donc l'indice de \(c\) par rapport aux trois groupes \(G\), \(G'\) et \(G''\) est fini; donc les trois groupes sont commensurables entre eux. \Name{c. q. f. d.}

\(C_3\) contenant \(c\) aura évidemment un indice fini par rapport à \(G\) et à \(G'\); d'où il suit que ces deux derniers groupes sont aussi commensurables entre eux.

\Head{\HeadMark{1-h63}{II. — Réduction des formes}II. --- Réduction des formes.}
Dans mon Mémoire sur les groupes kleinéens (\emph{Acta mathematica}, t. III, \emph{fig.} 1, § 2), j'ai exposé la distinction entre les groupes proprement discontinus et les groupes improprement discontinus. On a vu qu'un groupe peut être proprement discontinu dans une région donnée de l'espace et improprement dans une autre région.

Ici nous envisageons des formes quadratiques ternaires qui ont six \NFolio{PO87}{413}coefficients: elles peuvent donc être regardées comme des ensembles à six dimensions (ou à cinq seulement si l'on suppose le discriminant donné). Les groupes que nous envisageons peuvent donc être proprement discontinus quand les six coefficients sont soumis à certaines inégalités, et ne plus l'être qu'improprement quand ces inégalités cessent d'être remplies. Par exemple, ils pourront l'être proprement en ce qui concerne les formes définies et improprement en ce qui concerne les formes indéfinies.

Considérons donc un groupe \(G\) formé de substitutions linéaires et proprement discontinu par rapport à toutes les formes quadratiques ternaires définies. Soient \(F\) et \(F'\) deux formes quadratiques ternaires définies; je dirai que ces deux formes sont équivalentes par rapport au groupe \(G\) quand on pourra passer de l'une à l'autre par une substitution de ce groupe. Parmi les formes équivalentes à \(F\), il y en aura une que l'on regardera comme plus simple que toutes les autres et que l'on appellera la \emph{réduite de} \(F\).

Cette définition comporte évidemment un très grand arbitraire; on peut d'une infinité de manières trouver des inégalités telles que, parmi les formes équivalentes à \(F\), il y en ait une et une seule qui y satisfasse (et cela quelle que soit \(F\)). Ce sont alors ces inégalités qui sont les conditions de réduction.

En d'autres termes, et pour employer un langage géométrique, considérons les six coefficients de notre forme quadratique comme les coordonnées d'un point dans l'espace à six dimensions. Cet espace sera divisé en deux régions, \(R\) correspondant aux formes définies et \(R'\) correspondant aux formes indéfinies. Notre groupe \(G\) sera proprement discontinu dans \(R\), improprement dans \(R'\). On pourra donc partager \(R\) en une infinité de régions partielles \(r_1\), \(r_2\), \(\ldots\), \emph{ad inf.;} de telle façon que les substitutions de \(G\) changent ces régions partielles les unes dans les autres. Cette subdivistion\Sic{5} sera tout à fait analogue à ce qu'est dans la théorie des groupes fuchsiens la subdivision du plan, ou d'une partie du plan, en une infinité de polygones curvilignes. Alors les formes réduites, par rapport au groupe \(G\), seront celles qui correspondent à des points intérieurs à la première région partielle \(r_1\).

Cette définition de la réduction par rapport à un groupe \(G\) est une généralisation immédiate de celle de la réduction arithmétique. Dans \NFolio{PO87}{414}le cas de la réduction arithmétique, en effet, \(G\) n'est autre chose que le \emph{groupe arithmétique}, qui est formé des substitutions linéaires à coefficients entiers et de déterminant \(1\). On peut prendre alors pour conditions de réduction, soit celles qui ont été adoptées par M. Selling, soit celles de MM. Korkine et Zolotareff. Mais on pourrait en imaginer une infinité d'autres.

Un autre cas particulier intéressant est celui où \(G\) est un sous-groupe d'indice fini du groupe arithmétique. Alors une substitution quelconque du groupe arithmétique pourra se mettre d'une manière et d'une seule sous la forme
\[T_iS_k,\]
\(T_i\) étant une substitution de \(G\) et
\[S_1,\quad S_2,\quad \ldots,\quad S_n\]
étant des substitutions du groupe arithmétique dont le nombre \(n\) est précisément l'indice du sous-groupe.

Si alors \(F\) est une forme définie quelconque, sa réduite arithmétique s'écrira
\[FT_iS_k,\]
et nous pourrons convenir, pour définir la réduction par rapport au groupe \(G\), de dire que sa réduite par rapport à ce groupe sera \(FT_i\).

Tout cela ne peut pas s'étendre au cas des formes indéfinies, car les groupes qu'il pourrait être intéressant de considérer, et en particulier le groupe arithmétique, sont improprement discontinus pour ces formes indéfinies, c'est-à-dire dans la région que nous avons appelée \(R'\).

Mais tous les arithméticiens connaissent l'ingénieux artifice par lequel M. Hermite, introduisant les variables continues dans la théorie des nombres, a le premier triomphé de cette difficulté.

En même temps que la forme indéfinie
\[\Phi=Y^2-XZ,\]
envisageons la forme
\[H=Y^2+\frac{X^2}{2}+\frac{Z^2}{2}\] \NFolio{PO87}{415}qui est définie. Si \(T\) est une substitution linéaire et si \(HT\) est une forme définie réduite par rapport au groupe \(G\), nous dirons que la substitution \(T\) est réduite par rapport à \(G\) et que la forme indéfinie \(\Phi T\) est également réduite par rapport à \(G\).

Voici maintenant comment on pourra trouver les réduites d'une forme indéfinie
\[F=\Phi\tau.\]

On aura aussi
\[F=\Phi S\tau,\]
\(S\) étant une quelconque des substitutions
\[\begin{vmatrix} \delta^2 & -\delta\gamma & \gamma^2 \\ -2\delta\beta & \alpha\delta+\beta\gamma & -2\alpha\gamma \\ \beta^2 & -\alpha\beta & \alpha^2 \end{vmatrix},\]
où \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sont quatre quantités réelles quelconques telles que:\Sic{6}

Ce groupe des substitutions \(S\), qui n'altèrent pas \(\Phi\), s'appellera \emph{groupe reproductif de} \(\Phi\).

Considérons la forme définie \(HS\tau\); il y aura toujours, d'après ce qui précède, dans le groupe \(G\) une substitution \(T\) qui réduira cette forme quadratique définie par rapport au groupe \(G\). La forme \(HS\tau T\) sera alors réduite. La substitution \(S\tau T\) sera réduite, et la forme indéfinie
\[\Phi S\tau T=F_1\Sic{7}T\]
sera réduite. La substitution \(T\) sera alors l'une des substitutions réductrices de \(F\). Comme il y a une infinité de substitutions \(S\), la forme \(F\) admettra en général une infinité de substitutions réductrices.

Il peut se faire que deux substitutions réductrices \(T\) et \(T'\) conduisent à une même réduite, et qu'on ait
\[FT=FT'.\]
En ce cas, \(T^{-1}T'\Sic{8}\) est l'une des substitutions de \(G\) qui n'altèrent pas \(F\).

Il peut donc arriver que le nombre des réduites soit fini, bien que \NFolio{PO87}{416}celui des substitutions réductrices soit infini. C'est ce qui se passe, par exemple, si \(F\) a ses coefficients entiers et si \(G\) est le groupe arithmétique.

Il en est encore de même si, les coefficients de \(F\) étant entiers, \(G\) est un sous-groupe d'indice fini du groupe arithmétique.

J'appellerai \emph{groupe reproductif} de \(F\) le groupe des substitutions linéaires de déterminant \(+1\) qui n'altèrent pas cette forme. Ce sera le transformé par la substitution \(\tau\) du groupe reproductif de \(\Phi\), car toute substitution qui n'altère pas \(F\) peut se mettre sous la forme
\[\tau^{-1}S\tau,\]
\(S\) n'altérant pas \(\Phi\).

J'appellerai \emph{sous-groupe inaltérant} de \(G\) par rapport à \(F\) le groupe commun à \(G\) et au groupe reproductif de \(F\). Le transformé de ce sous-groupe par la substitution \(\tau^{-1}\) sera le \emph{groupe inaltérant transformé} relatif à \(G\) et à \(F\). Ce sera un sous-groupe du groupe reproductif de \(\Phi\).

Nous avons vu au numéro précédent qu'à toute substitution du groupe reproductif de \(\Phi\) correspond une substitution fuchsienne \(s\). Donc au groupe inaltérant transformé relatif à \(G\) et à \(F\) correspondra un certain groupe fuchsien que j'appellerai \emph{groupe fuchsien relatif à \(G\) et à} \(F\).

Nous adopterons des dénominations spéciales, pour abréger le langage, dans le cas où \(G\) sera le groupe arithmétique. Le sous-groupe inaltérant s'appellera le \emph{groupe principal de} \(F\); le groupe inaltérant transformé s'appellera le \emph{groupe transformé principal de} \(F\); enfin le groupe fuchsien relatif à \(F\) et au groupe arithmétique s'appellera le \emph{groupe fuchsien principal de} \(F\).

Il résulte de là que, pour étudier le groupe principal de \(F\), formé des substitutions semblables de \(F\), il suffit d'étudier le groupe fuchsien principal de \(F\).

Nous adopterons le mode suivant de représentation géométrique.

Nous considérerons un plan représentant la variable imaginaire \(z\); nous ferons correspondre à la substitution \(S\) la substitution
\[s=\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right),\] \NFolio{PO87}{417}que nous représenterons elle-même par le point du plan des \(z\) qui a pour affixe
\[\frac{\alpha\sqrt{-1}+\beta}{\gamma\sqrt{-1}+\delta}.\]
Ce point fait partie du dernier plan\Sic{9} situé au-dessus de l'axe des quantités réelles. A chaque substitution \(S\) correspondra un point de ce demi-plan, mais à chaque point du demi-plan correspondront une infinité de substitutions \(S\) faisant partie du groupe reproductif de \(\Phi\).

Nous regarderons comme donnés le groupe \(G\) et la transformation \(\tau\) qui change \(\Phi\) en \(F\).

Voici alors comment se représentera géométriquement la réduction de \(F\) par rapport à \(G\):

A chaque substitution \(S\) et, par conséquent, à chaque forme quadratique définie \(H.S\) correspondra un point de notre demi-plan. Je dis maintenant qu'à chaque point de ce demi-plan, auquel correspondent pourtant une infinité de substitutions \(S\), ne correspondra pourtant qu'une seule forme définie \(H.S\).

Soient, en effet, \(S\) et \(S'\) deux substitutions correspondant à un même point \(P\) de notre demi-plan. Je dis que
\[H.S=HS',\]
c'est-à-dire
\[H.SS'^{-1}=H.\]

En effet, les substitutions fuchsiennes \(s\) et \(s'\) qui correspondent respectivement à \(S\) et \(S'\) changent toutes deux le point \(\sqrt{-1}\) dans le point \(P\). Donc la substitution \(ss'^{-1}\) n'altérera pas le point \(\sqrt{-1}\).

On en conclura que les valeurs des quatre quantités \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), qui correspondent à \(ss'^{-1}\), ou ce qui revient au même à \(SS'^{-1}\), sont
\[\alpha=\cos\varphi,\quad \beta=\sin\varphi,\quad \gamma=-\sin\varphi,\quad \delta=\cos\varphi,\]
\(\varphi\) étant un angle quelconque; d'où l'on déduira sans peine que la substitution \NFolio{PO87}{418}\(SS'^{-1}\) s'écrit
\[\begin{vmatrix} \cos^2\varphi & +\frac{1}{2}\sin^2\varphi & \sin^2\varphi \\ -\sin^2\varphi & \cos^2\varphi & \sin^2\varphi \\ \sin^2\varphi & -\frac{1}{2}\sin^2\varphi & \cos^2\varphi\Sic{10} \end{vmatrix},\]
et, par conséquent, qu'elle n'altère pas \(H\). \Name{c. q. f. d.}

A chaque point du demi-plan correspond donc une seule forme \(H.S\), par conséquent une seule forme \(\Phi S\). Connaissant la forme définie \(HS\tau\), on connaîtra la substitution réductrice \(T\) qui fait partie du groupe \(G\) et réduit \(HS\tau\) par rapport à \(G\).

A chaque point du demi-plan correspondra de la sorte une substitution réductrice et une seule. Nous pourrons donc subdiviser ce demi-plan en une infinité de régions, telles que, pour tous les points d'une même région, la substitution réductrice soit la même.

Ce mode de représentation géométrique est analogue, mais non identique à celui qu'a employé M. Selling.

Nous avons vu que, dans certains cas, bien qu'il y ait une infinité de substitutions réductrices, il n'y avait qu'un nombre fini de réduites. Qu'arrive-t-il alors? Soient \(f_1\), \(f_2\), \(\ldots\), \(f_n\) nos \(n\) réduites. Nous avons subdivisé le plan en une infinité de régions qui correspondent aux différentes substitutions réductrices. Soient \(r_{10}\), \(r_{11}\), \(r_{12}\), \(\ldots\), \(r_{1i}\) une infinité de ces régions correspondant à la réduite \(f_1\), elles seront les transformées les unes des autres par les diverses substitutions du groupe fuchsien relatif à \(F\) et à \(G\). Soient de même \(r_{20}\), \(r_{21}\), \(\ldots\), \(r_{2i}\) les régions qui correspondent à la réduite \(f_2\), \(\ldots\). Soient enfin \(r_{n0}\), \(r_{n1}\), \(\ldots\) les régions qui correspondent à la réduite \(f_n\).

Nous pourrons toujours supposer qu'on a choisi les indices de telle sorte que \(r_{2i}\), \(\ldots\), \(r_{ni}\) soient les transformées de \(r_{20}\), \(\ldots\), \(r_{n0}\) par la même substitution qui change \(r_{10}\) en \(r_{1i}\).

Cela posé, réunissons \(r_{10}\), \(r_{20}\), \(\ldots\), \(r_{n0}\) en une région unique \(R_0\) et de même \(r_{1i}\), \(r_{2i}\), \(\ldots\), \(r_{ni}\) en une région unique \(R_i\). Les diverses régions \(R_i\) seront les transformées les unes des autres par les diverses substitutions du groupe fuchsien relatif à \(F\) et à \(G\).

Il serait aisé de ramener ces régions \(R_0\), \(\ldots\), \(R_i\), \(\ldots\) à des polygones \NFolio{PO87}{419}curvilignes, comme je l'ai expliqué dans le § V de mon Mémoire sur les groupes fuchsiens (\emph{Acta math.}, t. I).

Avant de terminer ce paragraphe, je dois faire une dernière remarque. Nous avons regardé comme donnée la substitution \(\tau\) qui change \(\Phi\) en \(F\). Il ne suffit pas, pour cela, de se donner \(F\). En effet, cette forme peut dériver de \(\Phi\) d'une infinité de manières; on a non seulement
\[F=\Phi\tau,\]
mais encore
\[F=\Phi.S.\tau,\]
\(S\) étant une substitution quelconque du groupe reproductif de \(\Phi\).

Il est clair, si l'on se reporte aux définitions qui précèdent, que le groupe fuchsien relatif à \(F\) et à \(G\) ne sera pas le même selon qu'on regardera \(F\) comme dérivée de \(\Phi\) par la substitution \(\tau\) ou par la substitution \(S\tau\).

Quand cela sera nécessaire, afin d'éviter toute confusion, nous distinguerons ces deux cas en disant, dans le premier, le groupe fuchsien relatif à \(G\) et à \(F=\Phi\tau\); dans le second, le groupe fuchsien relatif à \(G\) et à \(F=\Phi S\tau\).

Le groupe fuchsien relatif à \(G\) et à \(F=\Phi S\tau\) sera le transformé du groupe fuchsien relatif à \(G\) et \(F=\Phi\tau\) par la substitution \(s^{-1}\), \(s\) étant la substitution fuchsienne qui correspond à \(S\), en vertu des conventions faites. En particulier, le groupe fuchsien principal de \(F=\Phi S\tau\) sera le transformé du groupe fuchsien principal de \(F=\Phi\tau\) par \(s^{-1}\).

\Head{\HeadMark{1-h106}{III. — Lemmes divers}III. --- Lemmes divers.}
\Name{Lemme I.} --- \emph{Si \(g\) est un sous-groupe d'indice fini de \(G\), le groupe fuchsien relatif à \(g\) et à \(F\) sera un sous-groupe d'indice fini du groupe fuchsien relatif à \(G\) et à \(F\).}

C'est une conséquence des lemmes démontrés à la fin du § I et des définitions du § II.

\Name{Lemme II.} --- \emph{Si \(G\) et \(G'\) sont deux groupes commensurables, les} \NFolio{PO87}{420}\emph{groupes fuchsiens de \(F\) relatifs respectivement à \(G\) et à \(G'\) sont aussi commensurables.}

Ce lemme est une conséquence immédiate du précédent et des définitions.

\Name{Lemme III.} --- \emph{Soit \(F=\Phi\tau\); soient ensuite \(T'\) une substitution de \(G\) et \(F'=\Phi\tau T'\) une forme équivalente à \(F\) par rapport au groupe \(G\). Les deux formes \(F\) et \(F'\) auront même groupe fuchsien relatif à \(G\).}

En effet, le sous-groupe inaltérant \(g'\) de \(G\) par rapport à \(F'\) sera le transformé par la substitution \(T'\) du sous-groupe inaltérant \(g\) de \(G\) par rapport à \(F\).

Si, en effet, \(U\) est une substitution du second sous-groupe \(g\), de telle sorte que
\[F=FU,\]
on aura
\[F'=FT'=FUT'=F'T'^{-1}UT',\]
de telle façon que \(T'^{-1}UT'\) appartiendra au premier sous-groupe \(g'\).

Le groupe inaltérant transformé de \(F\) sera le transformé de \(g\) par \(\tau^{-1}\), ce sera donc
\[\tau g\tau^{-1}.\]

De même, le groupe inaltérant transformé de \(F'=\Phi\tau T'\) sera
\[\tau T'g'T'^{-1}\tau^{-1}.\]
Mais nous venons de voir que
\[g'=T'^{-1}gT'.\]
Il vient donc
\[\tau T'g'T'^{-1}\tau^{-1}=T'^{-1}gT'\Sic{11},\]
de sorte que les deux groupes inaltérants transformés se confondent.

Les deux groupes fuchsiens se confondront donc également.

\Right{\Name{c. q. f. d.}}
\NFolio{PO87}{421}En particulier, si \(G\) est le groupe arithmétique, le groupe fuchsien de \(F=\Phi\tau\) par rapport à un groupe commensurable à \(G\) sera commensurable avec le groupe fuchsien principal de \(F=\Phi\tau\).

Si \(T'\) est une substitution à coefficients entiers, les deux formes équivalentes \(F=\Phi\tau\) et \(F'=\Phi\tau T'\) auront même groupe fuchsien principal.

\Name{Lemme IV.} --- \emph{Si \(G\) et \(G'\) sont deux groupes commensurables, et \(S\) une substitution de \(G'\), une des puissances entières de \(S\) (d'exposant différent de \(0\)) fera partie de \(G\).}

Soit, en effet, \(g\) le groupe commun de \(G\) et \(G'\); soit \(n\) l'indice du sous-groupe \(g\) par rapport à \(G'\); cet indice est fini par hypothèse.

Si alors on prend au hasard \(n+1\) substitutions dans \(G'\) (parmi lesquelles on peut toujours supposer que l'on comprend la substitution identique \(1\)), on pourra toujours trouver parmi elles deux substitutions \(S_i\) et \(S_k\), telles que
\[S_iS_k^{-1}\]
appartienne à \(g\) et, par conséquent, à \(G\).

Prenons, par exemple,
\[S^0=1,\quad S,\quad S^2,\quad S^3,\quad \ldots,\quad S^n,\]
qui toutes font partie du groupe \(G'\); soient alors
\[S_i=S^i,\quad S_k=S^k.\]

Alors
\[S_iS_k^{-1}=S^{i-k}\]
fera partie de \(G\). \Name{c. q. f. d.}

Nous allons étudier maintenant quelques-uns des sous-groupes du groupe arithmétique. Ce groupe est formé, d'après sa définition, de toutes les substitutions
\[\begin{vmatrix} a_1 & a_2 & a_3 \\ b_1 & b_2 & b_3 \\ c_1 & c_2 & c_3 \end{vmatrix},\]
dont les coefficients sont entiers, et le déterminant égal à \(1\).

\NFolio{PO87}{422}Pour définir un sous-groupe du groupe arithmétique, il faut donc assujettir les coefficients entiers \(a\), \(b\), \(c\) à de nouvelles conditions.

Je distinguerai les \emph{sous-groupes à congruences} où les neuf coefficients \(a\), \(b\), \(c\) sont assujettis à satisfaire à certaines congruences suivant un certain module \(q\) premier ou composé.

\Name{Lemme V.} --- \emph{Un sous-groupe à congruences est toujours un sous-groupe d'indice fini du groupe arithmétique.}

Soit, en effet, \(g\) un sous-groupe défini par les \(k\) congruences
\[\EqKey{or-eq-129-1}P_1\equiv P_2\equiv\ldots\equiv P_k\equiv 0\quad \ModB{\mon{q}}, \tag{1}\]
où les \(P\) sont des polynômes entiers par rapport aux \(a\), \(b\), \(c\).

Les congruences \Go{or-eq-129-1}{(1)} devront être satisfaites si l'on fait
\[\EqKey{or-eq-130-2}\left\{\begin{aligned} & a_1\equiv b_2\equiv c_3\equiv 1, \\ & a_2\equiv a_3\equiv b_1\equiv b_3\equiv c_1\equiv c_2\equiv 0 \end{aligned}\right\}\quad \ModB{\mon{q}}. \tag{2}\]
et, en effet, la substitution identique
\[\begin{vmatrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & 0 & 1 \end{vmatrix}\]
devra faire partie de \(g\).

Le sous-groupe \(g'\) défini par les congruences \Go{or-eq-130-2}{(2)} sera donc un sous-groupe du groupe \(g\) qui est lui-même un sous-groupe du groupe arithmétique.

Il est évident que \(g'\) sera un sous-groupe d'indice fini du groupe arithmétique; car cet indice sera certainement plus petit que \(q^9\) (il se réduira à \(q^8\) si \(q\) est premier), puisque chacun des neuf coefficients \(a\), \(b\), \(c\) peut prendre \(q\) valeurs incongrues par rapport au module \(q\).

Donc \emph{a fortiori} \(g\) sera un sous-groupe d'indice fini du groupe arithmétique. \Name{c. q. f. d.}

Considérons maintenant une transformation \(T'\) à coefficients entiers, mais dont le déterminant soit égal à un entier \(\Delta\) plus grand que \(1\).

\NFolio{PO87}{423}Soient \(G\) le groupe arithmétique, \(G'\) son transformé par \(T'\), \(g\) le groupe commun à \(G\) et à \(G'\); je dis que \(g\) sera un sous-groupe à congruences.

Soit, en effet,
\[S=\begin{vmatrix} a_1 & a_2 & a_3 \\ b_1 & b_2 & b_3 \\ c_1 & c_2 & c_3 \end{vmatrix}\]
une substitution à coefficients entiers faisant partie de \(G\).

Soit
\[T'=\begin{vmatrix} \alpha_1 & \alpha_2 & \alpha_3 \\ \beta_1 & \beta_2 & \beta_3 \\ \gamma_1 & \gamma_2 & \gamma_3 \end{vmatrix}\]
la substitution définie plus haut.

La transformée de \(S\) par \(T'\) s'écrira
\[T'^{-1}ST'=\begin{vmatrix} \frac{P_1}{\Delta} & \frac{P_2}{\Delta} & \frac{P_3}{\Delta} \\ \frac{P_4}{\Delta} & \frac{P_5}{\Delta} & \frac{P_6}{\Delta} \\ \frac{P_7}{\Delta} & \frac{P_8}{\Delta} & \frac{P_9}{\Delta} \end{vmatrix},\]
les \(P\) étant des polynômes entiers homogènes et du premier degré par rapport aux \(a\), \(b\) et \(c\), et dont les coefficients dépendent des \(\alpha\), \(\beta\) et \(\gamma\).

Pour que cette substitution fasse partie de \(g\), il faut et il suffit que ses coefficients soient entiers, ce qui s'exprime par les neuf congruences
\[P_i\equiv 0\quad \ModB{\mon{\Delta}}.\]

Cela montre que \(g\) est un sous-groupe à congruences; d'où l'on déduit aisément le lemme suivant:

\Name{Lemme VI.} --- \emph{Le groupe arithmétique est commensurable avec son transformé par une substitution à coefficients entiers de déterminant plus grand que \(1\).}

\NFolio{PO87}{424}Ou, ce qui revient au même,

\emph{Le groupe arithmétique est commensurable avec son transformé par une substitution à coefficients fractionnaires.}

Soit maintenant \(T'\) une substitution à coefficients fractionnaires; je dirai que \emph{la forme \(F\) est commensurable} avec sa transformée \(FT'\) par la substitution \(T'\).

\Name{Lemme VII.} --- \emph{Considérons deux formes commensurables \(F\) et \(FT'\); le groupe fuchsien principal de \(F=\Phi\tau\) sera commensurable avec le groupe fuchsien principal de \(FT'=\Phi\tau T'\).}

En effet, le groupe arithmétique est commensurable avec le groupe \(G\) qui est son transformé par \(T'^{-1}\).

Soit \(g\) le sous-groupe inaltérant de \(G\) par rapport à \(F\); il sera commensurable avec le groupe principal de \(F\).

D'autre part, le groupe principal de \(FT'\) sera le transformé de \(g\) par \(T'\).

Le groupe transformé principal de \(F=\Phi\tau\) sera le transformé par \(\tau^{-1}\) du groupe principal de \(F\); le groupe transformé principal de \(FT'=\Phi\tau T'\) sera le transformé par \((\tau T')^{-1}=T'^{-1}\tau^{-1}\) du groupe principal de \(FT'\), et, par conséquent, le transformé par \(\tau^{-1}\) du groupe \(g\).

Or \(g\) et le groupe principal de \(F\) sont commensurables.

Donc les groupes transformés principaux de \(F=\Phi\tau\) et de \(FT'=\Phi\tau T'\) le sont également.

Donc les groupes fuchsiens principaux de \(F=\Phi\tau\) et de \(FT'=\Phi\tau T'\) sont commensurables. \Name{c. q. f. d.}

\Head{\HeadMark{1-h153}{IV. — Substitutions fractionnaires}IV. --- Substitutions fractionnaires.}
On peut se proposer de rechercher quelles sont les substitutions à coefficients fractionnaires qui n'altèrent pas une forme \(F\) à coefficients entiers, ou, en d'autres termes, quelles sont les transformations semblables fractionnaires de \(F\). Il est aisé de prévoir, d'ailleurs, que le groupe formé par ces transformations ne sera pas un groupe discontinu.

\NFolio{PO87}{425}On voit aussi immédiatement que des substitutions semblables fractionnaires de \(F\) on pourra déduire les substitutions semblables fractionnaires d'une forme \(F'=FT'\) commensurable avec \(F\). En effet, les dernières seront les transformées des premières par la transformation \(T\Sic{12}\).

Soit donc à trouver les substitutions semblables fractionnaires de la forme
\[F=Ax^2+A'y^2+A''z^2+2Byz+2B'xz+2B''xy.\]
On a
\[\begin{aligned} A(AA'-B''^2)F= & (AA'-B''^2)(Ax+B''y+B'z)^2 \\ & +[(AA'-B''^2)y+(AB-B''B')z]^2+A\Delta z^2, \end{aligned}\]
\(\Delta\) désignant le discriminant de \(F\), de telle sorte que la forme \(F\) est, à un facteur constant près, commensurable avec
\[F'=(AA'-B''^2)x^2+y^2+A\Delta z^2.\]

Nous sommes donc ramenés à étudier les substitutions semblables fractionnaires des formes telles que
\[Ax^2+By^2+Cz^2,\]
ou plutôt, puisque nous avons affaire à une forme indéfinie, et si nous voulons mettre les signes en évidence
\[Ax^2+By^2-Cz^2.\]

Nous allons d'abord nous poser le problème suivant:

\emph{Quelles sont les substitutions fractionnaires qui n'altèrent ni \(z\) ni} \(Ax^2+By^2\)?

Il faut alors trouver quatre nombres fractionnaires \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), tels que
\[A(\alpha x+\beta y)^2+B(\gamma x+\delta y)^2=Ax^2+By^2.\]

Nous mettrons les quatre nombres \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sous la forme
\[\alpha=\frac{\alpha_1}{\varepsilon},\quad \beta=\frac{\beta_1}{\varepsilon},\quad \gamma=\frac{\gamma_1}{\varepsilon},\quad \delta=\frac{\delta_1}{\varepsilon};\] \NFolio{PO87}{426}\(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\delta_1\), \(\varepsilon\) étant entiers ou fractionnaires, nous pourrons toujours supposer que \(\alpha_1\), \(\gamma_1\) et \(\varepsilon\) sont entiers: on aura alors
\[\begin{aligned} \alpha_1\delta_1-\beta_1\gamma_1 & =\varepsilon^2, \\ A\alpha_1^2+B\gamma_1^2 & =A\varepsilon^2, \\ A\alpha_1\beta_1+B\gamma_1\delta_1 & =0, \\ A\beta_1^2+B\delta_1^2 & =B\varepsilon^2. \end{aligned}\]

Supposons que l'on ait trouvé trois entiers \(\alpha_1\), \(\gamma_1\) et \(\varepsilon\) satisfaisant à
\[A\alpha_1^2+B\gamma_1^2=A\varepsilon^2,\]
il suffira de prendre
\[\beta_1=-\frac{B\gamma_1}{A},\quad \delta_1=\alpha_1\]
pour satisfaire aux trois autres équations.

Il reste donc à résoudre l'équation
\[B\gamma_1^2=A(\varepsilon-\alpha_1)(\varepsilon+\alpha_1).\]

Nous multiplierons donc \(B\) par un carré quelconque \(\gamma_1^2\), mais de telle façon que \(B\gamma_1^2\) soit divisible par \(A\), et de plus soit impair ou divisible par \(4\) (ainsi, si \(B\) est un multiple de \(4+2\), \(\gamma_1\) devra être pair; si \(A=A_1A_2^2\), \(A_1\) n'étant divisible par aucun carré, \(\gamma_1\) devra être divisible par \(A_1A_2\)).

Il sera facile ensuite de décomposer \(\frac{B\gamma_1^2}{A}\) en deux facteurs tous deux pairs ou tous deux impairs, \(\varepsilon-\alpha_1\) et \(\varepsilon+\alpha_1\), et d'en déduire, pour \(\varepsilon\) et \(\alpha_1\), deux valeurs entières.

Tel est donc le moyen de former les substitutions semblables fractionnaires de la forme binaire
\[Ax^2+By^2.\]

Pour les étudier plus complètement, nous supposerons \(A=1\). Cette hypothèse est toujours permise; car, si l'on avait \(A<1\Sic{13}\), on multiplierait la forme par \(A\), et on changerait ensuite de variable en posant \(Ax=x'\).

\NFolio{PO87}{427}Considérons notre substitution fractionnaire
\[\begin{vmatrix} \alpha & \beta \\ \gamma & \delta \end{vmatrix}=\begin{vmatrix} \frac{\alpha_1}{\varepsilon} & -\frac{B\gamma_1}{\varepsilon} \\ \frac{\gamma_1}{\varepsilon} & \frac{\alpha_1}{\varepsilon} \end{vmatrix},\]
et la substitution fuchsienne correspondante. Cette dernière sera évidemment une substitution elliptique qui n'altérera pas un certain point du plan. Ce point, que j'appelle \(P\), se détermine aisément, et l'on trouve qu'il est le même pour toutes les substitutions fractionnaires de notre forme
\[x^2+By^2.\]

Pour définir une substitution fuchsienne elliptique, il faut se donner non seulement le point \(P\) qui n'est pas altéré par cette substitution, mais encore l'angle de rotation \(\varphi\).

Ici nous avons
\[\cos\varphi=\alpha=\frac{\alpha_1}{\varepsilon},\]
d'où l'on déduit
\[\sin\varphi=\frac{\gamma_1\sqrt{B}}{\varepsilon}.\]
Nous aurons alors
\[(\alpha_1+\gamma_1\sqrt{-B})(\alpha_1-\gamma_1\sqrt{-B})=\varepsilon^2.\]

Nous devons supposer que \(\alpha_1\), \(\gamma_1\) et \(\varepsilon\) sont premiers entre eux, et par conséquent que \(\alpha_1\) et \(\gamma_1\) sont premiers entre eux. Les deux nombres complexes
\[\alpha_1+\gamma_1\sqrt{-B}\text{ et }\alpha_1-\gamma_1\sqrt{-B}\]
seront alors aussi premiers entre eux, et l'on aura
\[\varepsilon=MN,\quad \alpha_1+\gamma_1\sqrt{-B}=M^2,\quad \alpha_1-\gamma_1\sqrt{-B}=N^2,\]
\(M\) et \(N\) étant deux nombres complexes existants ou idéaux, conjugués entre eux et de plus premiers entre eux.

\NFolio{PO87}{428}Cela posé, cherchons d'abord si \(\varphi\) peut être commensurable avec \(2\pi\). Si cela était, on trouverait un nombre entier \(m\), tel que
\[(\alpha_1+\gamma_1\sqrt{-B})^m=\varepsilon^m\]
ou que
\[M^m=N^m;\]
\(M\) et \(N\) étant premiers entre eux, cette égalité est impossible. Il n'y aurait exception que si \(\varepsilon\) était égal à \(1\) et que \(\alpha_1+\gamma_1\sqrt{-B}\) fût une unité complexe.

Mais il faut faire attention au sens que l'on doit attacher à ce mot. Pour que la théorie des nombres complexes idéaux soit applicable, il faut prendre pour base du système \(\sqrt{-B}\), si \(+B\) (que d'ailleurs nous supposerons n'être divisible par aucun carré) est multiple de \(4\) plus \(2\) ou plus \(1\); il faut prendre, au contraire,
\[\frac{1+\sqrt{-B}}{2},\]
si \(B\) est multiple de \(4\) plus \(3\). Dans ce dernier cas,
\[\frac{\alpha+\beta\sqrt{-B}}{2}\]
est considéré comme un entier complexe si \(\alpha+\beta\) est pair (\emph{voir} \Name{Dedekind}, \emph{Théorie des nombres entiers algébriques}, p. 91. Paris, Gauthier-Villars; 1877).

Alors on a, comme unités complexes,
\[\pm 1,\quad \pm\sqrt{-1},\quad \frac{\pm 1\pm\sqrt{-3}}{2}.\]

On doit donc conclure de cette discussion que l'angle \(\varphi\) ne peut être commensurable avec \(2\pi\) que s'il est égal à \(\pi\), à \(\pm\frac{\pi}{2}\), à \(\pm\frac{\pi}{3}\) ou à \(\pm\frac{2\pi}{3}\).

On voit, de plus, que les substitutions fractionnaires qui reproduisent à la fois les deux formes
\[z\text{ et }x^2+By^2\] \NFolio{PO87}{429}correspondent aux divers entiers complexes formés avec \(\sqrt{-B}\), et que leur théorie dépend intimement de celle de ces nombres complexes et des idéaux correspondants.

Voilà donc une première catégorie de substitutions fractionnaires n'altérant pas la forme
\[x^2+By^2-Cz^2.\]

Une autre catégorie se composera des substitutions qui n'altèrent ni \(y\), ni \(x^2-Cz^2\) (sans parler d'une autre catégorie qui sera formée de même des substitutions qui n'altèrent ni \(x\), ni \(By^2-Cz^2\)). Ces substitutions correspondront aux nombres complexes formés avec \(\sqrt{C}\) comme celles de la première catégorie correspondaient aux nombres complexes formés avec \(\sqrt{-B}\). Mais l'analogie de ces trois catégories de substitutions fractionnaires est trop évidente pour qu'il soit nécessaire d'insister.

Je dis maintenant que toute substitution fractionnaire peut toujours être ramenée à celles que nous venons d'étudier.

Soit, en effet,
\[S=\begin{vmatrix} a_1 & b_1 & c_1 \\ a_2 & b_2 & c_2 \\ a_3 & b_3 & c_3 \end{vmatrix}\]
une substitution fractionnaire quelconque qui n'altère pas une certaine forme quadratique \(F\) à coefficients entiers ou commensurables. Je supposerai, de plus, que cette substitution est droite au sens donné à ce mot dans le premier paragraphe de ce Mémoire.

On pourra trouver alors une forme linéaire
\[\alpha_1x+\beta_1y+\gamma_1z\]
à coefficients entiers, qui ne sera pas altérée par la substitution.

On pourra ensuite trouver encore deux formes linéaires
\[\begin{aligned} & \alpha_2x+\beta_2y+\gamma_2z, \\ & \alpha_3x+\beta_3y+\gamma_3z \end{aligned}\] \NFolio{PO87}{430}à coefficients entiers, et telles que l'on puisse écrire
\[\begin{aligned} F= & A_1(\alpha_1x+\beta_1y+\gamma_1z)^2 \\ & +A_2(\alpha_2x+\beta_2y+\gamma_2z)^2 \\ & +A_3(\alpha_3x+\beta_3y+\gamma_3z)^2, \end{aligned}\]
\(A_1\), \(A_2\) et \(A_3\) étant des quantités commensurables positives ou négatives.

Faisons maintenant un changement linéaire de variables en faisant
\[\begin{aligned} x' & =\alpha_1x+\beta_1y+\gamma_1z, \\ y' & =\alpha_2x+\beta_2y+\gamma_2z, \\ z' & =\alpha_3x+\beta_3y+\gamma_3z, \end{aligned}\]
il viendra
\[F=A_1x'^2+A_2y'^2+A_3z'^2,\]
de telle sorte que, si l'on appelle \(T\) la substitution linéaire
\[\begin{vmatrix} \alpha_1 & \beta_1 & \gamma_1 \\ \alpha_2 & \beta_2 & \gamma_2 \\ \alpha_3 & \beta_3 & \gamma_3 \end{vmatrix},\]
on aura
\[FT^{-1}=A_1x^2+A_2y^2+A_3z^2.\]

La substitution
\[TST^{-1}\]
sera fractionnaire et n'altérera pas \(FT^{-1}\). Mais il y a plus, elle n'altérera pas \(z\)\Sic{14}, ni par conséquent
\[A_1x^2+A_2y^2\Sic{15}.\]

Nous sommes donc ramenés au cas précédent.

Il conviendrait peut-être, pour compléter cette théorie, de dire quelques mots des substitutions fractionnaires gauches qui n'altèrent pas une forme quadratique. Mais je ne crois pas devoir m'y arrêter pour le moment. Je me bornerai à observer que, si \(S\) est une substitution \NFolio{PO87}{431}fractionnaire gauche n'altérant pas \(F\), \(S^2\) sera une substitution fractionnaire droite n'altérant pas non plus \(F\).

\Head{\HeadMark{1-h187}{V. — Calcul des multiplicateurs}V. --- Calcul des multiplicateurs.}
Soit
\[S=\begin{vmatrix} a_1 & b_1 & c_1 \\ a_2 & b_2 & c_2 \\ a_3 & b_3 & c_3 \end{vmatrix}\]
une substitution linéaire de déterminant \(1\), et
\[T^{-1}ST=\begin{vmatrix} a_1' & b_1' & c_1' \\ a_2' & b_2' & c_2' \\ a_3' & b_3' & c_3' \end{vmatrix}\]
sa transformée par une substitution linéaire quelconque \(T\). On aura
\[a_1+b_2+c_3=a_1'+b_2'+c_3'.\]

En d'autres termes, la somme \(a_1+b_2+c_3\) sera un invariant. On pourra choisir la substitution \(T\), de telle façon que \(T^{-1}ST\) soit de la forme canonique
\[\begin{vmatrix} \lambda_1 & 0 & 0 \\ 0 & \lambda_2 & 0 \\ 0 & 0 & \lambda_3 \end{vmatrix}.\]

Alors \(\lambda_1\), \(\lambda_2\) et \(\lambda_3\) seront les multiplicateurs de la substitution \(\lambda\Sic{16}\); ces multiplicateurs seront les racines de l'équation en \(\lambda\),
\[\begin{vmatrix} a_1-\lambda & b_1 & c_1 \\ a_2 & b_2-\lambda & c_2 \\ a_3 & b_3 & c_3-\lambda \end{vmatrix}=0,\]
et l'on aura
\[\lambda_1+\lambda_2+\lambda_3=a_1+b_2+c_3.\]

\NFolio{PO87}{432}Si, en particulier, \(S\) n'altère pas une forme quadratique et est une substitution droite, l'un des multiplicateurs est égal à \(1\), et le produit des deux autres est aussi égal à \(1\).

Soit alors
\[\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right)\]
la substitution fuchsienne correspondant à \(S\); \(\alpha+\delta\) sera, pour cette substitution, un invariant comme \(a_1+b_2+c_3\) l'était pour \(S\), et l'on aura d'ailleurs
\[(\alpha+\delta)^2=a_1+b_2+c_3+1.\]

Il résulte de là que la connaissance de \(\alpha+\delta\) suffit pour déterminer les trois multiplicateurs, qui devront satisfaire à l'équation du troisième degré
\[\lambda^3-1-[(\alpha+\delta)^2-1](\lambda^2-\lambda)=0.\]

Si \(S\) est une substitution à coefficients entiers, la somme \(a_1+b_2+c_3\) devra être un entier, et par conséquent \(\alpha+\delta\) devra être la racine carrée d'un entier.

La somme \(\alpha+\delta\) s'appellera l'\emph{invariant de la substitution} \(S\) et s'écrira, pour abréger, \([S]\).

Nous allons traiter maintenant le problème suivant:

\emph{On se donne \([A]\), \([B]\) et l'invariant \([AB]\) de la combinaison \(AB\) des deux substitutions \(A\) et \(B\). On demande de calculer l'invariant d'une combinaison quelconque de ces deux substitutions}
\[A^mB^n,\quad A^mB^nA^p,\quad A^mB^nA^pB^q,\quad \ldots,\]
\emph{\(m\), \(n\), \(p\), \(q\) étant des entiers quelconques positifs ou négatifs.}

Tout d'abord, il est évident que deux substitutions inverses l'une de l'autre auront même invariant; on aura
\[[A]=[A^{-1}],\quad [B]=[B^{-1}],\quad \ldots.\]

De plus, une substitution aura même invariant que sa transformée \NFolio{PO87}{433}par une substitution quelconque; ainsi,
\[\begin{gathered}{} [A]=[B^{-1}AB], \\{} [A^mB^nA^pB^q]=[B^qA^mB^nA^p], \end{gathered}\]
et, en particulier,
\[[BA]=[AB]=[A^{-1}B^{-1}]=[B^{-1}A^{-1}].\]

Je vais maintenant chercher une relation entre
\[[A],\quad [B],\quad [AB]\text{ et }[AB^2].\]

Nous pouvons toujours, par une transformation convenable, mettre la substitution fuchsienne qui correspond à \(B\) sous la forme
\[\left[z, \frac{\lambda z}{\left(\frac{1}{\lambda}\right)}\right].\]

Soit ensuite
\[\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right)\]
la substitution fuchsienne correspondant à \(A\). Alors
\[\left(z, \frac{\alpha\lambda z+\beta\lambda}{\frac{\gamma}{\lambda}z+\frac{\delta}{\lambda}}\right)\text{ et }\left(z, \frac{\alpha\lambda^2z+\beta\lambda^2}{\frac{\gamma}{\lambda^2}z+\frac{\delta}{\lambda^2}}\right)\]
seront les substitutions fuchsiennes correspondant respectivement à \(AB\) et à \(AB^2\), de sorte qu'on aura
\[\begin{gathered} \left(\lambda+\frac{1}{\lambda}\right)=[B],\quad \alpha+\delta=[A], \\ \alpha\lambda+\frac{\delta}{\lambda}=[AB],\quad \alpha\lambda^2+\frac{\delta}{\lambda^2}=[AB^2]. \end{gathered}\]

On en tire aisément, par l'élimination de \(\alpha\), \(\delta\) et \(\lambda\),
\[[AB][B]=[A]+[AB^2].\]

\NFolio{PO87}{434}Si, dans la formule précédente, on change \(A\) en \(AB^n\), il vient
\[[AB^{n+2}]=[AB^{n+1}][B]-[AB^n].\]
C'est une formule de récurrence qui permet de calculer \([AB^n]\), où \(n\) est un entier quelconque positif ou négatif, quand on connaît \([A]\), \([B]\) et \([AB]\).

Aussi, connaissant \([A]\), \([B]\) et \([AB]\), nous pouvons en déduire \([AB^n]\), et par conséquent \([B^nA]\), puisque
\[[B^nA]=[AB^n].\]

Nous connaissons ainsi
\[[B^nA],\quad [B^n]\text{ et }[A],\]
ce qui permet de calculer \([B^nA^m]\), où \(m\) et \(n\) sont des entiers quelconques, par la formule de récurrence
\[[B^nA^{m+2}]=[B^nA^{m+1}][A]-[B^nA^m].\]
Nous avons d'ailleurs
\[[B^nA^m]=[A^mB^n]=[A^{m-p}B^nA^p]=[B^pA^mB^{n-p}],\]
ce qui permet de calculer
\[[A^mB^nA^p]\text{ et }[B^mA^nB^p],\]
où \(m\), \(n\), \(p\) sont des entiers quelconques.

Cherchons maintenant
\[[A^mB^nA^pB^q],\]
où les quatre exposants sont entiers. On voit d'abord que, par notre formule de récurrence, nous pourrons calculer cet invariant, quel que soit \(q\), pourvu que nous connaissions, outre \([B]\),
\[[A^mB^nA^p]\text{ et }[A^mB^nA^pB].\]

\NFolio{PO87}{435}La première de ces deux expressions est connue d'après ce qui précède; il reste donc à calculer
\[[A^mB^nA^pB]=[BA^mB^nA^p].\]

On verrait de même que le calcul de
\[[BA^mB^nA^p]\]
se ramène à celui de
\[[BA^mB^nA]=[ABA^mB^n],\]
qui se ramène lui-même à celui de
\[[ABA^mB]=[BABA^m]\]
ou enfin à celui de
\[[BABA].\]
Or, ce dernier invariant est connu, puisque c'est celui de \((BA)^2\) et que nous connaissons celui de \(BA\).

Ce qui précède suffit pour faire comprendre comment on calculerait l'invariant d'une combinaison quelconque des deux substitutions \(A\) et \(B\).

Imaginons maintenant que \(A\) et \(B\) sont des substitutions à coefficients entiers et de déterminant \(1\). Il en sera de même de toutes leurs combinaisons. Alors, dans la formule
\[[AB^2]+[A]=[AB][B],\]
les deux termes du premier membre, ainsi que le terme unique du second membre, devront être la racine carrée d'un entier.

Mais il est aisé de voir que, si l'on a
\[\sqrt{\mu_1}+\sqrt{\mu_2}=\sqrt{\mu_3}\]
(les \(\mu\) étant des entiers), les trois expressions
\[\sqrt{\mu_2\mu_3},\quad \sqrt{\mu_3\mu_1},\quad \sqrt{\mu_1\mu_2}\]
devront être des entiers.

\NFolio{PO87}{436}Il suit de là que les produits
\[[A][AB^2],\quad [A][AB][B],\quad [AB^2][AB][B]\]
sont entiers.

Il est aisé d'en déduire que si \([A]\) est égal à un nombre commensurable multiplié par \(\sqrt{\alpha}\), et \([B]\) égal à un nombre commensurable multiplié par \(\sqrt{\beta}\), \([AB]\) devra être égal à un nombre commensurable multiplié par \(\sqrt{\alpha\beta}\), et \([AB^2]\) à un nombre commensurable multiplié par \(\sqrt{\alpha}\) ou, ce qui revient au même, à un nombre commensurable multiplié par \(\sqrt{\alpha\beta^2}\).

Plus généralement, on aura
\[[A^mB^nA^pB^q]=\mu_1\sqrt{\alpha^{m+p}\beta^{n+q}}=\mu_2\sqrt{\alpha^h\beta^k},\]
\(\mu_1\) et \(\mu_2\) étant commensurables, et \(h\) et \(k\) étant égaux soit à \(0\), soit à \(1\), suivant la parité des deux nombres \(m+p\) et \(n+q\), et de telle sorte que
\[h\equiv m+p,\quad k\equiv n+q\quad \ModB{\mon{2}}.\]

Cela peut s'énoncer encore d'une autre manière.

Considérons le groupe dérivé des deux substitutions linéaires \(A\) et \(B\). Pour que toutes les substitutions de ce groupe aient leurs invariants égaux à la racine carrée d'un entier, il faut et il suffit que
\[[A]^2,\quad [B]^2\text{ et }[A][B][AB]\]
soient des entiers.

Nous allons maintenant envisager un groupe dérivé de trois substitutions linéaires \(A\), \(B\) et \(C\). Je dis que l'on peut, à l'aide de la relation de récurrence démontrée plus haut, calculer les invariants de toutes les substitutions de ce groupe, à l'aide de sept invariants
\[[A],\quad [B],\quad [C],\quad [AB],\quad [BC],\quad [CA],\quad [ABC].\]

Pour le démontrer, je rappelle d'abord que cette relation de récurrence permet (\(M\), \(N\), \(P\) étant des substitutions quelconques) de calculer
\[[MN^p]\] \NFolio{PO87}{437}(\(p\) entier positif ou négatif), quand on connaît
\[[M],\quad [N]\text{ et }[MN],\]
ou plus généralement de calculer
\[[MN^pP]\]
quand on connaît
\[[MP],\quad [N]\text{ et }[MNP].\]

Elle permet ainsi, connaissant \([A]\), \([B]\) et \([AB]\), de calculer les invariants de toutes les combinaisons de \(A\) et de \(B\), ou, à l'aide de nos sept invariants, de calculer ceux de toutes les combinaisons \(A\), \(B\) et \(C\), où l'une de ces trois substitutions n'entre pas.

Je dis qu'on pourra trouver de même
\[[A^mB^nC^p].\]

En effet, le calcul de cet invariant se ramène à celui de \([A^mB^n]\), qui est connu et à celui de \([A^mB^nC]\). Ce dernier se ramène à \([A^mC]\), qui est connu, et à \([A^mBC]\). Ce dernier, à son tour, se ramène à \([BC]\) et à \([ABC]\), qui sont tous deux supposés connus.

Considérons maintenant une combinaison quelconque
\[[A^mB^nC^pB^qA^rC^sB^tC^u].\]

On ramènera, par le même procédé, le calcul de cet invariant à celui de
\[[ABCBACBC],\]
où les lettres sont restées les mêmes et dans le même ordre, mais où tous les exposants sont réduits à l'unité.

Je dis maintenant qu'on peut ramener le calcul de cet invariant à celui de
\[[ABC(AB)CBC],\]
où deux des lettres sont permutées.

\NFolio{PO87}{438}En effet, notre formule de récurrence permet de réduire le calcul de
\[[ABC(BA)CBC]\]
à celui de
\[[ABC.CBC]\]
(où le nombre des lettres est moindre, et que, par conséquent, on peut supposer préalablement calculé) et à celui de
\[[ABC(BA)^{-1}CBC]=[ABCA^{-1}B^{-1}CBC];\]
en réduisant les exposants à l'unité, ce dernier devient
\[[ABCABCBC].\]

Il est clair qu'en appliquant d'une façon convenable le double procédé qui permet de permuter deux lettres quelconques et de réduire les exposants à l'unité, on arrivera à réduire de plus en plus le nombre des lettres de telle façon qu'on sera ramené finalement à l'invariant connu \([ABC]\).

On connaîtra donc ainsi l'invariant d'une substitution quelconque du groupe.

On peut en conclure ce qui suit:

Pour que toutes les substitutions du groupe aient pour invariant la racine carrée d'un entier (ce qui arrive nécessairement quand les substitutions \(A\), \(B\), \(C\) ont leurs coefficients entiers), il faut et il suffit que
\[[A]^2\quad [B]^2,\quad [C]^2,\quad [A][B][AB],\quad [B][C][BC],\quad [C][A][CA]\]
et
\[[A][B][C][ABC]\]
soient des entiers.

Mais nos sept invariants eux-mêmes ne sont pas indépendants les uns des autres. Il y a entre eux une relation algébrique.

Cette relation se présente sous une forme plus symétrique, quand on considère, au lieu de nos sept invariants, les sept invariants suivants (ce \NFolio{PO87}{439}qui revient d'ailleurs au même)
\[\begin{gathered}{} [A]=\alpha,\quad [B]=\beta,\quad [C]=\beta',\quad [C^{-1}B^{-1}]=\beta'', \\{} [BA]=\gamma,\quad [CA]=\gamma',\quad [C^{-1}B^{-1}A]=\gamma''. \end{gathered}\]

J'ai représenté, pour abréger, les sept invariants par les lettres \(\alpha\), \(\beta\), \(\gamma\).

La relation s'écrit alors
\[\begin{aligned} & \alpha^2+\beta^2+\gamma^2+\beta'^2+\gamma'^2+\beta''^2+\gamma''^2-4 \\ & =\alpha\beta\gamma+\alpha\beta'\gamma'+\alpha\beta''\gamma''+\beta\gamma'\gamma''+\beta'\gamma\gamma''+\beta''\gamma\gamma' \\ & -\alpha\beta\beta'\gamma''-\alpha\beta\beta''\gamma''\Sic{17}-\alpha\beta'\beta''\gamma+\alpha^2\beta\beta'\beta''-\beta\beta'\beta''. \end{aligned}\]

On arrive à un résultat analogue dans le cas d'un groupe dérivé de quatre substitutions ou d'un plus grand nombre.

\emph{Soit un groupe dérivé de \(n\) substitutions}
\[A_1,\quad A_2,\quad \ldots,\quad A_n.\]

\emph{Pour que toutes les substitutions du groupe aient pour invariant la racine carrée d'un entier, il faut et il suffit que}
\[[A_1]^2,\quad [A_2]^2,\quad \ldots,\quad [A_n]^2,\]
\emph{ainsi que toutes les combinaisons}
\[[A_1^{\varepsilon_1}A_2^{\varepsilon_2}A_3^{\varepsilon_3}\ldots A_n^{\varepsilon_n}][A_1]^{\varepsilon_1}[A_2]^{\varepsilon_2}\ldots[A_n]^{\varepsilon_n}\]
\emph{(où les exposants \(\varepsilon\) sont égaux soit à \(0\), soit à \(1\)), soient des entiers.}

\Head{\HeadMark{1-h238}{VI. — Réduction des substitutions}VI. --- Réduction des substitutions.}
Voici la question que je me propose de traiter dans ce paragraphe.

Soit \(S\) une substitution à coefficients entiers et de déterminant \(1\); soit \(T\) une autre substitution à coefficients entiers et de déterminant \(1\); \NFolio{PO87}{440}je dirai que la substitution \(S\) et sa transformée
\[T^{-1}ST\]
sont homologues et appartiennent à la même classe.

Cela posé, parmi toutes les substitutions d'une même classe, il y en a une qui est plus simple que toutes les autres, et que j'appellerai \emph{substitution réduite}.

On peut se proposer, étant donnée une substitution \(S\), de trouver la substitution réduite qui appartient à la même classe, ou, en d'autres termes, de \emph{réduire} la substitution \(S\).

On voit d'abord tout de suite que deux substitutions homologues ont mêmes multiplicateurs. Je supposerai, comme je l'ai fait jusqu'ici, qu'un des multiplicateurs est égal à \(1\), ainsi que le produit des deux autres.

Il résulte de là qu'il existera une forme linéaire
\[\lambda_1x+\lambda_2y+\lambda_3z,\]
à coefficients entiers et premiers entre eux, qui sera inaltérée par la substitution.

On peut alors former une substitution linéaire
\[T=\begin{vmatrix} \lambda_1 & \lambda_2 & \lambda_3 \\ \mu_1 & \mu_2 & \mu_3 \\ \nu_1 & \nu_2 & \nu_3 \end{vmatrix}\]
à coefficients entiers et de déterminant \(1\).

La substitution \(T^{-1}ST\), transformée de \(S\) par \(T\)\Sic{18}, sera alors de la forme
\[S'=\begin{vmatrix} 1 & 0 & 0 \\ b_1 & b_2 & b_3 \\ c_1 & c_2 & c_3 \end{vmatrix},\]
ce qui constitue une première réduction.

Supposons d'abord que \(b_1\) et \(c_1\) soient nuls, et que la substitution \(S\) \NFolio{PO87}{441}s'écrive
\[S=\begin{vmatrix} 1 & 0 & 0 \\ 0 & a & b \\ 0 & c & d \end{vmatrix}\]
avec la condition
\[ad-bc=1.\]

Si l'on transforme alors \(S\) par une substitution \(T\) de la forme
\[T=\begin{vmatrix} 1 & 0 & 0 \\ 0 & \lambda & \mu \\ 0 & \lambda' & \mu' \end{vmatrix}\]
à coefficients entiers et de déterminant \(1\), la substitution \(S\) conservera la même forme après cette transformation.

Envisageons la forme quadratique binaire
\[\psi=c\xi^2+(d-a)\xi\eta-b\eta^2,\]
qui n'est pas altérée par la substitution linéaire
\[\begin{vmatrix} a & b \\ c & d \end{vmatrix}.\]

Que deviendra cette forme lorsque l'on remplacera \(S\) par sa transformée
\[T^{-1}ST?\]

Tout se passera comme si l'on avait appliqué à cette forme la substitution
\[\begin{vmatrix} \lambda & \mu \\ \lambda' & \mu' \end{vmatrix}.\]

D'où cette conclusion:

Pour que deux substitutions
\[S=\begin{vmatrix} 1 & 0 & 0 \\ 0 & a & b \\ 0 & c & d \end{vmatrix},\quad S'=\begin{vmatrix} 1 & 0 & 0 \\ 0 & a' & b' \\ 0 & c' & d' \end{vmatrix}\] \NFolio{PO87}{442}appartiennent à la même classe, il faut et il suffit que les deux formes
\[c\xi^2+(d-a)\xi\eta-b\eta^2\]
et
\[c'\xi^2+(d'-a')\xi\eta-b'\eta^2\]
soient équivalentes.

Nous sommes donc conduits à dire par définition que la substitution \(S\) est réduite quand la forme \(\psi\) l'est elle-même.

La somme des multiplicateurs de \(S\) est
\[a+d+1,\]
et son invariant
\[\sqrt{a+d+2}.\]

La substitution est elliptique si
\[(a+d)^2<4,\quad \text{d'où}\quad (a+d)=0,\quad (a+d)=\pm 1,\]
parabolique si
\[(a+d)^2=4,\quad \text{d'où}\quad a+d=\pm 2,\]
hyperbolique si
\[(a+d)^2>4.\]

La forme \(2\psi\) a pour discriminant
\[(d-a)^2+4bc=(a+d)^2-4.\]

Il résulte de là que le discriminant de \(\psi\) est fonction de l'invariant de \(S\), et par conséquent que \emph{les substitutions \(S\) d'invariant donné se répartissent en un nombre fini de classes.}

La substitution \(S\) sera elliptique si \(\psi\) est définie. Les conditions de réduction pourront alors s'écrire
\[|d-a|<|b|<|c|;\]
\(b\) et \(c\) seront d'ailleurs toujours de signe contraire.

\NFolio{PO87}{443}La substitution \(S\) sera hyperbolique si \(\psi\) est indéfinie. Il arrive alors que chaque classe de substitutions contiendra plusieurs réduites, comme cela arrive pour les formes indéfinies.

Nous prendrons alors pour unique condition de réduction que \(b\) et \(c\) soient de même signe.

Enfin la substitution \(S\) sera parabolique si \(\psi\) se réduit à un carré parfait. Nous dirons alors que \(\psi\) est réduite si elle s'écrit \(\psi=c\xi^2\), de telle sorte que les conditions de réduction de \(S\) s'expriment comme il suit:
\[b=0,\quad \text{d'où}\quad a=d=\pm 1.\]

Énumérons maintenant les substitutions elliptiques réduites.

Pour \(a+d=0\), le discriminant de \(2\psi\) est égal à \(-4\), et celui de \(\psi\) à \(-1\). Si \(\psi\) est une réduite, on a donc
\[\psi=\xi^2+\eta^2.\]

La substitution réduite \(S\) s'écrit alors
\[S_1=\begin{vmatrix} 1 & 0 & 0 \\ 0 & 0 & -1 \\ 0 & 1 & 0 \end{vmatrix}.\]

Pour \(a+d=1\), le discriminant de \(2\psi\) est égal à \(-3\), et cette forme \(2\psi\) est improprement primitive. On a alors, si \(2\psi\) est réduite,
\[\psi=\xi^2+\xi\eta+\eta^2,\]
de sorte que l'on trouve pour \(S\)
\[S_2=\begin{vmatrix} 1 & 0 & 0 \\ 0 & 0 & -1 \\ 0 & 1 & 1 \end{vmatrix}.\]

Pour \(a+d=-1\), on trouve encore
\[\psi=\xi^2+\xi\eta+\eta^2,\] \NFolio{PO87}{444}ce qui donne
\[S_3=\begin{vmatrix} 1 & 0 & 0 \\ 0 & -1 & -1 \\ 0 & 1 & 0 \end{vmatrix}.\]

Nous classerons encore parmi les substitutions elliptiques la substitution suivante
\[S_4=\begin{vmatrix} 1 & 0 & 0 \\ 0 & -1 & 0 \\ 0 & 0 & -1 \end{vmatrix},\]
pour laquelle la forme \(\psi\), étant identiquement nulle, ne peut être regardée ni comme définie, ni comme indéfinie.

Il y aura donc en tout quatre classes de substitutions elliptiques.

Nous remarquerons que la substitution \(S_3\) n'est autre chose que le carré de la substitution \(S_2\).

Quant aux substitutions paraboliques réduites, elles s'écriront, soit
\[S_5=\begin{vmatrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & c & 1 \end{vmatrix},\]
soit
\[S_6=\begin{vmatrix} 1 & 0 & 0 \\ 0 & -1 & 0 \\ 0 & c & -1 \end{vmatrix},\]
où \(c\) est un entier quelconque.

Ne supposons plus maintenant que \(b_1\) et \(c_1\) sont nuls et écrivons notre substitution \(S\) sous la forme suivante
\[\begin{vmatrix} 1 & 0 & 0 \\ b_1 & a & b \\ c_1 & c & d \end{vmatrix},\] \NFolio{PO87}{445}avec la condition
\[ad-bc=1.\]

On peut supposer que la réduction a été faite comme si \(b_1\) et \(c_1\) étaient nuls et par conséquent que l'on a
\[\EqKey{or-eq-273-1}|d-a|<|b|<|c| \tag{1}\]
ou
\[\EqKey{or-eq-273-2}d=a=-1,\quad b=c=0 \tag{2}\]
si la substitution est elliptique;
\[\EqKey{or-eq-273-3}bc>0 \tag{3}\]
si elle est hyperbolique, et
\[\EqKey{or-eq-273-4}b=0 \tag{4}\]
si elle est parabolique.

Il s'agit maintenant de réduire autant que possible les coefficients \(b_1\) et \(c_1\).

Pour cela, écrivons les équations qui définissent la substitution \(S\) de la façon suivante:
\[\begin{aligned} x'&=x, \\ y'&=b_1x+ay+bz, \\ z'&=c_1x+cy+dz. \end{aligned}\]

Posons ensuite
\[y=y_1+\alpha x,\quad z=z_1+\beta x;\]
d'où
\[y'=y_1'+\alpha x',\quad z\Sic{19}=z_1'+\beta x'.\]

Les deux dernières équations s'écriront alors
\[\begin{aligned} y_1'&=x[b_1+(a-1)\alpha+b\beta]+ay_1+bz_1, \\ z_1'&=x[c_1+c\alpha+(d-1)\beta]+cy_1+dz_1. \end{aligned}\]

\NFolio{PO87}{446}En d'autres termes, les coefficients de la substitution \(S\) n'ont pas changé par cette transformation, sauf que \(b_1\) et \(c_1\) sont devenus
\[\begin{gathered} b_1+(a-1)\alpha+b\beta, \\ c_1+c\alpha+(d-1)\beta. \end{gathered}\]

Le problème consiste à déterminer les entiers \(\alpha\) et \(\beta\) pour diminuer autant que possible \(b_1\) et \(c_1\). Je dirai que deux systèmes de nombres \((b_1, c_1)\) et \((b_1', c_1')\) appartiennent à une même classe si l'on peut trouver deux entiers \(\alpha\) et \(\beta\), tels que
\[\begin{aligned} b_1'&=b_1+(a-1)\alpha+b\beta, \\ c_1'&=c_1+c\alpha+(d-1)\beta. \end{aligned}\]

Le nombre des classes entre lesquelles se répartissent les systèmes \((b_1, c_1)\) est alors égal à
\[\begin{vmatrix} (a-1) & b \\ c & (d-1) \end{vmatrix}=|2-a-d|.\]

Parmi les systèmes \((b_1, c_1)\) appartenant à une même classe, il y en aura un que l'on regardera comme plus simple que les autres et que l'on appellera système réduit; le nombre des systèmes réduits est fini.

Alors, pour qu'une substitution
\[\begin{vmatrix} 1 & 0 & 0 \\ b_1 & a & b \\ c_1 & c & d \end{vmatrix}\]
soit réduite, il faudra non seulement que les quatre entiers \(a\), \(b\), \(c\), \(d\) satisfassent aux conditions \Go{or-eq-273-1}{(1)}, \Go{or-eq-273-2}{(2)}, \Go{or-eq-273-3}{(3)} ou \Go{or-eq-273-4}{(4)} énoncées plus haut, mais encore que le système \((b_1, c_1)\) soit réduit.

Nous avons vu plus haut que, si \(b_1\) et \(c_1\) sont nuls, les substitutions \(S\) d'invariant donné se répartissent en un nombre fini de classes. D'après ce qui précède, cela est encore vrai si \(b_1\) et \(c_1\) ne sont pas nuls.

\NFolio{PO87}{447}Revenons au cas des substitutions elliptiques et cherchons à déterminer les systèmes réduits \((b_1, c_1)\). Il y a quatre cas à considérer, puisque les substitutions elliptiques, quand \(b_1=c_1=0\), se répartissent en quatre classes.

\emph{Premier cas:}
\[a=d=0,\quad b=-1,\quad c=1;\]
\(2-a-d=2\); il y a deux systèmes réduits
\[b_1=c_1=0,\quad b_1=1,\quad c_1=0.\]

\emph{Deuxième cas:}
\[a=0,\quad c=d=1,\quad b=-1;\]
\(2-a-d=1\); il n'y a qu'un système réduit
\[b_1=c_1=0.\]

\emph{Troisième cas:}
\[a=b=-1,\quad c=1,\quad d=0;\]
\(2-a-d=3\); il y a trois systèmes réduits
\[b_1=0,\quad c_1=0,\quad b_1=1,\quad c_1=0,\quad b_1=2,\quad c_1=0.\]

\emph{Quatrième cas:}
\[a=d=-1,\quad b=c=0;\]
\(2-a-d=4\); il y a quatre systèmes réduits
\[b_1=0 \text{ ou } 1,\quad c_1=0 \text{ ou } 1.\]

Mais, si nous observons qu'en appliquant à \(y\) et \(z\) une transformation linéaire, on fait subir cette même transformation à \(b_1\) et \(c_1\) sans changer d'ailleurs les autres coefficients de \(S\); nous verrons que ces quatre systèmes peuvent être réduits à deux.

\NFolio{PO87}{448}Il y a donc huit substitutions elliptiques réduites que je vais énumérer.
\[\begin{aligned} S_1&=\begin{vmatrix} 1 & 0 & 0 \\ 0 & 0 & -1 \\ 0 & 1 & 0 \end{vmatrix}, & S_1'&=\begin{vmatrix} 1 & 0 & 0 \\ 1 & 0 & -1 \\ 0 & 1 & 0 \end{vmatrix}, \\ S_2&=\begin{vmatrix} 1 & 0 & 0 \\ 0 & 0 & -1 \\ 0 & 1 & 1 \end{vmatrix}, & S_3&=\begin{vmatrix} 1 & 0 & 0 \\ 0 & -1 & -1 \\ 0 & 1 & 0 \end{vmatrix}, \\ S_3'&=\begin{vmatrix} 1 & 0 & 0 \\ 1 & -1 & -1 \\ 0 & 1 & 0 \end{vmatrix}, & S_3''&=\begin{vmatrix} 1 & 0 & 0 \\ 2 & -1 & -1 \\ 0 & 1 & -0\Sic{20} \end{vmatrix}, \\ S_4&=\begin{vmatrix} 1 & 0 & 0 \\ 0 & -1 & 0 \\ 0 & 0 & -1 \end{vmatrix}, & S_4'&=\begin{vmatrix} 1 & 0 & 0 \\ 1 & -1 & 0 \\ 1 & 0 & -1 \end{vmatrix}. \end{aligned}\]

On peut faire une classification analogue pour les substitutions paraboliques, mais le nombre des classes est infini; on doit envisager d'abord le cas où les trois multiplicateurs sont égaux à 1; on trouve alors que la substitution doit être de la forme
\[S_5'=\begin{vmatrix} 1 & 0 & 0 \\ a & 1 & 0 \\ b & c & 1 \end{vmatrix}.\]

Les transformations qu'on peut faire ne peuvent changer la valeur de \(a\) et de \(c\). La seule réduction possible, c'est d'amener \(b\) à être plus petit que le plus grand commun diviseur de \(a\) et de \(c\) (et par conséquent à être nul, si \(a\) et \(c\) sont premiers entre eux); on peut également supposer que \(c\) n'est pas nul.

On considérera ensuite le cas où deux des multiplicateurs sont égaux à \(-1\); on a alors
\[a=d=1\Sic{21},\quad 2-a-d=4.\]

\NFolio{PO87}{449}On a donc quatre systèmes réduits \((b_1, c_1)\) et quatre substitutions réduites
\[\begin{aligned} S_6&=\begin{vmatrix} 1 & 0 & 0 \\ 0 & -1 & 0 \\ 0 & c & -1 \end{vmatrix}, & S_6'&=\begin{vmatrix} 1 & 0 & 0 \\ 0 & -1 & 0 \\ 1 & c & -1 \end{vmatrix}, \\ S_6''&=\begin{vmatrix} 1 & 0 & 0 \\ 1 & -1 & 0 \\ 0 & c & -1 \end{vmatrix}, & S_6'''&=\begin{vmatrix} 1 & 0 & 0 \\ 1 & -1 & 0 \\ 1 & c & -1 \end{vmatrix}. \end{aligned}\]

\Head{\HeadMark{1-h295}{VII. — Substitutions elliptiques}VII. --- Substitutions elliptiques.}
Nous allons chercher dans ce paragraphe quelle est la condition pour qu'une forme quadratique admette une substitution semblable elliptique, et d'abord quelles sont les formes qui ne sont pas altérées par les huit substitutions réduites \(S_1\), \(S_1'\), \(S_2\), \(S_3\), \(S_3'\), \(S_3''\), \(S_4\) et \(S_4'\) définies dans le paragraphe précédent.

On a entre ces diverses substitutions les relations suivantes
\[\begin{aligned} &S_1^2=S_4, & &S_1'^2=S_4', & &S_4^2=1, & &S_4'^2=1, & &S_2^2=S_3, \\ &S_2^3=S_4, & &S_3^3=1, & &S_3'^3=1, & &S_3''^3=1 & &S_2^6=1. \end{aligned}\]

Cela posé, nous résoudrons successivement les problèmes suivants:

1° \emph{Formes inaltérées par \(S_4\).} --- Ce sont les formes
\[Ax^2+A'y^2+2Byz+A''z^2;\]

2° \emph{Formes inaltérées par \(S_4'\).} --- Ce sont les formes
\[Ax^2+A'y^2+2Byz+A''z^2-(A'+B)xy-(A''+B)xz.\]
où l'on doit avoir
\[A'\equiv A''\equiv B\quad \ModB{\mon{2}}.\]

3° \emph{Formes inaltérées par \(S_1\) et par conséquent par \(S_4\).} --- Ce sont les formes
\[Ax^2+A'(y^2+z^2).\]

\NFolio{PO87}{450}4° \emph{Formes inaltérées par \(S_1'\) et par conséquent par \(S_4'\).} --- Ce sont les formes
\[Ax\Sic{22}+A'(y^2+z^2-xy-xz),\]
où \(A'\) doit être pair.

5° \emph{Formes inaltérées par \(S_2\) et par conséquent par \(S_3\) et par \(S_4\).} --- Ce sont les formes
\[Ax^2+A'(y^2+yz+z^2),\]
où \(A'\) doit être pair.

Il n'y a d'ailleurs pas d'autre forme inaltérée par \(S_3\).

6° \emph{Formes inaltérées par \(S_3'\).} --- Ce sont les formes
\[Ax^2+A'(y^2+yz+z^2-xy-xz),\]
où \(A'\) est pair.

7° \emph{Formes inaltérées par \(S_3''\).} --- Ce sont les formes
\[Ax^2+A'(y^2+yz+z^2-2xy-2xz),\]
où \(A'\) est pair.

Nous allons chercher maintenant si une forme quadratique donnée admet une substitution elliptique; pour cela, il faut évidemment et il suffit qu'elle soit équivalente à l'une des sept formes que je viens d'énumérer.

Je dis d'abord qu'on pourra reconnaître s'il en est ainsi par un nombre limité d'essais.

En effet, prenons d'abord la première forme
\[Ax^2+A'y^2+2Byz+A''z^2.\]

Elle a pour déterminant
\[A(A'A''-B^2).\]

On décomposera donc le discriminant \(\Delta\) de la forme donnée en deux facteurs
\[\Delta=AD,\]
ce qui ne peut se faire que d'un nombre limité de manières. On construira \NFolio{PO87}{451}ensuite une forme binaire \emph{réduite}
\[A'y^2+2Byz+A''z^2\]
de déterminant \(D\), ce qui ne peut se faire encore que d'un nombre limité de manières. On n'a plus ensuite qu'à examiner si la forme
\[Ax^2+A'y^2+2Byz+A''z^2,\]
ainsi construite, est équivalente à la forme donnée.

La même méthode s'applique sans changement aux troisième et cinquième formes
\[Ax^2+A'(y^2+z^2) \text{ et } Ax^2+A'(y^2+yz+z^2).\]

Mais le nombre des essais est encore plus limité; le déterminant de la troisième forme est égal à \(AA'^2\) et celui de la troisième\Sic{23} à \(3AB^2\) (en posant \(A'=2B\)), de sorte qu'une forme ne peut admettre une substitution semblable équivalente à \(S_2\) que si son discriminant est divisible par 3.

En ce qui concerne la seconde forme
\[Ax^2+A'y^2+2Byz+A''z^2-(A'+B)xy-(A''+B)xz,\]
que l'on peut écrire
\[\EqKey{or-eq-314-1}Ax^2-(2B''+B)y^2+2Byz-(2B'+B)z^2+2B''xy+2B'xz, \tag{1}\]
le nombre des essais est encore limité. En effet, son déterminant s'écrit
\[(2A+B'+B'')(2B'B''+BB'+BB'').\]
On décomposera donc le déterminant \(\Delta\) en deux facteurs
\[\Delta=CD.\]
Alors \(2D\) désigne le déterminant de la forme binaire
\[-(2B''+B)y^2+2Byz-(2B'+B)z^2.\] \NFolio{PO87}{452}Ces formes binaires, qu'on peut être conduit à essayer, se répartissent donc en un nombre fini de classes.

Si nous faisons subir à la forme \Go{or-eq-314-1}{(1)} une transformation linéaire de déterminant 2, en posant
\[y=y_1+x_1,\quad z=z_1+x_1,\quad x=2x_1,\]
elle deviendra
\[\EqKey{or-eq-315-2}(4A+2B'+2B'')x_1^2-(2B''+B)y_1^2+2B+y_1z_1\Sic{24}-(2B'+B)z_1^2. \tag{2}\]
On peut, de plus, supposer que la forme binaire
\[(2B''+B)y^2-2Byz+(2B'+B)z^2 \tag{3}\]
a été réduite autant que possible par une substitution ne portant que sur \(y\) et \(z\).

Si \(B\) est pair, on peut appliquer à cette forme binaire une substitution linéaire quelconque sans faire cesser la particularité qui la caractérise, à savoir que les coefficients de \(y^2\), de \(z^2\) et de \(2yz\) sont de même parité.

Nous pouvons donc toujours supposer que cette forme est réduite au sens ordinaire du mot, c'est-à-dire, si nous la supposons définie, que l'on a
\[|2B|<|2B''+B|<|2B'+B|.\]
On ne pourra donc former qu'un nombre fini de formes \Go{or-eq-315-2}{(2)} et, par conséquent, qu'un nombre fini de formes \Go{or-eq-314-1}{(1)} satisfaisant à la fois aux conditions
\[\begin{gathered} \Delta=(2A+B'+B'')(2B'B''+BB'+BB''), \\ B\equiv 0\quad \ModB{\mon{2}},\quad |2B|<|2B''+B|<|2B'+B|. \end{gathered}\]

On n'aura donc qu'un nombre limité d'essais à faire pour reconnaître si l'une de ces formes est équivalente à la forme donnée.

Supposons maintenant que \(B\) soit impair. On ne peut pas appliquer à notre forme binaire
\[\EqKey{or-eq-319-3}(2B''+B)y^2-2Byz+(2B'+B)z^2 \tag{3}\] \NFolio{PO87}{453}une substitution linéaire quelconque sans que les trois coefficients de \(y^2\), de \(2yz\) et de \(z^2\) cessent d'être tous trois impairs. Pour qu'une substitution
\[\begin{vmatrix} \alpha & \beta \\ \gamma & \delta \end{vmatrix}\]
ne fasse pas cesser cette particularité, il faut que l'on ait
\[\begin{vmatrix} \alpha & \beta \\ \gamma & \delta \end{vmatrix}\equiv\begin{vmatrix} 1 & 0 \\ 0 & 1 \end{vmatrix} \text{ ou } \equiv\begin{vmatrix} 0 & 1 \\ 1 & 0 \end{vmatrix}\quad \ModB{\mon{2}}.\]

Les substitutions qui satisfont à l'une de ces deux conditions forment un groupe \(G\) qui est un sous-groupe à congruences du groupe arithmétique.

Nous n'avons donc plus ici le droit de supposer que la forme \Go{or-eq-319-3}{(3)} est réduite au sens ordinaire du mot, c'est-à-dire par rapport au groupe arithmétique, mais seulement qu'elle est réduite par rapport au groupe \(G\).

Il est aisé de voir que les conditions de réduction s'écrivent alors
\[|B|<|2B''+B|<|2B'+B|.\]

On ne pourra évidemment trouver qu'un nombre limité de formes \Go{or-eq-315-2}{(2)} ou \Go{or-eq-314-1}{(1)} satisfaisant simultanément aux conditions
\[\begin{gathered} \Delta=(2A+B'+B'')(2B'B''+BB'+BB''), \\ B\equiv 1\quad \ModB{\mon{2}},\quad |B|<|2B''+B|<|2B'+B|. \end{gathered}\]

On n'aura donc encore qu'un nombre limité d'essais à faire pour reconnaître si l'une de ces formes est équivalente à la forme donnée.

Ce que je viens de dire s'applique sans changement à la forme
\[Ax^2+A'(y^2+z^2-xy-xz)\]
reproductible par \(S_1'\).

Il nous reste à examiner comment on pourra reconnaître si une forme donnée est susceptible d'être reproduite par une substitution homologue \NFolio{PO87}{454}à \(S_3'\) ou à \(S_3''\), c'est-à-dire si elle est équivalente à l'une des formes
\[\EqKey{or-eq-326-4}Ax^2+2B(y^2+yz+z^2-\beta xy-\beta xz), \tag{4}\]
où \(\beta=1\) ou 2.

J'appellerai d'abord l'attention sur l'effet que produit sur cette forme la substitution suivante de déterminant 3
\[x=3x_1,\quad y=y_1+\beta x_1,\quad z=z_1+\beta x_1.\]

La forme devient
\[(9A-6B\beta^2)x_1^2+2B(y_1^2+y_1z_1+z_1^2).\]

Le déterminant de la forme \Go{or-eq-326-4}{(4)} est, d'ailleurs, égal à
\[3AB^2-2B^3\beta^2,\]
c'est-à-dire à
\[3AB^2-2B^3 \text{ ou } 3AB^2-8B^3,\]
selon que \(\beta\) est égal à 1 ou à 2.

Il est clair qu'on ne peut trouver que d'un nombre fini de manières deux nombres entiers \(A\) et \(B\) satisfaisant à l'une des deux conditions
\[3AB^2-2B^3=\Delta \text{ ou } 3AB^2-8B^3=\Delta.\]

On n'aura donc qu'un nombre limité d'essais à faire pour reconnaître si une forme donnée de déterminant \(\Delta\) est équivalente à l'une des formes \Go{or-eq-326-4}{(4)}.

Ainsi, dans tous les cas possibles, le nombre des essais à faire est limité, et il peut être diminué encore par la considération des ordres et des genres.

Il est clair, d'après ce qui précède et sans qu'il soit nécessaire d'insister, que toutes les formes n'admettront pas de substitution semblable elliptique.

Mais, en revanche, on voit tout de suite qu'une forme quadratique \NFolio{PO87}{455}quelconque \(F\) est toujours commensurable avec une forme qui admet une substitution semblable elliptique. Et, en effet, quelle que soit la forme \(F\), on peut toujours trouver une substitution à coefficients commensurables \(T'\), telle que
\[FT'=Ax^2+By^2+Cz^2.\]
Cette forme \(FT'\), commensurable avec \(F\), admet la substitution elliptique \(S_4\).

Cherchons maintenant quelles sont les formes qui admettent une des substitutions paraboliques \(S_5'\), \(S_6\), \(S_6'\) \(S_6''\) et \(S_6'''\).

En premier lieu, les seules formes qui sont reproduites par une des quatre substitutions \(S_6\), \(S_6'\), \(S_6''\) et \(S_6'''\) ont leur discriminant nul. Nous devons donc les laisser de côté et ne nous occuper que des formes reproduites par
\[S_5'=\begin{vmatrix} 1 & 0 & 0 \\ a & 1 & 0 \\ b & c & 1 \end{vmatrix}.\]
Ces formes s'écriront
\[\EqKey{or-eq-336-5}Ax^2+A'y^2+2B'xz+2B''xy \tag{5}\]
avec les conditions
\[A\Sic{25}a^2+2B'b+2B''a=A'a+B'c=0.\]

Pour qu'une forme quadratique admette une substitution parabolique, il faut et il suffit qu'elle soit équivalente à la forme \Go{or-eq-336-5}{(5)} ou, en d'autres termes, qu'elle soit susceptible de représenter 0, conformément aux conditions du § CCXCIX des \emph{Disquisitiones arithmeticæ}.

Cela est conforme à un résultat déjà obtenu par M. Selling.

\Head{\HeadMark{1-h339}{VIII. — Résumé}VIII. --- Résumé.}
Nous pouvons maintenant résumer ainsi les résultats encore très incomplets que nous avons obtenus.

\NFolio{PO87}{456}Au groupe des substitutions à coefficients entiers qui n'altèrent pas une forme quadratique donnée \(F\) correspond toujours un groupe fuchsien qui le détermine entièrement.

Les formes \(F\) peuvent d'abord se répartir en quatre catégories:

1° Celles qui n'admettent ni substitutions elliptiques, ni substitutions paraboliques;

2° Celles qui admettent des substitutions elliptiques, mais pas de substitutions paraboliques;

3° Celles qui admettent des substitutions paraboliques, mais pas de substitutions elliptiques;

4° Celles qui admettent à la fois des substitutions elliptiques et paraboliques.

Nous avons vu, dans le paragraphe précédent, comment un nombre limité d'essais permet de reconnaître à laquelle de ces quatre catégories appartient une forme donnée.

Si la forme \(F\) est de la première ou de la deuxième catégorie, son groupe fuchsien principal sera de la première famille; si \(F\) est de la troisième catégorie, son groupe fuchsien est de la deuxième famille; si \(F\) est de la quatrième catégorie, son groupe fuchsien est de la sixième famille.

Si la forme \(F\) est de la première catégorie, le polygone générateur de son groupe fuchsien a \(4p\) côtés, les côtés opposés étant conjugués. Les \(4p\) sommets forment un seul cycle, et la somme des angles est égale à \(2\pi\).

Si \(F\) est de la deuxième catégorie, les sommets du polygone générateur peuvent former plusieurs cycles. (Il convient d'ajouter que le plus souvent ils n'en forment qu'un seul et qu'il n'y aura plusieurs cycles que dans des cas exceptionnels.) Pour reconnaître combien ces sommets forment de cycles, on construira les formes
\[Ax^2+A'y^2+A''z^2+2Byz\]
(la forme binaire \(A'y^2+A''z^2+2Byz\) étant réduite) ou bien encore les formes \Go{or-eq-314-1}{(1)} et \Go{or-eq-326-4}{(4)} du paragraphe précédent. Si la forme \(F\) est équivalente à \(n\) des formes ainsi construites, les sommets du polygone générateur formeront \(n\) cycles.

\NFolio{PO87}{457}La somme des angles de l'un quelconque de ces cycles sera égale à \(\pi\), \(\frac{\pi}{2}\), \(\frac{\pi}{3}\) ou \(\frac{2\pi}{3}\). Si \(F\) est équivalente à une forme reproductible par \(S_4\) ou \(S_4'\), la somme des angles du cycle correspondant sera \(\pi\); si \(F\) est équivalente à une forme reproductible par \(S_1\) ou \(S_1'\), la somme des angles du cycle correspondant sera \(\frac{\pi}{2}\); si \(F\) est équivalente à une forme reproductible par \(S_2\), la somme des angles du cycle correspondant sera \(\frac{\pi}{3}\); si, enfin, \(F\) est équivalente à une forme reproductible par \(S_3'\) ou \(S_3''\), la somme des angles du cycle correspondant sera \(\frac{2\pi}{3}\).

Si \(F\) est de la troisième catégorie, les sommets du polygone générateur sont tous sur le cercle fondamental, et ils forment un ou plusieurs cycles (en général un seul), dont la somme des angles est nulle.

Si \(F\) est de la quatrième catégorie, les sommets du polygone générateur sont les uns sur le cercle fondamental, les autres à l'intérieur, et ils forment plusieurs cycles dont la somme des angles peut être 0, \(\pi\), \(\frac{\pi}{2}\), \(\frac{\pi}{3}\) ou \(\frac{2\pi}{3}\).

Nous avons rencontré aussi d'autres propriétés du groupe fuchsien principal d'une forme \(F\). En premier lieu, les multiplicateurs des diverses substitutions devront satisfaire aux conditions exposées au § V. En second lieu, ce groupe fuchsien devra être commensurable avec ses transformés par une infinité de substitutions, correspondant aux substitutions fractionnaires étudiées au § IV.

Il me reste à parler des substitutions gauches.

Dans la théorie des groupes fuchsiens, on décompose le cercle fondamental en une infinité de polygones égaux entre eux au point de vue pseudogéométrique; les angles sont égaux entre eux au sens ordinaire du mot, et les côtés sont égaux à notre point de vue spécial, c'est-à-dire qu'ils ont même \(L\).

Considérons une circonférence coupant orthogonalement le cercle fondamental, et supposons qu'on transforme un de nos polygones \(R\) par inversion (par rayons vecteurs réciproques) par rapport à cette circonférence. Nous dirons alors, au point de vue pseudogéométrique, que le polygone \(R\) et son transformé \(R'\) sont symétriques par rapport à cette circonférence. Ces deux polygones auront mêmes angles et mêmes \NFolio{PO87}{458}côtés (à notre point de vue spécial), mais les éléments homologues seront disposés dans l'ordre inverse.

Si nous considérons ensuite un polygone \(R''\), égal à \(R'\) au point de vue pseudogéométrique, les deux polygones \(R\) et \(R''\) auront aussi les éléments homologues égaux, mais disposés dans l'ordre inverse. Nous dirons alors qu'ils sont symétriques en grandeur, mais non en position.

Si la forme \(F\) admet une substitution gauche, on peut décomposer le cercle fondamental en une infinité de polygones curvilignes; deux quelconques de ces polygones sont égaux entre eux ou symétriques (en grandeur) au point de vue pseudogéométrique; deux polygones adjacents sont toujours symétriques, et la réunion de ces deux polygones adjacents symétriques constitue le polygone générateur du groupe fuchsien formé en ne considérant que les substitutions droites.

La substitution
\[S_4=\begin{vmatrix} 1 & 0 & 0 \\ 0 & -1 & 0 \\ 0 & 0 & -1 \end{vmatrix}\]
peut être à volonté considérée comme droite ou gauche, puisqu'un de ses multiplicateurs est égal à \(+1\), et deux à \(-1\).

Nous avons vu que, pour savoir si la forme \(F\) est reproductible par une substitution homologue à \(S_4\), il suffit de chercher si elle est équivalente à une forme, telle que
\[Ax^2+A'y^2+2Byz+A''z^2.\]
Mais deux cas sont à distinguer: ou bien la forme binaire
\[A'y^2+2Byz+A''z^2\]
est définie, et alors nous regarderons la substitution \(S_4\) comme droite et elliptique, ou bien cette forme binaire est indéfinie, et alors nous regarderons \(S_4\) comme une substitution gauche.

On comprend ainsi ce qu'on doit entendre quand je dis que \(F\) est reproductible par une substitution gauche appartenant à la même classe que \(S_4\). Si cela arrive, le polygone générateur peut se décomposer \NFolio{PO87}{459}en deux polygones adjacents symétriques l'un de l'autre, non seulement en grandeur, mais encore en position, le côté commun servant d'axe de symétrie.

Les résultats que je viens d'exposer demanderaient évidemment à être complétés. Les propriétés nouvelles des groupes que nous avons étudiés ne suffisent pas pour les déterminer complètement; mais, en en faisant un usage judicieux, on peut notablement simplifier les anciens procédés de calcul qu'on employait autrefois pour former ces groupes.

\Head{\HeadMark{1-h364}{IX. — Généralisation du théorème d’addition,}IX. --- Généralisation du théorème d'addition,}
Dans ce qui précède, je me suis efforcé de montrer la possibilité d'employer les fonctions fuchsiennes dans des questions d'Arithmétique. L'application inverse de l'Arithmétique à la théorie des fonctions fuchsiennes est au moins aussi féconde.

L'analogie des fonctions fuchsiennes et des fonctions elliptiques est évidente; les premières ne changent pas quand l'argument subit une substitution linéaire appartenant à un certain groupe, de même que les secondes ne changent pas quand l'argument augmente de certaines périodes. Il y a cependant une propriété des fonctions elliptiques qui ne s'étend pas immédiatement aux fonctions fuchsiennes, c'est le théorème d'addition.

Si l'on augmente l'argument d'une transcendante elliptique d'une quantité qui ne soit pas une période, il y a une relation algébrique entre l'ancienne et la nouvelle valeur de la transcendante. Si donc \(F(z)\) est une fonction elliptique, il y aura une relation algébrique entre \(F(z)\) et \(F(z+h)\), \(h\) étant une constante.

Voici quelle serait la généralisation la plus naturelle de cette propriété. Soient \(F(z)\) une fonction fuchsienne, \(S\) une substitution linéaire n'appartenant pas à son groupe. Il devrait y avoir une relation algébrique entre \(F(z)\) et \(F(z,\Sic{26} S)\). (Je désigne par \(zS\), selon l'habitude, ce que devient \(z\) quand on applique à cette variable la substitution \(S\).) Il est aisé de voir que cette propriété ne peut subsister pour \emph{toutes} les substitutions fuchsiennes \(S\), c'est-à-dire pour toutes les substitutions linéaires \(S\) qui n'altèrent pas le cercle fondamental. D'autre part, il \NFolio{PO87}{460}arrivera, en général, que cette propriété n'appartiendra à aucune substitution fuchsienne; ce n'est donc que pour certaines fonctions fuchsiennes exceptionnelles qu'elle appartiendra à quelques substitutions fuchsiennes.

A ce double point de vue, on peut dire que le théorème d'addition des fonctions elliptiques ne s'étend pas, \emph{en général}, aux fonctions fuchsiennes.

Je vais faire voir toutefois que, pour certaines fonctions fuchsiennes particulières \(F(z)\), il existe une infinité de substitutions \(S\), telles que \(F(z)\) et \(F(z, S)\) soient liées par une relation algébrique. Il est clair que, dans ce cas, ces substitutions \(S\) formeront un groupe.

Que faut-il pour qu'il en soit ainsi? Soit \(G\) le groupe de la fonction \(F(z)\). La fonction \(F(z, S)\) sera aussi une fonction fuchsienne, et son groupe sera le transformé de \(G\) par la substitution \(S\), c'est-à-dire \(S^{-1}GS\). Si les deux groupes \(G\) et \(S^{-1}GS\) sont commensurables entre eux, leur groupe commun \(g\) sera un sous-groupe d'indice fini pour chacun d'eux. Ce sera donc encore un groupe fuchsien. Mais alors on peut regarder \(F(z)\) et \(F(z, S)\) comme les fonctions fuchsiennes admettant le groupe \(g\). Ces deux transcendantes seront donc liées par une relation algébrique.

D'où la conclusion suivante:

\emph{Pour qu'il y ait une relation algébrique entre une fonction fuchsienne \(F(z)\) de groupe \(G\) et sa transformée \(F(z, S)\) par la substitution \(S\), il faut et il suffit que les deux groupes \(G\) et \(S^{-1}GS\) soient commensurables.}

Je citerai d'abord un premier exemple sur lequel je ne m'arrêterai pas. Soient \(G\) un groupe fuchsien et \(g\) un second groupe fuchsien, sous-groupe du premier; soit \(F(z)\) une fonction fuchsienne de groupe \(g\). Soit enfin \(S\) une substitution appartenant à \(G\), mais non à \(g\). Je dis qu'il y aura une relation algébrique entre \(F(z)\) et \(F(z, S)\).

Soit, en effet, \(\Phi(z)\) une fonction fuchsienne de groupe \(G\); nous pourrons la regarder aussi comme une fonction de groupe \(g\); elle sera donc liée algébriquement à \(F(z)\). Mais nous pourrons de même regarder \(\Phi(z)\) comme une fonction fuchsienne de groupe \(S^{-1}gS\), puisque \NFolio{PO87}{461}\(S^{-1}gS\) est aussi un sous-groupe de \(G\). Donc \(\Phi(z)\) sera aussi liée algébriquement à \(F(z, S)\). Cela prouve que \(F(z)\) et \(F(z, S)\) sont liées algébriquement l'une à l'autre.

Les substitutions \(S\) forment, dans ce cas, un groupe \(G\) qui est discontinu. Aussi ce premier exemple n'offre-t-il pas grand intérêt. Nous le laisserons donc de côté pour ne nous occuper que des cas où les substitutions \(S\), telles que \(F(z)\) et \(F(z, S)\), soient liées algébriquement, forment un groupe continu.

C'est ce que nous observerons dans un second exemple, à savoir quand \(F(z)\) se réduit à la fonction modulaire \(J\). Le groupe de cette fonction se compose alors de toutes les substitutions
\[\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right),\]
où \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sont quatre entiers, tels que
\[\alpha\delta-\beta\gamma=1.\]

Nous savons qu'il y a une relation algébrique entre \(F(z)\) et \(F\left(\frac{z}{n}\right)\); c'est cette relation algébrique qui est bien connue sous le nom d'\emph{équation modulaire} dans la théorie de la transformation des fonctions elliptiques.

Vérifions que le groupe \(G\), formé des substitutions
\[\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right),\]
où \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sont entiers, est bien commensurable avec son transformé \(S^{-1}GS\) par la substitution
\[S=\left(z, \frac{z}{n}\right),\]
où \(n\) est entier.

En effet, le groupe \(S^{-1}GS\) est formé des substitutions
\[\left(z, \frac{\alpha z+\frac{\beta}{n}}{\gamma nz+\delta}\right),\]
où \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sont entiers et tels que \(\alpha\delta-\beta\gamma=1\).

\NFolio{PO87}{462}Le groupe commun \(g\) aux deux groupes \(G\) et \(S^{-1}GS\) est alors formé des substitutions
\[\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right),\]
où \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sont des entiers satisfaisant aux conditions
\[\alpha\delta-\beta\gamma=1,\quad \gamma\equiv 0\quad \ModB{\mon{n}}.\]

C'est donc, par rapport à \(G\), un sous-groupe à congruences et par conséquent un sous-groupe d'indice fini. \Name{c. q. f. d.}

Pour la même raison, on a une relation algébrique entre la fonction modulaire \(F(z)\) et \(F\left(\frac{pz}{n}\right)\), \(p\) et \(n\) étant deux entiers premiers entre eux.

Plus généralement, je dis qu'il y aura une relation algébrique entre la fonction modulaire \(F(z)\) et \(F\left(\frac{az+b}{cz+d}\right)\), \(a\), \(b\), \(c\) et \(d\) étant des entiers quelconques.

Car la substitution
\[S=\left(z, \frac{az+b}{cz+d}\right),\]
où \(a\), \(b\), \(c\), \(d\) sont des entiers quelconques, peut toujours être regardée comme la résultante de plusieurs autres de la forme
\[\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right) \text{ où } \alpha\delta-\beta\gamma=1,\]
ou de la forme
\[(z, pz) \text{ ou } \left(z, \frac{z}{n}\right).\]

L'ensemble des substitutions \(S\), telles que \(F(z)\) et \(F(z, S)\) soient liées algébriquement, forme donc un groupe continu.

Jusqu'à présent cet exemple était isolé, mais nous sommes maintenant à même d'en citer une infinité d'autres.

Envisageons une forme quadratique indéfinie \(F\) à coefficients entiers et reprenons les dénominations du § II. Considérons le groupe reproductif de \(F\) formé de toutes les substitutions à coefficients \emph{quelconques} \NFolio{PO87}{463}qui n'altèrent pas cette forme, et le groupe principal de \(F\) formé de toutes les substitutions à coefficients \emph{entiers} qui n'altèrent pas cette forme. A toute substitution du groupe reproductif correspondra une substitution fuchsienne et au groupe principal de \(F\) correspondra un groupe fuchsien \(G\) qui sera le groupe fuchsien principal de \(F\).

Soit \(f(z)\) une des fonctions fuchsiennes engendrées par le groupe \(G\).

J'envisagerai également les substitutions du groupe reproductif qui ont des coefficients \emph{fractionnaires} (ce sont celles que nous avons étudiées dans le § IV), les substitutions fuchsiennes correspondantes et le groupe \(\Gamma\) formé par ces substitutions fuchsiennes et qui sera un groupe \emph{continu}.

Soit \(S\) une substitution fractionnaire du groupe reproductif de \(F\); soit \(s\) la substitution fuchsienne correspondante appartenant à \(\Gamma\). En vertu des lemmes II et VI du § III, le groupe principal de \(F\) sera commensurable avec son transformé par \(S\).

Donc \(G\) sera commensurable avec son transformé par \(s\).

\emph{Il y a donc une relation algébrique entre}
\[f(z) \text{ et } f(z, s),\]
\emph{\(s\) étant une substitution quelconque du groupe continu \(\Gamma\).}

Les fonctions fuchsiennes arithmétiques jouissent donc, comme la fonction modulaire, de la propriété qui nous occupe. La fonction modulaire n'en est d'ailleurs qu'un cas particulier et on l'obtient en prenant, pour la forme quadratique \(F\),
\[F=2y^2-2xz.\]

Ainsi il y a une propriété que l'on peut regarder comme la généralisation du théorème d'addition, si l'on regarde les fonctions fuchsiennes comme la généralisation des fonctions elliptiques, mais que l'on peut aussi regarder comme la généralisation de la transformation, si l'on regarde les fonctions fuchsiennes comme la généralisation de la fonction modulaire.

\NFolio{PO87}{464}Cette propriété n'appartient pas en général à toutes les fonctions fuchsiennes; mais elle appartient aux fonctions fuchsiennes arithmétiques.

Cela peut faire concevoir l'espoir que ces transcendantes arithmétiques rendront, dans la théorie de certaines classes d'équations algébriques, des services analogues à ceux qu'a rendus la fonction modulaire dans l'étude de l'équation du cinquième degré.

\Right{Paris, 18 mars 1887.}
\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{2}{No. 2}{2. L’équation u=eu (1898)}
\Source{\emph{J.\ Math.\ Pures Appl.} (5) 4 (1898), pp.~137--230}
\PaperTitle{\NFolio{PO98}{137}Les fonctions fuchsiennes et l'équation \(\Delta u=e^u\);}
\Center{Par M. H. POINCARÉ.}
\Head{\HeadMark{2-h400}{I. — Introduction}I. --- Introduction.}
Considérons une équation différentielle linéaire de la forme suivante
\[\EqKey{or-eq-401-1}\frac{d^2v}{dx^2}=\varphi(x, y)v, \tag{1}\]
où \(\varphi(x, y)\) est une fonction rationnelle de deux variables \(x\) et \(y\) liées par une relation algébrique
\[\EqKey{or-eq-401-2}f(x, y)=0. \tag{2}\]

L'équation \Go{or-eq-401-1}{(1)} admettra un certain nombre de points singuliers qui seront les infinis de la fonction rationnelle \(\varphi\); pour chacun de ces points singuliers on pourra former l'équation déterminante.

Pour que \(x\) puisse être une fonction fuchsienne du rapport des intégrales, il faut d'abord que la différence des racines de chaque équation déterminante soit l'inverse d'un nombre entier. Mais cette condition n'est pas suffisante.

Nous dirons que deux équations de la forme \Go{or-eq-401-1}{(1)} appartiennent au même \emph{type:}

1° Si la relation \Go{or-eq-401-2}{(2)} est la même pour ces deux équations;

2° Si les infinis de la fonction \(\varphi\) sont les mêmes;

\NFolio{PO98}{138}3° Si, pour chacun de ces infinis, les équations déterminantes sont les mêmes.

La question suivante se pose alors.

Dans un type quelconque (pourvu que la différence des racines de chaque équation déterminante soit l'inverse d'un entier), y a-t-il toujours une équation fuchsienne, c'est-à-dire telle que \(x\) soit fonction fuchsienne du rapport des intégrales?

Cette question est d'une importance capitale dans la théorie des fonctions fuchsiennes; mais elle est extrêmement difficile; on voit assez aisément que, dans un type quelconque, il ne peut y avoir plus d'une équation fuchsienne; mais il est plus difficile d'établir qu'il y en a toujours une.

La première démonstration qui ait été donnée est fondée sur ce qu'on appelle la \emph{méthode de continuité}. Nous y avons été conduits, M. Klein et moi, d'une façon indépendante. Dans mon Mémoire sur les \emph{groupes des équations linéaires}, inséré dans le Tome III des \emph{Acta mathematica}, j'ai insisté sur les ressemblances et les différences des résultats de M. Klein et des miens et j'ai donné en même temps un exposé complet de la méthode; je n'ai plus à y revenir. Je crois être arrivé à donner à cette méthode une forme parfaitement rigoureuse, mais elle n'en reste pas moins extrêmement compliquée et a un caractère indirect.

Peu de temps après, la Société royale des Sciences de Göttingen attira l'attention des géomètres sur une autre manière d'aborder la question, en proposant comme sujet de concours l'intégration de l'équation
\[\Delta u=e^u.\]

L'intégration de cette équation conduirait en effet directement à la solution du problème qui nous occupe.

La question posée par la Société de Göttingen fut résolue par M. Picard dans un Mémoire inséré au \emph{Journal de Jordan} (1890) et complété par une Note des \emph{Comptes rendus} (Tome CXVI).

La solution proposée par M. Picard consiste à intégrer d'abord l'équation dans un contour assez petit et à étendre ensuite le résultat à un contour quelconque par la méthode alternée de M. Schwarz.

\NFolio{PO98}{139}On peut revenir sur la question et chercher à se passer de ce détour. C'est ce que je me propose de faire ici.

Je me bornerai dans ce Mémoire aux fonctions fuchsiennes des première, deuxième et sixième familles, c'est-à-dire à celles qui n'existent qu'à l'intérieur du cercle fondamental. Le polygone \(R_0\) qui engendre la fonction fuchsienne est alors tout entier à l'intérieur de ce cercle; il a un certain nombre de sommets se répartissant en un certain nombre de cycles.

Mais parmi ces cycles nous distinguerons:

1° Ceux de la première espèce où la somme des angles est égale à \(2\pi\);

2° Ceux de la seconde espèce où la somme des angles est égale à \(\frac{2\pi}{n}\), \(n\) étant un entier plus grand que 1;

3° Ceux de la troisième espèce dont tous les angles sont nuls.

Nous ferons une étude particulière des \emph{fonctions fuchsiennes de la première espèce}, où tous les cycles des sommets sont de la première espèce; nous étendrons ensuite nos résultats aux autres fonctions fuchsiennes.

\Head{\HeadMark{2-h423}{II. — La fonction u}II. --- La fonction \(u\).}
Nous emploierons les notations suivantes:

Soient \(Z\) et \(Z'\) deux variables complexes liées par une relation algébrique
\[\EqKey{or-eq-425-2}f(Z, Z')=0, \tag{2}\]
correspondant à la relation \Go{or-eq-425-2}{(2)} du paragraphe précédent. Soit
\[Z=X+iY,\quad Z'=X'+iY'.\]

Considérons ensuite les quantités
\[Z_0=X-iY,\quad Z_0'=X'-iY'\]
imaginaires conjuguées de \(Z\) et \(Z'\). Elles seront évidemment liées par \NFolio{PO98}{140}une relation
\[f_0(Z_0, Z_0')=0 \tag{2 \emph{bis}}\]
où \(f_0\) est un polynome dont les coefficients sont imaginaires conjugués de ceux de \(f\).

Supposons maintenant que \(Z\) et \(Z'\) soient des fonctions fuchsiennes
\[Z=\varphi(z),\quad Z'=\varphi'(z)\]
de la variable complexe
\[z=x+iy.\]

Alors \(Z_0\) et \(Z_0'\) seront des fonctions fuchsiennes
\[Z_0=\varphi_0(z_0),\quad Z_0'=\varphi_0'(z_0)\]
de la variable conjuguée
\[z_0=x-iy.\]

Le cercle fondamental aura pour équation
\[x^2+y^2=1\]
ou bien
\[zz_0=1.\]

Cela posé, supposons que la variable \(Z\) décrive dans son plan un arc infiniment petit \(dS\), et que la variable \(z\) décrive dans le sien l'arc infiment\Sic{27} petit correspondant. Soit \(ds\) la longueur de cet arc décrit par \(z\), \emph{longueur évaluée au point de vue de la géométrie non euclidienne}, c'est-à-dire ce que j'ai appelé la \(L\) de cet arc dans mes Mémoires du Tome I des \emph{Acta mathematica}. On aura
\[dS=\sqrt{dZdZ_0};\quad ds=\frac{\sqrt{dzdz_0}}{1-zz_0}.\]

Soit
\[\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right)\]
une substitution du groupe fuchsien. Quand la variable \(z\) décrira l'arc \NFolio{PO98}{141}considéré dont la \(L\) est \(ds\), la variable \(\frac{\alpha z+\beta}{\gamma z+\delta}\) décrira un arc dont la \(L\) sera encore \(ds\); et la variable
\[\varphi\left(\frac{\alpha z+\beta}{\gamma z+\delta}\right)\]
qui sera encore égale à \(Z\) décrira un arc dont la longueur sera encore \(dS\).

Le rapport
\[\frac{dS}{ds}\]
n'est donc pas altéré par les substitutions du groupe fuchsien; c'est donc une fonction uniforme de \(Z\), \(Z'\), \(Z_0\), \(Z_0'\).

Posons alors
\[e^u=\frac{ds^2}{dS^2}=\frac{dz}{dZ}\frac{dz_0}{dZ_0}(1-zz_0)^{-2},\]
d'où
\[u=-\log\frac{dZ}{dz}-\log\frac{dZ_0}{dz_0}-2\log(1-zz_0).\]

Si l'on observe que \(Z\) est fonction seulement de \(z\) et \(Z_0\) de \(z_0\), on trouvera
\[\frac{d^2u}{dZdZ_0}=-2\frac{dz}{dZ}\frac{dz_0}{dZ_0}\frac{d^2\log(1-zz_0)}{dzdz_0}=2\frac{dz}{dZ}\frac{dz_0}{dZ_0}(1-zz_0)^{-2},\]
ou enfin
\[\frac{d^2u}{dZdZ_0}=2e^u.\]

Si l'on passe des variables \(Z\) et \(Z_0\) aux variables \(X\) et \(Y\), on trouve
\[\Delta u=\frac{d^2u}{dX^2}+\frac{d^2u}{dY^2}=4\frac{d^2u}{dZdZ_0}\]
ou bien
\[\Delta u=8e^u. \tag{3}\]

Pour que la fonction \(u\) cesse d'être finie il faut que l'un des facteurs
\[\frac{dz}{dZ},\quad \frac{dz_0}{dZ_0},\quad 1-zz_0\]
soit nul ou infini.

\NFolio{PO98}{142}Le facteur \(1-zz_0\) ne peut jamais être infini; si la fonction fuchsienne est de la première famille, c'est-à-dire si le polygone \(R_0\) n'a pas de cycle de la troisième espèce, le facteur \(1-zz_0\) ne peut pas non plus devenir nul, parce que le polygone \(R_0\) n'a aucun point sur la circonférence du cercle fondamental.

Si, au contraire, le polygone \(R_0\) a des cycles de sommets de la troisième espèce, le facteur \(1-zz_0\) ne peut devenir nul qu'en un sommet appartenant à l'un de ces cycles.

En dehors des sommets appartenant aux cycles de la troisième espèce, la fonction \(u\) ne peut donc cesser d'être finie que si l'un des facteurs
\[\frac{dz}{dZ},\quad \frac{dz_0}{dZ_0}\]
est nul ou infini. Comme ces deux facteurs sont imaginaires conjugués, ils deviendront nuls et infinis en même temps.

La condition pour que \(u\) cesse d'être fini, c'est donc que
\[\frac{dZ}{dz}=0 \text{ ou } \frac{dZ}{dz}=\infty.\]

On aura \(\frac{dZ}{dz}=0\) dans deux cas:

1° Aux sommets de \(R_0\) qui appartiennent à un cycle de deuxième ou de troisième espèce; nous y reviendrons.

2° Si l'on a à la fois
\[f(Z, Z')=0,\quad \frac{df}{dZ'}=0,\]
c'est-à-dire si la tangente à la courbe \(f(Z, Z')=0\) est parallèle à l'axe des \(Z'\).

Si le point correspondant n'est pas un point double de la courbe \(f=0\), on aura
\[\frac{df}{dZ'}=0,\]
mais on n'aura pas
\[\frac{df}{dZ}=0,\] \NFolio{PO98}{143}ni, par conséquent,
\[\frac{dZ'}{\partial z}\Sic{28}=0.\]

Si, alors, on pose
\[dS'=\sqrt{dZ'dZ_0'}\]
et
\[e^{u'}=\frac{ds^2}{dS'^2},\]
c'est-à-dire si \(u'\) est la fonction qui joue, par rapport à \(Z'\), le même rôle que \(u\) par rapport à \(Z\), cette nouvelle fonction \(u'\) ne deviendra pas infinie au point correspondant.

Supposons maintenant que le point considéré soit un point double de \(f=0\); on aura alors à la fois
\[\frac{dZ}{dz}=\frac{dZ'}{dz}=0.\]

Mais posons
\[Z''=R(Z, Z'),\]
\(R\) étant une fonction rationnelle de \(Z\) et de \(Z'\); nous pourrons choisir cette fonction \(R\) de telle façon que \(Z''\) prenne des valeurs différentes au point double sur les deux branches de courbe qui s'y croisent.

Dans ces conditions, on n'aura pas
\[\frac{dZ''}{dz}=0,\]
et, par conséquent, si \(u''\) est la fonction qui joue par rapport à \(Z''\) le même rôle que \(u\) par rapport à \(Z'\Sic{29}\), \(u''\) ne deviendra pas infinie au point correspondant.

On peut d'ailleurs toujours supposer que la courbe \(f=0\) ne présente d'autre singularité que des points doubles ordinaires. Si, au contraire, le point \(z\) était un sommet de \(R_0\), appartenant à un cycle de deuxième ou de troisième espèce, toutes les dérivées
\[\frac{dZ}{dz},\quad \frac{dZ'}{dz},\quad \frac{dZ''}{dz}\] \NFolio{PO98}{144}seraient nulles à la fois et toutes les fonctions
\[u,\quad u',\quad u''\]
deviendraient infinies à la fois.

3° On aura
\[\frac{dZ}{dz}=\infty,\]
quand on aura
\[Z=\infty.\]

Mais si l'on pose
\[Z''=\frac{1}{Z},\]
et si \(u''\) est la fonction qui joue par rapport à \(Z''\) le même rôle que \(u\) par rapport à \(Z\), on aura
\[Z''=0,\]
et, par conséquent, on n'aura ni
\[\frac{dZ''}{dz}=0,\]
ni
\[u''=\infty.\]

En résumé, \emph{si la fonction fuchsienne est de première espèce, c'est-à-dire s'il n'y a pas de cycles de deuxième et troisième espèces, les fonctions}
\[u,\quad u',\quad u'',\quad \ldots\]
\emph{ne peuvent devenir infinies à la fois.}

Dans le cas général, ces fonctions ne pourront devenir infinies à la fois qu'aux différents sommets des divers cycles de deuxième et de troisième espèces.

Examinons maintenant ce qui arrive en un sommet d'un cycle de deuxième espèce.

Si la somme des angles du cycle est \(\frac{2\pi}{n}\) et si \(a\) est un sommet de deuxième espèce et \(A\) la valeur correspondante de \(z\Sic{30}\), la fonction \NFolio{PO98}{145}fuchsienne
\[Z-A=\varphi(z)-A\]
sera développable suivant les puissances de \(z-a\), et le développement commencera par un terme en \((z-a)^n\). Le développement de \(\frac{dZ}{dz}\) commencera donc par un terme en \((z-a)^{n-1}\); il vient donc
\[\begin{aligned} \log(Z-A)&=n\log(z-a)+Q, \\ \log\frac{dZ}{dz}&=(n-1)\log(z-a)+Q', \end{aligned}\]
\(Q\) et \(Q'\) restant finis pour \(z=a\), et, par conséquent,
\[\begin{aligned} \log\frac{dZ}{dz}&=\frac{n-1}{n}\log(Z-A)+Q'', \\ \log\frac{dZ_0}{dz_0}&=\frac{n-1}{n}\log(Z_0-A_0)+Q_0'', \end{aligned}\]
et enfin
\[u=-\frac{2n-2}{n}\log|Z-A|+q,\]
\(Q''\), \(Q_0''\) et \(q\) restant finis pour \(z=a\). J'ajoute que \(q\) est développable suivant les puissances de \(Z-A\), \(Z_0-A_0\), \(\sqrt[n]{(Z-A)(Z_0-A_0)}\).

Passons aux sommets d'un cycle de troisième espèce; on aura alors dans le voisinage de ce cycle
\[\frac{1}{z-a}=\psi(Z)+b\log(Z-A),\]
\(b\) étant une constante et \(\psi\) une fonction développable suivant les puissances de \(Z-A\). On tire de là
\[\frac{dz}{dZ}=-(z-a)^2\left[\psi'(Z)+\frac{b}{Z-A}\right],\]
d'où
\[\log\frac{dZ}{dz}=\log(Z-A)-2\log(z-a)+Q,\]
\(Q\) désignant une quantité qui reste finie pour \(z=a\).

\NFolio{PO98}{146}On aurait, de même,
\[\log\frac{dZ_0}{dz_0}=\log(Z_0-A_0)-2\log(z_0-a_0)+Q_0,\]
\(Q_0\) restant fini pour \(z=a\); comme le sommet \(a\) est sur le cercle fondamental, on a \(aa_0=1\) et, par conséquent,
\[u=-2\log|Z-A|+2\log\frac{(z-a)(z_0-a_0)}{(zz_0-aa_0)}+q,\]
\(q\) restant fini pour \(z=a\).

Observons maintenant que l'on a identiquement
\[\begin{aligned} \frac{zz_0-aa_0}{(z-a)(z_0-a_0)}&=\frac{a}{z-a}+\frac{a_0}{z-a_0}\Sic{31}+1 \\ &=ab\log(Z-A)+a_0b_0\log(Z_0-A_0)+q', \end{aligned}\]
\(q'\) restant fini pour \(z=a\).

Mais il est aisé de vérifier que le produit \(ab\) doit être réel, de sorte que
\[ab=a_0b_0\]
et
\[\frac{zz_0-aa_0}{(z-a)(z_0-a_0)}=2ab\log|Z-A|+q'=\log|Z-A|e^{q''},\]
\(q''\) restant fini pour \(z=a\).

Nous trouvons donc enfin
\[u=-2\log|Z-A|-2\log\log|Z-A|-2q''+q.\]

Plus précisément, nous aurons
\[u=-2\log|Z-A|-2\log(\log|Z-A|+\psi)+\varphi.\]
\(\psi\) et \(\varphi\) étant holomorphes en \(Z-A\) et \(Z_0-A_0\).

Ainsi donc:

1° Dans le voisinage d'un sommet de la deuxième espèce, la différence
\[u+\frac{2n-2}{n}\log|Z-A|\] \NFolio{PO98}{147}reste finie, ou plus exactement, toutes les différences
\[\begin{gathered} u+\frac{2n-2}{n}\log|Z-A|,\quad u'+\frac{2n-2}{n}\log|Z'-A'|, \\ u''+\frac{2n-2}{n}\log|Z''-A''| \end{gathered}\]
ne peuvent pas devenir infinies à la fois.

2° Dans le voisinage d'un sommet de la troisième espèce, toutes les différences
\[\begin{aligned} u&+2\log|Z-A|+2\log\log|Z-A|, \\ u'&+2\log|Z'-A'|+2\log\log|Z'-A'|, \\ u''&+2\log|Z''-A''|+2\log\log|Z''-A''|,\quad \ldots \end{aligned}\]
ne peuvent pas devenir infinies à la fois.

Il importe de se rendre compte de la raison de cette différence entre les sommets de la deuxième et de la troisième espèce.

Soit \(\rho^2=x^2+y^2\), et supposons, pour simplifier, que \(u\) soit fonction de \(\rho\) seulement; l'équation
\[\Delta u=8e^u\]
peut alors s'écrire
\[\EqKey{or-eq-466-4}\frac{d^2u}{d\rho^2}+\frac{1}{\rho}\frac{du}{d\rho}=8e^u. \tag{4}\]

Supposons que l'on veuille intégrer par approximations successives de la façon suivante; nous prendrons
\[\begin{aligned} &\frac{d^2u_0}{d\rho^2}+\frac{1}{\rho}\frac{du_0}{d\rho}=0, \\ &\frac{d^2u_1}{d\rho^2}+\frac{1}{\rho}\frac{du_1}{d\rho}=8e^{u_0}, \\ &\frac{d^2u_2}{d\rho^2}+\frac{1}{\rho}\frac{du_2}{d\rho}=8(e^{u_0+u_1}-e^{u_0}), \\ &\frac{d^2u_3}{d\rho^2}+\frac{1}{\rho}\frac{du_3}{d\rho}=8(e^{u_0+u_1+u_2}-e^{u_0+u_1}), \\ \hdotsfor{2}, \\ &u=u_0+u_1+u_2+\ldots. \end{aligned}\]

\NFolio{PO98}{148}Bornons-nous aux deux premières approximations; nous aurons, par exemple,
\[\begin{aligned} u_0&=p\log\rho,\quad e^{u_0}=\rho^p, \\ u_1&=\frac{8\rho^{p+2}}{(p+2)^2}. \end{aligned}\]

L'expression de \(u_1\) devient illusoire pour \(p=-2\), et l'on peut en conclure que l'équation \Go{or-eq-466-4}{(4)} ne peut avoir d'intégrale de la forme
\[u=-2\log\rho+v,\]
\(v\) restant fini pour \(\rho=0\); elle en a une, au contraire, de la forme
\[u=p\log\rho+v\]
si \(p\) n'est pas égal à \(-2\).

En revanche, l'équation \Go{or-eq-466-4}{(4)} admet pour intégrale
\[u=-2\log\rho-2\log\log\rho-\log 4.\]

Je me contenterai de cet aperçu qui suffit pour faire comprendre la différence entre le cas des sommets de la deuxième espèce qui correspond à \(p\) différent de \(-2\), et celui des sommets de la troisième espèce qui correspond à \(p=-2\).

La variable \(z\) est le rapport des intégrales d'une certaine équation fuchsienne
\[\EqKey{or-eq-472-1}\frac{d^2v}{dZ^2}=\varphi(Z, Z')v \tag{1}\]
qui correspond à l'équation \Go{or-eq-472-1}{(1)} du paragraphe précédent.

Si le « type » de cette équation est donné, on connaîtra:

1° La relation algébrique
\[f(Z, Z')=0;\]

2° Les valeurs \(A\) de \(Z\) qui correspondent aux divers cycles de sommets, soit de la seconde, soit de la troisième espèce;

3° Le nombre entier \(n\) relatif à chacun des sommets de la seconde espèce.

\NFolio{PO98}{149}\Head{\HeadMark{2-h477}{III. — Surfaces de Klein}III. --- Surfaces de Klein.}
M. Klein a imaginé un mode de représentation des fonctions algébriques dont l'emploi peut nous être utile.

Considérons une courbe algébrique définie par l'équation
\[\EqKey{or-eq-479-2}f(Z, Z')=0. \tag{2}\]

On peut construire une surface fermée, et de telle façon qu'à tout point réel ou imaginaire de la courbe \Go{or-eq-479-2}{(2)} corresponde un point réel de la surface et un seul. Cependant, à un point double de la courbe \Go{or-eq-479-2}{(2)} correspondront deux points réels de la surface, appartenant respectivement aux deux branches de courbe qui se coupent au point double.

Nous supposerons, d'ailleurs, que les coordonnées du point de la surface sont des fonctions continues des coordonnées du point correspondant de la courbe, et même que ces fonctions continues ont des dérivées de tous les ordres.

Les surfaces de Riemann ne sont que des cas particuliers des surfaces de Klein; une surface de Klein se réduit à une surface de Riemann quand elle est infiniment aplatie et réduite à un certain nombre de feuillets appliqués sur un plan.

Mais nous devons faire une distinction et séparer les surfaces de Klein \emph{isotropes} des surfaces de Klein \emph{anisotropes}.

Une surface de Klein sera dite \emph{isotrope} si le mode de correspondance entre les points de la courbe et ceux de cette surface est telle\Sic{32} que la représentation du plan des \(Z\) sur la surface de Klein soit une \emph{représentation conforme}. Aux différents points du plan des \(Z\) correspondent différents points de la courbe \Go{or-eq-479-2}{(2)} et, par conséquent, différents points de la surface de Klein; cette correspondance définit une transformation d'une région du plan des \(Z\) dans une région de la surface de Klein; pour que la surface de Klein soit isotrope, il faut que cette transformation conserve les angles.

Nous pourrions ne nous servir que des surfaces isotropes; les travaux de MM. Schwarz et Klein permettent, en effet, d'affirmer que \NFolio{PO98}{150}les différents points d'une courbe algébrique quelconque peuvent toujours être représentés sur une surface de Klein isotrope.

Mais il est préférable de ne pas s'imposer cette restriction, ce qui ne compliquera pas beaucoup notre analyse; et, en effet, on sera dispensé de s'appuyer sur le théorème que je viens de citer et dont la démonstration est assez longue.

Au contraire, on peut pour ainsi dire regarder comme évident que, si l'on se donne une courbe \Go{or-eq-479-2}{(2)} quelconque de genre \(p\) et une surface fermée quelconque \(2p+1\) fois connexe, on peut faire correspondre d'une façon univoque les points de la courbe à ceux de la surface.

Ainsi l'on pourra faire correspondre d'une façon univoque les points réels d'une sphère et les points imaginaires d'une courbe unicursale quelconque; ou bien les points réels d'un tore et les points imaginaires d'une courbe de genre 1 quelconque.

Précisons la nature de la correspondance.

Nous pouvons, sans restreindre la généralité, supposer que la courbe \Go{or-eq-479-2}{(2)} n'a d'autre singularité que des points doubles ordinaires et qu'elle se comporte régulièrement à l'infini, c'est-à-dire que ses directions asymptotiques sont toutes distinctes et non parallèles aux axes.

Cela posé, soit \(M\) un point de coordonnées courantes sur la surface, correspondant au point \(Z\), \(Z'\) de la courbe; soit \(P\) un point de la surface de Klein, correspondant au point
\[Z=A,\quad Z'=A'\]
de la courbe.

Si la distance \(MP\) est très petite et si au point
\[Z=A,\quad Z'=A'\]
on n'a pas
\[\frac{df}{dZ}\Sic{33}=0,\]
la distance \(MP\) est du même ordre de grandeur que \(|Z-A|\).

Si, au contraire, on a
\[\frac{df}{dZ}=0;\]
mais si l'on n'a pas
\[\frac{df}{dZ'}=0,\] \NFolio{PO98}{151}la distance \(MP\) ne sera pas du même ordre de grandeur que \(|Z-A|\); elle sera, en général, du même ordre de grandeur que le carré de \(|Z-A|\) et en tout cas du même ordre de grandeur que \(|Z'-A'|\).

Si l'on a à la fois
\[\frac{df}{dZ}=\frac{df}{dZ'}=0,\]
c'est-à-dire si le point \(Z=A\), \(Z'=A'\) est un point double de la courbe \Go{or-eq-479-2}{(2)}, la distance \(MP\) ne sera plus du même ordre de grandeur que \(|Z-A|\) ou que \(|Z'-A'|\); mais nous pouvons poser
\[Z''=R(Z, Z'),\]
\(R\) étant une fonction rationnelle de \(Z\) et \(Z'\) dont le numérateur et le dénominateur s'annulent au point double.

Si \(A''\) est l'une des deux valeurs que prend \(Z''\) au point double et celle précisément qui correspond au point \(P\), la distance \(MP\) est du même ordre de grandeur que \(|Z''-A''|\).

Si enfin le point \(P\) correspond à un point à l'infini de la courbe \Go{or-eq-479-2}{(2)}, la distance \(MP\) est du même ordre de grandeur que \(\left|\frac{1}{Z}\right|\).

Considérons maintenant une fonction \(u\) des coordonnées du point \(M\); le point \(M\) correspond à un point du plan des \(Z\) dont les coordonnées sont \(X\) et \(Y\), parties réelle et imaginaire de \(Z\). Alors \(u\) est aussi une fonction de \(X\) et \(Y\).

Soient \(dS\) un arc infiniment petit dans le plan des \(Z\) et \(d\sigma\) l'arc correspondant sur la surface de Klein; soient \(d\Omega\) une aire infiniment petite dans le plan des \(Z\) et \(d\omega\) l'aire correspondante sur la surface.

Par l'extrémité \(Z\) de l'arc \(dS\), je mène un arc infiniment petit \(ZZ_1\) normal à \(dS\) et dont la longueur sera \(dN\).

Soit \(MM_1\) l'arc infiniment petit de la surface de Klein correspondant à l'arc \(ZZ_1\) et aboutissant, par conséquent, à l'extrémité \(M\) de l'arc \(d\sigma\).

Supposons d'abord la surface de Klein isotrope; alors, si j'appelle \(dn\) la longueur de l'arc \(MM_1\), l'arc \(MM_1\) sera normal à \(d\sigma\) et l'on aura
\[\frac{d\sigma}{dn}=\frac{dS}{dN},\quad \frac{d\omega}{d\Omega}=\left(\frac{d\sigma}{dS}\right)^2.\] \NFolio{PO98}{152}Soit \(u\) la valeur de la fonction \(u\) au point \(M\), ou ce qui revient au même\Sic{34} point \(Z\) et
\[u+\frac{du}{dn}dn=u+\frac{du}{dN}dN\]
sa valeur au point \(M_1\) ou, ce qui revient au même, au point \(Z_1\). On aura
\[\frac{du}{dn}d\sigma=\frac{du}{dN}dS.\]
Le théorème de Green, appliqué dans le plan des \(Z\), nous donne
\[\EqKey{or-eq-501-3}\int\Delta ud\Omega=\int\frac{du}{dN}dS, \tag{3}\]
ou en considérant deux fonctions \(u\) et \(v\),
\[\EqKey{or-eq-501-4}\int v\Delta ud\Omega=\int v\frac{du}{dN}dS-\int\left(\frac{du}{dX}\frac{dv}{dX}+\frac{du}{dY}\frac{dv}{dY}\right)d\Omega. \tag{4}\]
Les intégrales sont étendues soit à tous les éléments \(d\Omega\) d'une certaine aire plane, soit à tous les éléments \(dS\) du contour qui limite cette aire. Les fonctions \(u\) et \(v\) sont supposées continues, ainsi que leurs dérivées du premier ordre.

Posons maintenant
\[Du=\Delta u\frac{d\Omega}{d\omega}\]
et
\[E(u, v)=\left(\frac{du}{dX}\frac{dv}{dX}+\frac{du}{dY}\frac{dv}{dY}\right)\frac{d\Omega}{d\omega},\]
de telle sorte que
\[\begin{gathered} E(u, v)=E(v, u), \\ E(u, u)>0. \end{gathered}\]
Les équations \Go{or-eq-501-3}{(3)} et \Go{or-eq-501-4}{(4)} deviennent alors
\[\int Dud\omega=\int\frac{du}{dn}d\sigma, \tag{3 \emph{bis}}\]
\[\int vDud\omega=\int v\frac{du}{dn}d\sigma-\int E(u, v)d\omega. \tag{4 \emph{bis}}\] \NFolio{PO98}{153}Ces équations représentent le théorème de Green étendu à la surface de Klein; mais la première est susceptible d'une interprétation physique remarquable. Supposons que \(u\) représente la température d'un point de la surface; alors \(\frac{du}{dn}\) représentera la dérivée de cette température estimée suivant la normale à l'arc \(d\sigma\).

Si la surface est supposée conductrice et qu'elle soit homogène et isotrope au point de vue de la conductibilité calorifique, le produit
\[\frac{du}{dn}d\sigma\]
représentera le flux de chaleur qui traverse l'élément \(d\sigma\) pendant l'unité de temps, pourvu que l'on choisisse convenablement les unités.

L'intégrale
\[\int\frac{du}{dn}d\sigma\]
représente alors la quantité de chaleur qui entre dans l'aire \(\int d\omega\) à travers son contour.

L'expression \(Dud\omega\) représente donc la quantité de chaleur cédée à l'élément de surface \(d\omega\) par les éléments voisins de la surface.

Supposons maintenant la surface de Klein anisotrope.

D'abord l'arc \(MM_1\) ne sera plus normal à l'arc \(d\sigma\).

Si l'on considère sur le plan des \(Z\) un cercle infiniment petit ayant pour centre le point \(Z\), la figure correspondante sur la surface de Klein sera une ellipse infiniment petite, ayant pour centre le point \(M\). Alors les tangentes à l'arc \(MM_1\) et à l'arc \(d\sigma\) seront deux diamètres conjugués de cette ellipse.

Nous n'aurons plus alors
\[\frac{MM_1}{dN}=\frac{d\sigma}{dS};\]
mais nous pourrons poser
\[dn=\frac{d\sigma dN}{dS}\]
et nous aurons
\[MM_1=\frac{a'dn}{b'},\] \NFolio{PO98}{154}\(a'\) et \(b'\) étant les longueurs des diamètres conjugués de notre ellipse qui sont dirigés respectivement suivant les tangentes à \(MM_1\) et à \(d\sigma\).

Ayant ainsi modifié la définition de \(dn\), nous aurons
\[\frac{du}{dn}d\sigma=\frac{du}{dN}dS.\]
Nous conserverons les définitions de \(Du\) et de \(E(u, v)\) et nous retomberons sur les équations (3 \emph{bis}) et (4 \emph{bis}).

L'interprétation physique subsiste; si, en effet, la surface est supposée conductrice, mais que la conductibilité ne soit pas isotrope, le flux de chaleur qui traverse l'élément \(d\sigma\) sera encore représenté par le produit
\[\frac{du}{dn}d\sigma,\]
la définition de \(dn\) ayant été modifiée comme nous venons de le dire.

L'équation (3 \emph{bis}) entraîne comme conséquence
\[\int Dud\omega=0,\]
quand l'intégrale est étendue à la surface de Klein tout entière et, en effet, cette surface est fermée.

L'interprétation physique de cette équation est évidente: la conductibilité de la surface amène des échanges de chaleur entre ses diverses parties, mais ne peut altérer la quantité totale de chaleur que possède la surface entière.

\Head{\HeadMark{2-h514}{IV. — La fonction U}IV. --- La fonction \(U\).}
Nous considérons diverses quantités
\[Z,\quad Z',\quad Z''\]
toutes fonctions rationnelles de \(Z\), \(Z'\), et les fonctions correspondantes
\[u,\quad u',\quad u'',\]
telles qu'elles ont été définies dans le § II.

\NFolio{PO98}{155}Posons maintenant
\[e^U=e^u\frac{d\Omega}{d\omega}.\]
On en conclurait, si la surface de Klein était isotrope,
\[e^U=\frac{ds^2}{d\sigma^2}.\]
Dans tous les cas on aura également
\[e^U=e^{u'}\frac{d\Omega'}{d\omega},\]
l'aire \(d\Omega'\) étant l'aire du plan des \(Z'\) qui correspond à l'aire \(d\Omega\) du plan des \(Z\); et, en effet, l'on a
\[e^u=\frac{ds^2}{dS^2},\quad e^{u'}=\frac{ds^2}{dS'^2},\quad \frac{d\Omega}{d\Omega'}=\frac{dS^2}{dS'^2}.\]
On aurait de même
\[e^U=e^{u''}\frac{d\Omega''}{d\omega}.\]
\emph{La définition de la fonction \(U\) est donc indépendante du choix de la fonction \(Z\) parmi les diverses fonctions}
\[Z,\quad Z',\quad Z'',\quad \ldots.\]
Il vient alors
\[Du=\Delta u\frac{d\Omega}{d\omega}=8e^u\frac{d\Omega}{d\omega}=8e^U\]
et enfin
\[DU=8e^U+D\log\frac{d\Omega}{d\omega};\]
comme \(D\log\frac{d\Omega}{d\omega}\) est une fonction connue que je puis poser égale à \(-\Phi\), je puis écrire
\[DU=8e^U-\Phi. \tag{1}\] \NFolio{PO98}{156}La définition de \(U\) ne dépendant pas du choix de \(Z\), on devra avoir
\[-\Phi=D\log\frac{d\Omega}{d\omega}=D\log\frac{d\Omega'}{d\omega}=D\log\frac{d\Omega''}{d\omega}=\ldots\]
et par conséquent
\[D\log\frac{d\Omega'}{d\Omega}=0,\quad \Delta\log\frac{d\Omega'}{d\Omega}=0,\]
ce qu'il est d'ailleurs aisé de vérifier.

Je dis maintenant que la fonction \(\Phi\) ne peut devenir infinie. En effet, elle ne peut cesser d'être finie que si \(\log\frac{d\Omega}{d\omega}\) est infini, c'est-à-dire si
\[Z=\infty \text{ ou } \frac{df}{dZ'}=0.\]

Mais il faudrait en même temps que
\[\log\frac{d\Omega'}{d\omega}=\infty,\]
ce qui entraînerait
\[Z'=\infty \text{ ou } \frac{df}{dZ}=0.\]

Il n'y a donc de doute que pour les points de la surface de Klein qui correspondent aux points à l'infini ou aux points doubles de la courbe
\[f(Z, Z')=0. \tag{2}\]

Mais il faudrait encore que pour toutes les fonctions \(Z''\) on eût
\[\log\frac{d\Omega'}{d\omega}\Sic{35}=\infty.\]

Or c'est ce qui n'arrive pas, pour un point à l'infini, si l'on fait
\[Z''=\frac{1}{Z},\]
ni pour un point double, si l'on fait
\[Z''=R(Z, Z'),\] \NFolio{PO98}{157}le numérateur et le dénominateur de \(R\) s'annulant à la fois au point double.

\emph{La fonction \(\Phi\) est donc toujours finie.} \Name{c. q. f. d.}

Que dire maintenant de la fonction \(U\).

Si on laisse de côté les points de la surface de Klein qui correspondent à un sommet de deuxième ou de troisième espèce du polygone \(R_0\), on pourra trouver une fonction \(Z''\) telle que
\[u'' \text{ et } \log\frac{d\Omega''}{d\omega}\]
soient finis. La fonction \(U\) est donc finie.

\emph{Si la fonction fuchsienne est de première espèce, la fonction \(U\) sera donc finie sur toute la surface de Klein et elle sera définie par l'équation}
\[DU = 8e^{U} - \Phi. \tag{1}\]

Supposons maintenant que \(a\) soit un sommet de deuxième espèce de \(R_0\) et soient \(A\), \(A'\), \(A''\) les valeurs correspondantes de \(Z\), \(Z'\) et \(Z''\) et \(P\) le point correspondant de la surface de Klein.

Nous pourrons supposer que l'on a choisi la fonction \(Z''\) de telle sorte que
\[\log\frac{d\Omega''}{d\omega}\]
reste fini; alors la différence
\[u'' + \frac{2n-2}{n}\log|Z''-A''|\]
et, par conséquent, la différence
\[U + \frac{2n-2}{n}\log MP\]
resteront finies.

Une observation cependant; lorsque \(Z''\) tend vers \(A''\), l'expression
\[u'' + \frac{2n-2}{n}\log|Z''-A''|\] \NFolio{PO98}{158}tend vers une limite finie et déterminée; mais quand le point \(M\) se rapproche de \(P\), l'expression
\[U + \frac{2n-2}{n}\log MP\]
(à moins que la surface de Klein ne soit isotrope) reste finie, mais ne tend pas vers une limite déterminée; sa limite dépend de la direction de la droite \(MP\). Si \(\rho\) est le rayon d'un cercle très petit situé dans le plan des \(Z''\) et \(\varepsilon\) le diamètre de l'ellipse correspondante de la surface de Klein dont la direction est la même que celle de \(MP\), c'est l'expression
\[U + \frac{2n-2}{2}\Sic{36}\log\frac{\rho.MP}{\varepsilon}\]
qui tend vers une limite déterminée quand \(MP\) tend vers \(0\).

Posons
\[v'' = u'' + \frac{2n-2}{n}\log|Z''-A''|,\]
il viendra
\[\Delta v'' = \Delta u'' = 8e^{u''}\frac{d\Omega''}{d\Omega} = 8e^{v''}|Z''-A''|^{\frac{2-2n}{n}}\frac{d\Omega''}{d\Omega}.\]

On voit que la fonction \(v''\) satisfait à une équation de la forme
\[\Delta v'' = \theta e^{v''}\frac{d\Omega''}{d\Omega},\]
où \(\theta\) est une fonction donnée, constamment positive, mais devenant infinie pour \(Z''=A''\).

Posons maintenant
\[e^{V} = e^{v''}\frac{d\Omega''}{d\omega}.\]

Si nous conservons aux lettres \(\theta\) et \(\Phi\) leur signification
\[\theta = 8|Z''-A''|^{\frac{2-2n}{n}}; \quad \Phi = -D\log\frac{d\Omega''}{d\omega},\]
il viendra
\[DV = \theta e^{V} - \Phi.\]

\NFolio{PO98}{159}Au point \(P\) (correspondant au point \(Z''=A''\)), la fonction \(\theta\) deviendra infinie, mais \(V\) et \(\Phi\) resteront finis.

Envisageons de même un sommet de la troisième espèce; nous choisirons \(u''\) de telle façon que
\[u'' + 2\log|Z''-A''| + 2\log\log|Z''-A''|\]
reste fini et nous poserons
\[\begin{aligned} v'' &= u'' + 2\log|Z''-A''| + 2\log\log|Z''-A''|, \\ \theta &= 8|Z''-A''|^{-2}\log^{-2}|Z''-A''|. \end{aligned}\]

Nous aurons alors
\[\Delta v'' = \Delta u'' + 2\Delta\log\log|Z''-A''| = \frac{d\Omega''}{d\Omega}\left(8e^{u''} - \frac{2}{|Z''-A''|^{2}\log^{2}|Z''-A''|}\right),\]
et si nous posons encore
\[e^{V} = e^{v''}\frac{d\Omega''}{d\omega},\]
il viendra
\[DV = \theta e^{V} - \Phi - \frac{\theta}{4}\frac{d\Omega''}{d\omega}.\]

Nous sommes ainsi conduits à changer la définition de \(U\). Nous poserons
\[U = u + \log\frac{d\Omega}{d\omega} + h,\]
où \(h\) est une fonction uniforme qui reste finie en tous les points de la surface de Klein, sauf aux points qui correspondent à des sommets de deuxième ou de troisième espèce de \(R_0\).

En un sommet de la deuxième espèce, la différence
\[h - \frac{2n-2}{n}\log|Z''-A''|\]
devra rester finie; en un sommet de troisième espèce, la différence
\[h - 2\log|Z''-A''| - 2\log\log|Z''-A''|\]
devra rester finie.

\NFolio{PO98}{160}Nous pourrons toujours choisir la fonction \(h\) de façon à satisfaire à ces conditions et même de telle façon que la fonction \(h\) en dehors des sommets de deuxième et de troisième espèce, et les fonctions
\[h - \frac{2n-2}{n}\log|Z''-A''|; \quad h - 2\log|Z''-A''| - 2\log\log|Z''-A''|\]
dans le voisinage de ces sommets, que ces diverses fonctions, dis-je, aient leurs dérivées de tous les ordres finies et continues.

\emph{Dans ces conditions la fonction \(U\) sera toujours finie et elle satisfera à l'équation}
\[DU = 8e^{U}e^{-h} + D\log\frac{d\Omega}{d\omega} + Dh,\]
ou en posant
\[\theta = 8e^{-h}, \quad -\Phi = D\log\frac{d\Omega}{d\omega} + Dh,\]
\emph{à l'équation}
\[DU = \theta e^{U} - \Phi. \tag{1 \emph{bis}}\]

Les fonctions \(\theta\) et \(\Phi\) sont des fonctions \emph{données;} la première est toujours positive, elle ne peut jamais s'annuler; elle ne peut devenir infinie qu'aux sommets de deuxième et de troisième espèces; la fonction \(\Phi\) ne peut devenir infinie qu'aux sommets de troisième espèce.

Aux sommets de deuxième espèce, \(\theta\) devient infini comme
\[|Z''-A''|^{\frac{2-2n}{n}}.\]

Aux sommets de troisième espèce, \(\theta\) et \(\Phi\) deviennent infinies comme
\[(|Z''-A''|\log|Z''-A''|)^{-2}.\]

\emph{Le rapport}
\[\frac{\Phi}{\theta}\]
\emph{reste donc fini;} la limite de ce rapport est d'ailleurs égale à
\[\frac{1}{4}\frac{d\Omega''}{d\omega};\]
elle est donc positive.

\NFolio{PO98}{161}Ainsi, s'il y a des sommets de troisième espèce, la fonction \(\Phi\) peut devenir infinie, mais infinie positive; elle n'a donc plus de limite supérieure, mais \emph{elle a toujours une limite inférieure.}

\Head{\HeadMark{2-h545}{V. — Maxima et minima}V. --- Maxima et minima.}
La propriété fondamentale de l'expression \(Du\) est la suivante: Si la fonction \(u\) est maxima, \(Du\) est négatif; si la fonction \(u\) est minima, \(Du\) est positif; ce qui signifie, au point de vue physique, qu'un point où la température est maximum peut céder de la chaleur aux points voisins, mais ne peut en recevoir.

Examinons la chose d'un peu plus près, et pour cela reprenons l'équation (3 \emph{bis}) du paragraphe III
\[\int Du d\omega = \int \frac{du}{dn}d\sigma. \tag{3 \emph{bis}}\]

Si au point \(P\) la fonction \(u\) est maximum, dans le voisinage de ce point, les courbes \(u=\text{const.}\) seront de petites courbes fermées s'enveloppant mutuellement et enveloppant le point \(P\).

L'intégrale \(\int \frac{du}{dn}d\sigma\), prise le long d'une de ces petites courbes, sera toujours négative, car \(\frac{du}{dn}\) sera toujours négatif.

L'intégrale \(\int Du d\omega\), étendue à l'aire limitée par une de ces petites courbes, sera donc négative.

Il faut donc qu'à l'intérieur de chacune de ces petites courbes \(u\Sic{37}\) puisse prendre des valeurs négatives et, comme je puis supposer cette courbe aussi voisine du point \(P\) que je le veux, on pourra trouver, aussi près du point \(P\) qu'on le veut, des points où \(Du\) sera négatif.

Si la fonction \(Du\) est continue, elle ne pourra pas être positive en \(P\); elle pourra s'annuler en \(P\), mais à la condition qu'il y ait dans le voisinage de \(P\) des points où elle est négative. Il peut se faire que \(Du\) devienne infinie en \(P\), mais toujours à la condition qu'il y ait dans le voisinage de \(P\) des points où elle soit négative.

\NFolio{PO98}{162}Il convient toutefois de s'assurer que, si \(Du\) devient infini, l'intégrale
\[\int |Du| d\omega\]
reste finie. C'est ce qui arrivera dans le problème qui nous occupe.

Nous avons vu que, aux sommets de la deuxième espèce, \(DU\) devient infini de l'ordre de
\[\frac{1}{MP^{2-\frac{2}{n}}}\]
et aux sommets de la troisième espèce, infini de l'ordre de
\[\frac{1}{MP^{2}\log^{2}MP}.\]

L'intégrale
\[\int |DU| d\omega\]
est du même ordre que
\[\int |DU| MP d(MP),\]
c'est-à-dire que
\[\int \frac{dMP}{MP^{1-\frac{2}{n}}}, \quad \int \frac{dMP}{MP\log^{2}MP},\]
et l'on vérifie aisément que ces deux intégrales sont finies.

Considérons alors l'équation
\[DU = \theta e^{U} - \Phi.\]

Je suppose que \(\theta\) est toujours positif et ne peut s'annuler; je supposerai en outre que \(\theta\) et \(\Phi\) sont toujours finis (c'est ce qui arrive, comme nous l'avons vu, dans le cas des fonctions fuchsiennes de la première espèce).

Enfin, je supposerai d'abord que \(\Phi\) est toujours positif et ne peut s'annuler.

Alors \(\theta\) et \(\Phi\), ne pouvant ni s'annuler, ni devenir infinies, admettront chacune un minimum \(\theta_0\) et \(\Phi_0\) et chacune un maximum \(\theta_1\) et \(\Phi_1\); toutes ces quantités sont positives.

\NFolio{PO98}{163}D'autre part \(U'\Sic{38}\), étant fini, aura un maximum \(U_1\) et un minimum \(U_0\).

Pour le maximum, on aura
\[DU<0\]
et, par conséquent,
\[\theta e^{U_1} - \Phi < 0,\]
ou \emph{a fortiori}
\[\theta_0 e^{U_1} - \Phi_1 < 0.\]

Pour le minimum, on aura
\[DU>0,\]
d'où
\[\theta e^{U_0} - \Phi > 0,\]
ou \emph{a fortiori}
\[\theta_1 e^{U_0} - \Phi_0 > 0.\]

La fonction \(U\) satisfera donc toujours aux inégalités
\[\log\Phi_0 - \log\theta_1 < U < \log\Phi_1 - \log\theta_0. \tag{1}\]

On peut obtenir des limites plus rapprochées en considérant le rapport \(\frac{\Phi}{\theta}\); les inégalités
\[\theta e^{U_1} - \Phi < 0, \quad \theta e^{U_0} - \Phi > 0\]
montrent que \(e^{U}\) reste toujours compris entre le minimum et le maximum de \(\frac{\Phi}{\theta}\).

Ce résultat serait illusoire si \(\Phi\) n'était pas toujours positif.

Supposons maintenant que \(\Phi\) soit\Sic{39} toujours positif, mais qu'on puisse trouver une fonction \(\eta\), telle que
\[\Phi + D\eta\]
soit toujours positif.

Posons alors
\[U = V + \eta;\] \NFolio{PO98}{164}l'équation devient alors
\[DV = \theta e^{\eta}e^{V} - \Phi - D\eta.\]

Les fonctions \(\theta e^{\eta}\), \(\varphi\Sic{40} + D\eta\) étant toujours finies et positives, les résultats précédents peuvent s'appliquer, et l'on voit que \(e^{V}\) reste toujours compris entre le maximum et le minimum de
\[\frac{\Phi + D\eta}{\theta e^{\eta}}.\]

Si donc \(\eta_0\) et \(\eta_1\) sont le minimum et le maximum de \(\eta\), et si \(\zeta_0\) et \(\zeta_1\) sont le minimum et le maximum de
\[\frac{\Phi + D\eta}{\theta},\]
on aura
\[\EqKey{or-eq-569-2}\zeta_0 e^{\eta_0-\eta_1} < e^{U} < \zeta_1 e^{\eta_1-\eta_0}. \tag{2}\]

Si \(\theta\) et \(\Phi\) peuvent devenir infinis, les résultats précédents subsistent-ils? Dans les cas dont nous aurons à nous occuper, \(\theta\) ne pourra devenir infini qu'aux sommets de deuxième et de troisième espèces et \(\Phi\) aux sommets de troisième espèce.

Dans tous les cas, l'expression
\[e^{U} - \frac{\Phi}{\theta}\]
restera finie et déterminée; cette expression devra être négative pour les maxima (sans quoi \(DU\) ne pourrait devenir négatif dans le voisinage du point correspondant au maximum) et positive pour les minima.

Si donc \(\Phi\) est toujours positif, \(e^{U}\) sera toujours compris entre le maximum et le minimum de \(\frac{\Phi}{\theta}\).

Si \(\Phi\) n'est pas toujours positif, mais si \(\Phi + D\eta\) est toujours positif, les inégalités \Go{or-eq-569-2}{(2)} subsisteront.

Envisageons maintenant l'équation
\[\EqKey{or-eq-574-4}DV = \theta e^{U}V - \psi. \tag{4}\]

\NFolio{PO98}{165}Soient \(V_1\) et \(V_0\) le maximum et le minimum de \(V\); on devra avoir
\[\begin{aligned} \theta e^{U}V_1 - \psi &< 0, \\ \theta e^{U}V_0 - \psi &> 0, \end{aligned}\]
ce qui montre que \(V\) reste compris entre le maximum et le minimum du rapport
\[\frac{\psi}{\theta e^{U}}.\]

Comme \(\theta e^{U}\) est essentiellement positif et ne peut s'annuler, ce résultat reste vrai, soit que \(\psi\) soit constamment positif, soit que \(\psi\) puisse changer de signe.

Il reste vrai encore et n'est pas illusoire, quand \(\theta\) et même quand \(\psi\) peuvent devenir infinis pourvu que le rapport \(\frac{\psi}{\theta}\) demeure fini.

Je dis maintenant que l'équation \Go{or-eq-574-4}{(4)} ne peut admettre deux solutions; si elle en admettait deux, \(V\) et \(V'\), la différence \(V-V'\) satisferait à l'équation
\[D(V-V') = \theta e^{U}(V-V').\]

Cette équation est de même forme que \Go{or-eq-574-4}{(4)}, mais \(\psi\) est nul. Sont donc également nulles la limite supérieure et la limite inférieure entre lesquelles peut varier \(V-V'\), d'après ce que nous venons de voir. Donc
\[V-V'=0. \quad \text{\Name{c. q. f. d.}}\]

De même, l'équation
\[DU = \theta e^{U} - \Phi\]
ne peut admettre deux solutions, car si elle en admettait deux, \(U\) et \(U+V\), on aurait
\[DV = \theta e^{U}(e^{V}-1).\]

Si \(V_1\) et \(V_0\) sont le maximum et le minimum de \(V\), on devrait avoir
\[e^{V_1} \leqq 1, \quad e^{V_0} \geqq 1,\]
d'où
\[V_1 \leqq 0, \quad V_0 \geqq 0, \quad V_1 \geqq V \geqq V_0,\] \NFolio{PO98}{166}ce qui entraîne
\[V_1 = V = V_0 = 0. \quad \text{\Name{c. q. f. d.}}\]

\Head{\HeadMark{2-h582}{VI. — L’équation Du=}VI. --- L'équation \(Du=\varphi\).}
Je me propose d'intégrer l'équation
\[\EqKey{or-eq-583-1}Du = \varphi, \tag{1}\]
où \(u\) est la fonction inconnue qui doit être finie et continue ainsi que ses dérivées des deux premiers ordres, et la fonction \(\varphi\) qui est donnée. C'est comme si l'on demandait la température finale de chaque point de la surface, en supposant qu'elle ne cède pas de chaleur au dehors par rayonnement, mais que chaque élément \(d\omega\) de la surface est le siège d'une source de chaleur produisant dans l'unité de temps une quantité de chaleur \(-\varphi d\omega\).

Pour que le problème soit possible, il faut d'abord que
\[\EqKey{or-eq-584-2}\int \varphi d\omega = 0, \tag{2}\]
l'intégrale étant étendue à la surface entière. En effet, nous avons trouvé plus haut
\[\int Du d\omega = 0\]
et, d'ailleurs, l'équilibre thermique n'est évidemment possible que si la quantité \emph{totale} de chaleur fournie par les sources est nulle.

Supposons cette condition remplie. Pour résoudre notre problème, nous allons introduire une fonction qui jouera le même rôle que la fonction de Green dans la théorie du potentiel.

Reprenons la courbe algébrique
\[\EqKey{or-eq-586-3}f(Z,Z') = 0, \tag{3}\]
qui est la même que la courbe \Go{or-eq-584-2}{(2)} des paragraphes précédents.

\NFolio{PO98}{167}Considérons l'intégrale abélienne
\[\EqKey{or-eq-587-4}J = \int R(Z,Z') dZ, \tag{4}\]
où \(R\) est une fonction rationnelle de \(Z\) et de \(Z'\).

Soient alors
\[\begin{aligned} &(Z=Z_0, Z'=Z_0'), \quad (Z=Z_1, Z'=Z_1'), \\ &(Z=U_0, Z'=U_0'), \quad (Z=U_1, Z'=U_1') \end{aligned}\]
quatre points analytiques pris sur la courbe \Go{or-eq-586-3}{(3)}. Les deux premiers \((Z_0,Z_0')\), \((Z_1,Z_1')\) seront les limites inférieure et supérieure de l'intégrale \Go{or-eq-587-4}{(4)}.

Cette intégrale elle-même sera une intégrale abélienne de la troisième espèce admettant pour points singuliers logarithmiques les deux points analytiques \((U_0,U_0')\), \((U_1,U_1')\).

Donc, sauf aux points analytiques \((U_0,U_0')\), \((U_1,U_1')\), la fonction \(J\) sera holomorphe; dans le voisinage de \((U_0,U_0')\), la différence
\[J + \log(Z_1-U_0) - \log(Z_0-U_0)\]
et, dans le voisinage de \((U_1,U_1')\), la différence
\[J - \log(Z_1-U_1) + \log(Z_0-U_1)\]
seront holomorphes en \(Z_1\) et \(Z_0\).

Pour achever de définir l'intégrale \Go{or-eq-587-4}{(4)}, nous supposerons que les parties réelles de ses \(2p\) périodes cycliques sont nulles.

L'intégrale \(J\) ne change pas quand on permute les deux points analytiques
\[(Z_0,Z_0'), \quad (Z_1,Z_1')\]
avec les deux points analytiques
\[(U_0,U_0'), \quad (U_1,U_1').\]

C'est le résultat bien connu dans la théorie des fonctions abéliennes sous le nom de \emph{Vertauschung von Parameter und Argument.}

\NFolio{PO98}{168}Je désignerai par \(M\), \(P\), \(M_1\), \(P_1\) les points de la surface de Klein qui correspondent aux quatre points analytiques
\[(Z_1,Z_1'), \quad (Z_0,Z_0'), \quad (U_1,U_1'), \quad (U_0,U_0'),\]
et par
\[G(M,P;M_1,P_1)\]
la partie réelle de l'intégrale \(J\).

On voit que
\[G, \quad G + \log\left|\frac{Z_1-U_0}{Z_0-U_0}\right|, \quad G - \log\left|\frac{Z_1-U_1}{Z_0-U_1}\right|\]
seront des fonctions harmoniques de \(X\) et \(Y\) (si l'on pose \(Z_1=X+iY\)), la première pour tous les points analytiques sauf pour \(U_0\) et \(U_1\), la seconde dans le voisinage de \(U_0\), la troisième dans le voisinage de \(U_1\).

Observons enfin que la définition précédente devrait être modifiée si l'un de nos quatre points analytiques venait en un point de la courbe \Go{or-eq-586-3}{(3)} où
\[\frac{df}{dZ'} = 0, \quad \frac{df}{dZ} = 0\Sic{41}:\]
il conviendrait de remplacer alors par la fonction \(Z'\) la fonction \(Z\) qui joue le rôle prépondérant dans notre définition; ou bien encore si l'un des quatre points analytiques venait en un point double de la courbe \Go{or-eq-586-3}{(3)}; il faudrait remplacer \(Z\) par
\[Z'' = \frac{P(Z,Z')}{Q(Z,Z')},\]
\(P\) et \(Q\) étant deux polynomes entiers s'annulant tous deux au point double.

Soient \(d\omega\) et \(d\omega_1\) deux éléments quelconques de la surface de Klein; soient \(M\) et \(M_1\) les centres de gravité de ces éléments; soient \(P\) et \(P_1\) deux points \emph{fixes} quelconques sur la surface de Klein. Soit \(\varphi_1\) une fonction quelconque des coordonnées du point \(M_1\).

Considérons l'intégrale
\[v = \int G(M,P;M_1,P_1)\varphi_1 d\omega_1, \tag{5}\] \NFolio{PO98}{169}étendue à tous les éléments \(d\omega_1\) de la surface de Klein. C'est une fonction des coordonnées du point \(M\).

Je dis d'abord que cette intégrale est finie, si la fonction \(\varphi_1\) est finie elle-même. Et, en effet, la fonction \(G\) ne peut devenir infinie que si le point \(M_1\) vient en \(M\) ou en \(P\) (elle s'annule si \(M\) se confond avec \(P\) et, par conséquent aussi, à cause de la Vertauschung, si \(M_1\) se confond avec \(P_1\)); mais si \(M_1\) vient en \(M\) ou en \(P\) la fonction \(G\) devient infinie logarithmiquement, de sorte que notre intégrale reste finie et déterminée.

Pour pousser l'étude plus loin, je divise la surface de Klein en deux régions, l'une \(S'\) réduite à une petite calotte entourant le point \(M\), l'autre \(S''\) comprenant le reste de la surface et je pose
\[v = v' + v'',\]
\(v'\) et \(v''\) représentant la même intégrale étendue respectivement à \(S'\) et \(S''\).

Je suppose que le point \(M\) ne se confond ni avec \(P\) ni avec \(P_1\).

Considérons d'abord l'intégrale \(v''\); si \(M_1\) reste dans la région \(S''\) qui ne contient pas le point \(M\), les trois distances \(MM_1\), \(MP\), \(MP_1\) restent finies et l'on peut assigner une limite supérieure à la fonction \(G\) et à chacune de ses dérivées.

L'intégrale
\[\int H\varphi_1 d\omega_1,\]
où \(H\) est une dérivée quelconque de \(G\) est non seulement finie, mais \emph{uniformément} convergente. Nous pouvons donc appliquer le procédé de la différentiation sous le signe \(\int\) et nous voyons d'abord que toutes les dérivées de \(v''\) sont finies.

Il vient ensuite
\[Dv'' = \int DG \varphi_1 d\omega_1 = 0,\]
puisque
\[DG = 0.\]

Considérons maintenant \(v'\); la portion \(S'\) de la surface étant très \NFolio{PO98}{170}petite pourra être représentée d'une façon univoque sur le plan des \(Z\) et nous aurons
\[v' = \int G\varphi_1\frac{d\omega_1}{d\Omega_1}d\Omega_1,\]
\(d\Omega_1\) étant l'aire de l'élément du plan des \(Z\) correspondant à l'élément \(d\omega_1\) de la surface de Klein et l'intégration étant étendue à tous les éléments \(d\Omega_1\) de la portion du plan des \(Z\) qui correspond à la région \(S'\).

Mais on a
\[G = \log|Z_1-U_1| + H,\]
\(H\) étant une fonction harmonique de \(X\) et de \(Y\).

Nous aurons alors
\[\begin{aligned} v' &= v_1' + v_2', \\ v_1' &= \int \log|Z_1-U_1|\varphi_1\frac{d\omega_1}{d\Omega_1}d\Omega_1, \\ v_2' &= \int H\varphi_1\frac{d\omega_1}{d\Omega_1}d\Omega_1. \end{aligned}\]

Nous voyons d'abord que l'on peut appliquer à l'intégrale \(v_2'\) le procédé de la différentiation sous le signe \(\int\), de sorte que toutes les dérivées de \(v_2'\) sont finies; d'ailleurs on a
\[\Delta v_2' = \int \Delta H\varphi_1\frac{d\omega_1}{d\Omega_1}d\Omega_1 = 0,\]
d'où
\[Dv_2' = 0.\]

Ensuite les propriétés du potentiel logarithmique nous apprennent:

1° Que \(v_1'\) est fini ainsi que ses dérivées des \(K\) premiers ordres, si \(\varphi_1\) est fini ainsi que ses dérivées des \(K-1\) premiers ordres;

2° Que
\[\Delta v_1' = -2\pi\varphi\frac{d\omega}{d\Omega},\]
\(\varphi\) et \(\frac{d\omega}{d\Omega}\) représentant les valeurs que prennent \(\varphi_1\) et \(\frac{d\omega_1}{d\Omega_1}\) quand le \NFolio{PO98}{171}point \(M_1\) vient en \(M\). On en conclut
\[Dv_1' = -2\pi\varphi.\]

En résumé, \(v\) est fini ainsi que ses dérivées des \(K\) premiers ordres si \(\varphi\) est fini ainsi que ses dérivées des \(K-1\) premiers ordres, et l'on a
\[Dv = -2\pi\varphi.\]

J'ai supposé que \(M\) ne se confondait ni avec \(P\), ni avec \(P_1\).

Si \(M\) se confond avec \(P\), \(G\) et \(v\) s'annulent.

Il me reste à faire voir qu'aucune singularité ne se présente quand \(M\) se confond avec \(P_1\), et pour cela je vais montrer que l'intégrale \(v\) ne dépend pas de la position du point \(P_1\).

Si nous remplaçons \(P_1\) par un autre point \(P_2\), \(v\) se change en
\[\int G(M,P;M_1,P_2)\varphi_1 d\omega_1.\]

Puisque
\[G(M,P;M_1,P_1) = G(M,P;M_1,P_2) - G(M,P;P_1,P_2),\]
je vois que \(v\) a augmenté de
\[\int G(M,P;P_1,P_2)\varphi_1 d\omega_1 = G(M,P;P_1,P_2)\int \varphi_1 d\omega_1.\]

Or, cette expression est nulle à cause de la relation \Go{or-eq-584-2}{(2)}. Donc, \(v\) n'a pas changé. \Name{c. q. f. d.}

\emph{En résumé, la solution de l'équation} \Go{or-eq-583-1}{(1)} \emph{nous est donnée par la formule}
\[\EqKey{or-eq-619-6}u = -\frac{1}{2\pi}\int G(M,P;M_1,P_1)\varphi_1 d\omega_1. \tag{6}\]

La solution donnée par l'équation \Go{or-eq-619-6}{(6)} n'est pas unique; on peut évidemment y ajouter une constante arbitraire; à part cela, il n'y en a pas d'autre.

\NFolio{PO98}{172}Ce qui caractérise la solution particulière \Go{or-eq-619-6}{(6)}, c'est qu'elle s'annule au point \(P\).

La solution \Go{or-eq-619-6}{(6)} satisfait à une inégalité qui nous sera utile dans la suite.

Soient \(\eta\) une fonction quelconque, toujours positive, et \(\eta_1\) la valeur de cette fonction au point \(M_1\). Soient
\[\varphi = \psi\eta, \quad \varphi_1 = \psi_1\eta_1.\]

On aura évidemment
\[|u| < (\text{max. de } |\psi|)\int \frac{|G|\eta_1 d\omega_1}{2\pi}.\]

L'intégrale
\[\int \frac{|G|\eta_1 d\omega_1}{2\pi}\]
est une fonction de \(M\); la fonction sous le signe \(\int\) ne peut devenir infinie que dans trois cas: 1° si le point \(M\) vient en \(M_1\); 2° si la fonction \(\eta_1\) devient infinie; 3° si le point \(M\) vient en \(P_1\).

Afin d'exclure ce troisième cas, je décrirai autour de \(P_1\) une petite courbe fermée et je supposerai que le point \(M\) ne pénètre pas à l'intérieur de cette courbe fermée.

Lorsque le point \(M\) est voisin de \(M_1\), la fonction \(G\) devient infinie de l'ordre de \(\log MM_1\); en outre, je supposerai que la fonction \(\eta_1\) devient infinie en certains points \(A\) qui correspondront aux sommets de la deuxième espèce, et cela infinie de l'ordre de \(M_1A^{\frac{2-2n}{n}}\); je suppose qu'il n'y ait pas de sommets de la troisième espèce et qu'en tous les autres points la fonction \(\eta_1\) soit finie.

Alors l'intégrale
\[\int \frac{|G|\eta_1 d\omega_1}{2\pi}\]
est finie et même converge uniformément. Et, en effet, dans le cas le plus défavorable, c'est-à-dire si le point \(M\) coïncide avec un point \(A\) et si \(M_1\) est très voisin de \(M\), la fonction sous le signe \(\int\) sera infinie de \NFolio{PO98}{173}l'ordre de
\[MM_1^{\frac{2-2n}{n}}\log MM_1,\]
et l'intégrale ne deviendra pas infinie. Nous pouvons donc assigner à cette intégrale une limite \(\beta'\) et écrire
\[|u| < \beta'(\text{max. de } |\psi|). \tag{7}\]

Cette inégalité est vraie pourvu que \(M\) ne pénètre pas à l'intérieur de la courbe qui entoure le point \(P_1\).

Mais nous avons vu que \(u\) ne dépend pas de la position du point \(P_1\) et ne change pas quand \(P_1\) vient en \(P_2\); nous aurons donc
\[|u| < \beta''(\text{max. de } |\psi|), \tag{7 \emph{bis}}\]
pourvu que \(M\) ne pénètre pas à l'intérieur d'une petite courbe entourant \(P_2\).

Si, alors, \(\beta\) est le plus grand des deux nombres \(\beta'\) et \(\beta''\), nous aurons
\[\EqKey{or-eq-631-8}|u| < \beta(\text{max. de } |\psi|), \tag{8}\]
quelle que soit la position du point \(M\).

Ce résultat est vrai pourvu que la fonction \(\eta\) ne devienne jamais infinie que d'ordre \(2-\frac{2}{n}<2\).

\emph{C'est une condition à laquelle satisfait la fonction \(\theta e^{U}\) quand il n'y a pas de sommet de troisième espèce.}

\Head{\HeadMark{2-h634}{VII. — L’équation Du=-}VII. --- L'équation \(Du=\eta u-\varphi\).}
Considérons l'équation
\[\EqKey{or-eq-635-1}Du = \lambda\eta u - \varphi - \lambda\psi. \tag{1}\]

Je supposerai la solution développable suivant les puissances de \(\lambda\) et je la mettrai sous la forme
\[u = (u_0+c_0) + \lambda(u_1+c_1) + \lambda^{2}(u_2+c_2) + \ldots.\]

\NFolio{PO98}{174}Les \(c_k\) sont des constantes et les \(u_k\) s'annulent au point \(P\).

J'aurai la suite d'équations
\[\EqKey{or-eq-638-2}\left\{\begin{aligned} Du_0 &= -\varphi, \\ Du_1 &= \eta(u_0+c_0) - \psi, \\ Du_2 &= \eta(u_1+c_1), \\ Du_3 &= \eta(u_2+c_2), \\ \hdotsfor{2} \end{aligned}\right. \tag{2}\]

Pour que la solution soit possible, nous devrons avoir
\[0 = \int \varphi d\omega = \int [\eta(u_0+c_0)-\psi] d\omega = \int \eta(u_1+c_1) d\omega = \ldots,\]
ce qui nous donne la suite d'équations
\[\EqKey{or-eq-639-3}\left\{\begin{aligned} c_0\int \eta d\omega &= \int \psi d\omega - \int \eta u_0 d\omega, \\ c_1\int \eta d\omega &= -\int \eta u_1 d\omega, \\ c_2\int \eta d\omega &= -\int \eta u_2 d\omega, \\ \hdotsfor{2} \end{aligned}\right. \tag{3}\]

Si ces conditions sont supposées remplies, la formule \Go{or-eq-619-6}{(6)} du paragraphe précédent nous permettra de calculer \(u_0\), \(u_1\), \(\ldots\).

Ainsi, pourvu que l'on ait
\[\int \varphi d\omega = 0,\]
nous pourrons calculer successivement, par les équations \Go{or-eq-638-2}{(2)} et \Go{or-eq-639-3}{(3)}, d'abord \(u_0\), puis \(c_0\), \(u_1\), \(c_1\), \(u_2\), \(c_2\), \(\ldots\).

Soient \(\gamma_1\), \(\gamma_2\), \(\ldots\) les maxima de \(|u_1|\), \(|u_2|\), \(\ldots\).

\emph{Si la fonction \(\eta\) est supposée toujours positive,} on aura
\[|c_1|\int \eta d\omega < \int \eta|u_1| d\omega < \gamma_1\int \eta d\omega,\] \NFolio{PO98}{175}d'où
\[|c_1| < \gamma_1,\]
et, de même,
\[|c_2| < \gamma_2, \quad |c_3| < \gamma_3, \quad \ldots.\]

L'inégalité \Go{or-eq-631-8}{(8)} du paragraphe précédent nous donnera ensuite
\[\gamma_2 < \beta(\text{max. de } |u_1+c_1|) < 2\beta\gamma_1\]
et, de même,
\[\gamma_3 < 2\beta\gamma_2, \quad \gamma_4 < 2\beta\gamma_3, \quad \ldots.\]

La série
\[\sum \lambda^{k}\gamma_k\]
converge donc, pourvu que
\[2\beta\lambda < 1;\]
et par conséquent, à cette condition, la série
\[\EqKey{or-eq-645-4}\sum \lambda^{k}(u_k+c_k) \tag{4}\]
converge uniformément.

Si \(u\) est la somme de cette série, \(u\) sera donc une fonction finie et continue des coordonnées de \(M\).

Nous aurons, d'autre part (puisque la série converge uniformément),
\[\int \eta u d\omega = \int \eta(u_0+c_0) d\omega + \lambda\int \eta(u_1+c_1) d\omega + \ldots = 0\Sic{42}.\]

Nous pourrons alors, par la formule \Go{or-eq-619-6}{(6)} du paragraphe précédent, trouver une fonction \(v\) qui satisfasse à l'équation
\[Dv = \lambda\eta u - \varphi - \lambda\psi.\]

Je dis que cette fonction \(v\) est identique à \(u\).

Posons, en effet,
\[\begin{aligned} u &= (u_0+c_0) + \lambda(u_1+c_1) + \ldots + \lambda^{n}(u_n+c_n) + R_n, \\ v &= (u_0+c_0) + \lambda(u_1+c_1) + \ldots + \lambda^{n+1}(u_{n+1}+c_{n+1}) + S_n; \end{aligned}\] \NFolio{PO98}{176}il viendra
\[DS_n = \lambda\eta R_n.\]

La série (4) convergeant uniformément, nous aurons
\[|R_n| < K(2\lambda\beta)^{n},\]
\(K\) étant une constante assignable; on conclut
\[|S_n| < K(2\lambda\beta)^{n+1}.\]

Quand \(n\) croît indéfiniment \((2\lambda\beta)^{n}\) et, par conséquent, \(|R_n|\) et \(|S_n|\) tendent vers zéro. La différence \(u-v\) est égale à
\[u-v = R_n - S_n - \lambda^{n+1}(u_{n+1}+c_{n+1}) < |R_n| + |S_n| + 2\lambda^{n+1}\gamma_{n+1}.\]

Elle tend donc vers zéro quand \(n\) croît indéfiniment et, comme elle ne dépend pas de \(n\), elle est nulle. Donc \(u=v\). Donc \(u\) satisfait à l'équation
\[Du = \lambda\eta u - \varphi - \lambda\psi. \quad \text{\Name{c. q. f. d.}}\]

Cette démonstration suppose que \(\eta\), \(\varphi\), \(\psi\) restent finis ou ne peuvent devenir infinis qu'en certains points (qui correspondraient aux sommets de la deuxième espèce) et \emph{seulement infinis d'ordre} \(2-\frac{2}{n}<2\).

Je terminerai par la remarque suivante:

Si, dans une certaine région de la surface de Klein, \(\eta\), \(\varphi\) et \(\psi\) sont finies ainsi que toutes leurs dérivées, il en sera de même de \(u\).

Soit, en effet, \(Dv=\theta\), équation qu'on peut intégrer par la formule \Go{or-eq-619-6}{(6)} du paragraphe précédent.

Nous avons vu que, si dans une certaine région \(\theta\) est finie ainsi que ses dérivées des \(K\) premiers ordres, \(v\) sera finie ainsi que ses dérivées des \(K+1\) premiers ordres.

Appliquons ce résultat à l'équation
\[Du = \lambda\eta u - \lambda\varphi\Sic{43} - \lambda\psi.\]

Comme \(u\) est fini, le second membre est fini; donc \(u\) est fini ainsi \NFolio{PO98}{177}que ses dérivées du premier ordre; donc le second membre est fini ainsi que ses dérivées du premier ordre; donc \(u\) est fini ainsi que ses dérivées des deux premiers ordres, et ainsi de suite\(\ldots\) \Name{c. q. f. d.}

Supposons maintenant que l'on sache intégrer l'équation
\[\EqKey{or-eq-661-5}Du = \eta u - \varphi, \tag{5}\]
et proposons-nous d'intégrer
\[\EqKey{or-eq-661-6}Du = (\eta+\lambda\eta')u - \varphi. \tag{6}\]

Les deux fonctions \(\eta\) et \(\eta'\) sont supposées toujours positives.

Soit
\[u = u_0 + \lambda u_1 + \lambda^{2}u_2 + \ldots;\]
l'équation \Go{or-eq-661-6}{(6)} nous donnera la suite d'équations
\[\EqKey{or-eq-663-7}\left\{\begin{aligned} Du_0 &= \eta u_0 - \varphi, \\ Du_1 &= \eta u_1 + \eta' u_0, \\ Du_2 &= \eta u_2 + \eta' u_1, \\ \hdotsfor{2} \end{aligned}\right. \tag{7}\]

Les équations \Go{or-eq-663-7}{(7)} étant de la forme \Go{or-eq-661-5}{(5)}, nous saurons les intégrer et elles nous donneront successivement \(u_0\), \(u_1\), \(u_2\), \(\ldots\).

Les principes du paragraphe V nous donnent les inégalités suivantes:
\[\begin{aligned} |u_0| &< \text{max. de } \left|\frac{\varphi}{\eta}\right|, \\ |u_1| &< \text{max. de } \left|\frac{\eta' u_0}{\eta}\right|, \\ |u_2| &< \text{max. de } \left|\frac{\eta' u_1}{\eta}\right|, \\ \hdotsfor{2} \end{aligned}\]

Soient alors \(\gamma_k\) le maximum de \(|u_k|\) et \(\beta\) celui de \(\left|\frac{\eta'}{\eta}\right|\), il viendra
\[\gamma_1 < \beta\gamma_0, \quad \gamma_2 < \beta\gamma_1, \quad \ldots.\]

\NFolio{PO98}{178}Donc la série
\[\EqKey{or-eq-667-8}u_0 + \lambda u_1 + \lambda^{2}u_2 + \ldots \tag{8}\]
converge uniformément pourvu que
\[|\lambda\beta| < 1.\]

J'ai supposé plus haut que nous savions intégrer l'équation \Go{or-eq-661-5}{(5)}; je précise cette hypothèse en disant que nous savons l'intégrer quelle que soit la fonction \(\varphi\), pourvu que le rapport \(\left|\frac{\varphi}{\eta}\right|\) soit limité. J'ai supposé aussi plus haut que le rapport \(\left|\frac{\eta'}{\eta}\right|\) a une limite supérieure, et c'est cette limite supérieure que j'ai appelée \(\beta\).

Soit alors \(u\) la somme de la série (8); cette somme est finie; nous savons alors intégrer l'équation
\[Dv = \eta v + \lambda\eta' u - \varphi,\]
puisque le rapport
\[\left|\frac{\lambda\eta' u - \varphi}{\eta}\right|\]
est limité.

Je dis que l'intégrale \(v\) de cette équation est précisément égale à \(u\).

Soient, en effet,
\[\begin{aligned} u &= u_0 + \lambda u_1 + \ldots + \lambda^{n}u_n + R_n, \\ v &= u_0 + \lambda u_1 + \ldots + \lambda^{n+1}u_{n+1} + S_n, \end{aligned}\]
on aura
\[DS_n = \eta S_n + \lambda\eta' R_n.\]

Or
\[|R_n| < K(\lambda\beta)^{n}, \quad K \text{ étant une constante.}\]

Les principes du paragraphe V donnent ensuite
\[|S_n| < \text{max. de } \left|\frac{\lambda\eta' R_n}{\eta}\right| < K(\lambda\beta)^{n+1}.\]

\NFolio{PO98}{179}Donc la différence
\[u - v = R_n - S_n - \lambda^{n+1}u_{n+1}\]
tend vers zéro quand \(n\) tend vers l'\(\infty\); elle est donc nulle, et \(u=v\).

\Right{\Name{c. q. f. d.}}
On démontrerait ensuite comme plus haut que si, dans une certaine région, \(\eta\), \(\varphi\) et \(\eta'\) sont finies ainsi que toutes leurs dérivées, il en est de même de \(u\).

Considérons maintenant l'équation
\[\EqKey{or-eq-677-9}Du = \eta u - \varphi, \tag{9}\]
et posons
\[\begin{gathered} \lambda_1 + \lambda_2 + \ldots + \lambda_p = 1, \\ \varphi = \varphi_1 + \lambda_1\psi_1. \end{gathered}\]

Les \(\lambda\) sont des constantes positives; la fonction \(\varphi_1\) est assujettie à la condition unique
\[\int \varphi_1 d\omega = 0,\]
mais elle est d'ailleurs arbitraire.

Nous allons intégrer successivement les équations
\[\EqKey{or-eq-679-10}\left\{\begin{aligned} Du &= \lambda_1\eta u - \varphi_1 - \lambda_1\psi_1, \\ Du &= \lambda_1\eta u + \lambda_2\eta u - \varphi, \\ Du &= (\lambda_1+\lambda_2)\eta u + \lambda_3\eta u - \varphi, \\ \hdotsfor{2}, \\ Du &= (\lambda_1+\lambda_2+\ldots+\lambda_{p-1})\eta u + \lambda_p\eta u - \varphi. \end{aligned}\right. \tag{10}\]

La première équation \Go{or-eq-679-10}{(10)} est de la forme \Go{or-eq-635-1}{(1)}; nous saurons donc l'intégrer, pourvu que
\[\lambda_1 < \frac{1}{2\beta},\] \NFolio{PO98}{180}\(\beta\) étant la quantité qui figure dans l'inégalité \Go{or-eq-667-8}{(8)} du paragraphe précédent.

Les autres équations \Go{or-eq-679-10}{(10)} sont de la forme \Go{or-eq-661-6}{(6)}; on les rend identiques à l'équation \Go{or-eq-661-6}{(6)} en changeant
\[\begin{array}{rlll} \lambda_1\eta \text{ en } \eta, & \eta \text{ en } \eta', & \lambda_2 \text{ en } \lambda, & \text{pour la } 2^{\text{e}} \text{ équation (10),} \\ (\lambda_1+\lambda_2)\eta \text{ en } \eta, & \eta \text{ en } \eta', & \lambda_3 \text{ en } \lambda, & \text{pour la } 3^{\text{e}} \text{ équation (10),} \\ \ldots & \ldots & \ldots & \ldots, \\ (\lambda_1+\lambda_2+\ldots+\lambda_{p-1})\eta \text{ en } \eta; & \eta \text{ en } \eta', & \lambda_p \text{ en } \lambda, & \text{pour la } p^{\text{ième}} \text{ équation (10).} \end{array}\]

Nous saurons donc intégrer \emph{successivement} ces équations \Go{or-eq-679-10}{(10)}, pourvu que
\[\lambda_2 < \frac{1}{\text{max de } \frac{\eta}{\lambda_1\eta}}, \quad \lambda_3 < \frac{1}{\text{max de } \frac{\eta}{(\lambda_1+\lambda_2)\eta}}, \quad \ldots,\]
ou
\[\lambda_2 < \lambda_1, \quad \lambda_3 < \lambda_1+\lambda_2, \quad \ldots, \quad \lambda_p < \lambda_1+\lambda_2+\ldots+\lambda_{p-1}.\]

Or, nous pouvons toujours satisfaire à ces conditions et aux relations
\[\lambda_1 + \lambda_2 + \ldots + \lambda_p = 1, \quad \lambda_1 < \frac{1}{2\beta},\]
en choisissant l'entier \(p\) assez grand.

\emph{Donc nous saurons intégrer l'équation} \Go{or-eq-677-9}{(9)}, \emph{pourvu que:}

1° \emph{Le rapport \(\left|\frac{\varphi}{\eta}\right|\) soit limité;}

2° \emph{Que \(\eta\) soit toujours positif et ne s'annule pas;}

3° \emph{Que \(\eta\) soit partout fini ou ne puisse devenir infini qu'en un nombre limité de points} (correspondant aux sommets de deuxième espèce) \emph{et seulement d'ordre} \(2-\frac{2}{n}<2\).

L'intégrale \(u\) est partout finie et continue.

Si, dans une certaine région, les fonctions données \(\eta\) et \(\varphi\) sont finies ainsi que toutes leurs dérivées, il en sera de même de \(u\).

\NFolio{PO98}{181}\Head{\HeadMark{2-h690}{VIII. — Extension aux sommets de troisième espèce}VIII. --- Extension aux sommets de troisième espèce.}
Les résultats précédents s'appliquent, pourvu que la fonction \(\eta\) ne devienne infinie qu'en un nombre limité de points et seulement d'ordre \(2-\frac{2}{n}<2\).

C'est la condition à laquelle satisfait la fonction \(\theta e^{U}\), s'il n'y a pas de sommets de troisième espèce. Mais aux sommets de troisième espèce, cette fonction \(\theta e^{U}\) devient infinie de la même manière que
\[\frac{1}{x^{2}\log^{2}x}\]
devient infini pour \(x=0\).

Nous sommes donc conduits à examiner ce qui se passe quand, en certains points (sommets de troisième espèce), la fonction \(\eta\) devient infinie et cela de telle sorte que le produit
\[\eta\overline{MK}^{2}\log^{2}\overline{MK}\]
tende vers une limite finie et déterminée quand le point \(M\) se rapproche indéfiniment du sommet de troisième espèce \(K\).

Dans ce cas, l'intégrale
\[\int \frac{|G|\eta_1 d\omega_1}{2\pi},\]
considérée à la fin du paragraphe VI, n'est pas finie quand le point \(M\) vient en \(K\); on ne peut donc pas lui assigner une limite supérieure \(\beta'\); on ne peut donc plus écrire l'inégalité \Go{or-eq-667-8}{(8)} du paragraphe VI.

Si alors nous reprenons les équations \Go{or-eq-635-1}{(1)}, \Go{or-eq-638-2}{(2)} et \Go{or-eq-639-3}{(3)} du paragraphe VII, nous pouvons encore former les fonctions \(u_0\), \(u_1\), \(u_2\), etc.; mais nous ne pouvons plus écrire les inégalités
\[\gamma_3 < 2\beta\gamma_2, \quad \gamma_4 < 2\beta\gamma_3, \quad \ldots,\]
ni, par conséquent, affirmer que la série
\[S = \sum \lambda^{k}(u_k+c_k)\]
converge.

\NFolio{PO98}{182}D'ailleurs, il est aisé de voir que
\[u_1, \quad u_2, \quad u_3, \quad \ldots\]
deviennent infinies au sommet de troisième espèce \(K\) et infinies respectivement du même ordre de grandeur que
\[\log\log MK, \quad \log^{2}\log MK, \quad \log^{3}\log MK, \quad \ldots.\]

Néanmoins, nous verrons plus tard que la série \(S\) converge en tous les points de la surface de Klein, sauf aux sommets de troisième espèce, et que la somme de cette série tend vers une limite finie et déterminée quand le point \(M\) se rapproche de l'un de ces sommets.

On pourrait dire, dans un langage abrégé mais peu correct, qu'aux sommets de troisième espèce la somme de la série est finie, bien que chacun des termes soit infini.

Un exemple simple fera mieux comprendre ma pensée.

Soit \(\lambda\) un nombre positif, et considérons la fonction \(x^{\lambda}\); nous pouvons la développer suivant les puissances de \(\lambda\) et écrire
\[x^{\lambda} = 1 + \frac{\lambda\log x}{1} + \frac{\lambda^{2}\log^{2}x}{1.2} + \ldots + \frac{\lambda^{n}\log^{n}x}{1.2\ldots n}\Sic{44}.\]

Chacun des termes devient infini pour \(x=0\), mais la somme de la série \(x^{\lambda}\) reste finie.

On pourra donc encore intégrer l'équation \Go{or-eq-635-1}{(1)} du paragraphe VII.

Mais, pour établir toutes ces propositions, nous rencontrerons bien des difficultés. Ces mêmes difficultés, non encore surmontées, se retrouvent dans la méthode de M. Picard et dans toutes les méthodes d'approximations successives.

Pour en triompher, nous allons procéder par étapes.

Supposons d'abord qu'il n'y ait qu'un seul sommet de troisième espèce, que nous appellerons \(K\), et proposons-nous d'intégrer l'équation
\[\EqKey{or-eq-705-1}Du = \zeta\varphi. \tag{1}\]

Dans cette équation, \(\zeta\) et \(\varphi\) sont deux fonctions données et la dernière \NFolio{PO98}{183}est partout finie. Quant à \(\zeta\) elle est partout positive et elle est finie, sauf au point \(K\) où elle est infinie comme
\[\frac{1}{MK^{2}\log^{3}MK},\]
aux sommets de deuxième espèce, s'il y en a, où elle devient infinie comme \(\eta\) et au point \(P_1\) où elle pourra devenir infinie comme \(\log MP_1\).

La solution de l'équation \Go{or-eq-705-1}{(1)} nous sera donnée par la formule
\[u = \int \zeta_1\varphi_1 G(M,K;M_1,P_1) d\omega_1,\]
analogue à la formule \Go{or-eq-661-6}{(6)} du paragraphe VI.

Cela s'établirait par des raisonnements tout à fait analogues à ceux du paragraphe VI, mais qu'il est inutile de répéter ici.

Remarquons toutefois que la condition
\[\int \zeta\varphi d\omega = 0\]
n'est plus ici nécessaire puisque la fonction \(u\) peut devenir infinie pour \(M=P_1\).

Cela posé, on a évidemment
\[|u| < \gamma\int \zeta_1|G(M,K;M_1,P_1)| d\omega_1.\]

Étudions l'intégrale \(\int \zeta_1|G(M,K;M_1,P_1)| d\omega_1\).

C'est une fonction des coordonnées du point \(M\) qui ne peut présenter de singularité que quand le point \(M\) vient en \(K\) ou en \(P_1\).

Qu'arrive-t-il d'abord quand \(M\) est voisin de \(K\)? Partageons la surface de Klein en deux parties par une petite courbe fermée entourant le point \(K\).

Nous aurons d'abord la région \(S\) extérieure à la petite courbe fermée; la portion correspondante de l'intégrale sera très petite de l'ordre de \(MK\).

Considérons maintenant la région \(S'\) intérieure à cette petite courbe; \NFolio{PO98}{184}si les deux points \(M\) et \(M_1\) sont dans cette région, \(G\) sera de même ordre de grandeur que
\[\log\frac{MM_1.KP_1}{MP_1.KM_1}\]
ou que
\[\log\frac{MM_1}{KM_1},\]
c'est-à-dire qu'on pourra trouver une quantité \(\beta\) telle que
\[\begin{gathered} \Sic{45}\zeta_1 < \beta'\frac{1}{KM_1^{2}|\log^{3}KM_1|}, \\ d\omega_1 < \beta'' KM_1 d(KM_1) d\varepsilon, \end{gathered}\]
\(\varepsilon\) étant l'angle de \(KM_1\) et de \(KM\).

Si donc nous posons, pour abréger,
\[\begin{gathered} KM_1 = \rho, \quad KM = r, \\ MM_1 = \delta = \sqrt{r^{2}+\rho^{2}-2r\rho\cos\varepsilon}, \quad b = \beta\beta'\beta'\Sic{46}. \end{gathered}\]
notre intégrale sera plus petite que
\[b\int \left|\log\frac{\delta}{\rho}\right|\frac{d\rho d\varepsilon}{\rho|\log^{3}\rho|}.\]

Nous supposerons que notre petite courbe fermée a pour équation
\[\rho = R,\]
c'est-à-dire qu'elle est l'intersection de la surface de Klein avec une sphère de rayon \(R\) ayant son centre en \(K\).

L'intégrale doit alors être prise entre les limites \(0\) et \(2\pi\) pour \(\varepsilon\), \(0\) et \(R\) pour \(\rho\); si l'on considère \(\rho\) et \(\varepsilon\) comme les coordonnées polaires d'un point dans un plan, point que nous appellerons encore \(M_1\), l'intégrale\Sic{47} à l'intérieur d'un cercle de rayon \(1\Sic{48}\), et dont le centre pourra être encore désigné par \(K\).

De même nous regarderons \(r\) et \(0\) comme les coordonnées polaires d'un autre point que nous appellerons encore \(M\); et la distance \(MM_1\) de ces deux points, dans ce plan, sera encore égale à \(\delta\).

\NFolio{PO98}{185}Nous partagerons alors la surface du cercle de rayon \(1\Sic{49}\) en deux régions, l'une telle que
\[\delta > \rho, \quad MM_1 > KM_1, \quad \left|\log\frac{MM_1}{KM_1}\right| = \log\frac{MM_1}{KM_1},\]
l'autre telle que
\[\delta < \rho, \quad MM_1 < KM_1, \quad \left|\log\frac{MM_1}{KM_1}\right| = \log\frac{KM_1}{MM_1}.\]

Ces deux régions seront séparées l'une de l'autre par la droite \(\pi\), perpendiculaire au milieu de \(MK\).

L'intégrale, étendue à la première région, est plus grande que l'intégrale étendue à la seconde région.

En premier lieu, le champ d'intégration est plus grand; en second lieu, si nous envisageons deux points \(M_1\) symétriques l'un de l'autre, par rapport à \(\pi\), et situés, l'un dans la première région, l'autre dans la seconde, nous remarquerons que la valeur de
\[\frac{1}{\rho\log^{3}\rho}\]
est plus grande pour le premier de ces points que pour le second, tandis que la valeur de
\[\left|\log\frac{\delta}{\rho}\right|\]
est la même pour les deux.

Notre intégrale est donc plus petite que
\[2b\int \left|\log\frac{\delta}{\rho}\right|\frac{d\rho d\varepsilon}{\rho|\log^{3}\rho|},\]
l'intégration étant étendue à la première région seulement. Mais dans cette région on a
\[\begin{aligned} \left|\log\frac{\delta}{\rho}\right| = \log\frac{\delta}{\rho} = \log\frac{MM_1}{KM_1} &< \log\frac{KM_1+MK}{KM_1} \\ &= \log\left(1+\frac{MK}{KM_1}\right) = \log\left(1+\frac{r}{\rho}\right). \end{aligned}\]

\NFolio{PO98}{186}Donc notre intégrale est plus petite que
\[2b\int \log\left(1+\frac{r}{\rho}\right)\frac{d\rho d\varepsilon}{\rho|\log^{3}\rho|},\]
ou \emph{a fortiori} plus petite que la même intégrale étendue au cercle de rayon \(R\) tout entier, c'est-à-dire que
\[4\pi b\int_{0}^{R} \log\left(1+\frac{r}{\rho}\right)\frac{d\rho}{\rho|\log^{3}\rho|}\]

Décomposons l'intégrale de la façon suivante
\[\int_{0}\Sic{50} = \int_{0}^{r} + \int_{r}^{R_0} + \int_{R_0}^{R}.\]

La lettre \(R_0\) désigne une quantité que nous déterminerons plus complètement plus tard, mais qui doit être \(>r\).

Considérons d'abord la troisième intégrale prise de \(R_0\) à \(R\): entre ces limites on a
\[\log\left(1+\frac{r}{\rho}\right) < \frac{r}{\rho}.\]

L'intégrale est donc plus petite que
\[r\int \frac{d\rho}{\rho^{2}|\log^{3}\rho|} < r\int \frac{d\rho}{\rho^{2}} < \frac{r}{R_0}.\]

Envisageons maintenant la seconde intégrale prise de \(r\) à \(R_0\): entre ces limites on a
\[r < \rho, \quad \log\left(1+\frac{r}{\rho}\right) < \log 2,\]
et l'intégrale est plus petite que
\[\log 2\int \frac{d\rho}{\rho|\log^{3}\rho|} = \frac{\log 2}{2}\left(\frac{1}{\log^{2}R_0} - \frac{1}{\log^{2}r}\right) < \frac{\log 2}{2\log^{2}R_0}.\]

Venons enfin à la troisième\Sic{51} intégrale prise de \(0\) à \(r\); entre ces limites \NFolio{PO98}{187}on a
\[\rho < r; \quad \log\left(1+\frac{r}{\rho}\right) = \log\left(1+\frac{\rho}{r}\right) + \log\frac{r}{\rho} < \log 2 + \log\frac{r}{\rho}.\]

L'intégrale est donc plus petite que
\[\log 2\int \frac{d\rho}{\rho|\log^{3}\rho|} + \int \log\frac{r}{\rho}\frac{d\rho}{\rho|\log^{3}\rho|} = \frac{\log 2}{\log^{2}r} + \frac{1}{2|\log r|}.\]

Notre intégrale est donc plus petite que
\[4\pi b\frac{r}{R_0} + 2\pi b\log 2\frac{1}{\log^{2}R_0} + \frac{4\pi b\log 2}{\log^{2}r} + \frac{2\pi b}{|\log r|},\]
et cela quel que soit \(R_0\); en prenant, par exemple, \(R_0=\sqrt{r}\), on voit que notre intégrale est de l'ordre de grandeur de
\[\frac{1}{|\log r|} = \frac{1}{|\log MK|}.\]

Supposons maintenant \(M\) très voisin de \(P_1\).

Nous pouvons trouver une quantité positive \(H\) telle que l'on ait constamment
\[|G| < |\log MM_1| + |\log MP_1| + \log|KM_1|\Sic{52} + H,\]
et, en effet, si l'une des distances \(MM_1\), \(MP_1\), \(KM_1\) est très petite (par exemple \(MM_1\)), \(G\) est égal à \(\pm\log MM_1 +\) une quantité finie.

Si deux de ces distances sont très petites, par exemple \(MP_1\) et \(KM_1\), nous pouvons\Sic{53} ramener au cas précédent en introduisant un point auxiliaire \(K'\) et écrivant
\[G(M,K;M_1,P_1) = G(M,K';M_1,P_1) + G(K',K;M_1,P_1).\]

Pour chacune des fonctions \(G\) qui entrent dans le second membre, une seule des distances est très petite.

Or les intégrales
\[\int H\zeta_1 d\omega_1 \quad \int |\log MM_1|\zeta_1 d\omega_1, \quad \int \log|KM_1|\Sic{54}\zeta_1 d\omega_1\] \NFolio{PO98}{188}sont finies; l'intégrale
\[\int |\log MP_1|\zeta_1 d\omega_1 = |\log MP_1|\int \zeta_1 d\omega_1\]
est de l'ordre de \(|\log MP_1|\).

D'où cette conséquence: l'intégrale
\[\int |G|\zeta_1 d\omega_1\]
est finie, sauf dans le voisinage du point \(K\) où elle est de l'ordre de \(\frac{1}{|\log MK|}\) et dans le voisinage du point \(P_1\) où elle est de l'ordre de \(|\log MP_1|\).

Il existe donc une quantité \(b'\) telle que
\[\int |G|\zeta_1 d\omega_1 < b'\left|\frac{\log MP_1}{\log MK}\right|,\]
et, par conséquent, telle que
\[\EqKey{or-eq-740-3}|u| < \alpha\Sic{55}\gamma b'\left|\frac{\log MP_1}{\log MK}\right| \tag{3}\]

Si nous posons maintenant
\[\eta u = \zeta\varphi'\]
et si nous observons qu'on peut trouver une quantité \(\varepsilon\) telle que
\[\frac{\eta}{\zeta} < \varepsilon\left|\frac{\log MK}{\log MP_1}\right|.\]
il viendra
\[|\varphi'| < \alpha\gamma \quad (\alpha = b'\varepsilon). \tag{4}\]

Soit donc \(\gamma'\) le maximum de \(|\varphi'|\), nous pourrons trouver une quantité \(\alpha\) ne dépendant que des points \(K\) et \(P_1\) et telle que l'on ait toujours
\[\EqKey{or-eq-742-5}\gamma' < \alpha\gamma. \tag{5}\]

\NFolio{PO98}{189}Considérons maintenant l'équation
\[\EqKey{or-eq-743-6}Du = \lambda\eta u + \varphi \tag{6}\]
et proposons-nous de trouver une solution \(u\) de cette équation qui s'annule au point \(K\) et puisse devenir au point \(P_1\) infinie comme \(\log MP_1\).

Proposons-nous de développer cette solution suivant les puissances de \(\lambda\) et soit
\[\EqKey{or-eq-744-7}u = u_0 + \lambda u_1 + \lambda^{2}u_2 + \ldots. \tag{7}\]

Nous aurons, en introduisant une série de fonctions \(\varphi_0\), \(\varphi_1\), \(\ldots\), la série d'équations suivantes:
\[\begin{array}{ll} \zeta\varphi_0 = \varphi; & Du_0 = \zeta\varphi_0; \\ \zeta\varphi_1 = \eta u_0; & Du_1 = \zeta\varphi_1; \\ \zeta\varphi_2 = \eta u_1; & Du_2 = \zeta\varphi_2; \\ \hdotsfor{2} \end{array}\]
que l'on traitera comme l'équation \Go{or-eq-705-1}{(1)}.

Si alors \(|\varphi_0|\) est limité et que \(\gamma_0\) soit son maximum, si \(\gamma_k\) est le maximum de \(|\varphi_k|\) on aura, en vertu des inégalités \Go{or-eq-742-5}{(5)} et \Go{or-eq-740-3}{(3)},
\[\gamma_k < \alpha\gamma_{k-1} < \alpha^{k}\gamma_0; \quad |u_k| < \beta\delta\gamma_k MK|\log MP_1|\Sic{56}.\]

La série (7) est donc convergente pourvu que
\[\lambda\alpha < 1\]
et elle nous fournit la solution de l'équation \Go{or-eq-743-6}{(6)}.

Si l'on avait eu
\[\int \zeta\varphi_0 d\omega = \int \zeta\varphi_1 d\omega = \ldots = \int \zeta\varphi_k d\omega = \ldots = 0,\]
les fonctions \(u_0\), \(u_1\), \(\ldots\) auraient été indépendantes de la position du point \(P_1\) ainsi que je l'ai expliqué dans le § VI; nous aurions donc pu \NFolio{PO98}{190}affirmer que ces fonctions, et par conséquent la fonction \(u\), demeurent finies, même au point \(P_1\). C'est le raisonnement de la fin du § VI.

Prenons maintenant l'équation
\[\EqKey{or-eq-749-8}Du = \lambda\eta u + \varphi + \mu\psi; \tag{8}\]
\(\varphi\) et \(\psi\) sont deux fonctions données; \(\mu\) est une constante indéterminée que je supposerai développée suivant les puissances de \(\lambda\),
\[\mu = \mu_0 + \lambda\mu_1 + \lambda^{2}\mu_2 + \ldots,\]
et il s'agit de déterminer \(u\) et \(\mu\) de façon que \(u\) soit partout fini et s'annule en \(K\).

Je suppose que \(\int \psi d\omega\) ne soit pas nul.

Nous avons la suite d'équations
\[\begin{array}{lll} \int \varphi d\omega + \mu_0\int \psi d\omega = 0; & \zeta\varphi_0 = \varphi + \mu_0\psi; & Du_0 = \zeta\varphi_0; \\ \int \eta u_0 d\omega + \mu_1\int \psi d\omega = 0; & \zeta\varphi_1 = \eta u_0 + \mu_1\psi; & Du_1 = \zeta\varphi_1; \\ \int \eta u_1 d\omega + \mu_2\int \psi d\omega = 0; & \zeta\varphi_2 = \eta u_1 + \mu_2\psi; & Du_2 = \zeta\varphi_2; \\ \hdotsfor{3} \end{array}\]
que l'on traitera comme l'équation \Go{or-eq-705-1}{(1)}; les propriétés de l'équation \Go{or-eq-705-1}{(1)} subsisteront, mais il y a plus; à cause de la relation
\[\int \zeta\varphi_k d\omega = 0,\]
la fonction \(u_k\) ne dépendra pas de la position du point \(P_1\), de telle façon qu'en choisissant convenablement la constante \(b'\), l'inégalité \Go{or-eq-638-2}{(2\Sic{57})} pourra être remplacée par la suivante
\[|u_k| < \frac{b'\gamma_k}{|\log MK|},\]
ce qui nous permet d'écrire
\[\left|\int \eta u_k d\omega\right| < \varepsilon'\gamma_k,\] \NFolio{PO98}{191}\(\varepsilon'\) étant une nouvelle constante, et enfin
\[|\mu_{k+1}| < \varepsilon''\gamma_k,\]
en désignant par \(\frac{\varepsilon'}{\varepsilon''}\) la valeur de \(\left|\int \psi d\omega\right|\).

Soit \(\alpha'\) une quantité plus grande que le maximum de \(\left|\frac{\psi}{\zeta}\right|\), nous avons
\[\zeta\varphi_k = \eta u_{k-1} + \mu_k\psi,\]
et nous pouvons trouver une quantité \(\alpha\) ne dépendant que du point \(K\), telle que
\[\frac{\eta}{\zeta} = \alpha\Sic{58}|\log MK|.\]

Il viendra alors
\[\gamma_k < (\alpha+\alpha'\varepsilon'')\gamma_{k-1}.\]

La série (7) converge donc pourvu que
\[\lambda(\alpha+\alpha'\varepsilon'') < 1. \quad \text{\Name{c. q. f. d.}}\]

Énonçons le résultat obtenu.

\emph{On peut satisfaire à l'équation} \Go{or-eq-749-8}{(8)} \emph{et cela de telle façon que \(u\) s'annule en \(K\) et soit toujours fini, pourvu que les rapports}
\[\frac{\varphi}{\zeta}, \frac{\psi}{\zeta}\]
\emph{soient limités.}

Soit maintenant \(v\) une fonction définie de la façon suivante:

Traçons autour de \(K\) une petite courbe fermée, et soit \(A\) la valeur de \(Z\) qui correspond au sommet de deuxième\Sic{59} espèce \(K\).

A l'intérieur de la petite courbe, \(v\) sera égal à \(\log\left|\frac{1}{Z-A}\right|\).

A l'extérieur \(v\) ne pourra s'annuler ni devenir infini.

Enfin partout, sauf au point \(K\), \(v\) est fini ainsi que ses dérivées des trois premiers ordres.

Soit \(h\) un exposant constant quelconque.

A l'intérieur de la petite courbe, on aura
\[Dv^{h} = \Delta v^{h}\frac{d\Omega}{d\omega}; \quad \Delta v^{h} = \frac{h(h-1)}{|Z-A|^{2}}\log^{h-2}\left|\frac{1}{Z-A}\right|.\]

\NFolio{PO98}{192}Faisons d'abord une hypothèse particulière sur \(\eta\) et supposons qu'à l'intérieur de la petite courbe \(\eta\) se réduise à
\[\frac{1}{|Z-A|^{2}\log^{2}\left|\frac{1}{Z-A}\right|}\frac{d\Omega}{d\omega}.\]

J'appellerai \(\eta_0\) cette fonction \(\eta\) particulière satisfaisant à cette condition.

Il est clair alors qu'on aura, à l'intérieur de la petite courbe,
\[Dv^{h} = \lambda\eta_0 v^{h}\]
si l'on suppose
\[\lambda = h(h-1).\]

Je puis donc poser
\[Dv^{h} = \lambda\eta_0 v^{h} + \psi,\]
\(\psi\) étant nul à l'intérieur de la petite courbe et restant fini à l'extérieur de cette courbe, sauf aux sommets de troisième\Sic{60} espèce, où le rapport \(\frac{\psi}{\eta_0}\) et, par conséquent, le rapport \(\left|\frac{\psi}{\zeta}\right|\) restent finis.

Supposons donc que l'on ait l'équation
\[Du = \lambda'\eta_0 u + \varphi + \mu\psi, \tag{8 \emph{bis}}\]
où \(\left|\frac{\varphi}{\zeta}\right|\) est limité et où \(\psi\) est la fonction que nous venons de définir.

Dans cette équation, \(\mu\) est une constante indéterminée de sorte que l'équation est de même forme que l'équation \Go{or-eq-749-8}{(8)}. Mais nous devons faire plusieurs remarques:

1° L'intégrale \(\int \psi d\omega\) ne peut être nulle; on a, en effet,
\[\int \psi d\omega = -\lambda\int \eta_0 v^{h} d\omega,\]
et \(\eta_0\) et \(v\) sont essentiellement positifs.

2° La fonction \(\psi\) dépend de \(\lambda\); elle est même développable suivant les puissances de \(\lambda\); en effet, on trouve aisément
\[Dv^{h} = hv^{h-1}Dv + h(h-1)v^{h-2}E(v,v).\]

\NFolio{PO98}{193}On voit que \(h\) est développable suivant les puissances de \(\lambda\), et qu'il en est de même de \(v^{h}\) \emph{à l'extérieur de la petite courbe}, puisque dans cette région \(v\) ne devient ni nul ni infini; il en est donc aussi de même de \(Dv^{h}\).

A l'intérieur de la petite courbe \(\psi\) est nul, et à l'extérieur
\[\psi=Dv^{h}-\lambda\eta_{0}v^{h}\]
sera développable suivant les puissances de \(\lambda\).

On pourra alors résoudre l'équation (8 \emph{bis}) de telle façon que \(u\) s'annule au point \(K\), pourvu que
\[\lambda'(\alpha+\alpha'\varepsilon'')<1.\]

Dans cette inégalité, \(\alpha\) ne dépend que de la position du point \(K\), elle ne dépend donc pas de \(\lambda\); il en est de même de la quantité \(\varepsilon'\) définie plus haut; mais il n'en est pas de même de \(\alpha'\) et de \(\frac{\varepsilon'}{\varepsilon''}\).

En effet, \(\alpha'\) doit être plus grand que le maximum de \(\left|\frac{\psi}{\zeta}\right|\) et \(\frac{\varepsilon'}{\varepsilon''}\) est égal à \(\left|\int\psi d\omega\right|\).

Or nous avons
\[\psi=hv^{h-1}Dv+h(h-1)v^{h-2}E(v,v)-\lambda\eta_{0}v^{h}.\]

A l'intérieur de la petite courbe \(\psi\) est nul; à l'extérieur \(\frac{\eta_{0}}{\zeta}\) est limité.

Nous avons
\[\lambda=h(h-1);\]
cette équation, considérée comme déterminant \(h\), admet deux racines, l'une négative, l'autre positive (puisque nous supposons \(\lambda\) positif). Nous prendrons la racine négative; cette racine est plus petite que \(\lambda\) en valeur absolue.

Si alors \(v_{0}\) est la plus petite valeur à l'extérieur de la petite courbe, on pourra trouver une constante \(A\) telle que
\[\left|\frac{\psi}{\zeta}\right|<A\lambda v_{0}^{h}.\]

\NFolio{PO98}{194}Si maintenant nous envisageons
\[\int\psi d\omega=-\lambda\int\eta_{0}v^{h}d\omega,\]
nous voyons que cette expression est plus grande en valeur absolue que
\[\lambda\int\eta_{0}v^{h}d\omega,\]
l'intégrale étant étendue, non plus à la surface de Klein tout entière, mais à l'extérieur de la petite courbe, et, en effet, les éléments de l'intégrale supprimés sont essentiellement positifs.

Si \(v_{1}\) est la plus grande valeur de \(v\) à l'extérieur de la petite courbe, on aura, puisque \(h\) est négatif,
\[v^{h}>v_{1}^{h},\]
et, par conséquent,
\[\lambda\int\eta_{0}v^{h}d\omega>\lambda v_{1}^{h}\int\eta_{0}d\omega\]
ou
\[\left|\int\psi d\omega\right|>B\lambda v_{1}^{h},\]
\(B\) étant une constante.

La condition à laquelle doit satisfaire \(\frac{\alpha'\varepsilon''}{\varepsilon'}\) est
\[\frac{\alpha'\varepsilon''}{\varepsilon'}>\frac{A}{B}\left(\frac{v_{0}}{v_{1}}\right)^{h}.\]

Si, en effet, cette condition est remplie, on aura certainement
\[\alpha'>\text{max. de }\left|\frac{\psi}{\zeta}\right|.\]

Nous supposerons
\[\lambda<\lambda_{0},\]
\(\lambda_{0}\) étant une constante et
\[\frac{\alpha'\varepsilon''}{\varepsilon'}=\frac{A}{B}\left(\frac{v_{0}}{v_{1}}\right)^{h_{0}},\]
où \(h_{0}\) est la valeur de \(h\) qui correspond à \(\lambda_{0}\) de telle sorte que
\[\lambda_{0}=h_{0}(h_{0}-1).\]

\NFolio{PO98}{195}Alors la condition imposée à \(\frac{\alpha'\varepsilon''}{\varepsilon'}\) sera bien remplie, \emph{et cette quantité est devenue indépendante de \(\lambda\).}

Alors on pourra satisfaire à l'équation (8 \emph{bis}), pourvu que
\[\lambda'(\alpha+\alpha'\varepsilon'')<1.\]

Supposons donc que nous ayons à la fois
\[\lambda<\lambda_{0},\quad \lambda(\alpha+\alpha'\varepsilon'')<1,\quad \lambda=\lambda',\]
et soit \(u'\) la solution de l'équation (8 \emph{bis}); on aura, puisque nous supposons \(\lambda=\lambda'\),
\[Du'=\lambda\eta_{0}u'+\varphi+\mu\psi,\]
et la valeur de \(\mu\) ne sera pas infinie.

On a, d'ailleurs,
\[Dv^{h}=\lambda\eta_{0}v^{h}+\psi.\]

Si donc nous posons
\[u=u'-\mu v^{h},\]
il viendra
\[\EqKey{or-eq-790-9}Du=\lambda\eta_{0}u+\varphi.\tag{9}\]

D'ailleurs \(u\) ne devient pas infini au point \(K\), mais, au contraire, s'y annule; car \(u'\) et \(v^{h}\) (l'exposant \(h\) étant négatif) s'y annulent l'un et l'autre.

On peut donc résoudre l'équation \Go{or-eq-790-9}{(9)}, pourvu que \(\left|\frac{\varphi}{\zeta}\right|\) soit limité.

Nous avons, il est vrai, fait une hypothèse toute particulière sur la fonction \(\eta\), supposée égale à \(\eta_{0}\); posons donc l'équation plus générale
\[\EqKey{or-eq-793-10}Du=\eta u+\varphi,\tag{10}\]
je dis qu'on saura également l'intégrer.

Posons, en effet,
\[\eta=\lambda\eta_{0}+\eta',\]
en attribuant à \(\lambda\) une valeur assez petite pour qu'on ait
\[\lambda<\lambda_{0},\quad \lambda\alpha<1\Sic{61},\] \NFolio{PO98}{196}et que, par conséquent, on puisse intégrer l'équation \Go{or-eq-790-9}{(9)}. Envisageons l'équation
\[\EqKey{or-eq-794-11}Du=(\lambda\eta_{0}+\mu\eta')u+\varphi.\tag{11}\]

On peut assimiler cette équation à l'équation \Go{or-eq-743-6}{(6)} du paragraphe précédent, l'équation \Go{or-eq-790-9}{(9)} étant elle-même assimilée à l'équation \Go{or-eq-742-5}{(5)} du même paragraphe.

Le rapport \(\frac{\eta'}{\lambda\eta_{0}}\) est, d'ailleurs, limité.

On voit donc, par le raisonnement du paragraphe précédent, que l'on saura intégrer \Go{or-eq-794-11}{(11)} pourvu que \(\mu\) soit assez petit; et ensuite, en répétant le raisonnement appliqué à l'équation \Go{or-eq-790-9}{(9)} à la fin du même paragraphe, que l'on sait encore intégrer \Go{or-eq-794-11}{(11)}, quelle que soit la valeur attribuée à \(\mu\), et en particulier pour \(\mu=1\).

On sait donc intégrer l'équation \Go{or-eq-793-10}{(10)}.

Le théorème une fois établi pour le cas où il n'y a qu'un sommet de troisième espèce, la méthode de M. Picard permettrait facilement de le généraliser quel que soit le nombre de ces sommets.

Mais je préfère arriver directement au résultat; je suivrai une voie peu différente de celle qui m'a servi dans le cas particulier traité d'abord et que je pourrais suivre encore, si je ne craignais de trop me répéter.

Je supposerai deux sommets de troisième espèce \(K\) et \(K_{1}\).

La fonction \(\eta\) sera partout positive; elle ne deviendra infinie qu'aux sommets de deuxième et de troisième espèce; aux sommets de deuxième espèce, elle sera infinie de l'ordre \(2-\frac{2}{n}\); en \(K\) elle sera infinie de l'ordre
\[\frac{1}{MK^{2}\log^{2}MK},\]
et, de plus, développable suivant les puissances de \(MK\) et de \(\left|\frac{1}{\log MK}\right|\) et de même en \(K_{1}\).

La fonction \(\zeta\) sera partout positive et le rapport
\[\frac{\zeta|\log MK\log MK_{1}|}{\eta}\] \NFolio{PO98}{197}sera limité, de telle façon qu'au point \(K\), par exemple, \(\zeta\) sera de l'ordre de
\[\frac{1}{MK^{2}\log^{3}MK}.\]

On verrait alors, comme plus haut, qu'on peut trouver une constante \(b'\) telle que
\[\begin{aligned}&\int\zeta_{1}d\omega_{1}|G(M,K;M_{1},P_{1})|<b'\left|\frac{\log MP_{1}}{\log MK}\right|,\\&\int\zeta_{1}d\omega_{1}|G(M,K_{1};M_{1},P_{1})|<b'\left|\frac{\log MP_{1}}{\log MK_{1}}\right|.\end{aligned}\]

Soit ensuite \(\varphi\) une fonction satisfaisant aux conditions
\[\EqKey{or-eq-805-12}\int\zeta\varphi d\omega=0;\quad \int\varphi_{1}\zeta_{1}G(K_{1},K;M_{1},P_{1})d\omega_{1}=0\quad |\varphi|<\gamma,\tag{12}\]
et soit
\[u=\int\varphi_{1}\zeta_{1}G(M,K;M_{1},P_{1})d\omega_{1}.\]

A cause des relations \Go{or-eq-805-12}{(12)}, on aura également
\[\begin{aligned}u&=\int\varphi_{1}\zeta_{1}G(M,K_{1};M_{1},P_{1})d\omega_{1}\\&=\int\varphi_{1}\zeta_{1}G(M,K;M_{1},P_{2})d\omega_{1}=\int\varphi_{1}\zeta_{1}G(M,K_{1};M_{1},P_{1}\Sic{62})d\omega_{1},\end{aligned}\]
\(P_{2}\) étant un autre point arbitraire de la surface de Klein. On pourra donc trouver une constante \(b'\) telle que l'on ait à la fois
\[\begin{aligned}&|u|<b'\gamma\left|\frac{\log MP_{1}}{\log MK}\right|;\quad |u|<b'\gamma\left|\frac{\log MP_{1}}{\log MK_{1}}\right|;\\&|u|<b'\gamma\left|\frac{\log MP_{2}}{\log MK}\right|;\quad |u|<b'\gamma\left|\frac{\log MP_{2}}{\log MK_{1}}\right|.\end{aligned}\]

En d'autres termes, \(u\) est fini même dans le voisinage de \(P_{1}\) et de \(P_{2}\) et très petit de l'ordre de \(\frac{1}{|\log MK|}\), \(\frac{1}{|\log MK_{1}|}\), dans le voisinage de \(K\) et \(K_{1}\).

\NFolio{PO98}{198}On aura donc, en choisissant convenablement la constante \(b''\),
\[|u|<\frac{b''\gamma}{|\log MK.\log MK_{1}|}.\]
Posons
\[\eta u=\zeta\varphi';\]
soit \(\gamma'\) le maximum de \(|\varphi'|\); et \(\frac{\alpha}{b''}\) celui de \(\frac{\eta}{\zeta|\log MK\log MK|}\Sic{63}\). Nous aurons
\[\gamma'<\alpha\gamma\tag{13}\]
inégalité analogue à \Go{or-eq-742-5}{(5)}.

Cela posé, envisageons l'équation
\[\EqKey{or-eq-809-14}Du=\lambda\eta u+\varphi+\mu\psi+\mu'\psi',\tag{14}\]
où \(\varphi\), \(\psi\), \(\psi'\) sont des fonctions données; \(\mu\) et \(\mu'\) des constantes indéterminées.

Peut-on l'intégrer de façon que \(u\) soit toujours fini?

Nous supposerons:

1° Que les rapports \(\frac{\varphi}{\zeta}\), \(\frac{\psi}{\zeta}\), \(\frac{\psi'}{\zeta}\) sont limités;

2° Que les intégrales
\[\int\psi'd\omega,\quad \int\psi_{1}G(K,K_{1},M_{1},P_{1})d\omega_{1}\]
sont différentes de zéro;

\emph{J'écrirai, pour abréger, \(g\) au lieu de} \(G(K,\penalty300 K_{1},\penalty300 M_{1},\penalty300 P_{1})\);

3° Que
\[\int\psi d\omega=\int\varphi d\omega=0.\]

Nous supposerons \(u\), \(\mu\) et \(\mu'\) développés suivant les puissances de \(\lambda\).
\[u=u_{0}+\lambda u_{1}+\ldots,\quad \mu=\mu_{0}+\lambda\mu_{1}+\ldots,\quad \mu'=\mu_{0}'+\lambda\mu_{1}'+\ldots.\]

\NFolio{PO98}{199}Nous aurons la suite d'équations
\[\begin{gathered}\mu_{0}'=0,\quad \int\varphi_{1}gd\omega_{1}+\mu_{0}\int\psi_{1}gd\omega_{1}=0,\\ \varphi+\mu_{0}\psi=\zeta\varphi_{0},\quad Du_{0}=\zeta\varphi_{0},\\ \int\eta u_{0}d\omega+\mu_{1}'\int\psi'd\omega=0,\quad \eta u_{0}+\mu_{1}'\psi'=\varphi',\\ \int\varphi_{1}'gd\omega_{1}+\mu_{1}\int\psi_{1}gd\omega_{1}=0,\\ \eta u_{0}+\mu_{1}\psi+\mu_{1}'\psi'=\zeta\varphi_{0}',\quad Du_{1}=\zeta\varphi_{0}',\\ \int\eta u_{1}d\omega+\mu_{2}'\int\psi'd\omega=0,\quad \eta u_{1}+\mu_{2}'\psi'=\varphi'',\\ \int\varphi_{1}''gd\omega_{1}+\mu_{2}\int\psi_{1}gd\omega_{1}=0,\\ \eta u_{1}+\mu_{2}\psi+\mu_{2}'\psi'=\zeta\varphi_{0}'',\quad Du_{2}=\zeta\varphi_{0}''.\\ \hdotsfor{1}\end{gathered}\]

Bien entendu, \(\psi_{1}\), \(\varphi_{1}'\), \(\varphi_{1}''\), \(\ldots\) représentent les valeurs que prennent les fonctions \(\psi\), \(\varphi'\), \(\varphi''\), \(\ldots\) quand le point \(M\) vient en \(M_{1}\).

On voit que \(\varphi_{0}\), \(\varphi_{0}'\), \(\varphi_{0}''\), \(\ldots\) n'ont aucun rapport avec \(\varphi_{1}\), \(\varphi_{1}'\), \(\varphi_{1}''\), \(\ldots\) ou avec \(\varphi\), \(\varphi'\), \(\varphi''\), \(\ldots\)

Soient \(\gamma_{0}\), \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\), les maxima de \(\varphi_{0}\), \(\varphi_{0}'\), \(\varphi_{0}''\), \(\ldots\).

J'aurai d'abord
\[|u_{0}|<\frac{b''\gamma_{0}}{|\log MK.\log MK_{1}|},\]
d'où je conclus que je puis trouver une constante \(c\) telle que
\[\left|\int\eta u_{0}d\omega\right|<c\gamma_{0},\]
et comme \(\int\psi'd\omega\) est une constante différente de zéro, je puis trouver une constante \(c'\) telle que
\[\mu_{1}'\Sic{64}<c'\gamma_{0}.\]

Si alors \(\beta\) et \(\beta'\) sont les maxima de
\[\frac{\eta b''}{\zeta|\log MK\log MK_{1}|}\text{ et }\left|\frac{\psi'}{\zeta}\right|,\] \NFolio{PO98}{200}on aura
\[\left|\frac{\varphi'}{\zeta}\right|<(\beta+c'\beta')\gamma_{0}.\]
Or l'intégrale \(h=\int\zeta_{1}g\Sic{65}d\omega_{1}\) est une constante finie, et l'intégrale \(h'=\int\psi_{1}gd\omega_{1}\Sic{66}\) est une constante différente de zéro. On a donc
\[\left|\int\varphi_{1}'gd\omega_{1}\right|<(\beta+c'\beta')h\gamma_{0}\]
et
\[|\mu_{1}|<(\beta+c'\beta')\frac{h}{h'}\gamma_{0}.\]
Or
\[\varphi_{0}'=\frac{\eta u_{0}}{\zeta}+\mu_{1}\left|\frac{\psi}{\zeta}\right|+\mu_{1}'\left|\frac{\psi'}{\zeta}\right|\Sic{67}.\]

Si \(\beta''\) est le maximum de \(\left|\frac{\psi}{\zeta}\right|\), il viendra
\[|\varphi_{0}'|<\left[\beta+(\beta+c'\beta')\frac{h\beta''}{h'}+c'\beta'\right]\gamma_{0}\]
ou, en posant
\[\begin{gathered}\alpha=(\beta+c'\beta')\left(1+\frac{h\beta''}{h'}\right),\\ \gamma_{1}<\alpha\gamma_{0};\end{gathered}\]
on trouverait de même
\[\gamma_{2}<\alpha\gamma_{1},\]
ou, plus généralement,
\[\gamma_{k}<\alpha\gamma_{k-1}.\]
Nous voyons que la série
\[\sum\lambda^{k}\gamma_{k}\]
converge pour
\[\lambda\alpha<1,\]
et comme
\[\Sic{68}u_{k}|<\frac{b''\gamma_{k}}{|\log MK.\log MK_{1}|},\]
il en sera de même de la série
\[\sum\lambda_{k}\Sic{69}u_{k}.\]

\NFolio{PO98}{201}Traçons maintenant autour de \(K\) et de \(K_{1}\) deux petites courbes fermées. Soit d'ailleurs \(v\) une fonction définie comme il suit.

Je désigne par \(A\) et \(A_{1}\) les valeurs de \(Z\) correspondant aux deux points \(K\) et \(K_{1}\).

A l'intérieur de la petite courbe entourant \(K\), on aura
\[v=\log\left|\frac{1}{Z-A}\right|.\]

A l'intérieur de la seconde petite courbe, \(v\) est partout nul.

A l'extérieur des deux courbes, \(v\) ne peut s'annuler ni devenir infini. Enfin \(v\) est partout\Sic{70} fini ainsi que ses dérivées des trois premiers ordres.

Nous poserons ensuite
\[C\lambda=h(h-1);\]
\(C\) étant la valeur que prend \(\eta|Z-A|^{2}\log^{2}|Z-A|\) au point \(K\) et \(h\) étant la racine négative de cette équation du second degré; soit
\[Dv^{h}=\lambda\eta v^{h}+\theta.\]
Je dis que la fonction \(\frac{\theta}{\zeta}\) est limitée.

En effet, c'est seulement au point \(K\) que le rapport \(\frac{\theta}{\zeta}\) pourrait devenir infini.

Or, dans le voisinage du point \(K\), la fonction \(\eta\), par hypothèse, est développable suivant les puissances entières croissantes (positives ou négatives) de
\[(Z-A),\quad (Z_{0}-A_{0})\text{ et }\frac{1}{\log\left|\frac{1}{Z-A}\right|};\]
il en est de même de
\[v^{h}\log^{-h}\left|\frac{1}{Z-A}\right|,\quad Dv^{h}\log^{-h}\left|\frac{1}{Z-A}\right|\]
et, par conséquent, de
\[\theta\log^{-h}\left|\frac{1}{Z-A}\right|.\]
Dans le développement de \(\theta\), les termes qui sont de l'ordre le plus \NFolio{PO98}{202}élevé, c'est-à-dire de l'ordre de
\[|Z-A|^{-2}\log^{-2+h}\left|\frac{1}{Z-A}\right|,\]
se détruisent, et les termes de l'ordre immédiatement inférieur, c'est-à-dire de l'ordre de
\[|Z-A|^{-2}\log^{-3+h}\left|\frac{1}{Z-A}\right|,\]
seront très petits par rapport à \(\zeta\) (puisque \(h\) est négatif); donc \(\frac{\theta}{\zeta}\) reste fini.

\Right{C. Q. F. D.}
Soit maintenant \(v'\) une fonction engendrée comme \(v\), mais de telle façon que le point \(K_{1}\) joue le rôle du point \(K\) et inversement, c'est-à-dire que l'on ait à l'intérieur de la première petite courbe
\[v'=0\]
et à l'intérieur de la seconde
\[v'=\log\frac{1}{|Z-A_{1}|}.\]

Soit \(C'\) la quantité qui joue, par rapport à \(K_{1}\), le même rôle que \(C\) par rapport à \(K\); soit enfin \(h'\) la racine négative de l'équation
\[C'\lambda=h'(h'-1)\]
et posons
\[Dv'^{h'}=\lambda\eta v'^{h'}+\theta';\]
nous verrons encore que \(\frac{\theta'}{\zeta}\) est limité.

Soient maintenant \(\psi\) et \(\psi'\) deux combinaisons linéaires de \(\theta\) et \(\theta'\)
\[\begin{aligned}\psi&=a\theta+c\theta',\\ \psi'&=b\theta+d\theta'.\end{aligned}\]
Je dis qu'on peut choisir les coefficients constants \(a\), \(b\), \(c\), \(d\) de telle façon que
\[\int\psi d\omega=0,\quad \int\psi'd\omega\gtrless 0,\quad \int\psi_{1}gd\omega_{1}\gtrless 0.\] \NFolio{PO98}{203}Pour que cela fût impossible, il faudrait en effet que l'on eût: ou bien
\[\int\theta d\omega=\int\theta'd\omega=0\]
ou bien
\[\int\theta d\omega\int\theta_{1}'gd\omega_{1}-\int\theta'd\omega\int\theta_{1}gd\omega_{1}=0.\]
Comme \(v\) et \(v'\) sont arbitraires sur une partie de la surface de Klein, on pourra toujours s'arranger de façon que cela n'ait pas lieu.

Seulement il importe de remarquer que \(\psi\) et \(\psi'\) dépendent de \(\lambda\); le rapport entre le maximum de \(\left|\frac{\psi}{\zeta}\right|\) et \(\left|\int\psi_{1}gd\omega_{1}\right|\), et le rapport entre le maximum de \(\left|\frac{\psi'}{\zeta}\right|\) et \(\left|\int\psi'd\omega\right|\) dépendent aussi de \(\lambda\).

Il importe de rechercher si ces rapports ne deviennent pas infinis quand \(\lambda\) s'annule.

Cherchons donc les limites de \(\frac{\theta}{\lambda}\) et \(\frac{\theta'}{\lambda}\) pour \(\lambda=0\).

Pour cela nous nous servirons de la formule
\[Dv^{h}=hv^{h-1}Dv+h(h-1)v^{h-2}E(v,v).\]

Si l'on tient compte alors de
\[Dv^{h}=\lambda\eta v^{h}+\theta;\quad C\lambda=h(h-1).\]
il viendra, en divisant par \(\lambda\) et faisant tendre \(\lambda\) vers \(0\),
\[-C\frac{Dv}{v}+C\frac{E(v,v)}{v^{2}}=\eta+\lim\frac{\theta}{\lambda}.\]

Si nous appelons \(\theta_{0}\) et \(\theta_{0}'\) les limites de \(\frac{\theta}{\lambda}\) et \(\frac{\theta'}{\lambda}\), nous voyons que les fonctions \(\frac{\theta_{0}}{\zeta}\) et \(\frac{\theta_{0}'}{\zeta}\) sont limitées; en effet, dans le voisinage des points \(K\) et \(K_{1}\), \(Dv\) s'annule et la différence
\[C\frac{E(v,v)}{v^{2}}-\eta\] \NFolio{PO98}{204}est, au plus, de l'ordre de
\[\frac{1}{|Z-A|^{2}\log^{3}\left|\frac{1}{Z-A}\right|},\]
c'est-à-dire de l'ordre de \(\zeta\).

D'autre part, comme \(v\) et \(v'\) sont arbitraires sur une partie de la surface de Klein, nous pourrons nous arranger pour que l'on n'ait pas
\[\begin{gathered}\int\theta_{0}d\omega=\int\theta_{0}'d\omega=0,\\ \int\theta_{0}d\omega\int\theta_{0,1}'gd\omega_{1}-\int\theta_{0}'d\omega\int\theta_{0,1}gd\omega_{1}=0,\end{gathered}\]
c'est-à-dire que l'on peut s'arranger pour que les rapports dont il a été question plus haut ne deviennent pas infinis quand \(\lambda\) s'annule.

Formons alors l'équation
\[\EqKey{or-eq-843-15}Du=\lambda'\eta u+\varphi+\mu\psi+\mu'\psi'.\tag{15}\]

C'est l'équation \Go{or-eq-809-14}{(14)}, sauf qu'on a changé \(\lambda\) en \(\lambda'\): elle est donc intégrable pourvu que
\[\lambda'\alpha<1.\]

La quantité \(\alpha\) a été définie plus haut; elle est seulement assujettie à avoir une limite inférieure. Mais cette limite inférieure dépend de \(\lambda\) puisque \(\psi\) et \(\psi'\) dépendent de \(\lambda\).

Toutefois, elle ne deviendra pas infinie pour \(\lambda=0\), puisqu'il en est ainsi des deux rapports dont il a été question plus haut.

Donc, si nous faisons varier \(\lambda\) de \(0\) à \(\lambda_{0}\), cette limite inférieure restera plus petite qu'une certaine quantité \(\beta\), et il suffira de prendre \(\alpha\) indépendant de \(\lambda\) et plus grand que \(\beta\), pour que nous puissions affirmer que notre équation \Go{or-eq-843-15}{(15)} est intégrable toutes les fois que
\[\alpha\lambda'<1.\]

Soit \(u_{0}\) la solution de cette équation \Go{or-eq-843-15}{(15)}, et soit maintenant l'équation
\[\EqKey{or-eq-848-16}Du=\lambda\eta u+\varphi,\quad \int\varphi d\omega=0.\tag{16}\]

\NFolio{PO98}{205}On résoudra cette équation en faisant
\[u=u_{0}-\mu(av^{h}+cv'^{h'})-\mu'(bv^{h}+dv'^{h'}),\]
en ayant soin de faire
\[\lambda'=\lambda,\]
et cela sera permis pourvu que
\[\lambda'=\lambda<\lambda_{0},\quad \lambda'=\lambda<\frac{1}{\alpha}.\]

On remarquera quelques différences entre la démonstration que j'ai donnée dans le cas d'un seul sommet de troisième espèce et celle que j'ai donnée dans le cas de deux sommets.

Dans la première, j'ai employé un détour en me servant de la fonction auxiliaire \(\eta_{0}\); dans la seconde, j'ai évité ce détour, mais j'ai dû supposer que \(\eta\) était d'une forme particulière, c'est-à-dire développable suivant les puissances croissantes de \(Z-A\), \(Z_{0}-A_{0}\), \(\frac{1}{\log|Z-A|}\). Cette condition est d'ailleurs remplie dans les applications que nous aurons à faire.

J'aurais pu tout aussi bien faire le contraire, mais j'ai voulu donner un exemple de deux procédés différents de démonstration.

Si l'équation \Go{or-eq-848-16}{(16)} est intégrable pour \(\int\varphi d\omega=0\), elle le sera également quand cette condition ne sera pas remplie, car nous pouvons trouver une fonction \(v\) telle que
\[\int\eta vd\omega\gtrless 0.\]

Nous pouvons ensuite choisir la constante \(\mu\) de telle sorte que
\[\mu\int(Dv-\lambda\eta v)d\omega=-\lambda\mu\int\eta vd\omega=\int\varphi d\omega.\]

Nous pourrons alors intégrer l'équation
\[\EqKey{or-eq-855-17}Du=\lambda\eta u+[\varphi-\mu(Dv-\lambda\eta v)],\Sic{71}\tag{16}\] \NFolio{PO98}{206}qui satisfait à la condition
\[\int[\varphi-\mu(Dv-\lambda\eta v)]d\omega=0.\]

L'intégrale de \Go{or-eq-848-16}{(16)} est alors égale à l'intégrale de \Go{or-eq-855-17}{(17)} augmentée de \(\mu v\).

En résumé, ce que nous avons dit au paragraphe précédent de l'équation \Go{or-eq-705-1}{(1)} reste vrai quand il y a des sommets de troisième espèce; ce que nous avons dit dans ce même paragraphe des équations \Go{or-eq-742-5}{(5)}, \Go{or-eq-743-6}{(6)} et \Go{or-eq-790-9}{(9)} reste donc vrai également.

Nous pouvons nous résumer en disant que l'équation
\[\EqKey{or-eq-858-17}Du=\eta u-\varphi\tag{17}\]
est susceptible d'être intégrée. Ce résultat n'est établi jusqu'ici qu'en supposant que le rapport \(\frac{\varphi}{\zeta}\) est limité.

Je dis maintenant qu'il sera vrai encore pourvu que le rapport \(\frac{\varphi}{\eta}\) soit limité et partout bien déterminé.

Nous avons, en effet,
\[\frac{\varphi}{\zeta}=\frac{\varphi}{\eta}\frac{\eta}{\zeta}.\]

Le rapport \(\frac{\eta}{\zeta}\) est fini, sauf aux sommets de troisième espèce; nous n'avons donc qu'à examiner ce qui se passe dans le voisinage de l'un de ces sommets.

Nous avons supposé plus haut que, dans ce voisinage, \(\eta\) est développable suivant les puissances croissantes de
\[Z-A,\quad Z_{0}-A_{0},\quad \frac{1}{\log|Z-A|}.\]

Nous supposerons qu'il en est de même de \(\varphi\).

Si, alors, nous appelons \(a\) la valeur du rapport \(\frac{\varphi}{\eta}\) au sommet de troisième espèce \(K\) et que nous posions
\[\varphi=a\eta+\varphi_{1},\]
le rapport \(\frac{\varphi_{1}}{\zeta}\) restera fini au point \(K\).

\NFolio{PO98}{207}Supposons donc, pour fixer les idées, deux sommets de troisième espèce \(K\) et \(K_{1}\); soient \(a\) et \(a_{1}\) les valeurs de \(\frac{\varphi}{\eta}\) aux points \(K\) et \(K_{1}\).

Soit \(v\) une fonction quelconque, finie et continue ainsi que ses dérivées des trois premiers ordres et prenant les valeurs \(a\) et \(a_{1}\) aux points \(K\) et \(K_{1}\); on aura
\[\EqKey{or-eq-866-18}D(u-v)=\eta(u-v)-(\varphi-\eta v+Dv).\tag{18}\]

Comme le rapport
\[\frac{\varphi-\eta v+Dv}{\zeta}\]
reste fini aux points \(K\) et \(K_{1}\), on saura intégrer l'équation \Go{or-eq-866-18}{(18)} et, par conséquent, l'équation \Go{or-eq-858-17}{(17)}.

\Head{\HeadMark{2-h868}{IX. — Application du calcul des variations}IX. --- Application du calcul des variations.}
J'arrive à l'étude de l'équation
\[\EqKey{or-eq-869-1}DU=\theta e^{U}-\Phi\tag{1}\]
dont, nous l'avons vu, dépend le problème de la formation des fonctions fuchsiennes.

Mais, avant de démontrer par des procédés rigoureux l'intégrabilité de cette équation, je veux d'abord la faire pressentir par un de ces aperçus fondés sur le calcul des variations dont on fait quelquefois usage en Physique mathématique.

Pour cela, je suppose d'abord que \(\Phi\) soit toujours positif, et je donne à la fonction \(U\) un accroissement infiniment petit \(\delta U\).

J'envisage l'intégrale
\[\EqKey{or-eq-872-2}\int\delta Ud\omega(\theta e^{U}-\Phi-DU),\tag{2}\]
étendue à la surface de Klein tout entière.

L'intégration par parties donne
\[\int\delta U DU d\omega=-\int E(U,\delta U)d\omega,\] \NFolio{PO98}{208}de sorte que l'intégrale \Go{or-eq-872-2}{(2)} devient
\[\int d\omega[(\theta e^{U}-\Phi)\delta U+E(U,\delta U)].\]

Or
\[(\theta e^{U}-\Phi)\delta U=\delta(\theta e^{U}-\Phi U);\quad E(U,\delta U)=\frac{1}{2}\delta E(U,U).\]

Notre intégrale \Go{or-eq-872-2}{(2)} n'est donc autre chose que la variation \(\delta J\), en posant
\[J=\int d\omega\left[\frac{1}{2}E(U,U)+\theta e^{U}-\Phi U\right].\]

La variation \(\delta J\) ne peut donc s'annuler sans que l'équation \Go{or-eq-869-1}{(1)} soit satisfaite.

L'intégrale \(J\) admet-elle un minimum? \(E(U,U)\) est essentiellement positif; quant à l'expression
\[\theta e^{U}-\Phi U,\]
elle atteint son minimum pour
\[\theta e^{U}=\Phi,\]
équation à laquelle on peut satisfaire, puisque \(\Phi\) et \(\theta\) sont toujours positifs.

Le minimum atteint est
\[\Phi\left(1-\log\frac{\Phi}{\theta}\right).\]

Donc on a toujours
\[J>\int d\omega\Phi\left(1-\log\frac{\Phi}{\theta}\right).\]

Donc \(J\) a un minimum.

Donc on peut satisfaire à l'équation \Go{or-eq-869-1}{(1)}.

Supposons maintenant que \(\Phi\) ne soit plus toujours positif, et soit \(\Phi_{0}\) la valeur moyenne de \(\Phi\), de telle façon que
\[\Phi_{0}\int d\omega=\int\Phi d\omega.\]

\NFolio{PO98}{209}Nous pourrons poser alors
\[\Phi=\Phi_{0}+\Phi_{1},\]
et l'on aura
\[\int\Phi_{1}d\omega=0.\]

Je dis qu'on peut satisfaire à l'équation \Go{or-eq-869-1}{(1)}, pourvu que \(\Phi_{0}\) soit positif.

En effet, puisqu'on a
\[\int\Phi_{1}d\omega=0,\]
on peut trouver une fonction \(u\)\Sic{72} telle que
\[Du\Sic{73}=-\Phi_{1}.\]

Posons alors
\[U=V+v;\]
l'équation \Go{or-eq-869-1}{(1)} devient
\[DV=\theta e^{v}e^{V}-\Phi_{0}.\tag{1 \emph{bis}}\]

On pourra résoudre l'équation (1 \emph{bis}) qui est de même forme que \Go{or-eq-869-1}{(1)}, car \(\theta e^{v}\) est toujours positif et \(\Phi_{0}\) est une constante positive.

Peut-on maintenant résoudre l'équation \Go{or-eq-869-1}{(1)} quand
\[\int\Phi d\omega<0?\]

Non; en effet, on a
\[\int DU d\omega=0\]
et, par conséquent,
\[\int\Phi d\omega=\int\theta e^{U}d\omega>0.\]

Donc, la condition nécessaire et suffisante pour qu'on puisse résoudre l'équation \Go{or-eq-869-1}{(1)}, c'est que
\[\int\Phi d\omega>0.\]

\NFolio{PO98}{210}\Head{\HeadMark{2-h891}{X. — L’équation DU=-}X. --- L'équation \(DU=\theta e^{U}-\Phi\).}
Nous allons maintenant donner de ce résultat une démonstration rigoureuse.

Envisageons d'abord l'équation
\[Du=\theta e^{u}-\varphi;\tag{1}\]
supposons qu'on sache l'intégrer et qu'elle admette comme intégrale
\[u=u_{0}.\]

Envisageons ensuite l'équation
\[\EqKey{or-eq-894-2}Du=\theta e^{u}-\varphi-\lambda\psi.\tag{2}\]

Je me propose de chercher à quelles conditions cette nouvelle équation sera intégrable.

Pour cela, je suppose \(u\) développé suivant les puissances de \(\lambda\) et j'écris
\[u=u_{0}+\lambda u_{1}+\lambda^{2}u_{2}+\ldots.\]

Alors \(e^{u-u_{0}}\) sera également développable suivant les puissances de \(\lambda\), et je pourrai écrire
\[\begin{aligned}e^{u-u_{0}}=1+\lambda u_{1}&+\lambda^{2}u_{2}+\lambda^{3}u_{3}+\ldots.\\&+\lambda^{2}w_{2}+\lambda^{3}w_{3}+\ldots.\end{aligned}\]

J'aurai évidemment
\[\begin{gathered}w_{2}=\frac{u_{1}^{2}}{2},\quad w_{3}=\frac{u_{1}^{3}}{6}+u_{1}u_{2},\\ w_{4}=\frac{u_{1}^{4}}{24}+u_{1}u_{3}+\frac{u_{2}^{2}}{2}+\frac{u_{1}^{2}u_{2}}{2},\quad \ldots.\end{gathered}\]

En général, \emph{les \(w\) seront des polynomes entiers par rapport aux \(u_{k}\) et les coefficients de ces polynomes seront tous positifs.}

Alors \(u_{0}\), \(u_{1}\), \(\ldots\) nous seront donnés successivement par les équations \NFolio{PO98}{211}\[\EqKey{or-eq-900-1}Du_{0}=\theta e^{u_{0}}-\varphi,\tag{1}\]
\[\EqKey{or-eq-900-3}\left\{\begin{aligned}Du_{1}&=\theta e^{u_{0}}u_{1}-\psi,\\ Du_{2}&=\theta e^{u_{0}}(u_{2}+w_{2}),\\ Du_{3}&=\theta e^{u_{0}}(u_{3}+w_{3}),\\ \hdotsfor{2}\end{aligned}\right.\tag{3}\]

Nous avons supposé qu'on savait intégrer l'équation \Go{or-eq-900-1}{(1)}. D'autre part, d'après les paragraphes VII et VIII, on sait intégrer les équations \Go{or-eq-900-3}{(3)}.

Dans la première équation \Go{or-eq-900-3}{(3)}, \(\theta\), \(u_{0}\) et \(\psi\) sont connues, et \(u_{1}\) est la fonction inconnue; dans la seconde, \(\theta\), \(u_{0}\) et \(w_{2}\) sont connues et \(u_{2}\) est la fonction inconnue et ainsi de suite.

Voyons maintenant à quelles inégalités satisfont les fonctions \(u_{k}\) ainsi formées.

Quand \(u_{2}\) atteint son maximum, \(Du_{2}\) doit être négatif; donc
\[u_{2}<-w_{2}.\]

Au contraire, quand \(u_{2}\) atteint son minimum, on doit avoir
\[u_{2}>-w_{2}.\]

Donc le maximum de \(u_{2}\) est plus petit que celui de \((-w_{2})\) et le minimum de \(u_{2}\) plus grand que celui de \((-w_{2})\).

Donc le maximum de \(|u_{2}|\) est plus petit que celui de \(|w_{2}|\).

On verrait de même que le maximum de \(|u_{3}|\) est plus petit que celui de \(|w_{3}|\) et, en général, que le maximum de \(|u_{k}|\) est plus petit que celui de \(|w_{k}|\).

Pour la même raison, le maximum de \(|u_{1}|\) est plus petit que celui de
\[\frac{|\psi|}{\theta e^{u_{0}}}.\]
(Rappelons que \(\theta\) et \(e^{u_{0}}\) sont essentiellement positifs).

\NFolio{PO98}{212}Donc
\[\max\text{ de }|u_{1}|<\frac{\max\left|\frac{\psi}{\theta}\right|}{\min e^{u_{0}}}.\]

Mais \(u_{0}\) satisfait à l'équation
\[Du_{0}=\theta e^{u_{0}}-\varphi.\]

Quand \(u_{0}\) atteint son minimum, on doit donc avoir
\[\theta e^{u_{0}}-\varphi>0\]
et, par conséquent, si \(\varphi\) est toujours positif,
\[\min\text{ de }e^{u_{0}}>\min\left|\frac{\varphi}{\theta}\right|;\]
d'où enfin
\[\max|u_{1}|<\frac{\max\left|\frac{\psi}{\theta}\right|}{\min\left|\frac{\varphi}{\theta}\right|}.\]

Soit \(u_{1}'\), \(u_{2}'\), \(\ldots\), \(u_{k}'\), \(\ldots\) une suite de constantes positives, soit \(w_{k}'\) un polynome formé avec les \(u_{j}'\) comme \(w_{k}\) l'est avec les \(u_{j}\).

Comme les polynomes \(w_{k}\) ont tous leurs coefficients positifs, si l'on suppose
\[u_{1}'>\max|u_{1}|,\quad u_{2}'>\max|u_{2}|,\quad \ldots,\quad u_{k-1}'>\max|u_{k-1}|.\]
on aura
\[w_{k}'>\max|w_{k}|,\]
et si l'on suppose
\[u_{k}'=w_{k}',\]
on aura
\[u_{k}'>\max|w_{k}|>\max|u_{k}|,\]
de sorte que, de proche en proche, on aura
\[\EqKey{or-eq-914-4}u_{k}'=w_{k}',\quad w_{k}'>\max|w_{k}|,\quad u_{k}'>\max|u_{k}|.\tag{4}\]

\NFolio{PO98}{213}Posons maintenant
\[\EqKey{or-eq-915-5}v=\lambda u_{1}'+\lambda^{2}u_{2}'+\ldots;\tag{5}\]
il viendra, d'après la définition des polynomes \(w\) et \(w'\),
\[\begin{aligned}e^{v}=1+\lambda u_{1}'&+\lambda^{2}u_{2}'+\lambda^{3}u_{3}'+\ldots\\&+\lambda^{2}w_{2}'+\lambda^{3}w_{3}'+\ldots\end{aligned}\]
ou, à cause de l'égalité \(u_{k}'=w_{k}'\),
\[\EqKey{or-eq-915-6}e^{v}=2v+1-\lambda u_{1}'.\tag{6}\]

Comme \(u_{1}'\) n'est assujetti qu'à être plus grand que le maximum de \(u_{1}\), je prendrai
\[u_{1}'=\frac{\max\left|\frac{\psi}{\theta}\right|}{\min\left|\frac{\varphi}{\theta}\right|}.\]

De l'équation \Go{or-eq-915-6}{(6)}, je tirerai \(v\) en série ordonnée suivant les puissances de \(\lambda\), et la limite de convergence de cette série correspondra à la valeur de \(\lambda\) pour laquelle l'équation \Go{or-eq-915-6}{(6)} a une racine double.

Or, en différentiant l'équation \Go{or-eq-915-6}{(6)}, je trouve
\[\begin{gathered}e^{v}=2,\quad v=\log 2.\\ \lambda u_{1}'=\log 4-1.\end{gathered}\]

Donc, \emph{la série} (5) \emph{converge, pourvu que}
\[|\lambda u_{1}'|<\log 4-1.\]

Donc, en vertu des inégalités \Go{or-eq-914-4}{(4)},
\[u=u_{0}+\lambda u_{1}+\lambda^{2}u_{2}+\ldots\]
converge absolument et uniformément.

Il en est de même de la série
\[e^{u}=e^{u_{0}}(1+\lambda u_{1}+\lambda^{2}u_{2}+\ldots+\lambda^{2}w_{2}+\ldots).\]

\NFolio{PO98}{214}En effet, les termes de cette série sont respectivement plus petits que ceux de la série convergente (à termes positifs et constants)
\[e^{v+u_{0}}=e^{u_{0}}(1+\lambda u_{1}'+\lambda^{2}u_{2}'+\ldots+\lambda^{2}w_{2}'+\ldots).\]

Formons donc les deux séries
\[\theta e^{u}-\varphi-\lambda\psi=V_{0}+\lambda V_{1}+\lambda^{2}V_{2}+\ldots\]
et
\[\int V_{0}^{1}Gd\omega_{1}+\lambda\int V_{1}^{1}Gd\omega_{1}+\lambda^{2}\int V_{2}^{1}Gd\omega_{1}+\ldots,\]
où j'ai écrit, pour abréger, \(G\), au lieu de
\[G(M,P;M_{1},P_{1}),\]
et où \(V_{k}^{1}\) est la valeur de la fonction \(V_{k}\) au point \(M_{1}\).

La première de ces séries sera uniformément convergente, de sorte que la seconde représentera l'intégrale
\[J=\int(\theta e^{u}-\varphi-\lambda\psi)_{1}Gd\omega_{1},\]
où
\[(\theta e^{u}-\varphi-\lambda\psi)_{1}\]
représente la valeur au point \(M_{1}\) de la fonction
\[\theta e^{u}-\varphi-\lambda\psi.\]

On a donc
\[DJ=\theta e^{u}-\varphi-\lambda\psi.\]

D'autre part, on a
\[\begin{aligned}&D\int V_{0}^{1}Gd\omega_{1}=V_{0}=\theta e^{u_{0}}-\varphi,\\&D\int V_{1}^{1}Gd\omega_{1}=V_{1}=\theta e^{u_{0}}u_{1}-\psi,\\&D\int V_{2}^{1}Gd\omega_{1}=V_{2}=\theta e^{u_{0}}(u_{2}+w_{2}),\end{aligned}\]

\NFolio{PO98}{215}En résumé, si nous posons, pour abréger,
\[\int V_{k}^{1}Gd\omega_{1}=v_{k},\]
on aura
\[Du_{k}=Dv_{k}\]
et, par conséquent,
\[u_{k}=v_{k}+C_{k},\]
\(C_{k}\) étant une constante. Les deux séries
\[u=\sum\lambda^{k}u_{k}\text{ et }\sum\lambda^{k}v_{k}=J\]
sont convergentes et la convergence est uniforme, pourvu que \(M\) reste en dehors d'une petite courbe entourant le point \(P_{1}\).

Soit donc \(u\) la somme de la première série et \(J\) celle de la deuxième; soit \(c\) celle de la série \(\sum\lambda^{k}C_{k}\), on aura
\[C\Sic{74}=J+c\]
et, par conséquent,
\[Du=DJ=\theta e^{u}-\varphi-\lambda\psi.\]

Notre équation est donc satisfaite.

Cela suppose que \(\varphi\) est toujours positif et que les rapports \(\frac{\varphi}{\theta}\) et \(\frac{\psi}{\theta}\) sont limités et partout bien déterminés.

L'équation
\[\EqKey{or-eq-931-7}Du=\theta e^{u}-\alpha\theta\tag{7}\]
admet-elle une solution quelle que soit la constante positive \(\alpha\)?

Oui, car elle admet pour intégrale
\[u=\log\alpha.\]

Soit maintenant l'équation
\[\EqKey{or-eq-933-8}Du=\theta e^{u}-\alpha\theta-\mu\psi,\tag{8}\]
où \(\psi\) est une fonction toujours positive et telle que \(\frac{\psi}{\theta}\) soit limité.

\NFolio{PO98}{216}Est-elle toujours intégrable quelles que soient les constantes positives \(\alpha\) et \(\mu\)?

Changeons \(\mu\) en \(\mu+\lambda\), l'équation devient
\[Du=\theta e^{u}-\alpha\theta-\mu\psi-\lambda\psi,\tag{8 \emph{bis}}\]
qui se ramène à la forme \Go{or-eq-894-2}{(2)} en posant
\[\varphi=\alpha\theta+\mu\psi.\]
Comme \(\mu\psi\) est essentiellement positif, nous avons
\[\min\text{ de }\left|\frac{\varphi}{\theta}\right|>\alpha.\]

Si donc l'équation \Go{or-eq-933-8}{(8)} est intégrable, il en sera de même de (8 \emph{bis}) pourvu que
\[\left|\frac{\lambda}{\alpha}\max\left|\frac{\psi}{\theta}\right|\right|>\log\Sic{75} 4-1.\]

Si donc l'équation \Go{or-eq-933-8}{(8)} est intégrable pour
\[\mu=\mu_{0},\]
elle le sera encore pour
\[\mu_{0}<\mu<\mu_{0}+(\log 4-1)\frac{\alpha}{\max\left|\frac{\psi}{\theta}\right|}\]
et, par conséquent, pour
\[\mu_{0}<\mu<\mu_{0}+\frac{n\alpha}{\max\left|\frac{\psi}{\theta}\right|}(\log 4-1),\]
et comme le nombre \(n\) peut être pris aussi grand que l'on veut, elle sera intégrable pour toutes les valeurs de \(\mu\) supérieures à \(\mu_{0}\).

Or l'équation \Go{or-eq-933-8}{(8)} est intégrable pour \(\mu=0\), puisqu'elle se réduit alors à l'équation \Go{or-eq-931-7}{(7)}; elle est donc intégrable pour toutes les valeurs positives de \(\mu\).

\Right{C. Q. F. D.}
\NFolio{PO98}{217}On peut conclure de là que l'équation
\[\EqKey{or-eq-940-1}Du=\theta e^{u}-\varphi\tag{1}\]
est toujours intégrable pourvu:

1° Que la fonction \(\varphi\) soit toujours positive et ne puisse s'annuler;

2° Que cette fonction reste finie, sauf aux sommets de deuxième et de troisième espèces où \(\theta\) devient iufini\Sic{76};

3° Pourvu, enfin, que le rapport \(\frac{\varphi}{\theta}\) tende vers une limite dèterminée quand on se rapproche de l'un de ces sommets et que cette limite ne soit ni nulle, ni infinie.

Dans ces conditions, en effet, le rapport \(\frac{\varphi}{\theta}\) restera constamment compris entre deux limites positives, de telle façon que
\[\beta>\frac{\psi}{\theta}\Sic{77}>\alpha.\]
Nous pourrons poser
\[\varphi=\alpha\theta+\psi.\]
Alors \(\psi\) sera toujours positif et le rapport \(\frac{\psi}{\theta}\) sera limité.

L'équation
\[Du=\theta e^{u}-\alpha\theta-\mu\psi\]
sera donc intégrable pour toutes les valeurs positives de \(\mu\) et, en particulier, pour la valeur \(1\).

\Right{C. Q. F. D.}
Dans le cas particulier des fonctions fuchsiennes de la première espèce, il n'y a pas de sommets de deuxième et de troisième espèce, la fonction \(\theta\) est toujours finie, et l'équation \Go{or-eq-940-1}{(1)} est intégrable si la fonction \(\varphi\) est toujours positive et toujours finie. Elle l'est, en particulier, si \(\varphi\) est une constante positive.

Supposons maintenant que \(\varphi\) soit toujours finie, mais ne soit pas toujours positive. Soit \(\varphi_{0}\) la valeur moyenne de \(\varphi\), de telle sorte que
\[\varphi_{0}\int d\omega=\int\varphi d\omega.\] \NFolio{PO98}{218}Il existera alors une fonction \(v\) qui satisfera à
\[Dv=\varphi_{0}-\varphi,\]
puisque \(\int(\varphi_{0}-\varphi)d\omega=0\). (Cf § VI).

Il existera une fonction \(w\) satisfaisant à
\[Dw=\theta e^{v}e^{w}-\varphi_{0},\]
pourvu que la constante \(\varphi_{0}\) soit positive.

La fonction
\[u=v+w\]
satisfera alors à
\[Du=\theta e^{u}-\varphi.\]

Donc, \emph{dans le cas des fonctions fuchsiennes de première espèce, c'est-à-dire dans le cas où \(\theta\) est toujours fini, si, d'ailleurs, la fonction \(\varphi\) est toujours finie, la condition nécessaire et suffisante pour que l'équation} \Go{or-eq-940-1}{(1)} \emph{soit intégrable, c'est que la valeur moyenne de \(\varphi\) soit positive.}

On peut généraliser ce résultat pour le cas où il y a des sommets de deuxième et de troisième espèce.

Supposons, en effet, que la fonction \(\varphi\) soit toujours finie, sauf aux sommets de deuxième et de troisième espèce, où le rapport \(\frac{\varphi}{\theta}\) tend vers une limite positive déterminée qui n'est ni nulle, ni infinie.

Supposons de plus que
\[\int\varphi d\omega>0.\]
Il est évident qu'on peut poser
\[\varphi=\varphi_{1}+\varphi_{2}\]
et cela de telle façon:

1° Que \(\varphi_{1}\) soit toujours positive;

2° Que \(\varphi_{2}\) soit toujours finie;

3° Que
\[\int\varphi_{2}d\omega=0.\]

\NFolio{PO98}{219}Alors le rapport \(\frac{\varphi_{1}}{\theta}\) tendra vers une limite finie et différente de \(0\) dans le voisinage des sommets et l'on aura
\[\int\varphi_{1}d\omega>0.\]
Donc on trouvera des fonctions \(v\) et \(w\) qui satisferont à
\[\begin{aligned}Dv&=-\varphi_{2},\\ Dw&=\theta e^{v}e^{w}-\varphi_{1}.\end{aligned}\]
La fonction
\[u=v+w\]
satisfait alors à l'équation \Go{or-eq-940-1}{(1)}.

\emph{Donc l'équation est intégrable aux conditions suivantes:}

1° \emph{Si la valeur moyenne de \(\varphi\) est positive;}

2° \emph{Si le rapport \(\frac{\varphi}{\theta}\) tend vers une limite positive finie et différente de \(0\) quand on se rapproche d'un sommet de deuxième ou de troisième espèce.}

Il subsiste encore une restriction dont je voudrais me débarrasser.

Le rapport \(\frac{\varphi}{\theta}\) doit être fini aux sommets de deuxième et de troisième espèce, et, de plus, \emph{en ces sommets, il ne doit pas s'annuler}. Cette restriction est essentielle en ce qui concerne les sommets de troisième espèce, mais elle doit disparaître en ce qui concerne ceux de deuxième espèce.

Soit, en effet, \(\psi\) une fonction quelconque assujettie aux conditions suivantes:

1° Sa valeur moyenne sera nulle; 2° elle est finie partout, sauf aux sommets de deuxième espèce; 3° aux sommets de deuxième espèce, le rapport \(\frac{\psi}{\theta}\) sera positif et différent de zéro; on pourra alors, en vertu des principes du § VI, intégrer l'équation
\[Dv=\psi.\]
On ne le pourrait pas si nous avions supposé que le rapport \(\frac{\psi}{\theta}\) était \NFolio{PO98}{220}différent de \(0\) aux sommets de troisième espèce. L'intégrale
\[\int\psi_{1}G(M,P;M_{1},P_{1})d\omega_{1}\]
ne serait pas alors restée finie quand \(M\) serait venu en un de ces sommets.

Soit, d'autre part, l'équation
\[\EqKey{or-eq-966-1}Du=\theta e^{u}-\varphi\tag{1}\]
et supposons que \(\varphi\) satisfasse aux conditions suivantes:

1° On a
\[\int\varphi d\omega>0;\]

2° Le rapport \(\frac{\varphi}{\theta}\) a partout une valeur finie et déterminée;

3° Aux sommets de deuxième espèce, cette valeur peut être positive, négative ou nulle;

4° Aux sommets de troisième espèce, elle sera positive et différente de zéro.

Si nous posons
\[u-\lambda v=w,\]
il viendra
\[\EqKey{or-eq-971-9}Dw=\theta e^{\lambda v}e^{w}-\varphi-\lambda\psi.\tag{9}\]
Nous pourrons prendre la constante positive \(\lambda\) assez grande pour que, aux sommets de deuxième espèce, les rapports
\[\frac{\varphi+\lambda\psi}{\theta},\quad \frac{\varphi+\lambda\psi}{\theta e^{\lambda v}}\]
soient positifs, et, en effet, \(\frac{\psi}{\theta}\) est positif, \(\left|\frac{\varphi}{\theta}\right|\) est limité.

Aux sommets de troisième espèce, ces rapports sont égaux à
\[\frac{\varphi}{\theta},\quad \frac{\varphi}{\theta e^{\lambda v}}\]
et, par conséquent, positifs d'après l'hypothèse.

\NFolio{PO98}{221}On pourra donc intégrer l'équation \Go{or-eq-971-9}{(9)} et, par conséquent, l'équation \Go{or-eq-966-1}{(1)}.

En résumé, \emph{voici les conditions pour que l'équation} \Go{or-eq-966-1}{(1)} \emph{soit intégrable:}

1° On doit avoir
\[\int\varphi d\omega>0;\]

2° Le rapport \(\frac{\varphi}{\theta}\) doit avoir partout une valeur finie et déterminée;

3° Cette valeur, qui peut être quelconque aux sommets de deuxième espèce, doit être positive et différente de zéro aux sommets de troisième espèce.

\Head{\HeadMark{2-h978}{XI. — Application aux fonctions fuchsiennes}XI. --- Application aux fonctions fuchsiennes.}
Nous venons de voir à quelles conditions peut s'intégrer l'équation \Go{or-eq-979-1}{(1)} du paragraphe précédent; or, au début de ce travail, nous avons montré que la formation des fonctions fuchsiennes dépend de l'intégration d'une équation de même forme,
\[\EqKey{or-eq-979-1}DU=\theta e^{U}-\Phi.\tag{1}\]
Voyons si elle satisfait aux conditions énoncées.

La fonction \(\Phi\) est finie, sauf aux sommets de troisième espèce, et en ces sommets la valeur du rapport \(\frac{\Phi}{\theta}\) est finie, déterminée, positive et différente de zéro; c'est ce que nous avons montré à la fin du § IV.

Il reste donc à vérifier que l'on a
\[\int\Phi d\omega>0.\]
Je rappelle que
\[-\Phi=D\log\frac{d\Omega}{d\omega}+Dh,\]
\(h\) étant une fonction partout finie, sauf aux sommets de deuxième et \NFolio{PO98}{222}de troisième espèce et telle que la différence
\[\EqKey{or-eq-981-2}h-\left(2-\frac{2}{n}\right)\log|Z-A|\tag{2}\]
reste finie aux sommets de deuxième espèce et que la différence
\[\EqKey{or-eq-981-3}h-2\log|Z-A|-2\log\log|Z-A|\tag{3}\]
reste finie aux sommets de troisième espèce.

Nous supposerons que \(Z\) est lié à \(Z'\) par une relation algébrique
\[F(Z,Z')=0.\]
Cette relation représente une courbe algébrique d'ordre \(m\); je puis, sans restreindre la généralité, supposer que cette courbe a ses \(m\) directions asymptotiques distinctes et qu'elle n'a d'autre singularité que des points doubles ordinaires.

Je puis supposer aussi que les sommets de deuxième ou de troisième espèce ne correspondent ni à un point double de la courbe, ni à un point à l'infini, ni à un point où la tangente est parallèle à l'axe des \(Z\)\Sic{78} [c'est ce qui m'a permis tout à l'heure d'écrire \(Z-A\) et non \(Z''-A''\) dans les formules \Go{or-eq-981-2}{(2)} et \Go{or-eq-981-3}{(3)}].

Cela posé, quand \(\log\frac{d\Omega}{d\omega}\) devient-il infini?

1° Quand \(\frac{d\Omega}{d\omega}\) devient infini, c'est-à-dire quand le point \(Z\), \(Z'\) s'éloigne à l'infini sur l'une des branches asymptotiques de la courbe;

2° Aux points où la tangente est parallèle à l'axe des \(Z\)\Sic{79}, on a
\[\frac{dZ}{dZ'}=0\]
et, par conséquent,
\[\frac{d\Omega}{d\Omega'}=0\]
et, comme \(\frac{d\Omega'}{d\omega}\) est fini, \(\frac{d\Omega}{d\omega}\) est nul;

\NFolio{PO98}{223}3° Aux points doubles, on a, à la fois,
\[\frac{dF}{dZ}=\frac{dF}{dZ'}=0;\]
mais \(Z'\) est fonction holomorphe de \(Z\) et \(\frac{d\Omega}{d\omega}\) reste fini.

Nous avons donc
\[\begin{aligned}\Phi&=D\psi,\\ \psi&=-\log\frac{d\Omega}{d\omega}-h\end{aligned}\]
et \(\psi\) devient logarithmiquement infini en un certain nombre de points singuliers qui se répartissent en quatre sortes:

\emph{Première sorte.} --- Ce sont les \(m\) points à l'infini de la courbe \(F=0\).

\emph{Deuxième sorte.} --- Ce sont les points où \(\frac{dF}{dZ'}=0\); leur nombre est
\[m(m-1)-2d,\]
\(d\) étant le nombre des points doubles, ou bien
\[2m+2p-2,\]
\(p\) étant le genre de la courbe.

\emph{Troisième sorte.} --- Ce sont les sommets de deuxième espèce.

\emph{Quatrième sorte.} --- Ce sont les sommets de troisième espèce.

Entourons chacun de ces points singuliers d'une courbe infiniment petite. La surface de Klein se trouve partagée en deux régions; la région intérieure à ces petites courbes qui est infiniment petite et la région extérieure qui est finie.

L'intégrale \(\int\Phi d\omega\), étendue à la région intérieure, est infiniment petite. L'intégrale étendue à la région extérieure est
\[\int\Phi d\omega=\int D\psi d\omega=\int\frac{d\psi}{dn}d\sigma,\]
en vertu de l'équation (3 \emph{bis}) du § III; \(dn\) et \(d\sigma\) sont définis comme au § III, que la surface de Klein soit isotrope ou anisotrope.

\NFolio{PO98}{224}L'intégrale du troisième membre est étendue au périmètre de toutes les petites courbes; mais il faut observer que les \(dn\) positifs doivent être comptés vers l'extérieur de la région où se fait l'intégration double, c'est-à-dire vers l'\emph{intérieur} de la petite courbe.

Considérons d'abord une petite courbe entourant un des \(m\) points singuliers de la première sorte; ceux où \(Z\) devient infini.

Nous prendrons
\[Z''=\frac{1}{Z},\]
d'où
\[\frac{d\Omega}{d\Omega''}=\left|\frac{dZ}{dZ''}\right|^{2}=\frac{1}{|Z''|^{4}}.\]
A l'intérieur de notre petite courbe nous avons donc
\[\psi=4\log|Z''|-\log\frac{d\Omega''}{d\omega}-h.\]
Or, \(\log\frac{d\Omega''}{d\omega}+h\) reste fini; notre intégrale est donc égale, en négligeant des infiniment petits, à
\[4\int\frac{d\log|Z''|}{dn}d\sigma,\]
ou bien, toujours avec les notations du § III,
\[4\int\frac{d\log|Z''|}{dN''}dS'',\]
\(dS''\) et \(dN''\) étant les arcs infiniment petits qui correspondent sur le plan des \(Z''\) aux arcs \(d\sigma\) et \(dn\) de la surface de Klein.

Si nous posons
\[Z''=\rho e^{i\omega}\]
et si l'on suppose que la petite courbe a pour équation \(\rho=\text{const.}\), et correspond à un cercle sur le plan des \(Z''\); cette intégrale peut s'écrire
\[-4\int\frac{d\log\rho}{d\rho}\rho d\omega=-4\int d\omega=-8\pi.\] \NFolio{PO98}{225}J'ai mis le signe \(-\), parce que les \(dN''\) positifs doivent être comptés vers l'intérieur du petit cercle \(\rho=\text{const.}\)

Considérons maintenant une petite courbe entourant un des
\[2m+2p-2\]
points singuliers de la deuxième sorte.

Soit \(Z=A\), \(Z'=A'\) ce point singulier. Nous aurons
\[\psi=-\log\frac{d\Omega}{d\omega'}-\log\frac{d\Omega'}{d\Omega}\Sic{80}-h.\]
D'autre part, on aura
\[Z-A=(Z'-A')^{2}H,\]
\(H\) étant une série ordonnée suivant les puissances de \(Z'-A'\) et ne s'annulant pas pour \(Z'=A'\).

On en déduit
\[\frac{dZ}{dZ'}=(Z'-A')H',\]
\(H'\) ne s'annulant pas pour \(Z'=A'\).

Il vient donc
\[\log\frac{d\Omega}{d\Omega'}=2\log\left|\frac{dZ}{dZ'}\right|=2\log|Z'-A'|+2\log H',\]
d'où
\[\psi=-2\log|Z'-A'|-2\log H'-\log\frac{d\Omega'}{d\omega}-h.\]
L'expression
\[2\log H'+\log\frac{d\Omega'}{d\omega}+h\]
reste finie; donc l'intégrale se réduit à
\[-2\int\frac{d\log|Z'-A'|}{dn}d\sigma.\]
Le même calcul montrerait que cette intégrale est égale à \(4\pi\).

Considérons une courbe entourant un point singulier de la troisième \NFolio{PO98}{226}sorte; il vient
\[h=\left(2-\frac{2}{n}\right)\log|Z-A|+h_{1},\]
\(h_{1}\) étant fini et, par conséquent,
\[\psi=\left(\frac{2}{n}-2\right)\log|Z-A|-h_{1}-\log\frac{d\Omega}{d\omega},\]
\(h_{1}+\log\frac{d\Omega}{d\omega}\) étant fini.

Notre intégrale est donc égale à
\[\left(\frac{2}{n}-2\right)\int\frac{d\log|Z-A|}{dn}d\sigma\]
(dans cette formule, la lettre \(n\) figure deux fois dans deux sens différents; \(n\) est un nombre entier et \(dn\) une longueur infiniment petite; mais aucune confusion n'est à craindre), c'est-à-dire, toujours d'après le même raisonnement, à
\[4\pi\left(1-\frac{1}{n}\right).\]
Passons enfin aux sommets de la quatrième sorte; on a
\[h=2\log|Z-A|+2\log\log|Z-A|+h_{1},\]
\(h_{1}\) restant fini; notre intégrale se réduit donc à
\[-2\int\frac{d\log|Z-A|}{dn}d\sigma-2\int\frac{d\log\log|Z-A|}{dn}d\sigma.\]
La première intégrale se réduit à \(4\pi\). Quant à la seconde, si nous posons
\[Z-A=\rho e^{i\omega}\]
et si nous supposons que la petite courbe a pour équation \(\rho=\text{const.}\), elle se réduit à
\[+2\int\frac{d\log\log\rho}{d\rho}\rho d\omega=2\int\frac{d\omega}{\log\rho}\]
et tend vers zéro quand \(\rho\) tend vers zéro.

L'intégrale se réduit donc finalement à \(4\pi\).

\NFolio{PO98}{227}En résumé, nous trouvons:

1° Pour les \(m\) points de la première sorte:
\[-8m\pi;\]

2° Pour les \(2m+2p-2\) points de la deuxième sorte:
\[8m\pi+8p\pi-8\pi;\]

3° Pour les \(q\) points de la troisième sorte (sommets de la deuxième espèce):
\[4\pi\left(q-\sum\frac{1}{n}\right),\]

4° Pour les \(q'\) points de la quatrième sorte (sommets de la troisième espèce):
\[4q'\pi.\]

Nous avons donc finalement
\[\int\Phi d\omega=4\pi\left(2p-2+q+q'-\sum\frac{1}{n}\right).\]

Considérons le polygone fuchsien \(R_{0}\), et soit \(2k\) le nombre de ses côtés, \(h\) le nombre des cycles de sommets de première espèce, \(q\) et \(q'\) ceux des cycles de sommets de deuxième et de troisième espèce.

La somme des angles est égale à
\[2\pi\left(h+\sum\frac{1}{n}\right).\]
Le déficit angulaire (proportionnel à la surface non euclidienne) est
\[2\pi\left(k-1-h-\sum\frac{1}{n}\right).\]
On a, d'autre part,
\[p=\frac{k+1-h-q-q'}{2},\]
d'où
\[k=2p-1+h+q+q',\] \NFolio{PO98}{228}ce qui montre que le déficit angulaire est égal à
\[2\pi\left(2p-2+q+q'-\sum\frac{1}{n}\right).\]
L'intégrale \(\int\Phi d\omega\) est donc égale au double du déficit angulaire.

\emph{Elle est donc positive.}

\Right{C. Q. F. D.}
\noindent Donc l'équation
\[DU=\theta e^{U}-\Phi\]
peut s'intégrer; donc, dans tout type fuchsien, il y a une équation fuchsienne.

Le théorème fondamental est démontré pour toutes les fonctions fuchsiennes qui n'existent qu'à l'intérieur du cercle fondamental; je me réserve d'y revenir en ce qui concerne les autres fonctions fuchsiennes et en particulier celles de la troisième famille.

\Head{\HeadMark{2-h1018}{XII. — Formation des équations fuchsiennes}XII. --- Formation des équations fuchsiennes.}
Soit
\[\EqKey{or-eq-1019-1}\frac{d^{2}v}{dZ^{2}}=v\varphi(Z,Z')\tag{1}\]
notre équation fuchsienne, où \(\varphi\) est une fonction rationnelle des deux variables \(Z\) et \(Z'\) liées par la relation algébrique
\[f(Z,Z')=0.\tag{2}\]
Les deux intégrales fondamentales de cette équation seront
\[v_{1}=\sqrt{\frac{dZ}{dz}},\quad v_{2}=z\sqrt{\frac{dZ}{dz}}\]
et \(Z\) sera une fonction fuchsienne de \(z\).

Si l'on désigne par \(v_{1}^{0}\) et \(v_{2}^{0}\) les imaginaires conjuguées de \(v_{1}\) et \(v_{2}\), on aura
\[v_{1}^{0}=\sqrt{\frac{dZ_{0}}{dz_{0}}},\quad v_{2}^{0}=z_{0}\sqrt{\frac{dZ_{0}}{dz_{0}}}.\] \NFolio{PO98}{229}D'autre part, nous avons posé
\[e^{u}=\frac{dz}{dZ}\frac{dz_{0}}{dZ_{0}}(1-zz_{0})^{-2},\]
d'où
\[e^{-\frac{u}{2}}=\sqrt{\frac{dZ}{dz}}\sqrt{\frac{dZ_{0}}{dz_{0}}}(1-zz_{0}),\]
ou bien
\[e^{-\frac{u}{2}}=v_{1}v_{1}^{0}-v_{2}v_{2}^{0}.\]
L'exponentielle \(e^{-\frac{u}{2}}\) est une fonction de \(Z\) et \(Z_{0}\) et nous avons, dans ce Mémoire, appris à former cette fonction pour les couples de valeurs \(Z\) et \(Z_{0}\) qui sont imaginaires conjuguées.

Cela posé, il vient
\[\frac{d^{2}e^{-\frac{u}{2}}}{dZ^{2}}=\frac{d^{2}v_{1}}{dZ^{2}}v_{1}^{0}-\frac{d^{2}v_{2}}{dZ^{2}}v_{2}^{0};\]
ou, à cause de l'équation \Go{or-eq-1019-1}{(1)},
\[\frac{d^{2}e^{-\frac{u}{2}}}{dZ^{2}}=e^{-\frac{u}{2}}\varphi(Z,Z'),\]
ou enfin,
\[-\frac{1}{2}\frac{d^{2}u}{dZ^{2}}+\frac{1}{4}\left(\frac{du}{dZ}\right)^{2}=\varphi.\]
La fonction \(u\) est connue pour tous les couples de valeurs conjuguées de \(Z\) et \(Z_{0}\), c'est-à-dire pour toutes les valeurs réelles de \(X\) et de \(Y\) (en posant \(Z=X+iY\)).

On connaît donc aussi pour toutes les valeurs réelles de \(X\) et de \(Y\) les dérivées \(\frac{du}{dX}\) et \(\frac{du}{dY}\) et, par conséquent,
\[\begin{aligned}\frac{du}{dZ}&=\frac{1}{2}\left(\frac{du}{dX}+\frac{du}{idY}\right),\\ \frac{d^{2}u}{dZ^{2}}&=\frac{1}{2}\Sic{81}\left(\frac{d^{2}u}{dX^{2}}+\frac{2d^{2}u}{idXdY}-\frac{d^{2}u}{dY^{2}}\right).\end{aligned}\]
Nous connaissons donc \(\varphi\) et, par conséquent, l'équation fuchsienne est \NFolio{PO98}{230}formée. Il est aisé de vérifier que \(\varphi\) est fonction de \(Z\) seulement; en effet,
\[\frac{d\varphi}{dZ_{0}}=-\frac{1}{2}\frac{d^{3}u}{dZ^{2}dZ_{0}}+\frac{1}{2}\frac{du}{dZ}\frac{d^{2}u}{dZdZ_{0}}.\]
Or
\[\frac{d^{2}u}{dZdZ_{0}}=2e^{u},\quad \frac{d^{3}u}{dZ^{2}dZ_{0}}=2e^{u}\frac{du}{dZ}.\]
Donc
\[\frac{d\varphi}{dZ_{0}}=0.\]

\Right{C. Q. F. D.}
\noindent On vérifierait facilement les autres propriétés de la fonction \(\varphi\).

Ces considérations peuvent nous permettre d'entrevoir une autre démonstration de l'existence de l'équation fuchsienne.

Supposons que nous considérions les équations d'un même type fuchsien; la fonction \(\varphi\) qui y figurera ne sera pas entièrement arbitraire; elle dépendra seulement d'un nombre fini \(N\) de paramètres.

Les intégrales \(v_{1}\) et \(v_{2}\) dépendront de ces \(N\) paramètres et, en plus, de quatre constantes d'intégration.

Si l'on forme de cette manière l'expression
\[e^{-\frac{u}{2}}=v_{1}v_{1}^{0}-v_{2}v_{2}^{0},\]
ce sera une fonction de \(X\) et de \(Y\) qui dépendra de \(N+4\) paramètres. Seulement la fonction ainsi définie pourrait n'être pas uniforme sur la surface de Klein; on la rendrait uniforme par des coupures.

On formerait ensuite l'intégrale du § IX et l'on répéterait le raisonnement de ce paragraphe fondé sur le calcul des variations. Mais cette fois \emph{ce raisonnement serait rigoureux}, parce que l'intégrale ne dépendrait plus d'une fonction arbitraire, mais d'un certain nombre de constantes arbitraires.

On serait donc certain qu'elle a un minimum.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{3}{No. 3}{3. Courbes algébriques et Arithmétique (1901)}
\Source{\emph{J.\ Math.\ Pures Appl.} (5) 7 (1901), pp.~161--233}
\PaperTitle{\NFolio{PO01}{161}Sur les propriétés arithmétiques des courbes algébriques;}
\Center{Par M. H. POINCARÉ.}
\Head{\HeadMark{3-h1032}{I. — Introduction}I. --- Introduction.}
Les propriétés arithmétiques de certaines expressions et, en particulier, celles des formes quadratiques binaires, se rattachent de la façon la plus étroite à la transformation de ces formes par des substitutions linéaires à coefficients entiers. Je n'ai pas à insister ici sur le parti qui a été tiré de l'étude de ces substitutions et qui est assez connu de tous ceux qui s'intéressent à l'Arithmétique.

On peut supposer que l'étude de groupes de transformations analogues est appelée à rendre de grands services à l'Arithmétique. C'est ce qui m'engage à publier les considérations suivantes, bien qu'elles constituent plutôt un programme d'étude qu'une véritable théorie.

Je me suis demandé si beaucoup de problèmes d'Analyse indéterminée ne pourraient pas être rattachés les uns aux autres par un lien systématique, grâce à une classification nouvelle des polynomes homogènes d'ordre supérieur de trois variables, analogue à certains égards à la classification des formes quadratiques.

Cette classification aurait pour base le groupe des transformations birationnelles \emph{à coefficients rationnels} que peut subir une courbe algébrique.

\NFolio{PO01}{162}\Head{\HeadMark{3-h1037}{II. — Courbes unicursales}II. --- Courbes unicursales.}
Soit \(f(x,y,z)\) un polynome homogène en \(x\), \(y\), \(z\), à coefficients entiers. On pourra regarder l'équation
\[f(x,y,z)=0\]
comme représentant une courbe algébrique plane en coordonnées homogènes. Deux courbes \(f=0\) et \(f_1=0\) seront alors regardées comme \emph{équivalentes} ou appartenant à la même \emph{classe}, si l'on peut passer de l'une à l'autre par une transformation birationnelle, \emph{à coefficients entiers ou rationnels.}

J'observe d'abord que deux droites
\[ax+by+cz=0,\quad a_1x+b_1y+c_1z=0\]
(où les coefficients des premiers membres sont, bien entendu, entiers ou rationnels) sont toujours équivalentes. Il suffit, en effet, de faire correspondre au point \(M\) de la première droite le point \(M_1\) de la seconde droite, de telle façon que la droite \(MM_1\) aille passer par un point donné fixe \(F\) \emph{à coordonnées rationnelles.} Il n'y a donc qu'une seule classe de droites.

Considérons maintenant les coniques.

Soit donc \(f=0\) l'équation d'une conique. Si cette conique passe par un point \(C\) à coordonnées rationnelles (c'est ce que j'appellerai pour abréger un \emph{point rationnel}), elle est équivalente à une droite. Il suffit, en effet, de considérer une droite quelconque \(D\) à coefficients rationnels (ce que j'appellerai une \emph{droite rationnelle}) et de faire correspondre à un point \(M\) de la conique, un point \(M_1\) de la droite \(D\) tel que les trois points \(MM_1C\) soient en ligne droite.

Il résulte immédiatement de là que, si une conique admet un point rationnel, elle en admet une infinité. On peut le voir aussi comme il suit. Soit \(C\) un point rationnel de la conique, soit \(P\) un point rationnel \emph{quelconque} du plan. Joignons \(PC\), cette droite coupera la conique en un second point \(M\) qui sera évidemment rationnel.

\NFolio{PO01}{163}Les coniques qui admettent un point rationnel forment donc une seule classe, et cette classe comprend également toutes les droites. Reconnaître si une conique admet un point rationnel, c'est un problème que Gauss nous a enseigné à résoudre, dans son Chapitre des \emph{Disquisitiones}, intitulé \emph{Representatio ciffræ.}

Les coniques qui n'ont pas de point rationnel se répartissent en plusieurs classes et les conditions de cette répartition se déduisent immédiatement des principes de ce même Chapitre de Gauss.

Considérons maintenant une cubique unicursale (à coefficients rationnels), cette cubique a un point double qui, étant unique, est forcément rationnel. Soit \(C\) ce point double, je dis que notre cubique est équivalente à une droite. En effet, soit \(D\) une droite rationnelle quelconque, nous pouvons faire correspondre au point \(M\) de la cubique un point \(M_1\) de la droite \(D\), de telle façon que la droite \(MM_1\) passe en \(C\).

Les mêmes principes sont applicables à une courbe unicursale quelconque. Soit \(f=0\) une courbe unicursale rationnelle de degré \(m\); elle aura \(\frac{(m-1)(m-2)}{2}\) points doubles. Par ces
\[\frac{(m-1)(m-2)}{2}\]
points doubles, je puis faire passer \(\infty^{m-2}\) courbes de degré \(m-2\). Comme nos \(\frac{(m-1)(m-2)}{2}\) points doubles sont les seuls points doubles d'une courbe à coefficients rationnels, toute fonction symétrique de leurs coordonnées sera rationnelle.

D'où il suit que je pourrai faire passer par ces points doubles et par \(m-2\) points rationnels pris à volonté dans le plan une courbe de degré \(m-2\), et une seule, et que \emph{cette courbe sera rationnelle} (je veux dire à coefficients rationnels).

L'équation générale des courbes de degré \(m-2\) passant par les points doubles sera donc de la forme suivante
\[\alpha_1\varphi_1+\alpha_2\varphi_2+\ldots+\alpha_{m-1}\varphi_{m-1}=0,\]
les \(\alpha\) étant des coefficients arbitraires et les \(\varphi\) étant des polynomes entiers \NFolio{PO01}{164}homogènes d'ordre \(m-2\) en \(x\), \(y\), \(z\), à coefficients rationnels.

Posons
\[\EqKey{or-eq-1049-1}\frac{\xi_1}{\varphi_1}=\frac{\xi_2}{\varphi_2}=\ldots=\frac{\xi_{m-1}}{\varphi_{m-1}}. \tag{1}\]

Si nous regardons les \(\xi\) comme les coordonnées homogènes d'un point dans l'espace à \(m-2\) dimensions, les équations \Go{or-eq-1049-1}{(1)} définissent une transformation qui change la courbe unicursale plane \(f=0\) en une certaine courbe de cet espace à \(m-2\) dimensions; cette courbe, je l'appelle \(K\).

J'observe d'abord que cette courbe est de degré \(m-2\). En effet, soit
\[\alpha_1\xi_1+\alpha_2\xi_2+\ldots+\alpha_{m-1}\xi_{m-1}=0\]
l'équation d'un plan quelconque de l'espace à \(m-2\) dimensions; pour avoir les points d'intersection de ce plan avec \(K\), je n'ai qu'à chercher ceux de \(f=0\) avec la courbe
\[\alpha_1\varphi_1+\alpha_2\varphi_2+\ldots+\alpha_{m-1}\varphi_{m-1}=0.\]

Cette courbe étant de degré \(m-2\), le nombre total des points d'intersection est \(m(m-2)\), dont \((m-1)(m-2)\) sont confondus avec les points doubles et dont \(m-2\) seulement sont mobiles.

Le nombre des points d'intersection du plan et de \(K\) est donc \(m-2\).

\Right{C. Q. F. D.}
Je remarque ensuite que la transformation \Go{or-eq-1049-1}{(1)} est birationnelle; en effet, d'abord l'on a directement les rapports des \(\xi\) en fonctions rationnelles de \(x\), \(y\), \(z\) à coefficients rationnels. Je cherche maintenant à exprimer inversement les rapports des trois coordonnées \(x\), \(y\), \(z\) en fonctions des \(\xi\).

Pour avoir \(\frac{x}{z}\) par exemple, je prends deux quelconques des équations \Go{or-eq-1049-1}{(1)}, par exemple,
\[\frac{\xi_1}{\varphi_1}=\frac{\xi_2}{\varphi_2}=\frac{\xi_3}{\varphi_3},\] \NFolio{PO01}{165}et entre l'équation \(f=0\) et ces deux équations j'élimine \(\frac{y}{z}\); il restera deux équations
\[\EqKey{or-eq-1056-2}F=0,\quad F_1=0, \tag{2}\]
dont les premiers membres seront homogènes en \(x\), \(z\) d'une part, en \(\xi_1\), \(\xi_2\), \(\xi_3\) d'autre part. Entre ces deux équations, éliminons maintenant \(\frac{x}{z}\) par la méthode du plus grand commun diviseur. Nos divisions successives nous conduiront à une série d'équations:
\[F_2=0,\quad F_3=0,\quad \ldots,\quad F_p=0,\]
dont les premiers membres seront des polynomes homogènes en \(x\), \(z\) d'une part, en \(\xi_1\), \(\xi_2\), \(\xi_3\) d'autre part, et \emph{à coefficients rationnels.} Mais dans cette série, le degré des polynomes successifs en \(x\) et \(z\) ira en décroissant. La dernière équation \(F_p=0\) ne contiendra plus \(x\) et \(z\); elle exprimera la condition pour que les deux équations \Go{or-eq-1056-2}{(2)} aient une racine commune.

C'est donc l'équation de la projection de la courbe \(K\) sur le plan à 2 dimensions
\[\xi_4=\xi_5=\ldots=\xi_{m-1}=0.\]

L'équation précédente \(F_{p-1}=0\) est homogène du premier degré en \(x\) et en \(z\). On en tirera donc le rapport \(\frac{x}{z}\) en fonction rationnelle de \(\xi_1\), \(\xi_2\), \(\xi_3\) à coefficients rationnels, à moins que \(F_{p-1}=0\) ne se réduise à une identité, soit par elle-même, soit en vertu de \(F_p=0\). Mais si cette dernière circonstance se présentait, cela voudrait dire que les équations
\[f=0,\quad \frac{\xi_1}{\varphi_1}=\frac{\xi_2}{\varphi_2}=\frac{\xi_3}{\varphi_3}\]
ont deux solutions communes toutes les fois qu'elles en ont une. Or la théorie \emph{algébrique} des courbes unicursales, sur laquelle je n'ai pas à revenir, nous apprend qu'il n'en est pas ainsi. Nous n'avons donc pas à nous occuper de cette exception qui ne se présentera pas.

\NFolio{PO01}{166}La conclusion est que la transformation \Go{or-eq-1049-1}{(1)} est une transformation birationnelle à coefficients rationnels (je dirai pour abréger une \emph{transformation purement rationnelle}) et même qu'il en est de même de la transformation
\[\frac{\xi_1}{\varphi_1}=\frac{\xi_2}{\varphi_2}=\frac{\xi_3}{\varphi_3},\]
qui transforme la courbe plane \(f=0\) en la courbe plane \(F_p=0\).

La courbe unicursale plane \(F_p=0\), étant la projection de \(K\), est de degré \(m-2\), d'où cette conséquence:

Une courbe unicursale rationnelle est toujours équivalente à une autre courbe unicursale dont le degré est de deux unités plus petit.

De proche en proche, on arrive au résultat suivant:

\emph{Une courbe unicursale rationnelle est toujours équivalente à une droite ou à une conique.}

Sur une droite ou sur une conique rationnelles, il y a une infinité de couples de points, tels que toutes fonctions symétriques de leurs coordonnées soient rationnelles (c'est ce que j'appellerai des \emph{couples rationnels}); ces couples rationnels s'obtiennent sur une conique en coupant cette conique par une droite rationnelle quelconque.

Donc, \emph{sur une courbe unicursale rationnelle quelconque, il y a toujours une infinité de couples rationnels.}

Sur une droite rationnelle, il y a toujours une infinité de points rationnels.

Donc, \emph{sur une courbe unicursale rationnelle quelconque de degré impair, il y a une infinité de points rationnels.}

Ces résultats peuvent encore s'obtenir d'une autre manière.

J'appellerai \emph{groupe rationnel} un groupe de points tels que toute fonction symétrique de leurs coordonnées soit rationnelle.

Je dis d'abord que, sur la courbe \(f=0\), il y a une infinité de groupes rationnels de \(m-2\) points. On les obtient de la façon suivante:

Considérons la courbe de degré \(m-2\)
\[\alpha_1\varphi_1+\alpha_2\varphi_2+\ldots+\alpha_{m-1}\varphi_{m-1}=0,\]
et donnons aux coefficients arbitraires \(\alpha\) des valeurs rationnelles.

\NFolio{PO01}{167}Cette courbe coupera \(f=0\) en \(m-2\) points, outre les points doubles, et ces \(m-2\) points formeront évidemment un groupe rationnel.

Je dis maintenant qu'il y a une infinité de couples rationnels.

En effet, par les points doubles, je puis faire passer \(\infty^{2(m-1)}\) courbes de degré \(m-1\). Prenons ensuite deux groupes rationnels de \(m-2\) points; par les points doubles et par ces deux groupes, je pourrai faire passer \(\infty^{2}\) courbes de degré \(m-1\) dont l'équation générale pourra s'écrire
\[\EqKey{or-eq-1074-3}\alpha_1\psi_1+\alpha_2\psi_2+\alpha_3\psi_3=0, \tag{3}\]
où les \(\alpha\) sont des coefficients arbitraires et les \(\psi\) des polynomes homogènes de degré \(m-1\) en \(x\), \(y\), \(z\), \emph{à coefficients rationnels.}

Donnons aux arbitraires \(\alpha\) des valeurs rationnelles quelconques; la courbe \Go{or-eq-1074-3}{(3)} coupera la courbe \(f=0\):

1° Aux points doubles, ce qui compte pour \((m-1)(m-2)\) intersections;

2° Aux points des deux groupes rationnels, ce qui fait \(2(m-2)\) intersections;

3° En deux autres points mobiles.

Ces deux points mobiles formeront évidemment un couple rationnel.

\Right{C. Q. F. D.}
Considérons la transformation
\[\frac{\xi_1}{\psi_1}=\frac{\xi_2}{\psi_2}=\frac{\xi_3}{\psi_3},\]
on verrait, comme pour la transformation \Go{or-eq-1049-1}{(1)}, qu'elle est purement rationnelle; et elle transforme \(f=0\) en une conique, puisque les courbes \Go{or-eq-1074-3}{(3)} coupent \(f=0\) en deux points mobiles.

Toute courbe unicursale est donc équivalente à une conique.

Supposons enfin \(m\) impair, je dis qu'il y aura une infinité de points rationnels.

Considérons, en effet, \(\frac{m-3}{2}\) couples rationnels quelconques, par ces couples et par les points doubles je puis faire passer un faisceau \NFolio{PO01}{168}de courbes de degré \(m-2\) ayant pour équation générale
\[\EqKey{or-eq-1084-4}\alpha_1\theta_1+\alpha_2\theta_2=0, \tag{4}\]
les \(\alpha\) étant arbitraires et les \(\theta\) ayant leurs coefficients rationnels.

Donnons aux \(\alpha\) des valeurs rationnelles quelconques. La courbe \Go{or-eq-1084-4}{(4)} coupera \(f=0\), non seulement aux points doubles et aux \(m-3\) points de nos couples rationnels, mais encore en un autre point qui, étant unique, devra être rationnel.

\Right{C. Q. F. D.}
\Head{\HeadMark{3-h1087}{III. — Points rationnels des cubiques}III. --- Points rationnels des cubiques.}
On voit avec quelle facilité se traite le cas des courbes unicursales. Passons maintenant aux courbes de genre 1 et d'abord aux plus simples d'entre elles, je veux dire aux cubiques.

Étudions d'abord la distribution des points rationnels sur ces courbes.

J'observe que la connaissance de deux points rationnels sur une cubique rationnelle suffit pour en faire connaître un troisième. En effet, la droite qui joint deux points rationnels donnés va couper la cubique en un troisième point qui, étant unique, sera encore rationnel.

De même, si nous connaissons un point rationnel, nous pouvons en déduire un second. Pour cela, considérons la tangente à la cubique en un point rationnel. Ce sera une droite rationnelle, et elle coupera la cubique en un autre point qui sera rationnel.

Voyons quels sont les points rationnels que l'on peut déduire ainsi de la connaissance de un, deux, trois, etc., points rationnels donnés.

A chaque point d'une courbe de genre 1 est attaché un \emph{argument elliptique} et de telle façon que, sur une cubique, la somme des arguments elliptiques de trois points en ligne droite soit constante à une période près. Nous définirons l'argument de telle façon que cette constante soit nulle. Nous devons remarquer que l'argument n'est défini de la sorte qu'à \(\frac{1}{3}\) de période près. Car, si l'on ajoute à tous les arguments \(\frac{1}{3}\) de période la somme des arguments de trois points en ligne droite ne cessera pas d'être égale à une période.

\NFolio{PO01}{169}Cela posé, soit \(M_0\) un point rationnel dont l'argument elliptique soit \(\alpha\).

La tangente en \(M_0\) ira couper la cubique en un point rationnel \(M_{-1}\) dont l'argument elliptique sera \(-2\alpha\). La tangente en \(M_{-1}\) ira couper la cubique en un point rationnel \(M_1\) dont l'argument elliptique sera \(4\alpha\).

La droite \(M_1M_0\) ira couper la cubique en un point rationnel \(M_{-2}\), dont l'argument sera \(-5\alpha\); la droite \(M_{-2}M_{-1}\) ira couper la cubique en un point rationnel \(M_2\) d'argument \(7\alpha\).

La droite \(M_2M_0\) coupera la cubique en un point \(M_{-3}\) d'argument \(-8\alpha\) et la droite \(M_{-3}M_{-1}\) la coupera en un point \(M_3\) d'argument \(10\alpha\).

La loi est manifeste et il existera sur la cubique une série de points rationnels \(M_n\) (\(n\) étant un indice entier variant de \(-\infty\) à \(+\infty\)) et l'argument elliptique de \(M_n\) est \((3n+1)\alpha\).

Ces points sont tous distincts, à moins que \(\alpha\) ne soit commensurable avec une période.

La droite qui joint deux de ces points \(M_n\) et \(M_p\) passe par un troisième point rationnel dont l'argument elliptique est
\[[3(-n-p-1)+1]\alpha,\]
et qui fait, par conséquent, encore partie de la série des points \(M_n\).

Soient maintenant \(M_0\) et \(N_0\) deux points rationnels d'arguments \(\alpha\) et \(\beta\); les points \(M_n\) et \(N_p\) d'arguments
\[(3n+1)\alpha\text{ et }(3p+1)\beta\]
seront encore rationnels; le troisième point d'intersection de la cubique avec la droite \(M_nN_p\) aura pour argument
\[-(3n+1)\alpha-(3p+1)\beta\]
et sera rationnel. Les deux points
\[\beta\text{ et }-(3n+1)\alpha-(3p+1)\beta\]
étant rationnels, il en sera de même de
\[(3n+1)\alpha+3p\beta.\]

\NFolio{PO01}{170}Et, de même, le point
\[3n\alpha+(3p+1)\beta\]
devra être rationnel.

En résumé, seront rationnels tous les points d'argument
\[a\alpha+b\beta,\]
où \(a\) et \(b\) sont des entiers satisfaisant à l'un des trois systèmes de congruences:
\[\left.\begin{aligned} a&\equiv 1,\quad & b&\equiv 0 \\ a&\equiv 0,\quad & b&\equiv 1 \\ a&\equiv -1,\quad & b&\equiv -1 \end{aligned}\right\}\quad \ModB{\mon{3}};\]
en d'autres termes, tous les points d'argument
\[\alpha+3n\alpha+p(\beta-\alpha),\]
\(n\) et \(p\) étant des entiers.

Observons que si l'on joint deux de ces points, la droite rationnelle ainsi obtenue coupera la cubique en un troisième point dont l'argument sera encore de même forme.

Cela montre que \emph{tous} les points rationnels que l'on peut déduire de \(M_0\) et \(N_0\) sont compris dans cette même formule.

Plus généralement, si les points d'arguments elliptiques
\[\alpha,\quad \alpha_1,\quad \alpha_2,\quad \ldots,\quad \alpha_q\]
sont rationnels, il en sera de même de tous les points dont les arguments elliptiques sont compris dans la formule
\[\EqKey{or-eq-1106-1}\alpha+3n\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha) \tag{1}\]
où \(n\) et les \(p\) sont entiers.

Tous les points compris dans la formule \Go{or-eq-1106-1}{(1)} sont-ils distincts? Ils le seront à moins qu'il n'y ait, entre les arguments
\[\alpha,\quad \alpha_1,\quad \alpha_2,\quad \ldots,\quad \alpha_q\]
et une période, une relation linéaire à coefficients entiers.

\NFolio{PO01}{171}On peut se proposer de choisir les arguments
\[\EqKey{or-eq-1108-2}\alpha,\quad \alpha_1,\quad \alpha_2,\quad \ldots,\quad \alpha_q, \tag{2}\]
de telle façon que la formule \Go{or-eq-1106-1}{(1)} comprenne tous les points rationnels de la cubique. Les \(q+1\) points rationnels qui ont les arguments \Go{or-eq-1108-2}{(2)} formeront alors ce que nous appellerons un \emph{système de points rationnels fondamentaux.}

Il est clair que l'on peut choisir d'une infinité de manières le système des points rationnels fondamentaux. On devra tout d'abord dans ce choix s'arranger de telle façon que le nombre \(q+1\) des points fondamentaux soit aussi petit que possible. Cette valeur minima de ce nombre \(q+1\) sera ce que j'appellerai le \emph{rang} de la cubique; c'est évidemment un élément très important de la classification des cubiques rationnelles.

Il y en a d'autres.

On sait que les cubiques réelles se partagent en deux catégories: les unes ont une seule branche où tous les arguments elliptiques sont réels; les autres ont deux branches; tous les points de la première branche (branche impaire) ont leurs arguments réels, tous ceux de la seconde branche (branche paire) ont leurs arguments égaux à une quantité réelle augmentée d'une demi-période imaginaire que j'appellerai \(\frac{\omega'}{2}\).

Dans le premier cas, tous les points rationnels ont leur argument réel, de sorte que les quantités \(\alpha\), \(\alpha_1\), \(\ldots\), \(\alpha_q\) sont toutes réelles.

Dans le second cas, il peut encore arriver que toutes ces quantités soient réelles et il arrive alors que tous les points rationnels sont sur la branche impaire et qu'il n'y en a pas sur la branche paire.

Mais il peut arriver également que l'une des quantités \(\alpha\) soit égale à une quantité réelle augmentée de \(\frac{\omega'}{2}\), de sorte que l'un des points rationnels fondamentaux soit sur la branche paire. Nous pouvons toujours supposer qu'il n'y en a qu'un. Si, en effet, nous avions sur cette branche paire deux points fondamentaux d'arguments \(\beta\) et \(\gamma\), nous pourrions les remplacer par les points dont les arguments sont \(\beta\) et \NFolio{PO01}{172}\(-\beta-\gamma\) et le second de ces nouveaux points fondamentaux serait sur la branche impaire.

Supposons donc \(\alpha\), \(\alpha_1\), \(\ldots\), \(\alpha_{q-1}\) réels et soit
\[\alpha_q=\beta+\frac{\omega'}{2},\]
\(\beta\) étant réel; alors les points rationnels de la branche impaire seront donnés par la formule
\[\begin{aligned} \alpha+3n\alpha&+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots \\ &+p_{q-1}(\alpha_{q-1}-\alpha)+2p_q(\beta-\alpha). \end{aligned}\]

A chacun des points rationnels de la branche impaire en correspondra un sur la branche paire et la différence des arguments de deux points correspondants sera \(\beta-\alpha+\frac{\omega'}{2}\).

A ce point de vue, nous devons considérer trois catégories de cubiques rationnelles (outre celles de rang zéro qui n'ont pas de point rationnel): 1° celles qui n'ont qu'une seule branche; 2° celles qui ont deux branches, mais n'ont de points rationnels que sur la branche impaire; 3° celles qui ont deux branches et des points rationnels sur les deux branches.

Nous devons encore faire une autre distinction; il peut se faire que, parmi les quantités
\[\EqKey{or-eq-1118-3}2\Sic{82}n\alpha+p_1(\alpha_1-\alpha)+\ldots+p_q(\alpha_q-\alpha) \tag{3}\]
(qui représentent les différentes valeurs que peuvent prendre les différences des arguments des points rationnels), il y en ait qui soient des parties aliquotes d'une période réelle. Considérons toutes celles des quantités \Go{or-eq-1118-3}{(3)} qui sont ainsi commensurables avec la période réelle, période que j'appellerai \(\omega\); leur plus grand commun diviseur fera encore partie des quantités \Go{or-eq-1118-3}{(3)} et comme toutes ces quantités ne sont définies qu'à un multiple près de \(\omega\), le plus grand commun diviseur de \(\omega\) et de celles des quantités \Go{or-eq-1118-3}{(3)} qui sont commensurables avec \(\omega\) pourra encore être regardé comme faisant partie de ces quantités \Go{or-eq-1118-3}{(3)}.

\NFolio{PO01}{173}Soit \(\frac{\omega}{m}\) ce plus grand commun diviseur; tous les multiples de \(\frac{\omega}{m}\) feront partie des quantités \Go{or-eq-1118-3}{(3)} et ce seront les seules quantités \Go{or-eq-1118-3}{(3)} qui soient commensurables avec \(\omega\).

Nous pourrons supposer alors soit \(\alpha=\frac{\omega}{3m}\), soit \(\alpha_1=\alpha+\frac{\omega}{m}\).

La connaissance du nombre \(m\), s'il existe des quantités \Go{or-eq-1118-3}{(3)} commensurables avec \(\omega\), est évidemment aussi un des éléments les plus importants de la classification des cubiques rationnelles.

Il arrivera quelquefois que le seul point rationnel fondamental sera \(\frac{\omega}{3m}\); plus généralement, il pourra se faire que les points rationnels soient tous donnés par l'une des formules:
\[\EqKey{or-eq-1122-4}\frac{K\omega}{m},\quad \frac{K\omega}{m}+\frac{\omega}{3m},\quad \frac{K\omega}{m}+\frac{2\omega}{3m}; \tag{4}\]
ou bien que les points rationnels de la branche impaire étant donnés par l'une des formules \Go{or-eq-1122-4}{(4)}, ceux de la branche paire s'en déduisent en ajoutant aux arguments elliptiques soit \(\frac{\omega'}{2}\), soit \(\frac{\omega}{2m}+\frac{\omega'}{2}\).

Dans ces divers cas il n'y aura qu'un nombre fini de points rationnels; dans tous les autres cas il y en aura une infinité; j'ajouterai qu'il y en aura une infinité sur tout arc de la cubique si celle-ci n'a qu'une branche, sur tout arc de sa branche impaire si elle a deux branches, et enfin sur tout arc de l'une quelconque des deux branches s'il y a deux branches et qu'il y ait des points rationnels sur chaque branche.

Ainsi se pose naturellement le problème suivant:

\emph{Quelles valeurs peut-on attribuer au nombre entier que nous avons appelé le} rang \emph{d'une cubique rationnelle? Quelles sont, parmi les catégories que nous venons d'énumérer et qui sont jusqu'ici logiquement possibles, celles qui existent réellement?}

\NFolio{PO01}{174}\Head{\HeadMark{3-h1126}{IV. — Autres courbes de genre 1}IV. --- Autres courbes de genre 1.}
Les principes précédents sont applicables à des courbes quelconques de genre 1.

Considérons, par exemple, une quartique gauche. Chaque point de cette courbe possède un argument elliptique; et la somme des arguments des quatre intersections de la courbe et d'un plan est nulle.

Si donc les points \(\alpha\), \(\beta\), \(\gamma\) sont rationnels, il en est de même du point
\[-\alpha-\beta-\gamma.\]

Si le point \(\alpha\) est rationnel, il en est donc de même du point \(-3\alpha\), puis des points
\[\begin{aligned} 5\alpha&=-[\alpha+2(-3\alpha)], \\ -7\alpha&=-[5\alpha+\alpha+\alpha], \\ 9\alpha&=-[(-7\alpha)+\alpha+(-3\alpha)], \\ -11\alpha&=-[9\alpha+\alpha+\alpha], \end{aligned}\]
et, en général, de tous les points \((4n+1)\alpha\).

Si \(\gamma\), \(\beta\) et \(\alpha\) sont rationnels, il en sera de même de
\[-\alpha-\beta-\gamma\]
et de
\[-(2\alpha+\gamma)\]
et, par conséquent, de
\[\gamma+\beta-\alpha=-[2\alpha+(-\alpha-\beta-\gamma)].\]

Si donc
\[\alpha,\quad \alpha_1,\quad \alpha_2,\quad \ldots,\quad \alpha_q\]
sont rationnels, il en sera de même de
\[\EqKey{or-eq-1132-1}(4n+1)\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha), \tag{1}\]
quels que soient les entiers \(n\), \(p_1\), \(p_2\), \(\ldots\), \(p_q\).

\NFolio{PO01}{175}C'est là une formule analogue à la formule \Go{or-eq-1132-1}{(1)} du paragraphe précédent et qui se discuterait de la même manière.

Considérons plus généralement une courbe de genre 1 et de degré \(m\) dans l'espace à \(m-1\) dimensions. Un \emph{plan} coupera cette courbe en \(m\) points et la somme de leurs arguments elliptiques sera nulle.

Le même raisonnement pourra donc s'appliquer.

Si \(\alpha\), \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_q\) sont rationnels, il en sera de même de
\[-(\alpha_1,\Sic{83}+\alpha_2+\ldots+\alpha_{m-1})\]
et des divers points
\[\begin{gathered} -(m-1)\alpha,\quad -\alpha_2-(m-2)\alpha,\quad -\alpha_2-\alpha_1-(m-3)\alpha, \\ -\alpha_2+(\alpha_1-\alpha)=-\{-(m-2)\alpha-[-\alpha_2-\alpha_1-(m-3)\alpha]\}\Sic{84}, \end{gathered}\]
et plus généralement de
\[(nm+1)\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha),\]
formule analogue à la formule \Go{or-eq-1132-1}{(1)}.

On arriverait aisément aux mêmes résultats en raisonnant directement sur les courbes planes. Soit \(C\) une courbe plane de degré \(m\) et de genre 1; elle aura
\[\frac{(m-1)(m-2)}{2}-1\]
points doubles. Par ces points doubles je peux faire passer \(\infty^{m-1}\) courbes d'ordre \(m-2\) qui couperont la courbe en \(m\) points mobiles; j'appelle ces courbes \(K\). Si nous avons \(m-1\) points rationnels d'arguments elliptiques
\[\alpha_1,\quad \alpha_2,\quad \ldots,\quad \alpha_{m-1},\]
par ces points je pourrai faire passer une courbe \(K\), cette courbe coupera \(C\) en un \(m^{\text{ième}}\) point qui aura pour argument
\[-(\alpha_1+\alpha_2+\ldots+\alpha_{m-1})\]
et qui sera évidemment rationnel.

\NFolio{PO01}{176}Le reste du raisonnement se poursuit comme plus haut.

Cherchons maintenant dans quels cas une quartique ou une courbe de degré plus grand peut être équivalente à une cubique.

Soit d'abord une quartique plane rationnelle quelconque de genre 1. Supposons qu'elle possède un point rationnel \(P\). Par ce point \(P\) et par les deux points doubles, je puis faire passer \(\infty^{2}\) coniques, qui couperont la quartique en trois points mobiles. L'équation générale de ces coniques pourrait s'écrire
\[\alpha_1\varphi_1+\alpha_2\varphi_2+\alpha_3\varphi_3=0,\]
les \(\alpha\) étant des arbitraires et les \(\varphi\) des polynomes du second degré à coefficients rationnels.

Considérons alors la transformation
\[\frac{\xi_1}{\varphi_1}=\frac{\xi_2}{\varphi_2}=\frac{\xi_3}{\varphi_3},\]
où les \(\xi\) sont considérés comme les coordonnées homogènes d'un point dans un plan. Elle transforme notre quartique en une cubique, et l'on verrait, comme pour la transformation \Go{or-eq-1132-1}{(1)} du § II, que c'est une transformation purement rationnelle.

La quartique est donc équivalente à une cubique.

Réciproquement, considérons une quartique et supposons qu'elle soit équivalente à une cubique, je dis qu'elle admettra un point rationnel.

En effet, soit \(u\) l'argument elliptique d'un point de la quartique; l'argument elliptique du point correspondant de la cubique sera \(u+k\), \(k\) étant une constante. Si trois points de la cubique sont sur une droite rationnelle, les trois points correspondants de la quartique, qui auront pour arguments elliptiques \(\alpha\), \(\beta\), \(\gamma\), formeront un groupe rationnel, et l'on aura
\[\alpha+\beta+\gamma=-3k.\]

Par ces trois points et les deux points doubles je puis faire passer une conique qui sera rationnelle et qui coupera la quartique en un \NFolio{PO01}{177}autre point qui, étant unique, devra être rationnel. Ce point rationnel aura pour argument \(-\alpha-\beta-\gamma\), c'est-à-dire \(3k\).

La cubique devra avoir aussi un point rationnel. En effet, par les points doubles de la quartique je fais passer une conique rationnelle qui coupe la quartique en quatre points simples. Les quatre points correspondants sur la cubique formeront un groupe rationnel. Par les quatre points de ce groupe je puis faire passer une infinité de coniques rationnelles, qui couperont la cubique en deux autres points. Ces deux points formeront un couple rationnel. En joignant les deux points d'un de ces couples rationnels on obtiendra une droite rationnelle qui coupera la cubique en un troisième point qui sera rationnel.

\Right{C. Q. F. D.}
Réciproquement, si une cubique a un point rationnel \(P\), elle est équivalente à une quartique. En effet, je considère dans l'espace un point rationnel quelconque \(S\); et je considère ce point comme le sommet d'un cône \(C\) du troisième degré ayant pour directrice la cubique. Par le point \(P\) je puis faire passer une droite rationnelle quelconque qui coupe la cubique en deux points \(M\) et \(M_1\) formant un couple rationnel. Par les droites \(SM\) et \(SM_1\) je puis faire passer une surface du second degré rationnelle. L'intersection complète de cette surface et du cône étant du sixième degré se décompose en deux droites \(SM\) et \(SM_1\) et une quartique gauche rationnelle. La projection de cette quartique gauche sur un plan rationnel quelconque est une quartique plane rationnelle.

En résumé:

La condition nécessaire et suffisante pour qu'une quartique rationnelle soit équivalente à une cubique, c'est qu'elle ait un point rationnel.

La condition nécessaire et suffisante pour qu'une cubique rationnelle soit équivalente à une quartique, c'est qu'elle ait un point rationnel.

Soit \(f=0\) une courbe plane de genre 1 et de degré \(m\). Quelle est la condition pour qu'elle soit équivalente à une courbe de degré \(p\), dont l'équation sera \(f_1=0\)?

Il faut d'abord qu'il y ait sur \(f=0\) un groupe rationnel de \(p\) points.

Si, en effet, nous coupons la transformée \(f_1=0\) par une droite rationnelle \NFolio{PO01}{178}quelconque, cette droite la coupera en \(p\) points formant un groupe rationnel. Les points correspondants sur \(f=0\) formeront aussi un groupe rationnel.

Je dis maintenant que cette condition est suffisante. En effet, s'il existe un groupe rationnel de \(p\) points, par ce groupe et par les points doubles je pourrai faire passer une infinité de courbes de degré \(m-3+k\), dont l'équation générale sera
\[\alpha_1\varphi_1+\alpha_2\varphi_2+\ldots+\alpha_q\varphi_q+\theta f=0,\]
où \(q=km-p\), où les \(\alpha\) sont des arbitraires, les \(\varphi\) des polynomes d'ordre \(m-3+k\) à coefficients rationnels et \(\theta\) un polynome arbitraire de degré \(k-3\) (le terme \(\theta f\) disparaît si \(k<3\)).

Ces courbes couperont \(f=0\) en \(km-p\) points mobiles. Si l'on donne aux \(\alpha\) des valeurs rationnelles, ces \(km-p\) points formeront un groupe rationnel.

Considérons maintenant un de ces groupes rationnels de \(km-p\) points, par ce groupe et les points doubles nous pourrons faire passer une infinité de courbes de degré \(m-3+k\), dont l'équation générale sera
\[\EqKey{or-eq-1157-2}\alpha_1\psi_1+\alpha_2\psi_2+\ldots+\alpha_p\psi_p+\eta f=0, \tag{2}\]
où les \(\alpha\) sont des arbitraires, les \(\psi\) des polynomes d'ordre \(m-3+k\) à coefficients rationnels et \(\eta\) un polynome arbitraire d'ordre \(k-3\).

Ces courbes couperont \(f=0\) en \(p\) points mobiles. Si alors on considère la transformation
\[\frac{\xi_1}{\psi_1}=\frac{\xi_2}{\psi_2}=\frac{\xi_3}{\psi_3}\]
(où les \(\xi\) sont les coordonnées homogènes d'un point dans un plan), elle sera purement rationnelle, toujours en vertu du\Sic{85} raisonnement, et elle transformera \(f=0\) en une courbe de degré \(p\) [parce que les courbes \Go{or-eq-1157-2}{(2)} coupent \(f=0\) en \(p\) points mobiles].

Cette démonstration suppose:

1° Que \(km>p\), on peut toujours prendre \(k\) assez grand pour cela;

\NFolio{PO01}{179}2° Que \(p\geqq 3\). Si \(p=1\) ou 2, il est clair que le théorème est en défaut, puisqu'il n'y a pas de courbe de genre 1 et de degré 1 ou 2.

Si \(p=1\), c'est-à-dire s'il y a un point rationnel, il existe aussi un groupe rationnel de trois points (à savoir le groupe qui comprendrait trois points confondus entre eux et avec ce point rationnel); la courbe est donc équivalente à une cubique. Et l'on démontrerait de même qu'elle est équivalente à une courbe de degré quelconque.

Si \(p=2\), c'est-à-dire s'il y a un couple rationnel, il existe aussi un groupe rationnel de quatre points (à savoir le groupe qui comprendrait quatre points confondus deux à deux et avec les deux points du couple); la courbe est donc équivalente à une quartique. Et l'on démontrerait de même qu'elle est équivalente à une courbe d'un degré \emph{pair} quelconque.

Si \(m\) est impair et qu'il y ait un couple rationnel, il y a aussi un point rationnel. Car, par les points doubles et par un groupe rationnel de \(m-1\) points qui comprendrait \(m-1\) points confondus \(\frac{m-1}{2}\) à \(\frac{m-1}{2}\) et avec les deux points du couple, on peut faire passer une courbe de degré \(m-2\) et une seule. Cette courbe est rationnelle et elle coupe \(f=0\) en un autre point qni\Sic{86} est unique et rationnel.

En résumé:

Pour qu'une courbe rationnelle de genre 1 et de degré \(m\) soit équivalente à une courbe de degré \(p>3\Sic{87}\), il faut et il suffit qu'elle possède un groupe rationnel de \(p\) points.

Pour aller plus loin, supposons que notre courbe, de degré \(m\), admette un certain nombre de groupes rationnels. Supposons-en trois pour fixer les idées.

Soient \(G_1\), \(G_2\), \(G_3\) ces groupes qui seront formés respectivement de \(p_1\), \(p_2\) et \(p_3\) points. Soit \(\delta\) le plus grand commun diviseur des quatre nombres
\[m,\quad p_1,\quad p_2,\quad p_3.\]

Je dis qu'il existe un groupe rationnel de \(\delta\) points.

En effet, on peut trouver quatre nombres entiers positifs
\[K,\quad h_1,\quad h_2,\quad h_3,\] \NFolio{PO01}{180}tels que
\[Km-h_1p_1-h_2p_2-h_3p_3=\delta.\]

Nous pourrons alors mener une infinité de courbes de degré
\[m-3+K,\]
passant par les points doubles et ayant avec \(f=0\) un contact d'ordre \(h_1-1\) aux points du groupe \(G_1\), d'ordre \(h_2-1\) aux points du groupe \(G_2\), d'ordre \(h_3-1\) aux points du groupe \(G_3\). Parmi ces courbes, il y en aura une infinité qui seront rationnelles.

Elles couperont \(f=0\), aux points doubles, en \(h_1p_1\) points confondus avec le groupe \(G_1\), en \(h_2p_2\) points confondus avec le groupe \(G_2\), en \(h_3p_3\) points confondus avec le groupe \(G_3\), et en
\[Km-h_1p_1-h_2p_2-h_3p_3=\delta\]
autres points. Ces \(\delta\) points formeront un groupe rationnel.

\Right{C. Q. F. D.}
Soit alors \(\delta\) le plus petit nombre tel qu'il existe sur \(f=0\) un groupe rationnel de \(\delta\) points. D'après ce qui précède:

1° Le degré \(m\) est un multiple de ce nombre caractéristique \(\delta\);

2° Il en est de même du degré de toutes les courbes équivalentes à \(f=0\);

3° Il en est encore de même du nombre des points d'un groupe rationnel quelconque de \(f=0\).

Ce nombre caractéristique \(\delta\) est donc un des éléments les plus importants de la classification des courbes rationnelles de genre 1.

Il me reste à parler d'un point de détail.

Considérons une quartique gauche équivalente à une cubique plane. Par exemple, la cubique sera la perspective de cette quartique, en prenant pour point de vue un point \(S\) de la quartique.

D'après ce qui précède, ce point \(S\) doit être rationnel. Soit \(\alpha\) son argument elliptique sur la quartique et
\[\alpha'-\alpha\Sic{88}+k\] \NFolio{PO01}{181}son argument sur la cubique. Soient, d'autre part,
\[\alpha_1,\quad \alpha_2,\quad \ldots,\quad \alpha_9\Sic{89}\]
les arguments des autres points rationnels fondamentaux sur la quartique et
\[\alpha_i'=\alpha_i+k\quad (i=1,2,\ldots,9\Sic{90})\]
leurs arguments sur la cubique.

Nous avons vu que les arguments des points rationnels sur la quartique sont donnés par la formule:
\[\beta=\alpha+4n\alpha+\sum p_i(\alpha_i-\alpha),\]
et sur la cubique par la formule
\[\beta'=\alpha'+3n\alpha'+\sum p_i(\alpha_i'-\alpha').\]

Il faut démontrer que ces deux formules concordent, c'est-à-dire que l'on a
\[\beta'=\beta+k.\]

Or c'est ce qui est évident, si l'on observe que
\[3k=\alpha,\quad \alpha_i-\alpha=\alpha_i'-\alpha',\quad 3\alpha'=4\alpha.\]

\Head{\HeadMark{3-h1185}{V. — Étude de quelques transformations}V. --- Étude de quelques transformations.}
Soit \(\alpha\) l'argument d'un point rationnel quelconque sur une cubique; la transformation qui change le point d'argument \(u\), dans le point d'argument \(-\alpha-u\), sera évidemment (les trois points \(\alpha\), \(u\), \(-\alpha-u\) étant en ligne droite) une transformation \emph{purement rationnelle} qui changera la cubique en elle-même.

Si \(\alpha\) et \(\beta\) sont les arguments de deux points rationnels, les transformations
\[\begin{gathered} (u,-\alpha-u), \\ (u,-\beta-u) \end{gathered}\] \NFolio{PO01}{182}seront purement rationnelles; il en sera de même de leur résultante
\[(u,\beta-\alpha+u).\]

D'ailleurs, si \(\alpha\) est rationnel, il en est de même de \(-2\alpha\), de sorte que la transformation \((u,3\alpha+u)\) est purement rationnelle.

Étudions de plus près ces transformations \((u,\beta-\alpha+u)\).

Si \(x\), \(y\), \(z\) sont les coordonnées du point d'argument \(u\), et \(\xi\), \(\eta\), \(\zeta\) celles du point transformé d'argument \(\beta-\alpha+u\), les équations de la transformation devront être de la forme
\[\EqKey{or-eq-1190-1}\frac{\xi}{X}=\frac{\eta}{Y}=\frac{\zeta}{Z}, \tag{1}\]
\(X\), \(Y\), \(Z\) étant des polynomes entiers en \(x\), \(y\), \(z\) à coefficients rationnels.

Comment former ces polynomes?

La droite \(x=0\) coupera la cubique en trois points \(M_1\), \(M_2\), \(M_3\) d'arguments \(\gamma_1\), \(\gamma_2\), \(\gamma_3\). Considérons les transformés de ces trois points par la transformation inverse de \Go{or-eq-1190-1}{(1)}, qui auront pour arguments
\[\alpha-\beta+\gamma_1,\quad \alpha-\beta+\gamma_2,\quad \alpha-\beta+\gamma_3,\]
et que j'appellerai \(M_1'\), \(M_2'\), \(M_3'\).

On aura
\[\EqKey{or-eq-1193-2}\gamma_1+\gamma_2+\gamma_3=0. \tag{2}\]

Considérons d'abord trois points \(P_1\), \(P_2\), \(P_3\) d'arguments \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\), assujettis à la condition unique
\[\EqKey{or-eq-1194-3}\varepsilon_1+\varepsilon_2+\varepsilon_3=3\beta-3\alpha. \tag{3}\]

On pourra choisir ces trois points de façon qu'ils forment un groupe rationnel.

Les six points \(M_1'\), \(M_2'\), \(M_3'\), \(P_1\), \(P_2\), \(P_3\) seront, à cause des relations \Go{or-eq-1193-2}{(2)} et \Go{or-eq-1194-3}{(3)}, sur une même conique, et cette conique sera rationnelle. \NFolio{PO01}{183}Soit
\[X_1=0\]
l'équation de cette conique; je puis supposer qu'elle est écrite de telle façon que les coefficients de \(X_1\) soient entiers et premiers entre eux.

D'autre part, la droite \(y=0\) coupe la cubique en trois points \(N_1\), \(N_3\Sic{91}\), \(N_3\) ayant pour transformés \(N_1'\), \(N_2''\Sic{92}\), \(N_3'\). Les six points \(N_1'\), \(N_2'\), \(N_3'\), \(P_1\), \(P_2\), \(P_3\) sont sur une même conique rationnelle dont l'équation peut s'écrire
\[Y_1=0,\]
les coefficients de \(Y\Sic{93}\) étant entiers et premiers entre eux.

De même, la droite \(z=0\) coupe la cubique en trois points \(Q_1\), \(Q_2\), \(Q_3\) ayant pour transformés \(Q_1'\), \(Q_2'\), \(Q_3'\). Les six points \(Q_1'\), \(Q_2'\), \(Q_3'\), \(P_1\), \(P_2\), \(P_3\) sont sur une même conique rationnelle dont l'équation peut s'écrire
\[Z_1=0,\]
les coefficients de \(Z\Sic{94}\) étant entiers et premiers entre eux.

Considérons alors la fonction
\[\frac{XY_1}{YX_1};\]
ce sera une fonction doublement périodique de l'argument elliptique du point \(x\), \(y\), \(z\); cette fonction ne pourra devenir infinie, car le dénominateur ne peut s'annuler sans que le numérateur s'annule. Elle se réduira donc à une constante; pour la même raison
\[\frac{XZ_1}{ZX_1}\]
est une constante. Nous pourrons donc poser
\[X=aX_1,\quad Y=bY_1,\quad Z=cZ_1,\]
\(a\), \(b\), \(c\) étant trois entiers premiers entre eux.

Ainsi la transformation \Go{or-eq-1190-1}{(1)} peut s'écrire de telle façon que \(X\), \(Y\), \(Z\) \NFolio{PO01}{184}soient des polynomes du second ordre. Cela est même possible d'une infinité de manières, car les trois points \(P_1\), \(P_2\), \(P_3\) ne sont assujettis qu'à une seule égalité.

Soient \(X'\), \(Y'\), \(Z'\) trois polynomes du second degré formés comme \(X\), \(Y\), \(Z\), mais en remplaçant les trois points \(P_1\), \(P_2\), \(P_3\) par trois autres points \(P_1'\), \(P_2'\), \(P_3'\) assujettis comme eux à la condition \Go{or-eq-1194-3}{(3)}. La transformation
\[\frac{\xi}{X'}=\frac{\eta}{Y'}=\frac{\zeta}{Z'} \tag{1 \emph{bis}}\]
devra être la même que la transformation \Go{or-eq-1190-1}{(1)}; je veux dire par là qu'un point de la cubique \(f=0\) a même transformé, qu'on lui applique l'une ou l'autre des deux transformations. Les deux transformations \Go{or-eq-1190-1}{(1)} et (1 \emph{bis}) pourraient être appliquées à un point quelconque du plan; mais alors les deux transformés ne seraient pas les mêmes.

Il résulte de là que les trois polynomes du quatrième degré
\[YZ'-ZY',\quad ZX'-XZ',\quad XY'-YX'\]
sont divisibles par \(f\).

Il importe de remarquer que la transformation \Go{or-eq-1190-1}{(1)} est une \emph{transformation Cremona;} c'est-à-dire qu'on peut en tirer les rapports \(\frac{x}{z}\), \(\frac{y}{z}\) en fonctions rationnelles de \(\xi\), \(\eta\), \(\zeta\), alors même que le point \(x\), \(y\), \(z\) n'est pas assujetti à rester sur la cubique; et, en effet, deux des coniques
\[\alpha X+\beta Y+\gamma Z=0,\quad \alpha'X+\beta'Y+\gamma'Z=0\]
ne se coupent qu'en un seul point mobile, en dehors des trois points fixes \(P_1\), \(P_2\), \(P_3\).

Ces trois points fixes sont les \emph{points-bases} de la transformation.

Si l'on résout les équations \Go{or-eq-1190-1}{(1)}, on trouve
\[\EqKey{or-eq-1205-4}\frac{x}{X_0(\xi,\eta,\zeta)}=\frac{y}{Y_0(\xi,\eta,\zeta)}=\frac{z}{Z_0(\xi,\eta,\zeta)}, \tag{4}\]
\(X_0\), \(Y_0\), \(Z_0\) étant des polynomes du second degré. La transformation \NFolio{PO01}{185}\Go{or-eq-1205-4}{(4)} est ainsi la transformation inverse de \Go{or-eq-1190-1}{(1)}. Quels sont les points-bases de cette transformation inverse?

Je rappelle que, dans une transformation quadratique Cremona, toute droite passant par un point-base se transforme en une droite passant par un point-base de la transformation inverse.

Soit donc une droite \(D\) passant par \(P_1\); elle coupera la cubique en deux autres points \(H_1\) et \(H_2\); la somme des arguments de ces deux points sera constante et égale à \(-\varepsilon_1\). Soient \(H_1'\) et \(H_2'\) les transformés de \(H_1\) et \(H_2\); la somme de leurs arguments sera constante et égale à
\[2(\beta-\alpha)-\varepsilon_1.\]

La droite \(H_1'\), \(H_2'\), transformée de \(D\), coupera la cubique en un troisième point \(R_1\) dont l'argument sera
\[\varepsilon_1-2(\beta-\alpha).\]

Cette quantité étant constante, ce point \(R_1\) restera fixe quand la droite \(D\) tournera autour de \(P_1\). Donc \(R_1\) est un des points-bases de \Go{or-eq-1205-4}{(4)}. Les deux autres, \(R_2\) et \(R_3\), auront pour arguments
\[\begin{gathered} \varepsilon_2-2(\beta-\alpha), \\ \varepsilon_3-2(\beta-\alpha). \end{gathered}\]

Ainsi les trois points-bases de \Go{or-eq-1205-4}{(4)} sont encore sur la cubique, et la somme de leurs arguments est
\[3\alpha-3\beta.\]

Si donc nous considérons les trois points \(R_1\), \(R_2\), \(R_3\), leurs transformés, que j'appellerai \(Q_1\), \(Q_2\), \(Q_3\), seront en ligne droite, et les transformés de leurs transformés sont les trois points \(P_1\), \(P_2\) et \(P_3\).

Considérons maintenant l'expression
\[f(X,Y,Z);\]
c'est un polynome du sixième degré en \(x\), \(y\), \(z\); comme la transformation \NFolio{PO01}{186}n'altère pas la cubique \(f=0\), on aura identiquement
\[\EqKey{or-eq-1212-5}f(X,Y,Z)=f(x,y,z)\eta(x,y,z), \tag{5}\]
\(\eta\) étant un polynome du troisième degré.

Comme les trois points-bases \(P_1\), \(P_2\), \(P_3\) doivent être des points triples pour la sextique
\[f(X,Y,Z)=0\]
et que ce sont des points simples pour la cubique
\[f(x,y,z)=0,\]
ce seront des points doubles pour la cubique \(\eta=0\); de sorte que cette cubique \(\eta=0\) se décomposera en trois droites qui seront les côtés du triangle \(P_1P_2P_3\).

D'autre part, les transformations \Go{or-eq-1190-1}{(1)} et \Go{or-eq-1205-4}{(4)} étant inverses l'une de l'autre, on aura
\[\frac{X_0(X,Y,Z)}{x}=\frac{Y_0(X,Y,Z)}{y}=\frac{Z_0(X,Y,Z)}{z}=\eta',\]
ou
\[\left\{\begin{aligned} X_0(X,Y,Z)&=x\eta', \\ Y_0(X,Y,Z)&=y\eta', \\ Z_0(X,Y,Z)&=z\eta'. \end{aligned}\right. \tag{6}\]
Les premiers membres étant des polynomes du quatrième degré, \(\eta'\) sera un polynome du troisième degré; les trois points-bases étant des points doubles pour les quartiques
\[X_0(X,Y,Z)=0,\quad Y_0=0,\quad Z_0=0,\]
seront aussi des points doubles pour la cubique \(\eta'=0\). Cette cubique se décompose ainsi encore en trois droites qui sont les trois côtés du triangle \(P_1P_2P_3\).

Ainsi les deux polynomes \(\eta\) et \(\eta'\) ne peuvent différer que par un facteur constant.

\NFolio{PO01}{187}Le polynome \(\eta\) est décomposable \emph{au point de vue algébrique} en trois facteurs linéaires; mais il n'arrivera pas toujours que cette décomposition soit possible au point de vue arithmétique. Cela arrivera si les trois points \(P_1\), \(P_2\) et \(P_3\) sont rationnels. Il est clair qu'il est toujours possible de choisir ces trois points (qui sont assujettis seulement à la condition 3) de telle façon qu'ils soient rationnels; et cela d'une infinité de manières en prenant
\[\varepsilon_i=q_i(\beta-\alpha)+\alpha+3p_i\alpha\quad (i=1,2,3),\]
avec la condition
\[q_1+q_2+q_3=3,\quad p_1+p_2+p_3=-1.\]
C'est la supposition que nous adopterons désormais, sauf avis contraire.

Supposons que \(x\), \(y\), \(z\) soient trois entiers premiers entre eux; \(X\), \(Y\), \(Z\) sont également trois entiers; il importe de savoir quel est leur plus grand commun diviseur \(S\).

Observons que
\[X_0(X,Y,Z),\quad Y_0(X,Y,Z),\quad Z_0(X,Y,Z)\]
sont divisibles par \(S^{2}\). Il en résulte que \(\eta'\) est divisible par \(S^{2}\). C'est déjà une considération qui pourra nous aider à déterminer \(S\).

Considérons de nouveau les neuf points
\[P_i,\quad Q_i,\quad R_i\quad (i=1,2,3).\]
Nous avons vu qu'ils ont pour arguments
\[\varepsilon_i,\quad \varepsilon_i-(\beta-\alpha),\quad \varepsilon_i-2(\beta-\alpha),\]
avec la condition
\[\varepsilon_1+\varepsilon_2+\varepsilon_3=3(\beta-\alpha).\]
De là résulte immédiatement que ces neuf points se trouvent trois à \NFolio{PO01}{188}trois sur sept droites, qui sont les droites
\[\begin{gathered} Q_1Q_2Q_3,\quad P_1Q_2R_3,\quad P_3Q_2R_1,\quad Q_1R_2P_3, \\ P_1R_2Q_3\quad Q_1P_2R_3,\quad R_1P_2Q_3. \end{gathered}\]
De plus, la somme des arguments des neuf points (de même que celle des arguments des six points \(P_i\) et \(R_i\)) étant nulle, on conclut que les six points \(P_i\) et \(R_i\) sont sur une même conique \(C\), et que les neuf points sont sur une infinité de cubiques.

On voit alors que les six points \(P_i\) et \(R_i\) sont les sommets d'un hexagone de Pascal inscrit dans une conique \(C\), et que les points \(Q_1\), \(Q_2\), \(Q_3\) en ligne droite sont les intersections des trois paires de côtés opposés de cet hexagone.

Considérons les cubiques qui passent par les neuf points; elles forment un faisceau. L'une d'elles est la cubique proposée \(f=0\). Une se décompose en une conique qui est la conique \(C\) circonscrite à l'hexagone de Pascal, et en une droite qui est \(Q_1Q_2Q_3\). Deux des cubiques se décomposent en trois droites qui sont pour l'une d'elles
\[\EqKey{or-eq-1221-7}R_1Q_2P_3,\quad R_3Q_1P_2,\quad R_2Q_3P_1 \tag{7}\]
et pour l'autre
\[\EqKey{or-eq-1221-8}R_1Q_3P_2,\quad R_2Q_1P_3,\quad R_3Q_2P_1. \tag{8}\]
La transformation change la cubique \(f\) en elle-même; elle change la conique \(C\) dans la droite \(Q_1Q_2Q_3\) et inversement; elle change les trois droites \Go{or-eq-1221-7}{(7)} les unes dans les autres, de même que les trois droites \Go{or-eq-1221-8}{(8)}. Il y a donc quatre cubiques du faisceau pour lesquelles on voit immédiatement qu'elles ne sont pas altérées par la transformation. Il suffirait de le savoir de deux d'entre elles pour conclure que cela est vrai pour toutes les cubiques du faisceau.

Toutes les cubiques du faisceau sont donc inaltérées par la transformation \Go{or-eq-1190-1}{(1)}. Si
\[f(x,y,z)=0,\quad \varphi(x,y,z)=0\] \NFolio{PO01}{189}sont les équations de deux de ces cubiques, on aura évidemment
\[\begin{aligned} f(X,Y,Z)&=f(x,y,z)\eta, \\ \varphi(X,Y,Z)&=\varphi(x,y,z)a\eta, \end{aligned}\]
\(a\) étant une constante, et de même
\[f(X,Y,Z)+\lambda\varphi(X,Y,Z)=[f(x,y,z)+\lambda\varphi(x,y,z)]b\eta,\]
\(b\) étant une autre constante. Or cela n'est possible que si \(a=b=1\); d'où il suit que le coefficient \(\eta\) qui figure dans l'équation \Go{or-eq-1212-5}{(5)} est le même pour toutes les cubiques du faisceau.

Soit maintenant
\[D=\alpha x+\beta y+\gamma z=0\]
l'équation de la droite \(Q_1Q_2Q_3\); soit
\[S(x,y,z)=0\]
celle de la conique \(C\); je supposerai que les coefficients du polynome \(D\), de même que ceux du polynome \(S\) sont premiers entre eux. L'équation de \(C\) pourra également se mettre sous l'une des deux formes
\[\alpha X+\beta Y+\gamma Z=0,\quad \alpha X_0+\beta Y_0+\gamma Z_0=0,\]
de sorte que nous aurons identiquement
\[\begin{aligned} \alpha X+\beta Y+\gamma Z&=\theta S, \\ \alpha X_0+\beta Y_0+\gamma Z_0&=\theta_0S, \end{aligned}\]
\(\theta\) et \(\theta_0\) étant des entiers.

Nous trouverons ensuite
\[\theta_0S(X,Y,Z)=\alpha X_0(X,Y,Z)+\beta Y_0(X,Y,Z)+\gamma Z_0(X,Y,Z)=D\eta\Sic{95}\]
et, d'autre part,
\[S(X,Y,Z)(\alpha X+\beta Y+\gamma Z)=\eta S(x,y,z)D;\] \NFolio{PO01}{190}d'où
\[\theta_0\eta SD=\theta\eta'SD\]
et enfin
\[\theta_0\eta=\theta\eta'.\]

\Head{\HeadMark{3-h1225}{VI. — Subdivision des classes en sous-classes}VI. --- Subdivision des classes en sous-classes.}
Soient \(C\) et \(C'\) deux cubiques équivalentes; on pourra passer de \(C\) à \(C'\) par une transformation purement rationnelle \(T\) qui, comme nous allons le voir, sera généralement une transformation quadratique. Soit
\[\EqKey{or-eq-1226-1}\frac{\xi}{X}=\frac{\eta}{Y}=\frac{\zeta}{Z} \tag{1}\]
cette transformation où \(X\), \(Y\), \(Z\) seront des polynomes entiers à coefficients rationnels. La droite \(x=0\) coupera la cubique \(C'\) en trois points \(M_1\), \(M_2\), \(M_3\) d'arguments \(\gamma_1\), \(\gamma_2\), \(\gamma_3\). Soient \(M_1'\), \(M_2'\), \(M_3'\) les transformés de ces trois points par la transformation \(T^{-1}\) inverse de \(T\); ces trois points seront sur la cubique \(C\) et auront pour arguments
\[\gamma_1-k,\quad \gamma_2-k,\quad \gamma_3-k\quad (\gamma_1+\gamma_2+\gamma_3=0).\]

Par ces trois points qui formeront sur \(C\) un groupe rationnel et par deux points rationnels quelconques du plan, je puis faire passer une conique rationnelle qui coupera \(C\) en trois autres points que j'appellerai \(P_1\), \(P_2\), \(P_3\), qui formeront un groupe rationnel et dont les arguments \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\) seront liés par la relation
\[\varepsilon_1+\varepsilon_2+\varepsilon_3=3k.\]

Soit \(X_1=0\), l'équation de cette conique.

D'autre part la droite \(y=0\) coupera \(C'\) en trois points \(N_1\), \(N_2\), \(N_3\) dont les transformés par \(T^{-1}\) que j'appelle \(N_1'\), \(N_2'\), \(N_3'\) auront des arguments dont la somme sera \(-3k\) (pour la même raison que la somme des arguments des trois points \(M_1'\), \(M_2'\), \(M_3'\)).

Il résulte de là que les six points \(N_1'\), \(N_2'\), \(N_3'\), \(P_1\), \(P_2\), \(P_3\) sont sur une \NFolio{PO01}{191}même conique qui est rationnelle puisque ces six points forment deux groupes rationnels. Soit \(Y_1=0\) l'équation de cette conique.

Enfin la droite \(z=0\) coupera \(C'\) en trois points dont les transformés par \(T^{-1}\) seront avec \(P_1\), \(P_2\) et \(P_3\) sur une même conique rationnelle dont l'équation sera \(Z_1=0\).

Les polynomes \(X_1\), \(Y_1\), \(Z_1\) sont du deuxième degré et à coefficients rationnels.

On verrait comme dans le paragraphe précédent que les fonctions doublement périodiques
\[\frac{XY_1}{YX_1},\quad \frac{XZ_1}{ZX_1}\]
se réduisent à des constantes rationnelles que nous pouvons supposer égales à 1 sans restreindre la généralité. On peut donc prendre
\[X=X_1,\quad Y=Y_1,\quad Z=Z_1.\]

Ainsi l'on peut toujours supposer que les polynomes \(X\), \(Y\) et \(Z\) sont du deuxième degré et sont les premiers membres de l'équation de trois coniques ayant trois points communs. Il en résulte que la transformation \(T\) est une transformation quadratique Cremona, ayant pour points-bases \(P_1\), \(P_2\), \(P_3\). Si nous résolvons les équations \Go{or-eq-1226-1}{(1)} nous trouvons
\[\EqKey{or-eq-1234-2}\frac{x}{X_0(\xi,\eta,\zeta)}=\frac{y}{Y_0(\xi,\eta,\zeta)}=\frac{z}{Z_0(\xi,\eta,\zeta)}, \tag{2}\]
\(X_0\), \(Y_0\), \(Z_0\) étant trois polynomes du deuxième degré à coefficients rationnels.

Les équations \Go{or-eq-1234-2}{(2)} définiront la transformation \(T^{-1}\) inverse de \(T\).

Quels sont les points-bases de cette transformation?

Soit \(D\) une droite quelconque passant par \(P_1\); elle coupera \(C\) en deux autres points \(H_1\) et \(H_2\) dont les arguments \(u\) et \(v\) devront satisfaire à la relation
\[u+v+\varepsilon_1=0.\]

Les transformés \(H_1'\) et \(H_2'\) de ces deux points seront sur \(C'\) et auront pour arguments \(u+k\) et \(v+k\). La transformée de \(D\) est une conique \NFolio{PO01}{192}qui doit se décomposer en deux droites dont l'une est la droite \(R_2R_3\) et l'autre est la droite \(H_1'H_2'\) qui doit passer par \(R_1\).

Or la droite \(H_1'H_2'\) coupe \(C'\) en un troisième point dont l'argument doit être: \(\varepsilon_1-2k\). Il reste donc fixe quand la droite \(D\) tourne autour du point \(P_1\). Ce ne peut donc être que le point \(R_1\).

En résumé les trois points-bases de \Go{or-eq-1234-2}{(2)} sont sur \(C'\) et ont pour arguments
\[\varepsilon_1-2k,\quad \varepsilon_2-2k,\quad \varepsilon_3-2k.\]

Remarquons que notre transformation Cremona \Go{or-eq-1226-1}{(1)} transforme toute cubique passant par les trois points \(P_1\), \(P_2\), \(P_3\) en une cubique passant par les trois points \(R_1\), \(R_2\), \(R_3\).

Quelle est la condition pour que parmi ces cubiques il y en ait qui, tout en étant de genre 1, soient leur propre transformée? D'après ce que nous avons vu dans le paragraphe précédent, il faut d'abord que les six points-bases soient sur une même conique. Si cette condition est remplie cette conique se transformera en une droite, de sorte que les trois points \(R_1\), \(R_2\), \(R_3\) auront pour transformés trois points \(Q_1\), \(Q_2\), \(Q_3\) en ligne droite.

Il faut ensuite que ces trois points \(Q\) soient les points d'intersection des côtés opposés de l'hexagone des points \(P\) et \(R\). Si cette condition est remplie nous avons vu que les cubiques qui passent par les neuf points \(P\), \(Q\), \(R\) ne sont pas altérées par la transformation.

Il résulte d'abord de là que si la cubique \(C\) est équivalente à la cubique \(C'\) et de telle façon que les arguments des points correspondants diffèrent de \(k\), il y aura sur \(C\) une infinité de groupes rationnels de trois points dont la somme des arguments sera \(-3k\). Ce sont les points dont les transformés sont sur une droite rationnelle. Il y aura aussi sur \(C\) une infinité de groupes rationnels de trois points (je dirai de \emph{triplets} rationnels ou simplement de triplets) dont la somme des arguments soit \(-3k\Sic{96}\), comme par exemple le triplet \(P_1\), \(P_2\), \(P_3\).

Réciproquement s'il existe un triplet \(P_1\), \(P_2\), \(P_3\) dont la somme des arguments soit \(-3k\Sic{97}\), la cubique \(C\) sera équivalente à une cubique \(C'\) de telle façon que les arguments des points correspondants diffèrent de \(k\) à un tiers de période près. En effet ces trois points formant un groupe rationnel, on pourra faire passer par ces trois points trois \NFolio{PO01}{193}coniques rationnelles
\[X=0,\quad Y=0,\quad Z=0.\]

La transformation Cremona
\[\frac{\xi}{X}=\frac{\eta}{Y}=\frac{\xi}{Z}\Sic{98}\]
changera alors \(C\) en une autre cubique \(C'\) satisfaisant à la condition proposée.

Si maintenant il existe un triplet dont la somme soit \(3k\), il en existera une infinité dont la somme sera \(-3k\); car par ce triplet on pourra faire passer une infinité de coniques rationnelles; chacune d'elles coupera la cubique en trois autres points formant un groupe rationnel de somme \(-3k\). On en conclut immédiatement que s'il existe un triplet de somme \(3k\), il y en a une infinité.

Je dis maintenant que s'il existe sur \(C\) un triplet de somme \(3k\), il y en a une infinité de somme \(3nk\), \(n\) étant un entier quelconque positif ou négatif. Pour cela, d'après ce qui précède, il me suffira d'établir que s'il y a un triplet de somme \(3n'k\) et un triplet de somme \(3n''k\), il y en aura aussi un de somme \(-3k(n'+n'')\) et par conséquent un de somme \(3k(n'+n'')\). Considérons en effet six points formant deux triplets de sommes \(3n'k\) et \(3n''k\).

Par ces six points et par trois points rationnels quelconques du plan, je pourrai faire passer une cubique qui sera rationnelle. Cette cubique coupera \(C\) en trois autres points formant un groupe rationnel et la somme des arguments sera \(-3k(n'+n'')\).

\Right{C. Q. F. D.}
De là résulte la conséquence suivante:

Si \(C\) est équivalente à une cubique \(C_1\), de telle façon que les arguments des points correspondants sur \(C\) et \(C_1\) diffèrent de \(k\), elle sera aussi équivalente à une infinité d'autres cubiques \(C_2\), \(C_3\), \(\ldots\), \(C_n\), \(\ldots\), \(C_{-1}\), \(C_{-2}\), \(C_{-3}\), \(\ldots\); et cela de telle façon que les arguments des points correspondants sur \(C\) et \(C_n\) diffèrent de \(nk\).

Une question se pose ensuite. D'après nos définitions deux cubiques sont équivalentes ou appartiennent à la même \emph{classe} si l'on peut passer \NFolio{PO01}{194}de l'une à l'autre par une transformation \emph{birationnelle} à coefficients rationnels. Je dirai qu'elles appartiennent à la même \emph{sous-classe} si l'on peut passer de l'une à l'autre par une transformation \emph{linéaire} à coefficients rationnels (je ne dis pas entiers).

On peut alors se demander si toutes les cubiques \(C_n\) que je viens de définir appartiennent à des sous-classes différentes. Bien que l'on puisse passer de \(C\) à \(C_n\) par une transformation quadratique, de telle façon que les arguments des points correspondants diffèrent de \(nk\), ce n'est pas une raison pour qu'on ne puisse pas également passer de \(C\) à \(C_n\) par une transformation \emph{linéaire}, et par exemple de telle façon que les arguments des points correspondants soient égaux.

Il faut et il suffit, pour qu'il en soit ainsi, que \(C\) soit transformable en elle-même par une transformation quadratique, la différence des arguments des points correspondants étant \(nk\).

Or je dis que \(C\) n'est pas altérée par une transformation quadratique rationnelle qui change le point d'argument \(u\) dans le point d'argument \(u+3k\). En d'autres termes, je dis que les coordonnées du point \(u+3k\) sont des fonctions rationnelles des coordonnées du point \(u\), ou, si l'on aime mieux, les coordonnées de \(u+3k\) seront rationnelles, \emph{après adjonction des coordonnées du point \(u\) au domaine de rationalité.}

Soient, en effet, \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\) les arguments des points de \(C\) qui forment un triplet dont la somme est \(-3k\). Par le point \(u\) et par un point rationnel quelconque du plan, je fais passer une droite qui coupe \(C\) en deux autres points ayant pour arguments \(v\) et \(w\); on aura
\[u+v+w=0.\]

Les deux points \(v\) et \(w\) formeront un couple rationnel \emph{après adjonction des coordonnées du point \(u\).}

Par les cinq points \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\) \(u\)\Sic{99} et \(w\) je puis faire passer une conique qui sera rationnelle \emph{après adjonction des coordonnées de \(u\)}; cette conique coupera \(C\) en un sixième point qui sera rationnel après adjonction des coordonnées de \(u\).

Ce point ne sera autre que le point \(u+3k\).

C'est ce qu'il fallait démontrer.

\NFolio{PO01}{195}Ainsi les cubiques \(C\) et \(C_3\) ou, plus généralement, les cubiques \(C_n\) et \(C_{n+3}\) appartiennent à une même sous-classe. Donc \emph{les cubiques \(C_n\) se répartissent en trois sous-classes au plus.}

Pour aller plus loin, deux cas sont à distinguer: le premier est celui où la cubique \(C\) admet un point rationnel. Si alors \(\alpha\) est l'argument de ce point rationnel, et si la cubique \(C\) n'est pas altérée par une transformation purement rationnelle telle que les arguments des points correspondants diffèrent de \(3k\), le point d'argument \(\alpha+3k\) sera aussi rationnel.

Je dis que \(C\) admettra un triplet dont la somme des arguments sera \(-3k\), de telle façon qu'elle sera équivalente à une cubique \(C_1\), la différence des arguments des points correspondants étant \(k\). En effet, par le point \(\alpha\) je fais passer une droite rationnelle quelconque; elle coupera \(C\) en deux points d'arguments \(\beta\) et \(\gamma\) formant un couple rationnel. On aura
\[\alpha+\beta+\gamma=0.\]

Par les deux points \(\beta\) et \(\gamma\), par le point rationnel \(\alpha+3k\) et par deux points rationnels quelconques du plan je fais passer une conique qui est rationnelle; elle coupe \(C\) en trois autres points qui forment un triplet rationnel et dont la somme des arguments sera
\[-\beta-\gamma-(\alpha+3k)=-3k. \quad \text{\Name{c. q. f. d.}}\]

Si maintenant la cubique \(C\) a un point rationnel, tous ses points rationnels seront compris dans la formule
\[\alpha+2\Sic{100}n\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha),\]
la cubique étant supposée de rang \(q+1\).

Je suppose de plus qu'aucune des quantités
\[3n\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_h(\alpha_h-\alpha)\]
ne soit une partie aliquote d'une période, mais que
\[\alpha_{h+1}-\alpha,\quad \alpha_{h+2}-\alpha,\quad \ldots,\quad \alpha_q-\alpha\] \NFolio{PO01}{196}soient des parties aliquotes d'une période, de telle façon que pour \(s<q\)\Sic{101}
\[m_s(\alpha_s-\alpha)\]
soit une période (\(m_s\) étant un entier).

Quel sera le nombre des sous-classes de la classe dont fait partie \(C\)?

Quelle est la condition pour qu'il existe une cubique \(C_k\) équivalente à \(C\), de telle manière que la différence des arguments soit \(k\)?

La condition nécessaire et suffisante c'est qu'il existe une transformation de \(C\) en elle-même, la différence des arguments étant \(3k\); c'est-à-dire que
\[\EqKey{or-eq-1270-3}3k=3n\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha). \tag{3}\]

Maintenant, deux valeurs \(k'\) et \(k''\) de \(k\) conduiront à deux cubiques \(C_{k'}\) et \(C_{k''}\) appartenant à la même sous-classe si
\[\EqKey{or-eq-1271-4}k'-k''=3n\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha)\FnM{or1}. \tag{4}\]\FnT{or1}{C'est d'ailleurs le seul cas où l'on puisse passer de \(C_{k'}\) à \(C_{k''}\) par une transformation linéaire \emph{de telle façon que la différence des arguments des points correspondants soit une constante;} mais il peut arriver aussi que l'on puisse passer d'une cubique à l'autre par des transformations linéaires d'une autre nature que nous appellerons \emph{impropres.} Nous y reviendrons plus loin.}

L'équation \Go{or-eq-1270-3}{(3)} nous donnera les valeurs de \(k\); on voit qu'à chaque valeur du second membre correspondent neuf valeurs distinctes de \(k\), différant entre elles de \(\frac{1}{3}\) de période. Mais il importe de remarquer que ces neuf valeurs ne nous conduiront pas à des cubiques \(C_k\) appartenant à des sous-classes différentes. En effet, l'argument d'un point de \(C_k\) est défini par cette condition que la somme des arguments de trois points en ligne droite soit égale à zéro (ou plutôt à une période). Mais cette condition ne définit évidemment l'argument qu'à \(\frac{1}{3}\) de période près.

A chaque système de valeur des entiers
\[n, p_1, p_2, \ldots, p_q\]
correspond donc une cubique \(C_k\). Mais si deux pareils systèmes d'entiers \NFolio{PO01}{197}ne diffèrent que par des multiples de 3, les cubiques correspondantes sont de la même sous-classe. Si le second membre de \Go{or-eq-1270-3}{(3)} ou de \Go{or-eq-1271-4}{(4)} ne pouvait jamais devenir égal à une partie aliquote d'une période, le nombre des sous-classes serait alors \(3^{q+1}\) au plus.

Mais si, par exemple, \(m_q(\alpha_q-\alpha)\) était une période, et que le nombre entier \(m_q\) ne fût pas divisible par 3, on pourrait prendre deux systèmes d'entiers
\[\begin{aligned} & n', p_1', p_2', \ldots, p_q', \\ & n'', p_1'', p_2'', \ldots, p_q'', \end{aligned}\]
de telle sorte que chaque nombre du premier système soit égal au nombre correspondant de\Sic{102} second système, à l'exception des nombres \(p_q'\) et \(p_q''\).

Si alors \(k'\) et \(k''\) sont les valeurs de \(k\) correspondantes, on aurait
\[k'-k''=\frac{p_q'-p_q''}{3}(\alpha_q-\alpha).\]

On peut alors prendre
\[\alpha_q-\alpha=\frac{\omega}{m_q},\]
et poser
\[p_q'-p_q''=3\mu+m_q\nu\]
(\(\mu\) et \(\nu\) étant des entiers), d'où
\[k'-k''=\frac{\mu\omega}{m_q}+\frac{\nu\omega}{3}=(\alpha_q\Sic{103}-\alpha)+\frac{1}{3}\text{ de période.}\]

De telle façon que les deux cubiques \(C_{k'}\) et \(C_{k''}\) seront encore de la même sous-classe.

Donc, pour que deux cubiques soient de la même sous-classe, il suffit que les deux systèmes d'entiers correspondants ne diffèrent que par des multiples de 3, à l'exception de ceux des nombres de ces deux systèmes qui correspondent à des différences \(\alpha_s-\alpha\), qui sont des fractions \(m_s^{\text{e}}\) d'une période, l'entier \(m_s\) n'étant pas divisible par 3.

\emph{Si donc il y a \(q'\) nombres \(m_s\) non divisibles par \(3\), notre classe se composera de \(3^{q+1-q'}\) sous-classes au plus.}

\NFolio{PO01}{198}Considérons, par exemple, la cubique
\[x^3+y^3+z^3=0.\]

En vertu du théorème de Fermat, elle n'a que trois points rationnels qui sont les trois points d'inflexion en ligne droite,
\[\begin{aligned} x&=y+z=0, & &\arg 0, \\ y&=x+z=0, & &\arg \frac{\omega}{3}, \\ z&=x+y=0, & &\arg \frac{2\omega}{3}. \end{aligned}\]

Il y aura donc, au plus, trois sous-classes distinctes qui correspondent aux valeurs de \(k\),
\[k=0,\quad k=\frac{\omega}{9},\quad k=\frac{2\omega}{9}.\]

Si nous faisons la transformation
\[\frac{\xi}{x^2-zx+z^2-y^2}=\frac{\eta}{xy}=\frac{\zeta}{y(y+z)},\]
dont les points-bases sont les trois points d'inflexion non en ligne droite
\[x=y+z=0,\quad y=x^2-zx+x^2\Sic{104}=0;\]
et dont la transformation inverse est
\[\frac{x}{\eta(2\zeta-\eta+\xi)}=\frac{y}{\eta^2-\eta\zeta+\zeta^2}=\frac{z}{\zeta^2+\xi\zeta-\zeta^2}\Sic{105};\]
notre cubique se transforme en la suivante:
\[\eta^3+\zeta^3+\xi(\zeta^2-2\eta^2+2\eta\xi\Sic{106})+\xi^2(\eta+\zeta)=0,\]
qui appartient à la seconde sous-classe; elle admet trois points rationnels
\[\eta=\zeta=0,\quad \zeta=\xi-\eta=0,\quad \xi=\eta+\zeta=0\] \NFolio{PO01}{199}correspondant à ceux de la cubique proposée. Il est aisé de vérifier que chacun d'eux se trouve sur la tangente menée à la courbe en l'un des deux autres; ils ont respectivement pour arguments
\[\frac{\omega}{9},\quad \frac{4\omega}{9},\quad \frac{7\omega}{9}.\]

Si l'on voulait maintenant construire une cubique équivalente à la cubique proposée et de telle façon qu'au point d'argument \(u\) correspondît le point d'argument \(u+\frac{2\omega}{9}\), il suffirait d'intervertir dans nos transformations le rôle des lettres \(y\) et \(z\). Il est clair qu'on retomberait de la sorte sur la même transformée.

Nous n'avons donc en tout que deux sous-classes, et le nombre des sous-classes n'atteint pas le maximum prévu par l'analyse précédente, qui serait 3. Cela tient à ce que \(C\) est transformable en elle-même par une de ces transformations linéaires impropres dont j'ai dit un mot plus haut et sur lesquelles je vais revenir.

Supposons qu'une cubique \(C\) soit transformable en une autre cubique \(C'\) par une transformation birationnelle dont je ne suppose pas les coefficients rationnels.

Soit \(u\) l'argument d'un point \(M\) de \(C\), et \(u'\) celui du point correspondant \(M'\) de \(C'\). Nous pourrons toujours supposer que ces arguments ont été définis de telle sorte que les périodes soient les mêmes pour les deux cubiques.

Cela posé, il est clair que \(u\) et \(u'\) devront être liés par une relation linéaire
\[u'=su+k,\]
et que cette relation devra être telle que \(u'\) augmente d'une période quand \(u\) augmente d'une période et réciproquement.

Cela peut arriver de trois manières:

1° Si \(s=1\), les périodes étant d'ailleurs quelconques. Je dirai alors que la transformation est \emph{propre.}

2° Si \(s=-1\), les périodes étant d'ailleurs quelconques. Je dirai alors que c'est une \emph{transformation impropre générale.}

\NFolio{PO01}{200}3° Si \(s\) et les périodes ont des valeurs convenables. Je dirai alors que c'est une \emph{transformation impropre spéciale.}

Il y en a de trois sortes:

1° \(s=\pm i\), le rapport des périodes \(=i\) (transf. quaternaires);

2° \(s=e^{\pm\frac{2i\pi}{3}}\), le rapport des périodes \(=s\) (transf. ternaires);

3° \(s=e^{\pm\frac{i\pi}{3}}\), le rapport des périodes \(=s\) (transf. sénaires).

\noindent Pour que la transformation soit linéaire, il faut et il suffit que trois points en ligne droite avant la transformation restent en ligne droite après la transformation; c'est-à-dire que si
\[u_1+u_2+u_3=0,\]
on devra avoir
\[\begin{gathered} u_1'+u_2'+u_3'=0, \\ u_1'=su_1+k,\quad u_2'=su_2+k,\quad u_3'=su_3+k, \end{gathered}\]
ce qui veut dire que \(k\) doit être un tiers de période.

Les plus intéressantes de ces transformations sont celles qui transforment \(C\) en elle-même. Quelles sont les conditions pour que ces transformations soient purement rationnelles, c'est-à-dire aient leurs coefficients rationnels?

Je ne reviendrai pas sur les transformations propres. Commençons par les transformations impropres générales. La condition nécessaire et suffisante pour que la transformation \((u, -u+k)\) soit rationnelle, c'est-à-dire pour que les coordonnées du point \(-u+k\) soient des fonctions rationnelles de celles du point \(u\), c'est évidemment que le point d'argument \(-k\) soit rationnel, puisque les trois points \(u\), \(-u+k\) et \(-k\) sont en ligne droite.

Soit maintenant \(s=i\) et supposons d'abord la transformation linéaire; nous pourrons supposer \(k=0\). Quelle est la condition pour que la transformation \((u, iu)\) soit rationnelle?

Les points doubles de cette transformation seront donnés par l'équation
\[u=iu+m\omega+n\omega',\]
\(\omega\) et \(\omega'\) étant les périodes; mais le rapport de ces périodes étant égal \NFolio{PO01}{201}à \(i\), on peut écrire
\[u=iu+\omega(m+ni) \quad (m\text{ et }n\text{ entiers}),\]
qui admet deux solutions distinctes
\[u=0,\quad u=\frac{\omega}{2}(1+i).\]
Ces deux points doivent donc former un couple rationnel si la transformation est rationnelle. Mais le premier étant un point d'inflexion, tandis qu'il n'en est pas de même de l'autre, les deux points devront être l'un et l'autre rationnels. Si d'ailleurs le second de ces points est rationnel, le premier l'est nécessairement, puisque la tangente au second va passer par le premier.

Soient alors \(A\) le point \(u=0\), \(B\) le point \(\frac{\omega}{2}(1+i)\), \(C\) et \(D\) les points \(\frac{\omega}{2}\) et \(i\frac{\omega}{2}\) (de telle façon que les trois points \(B\), \(C\), \(D\) soient en ligne droite). Soit \(M\) un point quelconque \(u\) et \(M'\) son transformé \(iu\). Le rapport anharmonique des quatre droites \(BA\), \(BC\), \(BM\), \(BM'\), qui est constant, devrait être rationnel si la transformation était rationnelle. Or il est égal à \(i\); donc la transformation ne peut être rationnelle.

Il n'y a donc pas de transformation quaternaire rationnelle et linéaire d'une cubique en elle-même. Passons aux transformations ternaires.

Soit \((u, su)\) une transformation ternaire linéaire; les périodes étant \(\omega\) et \(s\omega\), les points doubles de la transformation seront donnés par l'équation
\[u=su+\omega(m+ns),\]
qui admet trois solutions distinctes
\[u=0,\quad u=\frac{\omega}{3}(2+s),\quad u=\frac{\omega}{3}(1+2s).\]
Ces trois points doubles sont en ligne droite et sont des points d'inflexion. Ils doivent former un groupe rationnel si la transformation est rationnelle, de sorte que la droite qui les joint est rationnelle. Soit \(D\) cette droite.

\NFolio{PO01}{202}Soient \(M\) un point \(u\) quelconque, \(M'\) et \(M''\) ses deux transformés successifs \(su\) et \(s^2u\). Ces trois points sont en ligne droite, et toutes les droites \(MM'M''\) vont concourir en un même point \(A\) (pôle de la droite \(D\) par rapport à la cubique) qui doit être rationnel si la transformation est rationnelle.

Cela posé, le rapport anharmonique du point \(A\), des points \(M\), \(M'\) et de l'intersection de \(MM'\) avec \(D\), rapport qui est constant, devrait être rationnel si la transformation était rationnelle. Or il est égal à \(s\).

Il ne peut donc y avoir de transformations ternaires linéaires et rationnelles d'une cubique en elle-même (ni par conséquent de transformations sénaires).

En résumé, \emph{une cubique ne peut admettre une transformation en elle-même qui soit, à la fois, impropre spéciale, linéaire et rationnelle.}

A vrai dire, la démonstration qui précède est encore incomplète, puisqu'elle ne s'applique qu'au cas de \(k=0\) et que, pour qu'une transformation soit linéaire, il suffit que \(k\) soit un tiers de période. Mais nous allons étendre le résultat au cas de \(k\) quelconque, c'est-à-dire non seulement aux transformations linéaires où \(k\) est un tiers de période sans être nul, mais encore aux transformations birationnelles quelconques.

Soit \((u, iu+k)\) une transformation quaternaire de \(C\) en elle-même. Les points doubles seront
\[\frac{k}{2}(1+i),\quad \frac{k+\omega}{2}(1+i),\]
et formeront un couple rationnel, d'où il résulte que le point
\[-\left(k+\frac{\omega}{2}\right)(1+i),\]
qui est en ligne droite avec les deux premiers, sera lui-même rationnel. J'appelle ces trois points \(A\), \(A'\) et \(B\).

La transformation proposée \emph{doublée} est la transformation impropre \NFolio{PO01}{203}générale \((u, -u+k+ki)\), et, si elle est rationnelle, le point
\[-k(1+i),\]
que j'appelle \(C\), sera lui même\Sic{107} rationnel.

Soit \(M\) un point quelconque \(u\) et \(M'\) son transformé \(iu+k\). La droite \(MB\) coupera la cubique en un troisième point \(M_1\), et la droite \(M'B\) coupera la cubique en un troisième point \(M_1'\) qui sera le transformé de \(M_1\).

Les droites \(MB\) et \(M'B\) formeront donc un faisceau homographique dont les droites doubles seront la droite \(AA'B\), qui est rationnelle, et la droite \(BD\), qui joint le point \(B\) aux deux points
\[\frac{k}{2}(1+i)+\frac{\omega}{2},\quad \frac{k}{2}(1+i)+\frac{\omega i}{2},\]
qui sont transformés l'un de l'autre et forment un couple rationnel. Cette droite devrait également être rationnelle.

Le rapport anharmonique constant des quatre droites \(BA\), \(BD\), \(BM\), \(BM'\) devrait être rationnel si la transformation était rationnelle. Or, il est égal à \(i\); donc notre transformation ne saurait être rationnelle.

Considérons maintenant une transformation ternaire \((u, su+k)\); les trois points doubles de cette transformation auront pour arguments
\[\frac{k}{1-s},\quad \frac{k}{1-s}+\frac{\omega}{3}(2+s),\quad \frac{k}{1-s}+\frac{\omega}{3}(2s+1).\]
La somme de leurs arguments sera, à une période près, \(k(2+s)\), et ils formeront un triplet rationnel. Soient \(A\), \(A'\), \(A''\) ces trois points.

Par ce triplet rationnel, je pourrai faire passer une conique rationnelle que j'appelle \(K\) et qui coupera la cubique suivant un autre triplet rationnel que j'appelle \(T\); la somme des arguments de ce triplet sera \(-k(2+s)\).

Soient ensuite \(M\) le point \(u\), \(M'\) et \(M''\) ses deux transformés successifs dont les arguments sont
\[su+k,\quad s^2u+k(1+s).\] \NFolio{PO01}{204}La somme de ces trois arguments étant \(k(2+s)\), les trois points \(M\), \(M'\), \(M''\) et le triplet \(T\) seront sur une même conique que j'appelle \(H\).

Soit \(D\) l'intersection de \(H\) et de \(K\).

On voit tout de suite que par un point de la cubique passe une seule des coniques \(H\), d'où l'on conclut que ces coniques passent par quatre points fixes; trois de ces points forment le triplet \(T\); le quatrième, que j'appelle \(E\), est en dehors de la cubique. Étant unique, il est rationnel.

Le rapport anharmonique des quatre points \(E\), \(D\), \(M\), \(M'\) sur la conique \(H\) est constant. Si la transformation était rationnelle, il devrait être rationnel. Or il est égal à \(s\).

Il ne peut donc y avoir de transformations rationnelles ternaires, ni par conséquent sénaires.

En résumé, \emph{une transformation d'une cubique en elle-même ne peut pas être à la fois impropre spéciale et rationnelle.}

Si une transformation birationnelle \(T\) transforme une cubique \(C\) en une autre cubique \(C_1'\Sic{108}\), nous appellerons \(u\) l'argument elliptique d'un point \(M\) de \(C\) et \(u'\) l'argument de son transformé \(M'\) sur \(C'\). Nous pourrons toujours supposer
\[du'=du,\]
car si \(du\) est une différentielle abélienne de première espèce pour \(C\), c'en sera une aussi pour \(C'\). Donc \(u'\) et \(u\) ne différeront que par une constante \(k\), et l'on aura
\[u'=u+k.\]

Nous supposerons toujours \(u'\) défini de telle façon que la somme des arguments de trois points en ligne droite soit nulle, ce qui définit \(k\) à \(\frac{1}{3}\) de période près.

Supposons que \(T\) ait ses coefficients rationnels, et qu'une seconde transformation \(T_1\) à coefficients rationnels change \(C\) en une autre cubique \(C_1'\). Soit \(M_1'\) le transformé de \(M\) sur \(C_1'\) et \(u_1'\) son argument elliptique sur \(C_1'\). Soit
\[u_1'=u+k_1.\]

Les deux cubiques \(C'\) et \(C_1'\) appartiennent à la même classe; dans quels cas appartiendront-ils\Sic{109} à la même sous-classe, c'est-à-dire dans \NFolio{PO01}{205}quels cas pourra-t-on passer de \(C_1'\) à \(C'\) par une transformation linéaire \(L\) à coefficients rationnels?

Soit \(N\) le transformé de \(M_1'\) par \(L\); \(N\) sera sur \(C'\), soit \(v\) l'argument de \(N\) sur \(C'\). Je ne puis plus, cette fois, affirmer que \(dv=du_1'=du\), parce que les arguments elliptiques des points de \(C'\) ont déjà été définis et que j'ai, par conséquent, déjà disposé des arbitraires que comporte cette définition.

La transformation
\[T^{-1}T_1L\]
est purement rationnelle; elle change \(C'\) en elle-même et \(M'\) en \(N\): \emph{d'après ce que nous venons de voir, elle ne peut être impropre spéciale.} Elle sera donc propre ou impropre générale, c'est-à-dire qu'on aura
\[v=u'+\varepsilon \quad \text{ ou } \quad v=-u'+\varepsilon,\]
\(\varepsilon\) étant une constante.

Quelles sont les valeurs que peut prendre \(\varepsilon\)?

1° Pour les transformations propres, ces valeurs sont
\[\varepsilon=3n\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha).\]

2° Pour les transformations impropres générales, elles sont
\[\varepsilon=-(3n+1)\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha)-k\]
(car le point \(-\varepsilon\) doit être rationnel sur \(C'\) et, par conséquent, le point \(-\varepsilon-k\) sur \(C\)).

Considérons trois points sur \(C\); soit \(\sum u\) la somme de leurs arguments; considérons leurs transformés par \(T\) sur \(C'\) dont la somme des arguments sera \(\sum u'\), leurs transformées\Sic{110} par \(T_1\) sur \(C_1'\) dont la somme des arguments sera \(\sum u_1'\); et enfin les transformés de ce dernier triplet par \(L\); ces transformés formeront un triplet sur \(C'\), et la somme des arguments sera \(\sum v\).

La transformation \(L\) étant linéaire, si l'un de ces deux derniers triplets est en ligne droite, il doit en être de même de l'autre; c'est-à-dire que les deux sommes \(\sum u_1'\) et \(\sum v\) doivent s'annuler en même temps.

\NFolio{PO01}{206}Or on a
\[\sum u_1'=\sum u'+3k_1-3k\]
et, de plus,
\[\sum v=\sum u'+3\varepsilon\]
si \(L\) est propre, et
\[\sum v=-\sum u'+3\varepsilon\]
si \(L\) est impropre.

On aura donc, dans le premier cas,
\[\sum v-\sum u_1'=3\varepsilon-3k_1+3k\]
et, dans le second cas,
\[\sum v+\sum u_1'=+3\varepsilon+3k_1-3k.\]

Donc on devra avoir, dans le premier cas,
\[\EqKey{or-eq-1336-4}k_1-k=3n\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha) \tag{4}\]
et, dans le second,
\[\left\{\begin{aligned} k_1-2k=&+(3n+1)\alpha+p_1(\alpha_1-\alpha) \\ &+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha), \end{aligned}\right. \tag{4 \emph{bis}}\]
\emph{le tout à \(\frac{1}{3}\) de période près.}

La première de ces relations n'est autre que la relation \Go{or-eq-1336-4}{(4)} déjà discutée.

L'équation \Go{or-eq-1270-3}{(3)} nous apprend que \(k\) et \(k_1\) doivent être tous deux de la forme
\[\begin{aligned} k&=3n'\alpha+p_1'(\alpha_1-\alpha)+p_2'(\alpha_2-\alpha)+\ldots+p_q'(\alpha_q-\alpha), \\ k_1&=3n''\alpha+p_1''(\alpha_1-\alpha)+p_2''(\alpha_2-\alpha)+\ldots+p_q''(\alpha_q-\alpha), \end{aligned}\]
chacun des nombres \(n'\), \(n''\), \(p'\), \(p''\) étant le \(\frac{1}{3}\) d'un entier. Nous avons vu déjà que la relation (4')\Sic{111} a lieu si les différences
\[n'-n'',\quad p_1'-p_1'',\quad \ldots,\quad p_q'-p_q''\] \NFolio{PO01}{207}sont des nombres entiers, sauf pour les différences \(p_s'-p_s''\) qui correspondent à un entier \(m_s\) non divisible par 3.

Dans quel cas maintenant la relation (4 \emph{bis}) aura-t-elle lieu? Il faut que les différences
\[n''-2n'-\frac{1}{3},\quad p_1''-2p_1',\quad p_2''-2p_2',\quad \ldots,\quad p_q''-2p_q'\]
soient des nombres entiers.

Remarquons que nous pouvons toujours supposer \(\alpha=0\); si nous prenons, en effet,
\[k=-\alpha \quad \left(n'=\frac{-1}{3}, p_s'=0\right),\]
et alors au point \(\alpha\) de \(C\) correspondra le point \(\alpha+k=0\) de \(C'\). En d'autres termes, si une cubique a un point rationnel, il y aura une cubique équivalente qui aura un point d'inflexion rationnel.

Supposons donc \(\alpha=0\), ce qui nous dispense de considérer les valeurs des nombres \(n'\) et \(n''\). Le nombre \(p_h\) peut alors prendre deux valeurs distinctes 0 et \(\frac{1}{3}\); les valeurs 1 et 0 par exemple ne sont pas distinctes, parce que leur différence est un entier; les valeurs \(\frac{1}{2}\) et \(\frac{2}{2}\)\Sic{112} ne sont pas distinctes non plus, parce que la différence
\[p''-2p'=\frac{2}{3}-2\left(\frac{2}{3}\Sic{113}\right)\]
est un entier.

\emph{Il résulte de là que si \(\alpha\) est nul et qu'il y ait \(q'\) entiers \(m_s\) non divisibles par \(3\), la classe comprendra \(2^{q-q'}\) sous-classes.}

Il nous reste à examiner le cas où la cubique \(C\) n'admet pas de point rationnel.

La cubique \(C\) n'aura pas alors de transformation rationnelle impropre en elle-même, mais elle pourra admettre des transformations rationnelles propres en elle-même.

Ces transformations \((u, u+k)\) seront comprises dans une formule
\[\EqKey{or-eq-1345-5}k=p_1\beta_1+p_2\beta_2+\ldots+p_q\beta_q, \tag{5}\]
où les \(\beta\) sont des constantes données et les \(p\) des entiers arbitraires.

Si \(C\) est équivalente à une autre cubique \(C'\), de telle manière que le \NFolio{PO01}{208}point \(u\) ait pour transformé sur \(C'\) le point \(u+k'\), c'est qu'il existe sur \(C\) une infinité de triplets rationnels dont la somme des arguments est \(-3k'\). Soit \(T\) un de ces triplets.

Coupons ensuite \(C\) par une droite rationnelle quelconque; les trois points d'intersection \(u_1\), \(u_2\), \(u_3\) formeront un triplet rationnel.

Par \(T\), par \(u_1\) et par un point rationnel quelconque \(A\) du plan, je fais passer une conique \(K_1\); soit de même \(K_2\) la conique \(Tu_2A\) et \(K_3\) la conique \(Tu_3A\). Chacune des coniques \(K_1\), \(K_2\), \(K_3\) ne sera pas rationnelle, mais leur \emph{ensemble} sera rationnel, de telle façon que le produit des premiers membres de leurs équations sera un polynome à coefficients rationnels.

\(K_1\) coupera \(C\) en deux autres points \(v_1\) et \(v_1'\), \(K_2\) et \(K_3\) couperont \(C\) en deux autres couples de points \(v_2\) et \(v_2'\), \(v_3\) et \(v_3'\). Ces six points \(v\) et \(v'\) formeront un groupe rationnel, et l'ensemble des trois droites \(v_1v_1'\), \(v_2v_2'\), \(v_3v_3'\) formera une cubique rationnelle, bien que chacune de ces trois droites, prise séparément, ne soit pas rationnelle.

La droite \(v_1v_1'\) coupe \(C\) en un troisième point \(u_1-3k'\). La droite \(v_2v_2'\) coupe \(C\) au point \(u_2-3k'\); la droite \(v_3v_3'\) coupe \(C\) au point \(u_3-3k'\). Ces trois points forment un triplet rationnel.

Si nous joignons les trois points d'un triplet rationnel aux trois points d'un autre triplet rationnel, on obtient neuf droites qui coupent \(C\) en neuf points formant un groupe rationnel. Si nous opérons ainsi sur les deux triplets rationnels
\[(u_1, u_2, u_3),\quad (u_1-3k', u_2-3k', u_3-3k'),\]
six de ces neuf points se confondent deux à deux, de sorte que notre groupe de neuf points se décompose en un triplet simple rationnel et un triplet double rationnel \((u_1+3k', u_2+3k', u_3+3k')\). (Attendu qu'un polynome à coefficients rationnels du neuvième degré, qui a trois racines doubles et trois racines simples, est le produit d'un polynome à coefficients rationnels du troisième degré et du carré d'un autre polynome à coefficients rationnels du troisième degré.)

Cela posé, on peut, comme au § V, construire une transformation Cremona rationnelle, dont les points-bases seront \(u_1+3k'\), \(u_2+3k'\), \(u_3+3k'\), ceux de la transformation inverse étant \(u_1-3k'\), \(u_2-3k'\), \(u_3-3k'\), qui transforme \(C\) en elle-même.

\NFolio{PO01}{209}On devra donc avoir, d'après la formule \Go{or-eq-1345-5}{(5)},
\[3k'=p_1\beta_1+\ldots+p_q\beta_q.\]

Les nombres entiers \(p_1\), \(\ldots\), \(p_q\) peuvent-ils prendre des valeurs quelconques? Cela n'est pas certain. Tout ce que je puis affirmer, c'est que, si ces nombres peuvent prendre les valeurs \(p_h'\) et les valeurs \(p_h''\), ils pourront prendre également les valeurs \(p_h'+p_h''\), puisque l'existence de deux triplets dont la somme des arguments est \(-3k'\) et \(-3k''\) entraîne celle d'un autre triplet dont la somme des arguments est \(-3k'-3k''\).

On pourra donc donner aux nombres \(p\) toutes les valeurs compatibles avec un certain nombre de relations linéaires à coefficients entiers.

Il est clair qu'on peut remplacer les \(\beta\) par des combinaisons linéaires des \(\beta\) à coefficients entiers, le déterminant de ces coefficients étant égal à 1. On pourra alors choisir ces combinaisons linéaires de telle façon que quelques-uns des nombres \(p\) pourront prendre des valeurs quelconques, tandis que les autres devront être nuls. Si l'une des quantités \(\beta_s\) est égale à une période divisée par \(m_s\), sans que l'entier \(m_s\) soit divisible par 3, on pourra donner à \(p_s\) une valeur quelconque, les autres \(p\) étant nuls. La condition nécessaire et suffisante pour que deux cubiques équivalentes (correspondant à deux systèmes \(p_h'\) et \(p_h''\) des entiers \(p\)) appartiennent à une même sous-classe, c'est que
\[p_n'\Sic{114}\equiv p_h'' \quad \ModB{\mon{3}},\]
sauf pour les entiers \(p_s\) qui correspondent à des quantités \(\beta_s\) égales à une période divisée par \(m_s\), l'entier \(m_s\) n'étant pas divisible par 3.

\emph{Le nombre des sous-classes est alors une puissance de \(3\).}

Si une cubique a des points rationnels compris dans la formule
\[\EqKey{or-eq-1358-6}\alpha+3n\alpha+\sum p_s(\alpha-\alpha_s), \tag{6}\]
nous venons de voir que, pour les triplets rationnels, la somme des \NFolio{PO01}{210}arguments est donnée par la formule
\[\EqKey{or-eq-1358-7}3n\alpha+\sum p_s(\alpha-\alpha_s). \tag{7}\]
J'ajoute que pour les couples rationnels la somme des arguments sera donnée par la formule
\[\EqKey{or-eq-1358-8}2\alpha+3n\alpha+\sum p_s(\alpha-\alpha_s), \tag{8}\]
car la droite qui joint les deux points d'un couple rationnel doit couper la cubique en un troisième point qui est rationnel, et, réciproquement, toute droite rationnelle passant par un point rationnel va passer par un couple rationnel.

Je dis plus généralement que la somme des arguments d'un groupe rationnel de \(K\) points est donnée par la formule \Go{or-eq-1358-6}{(6)}, \Go{or-eq-1358-7}{(7)} ou \Go{or-eq-1358-8}{(8)} suivant que \(K\) est congru à 1, 0 ou 2 suivant le module 3.

En effet, si par exemple \(K=3j+2\), je puis, d'une infinité de manières, trouver \(j\) triplets rationnels satisfaisant à la formule \Go{or-eq-1358-7}{(7)} et un couple rationnel satisfaisant à la formule \Go{or-eq-1358-8}{(8)}; l'ensemble de ces points formera un groupe rationnel de \(K\) points satisfaisant à la formule \Go{or-eq-1358-8}{(8)}.

Réciproquement, si l'on a un groupe rationnel de
\[K=3j+\varepsilon \quad (\varepsilon=1, 2\text{ ou }0),\]
je dis que la somme des arguments sera donnée par la formule
\[\varepsilon\alpha+3n\alpha+\sum p_s(\alpha-\alpha_s).\]

En effet par ces \(K\) points je puis faire passer une courbe rationnelle d'ordre \(j+1\); elle coupera en outre la cubique suivant \(1\Sic{115}-\varepsilon\) points, qui formeront un groupe rationnel dont la somme des arguments devra être de la forme
\[-\varepsilon\alpha-3n\alpha+\sum p_s(\alpha-\alpha_s).\]

Or la somme des arguments des \(3j+1=K+(1-\varepsilon)\Sic{116}\) points d'intersection doit être nulle.

\NFolio{PO01}{211}\Head{\HeadMark{3-h1364}{VII. — Extension du domaine de rationalité}VII. --- Extension du domaine de rationalité.}
On peut évidemment répéter les mêmes raisonnements en considérant comme rationnelles, non seulement les quantités rationnelles proprement dites, mais toutes les quantités rationnelles d'un corps algébrique déterminé; ou en d'autres termes en \emph{adjoignant} au domaine de rationalité les nombres algébriques qui forment la base de ce corps algébrique.

Rien ne sera changé à nos résultats, sauf ce qui suppose la \emph{réalité} des nombres rationnels. C'est ainsi qu'on ne pourra plus appliquer ce que j'ai dit au paragraphe III sur les deux branches que peut avoir une cubique, sur la distribution des points rationnels sur ces deux branches et les conséquences qui en résultent pour la classification des cubiques.

D'autre part, nous ne pourrons plus toujours affirmer qu'une cubique ne peut admettre de transformation rationnelle impropre spéciale en elle-même. Mais ce ne sont là que des points de détail, et les résultats essentiels vont subsister.

L'importance de ces résultats se trouve accrue. Par exemple, nos théorèmes, sous leur forme primitive, n'avaient pas d'application à la cubique
\[x^3+y^3+z^3=0,\]
puisqu'elle n'a que trois points rationnels que l'on aperçoit immédiatement. Après l'adjonction d'un certain corps algébrique au domaine de rationalité, il n'en sera plus de même, puisque cette cubique pourra avoir une infinité de points rationnels appartenant à ce corps.

Remarquons que deux cubiques, non équivalentes avant l'adjonction d'un ou plusieurs nombres algébriques, pourront devenir équivalentes après cette adjonction. En revanche, si elles sont équivalentes avant l'adjonction, elles le seront \emph{a fortiori} après l'adjonction.

D'autre part, il peut se faire que deux cubiques équivalentes n'appartiennent pas à la même sous-classe avant l'adjonction et soient de la même sous-classe après cette adjonction.

Dans tous les cas, ces considérations pourront servir de base à de nouveaux critères relatifs à la classification des cubiques.

\NFolio{PO01}{212}Soit par exemple \(k\) une constante quelconque, et considérons la transformation \((u, u+k)\) de la cubique en elle-même. Cette transformation ne sera pas en général rationnelle, mais elle le deviendra après adjonction d'un corps algébrique convenablement choisi. Ce corps dépendra de la cubique choisie et de la quantité \(k\). Mais il sera le même pour une même quantité \(k\) et pour toutes les cubiques d'une même classe.

C'est donc un nouvel élément de la classification des cubiques.

\Head{\HeadMark{3-h1374}{VIII. — Cubiques dérivées}VIII. --- Cubiques dérivées.}
Supposons d'abord qu'une cubique ait trois points d'inflexion en ligne droite rationnels.

Son équation pourra se mettre sous la forme
\[A^3=XYZ \tag{1}\]
\(A\), \(X\), \(Y\) et \(Z\) étant des polynomes du premier degré en \(x\), \(y\), \(z\) à coefficients entiers. Supposons que la cubique admette un point rationnel outre ses trois points d'inflexion, et soient \(A_0\), \(X_0\), \(Y_0\), \(Z_0\) les résultats des substitutions dans\Sic{117} \(X\), \(Y\), \(Z\) des coordonnées \(x_0\), \(y_0\), \(z_0\) de ce point. Nous pourrons toujours supposer que ces coordonnées sont des nombres entiers, premiers entre eux; de sorte que \(A_0\), \(X_0\), \(Y_0\); \(Z_0\) seront aussi des entiers.

Soit \(p\) un nombre qui divise à la fois \(X_0\) et \(Y_0\); il devra diviser aussi \(A_0\). Comme les nombres \(x_0\), \(y_0\), \(z_0\) sont premiers entre eux, le nombre \(p\) devra diviser le déterminant \(\Delta''\) des trois fonctions linéaires \(A\), \(X\), \(Y\); car il divise évidemment \(\Delta''x_0\), \(\Delta''y_0\), et \(\Delta''z_0\).

Donc \(X_0\) et \(Y_0\) ne pourront avoir d'autres facteurs communs que ceux qui divisent \(\Delta''\). De même \(Y_0\) et \(Z_0\) ne pourront avoir d'autres facteurs communs que ceux qui divisent \(\Delta\), déterminant de \(A\), \(Y\), \(Z\); tandis que \(X_0\) et \(Z_0\) ne pourront avoir d'autres facteurs communs que ceux qui divisent \(\Delta'\), déterminant de \(A\), \(X\), \(Z\).

Soit \(\delta\) le plus grand commun diviseur de \(X_0\), \(Y_0\), \(Z_0\); \(\alpha\) celui de \(\frac{Y_0}{\delta}\) \NFolio{PO01}{213}et \(\frac{Z_0}{\delta}\); \(\beta\) celui de \(\frac{X_0}{\delta}\) et \(\frac{Z_0}{\delta}\); \(\gamma\) celui de \(\frac{X_0}{\delta}\) et \(\frac{Y_0}{\delta}\); \(\alpha\), \(\beta\) et \(\gamma\) seront premiers entre eux deux à deux. \(X_0\) sera divisible par \(\beta\gamma\delta\), \(Y_0\) par \(\alpha\gamma\delta\), \(Z_0\) par \(\alpha\beta\delta\). Soit
\[X_0=a\beta\gamma\delta,\quad Y_0=b\alpha\gamma\delta,\quad Z_0=c\alpha\beta\delta.\]

On voit que \(b\alpha\) est premier avec \(a\beta\), \(c\beta\) avec \(b\gamma\), \(a\gamma\) avec \(c\alpha\); et par conséquent les nombres \(a\), \(b\), \(c\) sont premiers deux à deux; \(a\) premier avec \(\alpha\), \(b\) avec \(\beta\), \(c\) avec \(\gamma\).

Il vient alors
\[A_0^3=abc(\alpha\beta\gamma)^2\delta^3.\]

Soient \(\mu_1\) le plus grand commun diviseur de \(a\) et \(\alpha\beta\gamma\); \(\mu_2\) celui de \(b\) et \(\alpha\beta\gamma\); \(\mu^3\Sic{118}\) celui de \(c\) et \(\alpha\beta\gamma\). Comme \(a\), \(b\), \(c\) sont premiers entre eux deux à deux, il en sera de même de \(\mu_1\), \(\mu_2\), \(\mu_3\) d'une part; de \(\frac{a}{\mu_1}\), \(\frac{b}{\mu_2}\), \(\frac{c}{\mu_3}\) d'autre part. Il en résulte d'abord que \(\alpha\beta\gamma\) est divisible par \(\mu_1\mu_2\mu_3\), de sorte qu'on peut écrire
\[A_3^0\Sic{119}=\delta^3(\mu_1\mu_2\mu_3)^3\left(\frac{\alpha\beta\gamma}{\mu_1\mu_2\mu_3}\right)^2\frac{a}{\mu_1}\frac{b}{\mu_2}\frac{c}{\mu_3}.\]

Le produit
\[\left(\frac{\alpha\beta\gamma}{\mu_1\mu_2\mu_3}\right)^2\frac{a}{\mu_1}\frac{b}{\mu_2}\frac{c}{\mu_3}\]
est donc un cube parfait, et, comme les facteurs de ce produit sont premiers deux à deux, chacun des facteurs
\[\frac{\alpha\beta\gamma}{\mu_1\mu_2\mu_3},\quad \frac{a}{\mu_1},\quad \frac{b}{\mu_2},\quad \frac{c}{\mu_3}\]
devra être un cube parfait.

Soient
\[\omega^3,\quad \xi_0^3,\quad \eta_0^3,\quad \zeta_0^3\]
ces quatre cubes; il viendra
\[\begin{gathered} X_0=\xi_0^3\mu_1\beta\gamma\delta,\quad Y_0=\eta_0^2\Sic{120}\mu_2\alpha\gamma\delta,\quad Z_0=\zeta_0^3\mu_3\alpha\beta\delta, \\ A_0=\delta\mu_1\mu_2\mu_3\omega\Sic{121}\xi_0\eta_0\zeta_0, \end{gathered}\] \NFolio{PO01}{214}ce que je puis écrire
\[X_0=h_1\xi_0^3,\quad Y_0=h_2\eta_0^3,\quad Z_0=h_3\zeta_0^3,\quad A_0=k\xi_0\eta_0\zeta_0,\]
les coefficients \(h\) et \(k\) étant des entiers. Remarquons que ces entiers sont limités.

En effet \(\alpha\), \(\beta\), \(\gamma\) doivent diviser respectivement \(\Delta\), \(\Delta'\), \(\Delta''\), qui sont des entiers donnés; \(\delta\) doit diviser ces trois déterminants; \(\mu_1\), \(\mu_2\), \(\mu_3\) doivent diviser \(\alpha\beta\gamma\).

Donc tous ces entiers sont limités ainsi que les entiers
\[\omega,\quad h_1,\quad h_2,\quad h_3,\quad k. \quad \text{\Name{c. q. f. d.}}\]

On ne peut donc faire au sujet de ces coefficients qu'un nombre fini d'hypothèses.

Posons alors
\[X=h_1\xi^3,\quad Y=h_2\eta^3,\quad Z=h_3\zeta^3,\quad A=k\xi\eta\zeta\]
et éliminons \(x\), \(y\), \(z\) entre ces quatre équations; nous aurons entre \(\xi^3\), \(\eta^3\), \(\zeta^3\), \(\xi\eta\zeta\) une relation linéaire et homogène à coefficients entiers. C'est l'équation d'une cubique rationnelle \(C'\) sur laquelle doit se trouver le point \(\xi\), \(\eta\), \(\zeta\). Je dirai que \(C'\) est une cubique \emph{dérivée} de \(C\).

D'après ce qui précède, \(C\) n'aura qu'un nombre fini de dérivées puisqu'on ne peut faire sur les entiers \(h\) et \(k\) qu'un nombre fini d'hypothèses.

Le point \(\xi_0\), \(\eta_0\), \(\xi_0\Sic{122}\) sera un point rationnel de \(C'\).

On voit ainsi qu'à chaque point rationnel de \(C\) correspond un point rationnel d'une de ses dérivées. Si donc \(C\) a une infinité de points rationnels, il en sera de même d'une au moins de ses dérivées.

Voyons quelle relation il y a entre les deux cubiques \(C\) et \(C'\).

A chaque point de \(C'\) correspond un seul point de \(C\); à chaque point de \(C\) correspondront trois valeurs des rapports \(\frac{\zeta}{\xi}\), \(\frac{\eta}{\xi}\) et par conséquent trois points de \(C'\). Ces trois points auront pour coordonnées
\[\xi, \eta, \zeta;\quad \alpha\xi, \alpha^2\eta, \zeta;\quad \alpha^2\xi, \alpha\eta, \zeta,\] \NFolio{PO01}{215}\(\alpha\) étant une racine cubique de l'unité. Soient \(M_1\), \(M_2\), \(M_3\) ces trois points; \(u_1\), \(u_2\), \(u_3\) leurs arguments.

Considérons en particulier les trois points d'inflexion de \(C\) qui sont donnés par les équations
\[X=A=0,\quad Y=A=0,\quad Z=A=0\]
qui ont pour arguments 0, \(\frac{\omega}{3}\), \(\frac{2\omega}{3}\), et que j'appelle \(J_1\), \(J_2\), \(J_3\).

A ces trois points correspondront sur \(C'\) les neuf points d'inflexion situés sur les trois droites \(\xi=0\), \(\eta=0\), \(\zeta=0\) et qui auront pour arguments
\[\frac{m\omega_1+n\omega_1'}{3},\]
où \(\omega_1\) et \(\omega_1'\) sont les périodes relatives à \(C'\), \(m\) et \(n\) des entiers.

La courbe \(C'\) n'est pas altérée quand on change \(\xi\), \(\eta\), \(\zeta\) en \(\alpha\xi\), \(\alpha^2\eta\), \(\zeta\). Ce ne saurait être là une transformation impropre; car une transformation impropre a des points doubles sur la cubique elle-même et les trois points doubles de cette transformation sont \(\xi=\eta=0\), \(\xi=\zeta=0\), \(\eta=\zeta=0\) et ne sont pas sur la cubique. C'est donc une transformation de la forme \((u, u+k)\), et comme, après trois transformations, on revient au point primitif, il faut que \(k\) soit \(\frac{1}{3}\) de période.

Si \(u\) est l'argument d'un point de \(C'\) et \(v\) l'argument du point correspondant de \(C\), \(v\) sera une fonction uniforme de \(u\), car, si \(u\) décrit un petit contour dans son plan, \(v\) revient à sa valeur primitive. De même, si \(v\) décrit un petit contour dans son plan, les trois valeurs de \(\xi\), \(\eta\), \(\zeta\) et, par conséquent, les trois valeurs de \(u\) ne peuvent s'échanger, puisque les points doubles \(\xi=\eta=0\), \(\xi=\zeta=0\), \(\eta=\zeta=0\) (pour lesquels deux des trois systèmes de valeurs de \(\xi\), \(\eta\), \(\zeta\) se confondraient) n'appartiennent pas à la cubique \(C'\). Donc \(u\) est fonction uniforme de \(v\), et, comme \(v\) est fini quand \(u\) est fini et réciproquement, il doit y avoir entre \(u\) et \(v\) une relation linéaire.

Quand \(u\) augmente de \(k\) ou d'une période, \(v\) doit augmenter d'une période et, réciproquement, quand \(v\) augmente d'une période, \(u\) doit augmenter de \(k\) ou d'une période.

\NFolio{PO01}{216}Soient 0, \(\frac{\omega_1'}{3}\), \(\frac{2\omega_1'}{3}\) les arguments des trois points d'inflexion \(\xi=0\); \(\frac{\omega_1}{3}\), \(\frac{\omega_1+\omega_1'}{3}\), \(\frac{\omega_1+2\omega_1'}{3}\) ceux des trois points d'inflexion \(\eta=0\); \(\frac{2\omega_1}{3}\), \(\frac{2\omega_1+\omega_1'}{3}\), \(\frac{2\omega_1+2\omega_1'}{3}\) ceux des trois points d'inflexion \(\zeta=0\). Je vois tout de suite que
\[k=\frac{\omega_1'}{3},\]
car les trois points \(\xi=0\) se transforment les uns dans les autres par la transformation \((u, u+k)\). Soit
\[v=au+b.\]

D'après ce que nous venons de voir \(a\omega_1\) et \(\frac{a\omega_1'}{3}\) doivent être des combinaisons linéaires à coefficients entiers de \(\omega\) et \(\omega'\), et réciproquement, de sorte qu'on aura
\[\begin{aligned} a\omega_1&=m\omega+n\omega', \\ a\frac{\omega_1'}{3}&=m_1\omega+n_1\omega', \end{aligned}\]
\(m\), \(n\), \(m_1\), \(n_1\) étant des entiers tels que \(mn_1-nm_1=1\).

Nous pouvons toujours supposer \(a=1\), car les périodes de \(C\) (ou de \(C'\)) ne sont définies qu'à un facteur constant près.

Pour \(u=0\), \(\frac{\omega_1}{3}\Sic{123}\), \(\frac{2\omega_1'}{3}\), nous devons avoir
\[v=0, \quad \text{à une période près.}\]

Pour \(u=\frac{\omega_1}{2}\Sic{124}\), \(\frac{\omega_1+\omega_1'}{3}\), \(\frac{\omega_1+2\omega_1'}{3}\), nous devons avoir
\[v=\frac{\omega}{3}, \quad \text{à une période près.}\]

Pour \(u=\frac{2\omega_1}{3}\), \(\frac{\omega_1+\omega_1'}{3}\Sic{125}\), \(\frac{2\omega_1+2\omega_1'}{3}\), nous devons avoir
\[v=\frac{2\omega}{3}, \quad \text{à une période près.}\]

\NFolio{PO01}{217}Nous en concluons d'abord que \(b\) doit être égal à une période et, par conséquent, que nous pouvons supposer cette constante nulle sans restreindre la généralité, ensuite que \(\frac{\omega}{3}\) est égal à \(\frac{\omega_1}{3}\), à une période de \(C\) près, ou, ce qui revient au même, que \(\frac{\omega}{3}\) est le tiers d'une période de \(C'\). Cette période, nous pouvons toujours l'appeler \(\omega_1\), de sorte que nous aurons \(\omega=\omega_1\).

Enfin \(k=\frac{\omega_1'}{3}\) doit être une période de \(C\) formant un système primitif avec \(\omega\); je l'appelle \(\omega'\); on a donc finalement
\[v=u,\quad \omega=\omega_1,\quad \omega'=\frac{\omega_1'}{3}.\]

De sorte que les fonctions elliptiques relatives à \(C'\) se déduisent de celles qui sont relatives à \(C\) par une transformation du troisième ordre.

Tous ces résultats ne s'appliquent qu'au cas où trois points d'inflexion de \(C\) sont rationnels. Cherchons à les généraliser.

Nous n'avons pour cela qu'à adjoindre au domaine de rationalité les coordonnées de trois points d'inflexion en ligne droite. L'équation de la cubique prendra la forme
\[XYZ=A^3, \tag{1 \emph{bis}}\]
où \(X\), \(Y\), \(Z\), \(A\) sont des polynomes du premier degré dont les coefficients sont des entiers du corps algébrique constitué par cette adjonction.

Considérons un point rationnel de notre cubique (soit rationnel proprement dit, soit devenu rationnel par l'adjonction). Soient \(x_0\), \(y_0\), \(z_0\) les coordonnées de ce point; nous pourrons supposer que ce sont des entiers du corps algébrique.

Mais ici une première difficulté se présente: avons-nous le droit de supposer que ces entiers algébriques sont premiers entre eux? Il va sans dire que tous ces mots \emph{d'entiers algébriques premiers entre eux,} de \emph{divisibilité,} etc., doivent s'entendre dans le sens de la théorie des idéaux.

\NFolio{PO01}{218}Si alors les nombres \(x_0\), \(y_0\), \(z_0\) ont pour diviseur commun un nombre algébrique existant, c'est-à-dire un idéal principal, on pourra faire disparaître ce facteur commun sans altérer les rapports de ces trois quantités. Mais si \(x_0\), \(y_0\), \(z_0\) ont pour diviseur commun un idéal non principal, on ne pourra pas faire la division, parce que les quotients ne seraient plus des nombres algébriques existants.

Soient alors \(J\) le plus grand commun diviseur de \(x_0\), \(y_0\), \(z_0\) et \(J'\) un idéal de la même classe. Il existe toujours deux entiers algébriques existants \(E\) et \(E'\) tels que
\[EJ=E'J'.\]

Alors \(x_0E\), \(y_0E\), \(z_0E\) auront pour plus grand commun diviseur \(EJ=E'J'\) et
\[\frac{x_0E}{E'},\quad \frac{y_0E}{E'},\quad \frac{z_0E}{E'}\]
seront trois entiers algébriques existants dont le plus grand commun diviseur sera \(J'\).

On peut donc toujours remplacer les trois entiers algébriques dont le plus grand commun diviseur était \(J\) par trois autres dont le plus grand commun diviseur sera \(J'\).

Comme il n'y a qu'un nombre fini de classes d'idéaux, on peut choisir un nombre fini d'idéaux \(J'\) que j'appellerai \emph{idéaux types,} de façon qu'il y en ait un, et un seul, dans chaque classe.

On ne peut pas toujours supposer que \(x_0\), \(y_0\), \(z_0\) sont premiers entre eux, mais on peut supposer que leur plus grand commun diviseur est un idéal type.

J'ajoute que, si \(x_0\), \(y_0\), \(z_0\) sont des \emph{entiers rationnels ordinaires,} on peut supposer qu'ils sont premiers entre eux, car le plus grand commun diviseur de deux ou plusieurs entiers rationnels ordinaires est un entier rationnel ordinaire.

Soient \(A_0\), \(X_0\), \(Y_0\), \(Z_0\) le résultat de la substitution de \(x_0\), \(y_0\), \(z_0\) dans \(A\), \(X\), \(Y\), \(Z\).

Si j'appelle encore \(\Delta\), \(\Delta'\), \(\Delta''\) les trois déterminants des quatre fonctions linéaires \(A\), \(X\), \(Y\), \(Z\), le plus grand commun diviseur de \(X_0\) et \(Y_0\) divisera \(\Delta''J\), \(J\) étant le plus grand commun diviseur de \(x_0\), \(y_0\), \(z_0\); d'où il suit encore que nous ne pouvons faire, au sujet de ce plus grand \NFolio{PO01}{219}commun diviseur, qu'un nombre fini d'hypothèses; il en sera de même pour le plus grand commun diviseur de \(X_0\) et \(Z_0\) ou de \(Y_0\) et \(Z_0\).

Nous ne pourrons donc faire qu'un nombre fini d'hypothèses sur les plus grands communs diviseurs de \(X_0\), \(Y_0\), \(Z_0\) (que j'appelle \(\delta\)), de \(\frac{Y_0}{\delta}\) et \(\frac{Z_0}{\delta}\), de \(\frac{X_0}{\delta}\) et \(\frac{Z_0}{\delta}\), de \(\frac{X_0}{\delta}\) et \(\frac{Y_0}{\delta}\) (que j'appelle \(\alpha\), \(\beta\), \(\gamma\)). Ces diviseurs \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sont des idéaux du corps algébrique considéré.

J'aurai encore
\[X_0=a\beta\gamma\delta,\quad Y_0=b\alpha\gamma\delta,\quad Z_0=c\alpha\beta\delta,\]
\(a\), \(b\), \(c\) étant des idéaux du corps. Les idéaux \(a\), \(b\), \(c\) sont premiers entre eux deux à deux; \(a\) premier avec \(\alpha\), \(b\) avec \(\beta\), \(c\) avec \(\gamma\), et l'on a
\[A_0^3=abc(\alpha\beta\gamma)^2\delta^3.\]

Il suit de cette égalité que, si l'on définit \(\mu_1\), \(\mu_2\), \(\mu_3\) comme plus haut, les expressions
\[\frac{\alpha\beta\gamma}{\mu_1\mu_2\mu_3},\quad \frac{a}{\mu_1},\quad \frac{b}{\mu_2},\quad \frac{c}{\mu_3}\]
seront des cubes parfaits; mais je ne veux pas dire par là que ce sont les cubes d'entiers algébriques existants, mais les cubes d'idéaux du corps.

Soient alors \(\lambda_1\), \(\lambda_2\), \(\lambda_3\) les idéaux types appartenant aux mêmes classes que
\[\sqrt[3]{\frac{a}{\mu_1}},\quad \sqrt[3]{\frac{b}{\mu_2}},\quad \sqrt[3]{\frac{c}{\mu_3}};\]
comme le nombre des classes est fini, on ne peut faire, au sujet des idéaux \(\lambda\), qu'un nombre fini d'hypothèses.

Nous pourrons alors poser
\[\sqrt[3]{\frac{a}{\mu_1}}=\lambda_1\xi_0,\quad \sqrt[3]{\frac{b}{\mu_2}}=\lambda_2\eta_0,\quad \sqrt[3]{\frac{c}{\mu_3}}=\lambda_3\zeta_0,\]
et \(\xi_0\), \(\eta_0\), \(\zeta_0\) seront des nombres \emph{rationnels} (qui ne seront peut-être pas entiers) du corps algébrique considéré.

\NFolio{PO01}{220}Il vient alors
\[X_0=h_1\xi_0^3,\quad Y_0=h_2\eta_0^3,\quad Z_0=h_3\zeta_3^0\Sic{126},\quad A_0=h\Sic{127}\xi_0\eta_0\zeta_0,\]
où
\[\begin{gathered} h_1=\lambda_1^3\mu_1\beta\gamma\delta,\quad h_2=\lambda_2^3\mu_2\alpha\gamma\delta,\quad h_3=\lambda_3^3\mu_3\alpha\beta\delta, \\ k=\delta\mu_1\mu_2\mu_3\sqrt[3]{\frac{\alpha\beta\gamma}{\mu_1\mu_2\mu_3}}\Sic{128}, \end{gathered}\]
où les \(h\) et \(k\) seront des entiers du corps sur lesquels on ne pourra faire qu'un nombre fini d'hypothèses, puisqu'on n'en peut faire qu'un nombre fini sur les idéaux \(\delta\), \(\alpha\), \(\beta\), \(\gamma\), \(\mu\), \(\lambda\).

Si le point \(x_0\), \(y_0\), \(z_0\) est sur la cubique \(C\), le point \(\xi_0\), \(\eta_0\), \(\zeta_0\) sera sur une cubique \(C'\) que j'appellerai encore \emph{dérivée de} \(C\).

Nos théorèmes subsistent évidemment.

Une cubique \(C\) n'a qu'un nombre fini de dérivées, puisqu'on ne peut faire qu'un nombre fini d'hypothèses sur les coefficients \(h\) et \(k\).

A tout point rationnel de \(C\) correspond sur l'une de ses dérivées un point rationnel, de sorte que si \(C\) a une infinité de points rationnels, il doit en être de même pour une au moins de ses dérivées.

Les fonctions elliptiques relatives à la dérivée se déduisent de celles de la cubique \(C\) par une transformation de troisième ordre.

On peut quelquefois tirer de là des résultats dans l'énoncé desquels n'interviennent que des entiers ordinaires. C'est ce qui arrive, par exemple, si l'un des trois points d'inflexion est rationnel ordinaire.

Si le point \(X=A=0\), que j'appelle \(M\), est rationnel ordinaire, par ce point \(M\) passeront quatre droites qui contiendront chacune deux autres points d'inflexion. Soient
\[A_1=0,\quad A_2=0,\quad A_3=0,\quad A_4=0\]
ces quatre droites. Si nous adjoignons au domaine de rationalité les coefficients de \(A_1\), nous définirons un certain corps algébrique \(K_1\).

Soient maintenant \(Y_1=0\), \(Z_1=0\) les deux tangentes d'inflexion aux points de rencontre de la cubique avec \(A_1=0\).

Adjoignons au domaine de rationalité les coordonnées des deux points d'inflexion correspondants; nous définirons un nouveau corps \NFolio{PO01}{221}algébrique \(K_1'\) qui contiendra \(K_1\), et nous pourrons supposer que l'équation de la cubique s'écrit
\[XY_1Z_1=A_1^3,\]
les coefficients de \(X\) étant des entiers ordinaires, ceux de \(Y_1\) et de \(Z_1\) des entiers du corps \(K_1'\), ceux de \(A_1\) des entiers du corps \(K_1\).

Si \(x_0\), \(y_0\), \(z_0\) est un point rationnel ordinaire de la cubique \(C\) et que \(x_0\), \(y_0\), \(z_0\) soient des entiers premiers entre eux; si \(X_0\), \(Y_1^0\), \(Z_1^0\), \(A_1^0\) sont les résultats de la substitution de \(x_0\), \(y_0\), \(z_0\); on aura d'après ce qui précède
\[X_0=h_1\xi_0^3,\quad Y_1^0=h_2\eta_0^3,\quad Z_1^0=h_3\zeta_0^3,\quad A_1^0=k\xi_0\eta_0\zeta_0;\]
les quantités qui figurent dans les seconds membres de ces équations sont des quantités rationnelles du corps \(K_1'\). Mais nous devons observer que, si l'on échange les deux points d'inflexion \(Y_1=0\), \(Z_1=0\), toute quantité rationnelle du corps \(K_1'\) se transformera en une autre quantité rationnelle du même corps que l'on appellera sa \emph{conjuguée;} toute fonction symétrique et rationnelle de deux quantités conjuguées sera une quantité rationnelle du corps \(K_1\).

Nous concluons que \(h_1\), \(\xi_0\) et \(k\) sont des quantités rationnelles du corps \(K_1\), tandis que \(h_2\) et \(h_3\), \(\eta_0\) et \(\zeta_0\) sont conjugués.

Cela posé, si l'on permute les quatre droites \(A_1\), \(A_2\), \(A_3\), \(A_4\), le corps \(K_1\) se changera dans l'un des trois corps conjugués \(K_2\), \(K_3\), \(K_4\).

Soient \(h_{1.2}\), \(h_{1.3}\), \(h_{1.4}\) les quantités qui se déduisent de \(h_1\) quand on remplace le corps \(K_1\) par l'un des corps conjugués \(K_2\), \(K_3\), \(K_4\). Ce seront des entiers algébriques de ces trois corps, de même que \(h_1\) était un entier algébrique du corps \(K_1\).

Soient de même \(\xi_{0.2}\), \(\xi_{0.3}\), \(\xi_{0.4}\) les quantités qui se déduisent de \(\xi_0\) par le même procédé. Ce seront des quantités rationnelles des trois corps \(K_2\), \(K_3\), \(K_4\), de même que \(\xi_0\) était une quantité rationnelle du corps \(K_1\).

Sur les entiers algébriques \(h_{1.2}\), \(h_{1.3}\), \(h_{1.4}\) on ne pourra faire qu'un nombre fini d'hypothèses.

\(X_0\) étant un entier ordinaire, on aura
\[X_0=h_1\xi_0^3,\quad X_0=h_{1.2}\xi_{0.2}^3,\quad X_0=h_{1.3}\xi_{0.3}^3,\quad X_0=h_{1.4}\xi_{0.4}^3,\] \NFolio{PO01}{222}les trois dernières égalités se déduisant de la première en passant du corps \(K_1\) à l'un des corps conjugués. Si donc on pose
\[h_1h_{1.2}h_{1.3}h_{1.4}=H,\quad \xi_0\xi_{0.2}\xi_{0.3}\xi_{0.4}=U,\]
il viendra
\[X_0^4=HU^3\]
ou
\[X_0=H\left(\frac{U}{X_0}\right)^3.\]
\(H\) est un entier ordinaire, puisque \(h_1\), \(h_{1.2}\), \(h_{1.3}\), \(h_{1.4}\) sont conjugués. De même, \(U\) est une fonction rationnelle\Sic{129} ordinaire.

Comme on ne peut faire sur l'entier \(H\) qu'un nombre fini d'hypothèses, nous devons conclure que \(X_0\) est égal à un cube parfait multiplié par un entier limité.

Cet énoncé suppose que les entiers \(x_0\), \(y_0\), \(z_0\) sont premiers entre eux. Si l'on s'affranchit de cette restriction, il faudra dire que \(X_0\) est égal à un cube parfait multiplié par le plus grand commun diviseur de \(x_0\), \(y_0\) et \(z_0\) et par un entier limité. On appréciera mieux la généralité de cet énoncé si l'on se rappelle qu'une cubique qui a un point rationnel est toujours équivalente à une cubique qui a un point d'inflexion rationnel.

Pour généraliser nos résultats, nous pouvons encore chercher à mettre l'équation de la cubique sous la forme
\[X_1X_2\ldots X_p=Y^n, \tag{1 \emph{ter}}\]
\(X_1\), \(X_2\), \(\ldots\), \(X_p\), \(Y\) étant des polynomes entiers à coefficients entiers. Je m'impose d'abord la condition que deux quelconques des courbes
\[X_i=0,\quad X_k=0\]
n'aient aucun point commun sur la cubique.

Soient alors
\[u_i^{(1)},\quad u_i^{(2)},\quad \ldots,\quad u_i^{(q)}\]
les arguments des points d'intersection de la cubique avec \(X_i=0\);
\[v_1,\quad v_2,\quad \ldots,\quad v_m,\] \NFolio{PO01}{223}les arguments des points d'intersection de la cubique avec \(Y=0\).

On aura, à des périodes près,
\[\sum u_i=0,\quad \sum v=0.\]
L'ensemble des points \(u\) devra reproduire \(n\) fois l'ensemble des points \(v\). Chacun des points \(v\) devra figurer \(n\) fois dans l'ensemble des points \(u\), et, comme l'ensemble des points \(u_i\) ne doit avoir aucun point commun avec l'ensemble des points \(u_k\), chaque point \(v\) devra figurer \(n\) fois dans un des ensembles \(u_i\). Il suit de là que les points \(u_i\) doivent être confondus \(n\) à \(n\), et l'ordre de multiplicité de l'un quelconque d'entre eux doit être un multiple de \(n\).

Considérons alors un ensemble d'arguments
\[w_i^{(1)},\quad w_i^{(2)},\quad \ldots,\quad w_i^{(s)} \quad \left(s=\frac{q}{n}\right),\]
qui seront les mêmes que les arguments \(u_i\) avec cette différence que leurs ordres de multiplicité seront \(n\) fois plus petits. Alors \(\sum w_i\) est la \(n^{\text{ième}}\) partie d'une période. D'ailleurs l'ensemble de tous les points \(w\) est identique à l'ensemble des points \(v\).

Le problème revient donc à chercher \(p\) groupes rationnels; la somme des arguments de chaque groupe étant la \(n^{\text{ième}}\) partie d'une période, la somme des arguments de tous les groupes étant une période. J'ajoute que le nombre des points de tous les groupes doit être divisible par 3 et qu'il en est de même du nombre des points de chaque groupe, à moins que \(n\) ne soit divisible par 3.

Réciproquement, si ces conditions sont remplies, on pourra mettre l'équation sous la forme (1 \emph{ter}). On pourra trouver en effet un polynome \(X_i\) qui ait un zéro d'ordre \(n\) en chacun des points \(w_i\) et un polynome \(Y\) qui ait un zéro simple en chacun des points \(v_i\). Considérons alors le rapport
\[\frac{Y^n}{X_1X_2\ldots X_p}.\]
Ce sera une fonction doublement périodique de l'argument elliptique d'un point de la cubique, et cette fonction ne deviendra jamais infinie; ce sera donc une constante que nous pourrons supposer égale à 1.

\NFolio{PO01}{224}Soit \(x_0\), \(y_0\), \(z_0\) un point rationnel de \(C\). Pour plus de simplicité, j'entendrai de nouveau le mot \emph{rationnel} dans le sens ordinaire; il serait d'ailleurs facile de généraliser pour un corps algébrique quelconque. Je pourrai donc supposer que \(x_0\), \(y_0\), \(z_0\) sont des entiers premiers entre eux, et j'appellerai \(X_i^0\) et \(Y_0\) le résultat de la substitution de ces entiers dans \(X_i\) et \(Y\). On aura alors
\[X_1^0X_2^0\ldots X_p^0=Y_0^n.\]
Le plus grand commun diviseur de \(X_1^0\) et \(X_2^0\) (qui sont des entiers) devra diviser \(Y_0\), et par hypothèse les trois courbes \(X_1=0\), \(X_2=0\), \(Y=0\) n'ont aucun point commun.

Il en résulte évidemment qu'en appelant \(\Delta\) le résultant de \(X_1\), \(X_2\), \(Y\), il existe neuf polynomes \(P\) à coefficients entiers, tels que l'on ait identiquement
\[\begin{aligned} P_1X_1+P_2X_2+P_3Y&=\Delta x^q, \\ P_1'X_1+P_2'X_2+P_3'Y&=\Delta y^q, \\ P_1''X_1+P_2''X_2+P_3''Y&=\Delta z^q, \end{aligned}\]
\(q\) étant un exposant entier convenable. D'où il suit que le plus grand commun diviseur de \(X_1^0\), \(X_2^0\), \(Y_0\) doit diviser à la fois \(\Delta x_0^q\), \(\Delta y_0^q\), \(\Delta z_0^q\) et par conséquent \(\Delta\).

On ne peut donc faire sur les diviseurs communs des \(X_i^0\) et de \(Y_0\) qu'un nombre fini d'hypothèses.

Par un raisonnement tout à fait pareil à celui qui précède, on en déduirait
\[\begin{array}{ll} X_1^0=h_1(\xi_1^0)^n, & X_2^0=h_2(\xi_2^0)^n, \\ \ldots, & \ldots, \\ X_p^0=h_p(\xi_p^0)^n, & Y_0=k\xi_1^0\xi_2^0\ldots\xi_p^0, \end{array}\]
les \(h\) et \(k\) étant des entiers sur lesquels on ne peut faire qu'un nombre fini d'hypothèses, et les \(\xi_i^0\) étant des entiers.

Nous sommes ainsi amenés à nous poser la question suivante:

Si l'on pose
\[X_i=h_i\xi_i^n,\quad Y=k\xi_1\xi_2\ldots\xi_p, \tag{2}\] \NFolio{PO01}{225}quel sera le lieu du point \(\xi_1\), \(\xi_2\), ,\(\ldots\), \(\xi_p\) dans l'espace à \(p\) dimensions quand le point \(x\), \(y\), \(z\) décrira la cubique \(C\)?

Les points rationnels de ce lieu correspondront aux points rationnels de \(C\), de sorte que ce lieu jouera un rôle analogue à celui de la cubique dérivée \(C'\).

Soient \(u\) l'argument elliptique sur \(C\), \(\omega\) et \(\omega'\) les périodes; soit \(\theta(u)\) une fonction \(\theta\) définie de telle sorte que
\[\begin{gathered} \theta(0)=0,\quad \theta(u+\omega)=\theta(u), \\ \theta(u+\omega')=e^{au+b}\theta(u),\quad a=\frac{2i\pi}{\omega}. \end{gathered}\]
Soient \(\lambda_i\) le degré de \(X_i\) et
\[\Theta_i(u)=\theta(u-w_i^{(1)})\theta(u-w_i^{(2)})\ldots\theta(u-w_i^{(s)}) \quad \left(s=\frac{3\lambda_i}{n}\right).\]
Soient \(\alpha_1\), \(\alpha_2\), \(\alpha_3\) les arguments des points d'intersection de la cubique avec \(x=0\). Soit
\[\eta=\theta(u-\alpha_1)\theta(u-\alpha_2)\theta(u-\alpha_3).\]
Les expressions
\[\frac{X_i}{\Theta_i^n}\left(\frac{x}{\eta}\right)^{-\lambda_i},\quad \frac{Y}{\Theta_1\Theta_2\ldots\Theta_p}\left(\frac{x}{\eta}\right)^{-q}\]
\(\Big(\)où \(q=\frac{\sum\lambda_i}{n}\) est le degré de \(\lambda\Sic{130}\Big)\) sont des fonctions doublement périodiques de seconde espèce (se reproduisant à un facteur constant près par l'addition d'une période) qui ne deviennent jamais infinies. Elles se réduisent donc à des exponentielles, de sorte que l'équation de la cubique pourra s'écrire
\[X_i=\mu_i\Theta_i^n\left(\frac{x}{\eta}\right)^{\lambda_i}e^{n\rho_iu},\quad Y=\mu_{p+1}\Theta_1\Theta_2\ldots\Theta_p\left(\frac{x}{\eta}\right)^qe^{\rho u},\]
les \(\mu\) et les \(\rho\) étant des constantes, ou bien encore
\[\xi_i=\nu_i\Theta_i\left(\frac{x}{\eta}\right)^{\frac{\lambda_i}{n}}e^{\rho_iu},\]
les \(\nu\) étant des constantes.

\NFolio{PO01}{226}Si les \(\lambda_i\) sont tous égaux, c'est là l'équation en coordonnées homogènes d'une courbe de genre 1 dans l'espace à \(p-1\) dimensions. Quel est le degré de cette courbe et quelles sont les périodes correspondantes?

On a
\[\begin{gathered} \Theta_i(u+\omega)=\Theta_i(u);\quad \Theta_i(u+\omega')=e^{a'u+b'-a\sum w_i}\Theta_i(u), \\ \Theta_i(u+h\omega')=e^{a''u+b''-ah\sum w_i}\Theta_i(u), \\ a'=\frac{3\lambda_i}{n}a,\quad b'=\frac{3\lambda_i}{n}b;\quad a''=ha',\quad b''=hb'+a'\omega'\frac{h(h-1)}{2}. \end{gathered}\]

Quand \(u\) augmente de \(\omega\), les quantités \(X_i\), \(\eta\), \(\Theta_i\) et \(x\) ne changent pas. Donc \(e^{n\rho_iu}\) ne change pas. Quand \(u\) augmente de \(\omega'\), les quantités \(X_i\), \(x\) ne changent pas; \(\Theta_i\) et \(\eta\) sont multipliés par
\[e^{a'u+b'-a\sum w_i},\quad e^{3au+3b}.\]

Donc \(e^{n\rho_iu}\) est multiplié par
\[e^{na\sum w_i}.\]

Donc \(n\rho_i\omega\) est un multiple de \(2i\pi\), \(n\rho_i\omega'\) est égal à \(na\sum w_i\) à un multiple près de \(2i\pi\). Nous avons dit que \(\sum w_i\) est le \(n^{\text{ième}}\) d'une période. On a donc
\[n\sum w_i=\beta_i\omega+\beta_i'\omega',\]
\(\beta_i\) et \(\beta_i'\) étant des entiers. Il vient alors
\[\rho_i=\frac{2i\pi\beta_i'}{n}\Sic{131}.\]

On a d'ailleurs
\[\rho=\sum\rho_i.\]

Quand \(u\) augmente de \(\omega\) ou de \(\omega'\), le logarithme de \(\Theta_ie^{\rho_iu}\) augmente de
\[\frac{2i\pi\beta_i'}{n}+a'\Sic{132}u+b'-a\sum w_i+\frac{2i\pi\beta_i'\omega'}{n\omega'}\Sic{133}=a'u+b'-\frac{2i\pi\beta_i}{n}.\]

Il suit de là que les rapports des \(\xi_i\) sont des fonctions doublement \NFolio{PO01}{227}périodiques de \(u\), dont les périodes dépendent des entiers \(\beta_i\) et \(\beta_i'\), ou plutôt des restes de ces entiers à \(n\). Ces fonctions admettront la période
\[\gamma\omega+\gamma'\omega',\]
pourvu que tous les \(\gamma\beta_i+\gamma'\beta_i'\Sic{134}\) donnent le même reste à \(n\).

Il est aisé ainsi de déterminer ces périodes et l'on en déduit aisément le degré de notre courbe de genre 1, que nous pourrons appeler encore une \emph{courbe dérivée de} \(C\).

On voit que le nombre des courbes dérivées est encore fini, qu'à tout point rationnel de \(C\) correspond un point rationnel de l'une des dérivées et que les fonctions elliptiques relatives à une dérivée se déduisent de celles relatives à \(C\) par une transformation.

Toute courbe dérivée admettant un point rationnel étant équivalente à une cubique, comme on l'a vu au paragraphe IV, si la cubique \(C\) admet une infinité de points rationnels, on aura ainsi le moyen de définir un certain nombre d'autres cubiques (dont les fonctions elliptiques se déduisent de celles de \(C\) par une transformation) et sur l'une au moins desquelles il y aura une infinité de points rationnels.

Ne supposons plus que tous les \(\lambda_i\) soient égaux.

Nous pourrons trouver \(p^2\) entiers \(\beta_{ik}\) et \(\gamma_i\), dont le déterminant soit égal à 1 et tels que
\[\sum\beta_{ik}\lambda_i=0,\quad \sum\gamma_i\lambda_i=\delta,\]
\(\delta\) étant le plus grand commun diviseur des \(\lambda_i\).

Alors les produits
\[Z_k=\prod\xi_i^{\beta_{ik}}=\prod(\nu_i\Theta_ie^{\rho_iu})^{\beta_{ik}}\]
seront des fonctions doublement périodiques de \(u\) dont les périodes se détermineraient comme nous venons de le faire. Alors les \(p-1\) quantités \(Z_k\) seront les coordonnées non homogènes d'un point décrivant une courbe de genre 1 dans l'espace à \(p-1\) dimensions. Cette courbe pourra s'appeler encore une \emph{courbe dérivée de} \(C\), et ces courbes dérivées de \(C\) jouiront encore des mêmes propriétés que dans les cas examinés jusqu'ici.

\NFolio{PO01}{228}On peut poser, par exemple,
\[Z_k'=\xi_k(\prod\xi_i^{\gamma_i})^{-\frac{\lambda_k}{\mu}}\Sic{135},\]
et \(Z_k'\) sera encore doublement périodique. (Inutile d'ajouter que ces résultats deviennent illusoires pour \(p=2\).)

Il n'y aurait rien à changer à ce qui précède si, au lieu de l'équation (1 \emph{ter}), on partait d'une équation analogue
\[X_1^{q_1}X_2^{q_2}\ldots X_p^{q_n}\Sic{136}=Y^n, \tag{1 \emph{d}}\]
où les \(q\) seraient des entiers quelconques. Ici encore on ne peut faire qu'un nombre fini d'hypothèses sur les diviseurs communs de \(X_1^0\) et \(X_2^0\) quand \(x_0\), \(y_0\), \(z_0\) sont premiers entre eux. Il en résulte que \(X_k^0\) (si \(q_k\) est premier avec \(n\)) sera une puissance \(n^{\text{ième}}\) parfaite à un facteur constant près sur lequel on ne peut faire qu'un nombre fini d'hypothèses.

Voyons maintenant dans quels cas on pourra avoir une équation de la forme (1 \emph{ter}).

Supposons que \(\frac{3\lambda_i}{n}\) soit un multiple de 3 plus \(\varepsilon_i\) (\(\varepsilon_i=0, 1, 2\)). Alors le groupe des points \(w_i\) étant rationnel, on devra avoir, d'après ce que nous avons vu à la fin du paragraphe VI,
\[\sum w_i=\varepsilon_i\alpha+3n_i\alpha+\sum p_s(\alpha-\alpha_s). \tag{3}\]

Cette expression devra être la \(n^{\text{ième}}\) partie d'une période, c'est-à-dire que l'argument d'un des points rationnels (à savoir le point \(\sum w_i\), si \(\varepsilon_i=1\), et le point \(2\sum w_i\), si \(\varepsilon_i=2\)) ou la différence des arguments de deux points rationnels (à savoir \(\sum w_i\), si \(\varepsilon_i=0\)), devra être la \(n^{\text{ième}}\) partie d'une période. Cette condition est d'ailleurs évidemment suffisante.

En effet, si par exemple
\[\alpha=\frac{\omega}{n},\]
nous pourrons trouver trois groupes rationnels \(\sum w_1\), \(\sum w_2\), \(\sum w_3\), tels \NFolio{PO01}{229}que
\[\sum w_1=q_1\alpha,\quad \sum w_2=q_2\alpha,\quad \sum w_3=q_3\alpha,\]
tels que \(q_1+q_2+q_3\equiv 0 \ModB{\mon{n}}\) et que \(\frac{3\lambda_i}{n}\equiv q_i \ModB{\mon{3}}\).

Si \(n\) n'est pas divisible par 3, \(q_i\) devra être divisible par 3; nous pourrons alors supposer \(\lambda_1=\lambda_2=\lambda_3\). Si \(n\) est divisible par 3, nous pourrons encore prendre
\[q_1\equiv q_2\equiv q_3 \quad \ModB{\mon{3}},\]
puisqu'on aura
\[q_1+q_2+q_3=0\Sic{137} \quad \ModB{\mon{3}}.\]

Si nous avions
\[3\alpha=\frac{\omega}{n},\]
nous prendrions encore
\[\begin{gathered} \sum w_1=q_1\alpha,\quad \sum w_2=q_2\alpha,\quad \sum w_3=q_3\alpha: \\ q_1+q_2+q_3\equiv 0 \quad \ModB{\mon{3n}},\quad q_1\equiv q_2\equiv q_3\equiv 0 \quad \ModB{\mon{3}}. \\ \lambda_1=\lambda_2=\lambda_2\Sic{138},\quad \frac{3\lambda_i}{n}\equiv 0 \quad \ModB{\mon{3}}. \end{gathered}\]

Je distinguerai deux cas:

1° Ou bien la différence des arguments de deux points rationnels est le \(n^{\text{ième}}\) d'une période. Dans ce cas, \emph{la considération des courbes dérivées nous apprend réellement quelque chose de nouveau.}

Si cette condition est remplie par une cubique, elle le sera par toutes les cubiques équivalentes; mais, en général, elle ne le sera pas par \(C\), ni, par conséquent, par aucune des cubiques équivalentes, \emph{à moins qu'on n'étende par voie d'adjonction le domaine de rationalité.}

2° Ou bien la différence des arguments de deux points rationnels ne sera jamais le \(n^{\text{ième}}\) d'une période (à moins d'être d'une\Sic{139} période).

S'il en est ainsi, il faudra, d'après ce que nous venons de voir, que l'argument d'un des points rationnels soit le \(n^{\text{ième}}\) d'une période, soit
\[\alpha=\frac{\omega}{n}.\]

\NFolio{PO01}{230}Alors
\[3\alpha=\frac{3\omega}{n}\]
sera la différence des arguments de deux points rationnels et en même temps le \(n^{\text{ième}}\) d'une période; il faudrait donc que ce fût une période, ce qui ne peut arriver que de deux manières: si \(\omega=0\), si \(n\) est divisible par 3.

Le second cas se ramène aisément au premier, car si \(n\) est divisible par 3 et que \(\frac{3\omega}{n}\) soit une période, \(\alpha\) sera le tiers d'une période. Mais comme les arguments ne sont définis qu'à \(\frac{1}{3}\) de période près, nous pouvons supposer \(\alpha=0\), d'où \(\omega=0\).

Si \(\alpha\) est nul, on aura
\[\sum w_i=-\sum p_s\alpha_s,\]
et le second membre ne pourra être la \(n^{\text{ième}}\) partie d'une période que si tous les \(p_s\) sont nuls; car l'expression \(\sum p_s\alpha_s\) étant la différence des arguments de deux points rationnels ne peut être la \(n^{\text{ième}}\) partie d'une période.

On a donc
\[\sum w_i=0.\]

Dans ce cas que nous apprend l'analyse précédente? Que \(\frac{X_1^{\lambda_2}}{X_2^{\lambda_1}}\) est la \(n^{\text{ième}}\) puissance d'un nombre rationnel. Soit alors
\[\frac{3\lambda_1\lambda_2}{n}\equiv-\varepsilon \quad \ModB{\mon{3}}.\]

Nous pourrons alors trouver deux courbes rationnelles \(Z_1=0\) et \(Z_2=0\), de degré \(\frac{\lambda_1\lambda_2}{n}+\frac{\varepsilon}{3}\), passant toutes deux \(\varepsilon\) fois par le point rationnel, dont l'argument \(\alpha=0\); la première \(Z_1=0\) passant \(\lambda_2\) fois par chacun des \(\frac{3\lambda_1}{n}\) points \(w_1\); la seconde \(Z_2=0\) passant \(\lambda_1\) fois par chacun des \(\frac{3\lambda_2}{n}\) points \(w_2\).

\NFolio{PO01}{231}On aura alors
\[\frac{X_1^{\lambda_2}}{X_2^{\lambda_1}}=\left(\frac{Z_1}{Z_2}\right)^n,\]
ce qui suffit déjà pour prouver que le premier membre est une puissance \(n^{\text{ième}}\) parfaite.

Le résultat en question est donc illusoire, puisqu'on aurait pu l'obtenir par voie purement algébrique, sans faire intervenir le raisonnement arithmétique fondé sur l'impossibilité de décomposer un entier de plusieurs manières en facteurs premiers.

La considération des cubiques dérivées serait donc sans intérêt dans ce cas.

Nous voyons toutefois que \(X_1\) doit être une puissance \(n^{\text{ième}}\) parfaite, multipliée par un entier sur lequel on ne peut faire qu'un nombre fini d'hypothèses, \emph{si l'on connaît le plus grand commun diviseur de \(x_0\), \(y_0\), \(z_0\).} Cette restriction diminue un peu la portée du résultat, qui est d'ailleurs indépendant de la considération des cubiques dérivées.

Le cas où la considération des cubiques dérivées peut être utile est donc celui où les fonctions elliptiques relatives à ces cubiques dérivées se déduisent de celles qui correspondent à \(C\) par une transformation \emph{qui n'est pas du premier ordre.}

\Head{\HeadMark{3-h1497}{IX. — Courbes de genre supérieur}IX. --- Courbes de genre supérieur.}
Je ne dirai que quelques mots des courbes de genre supérieur. Il n'est plus vrai que de la connaissance d'un point rationnel on puisse déduire celle d'une infinité d'autres points rationnels. Mais de la connaissance d'un \emph{groupe} rationnel (et par conséquent de celle d'un point rationnel) on peut déduire celle d'une infinité d'autres groupes rationnels.

Soit en effet \(C\) une courbe rationnelle de genre \(p\) et de degré \(m\), et soit un groupe rationnel de \(p\) points sur cette courbe. Le nombre des points doubles sera
\[d=\frac{(m-1)(m-2)}{2}-p.\]

\NFolio{PO01}{232}Si nous coupons par une courbe adjointe \(C'\) de degré \(q\geqq m-2\), le nombre des points d'intersection différents des points doubles sera
\[mq-2d\]
et sur ce nombre, \(mq-2d-p\) pourront être choisis arbitrairement.

Soient \(u_1\), \(u_2\), \(\ldots\), \(u_p\) les \(p\) intégrales abéliennes de première espèce. Un groupe de \(p\) points sera défini quand on se donnera les \(p\) sommes
\[\sum u_1=\alpha_1,\quad \sum u_2=\alpha_2,\quad \ldots,\quad \sum u_p=\alpha_p\]
pour ses \(p\) points, sommes que j'appellerai ses \emph{arguments.} J'appellerai alors le groupe ainsi défini le \emph{groupe} \((\alpha_1,\penalty300  \alpha_2,\penalty300  \ldots,\penalty300  \alpha_p)\) ou simplement le \emph{groupe \(\alpha\).} On pourra choisir les constantes d'intégration de telle façon que la somme des arguments soit nulle pour les points d'intersection d'une courbe adjointe quelconque, les points doubles étant laissés de côté.

Si les groupes de \(p\) points \(\alpha\), \(\beta\) et \(\gamma\) sont rationnels, je dis qu'il en est de même du groupe \(\beta+\gamma-\alpha\). En effet, par les groupes \(\beta\) et \(\gamma\) je puis faire passer une courbe adjointe rationnelle de degré \(q>\frac{2d+3p}{m}\); elle coupera \(C\) en \(mq-2d-2p\) autres points formant un groupe rationnel \(G\) dont la somme des arguments sera \(-(\beta+\gamma)\). Par \(G\) et par le groupe \(\alpha\) je puis faire passer une courbe rationnelle adjointe de degré \(q\) qui coupe \(C\) en \(p\) autres points formant un groupe rationnel d'arguments \(\beta+\gamma-\alpha\).

Supposons maintenant que le groupe de \(p\) points \(\alpha\) soit rationnel. Je mène d'abord une courbe adjointe rationnelle quelconque de degré \(q\geqq m-2\); elle coupera \(C\) suivant un groupe rationnel \(G\) de \(mq-2d\) points; la somme des arguments sera zéro.

Soit \(\delta\) le plus grand commun diviseur de \(m\) et de \(2d\); nous pourrons trouver deux nombres entiers positifs \(q'\geqq m-2\) et \(\beta\) tels que
\[m(q'-q)-\beta(mq-2d)=\delta h,\]
\(h\) étant un entier positif quelconque. Je veux maintenant que
\[\delta h=(K+1)p.\]

\NFolio{PO01}{233}Soit alors \(\delta'\) le plus grand commun diviseur de \(m\), \(2d\) et \(p\); soit \(p=\xi\delta'\), \(\delta=\varepsilon\delta'\); il nous suffira de prendre \(h=\xi\), \(K+1=\varepsilon\).

Cela posé, je fais passer une courbe adjointe rationnelle de degré \(q'\), \(\beta+1\) fois par le groupe \(G\) et \(K\) fois par le groupe \(\alpha\); cette courbe est ainsi entièrement déterminée, et elle coupe encore \(C\) en \(p\) autres points, car on a
\[mq'=(K+1)p+(\beta+1)(mq-2d)+2d.\]

Ces \(p\) autres points formeront un groupe rationnel et la somme des arguments sera \(-K\alpha\) ou \(\alpha-\varepsilon\alpha\).

Il résulte de tout cela que les groupes rationnels de \(p\) points situés sur \(C\) sont donnés par une formule
\[\alpha+\varepsilon n\alpha+\sum p_s(\alpha-\alpha_s)\]
tout à fait de même forme que les formules analogues relatives aux cubiques.

Le nombre \(\varepsilon\) (qui pour les cubiques est égal à 3) est le plus grand commun diviseur de \(m\) et \(2d\) divisé par le plus grand commun diviseur de \(m\), \(2d\) et \(p\).

On conçoit la possibilité de construire de cette manière une théorie analogue à celle des cubiques.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{4}{No. 4}{4. L’uniformisation (1907)}
\Source{\emph{Acta Math.} 31 (1907), pp.~1--63}
\PaperTitle{\NFolio{PO07a}{1}SUR L'UNIFORMISATION DES FONCTIONS ANALYTIQUES}
\Center{PAR}
\Center{H. POINCARÉ}
\Center{à PARIS.}
\Head{\SecKey{4-s1}\HeadMark{4-h1514}{§ 1. Introduction}§ 1. Introduction.}
Dans un mémoire intitulé «Sur un théorème de la théorie générale des fonctions» (Bulletin de la Société Mathématique de France, tome 11, 1883), j'ai démontré que plusieurs fonctions analytiques d'une même variable indépendante peuvent toujours être égalées à des fonctions \emph{uniformes} d'une même variable.

La question a été reprise par M. \Name{Osgood}, puis par M. \Name{Johansson}: Ueber die Uniformisirung \Name{Riemann}'scher Flächen mit endlicher Anzahl Windungspunkte (Acta Societatis Scientiarum Fennicæ, tome 33, N° 7) et enfin dans un intéressant travail de M. \Name{Brodén}, Bemerkungen über die Uniformisirung analytischer Funktionen (Lund, Berlingsche Buchdruckerei 1905) que nous aurons l'occasion de citer plus loin.

Mon premier mémoire laissait subsister plusieurs questions non résolues. 1° Pour tout point de la surface de \Name{Riemann}, pour lequel les fonctions données existent, les fonctions uniformisantes se comportent régulièrement. Il y a exception pour trois de ces points qui constituent ce que M. \Name{Hilbert} appelle des Ausnahmsstellen. Cette difficulté a été signalée de nouveau par M. \Name{Hilbert} dans sa communication au Congrès des Mathematiciens\Sic{140} de Paris en 1900.

Elle tient à ce qu'on introduit une fonction auxiliaire, inverse d'une fonction fuchsienne et que pour ces trois points, cette fonction auxiliaire n'existe pas. Il est possible de l'écarter, et cela de deux manières; d'abord en remplaçant la fonction auxiliaire par une autre, également inverse d'une fonction fuchsienne et qui ne présente pas le même inconvenient\Sic{141}; c'est ce que je fais plus loin au \Go{or-4-s4}{§ 4}; l'autre manière consiste à se passer complètement de fonction auxiliaire, c'est ce que je fais aux \Go{or-4-s13}{§ 13} et \Go{or-4-s14}{14}.

2°. Mes procédés permettaient bien de démontrer que l'on pouvait faire la représentation conforme de ma surface de \Name{Riemann} sur une aire intérieure à un cercle; mais on ne voyait pas que ce fût possible sur un cercle; M. \Name{Osgood} a écarté cette difficulté; nous aurons néanmoins à y revenir au \Go{or-4-s8}{§ 8}.

\NFolio{PO07a}{2}3°. On n'était pas certain que cette façon d'uniformiser les fonctions fût la plus simple de toutes; on était même certain du contraire par l'exemple des fonctions fuchsiennes. L'introduction de la fonction auxiliaire, arbitraire dans une large mesure, donnait à la solution un caractère artificiel dont il convenait de se débarrasser, et pour cela il fallait démontrer que toute surface de \Name{Riemann}, simplement connexe, est représentable soit sur un cercle, soit sur une sphère pointée (ou ce qui revient au même sur le plan tout entier).

Le problème n'est autre chose que le problème de Dirichlet appliqué à une surface de \Name{Riemann} à une infinité de feuillets. Malheureusement les procédés ordinaires ne sont pas toujours applicables pour deux raisons: 1° parce que le domaine auquel on veut l'appliquer n'est pas une aire plane à un seul feuillet, mais est formé de plusieurs feuillets superposés; 2° parce que les frontières de ce domaine ne sont pas nettement délimitées et que souvent même on ne peut pas les atteindre, mais s'en approcher pour ainsi dire par une suite indéfinie d'approximations. De là la nécessité de faire grande attention aux détails de la démonstration, ce qui entraîne une assez grande prolixité.

Dans le \Go{or-4-s2}{§ 2}, je précise la notion de la surface de \Name{Riemann} qu'il va s'agir «d'uniformiser». Je la considère comme un domaine formé d'une suite d'éléments, imbriqués les uns dans les autres et correspondant aux divers éléments d'une fonction analytique au sens \Name{Weierstrassien} du mot. Je montre comment on peut généraliser cette notion et la rendre plus souple, principalement par l'introduction des \emph{éléments algébriques} qui permettent de traiter les points de ramification algébrique de la surface de \Name{Riemann} comme faisant partie de cette surface. J'étudie les relations mutuelles des diverses surfaces de \Name{Riemann} correspondant aux divers systèmes de fonctions analytiques.

Dans le \Go{or-4-s3}{§ 3}, je forme la fonction de \Name{Green} relative à ma surface de \Name{Riemann}; et je la représente par une serie\Sic{142} qui converge quand cette fonction existe. Je modifie la démonstration donnée dans mon mémoire primitif en la rattachant à la \emph{méthode du balayage} et je la simplifie par l'application du théorème de \Name{Harnack}.

Dans la\Sic{143} \Go{or-4-s4}{§ 4}, j'introduis la fonction auxiliaire majorante nécessaire pour assurer la convergence de la serie\Sic{144}; je montre que cette fonction peut être choisie de façon à éviter les \emph{Ausnahmsstellen}.

Dans le \Go{or-4-s5}{§ 5}, je déduis de la fonction de \Name{Green}, la fonction analytique \(z\) qui doit assurer la représentation conforme de la surface de \Name{Riemann} sur un cercle.

Dans le \Go{or-4-s6}{§ 6}, je généralise la méthode du balayage de façon à y faire rentrer celle que j'avais employée dans mon mémoire primitif.

Dans le \Go{or-4-s7}{§ 7}, je compare les diverses fonctions \(z\) qu'on peut déduire d'une \NFolio{PO07a}{3}même surface de \Name{Riemann}, et je montre qu'elles sont liées par des relations linéaires; je montre ensuite que chacune d'elles ne peut prendre plus d'une fois la même valeur.

Il s'agit ensuite de montrer que la surface de \Name{Riemann} peut être représentée sur un cercle; c'est ce qu'a fait \Name{Osgood}, je reproduis sa démonstration dans le \Go{or-4-s8}{§ 8}, mais en la préséntant\Sic{145} de manière à faire voir que c'est bien par la fonction \(z\) que se fait la réprésentation\Sic{146}. Je donne ensuite du même théorème une seconde démonstration.

Dans les \Go{or-4-s9}{§ 9}, \Go{or-4-s10}{10} et \Go{or-4-s11}{11}, j'étudie les propriétés des fonctions uniformisantes; je montre leur analogie avec les fonctions fuchsiennes, leurs relations avec un groupe analogue aux groupes fuchsiens et la possibilité de les représenter par des séries analogues aux séries thétafuchsiennes.

A la fin du mémoire, je cherche à me passer de la fonction auxiliaire majorante du \Go{or-4-s4}{§ 4}. Je considère un domaine \(D\) (ou surface de \Name{Riemann}) simplement connexe, mais d'ailleurs quelconque. J'en enlève une aire simplement connexe, et il me reste un domaine \(D_1\) doublement connexe. Au \Go{or-4-s12}{§ 12} je forme la fonction de \Name{Green} relative à ce domaine et je montre qu'elle existe toujours. Je suis amené ensuite à distinguer deux cas.

Le premier cas est examiné aux \Go{or-4-s13}{§ 13} et \Go{or-4-s14}{14}; je montre que dans ce cas le domaine \(D_1\) est représentable sur une couronne circulaire et le domaine \(D\) sur un cercle.

Dans le second cas que j'étudie au \Go{or-4-s15}{§ 15}, le domaine \(D_1\) est représentable sur un cercle, et le domaine \(D\) sur une sphère.

Les critères qui permettent de discerner entre les deux cas peuvent se présenter sous des formes très différentes; on comparera celles que j'ai données au \Go{or-4-s11}{§ 11}, à la fin du \Go{or-4-s12}{§ 12}, au \Go{or-4-s13}{§ 13}, au \Go{or-4-s15}{§ 15}; et on les rapprochera des critère\Sic{147} proposés par M. \Name{Brodén}.

Le théorème final (\Go{or-4-s14}{§ 14} et \Go{or-4-s15}{15}) permettrait de démontrer l'existence des fonctions fuchsiennes d'un type donné, sans avoir recours ni à la méthode dite de continuité, ni à l'équation \(\Delta u=e^{u}\).

\Head{\SecKey{4-s2}\HeadMark{4-h1535}{§ 2. Définition des domaines D}§ 2. Définition des domaines \(D\).}
Représentons-nous une fonction analytique comme le faisait \Name{Weierstrass}. Un \emph{élément de fonction}, c'est une série de puissances \(R\) convergente à l'intérieur d'un cercle \(C\). Deux éléments sont \emph{contigus} quand leurs cercles de convergence \(C\) et \(C'\) ont une partie commune, et quand en tout point de cette partie commune, les deux séries \(R\) et \(R'\) correspondant à ces deux éléments ont même somme. \NFolio{PO07a}{4}Une \emph{fonction analytique} sera alors constituée par un ensemble \emph{dénombrable} d'éléments de fonction, tels que l'on peut passer de l'un quelconque de ces éléments \(E\) à un autre quelconque \(E'\) par une \emph{chaîne} formée par un nombre fini d'éléments, le premier élément de la chaîne étant \(E\) et le dernier \(E'\), et chaque élément de la chaîne étant contigu au suivant et au précédent. Pourquoi cet ensemble doit-il être \emph{dénombrable}, c'est ce que j'ai expliqué au tome 2 des Rendiconti del Circolo Matematico di Palermo.

Cela posé, voyons ce que nous devons entendre par le domaine \(\mathbf{D}\) d'une fonction analytique \(\mathbf{F}\) quelconque. C'est l'ensemble des cercles de convergence \(\mathbf{C}\) relatifs aux différents éléments de \(\mathbf{F}\), mais avec la convention suivante: \emph{pour que deux points du domaine soient regardés comme identiques, il ne suffit pas qu'ils aient mêmes coordonnées.} Soient \(E\) et \(E'\) deux éléments de la fonction, \(C\) et \(C'\) les cercles de convergence correspondants; \(R\) et \(R'\) les deux séries correspondantes, soient \(M\) et \(M'\) deux points considérés comme appartenant le \(1^{\text{er}}\) à \(C\), le \(2^{\text{d}}\)\Sic{148} \(C'\), et ayant d'ailleurs mêmes coordonnées; les deux points coïncident donc au point de vue géométrique, mais il ne s'ensuit pas qu'ils soient identiques à notre nouveau point de vue; de l'un de ces deux points comme centre, je décris un cercle \(K\) assez petit pour être contenu tout entier tant dans \(C\) que dans \(C'\); si les deux séries \(R\) et \(R'\) ont même somme à l'intérieur de \(K\) les deux points \(M\) et \(M'\) seront regardés comme identiques, sinon non. Ainsi notre domaine sera un plan à plusieurs feuillets et en général à une infinité de feuillets; ce sera une \emph{surface de Riemann} analogue à la surface \(\mathbf{S}\) envisagée dans le mémoire cité.

On pourra faire une convention différente; on pourra convenir que l'égalité des séries \(R\) et \(R'\) reste une condition \emph{nécessaire} pour que les deux points \(M\) et \(M'\) soient identiques, mais que cette condition ne soit plus suffisante. Nous pourrons même convenir de regarder deux éléments de la fonction \(F\) comme non identiques, bien que les cercles \(C\) et \(C'\) correspondants soient les mêmes de même que les deux séries \(R\) et \(R'\). Si par exemple on a \(F=\sqrt{z}\), et qu'on parte d'un élément quelconque de cette fonction, l'élément sur lequel on retombera après avoir tourné deux fois autour du point \(z=0\) sera généralement regardé comme identique à l'élément initial. Mais nous pourrons également convenir de le regarder comme différent.

On définira ainsi un autre domaine \(D'\), nous pourrons appeler \(D\) le \emph{domaine principal} de la fonction \(F\); les divers domaines \(D'\) seront les \emph{domaines secondaires} de cette même fonction. Alors à chaque point d'un domaine secondaire \(D'\) correspondra un point et un seul du domaine principal \(D\), mais à un point de \(D\) pourront correspondre plusieurs points de \(D'\) et en effet pour que deux points de \(D'\) soient identiques il faut, mais il ne suffit pas que les deux points correspondants de \(D\) soient identiques.

\NFolio{PO07a}{5}Pour définir un domaine secondaire \(D'\), nous devons, d'après ce qui précéde\Sic{149}, énoncer les conditions nécessaires et suffisantes pour que deux de ses points \(M\) et \(M'\) doivent être regardés comme identiques. Le choix de ces conditions reste arbitraire dans une très large mesure, il est cependant soumis aux restrictions suivantes. Soient deux points \(M\) et \(M'\), ayant mêmes coordonnées et appartenant respectivement à deux éléments de fonctions; soient \(C\) et \(C'\) les deux cercles, \(R\) et \(R'\) les deux séries correspondant à ces deux éléments. Il s'agit de savoir à quelles conditions les deux points \(M\) et \(M'\) seront identiques.

1°. La condition que \(R=R'\) dans le voisinage des points \(M\) et \(M'\) n'est plus suffisante, mais reste nécessaire.

2°. Si les points \(M\) et \(M'\) ont mêmes coordonnées il y aura une infinité de couples de points \(N\) et \(N'\) appartenant respectivement à \(C\) et à \(C'\) et qui auront mêmes coordonnées. Si \(M\) et \(M'\) sont identiques, il devra en être de même pour tous les couples de points tels que \(N\) et \(N'\).

3°. Deux points identiques à un même troisième sont identiques entre eux.

4°. Si nous considérons deux éléments \emph{quelconques} de la fonction \(F\), et que les cercles correspondants soient \(C\) et \(C'\); il faudra que l'on puisse passer de l'un à\Sic{150} autre par une \emph{chaîne} d'un nombre fini d'éléments, dont les cercles soient respectivement \(C\), \(C_1\), \(C_2\), \(\ldots\), \(C_n\), \(C'\); et de telle façon que si l'on considère deux cercles consécutifs de cette chaîne, il y ait un point intérieur à l'un qui soit identique à un point interieur\Sic{151} à l'autre.

On voit aussi la possibilité de définir un domaine, indépendamment de toute fonction \(F\). Il suffit de se représenter un ensemble dénombrable de cercles \(C_1\), \(C_2\), \(\ldots\) en convenant que deux points appartenant à deux de ces cercles peuvent ne pas être identiques bien qu'ayant mêmes coordonnées, ou même que deux de ces cercles peuvent coïncider sans être regardés comme identiques. Il faut alors pour achever de définir le domaine, énoncer les conditions nécessaires et suffisantes pour que deux points \(M\) et \(M'\) soient identiques; ces conditions devront rester soumises aux restrictions énoncées plus haut; la \(1^{\text{re}}\) ici n'a plus de sens, mais les 3 autres doivent subsister.

Les cercles \(C_1\), \(C_2\), \(\ldots\), sont les éléments du domaine, et deux de ces éléments sont dits \emph{contigus} quand les deux cercles ont une partie commune et que dans cette partie commune, les points correspondants sont identiques. Si alors \(D\) est le domaine principal ou un domaine secondaire d'une fonction \(F\), et si deux éléments de \(D\) sont contigus, il en est de même des deux éléments correspondants de \(F\); mais la réciproque, vraie pour le domaine principal, n'est pas vraie pour un domaine secondaire.

Observons maintenant qu'étant donnée une fonction analytique, on peut \NFolio{PO07a}{6}construire pour cette fonction plusieurs domaines principaux. Il y a en effet une infinité de manières de décomposer cette fonction en un ensemble dénombrable d'éléments de fonctions. Soit par exemple la fonction \(\sqrt{z}\), nous pouvons prendre une infinité d'éléments, dont les cercles de convergence iront tous passer par l'origine; mais les centres de ces cercles, qui doivent former un ensemble dénombrable pourront être choisis arbitrairement dans une certaine mesure. Il suffit de s'arranger de façon que tout point du plan soit intérieur au moins à l'un de ces cercles.

Comme nous pouvons choisir d'une infinité de manières ces cercles de convergence, il y a, si nous conservons la définition qui précéde\Sic{152}, une infinité de domaines qui peuvent être regardés comme le domaine principal d'une même fonction analytique. Tous ces domaines devront cependant être regardés comme \emph{équivalents.} Cette notion de l'équivalence de deux domaines peut aussi se définir sans faire intervenir la fonction \(F\). Deux domaines seront \emph{équivalents} quand on pourra établir entre les points de l'un et ceux de l'autre une correspondance biunivoque, de telle façon qu'à tout point de l'un corresponde un point de l'autre et un seul, à deux points identiques de l'un deux points identiques de l'autre, à deux points non identiques de l'un, deux points non identiques de l'autre; et à deux points infiniment voisins de l'un, deux points infiniment voisins de l'autre.

Un domaine \(D\) est \emph{contenu} dans un domaine \(D_1\) quand à tout point de \(D\) correspond un point de \(D_1\) et un seul; quand à un point de \(D_1\) ne peut correspondre qu'ou bien un seul point de \(D\), ou bien aucun point de \(D\); quand enfin deux points de l'un sont identiques, non identiques ou infiniment voisins si les deux points correspondants de l'autre sont identiques, non identiques ou infiniment voisins.

Un domaine \(D\) sera \emph{multiple} d'un domaine \(D_1\), quand à tout point de \(D\) correspondra un point de \(D_1\) et un seul, tandis qu'à tout point de \(D_1\) correspondent plusieurs points de \(D\) ou même une infinité; de sorte que à deux points identiques de \(D\) correspondent deux points identiques de \(D_1\), tandisque\Sic{153} la réciproque peut ne pas être vraie; de sorte enfin qu'à deux points infiniment voisins de \(D\) correspondent deux points infiniment voisins de \(D_1\). \emph{Complétons toutes ces définitions} (domaines équivalents, contenus ou multiples) \emph{en disant que deux points correspondants doivent avoir mêmes coordonnées.} Il est clair alors que si \(\mathbf{D}\) est le domaine principal et \(\mathbf{D}'\) un domaine secondaire d'une fonction analytique \(\mathbf{F}\), \(\mathbf{D}'\) est multiple de \(\mathbf{D}\).

Quelques remarques encore. Nous avons donné plus haut la définition d'une fonction analytique \(F\) et de son domaine principal \(D\); mais si l'on s'en tient à cette définition, il est permis de supposer que la fonction pourrait encore être \NFolio{PO07a}{7}prolongée analytiquement au delà de son domaine \(D\), et que la frontière de ce domaine n'est pas une limite naturelle, mais une limite artificielle. C'est ainsi qu'un élément unique de fonction, une seule série avec son cercle de convergence satisferait à notre définition. Dans ce cas nous dirons que la fonction \(F\) est \emph{incomplète}. Elle sera au contraire \emph{complète}, si elle ne peut pas être prolongée, analytiquement en dehors de son domaine. Si on a une fonction incomplète, la fonction obtenue en la prolongeant analytiquement de toutes les manières possibles sera la fonction \emph{complétée}. Il résulte de là que le domaine d'une fonction incomplète est contenu dans le domaine de sa fonction \emph{complétée}.

Nous pouvons étendre la notion d'élément; et par exemple admettre des \emph{éléments infinis} de fonction formés par la partie du plan \emph{extérieure} à un cercle \(C\), de centre \(a\), et par une série procédant suivant les puissances \emph{négatives} de \(x-a\) et convergeant à l'extérieur du cercle \(C\).

Ce n'est pas tout. Nous regardons en général la circonférence d'un de nos cercles comme ne faisant pas partie de l'élément correspondant. Si alors la fonctions\Sic{154} \(\mathbf{F}\) possède des pôles, d'après la définition précédente, ces pôles ne feraient pas partie de son domaine, puisqu'ils ne seraient à l'intérieur d'aucun de nos cercles de convergence mais seulement sur la circonférence, Mais nous pouvons envisager outre les éléments de fonction considérés jusqu'ici et que nous appellerons \emph{éléments holomorphes}, et qui sont formés d'une série de puissances et de son cercle de convergence, nous pouvons, dis-je, envisager ce que nous apellerons\Sic{155} des \emph{éléments polaires} et qui seront formés d'un cercle de convergence et du \emph{quotient} de deux séries de puissances. Si nous introduisons ces éléments, nous pouvons étendre le domaine \(D\) de la fonction \(F\) de façon que les pôles en fassent partie.

Nous pouvons même envisager une \(3^{\text{e}}\) sorte d'éléments, les \emph{éléments algébriques} formés d'un cercle de convergence et d'une série de \emph{puissances fractionnaires}, cela pourrait nous permettre d'étendre le domaine d'une fonction de façon que ses points de ramification algébriques en fissent partie. Ce seraient seulement des points \emph{singuliers} de ce domaine, et les éléments correspondants seraient singuliers même au point de vue géométrique (c'est à dire en faisant abstraction de la fonction \(\mathbf{F}\) qui leur a donné naissance) car un pareil élément ne serait pas un cercle simple, mais un cercle multiple, \(n^{\text{ple}}\) si \(n\) est le dénominateur des exposants fractionnaires de notre série; de telle façon qu'il y aurait à l'intérieur de ce cercle, \(n\) points, qui auraient mêmes coordonnées et qui devraient néanmoins être regardés comme distincts; et qui s'échangeraient entre eux quand on tournerait autour du centre du cercle. Nous pourrons nous placer tantôt à l'un, tantôt à l'autre de ces différents points de vue.

Nous pouvons envisager maintenant le domaine d'un ensemble de fonctions \NFolio{PO07a}{8}analytiques. Soient \(F_1\), \(F_2\), \(\ldots\), \(F_p\), un pareil ensemble. Un élément se composera d'un cercle de convergence \(C\), et de \(p\) séries de puissances \(R_1\), \(R_2\), \(\ldots\), \(R_p\), convergentes à l'intérieur de ce cercle, et représentant respectivement une des déterminations des \(p\) fonctions \(F_1\), \(F_2\), \(\ldots\), \(F_p\). Deux éléments \(C\), \(R_1\), \(R_2\), \(\ldots\), \(R_p\) et \(C'\), \(R'_1\), \(\ldots\), \(R'_p\) sont contigus quand \(C\) et \(C'\) ont une partie commune et quand on a dans cette partie commune \(R_1=R'_1\), \(R_2=R'_2\), \(\ldots\), \(R_p=R'_p\). Rien à changer d'ailleurs à la définition du domaine principal.

Quelle relation y a-t-il entre le domaine principal \(D\) de l'ensemble et les domaines principaux \(D_1\), \(D_2\), \(\ldots\), \(D_p\) des \(p\) fonctions considérées individuellement? Considérons un élément de \(D_1\) et un point de cet élément, il pourra se faire qu'en ce point une des fonctions \(F_2\), \(F_3\), \(\ldots\), \(F_p\) n'existe pas; dans ce cas ce point n'appartiendra pas à \(D\); il pourra se faire aussi que l'une de ces \(p-1\) fonctions admette plusieurs valeurs, \(n\) par exemple; alors à ce point de \(D_1\) correspondront \(n\) points de \(D\) qui devront être regardés comme distincts. Au contraire à tout point de \(D\) correspondra toujours un point de \(D_1\) et un seul, Nous pouvons alors construire un domaine intermédiaire, \(D'_1\), déduit de \(D_1\) en supprimant tous les points de ce domaine auxquels ne correspondent\Sic{156} aucun point de \(D\); de sorte que \(D'_1\) est contenu dans \(D_1\) et que \(D\) est multiple de \(D'_1\).

Deux points d'un domaine quelconque seront infiniment voisins s'ils ont des coordonnées infiniment peu différentes, et s'ils appartiennent à un même élément de ce domaine. Cela suffit pour qu'on comprenne ce qu'on doit entendre par une ligne continue tracée dans un domaine, par une ligne fermée, par une aire continue dont tous les points font partie d'un domaine, et par la frontière de cette aire. Le domaine sera alors \emph{simplement connexe} si toute courbe fermée tracée sur ce domaine est la frontière complète d'une aire continue dont tous les points font partie du domaine.

\Head{\SecKey{4-s3}\HeadMark{4-h1558}{§ 3. Formation de la fonction de Green}§ 3. Formation de la fonction de Green.}
Considérons un domaine \(D\) quelconque; soit \(C_0\) un cercle représentant l'un des éléments de ce domaine, soit \(\mathbf{O}\) un point intérieur à \(C_0\); nous allons définir d'abord la fonction initiale \(u_0\).

1°. A l'intérieur de l'élément \(C_0\).

Soit \(O'\) un point extérieur au cercle \(C_0\), de telle façon que la droite \(OO'\) passe par le centre de ce cercle, et que le produit des distances de ce centre aux deux points \(O\) et \(O'\) soit égal au carré du rayon du cercle. Alors si \(P\) est un point quelconque de la circonférence de \(C_0\), le rapport \(\frac{PO}{PO'}\) sera égal à une \NFolio{PO07a}{9}constante \(K\). C'est ce que nous exprimerons en disant que les points \(O\) et \(O'\) sont \emph{inverses l'un de l'autre par rapport au cercle \(C_0\).}

Si alors \(M\) est un point du domaine, intérieur à \(C_0\), nous prendons\Sic{157} pour la valeur de la fonction \(u_0\) au point \(M\):
\[u_0=\log\frac{MO'.K}{MO}\]

On voit que \(u_0\) devient logarithmiquement infini au point \(O\), est toujours, positif à l'intérieur de \(C_0\) et nul sur la circonférence ce de\Sic{158} cercle; \(u_0\) peut être regardé comme le potentiel logarithmique dû à une masse \(+1\) placée au point \(O\) et à des masses negatives\Sic{159} réparties sur la circonférence de \(\mathbf{C}_0\).

2°. Dans les éléments contigus à \(C_0\).

Si \(C_1\) est un élément contigu à \(C_0\), on aura dans la partie commune à \(C_1\) et à \(C_0\)
\[u_0=\log\frac{MO'.K}{MO}\]
et en dehors de cette partie commune
\[u_0=0\]

3°. Dans les éléments non-contigus à \(C_0\), ou\Sic{160} aura partout \(u_0=0\).

On voit d'après cela que la fonction \(u_0\) est partout positive ou nulle, qu'elle est continue, mais que ses dérivées ne le sont pas.

Nous allons maintenant définir une suite indéfinie de fonctions:
\[\EqKey{or-eq-1568-1}u_0,u_1,u_2,\ldots,u_n,\ldots\tag{1}\]

Ces fonctions, comme nous allons le voir, seront toutes positives ou nulles: elles seront finies, sauf au point \(O\), où elles deviendront logarithmiquement infinies de telle façon que la différence \(u_n-u_0\) reste finie. De plus elles seront continues mais leurs dérivées ne le seront pas. Et ceci nous amène à définir ce que nous appelons les \emph{masses génératrices}. Ces masses sont réparties le long des lignes de discontinuité de ces dérivées. Soit dans un élément du domaine \(\mathbf{L}\) une de ces lignes de discontinuité; la fonction \(u\), d'après ce qui précède est continue, mais il n'en est pas de même de ses dérivées, et en particulier la «dérivée normale» \(\frac{du}{dn}\) relative à la ligne \(L\) subit un saut brusque, quand on franchit cette ligne. C'est ce saut brusque divisé par \(2\pi\) qui représente la densité de la masse génératrice le long de la ligne \(L\). Les masses ainsi réparties le long des lignes de discontinuité sont comme nous le verrons toutes négatives, et il faut y adjoindre une masse positive égale à \(+1\) et située au point \(O\).

\NFolio{PO07a}{10}Nous allons voir comment nous passons de l'une des fonctions de la série (1) à la suivante; comme nous connaissons \(u_0\), toutes les autres fonctions de la série (1) se trouveront ainsi définies. \emph{Le passage de la fonction \(u_n\) à la fonction \(u_{n+1}\) se fera par la méthode du balayage}, que j'ai exposée dans \emph{l'American Journal of Mathematics} tome 12.

Considérons la fonction \(u_n\), soit \(C_K\) l'élément du domaine \(D\) que nous nous proposons de balayer. Envisageons les masses génératrices négatives relatives à la fonction \(u_n\) et situées à l'intérieur de \(C_K\); elles sont réparties le long de certaines lignes de discontinuité \(\mathbf{L}\). Soit \(ds\) un élément de l'une de ces lignes, et \(-\mu ds\) la masse génératrice négative située sur cet élément. Alors nous aurons pour la valeur de la fonction \(u_{n+1}-u_n\) au point \(M\):

1°. A l'intérieur de \(C_K\):
\[u_{n+1}-u_n=\int\mu ds\log\frac{MQ'.PQ}{MQ.PQ'}\]

\(Q\) est le centre de gravité de l'élément \(ds\), \(Q'\) est inverse de \(Q\) par rapport au cercle \(C_K\), le point \(P\) est un point quelconque de la circonférence de \(C_K\); quel que soit d'ailleurs ce point, le rapport \(\frac{PQ}{PQ'}\) conservera la même valeur, puisque \(Q\) et \(Q'\) sont inverses par rapport à \(C_K\). L'intégrale doit être étendue à tous les éléments de toutes les lignes \(ds\)\Sic{161} de discontinuité \(L\) intérieures à \(C_K\).

2°. Dans un élément \(C_h\) contigu à \(C_k\).

On aura encore:
\[u_{n+1}-u_n=\int\mu ds\log\frac{MQ'.PQ}{MQ.PQ'}\]
dans la partie commune à \(C_h\) et à \(C_k\), et
\[u_{n+1}-u_n=0\]
en dehors de cette partie commune.

3°. Dans un élément non contigu à \(C_k\) on aura partont\Sic{162} \(u_{n+1}-u_n=0\).

Il résulte de là, que la fonction \(u_{n+1}-u_n\) est partout positive ou nulle; qu'elle est continue; que c'est un potentiel logarithmique, engendré par des masses génératrices positives \(\mu ds\) placées sur les divers éléments \(ds\) des lignes de discontinuité \(L\) intérieures à \(C_k\), et par des masses négatives réparties sur la circonférence de \(C_k\). La densité de cette matière génératrice négative en un point \(P\) de cette circonférence est.
\[\int\frac{\mu ds}{2\pi}\left(\frac{\cos\varphi'}{PQ'}-\frac{\cos\varphi}{PQ}\right)\] \NFolio{PO07a}{11}\(\varphi\) et \(\varphi'\) étant les angles que fait le rayon mené de \(P\) au centre de \(C_k\) avec les droites \(PQ\) et \(PQ'\). On voit que cette densité est toujours finie quelle que soit la position du point \(P\) sur la circonférence \(C_k\).

Nous voyons alors que pour la fonction \(u_{n+1}\), les masses négatives qui se trouvaient sur les lignes \(L\) intérieures à \(C_k\) ont disparu; car les masses négatives qui engendraient \(u_n\) sont égales et contraires aux masses positives qui engendrent \(u_{n+1}-u_n\). Les masses négatives qui se trouvaient à l'intérieur de \(C_k\) en ont été \emph{balayées.} Si le point \(O\) est intérieur à \(C_k\), il s'y trouvait une masse positive \(+1\), qui était l'une des masses génératrices de \(u_n\). Le balayage ne porte pas sur cette masse positive qui subsiste et demeure l'une des masses génératrices de \(u_{n+1}\). Ainsi aucune des masses génératrices de \(u_{n+1}\) n'est à l'intérieur de \(C_k\), sauf la masse positive \(+1\) qui pourrait se trouver au point \(O\). Donc en aucun point de \(C_k\), (sauf au point \(O\), si ce point est intérieur à \(C_k\)) il n'y a de masse génératice\Sic{163} de \(u_{n+1}\). Donc en tout point de \(C_k\) sauf en \(O\), la fonction \(u_{n+1}\) est une fonction \emph{harmonique}, finie et continue ainsi que ses dérivées et satisfaisant à l'équation de \Name{Laplace} \(\Delta u_{n+1}=0\).

On voit de plus que les lignes de discontinuité \(L\) ne sont autre chose que les circonférences des différents cercles qui représentent les éléments du domaine.

J'ai expliqué dans le mémoire cité, (American Journal, page 225) comment on peut choisir l'ordre des balayages de façon que chaque élément du domaine soit balayé une infinité de fois.

Nous avons donc une série de fonctions
\[u_1,u_2,\ldots,u_n,,\ldots\]
toujours positives et toujours croissantes; c'est à dire que nous avons une série
\[\EqKey{or-eq-1581-1}\sum(u_{n+1}-u_n)\tag{1}\]
dont tous les termes sont positifs ou nuls. Deux hypothèses sont possibles; la série converge ou elle diverge. Voici ce que nous apprend à ce sujet le \emph{théorème de Harnack.}

D'après ce théorème, si on a une série
\[f_1+f_2+\cdots+f_n+\cdots\]
et qu'à l'intérieur d'un certain cercle, le terme général \(f_n\) soit une fonction \emph{harmonique} et \emph{positive;} si la série converge en un point intérieur au cercle, elle convergera en tout autre point intérieur au cercle; de plus la convergence sera uniforme et la série obtenue en la différentiant une ou plusieurs fois terme à terme sera aussi uniformément convergente.

Cela posé, considérons un élément \(C_k\). Cet élément est balayé une infinité de fois. Soient
\NFolio{PO07a}{12}\[u_{\alpha_1},u_{\alpha_2},\ldots,u_{\alpha_n},\ldots\]
les fonctions obtenues immédiatement après ces différents balayages. Si le point \(O\) n'est pas intérieur à \(C_k\), toutes ces fonctions sont harmoniques à l'intérieur de \(C_k\); en tout cas, que \(O\) soit ou ne soit pas intérieur à \(C_k\), les différences de ces fonctions seront harmoniques à l'intérieur de \(C_k\). Donc la série
\[\EqKey{or-eq-1583-2}\sum(u_{\alpha_{n+1}}-u_{\alpha_n})\tag{2}\]
a tous ses termes harmoniques et positifs et nous pouvons lui appliquer le théorème de \Name{Harnack}, si donc elle converge en un point de \(C_k\), elle convergera dans ce cercle tout entier, Si la série (2) converge, \(u_{\alpha_n}\) tend vers une limite finie quand \(n\) croît indéfiniment, ce qui montre que \(u_n\) ne croît pas indéfiniment avec \(n\), c'est à dire que la série (1) converge. La condition nécessaire et suffisante pour que \Go{or-eq-1583-2}{(2)} converge, c'est que \Go{or-eq-1581-1}{(1)} converge. Si donc \Go{or-eq-1581-1}{(1)} converge en un point de \(C_k\), elle convergera dans tout \(C_k\), et on en déduit aisément que si elle converge en un point du domaine \(D\), elle convergera dans ce domaine tout entier.

De plus d'après le théorème de \Name{Harnack}, si la convergence a lieu, elle sera uniforme, et on pourra différentier la série terme à terme, une ou plusieurs fois, la convergence restant uniforme; de sorte que la somme de la série sera une fonction harmonique.

Nous sommes donc en présence de deux hypothèses seulement.

1°. Ou bien \(u_n\) croît indéfiniment avec \(n\) et cela pour tous les points du domaine \(D\).

2°. Ou bien, pour tous les points de \(D\), \(u_n\) tend vers une limite \(u\), et cette limite que nous appellerons \emph{fonction de Green} est une fonction harmonique, sauf au point \(O\); et dans le voisinage de \(O\), la différence \(u-u_0\) est harmonique. Cette fonction de \Name{Green} est partout positive ou nulle.

Voyons quelle est l'influence de l'ordre des balayages. Je dis que la fonction \(u\) ne dépend pas de l'ordre des balayages, pourvu que chaque élément soit balayé une infinité de fois. Soit
\[\begin{gathered}u_0,u_1,u_2,\ldots,u_n,\ldots\\u_0',u_1',u_2',\ldots,u_n',\ldots\end{gathered}\]
deux suites de fonctions obtenues par balayages successifs et ayant respectivement pour limites \(u\) et \(u'\). Observons que la fonction initiale est la même pour les deux suites;
\[u_0=u_0'.\]

\NFolio{PO07a}{13}On a donc \(u'>u_0\) puisque \(u'>u_0'\); je dis que si \(u'>u_n\), on aura également \(u'>u_{n+1}\). Si on passe de \(u_n\) à \(u_{n+1}\) en balayant l'élément \(C_k\), on a en dehors de \(C_k\), \(u_n=u_{n+1}\) et par conséquent \(u'>u_{n+1}\). A l'intérieur de \(C_k\), on voit que \(u'\) est une fonction harmonique, et il en est de même de \(u_{n+1}\) puisque \(C_k\) vient d'être balayé. Il en sera donc\Sic{164} de \(u'-u_{n+1}\), même si \(O\) est à l'intérieur de \(C_k\). Or sur la circonférence de \(C_k\) on a \(u_{n+1}=u_n\), et par conséquent \(u'>u_{n+1}\). On aura donc encore à l'interieur\Sic{165} de \(C_k\)
\[u'>u_{n+1}.\]

On en conclut par récurrence que
\[u'>u_n\]
et à la limite
\[u'\geqq u.\]

On trouverait de même
\[u>u_n'\quad u\geqq u'.\]

Donc
\[u=u'.\]

Si dans la formation de la suite des \(u_n'\), tous les éléments n'étaient pas balayés une infinité de fois, ce raisonnement ne serait plus applicable, parce que la fonction \(u'\) ne serait pas partout harmonique, des masses génératrices pouvant rester dans des éléments qui auraient fini par ne pas être balayés. Mais la fonction \(u\) resterait harmonique et on aurait toujours
\[u>u_n',\quad u\geqq u'.\]

Peut-on appliquer les mêmes procédés, quand le domaine comprend ce que nous avons appelé un \emph{élément algébrique} (c'est à dire un cercle multiple, vide supra \Go{or-4-s2}{§ 2} in fine). Oui, mais il faut expliquer comment on peut balayer un pareil élément. Soit \(C_k\) le cercle en question, \(A\) son centre, et supposons que ce cercle soit \(n^{\text{ple}}\), c'est à dire que chaque point intérieur à \(C_k\) représente \(n\) points du domaine regardés comme distincts et qui s'échangent entre eux quand on tourne autour de \(A\). Nous construirons un autre cercle \(C'\) ayant pour centre un point quelconque \(B\); de telle façon qu'à tout point \(M\) du cercle \(C_k\) de coordonnées polaires \(\rho\) et \(\omega\), corresponde un point \(M'\) du cercle \(C'\) de coordonnées polaires, \(\sqrt[n]{\rho}\) et \(\frac{\omega}{n}\). La fonction \(u_p\) avant le balayage est une fonction harmonique des coordonnées de \(M\), sauf le long de certaines lignes de discontinuité \(L\) où il y aura des masses génératrices négatives. Ce sera donc aussi une fonction harmonique des coordonnées \NFolio{PO07a}{14}de \(M'\) sauf le long det\Sic{166} lignes \(L'\) formées par les points correspondants de ceux de \(L\). Le long de ces lignes \(L\Sic{167}\), il y a aussi des masses génératrices négatives, et en effet la fonction \(u_p\) considérée comme fonction des coordonnées du point \(M'\), est continue le long de ces lignes, mais ses dérivées premières ne le sont pas. Nous pourrons balayer par le procédé ordinaire, celles de ces masses négatives qui sont à l'intérieur de \(C'\), (puisque \(C'\) est un cercle simple, et non plus un cercle multiple comme \(C_k\)); on définira ainsi la fonction \(u_{p+1}\). On voit que, en dehors de \(C_k\) ou\Sic{168} aura \(u_p=u_{p+1}\); de même sur la circonférence de \(C'\) et par conséquent sur celle de \(C_k\). A l'intérieur de \(C_k\), on aura \(u_{p+1}>u_p\) et \(u_{p+1}\) sera harmonique. Ainsi nous pouvons faire la représentation conforme du cercle multiple \(C_k\) sur le cercle simple \(C'\), et appliquer la méthode du balayage au cercle \(C'\). De même si nous avions des \emph{éléments infinis}, nous ferions la représentation conforme de la partie du plan extérieure au cercle \(C_k\), sur l'intérieur d'un cercle \(C'\) et nous appliquerions la méthode du balayage à ce cercle \(C'\).

Comparons maintenant les fonctions de \Name{Green} \(u\) et \(u'\) relatives à deux domaines \(D\) et \(D'\): 1° quand \(D\) est contenu dans \(D'\). Soient alors
\[\begin{gathered}u_0,u_1,\ldots,u_n,\ldots\\u_0',u_1',\ldots,u_n',\ldots\end{gathered}\]
nos deux suites de fonctions, formées par balayages successifs et relatives la \(1^{\text{ere}}\) à \(D\), la \(2^{\text{de}}\) à \(D'\). Nous pourrons supposer:
\[u_0=u_0'\]
et en effet comme \(D\) est contenu dans \(D'\), nous pourrons supposer que le cercle \(C_0\) qui est un élément de \(D\), est aussi un élément de \(D'\). Nous aurons alors à l'intérieur de \(C_0\)
\[u_0=u_0'>0\]
et en dehors de \(C_0\)
\[u_0=u_0'=0.\]

Si la \(1^{\text{ere}}\) suite est convergente, nous appellerons \(u\) sa limite et de même si la \(2^{\text{de}}\) suite converge, sa limite s'appellera \(u'\). La fonction \(u'\) est harmonique dans \(D'\) et par conséquent dans \(D\), (sauf au point \(O\) où c'est \(u'-u_0\) qui est harmonique); elle est d'ailleurs positive; on démontrerait comme plus haut que l'on a \(u'>u_0\), que l'on a \(u'>u_{n+1}\) si \(u'>u_n\), que par conséquent quel que soit \(n\) on a \(u'>u_n\) et à la limite:
\[u'\geqq u.\]

D'où cette conséquence, \emph{si la suite des \(u_n'\) converge pour le domaine \(D'\), la suite des \(u_n\) relative à un domaine \(D\) contenu dans \(D'\) convergera a fortiori.}

\NFolio{PO07a}{15}2°. Quand le domaine \(D\) est multiple de \(D'\).

Cette fois à tout point de \(D'\) correspondent plusieurs points de \(D\); si nous reprenons nos deux séries, il faut supposer qu'aux différents points de \(D\) qui correspondent à un même point de \(D'\), la fonction \(u_n'\) reprend la même valeur, mais que la fonction \(u_n\) ne reprend pas en général la même valeur. Soit \(C_0\) celui des éléments de \(D\) qui contient le point \(O\); il y aura alors d'autres points \(O_1\), \(O_2\), \(\ldots\), \(O_p\), \(\ldots\) qui correspondront au même point de \(D'\) que le point \(0\Sic{169}\); et on pourra les regarder comme appartenant à autant de cercles \(C_0^{1}\), \(C_0^{2}\), \(\ldots\), \(C_0^{p}\), \(\ldots\) qui seront des éléments distincts de \(D\), mais qui correspondront à un même élément de \(D'\). Alors la fonction \(u_n'\) deviendra logarithmiquement infinie, non seulement en \(O\), mais en \(O_1\), \(O_2\), \(\ldots\), tandis que la fonction \(u_n\) ne deviendra infinie qu'en \(O\).

Alors nous aurons dans le cercle \(C_0\)
\[u_0=u_0'>0\]
dans les autres cercles \(C_0^{1}\), \(C_0^{2}\), etc.
\[u_0'>0,\quad u_0=0\]
et en dehors de ces cercles
\[u_0=u_0'=0.\]

Si donc la suite des \(u_n'\) converge on aura:
\[u'>u_0'\geqq u_0\]
et en raisonnant comme plus haut on trouvera:
\[u'>u_n.\]

Une observation toutefois; nous nous sommes appuyés plus haut sur ce que la différence \(u'-u_{n+1}\) est harmonique à l'intérieur du cercle \(C_k\) que l'on vient de balayer; sachant de plus que cette différence est positive sur la circonférence de ce cercle, nous en avons conclu qu'elle reste positive à l'interieur\Sic{170} de ce cercle. Ici il peut se faire que \(u'-u_{n+1}\) devienne infinie, puisque \(u'\) devient infinie aux points \(O_p\) différents de \(O\), tandis que \(u_{n+1}\) reste finie, mais alors cette différence tend vers \(+\infty\) et non pas vers \(-\infty\) de sorte que la conclusion subsiste.

On aura donc à la limite
\[u'\geqq u.\]
\emph{Si donc la serie\Sic{171} converge pour un domaine \(D'\) elle convergera a fortiori pour un domaine \(D\) multiple de \(D'\).}

3° quand enfin à tout point de \(D\) correspond un point de \(D'\) et un seul, tandis qu'à un point de \(D'\) peuvent correspondre soit zéro, soit un, soit plusieurs points de \(D\).

\NFolio{PO07a}{16}Dans ce cas il existe un domaine intermédiaire \(D''\) tel que \(D\) soit multiple de \(D''\) et \(D''\) contenu dans \(D'\).

Si alors la serie\Sic{172} converge pour \(D'\), elle convergera pour \(D''\), et par conséquent pour \(D\).

On voit que la démonstration du mémoire cité (Bull. Soc. Math.) a été simplifiée par l'application de la méthode du balayage et surtout par celle du théorème de \Name{Harnack}, qui permet de supprimer toutes les discussions relatives à l'uniformité de la convergence.

\Head{\SecKey{4-s4}\HeadMark{4-h1608}{§ 4. Introduction de la fonction auxiliaire majorante}§ 4. Introduction de la fonction auxiliaire majorante.}
Considérons un système de fonctions
\[\EqKey{or-eq-1609-1}y_1,y_2,\ldots,y_p\tag{1}\]
et soit \(D\) le domaine principal de ce système; soit \(D_1\) le domaine principal de l'une des fonctions \(y_1\); d'après ce que nous avons vu plus haut, à chaque point de \(D\) correspond toujours un point de \(D_1\) et un seul; mais à un point de \(D_1\) peuvent correspondre zéro, un ou plusieurs points de \(D\). Il existe donc un domaine intermediaire\Sic{173} \(D_1'\), contenu dans \(D_1\) et dont \(D\) est multiple, et il en résulte comme nous venons de le voir, que si la série converge pour \(D_1\), elle convergera également pour \(D\), et la fonction de \Name{Green} existera pour \(D\).

Soit maintenant \(D'\) un domaine secondaire de notre système de fonctions, il sera multiple de \(D\) de sorte que la fonction de \Name{Green} existera également pour \(D'\).

Cela posé il y a des fonctions \(y_1\) pour le domaine principal desquelles la fonction de \Name{Green} existe certainement. Considérons en effet une fonction fuchsienne quelconque
\[x=f(z)\]
n'existant qu'à l'intérieur du cercle fondamental, de centre \(O\) et de rayon 1. Résolvons l'équation \(x=f(z)\) par rapport à \(z\) et soit
\[z=\varphi(x)\]
\(\varphi(x)\) sera une fonction multiforme dont on peut former le domaine principal \(D_1\) Considérons sur ce domaine \(D_1\) la fonction
\[t=\log\frac{1}{|z|}\]
ce sera la fonction de \Name{Green} cherchée; elle est en effet toujours positive, et toujours harmonique, sauf en un seul point du domaine \(D_1\), celui pour lequel on a \(z=0\), et en ce point elle devient logarithmiquement infinie.

\NFolio{PO07a}{17}Nos fonctions \(u_n\) du § précédent sont toujours plus petites que \(t\), et cela est vrai des fonctions \(u_n\) relatives soit au domaine \(D_1\) lui-même, soit à tout domaine contenu dans \(D_1\), on\Sic{174} multiples d'un domaine contenu dans \(D_1\). Si donc notre système \Go{or-eq-1609-1}{(1)} comprend la fonction
\[y_1=z=\varphi(x)\]
la suite des \(u_n\) converge et la fonction de \Name{Green} existe, soit pour le domaine principal \(D\), soit pour un domaine secondaire \(D'\) quelconque de ce système \Go{or-eq-1609-1}{(1)}. La fonction \(t\) joue le même rôle que celle que nous avons désignée par la mêm\Sic{175} lettre dans le mémoire cité (Bull. Soc. Math.). Elle permet de montrer par l'inégalité
\[u_n<t\]
que la série converge sauf pour les points où \(t\) est infini. Ces points sont les points de \(D\) qui correspondent au point \(z=0\) de \(D_1\); en général, il y en a plusieurs, l'un est le point \(O\), les autres pourront s'appeler \(O_1\), \(O_2\), \(\ldots\)

La fonction de \Name{Green}, d'après sa définition, doit devenir infinie au point \(O\), mais rester finie en \(O_1\), \(O_2\) etc.; seulement le théorème de \Name{Harnack} nous apprend que si la série converge en un point du domaine \(D\), elle convergera dans tous les autres points de ce même domaine, sauf au point \(O\). Or elle converge en tous les points où \(t\) est fini; donc elle convergera également en \(O_1\), \(O_2\), \(\ldots\) Nous sommes ainsi dispensés de la considération des fonctions \(t_i\) qui dans le mémoire cité, avaient été précisément introduites pour démontrer la convergence aux points tels que \(O_1\), \(O_2\), \(\ldots\)

Supposons maintenant que dans notre système \Go{or-eq-1609-1}{(1)} ne figure pas de fonction de cette forme, c'est à dire qui soient\Sic{176} l'inverse d'une fonction fuchsienne. Nous formerons alors un système (1 bis), obtenu en adjoignant au système \Go{or-eq-1609-1}{(1)} une \(p+1^{\text{e}}\) fonction
\[y_{p+1}=z=\varphi(x)\]
qui soit l'inverse d'une fonction fuchsienne.

Soit \(\Delta\) le domaine principal du système (1 bis), et \(\Delta'\) un domaine secondaire de ce même système. Alors \(\Delta'\) et \(\Delta\) sont multiples d'un domaine \(\delta\) contenu dans le domaine principal \(D\) du système \Go{or-eq-1609-1}{(1)}.

Nous sommes certains alors que la fonction de \Name{Green} existe pour \(\Delta\) et \(\Delta'\) puisque le système (1 bis) contient une fonction inverse d'une fonction fuchsienne; nous verrons que l'existence de cette fonction de \Name{Green}, permet \emph{d'uniformiser} les fonctions
\[y_1,y_2,\ldots,y_p,y_{p+1}\] \NFolio{PO07a}{18}c'est à dire d'exprimer ces \(p+1\) quantités en fonctions uniformes d'une même variable auxiliaire \(\zeta\); mais une difficulté peut se présenter; le champ dans lequel cette uniformisation sera réalisée, comprendra tous les points pour lesquels les \(p+1\) fonctions existent, c'est à dire tous les points qui ont un correspondant dans \(\Delta\), c'est à dire tous les points de \(\delta\). Elle ne le sera pas pour tous les points pour lesquelles\Sic{177} les \(p\) premières fonctions \emph{données} existent (abstraction faite de la \(p+1^{\text{e}}\) fonction arbitrairement adjointe) c'est à dire pour tous les points de \(D\), si \(\delta\) est plus petit que \(D\). La solution pourrait donc paraître imparfaite et c'est ce qui me conduit à la discussion suivante.

On peut faire plusieurs hypothèses au sujet de la fonction fuchsienne dont l'inverse est \(y_{p+1}\).

1°. Nous pouvons supposer que le polygone générateur de cette fonction fuchsienne a des sommets sur le cercle fondamental, c'est à dire qu'il est de la \(2^{\text{e}}\) ou de la \(6^{\text{e}}\) familles. C'est ce qui arrive par exemple si l'on choisit pour cette onction\Sic{178} fuchsienne la fonction modulaire comme je l'ai fait dans le mémoire cité. On sait que cette fonction ne peut prendre aucune des valeurs \(0\), \(1\), \(\infty\) de sorte que la fonction inverse
\[y_{p+1}=\varphi(x)\]
n'existe pas pour \(x=0\), \(x=1\), \(x=\infty\); si donc il y a dans le domaine \(D\) des points pour lesquels \(x\) prend l'une de ces 3 valeurs, ces points doivent être exclus du domaine \(\delta\); ce sont des Ausnahmsstellen.

2°. Nous pouvons supposer que le polygone générateur est tout entier à l'intérieur du cercle fondamental, c'est à dire que la fonction fuchsienne est de la \(1^{\text{ere}}\) famille. Dans ce cas, cette fonction peut prendre toutes les valeurs possibles; la fonction inverse
\[y_{p+1}=\varphi(x)\]
existe pour toutes les valeurs de \(x\). Il arrivera toutefois que cette fonction présentera des points de ramification algébrique. Si nous nous placions au point de vue que nous avions d'abord adopté, c'est à dire si nous ne voulions composer nos domaines que d'éléments holomorphes ou polaires, ces points de ramification seraient en dehors du domaine principal de cette fonction \(y_{p+1}\); il en\Sic{179} sera plus de même si au contraire nous admettons les éléments algébriques; à tout point de \(D\) correspondra un point du domaine de \(y_{p+1}\) et par conséquent un point de \(\Delta\). Les domaines \(\delta\) et \(D\) seront identiques; \(\Delta\) et \(\Delta'\) seront multiples de \(D\) et il n'y aura plus d'Ausnahmsstellen.

Mais il y a quelque chose de plus; soient \(\Delta\) et \(D\) deux domaines quelconques et supposons que \(\Delta\) soit multiple de \(D\). Nous dirons que \(\Delta\) est \emph{régulièrement} \NFolio{PO07a}{19}\emph{multiple} de \(D\), s'il satisfait à la condition suivante. Soit \(M\) un point de \(D\); soient
\[M_1, M_2, \ldots\]
les points correspondants de \(\Delta\). Soit \(M'\) un autre point de \(D\) infiniment voisin de \(M\); nous supposerons que parmi les points de \(\Delta\) qui correspondent à \(M'\), il y en ait un qui soit infiniment voisin de \(M_1\), un qui soit infiniment voisin de \(M_2\), \(\ldots\)

Si cette condition est remplie, c'est à dire si \(\Delta\) est régulièrement multiple de \(D\), il est clair que, si à un certain point \(M\) de \(D\) correspondent un nombre \emph{fini \(n\)} de points de \(\Delta\), alors à tout autre point de \(D\) correspondront le \emph{même} nombre fini \(n\) de points de \(\Delta\).

Revenons maintenant aux domaines principaux \(\Delta\) et \(D\) des systèmes (1 bis) et \Go{or-eq-1609-1}{(1)}. Je dis que \(\Delta\) est \emph{régulièrement} multiple de \(D\) (si l'on admet des éléments algébriques, et si la fonction fuchsienne auxiliaire est de la \(1^{\text{ere}}\) famille.) Soit en effet \(M\) un point du domaine \(D\), et \(x\) la valeur correspondante de cette variable. Pour cette valeur \(x\), la fonction \(y_{p+1}\) existe et peut prendre une infinité de valeurs
\[\alpha_1, \alpha_2, \ldots, \alpha_q, \ldots\]
qui se déduisent de l'une d'entre elles, \(\alpha_1\) par exemple, en appliquant à cette quantité \(\alpha_1\) les diverses substitutions linéaires du groupe fuchsien qui engendre la fonction fuchsienne auxiliaire.

Au point \(M\) de \(D\), correspondront une infinité de points de \(\Delta\), qui\Sic{180} j'appellerai
\[(M, \alpha_1), (M, \alpha_2), \ldots, (M, \alpha_q), \ldots\]
et qui correspondront aux différentes valeurs de la fonction \(y_{p+1}\).

Soit maintenant \(M'\) un autre point de \(D\), infiniment voisin de \(M\); soit \(x+\varepsilon\) la valeur correspondante de \(x\), et
\[\beta_1, \beta_2, \ldots, \beta_q, \ldots\]
les déterminations correspondantes de \(y_{p+1}\). Au point \(M'\) de \(D\) correspondront une infinité de points de \(\Delta\) qui sont:
\[(M', \beta_1), (M', \beta_2), \ldots, (M', \beta_q), \ldots\]
Ce qu'il s'agit de démontrer, c'est que parmi ces points il y en a un qui diffère infiniment peu de \((M, \alpha_q)\), et comme \(M'\) diffère très peu de \(M\) par hypothèse, il suffit d'établir que parmi les déterminations de \(\varphi(x+\varepsilon)\), il y en a une, \(\beta_q\) par exemple, qui diffère infiniment peu de la détermination \(\alpha_q\) de \(\varphi(x)\). Or cela paraîtra évident pour peu qu'on réfléchisse aux propriétés des fonctions fuchsiennes de la \(1^{\text{ere}}\) famille.

\NFolio{PO07a}{20}Soit maintenant \(D\) un domaine quelconque; je dis que nous pourrons trouver un domaine \(\Delta\), régulièrement multiple de \(D\) et simplement connexe. Soit en effet \(C_0\) l'élément initial de \(D\), \(C\) un élément quelconque, \(M\) un point intérieur à \(C\), \(M_0\) un point intérieur à \(C_0\). On peut aller sur le domaine \(D\) de \(M_0\) en \(M\) par plusieurs chemins; envisageons deux de ces chemins; ils pourront être \emph{équivalents}, c'est à dire qu'ils pourront limiter une aire continue située sur \(D\); mais ils pourront aussi ne pas l'être, à moins que \(D\) ne soit simplement connexe.

Cela posé, définissons le domaine \(\Delta\); un point de ce domaine sera caractérisé par le point \(M\) de \(D\) qui lui correspond, et par le chemin par lequel on est venu de \(M_0\) en \(M\); pour que deux points de \(\Delta\) ainsi caractérisés soient identiques, il faudra et il suffira qu'ils correspondent à un même point \(M\) de \(D\) et qu'on soit venu de \(M_0\) en \(M\) par deux chemins équivalents. Il est clair que \(\Delta\) est simplement connexe, je dis qu'il est régulièrement multiple de \(D\). Soit en effet \(M\) un point de \(D\), appartenant à un élément \(C\), \(M_0NM\), \(M_0N'M\), deux chemins allant de \(M_0\) à \(M\) et que je supposerai \emph{équivalents}. Ainsi se trouvera défini un point de \(\Delta\) que j'appellerai \((M, M_0NM)\). Ce qu'il s'agit de démontrer, c'est que si \(\mathrm{M}'\Sic{181}\) est un point de \(D\), très voisin de \(M\), il y aura sur \(\Delta\) un point très voisin de \((M, M_0NM)\) et qui correspondra à \(M'\). Et en effet, \(M'\) étant très voisin de \(M\), pourra être joint à \(M\) par un arc \(MM'\) très petit; en l'adjoignant au chemin \(M_0NM\), on obtiendra un chemin \(M_0NMM'\) qui en diffèrera très peu; et alors le point \((M', M_0NMM')\) est un point de \(\Delta\) qui correspond à \(M'\) et qui est très voisin de \((M, M_0NM)\), \(\ldots\) C. Q. F. D. Ce qui justifie ce résultat, c'est que si deux chemins \(M_0NM\) et \(M_0N'M\) sont équivalents, il en est de même des deux chemins \(M_0NMM'\) et \(M_0N'MM'\).

\emph{En résumé, étant donné un système \Go{or-eq-1609-1}{(1)} quelconque de fonctions multiformes, et \(D\) le domaine principal de ce système, on peut toujours former un domaine régulièrement multiple de \(D\), simplement connexe, et pour lequel la fonction de Green existe.}

Et en effet, formons une fonction \(y_{p+1}=\varphi(x)\), inverse d'une fonction fuchsienne de la \(1^{\text{ere}}\) famille; adjoignons-la au système \Go{or-eq-1609-1}{(1)} de façon à former le système (1 bis); le domaine principal \(\Delta\) de ce système sera régulièrement multiple de \(D\), à la condition que nous admettions des éléments algébriques. De plus \(\Delta\) sera multiple d'un domaine contenu dans le domaine principal de \(y_{p+1}\) et comme la fonction de \Name{Green} existe pour ce dernier domaine, elle existera a fortiori pour \(\Delta\). Nous avons vu en effet que la présence d'éléments algébriques n'empêche pas l'application de la méthode du balayage.

Nous pouvons ensuite construire un domaine \(\Delta'\), régulièrement multiple de \(\Delta\) et simplement connexe. Etant régulièrement multiple de \(\Delta\), il le sera de \(D\). De plus la fonction de \Name{Green} existant pour \(\Delta\), existera a fortiori pour \(\Delta'\).

\NFolio{PO07a}{21}\Head{\SecKey{4-s5}\HeadMark{4-h1630}{§ 5. Les fonctions v et z}§ 5. Les fonctions \(v\) et \(z\).}
Soit un domaine \(D\) quelconque, admettant une fonction de \Name{Green}.

Nous allons maintenant comme dans le mémoire cité, définir les fonctions \(v\) et \(v_n\). Nous avons défini déjà les fonctions \(u\) et \(u_n\); si \(x=\xi+i\eta\) est la variable complexe envisagée, nous aurons:
\[\begin{aligned}\Delta u&=\frac{d^{2}u}{d\xi^{2}}+\frac{d^{2}u}{d\eta^{2}}=0\\ \Delta u_n&=\frac{d^{2}u_n}{d\xi^{2}}+\frac{d^{2}u_n}{d\eta^{2}}=0.\end{aligned}\]
Les équations
\[\EqKey{or-eq-1632-1}\left\{\begin{aligned}\frac{dv}{d\xi}&=-\frac{du}{d\eta},\quad \frac{du}{d\xi}=\frac{dv}{d\eta}\\ \frac{dv_n}{d\xi}&=-\frac{du_n}{d\eta},\quad \frac{du_n}{d\xi}=\frac{dv_n}{d\eta}\end{aligned}\right.\tag{1}\]
sont donc compatibles et peuvent servir à définir \(v\) et \(v_n\). On achève de définir ces fonctions en leur imposant la condition de s'annuler en un point \(A\) différent de \(O\); et alors nous aurons
\[\EqKey{or-eq-1632-2}v=\int\limits_{A}\left(\frac{du}{d\xi}d\eta-\frac{du}{d\eta}d\xi\right),\quad v_n=\int\limits_{A}\left(\frac{du_n}{d\xi}d\eta-\frac{du_n}{d\eta}d\xi\right).\tag{2}\]

On voit tout de suite que les suites \(\frac{du_n}{d\xi}\), \(\frac{du_n}{d\eta}\) convergeant uniformément (en vertu du théorème de \Name{Harnack}) et ayant pour limites \(\frac{du}{d\xi}\), \(\frac{du}{d\eta}\), la suite \(v_n\) convergera uniformément et aura pour limite \(v\); nous reviendrons plus loin sur ce résultat pour le préciser. Posons ensuite, toujours comme dans le mémoire cité:
\[z=e^{-(u+iv)},\quad z_n=e^{-(u_n+iv_n)}\]
il est clair que la suite \(z_n\) a pour limite \(z\). Le point essentiel, c'est que la fonction \(z\) est uniforme sur le domaine \(D\) quand ce domaine est simplement connexe.

En effet revenons aux intégrales \Go{or-eq-1632-2}{(2)} qui définissent \(v\), ces intégrales peuvent admettre deux sortes de périodes: 1° une période polaire, relative au point \(O\) qui est un infini pour les fonctions sous le signe \(\int\). Cette période est égale à \(2\pi\). et 2°, si \(D\) n'est pas simplement connexe, des périodes cycliques relatives aux chemins d'intégration qui seraient fermés sans être équivalents à zéro. Si \(D\) est \NFolio{PO07a}{22}simplement connexe, ces dernières périodes n'existent pas, de sorte que \(v\) n'admet que la période \(2\pi\); mais quand \(v\) augmente de \(2\pi\), \(z\) ne change pas. Cette fonction est donc uniforme.

\Right{C. Q. F. D.}
Mais il y a lieu d'examiner de plus près la formation de ces fonctions \(v_n\) et \(z_n\). Soit d'abord \(C_0\) l'élément initial, celui qui contient le point \(O\). Nous aurons à l'extérieur de \(C_0\): \(z_0=1\) et à l'intérieur de \(C_0\)
\[z_0=\frac{x-a}{x-a'}\frac{X-a'}{X-a}\]
expression dont je vais expliquer la signification: \(x\) est la variable indépendante, c'est l'affixe du point \(M\) de coordonnées courantes \(\xi\) et \(\eta\); \(a\) est l'affixe du point \(O\), \(a'\) celle du point \(O'\) inverse de \(O\) par rapport au cercle \(C_0\), de telle sorte que l'équation de la circonférence de \(C_0\) soit:
\[\left|\frac{x-a}{x-a'}\right|=\text{const.}\]

\(X\) sera l'affixe d'un point quelconque de cette circonférence, il en résulte que la fonction \(z_0\) n'est pas entièrement définie, puisque nous pouvons choisir arbitrairement \(X\) sur cette circonférence; \(z_0\) n'est définie qu'à un facteur constant près de module un.

Ayant ainsi défini \(z_0\), voyons comment les balayages successifs vont nous permettre de passer de \(z_n\) à \(z_{n+1}\). Nous remarquerons que les fonctions \(z_n\) peuvent présenter des discontinuités le long des lignes \(L\), c'est à dire le long des circonférences des différents éléments; voyons quelle est la nature de ces discontinuités. D'abord \(u_n\) est continu; il en résulte que quand on franchit une des lignes de discontinuité, le module de \(z_n\) ne change pas, mais il n'en est pas de même de son argument \(-v_n\). Les dérivées de \(u_n\) sont au contraire discontinues. Soit \(ds\) un élément de l'arc d'une des lignes \(L\), \(d\nu\) un élément normal à cette ligne; soient
\[\frac{du_n^0}{ds}, \frac{du_n^0}{d\nu}, \frac{du_n^1}{ds}, \frac{du_n^1}{d\nu}\]
les dérivées de \(u_n\) prises le long de \(L\), ou le long de la normale à \(L\); l'exposant \(0\) correspondant à l'un des côtés de la ligne \(L\), l'exposant \(1\) à l'autre côté. De même pour les dérivées de \(v_n\). On aura:
\[\frac{du_n^0}{ds}=\frac{du_n^1}{ds},\quad \frac{du_n^0}{d\nu}=\frac{du_n^1}{d\nu}+2\pi m'\] \NFolio{PO07a}{23}en désignant par \(dm\) ce que nous avons appelé la masse génératrice située sur \(ds\), et en posant \(m'=\frac{dm}{ds}\) de façon que \(m'\) représente la densité de cette matière génératrice. D'autre part les équations \Go{or-eq-1632-1}{(1)} nous donnent:
\[\frac{du_n}{ds}=-\frac{dv_n}{d\nu};\quad \frac{du_n}{d\nu}=\frac{dv_n}{ds}\]
et on en conclut:
\[\EqKey{or-eq-1638-3}\frac{dv_n^0}{d\nu}=\frac{dv_n^1}{d\nu},\quad \frac{dv_n^0}{ds}=\frac{dv_n^1}{ds}+2\pi m'.\tag{3}\]

Cela posé, supposons que pour passer de \(z_n\) à \(z_{n+1}\) on veuille balayer un certain élément \(C_k\), et je supposerai d'abord qu'il s'agisse d'un élément holomorphe ou polaire. A l'extérieur de \(C_k\) nous aurons:
\[z_{n+1}=z_n\]
et à l'intérieur de \(C_k\):
\[\log\frac{z_{n+1}}{z_n}=\int\Sic{182}\log\frac{(x-\alpha)(A-\alpha')}{(x-\alpha')(A-\alpha)}dm'\Sic{183}.\tag{4}\]

Dans cette expression, \(x\) est la variable indépendante; \(\alpha\) est l'affixe d'un point d'une ligne de discontinuité \(L\) situé à l'intérieur de \(C_k\); \(\alpha'\) est l'affixe du point inverse de \(\alpha\) par rapport à \(C_k\), de telle façon que la circonférence de \(C_k\) ait pour équation
\[\left|\frac{x-\alpha}{x-\alpha'}\right|=\text{const.}\]

\(A\) est l'affixe d'un point quelconque de la circonférence de \(C_k\), choisi arbitrairement, mais une fois pour toutes; \(dm'\Sic{184}\) est la masse génératrice située sur l'arc infiniment petit \(ds\) de la ligne \(L\), arc dont le centre de gravité est \(\alpha\). Enfin l'intégration doit être étendue à toutes les lignes de discontinuité intérieures à \(C_k\). A cause des équations \Go{or-eq-1638-3}{(3)} nous pouvons encore écrire:
\[\log\frac{z_{n+1}}{z_n}=\int\log\frac{(x-\alpha)(A-\alpha')}{(x-\alpha')(A-\alpha)}d\left(\frac{v_n^0-v_n^1}{2\pi}\right)\tag{4 bis}\]
\(v_n^0\) et \(v_n^1\) étant les valeurs de la fonction \(v_n\) de part et d'autre de la ligne de discontinuité et dans le voisinage du point \(\alpha\) de cette ligne.

Si \(C_k\) est un élément \emph{infini}, c'est à dire comprenant la partie du plan \emph{extérieure} à la circonférence de \(C_k\), nous aurons en dehors de l'élément \(C_k\); \(y_{n+1}\Sic{185}=z_n\), et dans l'élément \(C_k\), qui est tout entier à l'extérieur de la circonférence de \(C_k\):
\NFolio{PO07a}{24}\[\log\frac{z_{n+1}}{z_n}=\int\log\frac{(x-\alpha)(A-\alpha')}{(x-\alpha')(A-\alpha)}d\left(\frac{v_n^1-v_n^0}{2\pi}\right)\tag{4 ter}\]

Si enfin \(C_k\) est un élément algébrique et si \(C_k\) est un cercle \(p^{\text{ple}}\), ou\Sic{186} aura à l'extérieur de \(C_k\): \(z_{n+1}=z_n\) et à l'intérieur de \(C_k\):
\[\log\frac{z_{n+1}}{z_n}=\int\log\frac{\left(\sqrt[p]{x}-\sqrt[p]{\alpha}\right)\left(\sqrt[p]{A}-\sqrt[p]{\alpha'}\right)}{\left(\sqrt[p]{x}-\sqrt[p]{\alpha'}\right)\left(\sqrt[p]{A}-\sqrt[p]{\alpha}\right)}d\left(\frac{v_n^0-v_n^1}{2\pi}\right)\tag{4 quater}\]

Ou\Sic{187} voit qu'à cause des points \(A\) qui peuvent être arbitrairement choisis sur la circonférence de l'élément \(C_k\), les fonctions \(z_n\) successives ne sont définies qu'à un facteur constant près de module \(1\); et encore ce facteur n'est constant que si l'on ne franchit pas une des lignes de discontinuité, mais il peut varier brusquement quand on franchit ces lignes.

Supposons un chemin ne franchissant et ne touchant aucune de ces lignes de discontinuité, c'est à dire aucune des circonférences des différents éléments, et envisageons l'intégrale:
\[\int dv_n=\int\left(\frac{du_n}{d\xi}d\eta-\frac{du_n}{d\eta}d\xi\right)\]
prise le long d'un de ces chemins. Puisque le chemin n'a aucun point commun avec aucune des lignes de discontinuité, on peut construire une aire où il n'y aura aucune ligne de discontinuité et qui contiendra notre chemin. Dans cette aire toutes les fonctions \(u_n\) sont harmoniques et on peut leur appliquer le théorème de \Name{Harnack}; donc la suite des \(\frac{du_n}{d\xi}\) et celle des \(\frac{du_n}{d\eta}\) convergent uniformément, de sorte que \(\int dv_n\) tend vers \(\int dv\).

Si nous supposons maintenant que notre chemin, tout entier contenu à l'intérieur d'un élément \(C_k\), coupe une ligne de discontinuité \(L\); le même raisonnement n'est plus immédiatement applicable. Et en effet les fonctions \(u_n\) sont bien toutes positives, croissent avec \(n\); de plus elles sont harmoniques dans l'aire envisagée, si l'on donne à \(n\) certaines valeurs en nombre infini, à savoir celles qui correspondent aux balayages successifs de l'élément \(C_k\), parce qu'après chacun de ces balayages, il n'y a plus de masses génératrices dans \(C_k\). Donc par le théorème de \Name{Harnack} le\Sic{188} suite des \(u_n\) et celle des \(\frac{du_n}{d\xi}\) convergent uniformément pourvu qu'on ne donne à \(n\) que ces valeurs particulières. Mais comme \(u_n\) croît avec \(n\), nous pouvons en conclure que la suite des \(u_n\) convergera encore uniformément pour toutes les valeurs entières de \(n\); seulement la même conclusion \NFolio{PO07a}{25}ne s'impose pas en ce qui concerne les dérivées \(\frac{du_n}{d\xi}\), qui ne vont pas nécessaire-\Sic{189} en croissant avec \(n\). Décomposons notre chemin en deux parties séparées l'une de l'autre par le point d'intersection \(P\) du chemin et de la ligne \(L\). Il suffirait de démontrer le théorème pour ces deux parties. Soit \(PM\) l'une de ces parties; si nous pouvions assigner aux dérivées de \(u_n\) une limite supérieure \(\lambda\), même au point \(P\), le théorème serait démontré. En effet, nous voulons démontrer que l'on peut prendre \(n\) assez grand pour que
\[\int\limits_{PM}(dv-dv_n)<\varepsilon\]
quel que soit \(\varepsilon\).

Pour cela nous diviserons \(PM\) en deux parties \(PN+NM\); si \(s\) est la longueur de l'arc \(PN\), et \(\lambda\) la limite supérieure dont nous venons de parler, nous aurons
\[\int\limits_{PM}\Sic{190}(dv-dv_n)<s\lambda\]
et nous pourrons prendre \(N\) assez près de \(P\) pour que \(s\lambda<\frac{\varepsilon}{2}\), et le point \(N\) une fois choisi, comme \(NM\) ne va plus jusqu'à la ligne \(L\), nous pourrions prendre \(n\) assez grand pour que
\[\int\limits_{NM}(dv-dv_n)<\frac{\varepsilon}{2}\]

Nous sommes donc conduits à chercher cette limite supérieure \(\lambda\) et pour cela à étudier la façon dont les masses se distribuent sur les lignes \(L\). Soit une masse \(m\) située á\Sic{191} l'intérieur d'un cercle \(C_k\), en \(A\); soit \(B\) un point de la circonférence \(C_k\), et \(R\) le rayon de cette circonférence, et \(O\) son centre. Balayons le cercle \(C_k\), cette masse \(m\) va se répartir sur toute la circonférence \(C_k\); soit \(\delta\) la densité de la matière ainsi répartie dans le voisinage de \(B\). On voit que \(\frac{\delta}{m}\) est une fonction des trois distances \(OA\), \(OB\), \(AB\), et que cette fonction ne devient infinie que pour \(AB=0\). Si le point \(A\) décrit une ligne de discontinuité \(L\) intérieure à \(C_k\), et si \(B\) est un point fixe de la circonférence \(C_k\) non situé sur \(L\), nous pourrons donc assigner une limite supérieure à \(\frac{\delta}{m}\).

Supposons donc que \(B\) soit un point d'une circonférence \(C_k\), mais ne soit pas à l'intersection de \(C_k\) avec une autre ligne de discontinuité; je me propose de chercher une limite supérieure de la densité de la matière attirante en ce \NFolio{PO07a}{26}point. Cette densité ne peut varier que dans deux cas: 1° quand on balaye \(C_k\). 2° quand on balaye l'un des éléments dont fait partie \(B\). Dans le \(2^{\text{d}}\) cas cette densité devient nulle. Dans le \(1^{\text{er}}\) cas une masse négative au plus égale à \(1\) en valeur absolue est répartie en différents points \(A\) de \(C_k\); on la balaye vers la circonférence de \(C_k\); les points \(A\) sont sur les lignes de discontinuité intérieures à \(C_k\), et comme le point \(B\) n'est pas sur une de ces lignes, nous pouvons assigner une limite supérieure\Sic{192} à la distance \(AB\), et par conséquent d'après ce qui précède au rapport \(\frac{\delta}{m}\), de l'accroissement \(\delta\) de densité au point \(B\), par suite du balayage d'une masse \(m\) située en \(A\), à cette masse \(m\). Nous avons ainsi une limite superieure\Sic{193} de \(\frac{\Sigma\delta}{\Sigma m}\), et comme \(\Sigma m\) est au plus égale à \(1\), nous avons une limite \(H\) de \(\Sigma\delta\), c'est à dire de l'accroissement total de la densité en \(B\) par suite du balayage de \(C_k\). \emph{Si nous supposons qu'entre deux balayages consécutifs de \(C_k\), on balaye toujours l'un des éléments dont fait partie \(B\)}, nous voyons qu'avant chaque balayage de \(C_k\), la densité en \(B\) est nulle; après ce balayage elle prend une valeur inférieure à \(H\), (limite de \(\Sigma\delta\)) et la conserve jusqu'à ce qu'on balaye un des éléments dont fait partie \(B\), elle redevient alors nulle. \emph{La densité au point \(B\) est donc limitée.}

Je dis maintenant que les dérivées \(\frac{du_n}{d\xi}\), \(\frac{du_n}{d\eta}\) sont limitées au point \(B\). Décrivons en effet autour du point \(B\) un petit cercle \(K\). Soit \(\varphi_n\) le potentiel logarithmique dû à l'attraction des masses situées à l'intérieur de \(K\) et qui sont toutes sur la circonférence de \(C_k\); les densités étant limitées, \(\varphi_n\) et ses dérivées seront limitées; la fonction \(u_n\) qui est plus petite que \(u\) est limitée. La différence \(u_n-\varphi_n\) est donc limitée à l'intérieur de \(K\) et sur la circonférence; de plus cette différence \(u_n-\varphi_n\) est harmonique à l'intérieur de \(K\); nous pouvons donc par l'application du théorème de \Name{Harnack}, trouver une limite supérieure des dérivées de \(u_n-\varphi_n\), et par conséquent de celles de \(u_n\), puisque celles de \(\varphi_n\) sont limitées.

\Right{C. Q. F. D.}
Ce qui précède ne s'appliquerait pas à un point \(B\) qui serait à l'intersection de deux lignes de discontinuité; ou\Sic{194} verrait en effet qu'en un pareil point, la densité pourrait devenir logarithmiquement infinie, (je veux dire que la densité en un point \(B'\) de \(C_k\), très voisin de \(B\) est de l'ordre de\Sic{195} logarithme de la distance \(BB'\).) Il en est de même pour les dérivées de \(u_n\). Au contraire la fonction \(u_n\) elle-même, toujours plus petite que \(u\), reste finie.

Mais nous pouvons toujours éviter de faire passer nos chemins d'intégration par ces points d'intersections des lignes de discontinuité. Le résultat resterait le \NFolio{PO07a}{27}même d'ailleurs si on les y faisait passer, car bien que \(\frac{du_n}{d\xi}\) devienne logarithmiquement infinie, l'intégrale \(\int\frac{du_n}{d\xi}d\eta\) resterait finie. Il résulte de là que l'intégrale
\[\int(dv-dv_n)\]
prise le long d'un chemin quelconque tend vers zéro quand \(n\) croît indéfiniment.

On a vu que les fonctions \(z_n\) ne sont définies qu'à un facteur constant près de module \(1\) qui peut varier brusquement quand on franchit une des lignes \(L\), ou ce qui revient au même que les fonctions \(v_n\) ne sont définies qu'à une constante près qui varie brusquement quand on franchit une des lignes \(L\). Les fonctions \(v_n\) outre les variations continues:
\[\frac{du_n}{d\xi}d\eta-\frac{du_n}{d\eta}d\xi\]
qu'elles subissent quand on décrit un chemin quelconque, subissent donc des variations brusques quand on franchit une ligne \(L\).

On peut pour achever de définir les \(v_n\), convenir que ces variations brusques en certains points de certaines lignes \(L\), doivent être nulles. Mais ces variations ne peuvent être nulles partout. Envisageons en effet les intégrales
\[\int dv,\quad \int dv_n\]
prises le long d'un chemin fermé quelconque. Elles sont égales à \(2\pi\) multiplié par la somme des masses intérieures au contour d'intégration. Pour \(v\), il ne peut y avoir que la masse \(+1\) située au point \(O\); pour \(v_n\) il peut y avoir en outre des masses négatives sur les lignes \(L\). Si donc le contour enveloppe le point \(O\), la \(1^{\text{ere}}\) intégrale sera égale à \(2\pi\) et la \(2^{\text{de}}\) généralement plus petite que \(2\pi\); si le contour n'enveloppe pas le point \(0\Sic{196}\), la \(1^{\text{ere}}\) intégrale sera égale à \(0\) et la \(2^{\text{de}}\) généralement négative.

\Head{\SecKey{4-s6}\HeadMark{4-h1656}{§ 6. Les fonctions up.n}§ 6. Les fonctions \(u_{p.n}\).}
Nous avons dit que la fonction \(u\) obtenue était indépendante de l'ordre des balayages; mais nous avons jusqu'ici supposé que ceux-ci étaient dirigés de telle façon que l'on pouvait trouver une fonction \(u_n\) \emph{dont l'indice \(n\) est un entier fini} et pour laquelle un élément quelconque aurait été balayé un nombre de fois aussi grand qu'on le veut. Nous considérions alors la série
\NFolio{PO07a}{28}\[u=u_0+(u_1-u_0)+\cdots+(u_{n+1}-u_n)+\cdots\]
comme une série ordinaire; nous pouvons aussi la traiter comme une série à double entrée.

Supposons une suite de fonctions \emph{à deux indices \(u_{np}\)}. La \(1^{\text{ere}}\) \(u_{00}\) sera celle que nous appelions jusqu'ici \(u_0\); \(u_{0.n+1}\) se déduira de \(u_{0.n}\) par le balayage d'un certain élément \(C_k\); \(u_{10}\) sera la limite de \(u_{0.n}\) pour \(n=\infty\); \(u_{1.n+1}\) se déduira de \(u_{1.n}\) par un balayage; \(u_{20}\) sera la limite de \(u_{1.n}\) pour \(n=\infty\); et ainsi de suite; \(u_{p.n+1}\) se déduira de \(u_{p.n}\) par un balayage, et \(u_{p+1.0}\) sera la limite de \(u_{p.n}\) pour \(n=\infty\). Il est clair que l'on aura:
\[u_{p+1.m}>u_{p+1.0}>u_{p.n+1}>u_{p.n}>u_{p.0}>\cdots>u_{00}>0,\]

On verrait comme plus haut que
\[u>u_{p.n}\]
ce qui montrerait que la suite des \(u_{p.n}\) quand \(n\) puis \(p\) tendent vers l'\(\infty\) a une limite \(\leqq u\); et comme cette limite est une fonction harmonique en vertu du théorème de \Name{Harnack}, elle est plus grande que les \(u_n\) que nous avions envisagés dans les § précédents. Elle est donc \(\geqq u\); elle est donc égale à \(u\); c'est toujours le raisonnement de la fin du \Go{or-4-s3}{§ 3} qui s'applique sans changement.

Nous pouvons par exemple, considérer une série de domaines
\[d_0, d_1, d_2, \ldots\]
contenus dans notre domaine \(D\), et tels que chacun d'eux soit contenu dans le suivant. De plus chacun d'eux sera formé d'un nombre fini d'éléments de \(D\). Alors nous supposerons que les balayages qui font passer de \(u_{0n}\) à \(u_{0n+1}\) ne portent que sur les éléments de \(d_0\) et de telle façon que chacun d'eux soit balayé une infinité de fois; que les balayages qui font passer de \(u_{1.n}\) à \(u_{1.n+1}\) ne portent que sur les éléments de \(d_1\) et cela de telle façon que chacun d'eux soit balayé une infinité de fois; et ainsi de suite.

Dans ces conditions, il est clair que \(u_{1.0}\) est harmonique dans tout le domaine \(d_0\), et nul (de même que toutes les fonctions \(u_{0.n}\)) en dehors de ce domaine et sur ses frontières; que \(u_{2.0}\) est harmonique dans tout le domaine \(d_1\) et nul (de même que toutes les fonctions \(u_{1.n}\)) en dehors de ce domaine \(d_1\) et sur ses frontières et ainsi de suite.

Toutes les conclusions des § précédents s'appliquent sans changement; on peut définir les fonctions \(v_{np}\) et \(z_{np}\) à l'aide des \(u_{np}\) comme on a défini les \(v_n\) et les \(z_n\) à l'aide des \(u_n\). On pourrait seulement se demander si l'on peut encore comme au § précédent limiter la densité des masses génératrices en un point \(B\), et si les conséquences déduites de cette limitation subsistent. Il faut pour cela, \NFolio{PO07a}{29}comme nous l'avons dit, que (si \(B\) est sur la circonférence de \(C_k\)) entre deux balayages consécutifs de \(C_k\), on balaye toujours l'un des éléments dont fait partie \(B\). Il est clair qu'on peut remplir cette condition pour les fonctions \(u_{0n}\) si \(B\) est à l'intérieur du domaine \(d_0\) et \emph{non pas sur sa frontière;} pour les fonctions \(u_{1.n}\) si \(B\) est à l'intérieur du domaine \(d_1\) et non par\Sic{197} sur sa frontière, et ainsi de suite. Quelle que soit donc la position de \(B\), on pourra prendre \(p\) assez grand, pour que la condition ne cesse plus d'être remplie à partir du moment où on aura formé la fonction \(u_{p.1}\). Nous pouvons donc raisonner comme au § précédent et conclure que
\[\int(dv-dv_{pn})\]
prise le long d'un chemin quelconque, tend vers zéro, quand on fait tendre \(n\) puis \(p\) vers l'infini.

Dans le mémoire cité (Bull. Soc. Math.) nous avons envisagé seulement les fonctions
\[u_{1.0}, u_{2.0}, \ldots, u_{p.0} \ldots\]
qui sont les fonctions de \Name{Green} relatives aux domaines successifs
\[d_1, d_2, \ldots, d_p\Sic{198} \ldots\]

Nous y trouvions l'avantage que la fonction \(u_{p.0}\) est harmonique à l'intérieur du domaine \(d_p\Sic{199}\), de sorte que la fonction \(z_{p.0}\) est uniforme et continue dans le domaine \(d_p\Sic{200}\), (ce qui n'arrive pas pour les fonctions \(z_n\) susceptibles comme nous l'avons vu de variations brusques.) Nous évitions ainsi en partie la discussion du § précédent; j'ai cru pourtant que cette discussion était par elle-même instructive et je n'ai pas voulu pour cette raison me servir ici du même artifice.

\Head{\SecKey{4-s7}\HeadMark{4-h1665}{§ 7. Propriétés de la fonction z}§ 7. Propriétés de la fonction \(z\).}
Faisons maintenant varier la position du point \(O\); et amenons-le en \(O'\); (le sens de cette notation \(O'\) n'est donc plus le même qu'au \Go{or-4-s3}{§ 3}; \(O\) et \(O'\) désignent simplement deux points quelconques du domaine \(D\).) On peut former deux fonctions de \Name{Green} \(u\) et \(u'\) devenant logarithmiquement infinies, l'une en \(O\), l'autre en \(O'\), et ce sont ces deux fonctions que je me propose de comparer.

Nous pourrons diriger les balayages soit comme au \Go{or-4-s3}{§ 3}, soit comme au \Go{or-4-s6}{§ 6}; nous aurons dans le premier cas une suite de fonctions \(u_n\), dans le second cas une suite de fonctions à double indice \(u_{pn}\); mais ces deux suites ont même limite. Nous désignerons par \(u'_n\), \(u'_{pn}\), \(v'_n\), \(v'_{pn}\), \(z'_n\), \(z'_{pn}\), les fonctions qui sont à \(u'\) ce que \(u_n\), \(u_{pn}\), \(v_n\), \(v_{pn}\), \(z_n\), \(z_{pn}\) sont à \(u\).

\NFolio{PO07a}{30}Considérons en particulier les fonctions \(z_{p.0}\), \(z'_{p.0}\); soit \(a_p\) la valeur de \(z_{p.0}\) en \(O'\) et \(a'_p\) celle de \(z'_{p.0}\) en \(O\). Je dis que \(z_{p.0}\) ne pourra prendre qu'une seule fois la valeur \(a_p\); prenons en effet l'intégrale:
\[\EqKey{or-eq-1668-1}\int\frac{dz_{p.0}}{z_{p.0}-a_p}\tag{1}\]
le long de la frontière du domaine \(d_{p-1}\); elle est égale à \(2i\pi\); en effet quand nous ferons le tour de cette frontière, le point \(z_{p.0}\) décrira un cercle de rayon \(1\) puisque \(u_{p.0}\) est nul sur toute cette frontière, et il le décrira une fois et une seule. En effet \(\int dv_{p.0}\) est égal à \(2\pi\), puisqu'en ce qui concerne cette fonction \(u_{p.0}\) il n'y a à l'intérieur du domaine \(d_{p-1}\) d'autre masse génératrice qu'une masse \(+1\) au point \(O\). Le point \(a_p\) est d'ailleurs à l'intérieur du cercle de rayon \(1\) décrit par le point \(z_{p.0}\); l'intégrale \Go{or-eq-1668-1}{(1)} est égale à \(2i\pi\). Or cette intégrale est égale à \(2i\pi\) multipliée par le nombre de fois que la fonction \(z_{p.0}\) prend la valeur \(a_p\) à l'intérieur de \(d_{p-1}\). Donc la fonction ne prend qu'une seule fois cette valeur.

\Right{C. Q. F. D.}
Cette démonstration ne peut donner lieu ici à aucune objection, car le domaine \(d_{p-1}\) se composant d'un nombre fini d'éléments, sa frontière se compose d'un nombre fini d'arcs de cercle; la fonction \(u_{p.0}\) peut être ainsi définie, comme l'a montré M. \Name{Schwarz}, à l'aide d'une équation différentielle linéaire à coëfficients rationnels, de la même façon que les fonctions fuchsiennes. On pourrait d'ailleurs appliquer l'un quelconque des procédés pour la démonstration complète du principe de \Name{Derichlet\Sic{201}} quand la frontière du domaine envisagé est formée de lignes analytiques, ou plus généralement quand elle a un rayon de courbure déterminé. (Cf. loco cit. American Journal pages 227, 228, 229.) Il n'y aurait rien à y changer.

Nous sommes donc certains que \(u_{p.0}\) tend bien vers \(0\) quand on se rapproche indéfiniment de la frontière de \(d_{p-1}\); et on peut appliquer les résultats obtenus plus haut, non seulement à l'intérieur, mais à la frontière de \(d_{p-1}\). On démontrerait de la même manière que \(z'_{p.0}\) ne peut prendre qu'une seule fois la valeur \(a'_p\).

Cela posé soient \(\rho_p\) et \(\varphi_p\) le module et l'argument de \(a_p\), envisageons le rapport:
\[R=z'_{p.0}\frac{\rho_pz_{p.0}-e^{i\varphi_p}}{z_{p.0}-\rho_pe^{i\varphi_p}}.\]

Je dis que ce rapport ne peut, à l'intérieur de \(d_{p-1}\), devenir ni nul, ni infini; en effet \(z'_{p.0}\) et \(z_{p.0}\) étant finis à l'intérieur de ce domaine, \(R\) ne pourrait devenir nul ou infini, que si l'on avait:

\NFolio{PO07a}{31}1° ou bien \(z'_{p.0}=0\) ce qui ne peut arriver qu'au point \(O'\).

2° ou bien \(\rho_pz_{p.0}-e^{i\varphi_p}=0\), ce qui est impossible puisque \(\rho_p<1\), \(|z_{p.0}|<1\), \(|e^{i\varphi_p}|=1\).

3° ou bien \(z_{p.0}-\rho_pe^{i\varphi_p}=0\), ou \(z_{p.0}=a_p\); ce qui a lieu en \(O'\) par l'hypothèse, et ne peut avoir lieu en aucun autre point par suite du théorème que nous venons de démontrer.

Il n'y aurait donc que pour le point \(O'\), et en ce point le numérateur et le dénominateur s'annulent et la fraction reste finie.

Donc \(\log|R|\) est une fonction harmonique à l'intérieur de \(d_{p-1}\).

De plus quand on décrit la frontière de \(d_{p-1}\), on a
\[|z_{p.0}|=|z'_{p.0}|=|R|=1\]
d'où \(\log|R|=0\); cette fonction s'annulant à la frontière du domaine et étant harmonique dans tout le domaine, doit s'annuler dans tout le domaine. Donc \(R\) est une constante dont le module est égal à \(1\).

Pour déterminer cette constante je donnerai aux fonctions leurs valeurs au point \(O\), c'est à dire:
\[z'_{p.0}=a'_p,\quad z_{p.0}=0,\quad R=\frac{a'_p}{\rho_p}.\]

\emph{On a donc entre \(z'_{p.0}\) et \(z_{p.0}\) la relation linéaire:}
\[\EqKey{or-eq-1681-2}z'_{p.0}=\frac{a'_p}{\rho_p}\frac{z_{p.0}-\rho_pe^{i\varphi_p}}{\rho_pz_{p.0}-e^{i\varphi_p}}.\tag{2}\]

Soit maintenant
\[a=\rho e^{i\varphi}\]
la valeur de \(z\) au point \(O'\), et \(a'\) la valeur de \(z'\) au point \(O\). Faisons croître \(p\) indéfiniment, \(z_{p.0}\), \(z'_{p.0}\), \(a_p\), \(\rho_p\), \(\varphi_p\), \(a'_p\) tendront vers \(z\), \(z'\), \(a\), \(\rho\), \(\varphi\), \(a'\), et à la limite la relation \Go{or-eq-1681-2}{(2)} devient
\[z'=\frac{a'}{\rho}\frac{z-\rho e^{i\varphi}}{\rho z-e^{i\varphi}}.\tag{3}\]

Donc \emph{les deux fonctions \(z\) et \(z'\) sont liées par une relation linéaire}. Ce n'est pas tout; \(z'\) ne peut s'annuler qu'une fois; à savoir au point \(O'\). Donc \(z\) ne peut prendre qu'une fois la valeur \(a\), c'est à dire la valeur qu'il prend au point \(O'\); \emph{et comme \(O'\)} est quelconque, \emph{la fonction \(z\) ne peut prendre qu'une seule fois la même valeur.}

\NFolio{PO07a}{32}\Head{\SecKey{4-s8}\HeadMark{4-h1684}{§ 8. Représentation conforme du domaine D sur un cercle}§ 8. Représentation conforme du domaine \(D\) sur un cercle.}
Résumons les résultats obtenus; nous avons vu qu'il existe une fonction analytique \(z\) du domaine \(D\), qui ne peut prendre que des valeurs de module plus petit que \(1\), et qui ne peut prendre chacune de ces valeurs qu'une seule fois, mais nous ne savons pas encore si elle peut prendre toutes ces valeurs. En d'autres termes, traçons dans le plan des \(z\) le cercle \(K\), de centre \(O\) et de rayon \(1\). Nous aurons une représentation conforme du cercle \(K\) sur le domaine \(D\), de telle façon qu'à tout point de \(D\) corresponde un point de \(K\) et un seul, et qu'à tout point de \(K\) ne puisse correspondre plus d'un point de \(D\). Mais nous ne savons pas encore si à tout point de \(K\) correspond un point de \(D\). C'est ce dernier point qu'il s'agit d'établir.

Nous serons donc amenés à distinguer dans \(K\) deux ensembles de points: 1° l'ensemble \(E\) des points de \(K\) auxquels correspond un point de \(D\). 2° l'ensemble \(E_1\) des points de \(K\) auxquels ne correspond aucun point de \(D\). Je me propose de démontrer que l'ensemble \(E\) comprend tout l'intérieur de \(K\) et que l'ensemble \(E_1\) se réduit à la circonférence de \(K\).

Observons d'abord que autour de tout point de \(E\) on peut décrire un cercle de rayon assez petit pour que tous les points intérieurs à ce cercle appartiennent également à \(E\), et en effet la fonction \(z\) étant analytique, à toute aire de \(D\) correspondra une aire de \(K\). L'ensemble \(E\) ne contient donc pas de points isolés, et est contenu dans son propre dérivé \(E'\). En revanche \(E'\) contiendra des points qui n'appartiendront pas à \(E\) et qui représenteront la \emph{frontière} de \(E\).

Aux différents éléments \(C_k\) de \(D\) correspondront des aires \(\gamma_k\) du cercle \(K\); toutes ces aires feront partie de \(E\). Deux de ces aires ne pourront avoir de points communs que si elles correspondent à deux éléments \emph{contigus} de \(D\), c'est à dire à deux éléments tels que certains points de l'un soient identiques à certains points de l'autre puisqu'à un point de \(K\) ne peut correspondre qu'un seul point de \(D\) (Cf. \Go{or-4-s2}{§ 2}.) Je remarque d'autre part que l'ensemble \(E\) est \emph{simplement connexe}, je veux dire par là que si une courbe fermée fait partie de \(E\), tous les points intérieurs à cette courbe feront également partie de \(E\). Cela résulte de ce fait que le domaine \(D\) est lui-même simplement connexe.

Si alors tous les points d'une courbe fermée \(C\) font partie de \(E\), c'est à dire ont leurs images sur \(D\), l'ensemble de ces images formeront aussi une courbe fermée. \(D\) étant simplement connexe, cette courbe enfermera une aire faisant partie de \(D\). Les images sur \(K\) des différents points de cette aire, formeront à leur tour une aire qui ne sera autre chose que l'aire limitée par \(C\).

\NFolio{PO07a}{33}Si \(C\) est une circonférence de centre \(O\), il n'y aura à l'intérieur de cette circonférence aucun point de \(E_1\); si donc il n'y a pas de points de \(E_1\) dont la distance à \(O\) soit égale à \(a\), il n'y en aura pas non plus dont la distance soit plus petite que \(a\).

Cela posé, nous allons donner de notre proposition une première démonstration fondée sur la méthode de \Name{Osgood}.

Soit \(q\) un point quelconque de la frontière de \(E\), soient \(q_1\) et \(q_2\) deux autres points de \(E_1\) d'ailleurs quelconques. Construisons une fonction fuchsienne:
\[\varphi(w)\]
définie de la façon suivante: 1° elle ne devra prendre aucune des trois valeurs
\[q, q_1, q_2.\]

2° le polygone générateur aura tous ses sommets sur le cercle fondamental (c'est à dire qu'il sera de la \(3^{\text{e}}\Sic{202}\) famille); ce sera un quadrilatère dont les côtés seront conjugués deux à deux, de façon que deux côtés conjuguées\Sic{203} soient adjacents (c'est à dire qu'il sera de genre \(0\)); quant\Sic{204} \(w\) se rapprochera de l'un des quatre sommets, \(\varphi(w)\) tendra vers respectivement \(q\), \(q_1\), \(q_2\) ou \(q_1\), (de sorte que notre fonction \(\varphi(w)\) sera liée à la fonction modulaire par une relation linéaire simple.)

3° de plus on aura
\[\varphi(0)=0.\]

Posons alors:
\[z=\varphi(w)\]
on voit que \(w\) est une fonction multiforme de \(z\) et qui ne peut prendre que des valeurs dont le module est plus petit que \(1\). Quand \(z\) tend vers \(q\) le module de toutes les déterminations de \(w\) tend vers l'unité, je précise: si parmi toutes les déterminations de \(w\), celle dont le module est le plus petit est \(w_0\), le module \(|w_0|\) est plus grand qu'une fonction \(\theta(|z-q|)\) qui tend vers l'unité quand \(|z-q|\) tend vers zéro.

J'observe de plus qu'\emph{à l'intérieur de \(\mathbf{E}\)} la fonction \(w\) peut être regardée comme uniforme. En effet, cet ensemble \(\mathbf{E}\) étant simplement connexe, une courbe fermée tracée sur \(E\) ne peut contenir à son intérieur que des points de \(E\); elle ne peut donc contenir aucun des 3 points singuliers \(q\), \(q_1\), \(q_2\). Nous choisirons la détermination de \(w\) qui s'annule pour \(z=0\).

Posons alors
\[t=\log\left|\frac{1}{w}\right|\]
cette fonction \(t\) sera harmonique dans \(E\) sauf en \(O\) où elle devient logarithmiquement infinie; de plus elle est toujours positive.

\NFolio{PO07a}{34}Comparons-la à une des fonctions \(u_n\); ces fonctions, harmoniques dans \(D\), le seront aussi sur \(K\), puisque la représentation de \(D\) sur \(K\) est conforme. Il n'y aura d'exception que pour le point \(O\) où ces fonctions deviendront logarithmiquement infinies et pour les lignes correspondant aux lignes de discontinuité \(L\) des § précédents et qui en sont l'image sur \(K\); dans le voisinage de ces lignes que nous appellerons \(l\), les fonctions \(u_n\) se comportent comme des potentiels logarithmiques engendrés par des masses \emph{négatives} répandues sur ces lignes.

La différence \(t-u_n\) sera donc une fonction harmonique, (même au point \(O\)) sauf sur les lignes \(l\) où elle se comportera comme un potentiel logarithmique engendré par des masses \emph{positives} répandues sur ces lignes; elle pourra donc avoir des \emph{maxima}, mais pas de minima.

Sois\Sic{205} alors \(e_n\) l'ensemble des points appartenant aux divers éléments que l'on a dû successivement balayer pour obtenir \(u_n\); sur la frontière de \(e_n\) et en dehors de \(e_n\), on a:
\[t>0,\quad u_n=0,\quad t-u_n>0\]
on aura donc aussi à l'intérieur de \(e_n\) (où il ne peut pas y avoir de minima):
\[t-u_n>0\quad t>u_n\]
et comme cela a lieu quel que soit \(n\), on a dans \(E\), à la limite.
\[t\geqq u.\]

Mais nous pouvons trouver une suite de points
\[m_1, m_2, \ldots, m_h, \ldots\]
qui appartiennent à \(E\) et qui se rapprochent indéfiniment de \(q\), puisque \(q\) fait partie de \(E'\). Si
\[\lim m_h=q,\quad \lim\theta(|m_h-q|)=1.\]

Soient \(t_h\) et \(w_h\) les valeurs de \(t\) et de \(w\) correspondant à \(m_h\), on aura
\[|w_h|>\theta(|m_h-q|),\quad \lim|w_h|=1,\quad \lim t_h=0.\]

Or \(u=\log\left|\frac{1}{z}\right|\) et se réduit à \(\log\left|\frac{1}{m_h}\right|\) pour \(z=m_h\). L'inégalité \(t>u\) nous donne donc
\[t_h>\log\left|\frac{1}{m_h}\right|>0.\]

On a donc
\[\lim\log\left|\frac{1}{m_h}\right|=0\] \NFolio{PO07a}{35}et à la limite
\[\log\left|\frac{1}{q}\right|=0,\quad |q|=1.\]

Le point \(q\) est donc sur la circonférence du cercle \(K\), et comme \(q\) est quelconque, tous les points de la frontière sont sur cette circonférence, c'est à dire que \(\mathbf{E}\) comprend tous les points intérieurs à \(\mathbf{K}\).

\Right{C. Q. F. D.}
Nous allons donner de la même proposition une seconde démonstration.

Remarquons d'abord que les \(u_n\) considérées comme fonctions de \(z\) vont se comporter comme des potentiels logarithmiques; et \emph{les masses génératrices seront les mêmes que les masses correspondantes, quand on regardait les \(u_n\) comme fonctions de \(x=\xi+i\eta\)}. Je ne veux pas dire que les \emph{densités} restent les mêmes, parce que les aires et les longueurs sur \(K\) ne sont pas égales aux aires et aux longueurs sur \(D\); mais dans deux aires, ou dans deux arcs correspondants, les quantités totales de matière attirante sont les mêmes. Je fais en passant cette remarque bien qu'elle ne doive jouer aucun rôle essentiel dans la démonstration qui va suivre, parce qu'elle découle immédiatement des propriétés de la représentation conforme.

Nous allons nous appuyer sur l'un des théorèmes de \Name{Green}, qui est le suivant. Soient \(V\) et \(V'\) deux potentiels par exemple logarithmiques, on aura l'identité:
\[\EqKey{or-eq-1709-1}\sum mV'=\sum m'V\tag{1}\]
les masses \(m\) sont celles qui engendrent le potentiel \(V\), et chacune d'elles doit être multipliée par la valeur de \(V'\) au point occupé par cette masse. De même les masses \(m'\) sont celles qui engendrent \(V'\), chacune d'elles doit être multipliée par la valeur correspondante de \(V\).

Nous allons appliquer ce théorème:

1°. A la fonction \(u\) regardée comme fonction de \(z\), c'est un potentiel logarithmique engendré par une masse \(+1\) située au point \(0\Sic{206}\), et par des masses négatives \(-m\) réparties sur la circonférence de \(K\).

2°. A la fonction \(u_n\) regardée comme fonction de \(z\), c'est un potentiel logarithmique engendré par une masse \(+1\) située au point \(0\Sic{207}\), et par des masses négatives \(-m_n\) réparties sur les lignes de discontinuité \(l\).

\(3_0\Sic{208}\). A un potentiel auxiliaire \(w\) que nous allons définir.

Soit
\[|z|=r=e^{-u}.\]

Soit \(W\) un potentiel logarithmique, dû à des masses \(\mu\), toutes positives et toutes situées à l'intérieur de \(K\) et au sujet desquelles je suppose:

\NFolio{PO07a}{36}1° que la somme des masses \(\mu\) contenues entre les deux circonférences concentriques à \(K\) et de rayons \(r'\) et \(r'+dr'\), que cette somme, dis-je, est égale à \(h'dr'\), \(h'\) étant une fonction quelconque de \(r'\), positive et finie.

2° que si sur la circonférence de rayon \(r'\), il y a des points de \(E_1\), toutes les masses \(\mu\) qui se trouvent sur cette circonférence, sont sur \(E_1\).

Si alors \(r'\) et \(\theta'\) sont les coordonnées polaires de la masse attirante \(\mu\); si \(r=e^{-u}\), \(\theta=-v\) sont celles du point attiré, on aura:
\[W=\sum\mu\log\frac{1}{\sqrt{r^2+r'^2-2rr'\cos(\theta-\theta')}}.\]

Soit \(W'\) le potentiel que l'on déduit de \(W\) en \emph{balayant} le cercle \(K\); il est dû à des masses positives \(\mu'\) situées sur la circonférence de \(K\), et il est égal à \(W\) en dehors de \(K\) et sur la circonférence de \(K\). Posons enfin
\[w=W-W'.\]

La\Sic{209} potentiel \(w\) est alors dû aux masses \(\mu\) et \(-\mu'\); il est égal à zéro hors de \(K\) et sur la circonférence de \(K\). A l'intérieur de \(K\) on a:
\[w=\sum\mu\log\sqrt{\frac{r^2r'^2+1-2rr'\cos(\theta-\theta')}{r^2+r'^2-2rr'\cos(\theta-\theta')}}>0.\]

Le radical du second membre, quand on fait varier \(\theta-\theta'\), atteint son maximum pour \(\theta-\theta'=0\) et cela quels que soient \(r\) et \(r'\) (qui sont \(<1\)). On a donc:
\[w<\sum\mu\log\frac{1-rr'}{|r-r'|}=\int\limits_{0}^{1}h'dr'\log\frac{1-rr'}{|r-r'|}.\]

On voit aisément que le dernier membre est toujours fini et positif; qu'il s'annule pour \(r=1\) et \emph{que si \(h'\) s'annule pour \(r'=1\)}, si par exemple \(h'=1-r'\), il s'annule comme \(u\) de sorte que le rapport de \(w\) à \(u\) reste fini. On peut donc trouver une quantité positive \(\lambda\) telle que
\[\EqKey{or-eq-1722-2}w<\lambda u.\tag{2}\]

La formule \Go{or-eq-1709-1}{(1)} appliquée à \(u\) et à \(u_n\) nous donne:
\[(u-u_n)_0=\sum m_nu-\sum mu_n.\]

Le \(1^{\text{er}}\) membre représente la valeur de \(u-u_n\) au point \(O\) où sont les deux masses \(+1\); dans le second membre, il faut donner à \(u\) les valeurs correspondant aux diverses masses \(m_n\) et à \(u_n\) les valeurs correspondant aux diverses masses \(m\). \NFolio{PO07a}{37}Mais ces dernières masses sont toutes sur \(K\) et sur cette circonférence \(u_n\) est nul. Nous pouvons donc écrire:
\[\EqKey{or-eq-1724-3}(u-u_n)_0=\sum m_nu.\tag{3}\]

Appliquons maintenant le théorème de \Name{Green} à \(u\) et à \(w\), il viendra:
\[w_0-\sum mw=\sum\mu u-\sum\mu'u,\tag{4}\]
\(w_0\) étant la valeur de \(w\) en \(0\Sic{210}\). De même en l'appliquant à \(u_n\) et à \(w\):
\[w_0-\sum m_nw=\sum\mu u_n-\sum\mu'u_n.\tag{5}\]

Toutes les masses \(\mu'\) sont sur la circonférence \(K\) de même que toutes les masses \(m\), or sur \(K\) on a:
\[w=u=u_n=0.\]

Nos équations peuvent donc s'écrire:
\[w_0=\sum\mu u\tag{4 bis}\]
\[w_0-\sum m_nw=\sum\mu u_n\tag{5 bis}\]
ou en retranchant, et tenant compte de \Go{or-eq-1722-2}{(2)}
\[\sum\mu(u-u_n)=\sum m_nw<\lambda\sum m_nu\]
ou en vertu de \Go{or-eq-1724-3}{(3)}
\[\sum\mu(u-u_n)<\lambda(u-u_n)_0\tag{6}\]
la différence \(u-u_n\) est toujours positive; mais sur les points de \(E_1\) on a \(u_n=0\); de sorte que si sur la circonférence de rayon \(r'\), il y a des points de \(E_1\), comme toutes les masses \(\mu\) de cette circonférence seront en ces points, la valeur correspondante de \(u-u_n\) sera:
\[u=\log\frac{1}{r'}.\]

On aura donc
\[\sum\mu(u-u_n)>\int\limits_{\alpha}^{1}h'dr'\log\frac{1}{r'}.\tag{7}\]
\(\alpha\) étant la plus courte distance du point \(O\) à l'ensemble \(E_1\); car s'il y a des points de \(E_1\) pour \(r'=\alpha\), il y en aura, comme nous l'avons montré plus haut pour \(r'>\alpha\). On a donc
\[\int\limits_{\alpha}^{1}h'dr'\log\frac{1}{r'}<\lambda(u-u_n)_0.\]

\NFolio{PO07a}{38}Quand \(n\) croît indéfinement\Sic{211} la différence \((u-u_n)_0\) tend vers zéro; il en est donc de même du \(1^{\text{er}}\) membre, ce qui veut dire que \(\alpha\) tend vers \(1\); on a donc
\[\alpha=1,\]
ce qui veut dire que l'ensemble \(E_1\) se réduit à la circonférence \(K\).

\Right{C. Q. F. D.}
\Head{\SecKey{4-s9}\HeadMark{4-h1731}{§ 9. Propriétés des fonctions uniformisantes}§ 9. Propriétés des fonctions uniformisantes.}
Considérons un système quelconque
\[y_1, y_2, \ldots\tag{1}\]
de fonctions multiformes de \(x\). Nous avons vu au \Go{or-4-s4}{§ 4} que si \(D\) est le domaine principal de ce système, on peut toujours trouver un domaine \(D'\) régulièrement multiple de \(D\), et simplement connexe, pour lequel la fonction de \Name{Green} \(u\) existe.

Ce domaine \(D'\) étant simplement connexe, les \Go{or-4-s5}{§ 5} et \Go{or-4-s8}{8} nous apprendront qu'on peut déduire de \(u\) une fonction \(z\); que si dans le plan des \(z\) on trace le cercle \(K\) de centre \(O\) et de rayon \(1\); à tout point de \(K\) correspond un point de \(D'\) et un seul, et réciproquement. Donc
\[y_1, y_2, \ldots, x\]
\emph{sont des fonctions uniformes de \(z\), \(x=\psi(z)\), \(y_i=\theta_i(z)\).}

J'ajoute qu'à tout point pour lequel les fonctions \(y_1\), \(y_2\), \(\ldots\), existent toutes, correspondra un point intérieur à \(K\), et non pas un point situé sur la circonférence de \(K\). Il suffit pour obtenir ce résultat de choisir convenablement la fonction fuchsienne auxiliaire du \Go{or-4-s4}{§ 4} et d'admettre les éléments algébriques. \emph{Il n'y a pas d'Ausnahmsstellen.}

Cherchons maintenant les propriétés de ces fonctions uniformes de \(z\),
\[x=\psi(z),\quad y_i=\theta_i(z).\]

Nous avons dit que \(D'\) était régulièrement multiple de \(D\); cela veut dire qu'à tout point \(M\) de \(D\); correspondent divers points
\[M_1, M_2, \ldots\]
de \(D'\); si de plus le point \(M\) varie sur \(D\) d'une manière continue, il en sera de même des points \(M_1\), \(M_2\), \(\ldots\), sur \(D'\). Si \(M\) décrit une courbe fermée infiniment petite, il en sera de même de \(M_1\), \(M_2\), \(\ldots\), mais cela ne sera plus vrai en général si la courbe fermée décrite par \(M\) n'est pas infiniment petite.

Je dis maintenant que si \(M_1\) décrit une courbe fermée finie, il en sera de même de \(M_2\). Cela tient à ce que le domaine \(D'\) est simplement connexe. Soit en effet \(C\) la courbe fermée décrite par \(M_1\), elle limitera une certaine aire située \NFolio{PO07a}{39}sur \(D'\). Décomposons cette aire en une infinité d'aires infiniment petites. Quand \(M_1\) décrira le contour d'une de ces aires partielles, \(M_2\) reviendra à sa valeur initiale et décrira une courbe fermée. Il devra donc en être de même quand \(M_1\) décrira le contour de l'aire totale.

Donc \(M_2\) est fonction \emph{uniforme} de \(M_1\) et réciproquement. Soit
\[M_2=\Omega(M_1)\]
la fonction ainsi définie; si \(A\) est une courbe, ou une aire décrite par le point \(M_1\) alors \(\Omega(A)\) sera la courbe ou l'aire correspondante décrite par \(M_2\). Par exemple cette aire \(A\) peut-être\Sic{212} un des éléments du domaine \(D'\) et alors \(\Omega(A)\) sera un autre élément de \(D'\).

Cela posé considérons les fonctions
\[u_0, u_1, u_2, \ldots, u_n, \ldots\]
formées en partant du point \(O\) et en balayant successivement les éléments
\[C_1, C_2, \ldots, C_n, \ldots\]
du domaine \(D'\).

Formons ensuite les fonctions
\[u'_0, u'_1, u'_2, \ldots, u'_n, \ldots\]
en partant du point \(\Omega(0\Sic{213})\) et en balayant successivement les éléments
\[\Omega(C_1), \Omega(C_2), \ldots, \Omega(C_n), \ldots\]
du domaine \(D'\).

Les éléments correspondants \(C_n\), et \(\Omega(C_n)\) coïncident an\Sic{214} point de vue géométrique, de même que les points \(O\) et \(\Omega(O)\); les opérations donneront donc les mêmes résultats et on aura, pour un point \(M_1\) quelconque du domaine \(D'\)
\[u'_n[\Omega(M_1)]=u_n[M_1]\]
et à la limite:
\[u'[\Omega(M_1)]=u[M_1]\]
en appelant \(u'\) et \(u\) les limites des deux suites \(u'_n\) et \(u_n\).

Or \(u'\) et \(u\) sont les fonctons\Sic{215} de \Name{Green} formées respectivement en partant des deux points \(\Omega(O)\) et \(O\); à l'aide de ces deux fonctions on peut former les deux fonctions \(z\) et \(z'\) par les procédés du \Go{or-4-s5}{§ 5}. Nous avons vu au \Go{or-4-s7}{§ 7} que ces deux fonctions sont liées par une relation linéaire. Donc les valeurs de \(z\) qui correspondent aux deux points
\[M_1, \Omega(M_1)\]
sont liées par une relation linéaire. Mais ces deux points correspondent à un \NFolio{PO07a}{40}même point \(M\) du domaine \(D\), et par conséquent aux mêmes valeurs des fonctions:
\[y_i=\theta_i(z)\quad x=\psi(z).\]

Donc ces fonctions \(\psi(z)\) et \(\theta_i(z)\) ne sont pas altérées par certaines relations linéaires. Ces relations linéaires sont généralement en nombre infini, parce que les points de \(D'\) qui correspondent à un même point de \(D\) sont généralement en nombre infini. Elles forment naturellement un groupe; enfin de même que les substitutions des groupes fuchsiens elles n'altèrent pas la circonférence \(K\). Ce groupe tout à fait analogue aux groupes fuchsiens peut s'appeler \emph{fuchsoïde; ainsi nos fonctions \(\psi(z)\), \(\theta_i(z)\) ne sont pas altérées par les substitutions linéaires d'un groupe fuchsoïde.}

\Head{\SecKey{4-s10}\HeadMark{4-h1744}{§ 10. Relations entre les fonctions de Green}§ 10. Relations entre les fonctions de Green.}
Comparons maintenant les fonctions \(u_n\) relatives au domaine \(D\), et celles qui sont relatives au domaine \(D'\), régulièrement multiple de \(D\).

Soit \(M\) un point de \(D\) et
\[\Omega_1(M), \Omega_2(M), \ldots\]
les points correspondants de \(D'\); les fonctions \(\Omega_1\), \(\Omega_2\), \(\ldots\) sont continues, mais il peut se faire qu'elles s'échangent les unes avec les autres quand \(M\) décrit une courbe fermée sur \(D\).

Considérons la suite des fonctions
\[u_0^{(1)}, u_1^{(1)}, \ldots, u_n^{(1)}, \ldots\]
relatives au domaine \(D'\) et obtenues en partant du point \(\Omega_1(O)\) et en balayant successivement les éléments
\[\Omega_1(C_1), \Omega_1(C_2), \ldots, \Omega_1(C_n), \ldots\]

Considérons de même la suite des fonctions
\[u_0^{(k)}, u_1^{(k)}, \ldots, u_n^{(k)}, \ldots\]
relatives au domaine \(D'\) et obtenues en partant de \(\Omega_k(O)\) et balayant successivement
\[\Omega_k(C_1), \Omega_k(C_2), \ldots, \Omega_k(C_n), \ldots\]

D'après le § précédent on aura, pour un point \(M\) quelconque.
\[u_n^{(k)}[\Omega_k(M)]=u_n^1\Sic{216}[\Omega_1(M)].\]

Considérons enfin les fonctions:
\[U_0, U_1, \ldots, U_n, \ldots\] \NFolio{PO07a}{41}relatives au domaine \(D\) et obtenues en partant du point \(O\) et balayant successivement les éléments suivants de \(D\):
\[C_1, C_2, \ldots, C_n, \ldots\]

Je désignerai par \(C_0\) l'élément de \(D\) dont fait partie le point \(0\Sic{217}\). Alors le point \(\Omega_k(O)\) fera partie des éléments \(\Omega_k(C_0)\). Les différents éléments \(\Omega_k(C_0)\) n'ont aucun point commun.

Supposons en effet que deux éléments \(\Omega_i(C_0)\) et \(\Omega_k(C_0)\) aient un point identique, tous leurs points qui ont mêmes coordonnées devront être identiques, d'après l'une des conditions énoncées au \Go{or-4-s2}{§ 2}. Or ces deux éléments coïncident au point de vue géométrique, donc tous les points correspondants de ces deux éléments devraient être identiques; si ensuite \(\Omega_i(C_1)\) est contigu à \(\Omega_i(C_0)\), \(\Omega_k(C_1)\) est contigu à \(\Omega_k(C_0)\); les deux éléments \(\Omega_i(C_1)\) et \(\Omega_k(C_1)\) auraient donc des points identiques, et il s'ensuivrait, comme pour \(\Omega_i(C_0)\) et \(\Omega_k(C_0)\), que ces deux éléments devraient être identiques; on verrait alors de proche en proche, que quel que soit le point \(M\), \(\Omega_i(M)\) serait identique à \(\Omega_k(M)\).

Nous devons donc admettre que les deux éléments \(\Omega_i(C_0)\) et \(\Omega_k(C_0)\) ne peuvent avoir aucun point commun, et il en serait de même évidemment pour les deux éléments \(\Omega_i(C_n)\) et \(\Omega_k(C_n)\).

Cela posé, je me propose de démontrer que l'on a en un point quelconque du domaine \(D'\)
\[U_n=\sum\nolimits_{k}u_n^{(k)}\tag{1}\]
et d'abord que
\[U_0=\sum\nolimits_{k}u_0^{(k)}.\]

Considérons un point \(M\) quelconque de \(D'\); s'il n'appartient à aucun des \(\Omega_k(C_0)\) on aura:
\[U_0=u_0^{(k)}=0.\]

S'il appartient à l'un des \(\Omega_k(C_0)\), il ne pourra appartenir à aucun des \(\Omega_i(C_0)\), on aura donc:
\[u_0^{(i)}=0\quad (\text{si }i\gtreqless k)\]
et d'ailleurs, d'après la façon dont les fonctions \(u_0\) sont formées:
\[U_0=u_0^{(k)}.\]

On aura donc dans tous les cas
\[U_0=\sum\nolimits_{k}u_0^{(k)}.\]

Je dis maintenant que si
\[\EqKey{or-eq-1758-2}U_{n-1}=\sum\nolimits_{k}u_{n-1}^{(k)}\tag{2}\] \NFolio{PO07a}{42}on aura également
\[U_n=\sum\nolimits_{k}u_n^{(k)}.\]

En effet si le point \(M\) n'appartient à aucun des \(\Omega_k(C_n)\) c'est à dire à l'un des éléments que l'on balaye pour passer des fonctions d'indice \(n-1\) aux fonctions d'indice \(n\), on aura:
\[U_n=U_{n-1}\quad u_n^{(k)}=u_{n-1}^{(k)}.\]

Si \(M\) appartient à l'un des \(\Omega_k(C_n)\), il n'appartiendra à aucun autre des \(\Omega_i(C_n)\); Les masses génératrices de la fonction \(U_{n-1}\), s'obtiendront en ajoutant entre elles toutes les masses génératrices des fonctions \(u_{n-1}^{(k)}\), en vertu de l'équation \Go{or-eq-1758-2}{(2)} et de la définition de ces masses génératrices. En balayant toutes ces masses on aura donc:
\[U_n-U_{n-1}=\sum(u_n^{(k)}-u_{n-1}^{(k)}).\]

\Right{C. Q. F. D.}
Qu'arrive-t-il maintenant quand \(n\) croît indéfiniment; \(u_n^{(k)}\) tend vers une limite \(u^{(k)}\) que nous supposons finie, et \(U_n\) tend vers une limite \(U\) qui peut être infinie. On a donc:
\[U=U_0+\sum\nolimits_{n}(U_n-U_{n-1})=\sum\nolimits_{k}u_0^{(k)}+\sum\nolimits_{n}\sum\nolimits_{k}(u_n^{(k)}-u_{n-1}^{(k)}).\]

Il faut ici sommer d'abord par rapport à \(k\), puis par rapport à \(n\), mais comme les termes de ces séries sont essentiellement positifs, on peut en intervertir l'ordre et écrire:
\[U=\sum\nolimits_{k}u_0^{(k)}+\sum\nolimits_{k}\sum\nolimits_{n}(u_n^{(k)}-u_{n-1}^{(k)})=\sum\nolimits_{k}u^{(k)}.\]

Donc la condition nécessaire et suffisante pour que la fonction de \Name{Green} existe pour le domaine \(D\), c'est à dire pour que la suite des \(U_n\) ait une limite finie c'est que la série \(\sum\nolimits_{k}u^k\Sic{218}\) converge.

Si cette condition est remplie, nous voyons que les fonctions \(U\) et \(u^k\Sic{219}\) étant harmoniques et positives, on aura également, par le théorème de \Name{Harnack}
\[\frac{dU}{d\xi}=\sum\frac{du^{(k)}}{d\xi},\quad \frac{dU}{d\eta}=\sum\frac{du^{(k)}}{d\eta},\]
et par conséquent:
\[V=\sum v^{(k)};\quad Z=\prod z^{(k)}\]
\(v^{(k)}\), \(z^{(k)}\), \(V\), \(Z\) étant formées avec \(u^{(k)}\), \(U\), comme \(v\) et \(z\) l'ont été avec \(u\) au \Go{or-4-s5}{§ 5}; (la lettre \(\Pi\) représente un produit infini).

Mais les variables \(z^{(k)}\) sont liées entre elles par les relations linéaires, qui forment le groupe fuchsoïde du § précédent. \emph{On prendra donc les diverses transformées \NFolio{PO07a}{43}de \(z\) par les substitutions linéaires de ce groupe fuchsoïde, on en fera le produit; si ce produit converge c'est que la fonction de Green existe pour le domaine \(D\) et ce produit est précisément la fonction \(Z\) déduite de cette fonction de Green \(U\) par les procédés du \Go{or-4-s5}{§ 5}.}

\Head{\SecKey{4-s11}\HeadMark{4-h1767}{§ 11. Propriétés du groupe fuchsoïde}§ 11. Propriétés du groupe fuchsoïde.}
Soit
\[\left(z,\frac{\alpha_iz+\beta_i}{\gamma_iz+\delta_i}\right)\]
la substitution la plus générale de notre groupe fuchsoïde. Désignons par \(u(D, O)\) la fonction de \Name{Green} relative au domaine \(D\) et qui devient infinie au point \(O\). De cette façon; les fonctions
\[u^{(k)}, U\]
du § précédent seront désignées par
\[u[D', \Omega_k(O)],\quad u(D, O).\]

Nous désignerons par \(z(D, O)\) la fonction déduite de \(u(D, O)\) comme \(z\) a été déduit de \(u\) au paragraphe 5.

Nous désignerons simplement par \(z\) la fonction \(z[D', \Omega_1(0\Sic{220})]\) et ce sera notre nouvelle variable indépendante. Nous aurons alors:
\[z[D', \Omega_k(O)]=\frac{\alpha_kz+\beta_k}{\gamma_kz+\delta_k}.\]
le second membre correspondant à l'une des substitutions du groupe fuchsoïde; d'après cela, on devra avoir \(\alpha_1=\delta_1=1\), \(\beta_1=\gamma_1=0\), de sorte que l'indice \(1\) correspondra à la substitution identique.

On aura alors, d'après le § précédent:
\[z(D, O)=\prod\frac{\alpha_kz+\beta_k}{\gamma_kz+\delta_k}.\tag{1}\]

Soit maintenant \(\Omega_1(O')\) un autre point quelconque de \(D'\), on aura d'après le \Go{or-4-s7}{§ 7}
\[z[D', \Omega_1(O')]=\frac{az+b}{cz+d}\]
\(a\), \(b\), \(c\), \(d\) étant des constantes; on en conclut
\[z[D', \Omega_k(O')]=\frac{a(\alpha_kz+\beta_k)+b(\gamma_kz+\delta_k)}{c(\alpha_kz+\beta_k)+d(\gamma_kz+\delta_k)}\]
et on trouvera encore:
\NFolio{PO07a}{44}\[z(D, O')=\prod z[D', \Omega_k(O')]=\prod\frac{a(\alpha_kz+\beta_k)+b(\gamma_kz+\delta_k)}{c(\alpha_kz+\beta_k)+d(\gamma_kz+\delta_k)}.\tag{2}\]

Il s'agit donc de savoir si la somme
\[u(D, O)=\sum\Sic{221}\log\left|\frac{\alpha_kz+\beta_k}{\gamma_kz+\delta_k}\right|\]
converge, c'est à dire si la fonction de \Name{Green} existe pour le domaine \(D\).

Or en vertu d'un théorème bien connu la condition nécessaire et suffisante pour que cette série
\[\sum\log\left|\frac{\alpha z+\beta}{\gamma z+\delta}\right|\]
converge, c'est que la série
\[\sum\left(1-\left|\frac{\alpha z+\beta}{\gamma z+\delta}\right|\right)\]
converge absolument, ou encore que la série:
\[\sum\left(1-\left|\frac{\alpha z+\beta}{\gamma z+\delta}\right|^2\right)\]
converge ou encore qu'il en soit ainsi de la série:
\[\sum\left[1-\frac{(\alpha z+\beta)(\gamma z'+\delta)}{(\gamma z+\delta)(\alpha z'+\beta)}\right]\]
en désignant par \(z'\) une quantité qui a même argument que \(z\) et même module que \(\frac{1}{z}\); et en effet
\[\frac{\alpha z+\beta}{\gamma z+\delta},\quad \frac{\gamma z'+\delta}{\alpha z'+\beta}\]
sont imaginaires conjuguées. Or cela peut s'écrire (en tenant compte de \(\alpha\delta-\beta\gamma=1\));
\[\sum\frac{z-z'}{(\gamma z+\delta)(\alpha z'+\beta)}\Sic{222}.\]

Il est aisé de voir que pour les termes d'ordre élevé, pour lesquels \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) ont de très grandes valeurs, \(|\alpha z'+\beta|\) est sensiblement égal à \(|\gamma z'+\delta|\) et à \(|\gamma z+\delta|\).

\emph{Ainsi la condition nécessaire et suffisante pour que la fonction de Green existe c'est que la série:}
\[\sum\frac{1}{|\gamma z+\delta|^2}\]
\emph{converge.}

\NFolio{PO07a}{45}Reportons-nous au premier chapitre de mon mémoire sur les fonctions fuchsiennes et rappelons un des modes de raisonnement que nous y avons employés; soit \(S\) une petite aire enveloppant le point \(z\), et soit \(S_k\) (loco citato) ce que devient cette aire quand on change \(z\) en \(\frac{\alpha_kz+\beta_k}{\gamma_kz+\delta_k}\). Nous avons vu que ces aires sont entre elles comme les quantités
\[\frac{1}{|\gamma_kz+\delta_k|^4}\]
et comme la série \(\sum S_k\) converge certainement, puisque la somme de toutes ces aires est toujours plus petite que le cercle fondamental, nous en avons conclu que la série
\[\sum\frac{1}{|\gamma z+\delta|^4}\]
converge toujours, ce qui est le fondement de la théorie des fonctions thétafuchsiennes.

Dans le cas qui nous occupe, nous pouvons en tirer la conclusion suivante: \emph{La condition nécessaire et suffisante pour que la fonction de Green existe pour le domaine \(D\), c'est que la série}
\[\sum\sqrt{S_k}\]
\emph{converge.}

Si cette condition est remplie, et si \(D\) est simplement connexe, il existe une fonction \(Z\) qui prend aux différents points du domaine \(D\) toutes les valeurs intérieures au cercle de rayon \(1\) et ne prend chacune d'elles qu'une fois. Elle permet la représentation conforme du domaine \(D\) sur un cercle. Elle n'est pas alterée\Sic{223} par les substitutions du groupe fuchsoïde.

Si cette condition est remplie, et si \(D\) n'est pas simplement connexe, il existe une fonction \(Z\) qui par rapport aux substitutions du groupe fuchsoïde satisfait à la condition:
\[Z\left(\frac{\alpha_kz+\beta_k}{\gamma_kz+\delta_k}\right)=M_kZ(z)\]
\(M_k\) étant une constante de module \(1\).

Qu'arrive-t-il enfin si la condition n'est pas remplie. On pourrait former les séries thétafuchsiennes, lambdafuchsiennes, etc., tout comme avec les fonctions fuchsiennes ordinaires; on arriverait ainsi à l'étude complète du domaine \(D\). Mais nous suivrons une autre voie.

\NFolio{PO07a}{46}\Head{\SecKey{4-s12}\HeadMark{4-h1782}{§ 12. Le domaine D1 et sa fonction de Green}§ 12. Le domaine \(D_1\) et sa fonction de Green.}
Je vais utiliser les résultats de la méthode alternante de M. \Name{Schwarz}. Reprenons notre domaine \(D\), sur lequel nous ne faisons aucune hypothèse. Soit \(C_0\) un élément de ce domaine, où se trouvera le point \(O\), et \(C'_0\) un autre élément qui aura pour centre le point \(O'\). Nous pourrons toujours supposer que le point \(O\) qui appartient à \(C_0\), n'appartient à aucun autre élément de \(D\), contigu à \(C_0\), et de même que le point \(O'\) qui appartient à \(C'_0\) n'appartient à aucun autre élément de \(D\), contigu à \(C'_0\).

Construisons ensuite un domaine \(D_1\) contenu dans \(D\), et qu'on déduira de \(D\) tout simplement en supprimant l'élément \(C'_0\); les points de \(D\) qui font partie de \(C'_0\), sans appartenir à aucun autre élément de \(D\), contigu à \(C'_0\) ne feront pas partie de \(D_1\); et au contraire les points des éléments contigus à \(C'_0\) appartiendront à \(D_1\), bien que faisant partie de \(C'_0\).

Je dis d'abord que la fonction de \Name{Green} existera pour ce domaine \(D_1\). Formons en effet comme au \Go{or-4-s3}{§ 3}, la série des fonctions \(u_n\) en partant du point \(O\) et en effectuant une série de balayages successifs portant sur les divers éléments de \(D_1\) (c'est à dire sur les divers éléments de \(D\), sauf sur \(C'_0\)). Ces fonctions \(u_n\) sont des potentiels logarithmiques engendrés par une masse positive \(+1\) située en \(O\) et par diverses masses négatives dont la somme est égale à \(-1\).

Cherchons la valeur moyenne de \(u_n\) sur la circonférence de \(C'_0\); prenons pour un instant des coordonnées polaires \(r\) et \(\omega\), en prenant pour pôle le centre de \(C'_0\), c'est à dire le point \(O'\), et envisageons l'intégrale:
\[J=\int u_nd\omega\]
prise le long d'une circonférence ayant son centre en \(O'\); nous aurons:
\[r\frac{dJ}{dr}=\int\frac{du_n}{dr}rd\omega.\]

Cette intégrale est, en vertu des théorèmes de \Name{Green}, égale à \(-2\pi\) multiplié par la somme des masses génératrices situées à l'intérieur de la circonférence. Cette somme est plus petite que \(1\) en valeur absolue; on a done\Sic{224}:
\[2\pi>r\frac{dJ}{dr}>0.\]

Si alors \(r_0\) est le rayon de la circonférence de \(C_0\Sic{225}\) et si \(r_1\) est la plus courte distance de \(O'\) à la frontière de \(D_1\), on aura:
\NFolio{PO07a}{47}\[J_0<J_1+2\pi\log\frac{r_0}{r_1}.\]

Mais \(J_1\) est nul puisque \(u_n\) est nul en tous les points de \(C'_0\) qui ne font pas partie de \(D_1\); \(r_1\) n'est pas nul, car le point \(O'\) et les points voisins ont été supposés en dehors de \(D_1\); on a donc:
\[J_0=\int u_nd\omega<2\pi\log\frac{r_0}{r_1}\]
ce qui veut dire que la valeur moyenne de \(u_n\) sur la circonférence de \(C'_0\) est plus petite que \(\log\frac{r_0}{r_1}\); à fortiori la valeur minimum de \(u_n\) sur cette circonférence sera plus petite que \(\log\frac{r_0}{r_1}\).

Soit \(E_n\) l'ensemble des arcs de cette circonférence tels que
\[u_n<\log\frac{r_0}{r_1}.\]

On voit que \(E_n\) ne peut pas se réduire à rien, quel que soit \(n\). De plus \(E_{n+1}\) est contenu dans \(E_n\) puisque
\[u_{n+1}>u_n.\]

Donc il y a sur la circonférence de \(C'_0\) au moins un point \(M\) tel que l'on ait, pour toutes les valeurs de \(n\)
\[u_n<\log\frac{r_0}{r_1}.\]

En ce point \(M\) la suite des \(u_n\) convergera; et comme elle ne peut converger en un point sans converger partout (voir \Go{or-4-s3}{§ 3}) elle convergera dans tout le domaine \(D_1\). La fonction de \Name{Green} que nous appellerons \(u(D_1, O)\) existe donc pour ce domaine \(D_1\).

Soit \(\delta\) la partie commune à \(C'_0\) et à \(D_1\); ce sera un domaine limité extérieurement par la circonférence \(C'_0\) et intérieurement par une ligne fermée \(L_0\), formée d'un nombre fini d'arcs de cercle appartenant aux circonférences des divers éléments contigus à \(C'_0\). Cette ligne fermée \(L_0\) fera partie de la frontière de \(D_1\).

On peut vérifier que la fonction de \Name{Green} \(u(D_1, O)\) tend vers zéro quand on se rapproche de \(L_0\). En effet, cette fonction est harmonique et par conséquent analytique sur la circonférence \(C'_0\) qui est tout entière à l'intérieur de \(D_1\). Nous pouvons donc construire une fonction \(T\) qui soit harmonique dans le domaine \(\delta\), qui soit égale à \(0\) sur \(L_0\) et à \(u(D_1, O)\) sur la circonférence \(C_0\Sic{226}\). On aura alors
\NFolio{PO07a}{48}\[u_n=T=0\]
sur \(L_0\) et
\[u_n<T\]
sur la circonférence \(C'_0\). Comme \(u_n-T\) ne peut admettre que des minima, on aura:
\[u_n<T\]
dans tout le domaine \(\delta\); et par conséquent
\[0<u(D_1, O)\leqq T.\]

Mais quand on se rapproche de \(L_0\), \(T\) tend vers zéro, il en est donc de même de \(u(D_1, O)\). Donc \(T\) et \(u(D_1, O)\) sont deux fonctions harmoniques dans le domaine \(\delta\) et qui prennent les mêmes valeurs sur la frontière de ce domaine. Elles sont donc égales et l'on a:
\[u(D_1, O)=T.\]

Cela nous prouve en même temps, qu'en tous les points de \(L_0\), la dérivée \(\frac{du(D_1, O)}{dn}\) se comporte régulièrement, puisqu'il en est ainsi de \(\frac{dT}{dn}\); et il en est ainsi de \(\frac{dT}{dn}\), puisque le domaine dans lequel la fonction \(T\) est définie est limité par un nombre fini d'arcs de cercle et que tous les raisonnements habituels relatifs au problème de \Name{Dirichlet} lui sont applicables sans difficulté.

Cela posé, supposons que le domaine \(D\) soit simplement connexe, le domaine \(D_1\) ne le sera pas en général, car par exemple la circonférence \(C'_0\) limite une aire faisant partie de \(D\), à savoir le cercle \(C'_0\), mais cette aire ne fait pas partie de \(D_1\). Pour rendre le domaine \(D_1\) simplement connexe, nous allons y pratiquer une coupure \(Q\). La coupure \(Q\) sera une ligne qui partira d'un point quelconque de \(L_0\) et qu'on prolongera indéfiniment dans le domaine \(D_1\).

Je précise; imaginons une série de domaines successifs que j'appellerai
\[d_1, d_2, d_3, \ldots\]
définis de la façon suivante; chacun d'eux sera formé d'un nombre fini d'éléments de \(D_1\); \(d_1\) comprendra entre autres tous ceux de ces éléments qui sont contigus à \(C'_0\); \(d_{n+1}\) comprendra tous les éléments de \(d_n\) et d'autres encore; enfin nous nous arrangerons pour que le domaine comprenant \(C'_0\) et tous les éléments de \(d_n\) et que j'appellerai \(e_n\) soit simplement connexe, et que tout élément de \(D_1\) fasse partie de l'un des domaines \(d_n\) (et par conséquent de tous les domaines suivants \(d_{n+1}\), \(\ldots\))

Le domaine \(e_n\) étant simplement connexe sera limité par une certaine courbe fermée \(L_n\); alors le domaine \(d_n\) sera doublement connexe et compris entre les deux \NFolio{PO07a}{49}courbes \(L_n\) et \(L_0\); le domaine \(d_{n+1}-d_n\) sera doublement connexe et compris entre les deux courbes \(L_{n+1}\) et \(L_n\).

Alors notre coupure \(Q\) sera composée d'une série d'arcs \(Q_1\), \(Q_2\), \(\ldots\), \(Q_n\), etc., l'arc \(Q_n\) allant de \(L_{n-1}\) à \(L_n\) à travers le domaine \(d_n-d_{n-1}\). Dans ces conditions la coupure \(Q\) rend le domaine \(D_1\) simplement connexe, et en effet si une courbe fermée quelconque tracée sur \(D_1\), n'enferme pas une aire appartenant à \(D_1\), cette courbe appartiendra à l'un des domaines \(d_n\) et enveloppera la ligne \(L_0\), elle coupera donc la coupure \(Q_1+Q_2+\cdots+Q_n\), et par conséquent la coupure \(Q\).

Soit \(D_2\) le domaine obtenu en partant de \(D_1\) et le rendant simplement connexe par l'introduction de la coupure \(Q\). Il va sans dire que certains éléments de \(D_1\) étant traversés par la coupure \(Q\), devront être remplacés dans le domaine \(D_2\) par d'autres éléments en nombre fini ou infini, disposés de telle sorte qu'aucun de ces éléments nouveaux ne soit traversé par \(Q\) et que tous les points de l'élément ancien, sauf ceux de la coupure \(Q\), appartiennent au moins à l'un des éléments nouveaux.

Cela posé je dis que la fonction de \Name{Green} \(u(D_2, O)\) existe pour le domaine \(D_2\); en effet soit
\[u_n(D_2, O)\]
une des fonctions obtenues par les balayages successifs, on aura:
\[u_n(D_2, O)<u(D_1, O)\]
puisque la dernière fonction est harmonique et positive dans tout le domaine \(D_1\) et par conséquent dans tout le domaine \(D_2\); que \(u_n\), (à part la masse \(+1\) qui est au point \(O\)) n'est engendré que par des masses négatives de telle façon que la différenee\Sic{227}
\[u_n(D_2, O)-u(D_1, O)\]
ne peut admettre que des minima et pas de maxima et est d'ailleurs négative dans tous les éléments où \(u_n(D_2, 0\Sic{228})\) est nul, c'est à dire dans tous les éléments de \(D_2\) sauf un nombre fini d'entre eux.

Donc la suite des \(u_n(D_2, O)\) converge.

\Right{C. Q. F. D.}
Le domaine \(D_2\) étant simplement connexe, l'existence de la fonction \(u(D_2, O)\) entraîne celle de la fonction \(z(D_2, O)\), c'est à dire d'après les \Go{or-4-s5}{§ 5}, \Go{or-4-s6}{6}, \Go{or-4-s7}{7}, \Go{or-4-s8}{8} la possibilité de la représentation conforme du domaine \(D_2\) sur un cercle \(K\). On voit alors, que la circonférence de \(K\) va se partager en quatre arcs; l'un l'arc \(AB\) correspondra à la ligne \(L_0\), les deux extrémités \(A\) et \(B\) correspondant au point où la coupure \(Q\) aboutit à \(L_0\); deux autres arcs \(A'A\) et \(BB'\) correspondront aux deux lèvres de la coupure \(Q\). Le quatrième arc \(B'A'\) correspondrait à la \NFolio{PO07a}{50}frontière du domaine primitivement donné \(D\). Mais \emph{ce dernier arc \(B'A'\) peut se réduire à un point.}

Nous sommes donc amenés à distinguer deux cas:

1°. Celui où l'arc \(B'A'\) ne se réduit pas à un point. Dans ce cas je dis que le domaine \(D_1\) est susceptible d'une représentation conforme sur un anneau circulaire et le domaine \(D\) sur un cercle; la fonction de \Name{Green} \(u(D, O)\) existe.

2°. Celui où l'arc \(B'A'\) se réduit à un point. Dans ce cas je dis que le domaine \(D_1\) est susceptible de représentation conforme sur un cercle, et le domaine \(D\) sur une sphère fermée.

\Head{\SecKey{4-s13}\HeadMark{4-h1810}{§ 13. La fonction V}§ 13. La fonction \(V\).}
Proposons-nous d'abord de construire une fonction \(V\) qui soit harmonique dans le domaine \(D_1\), égale à \(1\) sur \(L_0\) et qui tende vers zéro quand on se rapproche de la frontière du domaine primitivement donné \(D\). Partons d'une fonction \(V_0\) ainsi définie:

1°. A l'intérieur de \(L_0\), (c'est à dire dans la partie de \(D\) qui ne fait pas partie de \(D_1\)) on a \(V_0=1\).

2°. Sur \(L_0\) on a \(V_0=1\).

3°. En dehors de \(C'_0\) et sur la circonférence de \(C'_0\) on a \(V_0=0\).

4°. Dans le domaine \(\delta\), c'est à dire entre la circonférence \(C'_0\) et \(L_0\), la fonction \(V_0\) est harmonique, elle tend vers zéro quand on se rapproche de la circonférence \(C'_0\) et vers \(1\) quand on se rapproche de \(L_0\); elle est donc toujours comprise entre \(0\) et \(1\).

Nous allons maintenant en partant de cette fonction \(V_0\), balayer successivement les divers éléments de \(D_1\).

Cette fonction \(V_0\) se comporte comme un potentiel logarithmique engendré par diverses masses situées sur \(L_0\) et à l'intérieur de \(L_0\) (donc en dehors des éléments de \(D_1\)) et sur lesquelles par conséquent ne porteront pas les balayages, et par des masses \emph{négatives} situées sur la circonférence de \(C'_0\).

Les masses balayées étant toutes négatives, les fonctions \(V_n\) seront toujours croissantes, toujours comprises entre \(0\) et \(1\). La suite des \(V_n\) convergera donc vers une certaine limite \(V\) qui sera harmonique dans le domaine \(D_1\).

Je dis que \(V\) tend vers \(1\) quand on se rapproche de \(L_0\). Soit en effet \(\lambda\) un des arcs de \(L_0\), soit \(c\) la circonférence à laquelle cet arc appartient et qui limitera un cercle \(c\) correspondant à un élément de \(D\) contigu à \(C'_0\); je suppose d'abord que l'on se rapproche de l'arc \(\lambda\), je construis une fonction \(T\), harmonique \NFolio{PO07a}{51}à l'intérieur de \(c\), égale à \(1\) sur \(\lambda\) et à \(0\) sur le reste de la circonférence \(c\). Au moment où on vient de balayer \(c\), la fonction \(V_n\) est harmonique dans \(c\); et on a:
\[\begin{aligned}V_n&=T=1\quad \text{sur }\lambda\\ V_n&>0=T\quad \text{sur le reste de la circonférence }c.\end{aligned}\]

On a donc à l'intérieur de \(c\)
\[1>V_n>T\]
et par conséquent à la limite:
\[1>V>T.\]

Quand on se rapproche de \(\lambda\), \(T\) tend vers \(1\), il en est donc de même de \(V\). Il reste à voir ce qui se passe quand on se rapproche de l'extrémité d'un des arcs \(\lambda\), c'est à dire du point d'intersection de deux circonférences telles que \(c\). Il n'est pas nécessaire pour cela de répéter la discussion. Soient \(c\) et \(c'\) ces deux circonférences, \(A\) leur point d'intersection, \(\lambda\) et \(\lambda'\) les deux arcs de \(L_0\) qui font partie de \(c\) et \(c'\); du point \(A\) comme centre décrivons un cercle \(\gamma\) de rayon très petit, et considérons le domaine \(\varepsilon\) commun à \(\gamma\) et à \(D_1\) et qui sera limité par une partie de la circonférence de \(\gamma\) et par une partie des arcs \(\lambda\) et \(\lambda'\); dans ce domaine la fonction \(V\) est harmonique, elle tend vers \(1\) quand on se rapproche d'un quelconque des points de \(\lambda\) ou de \(\lambda'\), le point \(A\) excepté; cela suffit, d'après les propriétés bien connues des fonctions harmoniques, pour qu'elle tende encore vers \(1\) quand on se rapproche du point \(A\).

\emph{On pourrait seulement se demander si la fonction \(V\) ne se réduit pas à une constante et n'est pas partout égale à \(1\).}

\emph{Supposons d'abord qu'il n'en soit pas ainsi.} Je dis qu'en tout point intérieur au domaine \(D_1\) elle est plus petite que \(1\). Considérons en effet la représentation conforme du domaine \(D_2\) défini plus haut sur le cercle \(K\). Nous voyons que la fonction \(V\) (considérée non plus comme fonction d'un point \(N\) du domaine \(D_1\) (ou \(D_2\)) mais comme fonction du point correspondant \(M\) du cercle \(K\)) est encore harmonique; elle est d'ailleurs toujours comprise entre \(0\) et \(1\). De plus en un point \(M\) au moins intérieur à \(K\), la fonction \(V\) est \(<1\), puisque par hypothèse elle ne se réduit pas identiquement à \(1\). Soit alors \(M'\) un autre point intérieur à \(K\); soient \(V(M)\) et \(V(M')\) les valeurs de \(V\) en ces deux points. Comme la fonction harmonique \(1-V\) est toujours positive, nous pouvons appliquer le théorème de \Name{Harnack} et assigner une limite supérieure\Sic{229} au rapport
\[\frac{1-V(M')}{1-V(M)}.\]

Comme \(1-V(M)\) n'est pas nul, il en est de même de \(\Sic{230}-V(M')\). Ainsi la fonction \(V\) n'est pas égale à \(1\), sauf peut être\Sic{231} aux points de \(D_1\) (ou de \(D_2\)) qui \NFolio{PO07a}{52}correspondent à un point situé sur la circonférence de \(K\). Mais les seuls points intérieurs à \(D_1\) qui correspondent à un point de la circonférence de \(K\) sont ceux qui appartiennent à la frontière de \(D_2\), c'est à dire les points de la coupure \(Q\). Mais comme cette coupure \(Q\) a été arbitrairement tracée, et qu'on peut la changer, le théorème est vrai pour tous les points intérieures\Sic{232} à \(D_1\).

\emph{En particulier on peut assigner une limite inférieure différente de zéro à la différence \(1-V\) sur la circonférence de \(C'_0\).}

Nous aurions pu au lieu d'appliquer les procédés précédents au domaine \(D_1\), les appliquer au domaine \(d_n\) que nous avons défini plus haut et qui est limité par les lignes \(L_n\) et \(L_0\) (Cf. page 49) Nous aurions obtenu une fonction \(V(d_n)\) qui aurait été à \(d_n\) ce que \(V\) est à \(D_1\).

Ces fonctions \(V(d_n)\) présentent une grande analogie avec les fonctions \(u_{p0}\) du \Go{or-4-s6}{§ 6}; on pourrait les obtenir en effet en partant de \(V\Sic{233}\) et en balayant une infinité de fois tous les éléments de \(d_n\) avant de passer au balayage des autres éléments de \(D_1\).

L'essentiel c'est que
\[V(d_n)\]
va en croissant avec \(n\); l'application du théorème de \Name{Harnack} nous apprend alors que la suite des \(V(d_n)\) converge uniformément vers \(V\), et que, [si \(V'\) est une dérivée quelconque de \(V\) et \(V'(d_n)\) la dérivée correspondante de \(V(d_n)\)], la suite des \(V'(d_n)\) converge uniformément vers \(V'\).

Posons maintenant:
\[K_n=-\int\frac{dV(d_n)}{dr}ds,\quad K=-\int\frac{dV}{dr}ds.\]

Les intégrales sont prises le long de la circonférence de \(C'_0\); \(ds\) est l'élément d'arc de cette circonférence; les dérivées \(\frac{dV}{dr}\), \(\frac{dV(d_n)}{dr}\) sont prises par rapport à la normale à cette circonférence; il résulte de ce qui précède que la suite des \(K_n\) converge vers \(K\); nous poserons alors:
\[W=\frac{2\pi V}{K}\quad W_n=\frac{2\pi V(d_n)}{K_n}.\]

On voit que la suite des \(W_n\) converge \emph{uniformément} vers \(W\), et que la suite des \(W'_n\) converge \emph{uniformément} vers \(W'\), (en désignant par \(W\Sic{234}\) et \(W'_n\) une dérivée quelconque de \(W\) et de \(W_n\)).

Nous allons maintenant définir des fonctions qui seront à \(W\) et \(W_n\) ce que \(v\) et \(z\) étaient à \(u\) au \Go{or-4-s5}{§ 5}. Posons à cet effet, comme dans ce \Go{or-4-s5}{§ 5}:
\NFolio{PO07a}{53}\[\begin{gathered}\frac{dW'}{d\xi}=-\frac{dW}{d\eta},\quad \frac{dW}{d\xi}=\frac{dW'}{d\eta}\\ \frac{dW'_n}{d\xi}=-\frac{dW_n}{d\eta},\quad \frac{dW_n}{d\xi}=\frac{dW'_n}{d\eta}\\ Z=e^{-(W+iW')},\quad Z_n=e^{-(W_n+iW'_n)}.\end{gathered}\]

Nous voyons que \(Z_n\) et ses dérivées convergent uniformément vers \(Z\) et ses dérivées. Les fonctions \(Z\) et \(Z_n\) sont uniformes, en effet, quand on tourne autour de \(L_0\), \(W\Sic{235}\) et \(W'_n\) augmentent de \(2\pi\), tandis que \(Z\) et \(Z_n\) ne changent pas.

La variable \(Z_n\) nous donne la répresentation\Sic{236} conforme du domaine \(d_n\) sur un anneau circulaire; en effet la frontière de \(d_n\) se compose de \(L_0\) et de \(L_n\), sur \(L_0\) on a \(V_n=1\), \(W_n=\frac{2\pi}{K_n}\), et sur \(L_n\) on a \(W_n=0\); il n'y a pas de difficulté pour établir ce dernier point puisque les lignes \(L_0\) et \(L_n\) qui limitent le domaine \(d_n\) se composent d'un nombre fini d'arcs de cercle. Il résulte de là que \(Z_n\) ne peut prendre plus d'une fois la valeur \(A\) et par conséquent que l'intégrale
\[J_n=\int\frac{dZ_n}{Z_n-A}\]
prise le long d'un contour fermé quelconque ne peut être égale qu'à zéro ou à \(2i\pi\). Mais nous avons vu que \(Z_n\) et ses dérivées convergent uniformément vers \(Z\) et ses dérivées, d'où il suit que \(J_n\) tend vers
\[J=\int\frac{dZ}{Z-A},\]
ce qui montre que cette intégrale ne peut être égale qu'à zéro ou \(2i\pi\), et que \(Z\) ne peut pendre\Sic{237} plus d'une fois la valeur \(A\).

Donc la variable \(Z\) nous donne la représentation conforme du domaine \(D_1\) sur un domaine plan, à un seul feuillet, c'est à dire dont les diverses parties ne se recouvrent pas mutuellement et qui est limité intérieurement par la circonférence de rayon \(e^{-\frac{2\pi}{K}}\) et extérieurement par une ligne fermée ne pouvant sortir de la circonférence de rayon \(1\) (ce dernier point provient de ce que \(W\) est essentiellement positif).

Il faut maintenant établir que cette ligne fermée, qui limite extérieurement ce domaine plan n'est autre chose que la circonférence de rayon \(1\). C'est un problème analogue à celui du \Go{or-4-s8}{§ 8}. Nous n'avons qu'à répéter l'analyse de ce § que nous ne reproduirons pas. L'ensemble \(E\) des points du plan auxquels correspond un point de \(D_1\) n'est plus simplement connexe, puisque \(D_1\) n'est pas \NFolio{PO07a}{54}simplement connexe; mais il est doublement connexe, étant limité intérieurement par la circonférence de rayon \(e^{-\frac{2\pi}{K}}\); cette circonférence et une courbe fermée tracée dans \(E\) limitent alors toujours une aire faisant partie de \(E\); si donc une circonférence de même centre, a tous ses points dans \(E\), il ne pourra y avoir à l'intérieur de cette circonférence aucun point de l'ensemble \(E_1\) des points du plan extérieurs à la circonférence ce\Sic{238} rayon \(e^{-\frac{2\pi}{K}}\) et n'appartenant pas à \(E\).

En s'appuyant là dessus on définira comme au §\Sic{239} la fonction auxiliaire de \Name{Osgood} \(\varphi(w)\).

Nous prendrons ensuite
\[t=A\log\left|\frac{1}{w}\right|\]
le coëfficient \(A\) étant assez grand pour que \(t\) soit plus grand que \(\frac{2\pi}{K}\) c'est à dire que \(W_n\Sic{240}\) le long de la circonférence de rayon \(e^{-\frac{2\pi}{K}}\) qui limite interieurement\Sic{241} \(E\). Le reste de la démonstration se poursuit comme au \Go{or-4-s8}{§ 8} et on arrive à la même conclusion: tout point \(q\) de la frontière de \(E\) est sur la circonférence de rayon \(1\).

\emph{Donc la fonction \(Z\) nous donne la représentation conforme de \(D_1\) sur un anneau circulaire.}

Nous avons ainsi:

1°. Le domaine \(D_1\) applicable sur un anneau circulaire.

2°. L'élément \(C'_0\) qui est un cercle.

Ces deux domaines ont une partie commune \(\delta\) et leur ensemble forme le domaine
\[D=D_1+C'_0-\delta.\]

On peut alors appliquer un théorème connu de M. \Name{Schwarz} et conclure que \emph{\(D\) est applicable sur un cercle}. La fonction de \Name{Green} \(u(D, O)\) existe.

Où dans le raisonnement qui précéde\Sic{242}, avons-nous été amenés à supposer que la fonction \(V\) ne se réduit pas à une constante égale à \(1\); c'est que si \(V\) se réduisait à \(1\), la quantité \(K\) serait nulle. Ce qui rendrait la démonstration illusoire. Supposons donc que \(V\) ne se réduit pas à \(1\), je dis que \(K\) ne sera pas nul. Nous avons en effet comme nous l'avons vu plus haut, une limite supérieure de \(V\), plus petite que \(1\) sur la circonférence \(C'_0\), c'est ce que nous avons expliqué plus haut, soit \(A\) cette limite; soit alors \(T\) une fonction harmonique dans le domaine \(\delta\), se réduisant à \(1\) sur \(L_0\) et à \(A\) sur la circonférence \(C'_0\); on aura
\[K>-\int\frac{dT}{dr}ds\]
et l'intégrale du \(2^{\text{d}}\) membre n'est pas nulle.

\NFolio{PO07a}{55}\Head{\SecKey{4-s14}\HeadMark{4-h1846}{§ 14. Seconde démonstration}§ 14. Seconde démonstration.}
On peut arriver au même résultat d'une façon plus simple par une autre voie. Observons d'abord que nous pouvons supposer que la ligne \(L_0\), qui limite \(D_1\) se réduit à une circonférence concentrique à \(C'_0\). En effet rien ne nous oblige à prendre pour limite de \(D_1\), les frontières de divers éléments de \(D\), puisque ces éléments ont été tracés sur \(D\) d'une façon très arbitraire et qu'on aurait pu remplacer \(D\) par un domaine équivalent au sens du \Go{or-4-s2}{§ 2}. Si nous avions supposé plus haut que \(L_0\) est une circonférence, plusieurs des raisonnements précédents auraient pu être simplifiés.

Soit \(O'\) le centre commun de \(C'_0\) et de \(L_0\), \(r_0\) le rayon de \(L_0\), \(r_1\) celui de \(C'_0\), \(r\) la distance d'un point quelconque à \(0'\Sic{243}\). Considérons la fonction \(V\), elle est égale à \(1\) sur \(L_0\), et sur \(C'_0\) elle est \(<A<1\); je dis que nous pouvons assigner une limite inférieure à la dérivée
\[-\frac{dV}{dr}\]
en un point quelconque de \(L_0\); cette expression est d'ailleurs essentiellement positive; et en effet cette limite inférieure est
\[\frac{1-A}{r_0\log\frac{r_1}{r_0}}.\]
Je l'appellerai \(q\).

Soit ensuite à l'intérieur de \(L_0\):
\[T=\log\frac{r_0}{r}\]

Nous aurons sur \(L_0\)
\[T=0,\quad -\frac{dT}{dr}=\frac{1}{r_0}.\]

Construisons alors une fonction \(U\) satisfaisant aux conditions suivantes:

1°. Dans \(D_1\) on a
\[U=\frac{V}{qr_0}.\]

2°. A l'intérieur de \(L_0\) on a:
\[U=T+\frac{1}{qr_0}.\]

3°. Sur \(L_0\) on a
\[U=\frac{1}{qr_0}=\frac{V}{qr_0}=T+\frac{1}{qr_0}.\]

\NFolio{PO07a}{56}Considérons deux points très voisins de \(L_0\), l'un à l'extérieur, l'autre à l'intérieur; au \(1^{\text{er}}\) on aura:
\[-\left(\frac{dU}{dr}\right)_0=\frac{-1}{qr_0}\frac{dV}{dr}>\frac{1}{r_0};\]
au second on aura
\[-\left(\frac{dU}{dr}\right)_1=-\frac{dT}{dr}=\frac{1}{r_0};\]
et par conséquent
\[-\left(\frac{dU}{dr}\right)_0>-\left(\frac{dU}{dr}\right)_1,\]
ce qui veut dire que la fonction \(U\), harmonique dans \(D_1\) et à l'intérieur de \(L_0\), présente sur \(L_0\) une discontinuité correspondant à des «masses génératrices» \emph{positives.}

Cela posé, je dis que la fonction de \Name{Green}
\[u(D, O')\]
existe; formons en effet par balayages successifs les fonctions
\[u_n(D, O')\]
elles admettent une masse \(+1\) en \(O'\), et en outre des masses génératrices qui sont toutes négatives. La différence:
\[U-u_n(D, O')\]
n'est plus discontinue en \(O'\) et comme en dehors de \(O'\) le potentiel \(U\) n'admet que des masses positives, et \(u_n\) que des masses négatives, la différence \(U-u_n\) ne peut avoir que des maxima, et pas des minima; elle est d'ailleurs positive pour tous les points qui n'appartiennent pas aux éléments qu'on a \emph{déjà balayés;} car avant d'obtenir \(u_n\) en ces points on a
\[U>0,\quad u_n=0.\]

On a donc dans tout le domaine \(D\)
\[U>u_n(D, O'),\]
ce qui veut dire que la suite des \(u_n\), constamment croissante, tend vers une limite finie.

On aurait pu évidemment, avec quelques changements, raisonner de la même manière sans supposer que \(L_0\) est une circonférence, mais cela n'a pas d'intérêt.

Il résulte de là par les raisonnements des \Go{or-4-s5}{§ 5}, \Go{or-4-s6}{6}, \Go{or-4-s7}{7}, \Go{or-4-s8}{8} que le domaine \(D\) est représentable sur un cercle.

\NFolio{PO07a}{57}\Head{\SecKey{4-s15}\HeadMark{4-h1860}{§ 15. Cas où la fonction de Green n’existe pas pour D}§ 15. Cas où la fonction de Green n'existe pas pour \(D\).}
Nous allons maintenant rechercher ce qui se passe quand la fonction \(V\) est constamment égale à \(1\). Reprenons la fonction de \Name{Green} \(u(D_1, 0\Sic{244})\) et supposons encore que \(L_0\) est une circonférence concentrique à \(C'_0\); envisageons la dérivée
\[\frac{du(D_1, 0)}{dr}\]
aux différents points de \(L_0\); nous avons vu au \Go{or-4-s12}{§ 12} qu'elle s'y comporte réguièrement\Sic{245}; posons:
\[H=\int\frac{du(D_1, 0)}{dr}ds.\]

Elle représente au facteur \(-2\pi\) près, les masses négatives que les balayages ont amenés\Sic{246} sur \(L\Sic{247}\); la masse négative totale étant \(-1\), on a:
\[H\leqq 2\pi.\]

Supposons d'abord
\[H<2\pi,\]
je dis que dans ce cas \(V\) n'est pas constamment égale à \(1\).

En effet envisageons le domaine \(d_n\) limité par \(L_n\) et \(L_0\) et imaginons que \(O\) fasse partie de ce domaine, ce qui arrivera pourvu que \(n\) soit assez grand. Ecrivons simplement \(u\) au lieu de \(u(D_1, 0)\) et \(V_n\) au lieu de \(V(d_n)\); nous aurons la formule de \Name{Green}:
\[\int\left(u\frac{dV_n}{d\nu}-V_n\frac{du}{d\nu}\right)ds=2\pi V_n^0.\]

Dans cette formule \(V_n^0\) est la valeur de \(V_n\) en \(O\); l'intégration est étendue à tous les éléments \(ds\) de la frontière d'un domaine contenant \(O\); les dérivées \(\frac{d}{d\nu}\) représentent les dérivées estimées suivant la normale à cette frontière, cette normale étant dirigée vers l'extérieur.

Nous pouvons appliquer cette formule au domaine \(d_n\) dont la frontière se compose d'un nombre fini d'arcs de cercle, de sorte que toutes nos fonctions s'y comportent régulièrement.

Sur \(L_0\) on a:
\[\begin{gathered}u=0,\quad V_n=1,\quad \frac{du}{d\nu}=-\frac{du}{dr}\\ \int\limits_{L_0}\left(u\frac{dV_n}{d\nu}-V_n\frac{du}{d\nu}\right)ds=H.\end{gathered}\]

\NFolio{PO07a}{58}Sur \(L_n\) on a:
\[\begin{gathered} V_n=0,\quad u>0,\quad \frac{dV_n}{d\nu}<0, \\ \int\limits_{L_n}\left(u\frac{dV_n}{d\nu}-V_n\frac{du}{d\nu}\right)ds<0. \end{gathered}\]

On a donc
\[\int\limits_{L_n}+\int\limits_{L_0}=2\pi V_n^0;\quad \int\limits_{L_n}<0,\quad \int\limits_{L_0}=H\]
d'où:
\[2\pi V_n^0<H;\]
on a donc à la limite
\[2\pi V^0\leqq H,\]
\(V^0\) étant la valeur de \(V\) au point \(O\), et si \(H<2\pi\)
\[V^0<1.\]

La fonction \(V\) n'est donc pas constamment égale à \(1\), ce qui permet d'appliquer les démonstrations des deux § précédents et de conclure que \(D\) est représentable sur un cercle.

Supposons maintenant \(H=2\pi\).

Dans ce cas, je dis que le domaine \(D_1\) est représentable sur un cercle.

En effet continuons à écrire \(u\) au lieu de \(u(D_1,0)\) et déduisons-en les fonctions \(v\) et \(z\) comme au \Go{or-4-s5}{§ 5}. Bien que le domaine \(D_1\) ne soit pas simplement connexe, la fonction \(z\) sera uniforme, et en effet quand on tourne autour de \(L_0\), \(v\) augmente de \(H\), c'est à dire de \(2\pi\), \(z\) est multiplié par \(e^{2i\pi}\) et ne change pas.

A chaque point de \(D_1\), correspond donc un point du plan des \(z\) et ce point est situé à l'intérieur du cercle \(\Gamma\) de centre \(O\) et de rayon \(1\). Il faut voir maintenant si la fonction \(z\) ne peut pas reprendre plusieurs fois la même valeur.

Reprenons les notations du \Go{or-4-s13}{§ 13} en posant:
\[\begin{gathered} K_n=-\int\frac{dV(d_n)}{dr}ds,\quad K=-\int\frac{dV}{dr}ds, \\ W=\frac{2\pi V}{K},\quad W_n=\frac{2\pi V(d_n)}{K_n}, \\ Z=e^{-(W+iW')},\quad Z_n=e^{-(W_n+iW'_n)}, \end{gathered}\]
\(W'\) et \(W'_n\) ayant même sens que dans ce \Go{or-4-s13}{§ 13}.

Les conclusions précédentes subsisteront, c'est à dire que la variable \(Z_n\) donnera la représentation conforme du domaine \(d_n\) sur un anneau circulaire, \NFolio{PO07a}{59}compris entre les deux circonférences concentriques de rayon \(1\) et \(e^{-\frac{2\pi}{K_n}}\). Seulement dans le cas qui nous occupe, \(K_n\) qui va constamment en décroissant, tend vers zéro, et on a \(K=0\), \(V=1\), \(W=\infty\). Je dis que \(K_n\) va constamment en décroissant avec \(n\); et en effet \(V(d_n)\) va constamment eu\Sic{248} croissant, sauf sur \(L_0\) où elle reste égale à \(1\); il en résulte que sur \(L_0\)
\[-\frac{d(Vd_n)}{dr}\Sic{249}\]
et par conséquent \(K_n\) vont en décroissant.

Cela posé, considérons \(u(d_n,0)\) comme fonction de \(Z_n\). C'est une fonction harmonique dans l'anneau circulaire \(\left(1,e^{-\frac{2\pi}{K_n}}\right)\), sauf au point correspondant à \(0\) où elle devient logarithmiquement infinie, et qui s'annule sur les deux circonférences qui limitent cet anneau. C'est donc le logarithme du module d'une fonction doublement periodique\Sic{250} de \(3^{\text{e}}\) espèce par rapport au logarithme de \(Z_n\).

Je précise; considérons un système de fonctions doublement périodiques admettant pour périodes \(2i\pi\) et \(\frac{4\pi}{K_n}\), de sorte que si \(F(\log Z_n)\) est l'une de ces fonctions on ait
\[F(\log Z_n)=F(\log Z_n+2i\pi)=F\left(\log Z_n+\frac{4\pi}{K_n}\right).\]

Nous pourrions les considérer comme des fonctions de \(Z_n\), mais il vaudra mieux poser
\[Y_nZ_n=e^{-\frac{2\pi}{K_n}}\]
de telle façon que \(|Y_n|=1\) le long de \(L_0\) et \(|Y_n|=e^{-\frac{2\pi}{K_n}}\) le long de \(L_n\).

Si nous posons alors:
\[F(\log Z_n)=\Phi(Y_n),\]
nous voyons que \(\Phi\) est une fonction uniforme de \(Y_n\) telle que
\[\Phi(Y_n)=\Phi\left(Y_ne^{\frac{4\pi}{K_n}}\right).\]

Mais si nous posons
\[u(d_n,0)=\log|\Omega(Y_n)Y_n^{\lambda}|\]
\(\Omega\) sera une fonction de \(3^{\text{e}}\) espèce, c'est à dire que ce sera une fonction uniforme de \(Y_n\) satisfaisant à la condition
\[\Omega\left(Y_ne^{\frac{4\pi}{K_n}}\right)=\alpha\Omega(Y_n),\quad \alpha e^{\frac{4\lambda\pi}{K_n}}=1.\] \NFolio{PO07a}{60}\(\alpha\) et \(\lambda\) sont des constantes. Si \(Y_n^0\) est la valeur de \(Y_n\) qui correspond au point \(O\), valeur que nous pouvons toujours supposer réelle puisque l'argument de \(Y_n\) n'est déterminé qu'à une constante près, la fonction \(\Omega\) devient infinie pour
\[Y_n=Y_n^0,\quad Y_n=Y_n^0e^{\frac{4m\pi}{K_n}}\quad (m\text{ entier positif ou négatif})\]
et nulle pour
\[Y_n=\frac{1}{Y_n^0},\quad Y_n=\frac{1}{Y_n^0}e^{\frac{4m\pi}{K_n}}.\]

Elle se réduit à \(1\), pour \(Y_n=1\), et elle est par là entièrement déterminée par le quotient de deux fonctions \(\Theta\).

Il est aisé de voir que si nous posons:
\[H_n=-\int\limits_{L_0}\Sic{251}\frac{du(d_n,0)}{dr}ds\]
on aura \(H_n<2\pi\), \(2\pi\lambda=H-H_n=2\pi-H_n\).

On aura d'ailleurs:
\[\log|Y_n|=-2\pi\frac{1-V(d_n)}{K_n}.\]

Lorsque \(n\) croît indéfiniment, \(1-V(d_n)\) et \(K_n\) tendent vers zéro, mais leur rapport reste limité; je ne sais pas encore s'il tend vers une limite finie.

En effet la fonction harmonique
\[V(d_{n+1})-V(d_n)\]
est constamment positive, et elle s'annule sur \(L_0\); nous pouvons donc lui appliquer le théorème de \Name{Harnack}, ce qui nous fournira une limite supérieure et inférieure du rapport
\[\frac{V(d_{n+1})-V(d_n)}{K_n-K_{n+1}}.\]

Ces limites s'appliqueront au rapport:
\[\frac{V(d_{n+p})-V(d_n)}{K_n-K_{n+p}}\]
ou en faisant croître \(p\) indéfiniment, au rapport
\[\frac{1-V(d_n)}{K_n}.\]

Ainsi en chaque point du domaine \(D_1\), nous pouvons assigner une limite supérieure à
\[\log\left|\frac{1}{Y_n}\right|,\]

\NFolio{PO07a}{61}Nous pourrions de même assigner une limite supérieure à ses dérivées: car si \(V'\) représente une des dérivées de \(V\), le théorème de \Name{Harnack} nous fournira encore une limite supérieure du rapport
\[\frac{V'(d_{n+p})-V'(d_n)}{V(d_{n+p})-V(d_n)}.\]

Cela posé nous avons:
\[\log|\Omega|=u(d_n,0)+\lambda\log\left|\frac{1}{Y_n}\right|.\]

Je dis que quand \(n\) croît indéfiniment, \(\log|\Omega|\) tend uniformément vers \(u(D_1,0)\); en effet \(u(d_n,0)\) tendant uniformément vers \(u(D_1,0)\), on peut prendre \(n\) assez grand pour que
\[u(D_1,0)-u(d_n,0)<\frac{\varepsilon}{2}.\]

De plus \(\lambda\) tendant vers \(0\), et \(\log\left|\frac{1}{Y_n}\right|\) restant limité, on peut prendre \(n\) assez grand pour que
\[\lambda\log\left|\frac{1}{Y_n}\right|<\frac{\varepsilon}{2}\]
d'où
\[u(D_1,0)-\log|\Omega|<\varepsilon.\]

On démontrerait de même que les dérivées de \(\log|\Omega|\) tendent uniformément vers celles de \(u(D_1,0)\), puisque celles de \(u(d_n,0)\) tendent vers\Sic{252} \(u(D_1,0)\) et que celles de \(\log\left|\frac{1}{Y_n}\right|\) sont limitées.

On en conclura que \(\Omega\) tend uniformément vers \(z\), et les dérivées de \(\Omega\) vers celles de \(z\) quand \(n\) croît indéfiniment.

On verrait que dans le domaine \(d_n\) la fonction \(\Omega\) peut prendre la même valeur \emph{deux fois} au plus. Si alors l'on considère deux points \(O\) et \(M\) du domaine \(D\Sic{253}\), et les valeurs correspondantes \(Y_n^0\) et \(Y_n\) de \(Y_n\); nous avons vu que \(\log\left|\frac{1}{Y_n^0}\right|\) et \(\log\left|\frac{1}{Y_n}\right|\) sont limités; nous pouvons donc assigner une limite inférieure à \(|Y_n^0|\) et à \(|Y_n|\). Soit alors \(M'\) un point du domaine \(d_n\) pour lequel \(\Omega\) reprenne la même valeur qu'au point \(M\), et \(Y'_n\) la valeur correspondante de \(Y_n\). On démontrerait, en se servant de l'expression de \(\Omega\) par les séries \(\Theta\), que quand \(n\) tend vers l'infini, et par conséquent \(K_n\) vers zéro, (\(Y_n\) et \(Y_n^0\) restant au dessus d'une certaine limite) \(Y'_n\) tend vers zéro, de sorte que le point \(M'\) s'éloignera indéfiniment sur le domaine \(D_1\), il ne pourra par exemple rester dans le domaine \(d_p\), où \(p\) est un nombre \emph{fixe} plus petit que \(n\). On peut donc prendre \(n\) assez grand \NFolio{PO07a}{62}pour que l'on soit assuré que \(\Omega(Y_n)\) ne prendra pas plus d'une fois la même valeur dans le domaine \(d_p\); mais nous avons vu que \(\Omega(Y_n)\) tend uniformément vers \(z\) quand \(n\) croît indéfiniment (et qu'il en est de même pour les dérivées) donc en répétant le raisonnement du \Go{or-4-s13}{§ 13}, \emph{on verrait que \(z\) ne peut prendre qu'une seule fois la même valeur dans le domaine \(d_p\) et par conséquent dans le domaine \(D_1\).}

Ainsi soit \(C\) le cercle de centre \(O\) et de rayon \(1\); la fonction \(z\) nous donnera la représentation conforme du domaine \(D_1\) sur ce cercle, de telle façon qu'à tout point du domaine corresponde un point du cercle et un seul, et qu'à tout point du cercle ne puisse correspondre plus d'un point du domaine; à un point de \(L_0\) correspondra un point de la circonférence du cercle et réciproquement.

Nous serons ainsi conduits à répartir les points du cercle \(C\) en deux ensembles, l'ensemble \(E\) des points auxquels correspond un point du domaine, (ensemble dans lequel nous ferons entrer la circonférence dont les points correspondent à ceux de \(L_0\)) et l'ensemble \(E_1\) des points auxquels ne correspond aucun point du domaine.

Tous les points de \(E_1\) sont intérieurs à une circonférence, intérieure elle-même à la circonférence de rayon \(1\). Les points de la frontière de \(E\), sauf ceux de la circonférence de rayon \(1\), font partie de \(E_1\). La\Sic{254} domaine \(E\) est doublement connexe, comme \(D_1\) dont il est l'image. Si donc nous considérons une courbe fermée tracée dans \(E\), tous les points de \(E_1\) seront intérieurs à cette courbe ou tous extérieurs.

Deux hypothèses sont donc possibles:

1°. Ou bien \(E_1\) se compose d'un seul point.

2°. Ou bien \(E_1\) en contient une infinité; car si \(E_1\) contient plus d'un point, il ne peut admettre de points isolés.

Soient dans cette \(2^{\text{de}}\) hypothèse \(q\), \(q_1\) et \(q_2\) trois points de \(E_1\), le premier sur la frontière de \(E\). Construisons avec ces trois points les fonctions auxiliaires d'\Name{Osgood}:
\[\varphi(w),\quad t=\log\left|\frac{1}{w}\right|.\]

Cette fonction \(t\) est harmonique dans \(E\) sauf en \(O\) où elle devient logarithmiquement infinie; elle est partout positive et tend vers \(0\) quand on se rapproche de \(q\). La fonction \(w\) est uniforme dans \(E\), parce que toute courbe fermée tracée dans \(E\), n'enveloppe aucun des points singuliers \(q\), \(q_1\), \(q_2\) ou les enveloppe tous trois.

On a donc \(t>u(d_n,0)\) et par conséquent
\[t>u(D_1,0)\] \NFolio{PO07a}{63}ce qui montre que \(u(D_1,0)\) tend vers zéro quand on se rapproche du point \(q\); on en conclurait comme au \Go{or-4-s8}{§ 8} que le point \(q\) doit se trouver sur la circonférence de rayon \(1\). Mais il n'en est pas ainsi puisque tous les points de \(E_1\) sont intérieurs à cette circonférence.

Nous sommes donc ramenés à la \(1^{\text{ère}}\) hypothèse, d'après laquelle \(E_1\) se réduit à un seul point.

Pour nous résumer, la fonction \(z\) donne la représentation conforme de \(D_1\) sur un cercle pointé.

Nous avons donc les deux domaines \(D_1\) et \(C'_0\), qui ont une partie commune \(\delta\), et représentables le \(1^{\text{er}}\) sur un cercle pointé, le second sur un cercle. Nous pouvons alors, en appliquant les procédés de M. \Name{Schwartz\Sic{255}} (Monatsberichte de l'Académie de Berlin, Octobre 1870, page 792) conclure que le domaine total:
\[D=D_1+C'_0-\delta\]
est représentable sur une sphère pointée.

\emph{En résumé, un domaine \(D\) simplement connexe quelconque est susceptible de représentation conforme soit sur un cercle} (\Go{or-4-s13}{§ 13} et \Go{or-4-s14}{14}) \emph{soit\Sic{256} une sphère pointée} (\Go{or-4-s15}{§ 15}).

Si alors nous nous reportons à la fin du \Go{or-4-s12}{§ 12}, nous verrons que le \(1^{\text{er}}\) cas ne peut être que celui où l'arc \(B'A'\) ne se réduit pas à un point et le \(2^{\text{d}}\) cas celui où cet arc se réduit à un point. On peut donc donner au critère qui permet de discerner les deux cas plusieurs formes entièrement différentes les unes des autres et différentes aussi de celle qu'avait adoptée M. \Name{Brodén}.

Revenons pour terminer à notre fonction \(Y_n\); nous avons vu que nous pouvions lui assigner une limite supérieure et une limite inférieure; mais il pourrait encore se faire qu'elle oscille entre ces limites quand \(n\) croît indéfiniment au lieu de tendre vers une limite déterminée. Les considérations précédentes montreraient qu'elle tend effectivement vers une limite déterminée qui est:
\[\frac{z-z_0}{z-z'_0}\frac{1-z'_0}{1-z_0},\]
\(z_0\) étant l'affixe du point unique auquel se réduit l'ensemble \(E_1\), tandis que \(z'_0\) est le point inverse de \(z_0\) par rapport au cercle \(C\).

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{5}{No. 5}{5. Deux variables et représentation conforme (1907)}
\Source{\emph{Rend.\ Circ.\ Mat.\ Palermo} 23 (1907), pp.~185--220}
\PaperTitle{\NFolio{PO07b}{185}LES FONCTIONS ANALYTIQUES DE DEUX VARIABLES ET LA REPRÉSENTATION CONFORME.}
\Center{Mémoire de M. Henri Poincaré (Paris).}
\Center{Adunanza del 27 gennajo 1907.}
\Head{\SecKey{5-s1}\HeadMark{5-h1913}{§ 1. Énoncé du problème}§ 1. Énoncé du problème.}
On sait que la théorie des fonctions analytiques d'une seule variable est intimement liée à celle de la représentation conforme, et quelle clarté cette considération de la représentation conforme a jetée sur les propriétés fondamentales des fonctions. Dans ces conditions, j'ai été tenté de rechercher s'il n'y aurait pas quelque chose d'analogue en ce qui concerne les fonctions de deux variables. Je n'ai obtenu, bien entendu, que des résultats partiels et fragmentaires, mais avant de les exposer, je voudrais rappeler en quelques mots les propositions fondamentales bien connues relatives aux fonctions d'une variable.

On peut se proposer deux problèmes distincts:

Soit \(Z=X+iY\) une fonction analytique de \(z=x+iy\). Soit dans le plan des \(z\) un \emph{arc de courbe \(l\)} et sur cet arc un point \(m\); soit dans le plan des \(Z\) un autre arc de courbe \(L\) et sur cet arc un point \(M\). Est-il possible de déterminer la fonction analytique \(Z\), de telle façon qu'elle soit régulière dans le voisinage du point \(m\); que \(Z\) soit au point \(M\) quand \(z\) est au point \(m\) et que \(Z\) décrive la courbe \(L\) quand \(z\) décrit la courbe \(l\)? Cela c'est \emph{le problème local,} et l'on sait qu'il comporte une infinité de solutions.

Soit maintenant dans le plan des \(z\) une \emph{courbe fermée \(l\)} limitant un certain domaine \(d\); soit dans le plan des \(Z\) une courbe fermée \(L\) limitant un domaine \(D\). Est-il possible de déterminer la fonction analytique \(Z\), de telle façon qu'elle soit régulière dans le domaine \(d\), que \(Z\) parcoure la ligne \(L\) (ou le domaine \(D\)) quand \(z\) parcourt la ligne \(l\) (ou le domaine \(d\))? Cela c'est \emph{le problème étendu;} et le principe de \Name{Dirichlet} nous apprend qu'il comporte une solution et une seule.

On peut se poser deux problèmes analogues en ce qui concerne les fonctions de deux variables. Soient \(Z=X+iY\) et \(Z'=X'+iY'\) deux fonctions analytiques des deux variables complexes \(z=x+iy\) et \(z'=x'+iy'\). Nous pouvons envisager l'espace à 4 dimensions des \(zz'\) et celui des \(ZZ'\).

\NFolio{PO07b}{186}Soit alors dans l'espace \(zz'\) une portion de surface à 3 dimensions \(s\) et sur cette surface un point \(m\). Soit dans l'espace des \(ZZ'\) une portion de surface à 3 dimensions \(S\) et sur cette surface un point \(M\). Est-il possible de déterminer les fonctions \(Z\) et \(Z'\) de telle façon qu'elles soient régulières dans le voisinage du point \(m\), que le point \(ZZ'\) soit en \(M\) quand le point \(zz'\) est en \(m\) et qu'il décrive \(S\) quand le point \(zz'\) décrit \(s\)? C'est le \emph{problème local.}

Soit maintenant dans l'espace des \(zz'\) une surface \emph{fermée} à 3 dimensions \(s\) limitant un domaine à 4 dimensions \(d\). Soit dans l'espace \(ZZ'\) une surface fermée à 3 dimensions \(S\) limitant un domaine \(D\). Est-il possible de déterminer les fouctions\Sic{257} \(Z\) et \(Z'\) de telle façon qu'elles soient régulières dans le domaine \(d\), que le point \(ZZ'\) parcoure \(S\) ou \(D\) quand le point \(zz'\) parcourt \(s\) ou \(d\)? C'est le \emph{problème étendu.}

Dans le cas où ce problème étendu est susceptible d'une solution, on ne saurait dire, sans un abus de langage, que cette solution nous fournit la \emph{représentation conforme} de \(d\) sur \(D\). Ce mot de représentation conforme suppose en effet la conservation des angles. Nous dirons donc simplement que nous obtenons ainsi la représentation \emph{régulière} de \(d\) sur \(D\).

Une première remarque, presque évidente, c'est que le problème local ne comporte pas toujours une solution. En effet les fonctions \(X\), \(Y\), \(X'\), \(Y'\) doivent satisfaire aux équations différentielles:
\[\EqKey{or-eq-1922-1}\frac{dX}{dx}=\frac{dY}{dy},\quad \frac{dX}{dy}=-\frac{dY}{dx}\tag{1}\]
et à trois autres systèmes analogues que l'on déduit de \Go{or-eq-1922-1}{(1)} en accentuant, soit les lettres \(X\) et \(Y\), soit les lettres \(x\) et \(y\), soit les quatre lettres à la fois. Ces quatre systèmes réunis forment un système \((1^{\text{bis}})\). Soient alors:
\[x=\varphi(y,x',y'),\quad X=\Phi(Y,X',Y')\]
les équations des surfaces \(s\) et \(S\). Supposons alors que le point \(zz'\) reste sur la surface \(s\) et exprimons tout en fonction de \(y\), \(x'\), \(y'\).

Désignons par des \(\partial\) ronds les dérivées partielles prises par rapport à ces trois variables, \(x\) étant liée à ces trois variables par l'équation de la surface \(x=\varphi\). Continuons à désigner par des \(d\) ordinaires les dérivées par rapport aux 4 variables supposées indépendantes. Nous aurons alors:
\[\EqKey{or-eq-1923-2}\frac{\partial X}{\partial y}=\frac{dX}{dy}+\frac{dX}{dx}\frac{d\varphi}{dy}\tag{2}\]
plus onze autres équations que l'on déduira de \Go{or-eq-1923-2}{(2)} en changeant \(y\) en \(x'\) ou en \(y'\); ou bien \(X\), en \(Y\), \(X'\) ou \(Y'\). L'ensemble de ces 12 équations formera le système \((2^{\text{bis}})\).

Si alors entre les 8 équations \((1^{\text{bis}})\) et les 12 équations \((2^{\text{bis}})\) on élimine les 16 dérivées partielles \(\frac{dX}{dx}\), \(\frac{dX}{dy}\), etc., il restera 4 équations linéaires entre les 12 dérivées partielles \(\frac{\partial X}{\partial y}\), etc.; c'est ce que nous appellerons le système \Go{or-eq-1951-3}{(3)}.

\NFolio{PO07b}{187}D'autre part, si le point \(ZZ'\) reste sur la surface \(S\) dont l'équation est \(X=\Phi\), on aura:
\[\EqKey{or-eq-1925-4}\frac{\partial X}{\partial y}=\frac{d\Phi}{dY}\frac{\partial Y}{\partial y}+\frac{d\Phi}{dX'}\frac{\partial X'}{\partial y}+\frac{d\Phi}{dY'}\frac{\partial Y'}{\partial y}\tag{4}\]
avec deux autres équations déduites de \Go{or-eq-1925-4}{(4)} en changeant \(y\) en \(x'\) ou \(y'\) et qui avec \Go{or-eq-1925-4}{(4)} formeront le système \((4^{\text{bis}})\). On remplacera dans le système \Go{or-eq-1951-3}{(3)} les trois dérivées
\[\frac{\partial X}{\partial y},\quad \frac{\partial X}{\partial x'},\quad \frac{\partial X}{\partial y'}\]
par leurs valeurs données par le système \((4^{\text{bis}})\) et il restera 4 équations entre les trois fonctions inconnues \(Y\), \(X'\), \(Y'\) et leurs dérivées partielles par rapport aux variables indépendantes \(y\), \(x'\), \(y'\). On aurait donc à trouver \emph{trois} fonctions inconnues satisfaisant à \emph{quatre} équations différentielles, ce qui en général est impossible.

\Head{\SecKey{5-s2}\HeadMark{5-h1926}{§ 2. Principes de la classification des surfaces}§ 2. Principes de la classification des surfaces.}
A ce point de vue les surfaces \(s\) peuvent se répartir en plusieurs classes.

Il peut arriver qu'aucune transformation ne transforme \(s\) en elle-même. Je m'explique; les transformations que je vais envisager sont celles qui changent le point \(x\), \(y\), \(x'\), \(y'\) dans le point \(X\), \(Y\), \(X'\), \(Y'\) de telle façon que \(X+iY\) et \(X'+iY'\) soient fonctions analytiques de \(x+iy\) et \(x'+iy'\).

Ce sont les transformations que j'ai envisagées dans le § précédent, ce sont les seules que, sauf avis contraire, j'envisagerai désormais.

Qu'arrive-t-il alors si aucune transformation de cette forme ne transforme \(s\) en elle-même? Il en résulte évidemment que si le \emph{problème local} comporte une solution, il n'en comporte certainement qu'une. Car si deux transformations \(T\) et \(T_1\) changeaient \(s\) en \(S\), la transformation inverse \(T_1^{-1}\) changerait \(S\) en \(s\), de sorte que la combinaison \(TT_1^{-1}\) changerait la surface \(s\) en elle-même.

Nous verrons plus loin comment on peut dans ce cas reconnaître si le problème local comporte une solution par des calculs qui peuvent être longs mais qui restent élémentaires.

Si au contraire il existe des transformations qui changent \(s\) en elle-même, le problème local ne saurait comporter une solution sans en comporter plusieurs. Nous sommes ainsi conduits à étudier les transformations des surfaces \(s\) en elles-mêmes et à fonder sur ces transformations et les groupes qu'elles forment une classification de ces surfaces.

Nous nous attacherons surtout aux groupes continus formés de semblables transformations. Soit \(s\) une surface quelconque; soit \(G\) le groupe de \(s\), c'est-à-dire le groupe des transformations qui n'altèrent pas \(s\); soit \(s'\) une autre surface, soit \(G'\) le groupe de \(s'\).

Soient
\[T_1,\quad T_2,\ldots\] \NFolio{PO07b}{188}les diverses substitutions de \(G\). Si le groupe \(G'\) est le transformé de \(G\) par une transformation \(U\) quelconque, c'est-à-dire si les diverses transformations de \(G'\) sont
\[U^{-1}T_1U,\quad U^{-1}T_2U,\ldots\]
nous dirons que \(G\) et \(G'\), ou bien encore que \(s\) et \(s'\) appartiennent à la même classe.

Pour que le problème local soit possible, il est évidemment nécessaire que \(s\) et \(S\) appartiennent à la même classe et par conséquent que leurs groupes soient isomorphes.

\Head{\SecKey{5-s3}\HeadMark{5-h1936}{§ 3. Classification des groupes}§ 3. Classification des groupes.}
Je ne ferai pour le moment intervenir dans la classification des surfaces \(s\) que les transformations infinitésimales de ces surfaces en elles-mêmes; de sorte que nous avons à rechercher les groupes \emph{continus} \(G\) qui n'altèrent pas ces surfaces, et parmi ces groupes continus nous sommes d'abord amenés à distinguer les groupes continus \emph{finis} et les groupes continus \emph{infinis.}

Envisageons d'abord les groupes continus finis. Leurs substitutions doivent, comme nous l'avons dit, être de la forme suivante:
\[[z,z',z_0,z'_0;f(z,z'),f'(z,z'),f_0(z_0\,z'_0\Sic{258}),f'_0(z_0,z'_0)],\]
où \(z\) et \(z'\) sont les variables complexes \(x+iy\) et \(x'+iy'\), où \(z_0\) et \(z'_0\) sont leurs imaginaires conjuguées \(x-iy\) et \(x'-iy'\), où \(f(z,z')\), \(f'(z,z')\) sont des fonctions analytiques de \(z\) et de \(z'\), et où \(f_0(z_0,z'_0)\), \(f'_0(z_0,z'_0)\) sont imaginaires conjuguées de \(f(z,z')\), \(f'(z,z')\). Si nous considérons le groupe formé par les substitutions
\[[z,z';f(z,z'),f'(z,z')]\]
en nous abstenant momentanément de considérer \(z_0\) et \(z'_0\), ce groupe est un groupe continu fini à 2 variables.

Or on sait former tous les groupes continus finis à 2 variables; les méthodes de \Name{Lie} permettent de le faire. Je me bornerai à renvoyer à \Name{Lie} lui-même \Fn{\Name{Sophus Lie}, \emph{Theorie der Transformationsgruppen,} III. Abschnitt, Abtheilung 1 et 2 (Leipzig, Teubner, 1893).} ou bien à \Name{Campbell} \Fn{\Name{Campbell}, \emph{Introductory Treatise on} \Name{Lie}\emph{'s Theorie\Sic{259} of Finite Continuous Transformation Groups} (Oxford, Clarendon Press, 1903).}.

On verra que ces groupes se ramènent à 27 types dont les principaux sont le groupe linéaire général à deux variables et ses sous-groupes, le groupe des substitutions linéaires à une variable portant séparément sur \(z\) et sur \(z'\), le groupe
\[(q,xq,\ldots,x^{r}q,yq,p,xp,x^{2}p+rxyq)\]
et leurs sous-groupes.

Toutefois ces groupes ne sont pas ainsi mis encore sous la forme qui nous convient. En effet dans la théorie générale des groupes, on considère un groupe d'ordre \NFolio{PO07b}{189}\(r\) comme dérivé de \(r\) substitutions infinitésimales
\[\tau_1,\quad \tau_2,\ldots,\tau_r\]
et alors toutes les transformations infinitésimales du groupe sont de la forme
\[\alpha_1\tau_1+\alpha_2\tau_2+\cdots+\alpha_r\tau_r,\]
où les coefficients \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_r\) sont \emph{réels} ou \emph{imaginaires.}

Au contraire, dans des recherches comme celle-ci, il convient de définir un groupe dérivé de \(r\) substitutions infinitésimales
\[\tau_1,\quad \tau_2,\ldots,\tau_r\]
celui dont toutes les transformations infinitésimales sont de la forme
\[\alpha_1\tau_1+\alpha_2\tau_2+\cdots+\alpha_r\tau_r,\]
\emph{les coefficients \(\alpha\) étant tous réels.}

Soit, pour prendre un exemple simple, le groupe dont toutes les transformations infinitésimales sont
\[(\alpha+i\beta)\frac{df}{dz}+(\alpha'+i\beta')\frac{df}{dz'},\]
\(\alpha\), \(\beta\), \(\alpha'\), \(\beta'\) étant 4 constantes réelles.

Au point de vue ordinaire, ce groupe est d'ordre 2 et dérive des 2 substitutions fondamentales
\[\frac{df}{dz},\quad \frac{df}{dz'}.\]

Au point de vue nouveau, il est d'ordre 4 et dérive des 4 substitutions fondamentales
\[\frac{df}{dz},\quad i\frac{df}{dz},\quad \frac{df}{dz'},\quad i\frac{df}{dz'}.\]

Pour bien faire comprendre ce qu'il y a à faire, j'opérerai sur le groupe linéaire général. Ce groupe dérive des 8 substitutions fondamentales suivantes \(\Big(\)j'écris partout \(p\) et \(p'\) au lieu de \(\frac{df}{dz}\), \(\frac{df}{dz'}\Big)\):
\[\begin{gathered} A=p,\quad A'=p';\quad B=zp,\quad B'=z'p';\quad C=z'p,\quad C'=zp' \\ D=z(zp+z'p'),\quad D'=z'(zp+z'p'), \end{gathered}\]
avec les équations de structure:
\[\begin{gathered} (A,B)=A,\quad (A',B')=A',\quad (A,C')=A',\quad (A',C)=A \\ (A,D)=2B+B',\quad (A',D')=2B'+B,\quad (A,D')=C,\quad (A',D)=C' \\ (B,C)=-C,\quad (B,C')=C',\text{ etc.} \end{gathered}\]

Au point de vue nouveau, nous devons regarder le groupe comme d'ordre 16 et comme dérivé des 16 substitutions
\[\begin{gathered} A,\quad A',\quad B,\quad B',\quad C,\quad C',\quad D,\quad D' \\ iA,\quad iA',\quad iB,\quad iB',\quad iC,\quad iC',\quad iD,\quad iD'. \end{gathered}\]

\NFolio{PO07b}{190}Quant aux nouvelles équations de structure, elles se déduiront aisément des anciennes; ainsi l'équation
\[(A,B)=A\]
nous donnera:
\[(A,B)=A,\quad (iA,B)=iA,\quad (A,iB)=iA,\quad (iA,iB)=-A.\]

Le groupe linéaire étant ainsi envisagé comme d'ordre 16 et ses équations de structure étant formées, on aura à rechercher tous ses sous-groupes; on sait qu'il y a des méthodes générales pour les former.

Je citerai seulement quelques exemples; nous pouvons prendre le groupe dérivé des huit substitutions
\[\EqKey{or-eq-1950-1}e^{i\theta}A,\quad e^{i\theta'}A',\quad B,\quad B',\quad e^{i(\theta-\theta')}C,\quad e^{i(\theta'-\theta)}C',\quad e^{-i\theta}D,\quad e^{-i\theta'}D',\tag{1}\]
où \(\theta\) et \(\theta'\) sont des angles réels quelconques, ou bien encore:
\[\EqKey{or-eq-1950-2}\alpha'C-\alpha C',\quad i(\alpha'C+\alpha C'),\quad iB,\quad iB',\quad A+\alpha D,\quad i(A-\alpha D),\quad A'+\alpha'D',\quad i(A'-\alpha'D'),\tag{2}\]
où \(\alpha\) et \(\alpha'\) sont des constantes quelconques, réelles ou complexes.

Quand on suppose en particulier \(\theta=\theta'\Sic{260}\), le groupe \Go{or-eq-1950-1}{(1)} se réduit au groupe \emph{réel}
\[\EqKey{or-eq-1951-3}A,\quad A',\quad B,\quad B',\quad C,\quad C',\quad D,\quad D';\tag{3}\]
quand on suppose \(\alpha=\alpha'=-1\), le groupe \Go{or-eq-1950-2}{(2)} se réduit au groupe
\[\EqKey{or-eq-1951-4}C-C',\quad i(C+C'),\quad iB,\quad iB',\quad A-D,\quad i(A+D),\quad A'-D',\quad i(A'+D')\tag{4}\]
qui est celui des transformations qui n'altèrent pas l'hypersphère:
\[zz_0+z'z'_0=1.\]

On peut se demander si ces groupes peuvent toujours se ramener aux \emph{groupes réels} étudiés par \Name{Lie} (l. c., III. Abschnitt, pages 360 et suiv.). Nous remarquerons d'abord que tous les groupes \Go{or-eq-1950-1}{(1)} sont isomorphes et se ramènent au groupe réel \Go{or-eq-1951-3}{(3)} par un changement de variables, en posant:
\[z=z_1e^{i\theta},\quad z'=z'_1e^{i\theta'}.\]

De même, tous les groupes \Go{or-eq-1950-2}{(2)} sont isomorphes et se ramènent au groupe \Go{or-eq-1951-4}{(4)} par un changement de variables, en posant:
\[z=-\alpha z_1,\quad z'=-\alpha'z'_1.\]

Mais il n'y a pas moyen de ramener par un changement de variables analogues le groupe \Go{or-eq-1951-4}{(4)} au groupe \Go{or-eq-1951-3}{(3)}. Le problème que nous nous proposons ici est donc plus général que celui qui a été résolu par \Name{Lie} dans le chapitre cité. Mais il présente avec lui une grande parenté et il peut être résolu par des procédés analogues sur lesquels nous n'insisterons pas ici.

Supposons donc que l'on ait formé par ces moyens un groupe \(g\) d'ordre \(r\), dont toutes les transformations sont de la forme:
\[[z,z';f(z,z'),f'(z,z')],\]
\(f\) et \(f'\) étant analytiques, et dont d'autre part chaque transformation finie est une puissance \emph{réelle} d'une transformation infinitésimale, tandis que chaque transformation \NFolio{PO07b}{191}infinitésimale est une combinaison linéaire à coefficients \emph{réels} de \(r\) transformations fondamentales.

Les considérations qui précèdent permettent de former tous les groupes \(g\) qui satisfont à ces conditions; quand on connaitra\Sic{261} l'un de ces groupes \(g\) on formera immédiatement le groupe \(G\) correspondant qui a pour transformations:
\[[z,z',z_0,z'_0;f(z,z'),f'(z,z'),f_0(z_0,z'_0),f'_0(z_0,z'_0)].\]

Mais il n'est pas encore certain qu'à ce groupe \(G\) corresponde une classe de surfaces \(s\) et c'est ce qu'il nous reste à examiner.

Si le groupe \(G\) est d'ordre 1, il existe un système de lignes à une dimension qui sont inaltérées par le groupe, et qui sont définies par des équations différentielles. Toute surface à 3 dimensions engendrée par ces lignes est inaltérée par le groupe; de sorte qu'à ce groupe \(G\) correspondront une infinité de surfaces \(s\) dépendant d'une fonction arbitraire de deux variables.

Si le groupe \(G\) est d'ordre 2, il existe un système de surfaces à 2 dimensions qui sont inaltérées par le groupe et qui sont définies par des équations différentielles. Toute surface à 3 dimensions engendrée par ces surfaces à 2 dimensions est inaltérée par le groupe; de sorte qu'à ce groupe \(G\) correspondront une infinité de surfaces \(s\) dépendant d'une fonction arbitraire d'une seule variable.

Si le groupe \(G\) est d'ordre 3, il existe un système de surfaces à 3 dimensions qui sont inaltérées par le groupe et qui sont définies par des équations différentielles. A ce groupe \(G\) correspondent donc une infinité de surfaces \(s\) dépendant d'une constante arbitraire.

Si donc le groupe est d'ordre 3 au plus, il y a toujours une classe correspondante de surfaces \(s\). Qu'arrive-t-il maintenant si le groupe est d'ordre plus élevé? Soient
\[A_1,A_2,\ldots,A_r\]
les transformations infinitésimales du groupe; on aura:
\[A_k=X_k\frac{df}{dz}+X'_k\frac{df}{dz'}+X_{0k}\frac{df}{dz_0}+X'_{0k}\frac{df}{dz'_0},\]
où \(X_k\) et \(X'_k\) sont des fonctions de \(z\) et \(z'\), tandis que \(X_{0k}\) et \(X'_{0k}\) sont les fonctions imaginaires conjuguées de \(z_0\) et \(z'_0\).

Si \(f\) est le \(1^{\text{er}}\) membre de l'équation de la surface \(s\), la fonction \(f\) doit satisfaire à l'équation aux dérivées partielles
\[A_k=0,\]
sinon identiquement, du moins pour \(f=0\).

Formons donc un déterminant de 4 lignes
\[|X_k\ X'_k\ X_{0k}\ X'_{0k}|,\]
\(k\) prenant 4 des \(r\) valeurs \(1\), \(2\), \(\ldots\), \(r\). Plusieurs cas peuvent se présenter:

1° Ou bien tous les déterminants ainsi formés s'annulent identiquement; alors le groupe \(G\) n'est pas transitif, il existe une infinité de surfaces \(s\), définies par des équations \NFolio{PO07b}{192}différentielles et dépendant d'une constante arbitraire, et qui ne sont pas altérées par le groupe.

C'est ce qui arrive par exemple pour le groupe dérivé de
\[\begin{aligned} iB&=zp-z_0p_0, \\ iB'&=z'p'-z'_0p'_0, \\ C-C'&=z'p-zp'+z'_0p_0-z_0p'_0, \\ i(C+C')&=z'p+zp'-z'_0p_0-z_0p'_0. \end{aligned}\]
J'ai écrit \(p\), \(p_0\), etc., au lieu de \(\frac{df}{dz}\), \(\frac{df}{dz_0}\), etc. Le groupe étant d'ordre 4, on n'a qu'un seul déterminant,
\[\begin{vmatrix} z & 0 & -z_0 & 0 \\ 0 & z' & 0 & -z'_0 \\ z' & -z & z'_0 & -z_0 \\ z' & z & -z'_0 & -z_0 \end{vmatrix},\]
qui est identiquement nul, et on voit en effet que les surfaces
\[zz_0+z'z'_0=K,\]
où \(K\) est une constante arbitraire, ne sont pas altérées par le groupe.

2° Ou bien tous les déterminants ne s'annulent pas identiquement; mais ils s'annulent tous à la fois quand on a:
\[\EqKey{or-eq-1966-5}F(z,z',z_0,z'_0)=0.\tag{5}\]

L'équation \Go{or-eq-1966-5}{(5)} définit alors une surface à 3 dimensions. Cela nécessite quelques explications. Le \(1^{\text{er}}\) membre de l'équation \Go{or-eq-1966-5}{(5)} est complexe, de sorte qu'il semblerait que cette équation équivaut à deux équations \emph{réelles} entre \(x\), \(y\), \(x'\), \(y'\) qui définiraient une surface à \emph{deux} dimensions. Les équations de cette surface à deux dimensions devraient alors s'écrire:
\[\left\{\begin{aligned} F(z,z',z_0,z'_0)&=0, \\ F_0(z_0,z'_0,z,z')&=0, \end{aligned}\right.\tag{$5^{\text{bis}}$}\]
\(F_0\) étant ce que devient \(F\) quand on chage\Sic{262} \(i\) en \(-i\) dans ses coefficients.

Mais on doit observer que \(X_{0k}\) et \(X'_{0k}\) sont imaginaires conjugués de \(X_k\) et \(X'_k\). Donc quand on changera \(i\), \(z\), \(z'\), \(z_0\), \(z'_0\) en \(-i\), \(z_0\), \(z'_0\), \(z\), \(z'\), il arrivera que \(X_k\) et \(X_{0k}\) s'échangeront de même que \(X'_k\) et \(X'_{0k}\) et les déterminants ne changeront pas. On aura donc:
\[F(z,z',z_0,z_0\Sic{263})=F_0(z_0,z'_0,z,z'),\]
de sorte que les deux équations \((5^{\text{bis}})\) ne sont pas distinctes et définissent par conséquent une surface à 3 dimensions.

S'il existe une surface \(s\) inaltérée par le groupe, ce ne pourra être que la surface \Go{or-eq-1966-5}{(5)}; je dis maintenant que cette surface \Go{or-eq-1966-5}{(5)} n'est effectivement pas altérée par le groupe. Soit en effet \(T\) une transformation quelconque du groupe; alors les substitutions infinitésimales \NFolio{PO07b}{193}\[T^{-1}A_kT\]
seront les transformées par \(T\) des substitutions fondamentales \(A_k\) du groupe.

Si on forme un déterminant \(\Delta\) avec 4 substitutions \(A_k\) comme on vient de l'expliquer, puis qu'on forme de la même manière un déterminant \(\Delta'\) avec les 4 substitutions \(T^{-1}A_kT\), ce déterminant \(\Delta'\) sera le transformé de \(\Delta\) par la transformation \(T\).

\(F\) est par définition le plus grand commun diviseur des déterminants \(\Delta\); de même le plus grand commun diviseur des déterminants \(\Delta'\) sera le transformé de \(F\) par \(T\).

Mais comme \(T\) fait partie du groupe, les substitutions \(T^{-1}A_kT\) sont des combinaisons linéaires à coefficients constants des \(A_k\); les déterminants \(\Delta'\) seront donc aussi des combinaisons linéaires des \(\Delta\); le plus grand commun diviseur des \(\Delta'\) sera donc égal à celui des \(\Delta\) à un facteur constant près. Donc \(F\) se reproduit à un facteur constant près quand on lui applique la transformation \(T\). Donc la surface \Go{or-eq-1966-5}{(5)} n'est pas altérée par cette transformation. \Name{c. q. f. d.}

C'est ce qui arrive par exemple pour le groupe \Go{or-eq-1951-4}{(4)} où les fonctions qui jouent le rôle de \(X_k\), etc. sont:
\[\begin{array}{ccccc} iB & z & 0 & -z_0 & 0 \\ iB' & 0 & z' & 0 & -z'_0 \\ C-C' & z' & -z & z'_0 & -z_0 \\ i(C+C') & z' & z & -z'_0 & -z_0 \\ A-D & 1-z^{2} & -zz' & 1-z_0^{2} & -z_0z'_0 \\ i(A+D) & 1+z^{2} & zz' & -1-z_0^{2} & -z_0z'_0 \\ A'-D' & -zz' & 1-z'^{2} & -z_0z'_0 & 1-z_0'^{2} \\ i(A'+D') & zz' & 1+z'^{2} & -z_0z'_0 & -1-z_0'^{2}. \end{array}\]

En formant les déterminants \(\Delta\) on voit qu'ils ont pour plus grand commun diviseur
\[zz_0+z'z'_0-1.\]

Le groupe n'altère donc pas l'hypersphère
\[zz_0+z'z'_0=1.\]

3° Ou bien les déterminants \(\Delta\) sont premiers entre eux. Dans ce cas il n'y a pas de surface \(s\) inaltérée par le groupe \(G\).

C'est ce qui arrive pour le groupe \Go{or-eq-1951-3}{(3)}; nous voyons en effet que deux de nos déterminants \(\Delta\) (obtenus respectivement avec les substitutions \(A\), \(A'\), \(B\), \(C'\) ou \(A\), \(A'\), \(B'\), \(C\)) s'écrivent:
\[\begin{vmatrix} 1 & 0 & 1 & 0 \\ 0 & 1 & 0 & 1 \\ z & 0 & z_0 & 0 \\ 0 & z & 0 & z_0 \end{vmatrix}=(z-z_0)^{2},\quad \begin{vmatrix} 1 & 0 & 1 & 0 \\ 0 & 1 & 0 & 1 \\ z' & 0 & z'_0 & 0 \\ 0 & z' & 0 & z'_0 \end{vmatrix}=(z'-z'_0)^{2}\] \NFolio{PO07b}{194}et n'ont aucun commun diviseur; les déterminants ne peuvent s'annuler à la fois que si l'on a:
\[z=z^0,\quad z'=z_0\Sic{264},\]
ce qui définit une surface à 2 et non pas à 3 dimensions.

Je terminerai en citant un exemple d'une classe de surfaces \(s\) où le groupe \(G\) est continu \emph{d'ordre infini.} Soit en effet la surface
\[z=z_0.\]

Cette surface est évidemment inaltérée par le groupe
\[[z,z',z_0,z'_0;\varphi(z),f(z,z'),\varphi(z_0),f_0(z_0,z'_0)],\]
où \(\varphi\) est une fonction réelle arbitraire, \(f\) et \(f_0\) deux fonctions complexes arbitraires, imaginaires conjuguées l'une de l'autre.

\Head{\SecKey{5-s4}\HeadMark{5-h1980}{§ 4. Définition des invariants}§ 4. Définition des invariants.}
Proposons-nous le problème suivant, analogue au problème local. Soit \(s\) une surface quelconque et \(m\) un point sur cette surface; soit \(S\) une autre surface et \(M\) un point sur cette surface. Peut-on trouver une transformation qui change \(s\) en \(S'\), \(S'\) ayant avec \(S\) au point \(M\) un contact du \(n^{\text{e}}\) ordre?

Nous pourrons, sans restreindre la généralité, supposer que \(m\) et \(M\) sont à l'origine des coordonnées. Nous mettrons alors l'équation de la surface \(S\) sous la forme:
\[\EqKey{or-eq-1982-1}F(X,Y,X',Y')=0\tag{1}\]
et nous supposerons \(F\) développé suivant les puissances de \(X\), \(Y\), \(X'\), \(Y'\); nous avons besoin, pour notre objet, de connaître ce développement jusqu'aux termes du \(n^{\text{e}}\) ordre inclusivement, ce qui suppose:
\[N=\frac{(n+1)(n+2)(n+3)(n+4)}{24}-1\]
coefficients arbitraires, que nous appellerons les coefficients \(A\); mais nous pouvons aussi, sans restreindre la généralité, supposer que \(F\) est de la forme
\[F=X-\Phi(Y,X',Y')\]
et il ne reste plus alors que
\[N'=\frac{(n+1)(n+2)(n+3)}{6}-1\]
coefficients arbitraires réels que nous appellerons les coefficients \(A'\).

L'équation de la surface \(s\) pourra se mettre sous la forme
\[\EqKey{or-eq-1983-2}x=\varphi_1(u,v,w),\quad y=\varphi_2(u,v,w),\quad x'=\varphi_3(u,v,w),\quad y'=\varphi_4(u,v,w),\tag{2}\]
\(\varphi_1\), \(\varphi_2\), \(\varphi_3\), \(\varphi_4\) étant 4 fonctions réelles développables suivant les puissances de 3 paramètres \(u\), \(v\), \(w\); nous avons besoin de ce développement jusqu'aux termes du \(n^{\text{e}}\) ordre inclusivement, ce qui suppose \(4N'\) coefficients arbitraires réels que nous appellerons les coefficients \(B\).

\NFolio{PO07b}{195}Ici encore ce nombre peut être réduit; car nous pouvons, sans restreindre la généralité, supposer
\[y=u,\quad x'=v,\quad y'=w\]
et il ne reste plus alors que \(N'\) coefficients arbitraires réels que j'appellerai les coefficients \(B'\).

Enfin, les équations de la transformation peuvent s'écrire:
\[\EqKey{or-eq-1985-3}Z=\psi(z,z'),\quad Z'=\psi_1(z,z'),\tag{3}\]
\(\psi\) et \(\psi_1\) étant deux fonctions analytiques complexes développables suivant les puissances de \(z\) et de \(z'\): nous avons besoin des termes jusqu'au \(n^{\text{e}}\) ordre, ce qui fait
\[2\left[\frac{(n+1)(n+2)}{2}-1\right]\]
coefficients arbitraires complexes, ou, ce qui revient au même,
\[N''=2n^{2}+6n\]
coefficients arbitraires réels que nous appellerons les coefficients \(C\).

Cela posé, nous pouvons dans les équations \Go{or-eq-1985-3}{(3)} séparer les parties réelles et imaginaires, ce qui nous donne:
\[\EqKey{or-eq-1986-4}X=\varphi_1,\quad Y=\varphi_2,\quad X'=\varphi_3,\quad Y'=\varphi_4,\tag{4}\]
les \(\varphi\) étant des fonctions développées suivant les puissances de \(x\), \(y\), \(x'\), \(y'\).

Si dans les équations \Go{or-eq-1986-4}{(4)} on remplace \(x\), \(y\), \(x'\), \(y'\) par leurs valeurs \Go{or-eq-1983-2}{(2)}, on aura \(X\), \(Y\), \(X'\), \(Y'\) en fonctions de \(u\), \(v\), \(w\), sous la forme:
\[\EqKey{or-eq-1987-5}X=\theta_1(u,v,w),\quad Y=\theta_2(u,v,w),\quad X'=\theta_3(u,v,w),\quad Y'=\theta_4(u,v,w)\tag{5}\]
et ce seront les équations de la surface \(S'\).

Pour exprimer que \(S\) et \(S'\) ont un contact du \(n^{\text{e}}\) ordre, substituons dans \(F\), à la place de \(X\), \(Y\), \(X'\), \(Y'\) leurs valeurs \Go{or-eq-1987-5}{(5)}; nous aurons \(F\) développé suivant les puissances de \(u\), \(v\), \(w\): c'est ce que nous appellerons le développement \Go{or-eq-2065-6}{(6)}. La condition à exprimer c'est que tous les termes de ce développement, jusqu'au \(n^{\text{e}}\) ordre inclusivement, sont nuls. Comme les termes de degré zéro sont nuls d'eux mêmes, cela fait \(N'\) coefficients qui doivent s'annuler. Et ces coefficients sont égaux à des polynômes entiers par rapport aux \(A\), aux \(B\) et aux \(C\) et d'ailleurs linéaires et homogènes par rapport aux \(A\).

Nous avons donc \(N'\) équations à satisfaire. Si nous considérons les \(A\) et les \(B\) (c'est-à-dire les deux surfaces \(s\) et \(S\)) comme donnés et les \(C\) (c'est-à-dire la transformation) comme inconnus, nous avons \(N''\) inconnues. Pour \(n<9\), nous avons:
\[N''>N',\]
c'est-à-dire plus d'inconnues que d'équations. Pour \(n\geqq 9\) nous avons
\[N''<N',\]
c'est-à-dire plus d'équations que d'inconnues.

Le problème serait donc toujours possible pour \(n<9\) et généralement impossible \NFolio{PO07b}{196}pour \(n\geqq 9\); mais il convient d'examiner la chose de plus près. Supposons que l'on élimine les \(C\) entre les \(N'\) relations, combien restera-t-il de relations distinctes entre les \(A\) et les \(B\)? Pour nous en rendre compte nous allons procéder par différentiation. Supposons que l'on ait écrit les équations \Go{or-eq-1982-1}{(1)} et \Go{or-eq-1983-2}{(2)} sous la forme particulière où les \(A\) et les \(B\) se réduisent aux \(A'\) et aux \(B'\); ce qui, comme nous l'avons vu, ne restreint pas la généralité. Nos relations seront satisfaites quand les deux surfaces \(s\) et \(S\) seront identiques et que la transformation se réduira à la transformation identique; c'est-à-dire quand chaque \(A'\) sera égal au \(B'\) correspondant, quand chaque \(C\) se réduira à la valeur \(C_0\) (\(C_0\) étant égal suivant les cas à \(0\) ou à \(1\)) qui correspond à la substitution identique. Donnons ensuite aux \(A'\) et aux \(C\) des accroissements infiniment petits, de telle sorte que l'on ait:
\[A'_i=B'_i+\delta A'_i,\quad C=C_0+\delta C.\]

En différentiant nos \(N'\) équations nous obtiendrons \(N'\) relations linéaires entre les \(N'\) différentielles \(\delta A'\) et les \(N''\) différentielles \(C\)\Sic{265}. Ces relations sont toutes distinctes, et en effet chacune d'elles ne contiendra que l'une des différentielles \(\delta A'\), et cela avec le coefficient \(1\). Par exemple, celle d'entre elles que l'on obtiendra en égalant à \(0\) le coefficient de \(u^{2}vw\) du développement \Go{or-eq-2065-6}{(6)} ne contiendra que le \(\delta A'\) du coefficient de \(Y^{2}X'Y'\) dans le développement \Go{or-eq-1982-1}{(1)}.

Éliminons maintenant l'un des \(\delta C\), que nous appellerons \(\delta C_1\). Cette différentielle figurera dans l'une au moins de nos relations, sans quoi on pourrait satisfaire à nos relations en annulant tous les \(\delta A'\) et sans annuler tous les \(\delta C\); supposons donc que \(\delta C_1\) figure dans la relation qui contient \(\delta A'_1\); alors en retranchant cette relation de chacune des autres après l'avoir multipliée par un coefficient convenable, on éliminera \(\delta C_1\) et il restera \(N'-1\) équations linéaires; elles seront toutes distinctes, car chacun des \(\delta A'\) autres que \(\delta A'_1\) figurera dans une de ces équations et dans une seule.

En y faisant \(\delta A'_1=0\), nous aurons des équations de même forme sur lesquelles nous pourrons opérer comme sur les précédentes, en éliminant \(\delta C_2\) et réduisant d'une unité le nombre des relations, à moins que l'on ne puisse y satisfaire en annulant tous les \(\delta A'\), sans annuler tous les \(\delta C\), et ainsi de suite.

On voit ainsi que le nombre cherché des relations distinctes est égal à
\[N'-N''+P,\]
\(P\) étant le nombre de manières de satisfaire aux équations données en annulant tous les \(\delta A'\) sans annuler tous les \(\delta C\).

Or toute solution de ces équations, où \(\delta A'=0\), et où par conséquent la surface \(S\) ne change pas, correspond à une transformation infinitésimale qui change \(S\) en elle-même, ou tout au moins en une surface présentant avec \(S\) un contact d'ordre \(n\) au point \(M\).

Donc \(P\) n'est autre chose que l'ordre de ce groupe. Il ne faudrait pas croire que \(P\) est l'ordre du groupe \(G\) défini plus haut. En effet nous ne devons prendre parmi les substitutions du groupe que celles qui conservent le point \(M\), ce qui réduit déjà \NFolio{PO07b}{197}l'ordre de 3 unités. D'autre part, supposons par exemple que le point \(M\) soit l'origine, et que nous considérions un polynôme du \(n^{\text{e}}\) ordre en \(x\), \(y\), \(x'\), \(y'\), s'annulant à l'origine (c'est-à-dire en \(M\)); ce polynôme sera transformé en une série ordonnée suivant les puissances de \(x\), \(y\), \(x'\), \(y'\), et s'annulant à l'origine; \emph{si dans cette série les termes d'ordre \(n\) et d'ordre plus petit sont identiques au polynôme primitif,} la transformation correspondante sera une de celles que \Name{Lie} appelle dans son Chapitre 28 une \emph{transformation d'ordre \(n+1\).} Au point de vue qui nous occupe, elle correspondra à des \(\delta C\) nuls et devra être regardée comme une transformation identique. De ce fait encore l'ordre se trouve réduit. Ainsi \(P\) n'est pas égal à l'ordre \(r\) de \(G\), mais c'est l'ordre du groupe formé par celles des transformations de \(G\) qui conservent l'origine \(M\) et qui sont au plus de l'ordre \(n\) au sens de \Name{Lie}. On voit que pour \(n\) très grand, \(P\) se réduit à \(r-3\).

Quoi qu'il en soit, le nombre de nos relations distinctes eutre\Sic{266} les \(A'\) et les \(B'\) est
\[N'-N''+P.\]

Ces relations expriment que les deux surfaces \(S\) et \(s\) peuvent être transformées de façon à être amenées à avoir un contact d'ordre \(n\). Si \(s\) est donnée, il faut que les coefficients de \(S\) satisfassent à \(N'-N''+P\) conditions, c'est-à-dire que \(N'-N''+P\) fonctions de ces coefficients, \emph{que nous appellerons les invariants du \(n^{\text{e}}\) ordre de notre surface \(S\),} aient des valeurs convenables; je n'insiste pas sur les détails de la démonstration qui devrait être conduite comme dans tous les cas analogues.

Nous arrivons donc à la règle suivante qui nous fait voir l'importance de ces invariants: \emph{pour que deux surfaces \(s\) et \(S\) puissent être transformées l'une de l'autre, il faut qu'aux points correspondants tous les invariants de tous les ordres des deux surfaces aient même valeur.}

\Head{\SecKey{5-s5}\HeadMark{5-h2000}{§ 5. Étude de quelques cas simples}§ 5. Étude de quelques cas simples.}
Supposons d'abord que le groupe \(G\) se réduise à la substitution identique, c'est-à-dire que \(s\) et \(S\) ne soient inaltérées par aucune transformation; nous savons que si le problème local admet une solution, il n'en admet qu'une. Considérons un système quelconque d'invariants, 3 au moins; soit \(m_1\) un point de \(s\). Pour savoir quel est le point \(M_1\) de \(S\) qui peut correspondre à \(m_1\), il faut chercher quel est le point de \(S\) qui a mêmes invariants que \(m_1\). Le point \(M_1\) est déterminé par cette condition; de sorte que nous savons quel est le point de \(S\) qui \emph{peut} correspondre à chacun des points de \(s\); il reste à vérifier si la correspondance ainsi définie entre les points des deux surfaces, définit une transformation de la forme cherchée.

Supposons maintenant que le groupe \(G\) soit d'ordre 1; les points de \(S\) qui ont mêmes invariants que \(m_1\) sont alors en nombre infini, ils forment une ligne sur \(S\); si d'ailleurs la transformation de \(s\) en \(S\) est possible, elle l'est d'une infinité de manières, de sorte que n'importe quel point \(M_1\) de la ligne \(L\) peut correspondre à \(m_1\). Considerant \NFolio{PO07b}{198}\Sic{267} donc un point \(m_1\) quelconque de \(s\), et la ligne \(L\) correspondante de \(S\), nous choisirons \emph{arbitrairement} sur cette ligne le point \(M_1\) qui doit correspondre à \(m_1\); la transformation, si elle existe, sera alors entièrement déterminée; comment verrons-nous alors quel est le point \(M_2\) qui doit correspondre à un autre point \(m_2\) de \(s\)? Supposons d'abord que les points \(m_1\) et \(m_2\) soient infiniment voisins; il doit en être de même pour \(M_1\) et \(M_2\). Si les points \(m_1\) et \(M_1\) sont donnés, la transformation, si elle existe, est entièrement déterminée, on peut développer \(Z-Z_1\) et \(Z'-Z'_1\) suivant les puissances de \(z-z_1\) et \(z'-z'_1\) (en supposant que l'on a \(Z=Z_1\), \(Z'=Z'_1\) au point \(M_1\) et \(z=z_1\), \(z'=z'_1\) au point \(m_1\)) et il est facile de calculer les premiers coefficients du développement en fonctions des coordonnées des points \(m_1\) et \(M_1\). Connaissant ces premiers coefficients nous saurons comment la grandeur et la direction du vecteur infiniment petit \(M_1M_2\) dépend de celles du vecteur \(m_1m_2\); le point \(m_2\) étant donné, nous en déduirons donc le point \(M_2\).

Si maintenant \(m_1\) et \(m_2\) ne sont pas infiniment voisins, joignons \(m_1\) à \(m_2\) par une ligne quelconque située sur \(s\); il s'agit de déterminer la ligne correspondante sur \(S\). Pour cela considérons un segment \(mm'\) de la ligne \(m_1m_2\) et le segment correspondant \(MM'\) de la ligne \(M_1M_2\). Soient \(x\), \(y\), \(x'\), \(y'\) les coordonnées de \(m\); \(X\), \(Y\), \(X'\), \(Y'\) celles de \(M\); soient \(x+dx\), \(y+dy\), \(x'+dx'\), \(y'+dy'\) celles de \(m'\); \(X+dX\), \(Y+dY\), \(X'+dX'\), \(Y'+dY'\) celles de \(M'\). D'après ce qui précède, nous avons une relation entre
\[\begin{gathered} x,\quad y,\quad x',\quad y',\quad X,\quad Y,\quad X',\quad Y' \\ dx,\quad dy,\quad dx',\quad dy',\quad dX,\quad dY,\quad dX',\quad dY' \end{gathered}\]
et si la ligne \(m_1m_2\) est donnée de façon que \(x\), \(y\), \(x'\), \(y'\), \(dx\), \(dy\), \(dx'\), \(dy'\) puissent être regardées comme des fonctions connues d'un paramètre unique \(t\) et de sa différentielle \(dt\), cette relation nous fournira une équation differentielle\Sic{268} entre
\[t,\quad X,\quad Y,\quad X',\quad Y',\quad \frac{dX}{dt},\quad \frac{dY}{dt},\quad \frac{dX'}{dt},\quad \frac{dY'}{dt},\]
qui déterminera les fonctions inconnues \(X\), \(Y\), \(X'\), \(Y'\) en fonctions de \(t\) et par conséquent la ligne \(M_1M_2\).

On opérerait d'après les mêmes principes si le groupe \(G\) était d'ordre plus grand que 1. Nous examinerons plus loin avec plus de détails le cas du groupe \Go{or-eq-1951-4}{(4)} du \Go{or-5-s3}{§ 3}.

Quelques mots encore au sujet de l'exemple cité plus haut, et où le groupe \(G\) est d'ordre infini. Supposons que la surface \(S\) se réduise au plan
\[X=0.\]

A quelles conditions doit satisfaire la surface \(s\) pour que le problème local puisse être résolu? En tous les points de \(s\), on a \(X=0\).

Soit \(F(x,\penalty300 y,\penalty300 x',\penalty300 y')=0\) l'équation de la surface \(s\); on aura, en différentiant, cette équation:
\[\EqKey{or-eq-2007-1}\frac{dF}{dx}dx+\frac{dF}{dy}dy+\frac{dF}{dx'}dx'+\frac{dF}{dy'}dy'=0.\tag{1}\]

Mais comme cette équation de la surface \(s\) peut également s'ecrire\Sic{269} \(X=0\), nous \NFolio{PO07b}{199}aurons:
\[\frac{dX}{dx}dx+\frac{dX}{dy}dy+\frac{dX}{dx'}dx'+\frac{dX}{dy'}dy'=0.\]

Les quatre dérivées de \(X\) sont donc proportionnelles aux quatre dérivées de \(F\), non pour tous les points de l'espace, mais pour tous les points de \(s\).

Cela posé, considérons les équations
\[X=0,\quad Y=Y_0\quad Y_0\text{ étant une constante.}\]

Elles définiront une surface à deux dimensions que j'appellerai \(\sigma(Y_0)\) et qui sera tout entière sur \(s\); je me propose de former l'équation différentielle de ces surfaces \(\sigma(Y_0)\). Nous aurons:
\[\frac{dY}{dx}dx+\frac{dY}{dy}dy+\frac{dY}{dx'}dx'+\frac{dY}{dy'}dy'=0,\]
ou bien:
\[\frac{dX}{dy}dx-\frac{dX}{dx}dy+\frac{dX}{dy'}dx'-\frac{dX}{dx'}dy'=0,\]
ou sur \(s\):
\[\EqKey{or-eq-2011-2}\frac{dF}{dy}dx-\frac{dF}{dx}dy+\frac{dF}{dy'}dx'-\frac{dF}{dx'}dy'=0.\tag{2}\]

Nous avons ainsi trois équations entre \(x\), \(y\), \(x'\), \(y'\) et leurs différentielles. Ce sont les deux équations différentielles \Go{or-eq-2007-1}{(1)} et \Go{or-eq-2011-2}{(2)} et l'équation \(F=0\). Entre ces trois équations éliminons \(y'\) et \(dy'\), il restera une équation différentielle:
\[\EqKey{or-eq-2012-3}\xi dx+\eta dy+\xi'dx'=0,\tag{3}\]
où \(\xi\), \(\eta\), \(\xi'\) sont des fonctions connues de \(x\), \(y\), \(x'\).

L'équation \Go{or-eq-2012-3}{(3)} doit satisfaire à une condition d'intégrabilité, facile à former. Si cette condition n'est pas satisfaite, le problème local ne peut pas être résolu. Si au contraire elle est satisfaite, je dis qu'on aura une solution de ce problème. En effet, dès que l'équation \Go{or-eq-2012-3}{(3)} sera intégrée, on aura la valeur de \(X\) et celle de \(Y\) en tous les points de la surface \(s\). Donnons à \(x'\) et à \(y'\) des valeurs quelconques \(x'_0\) et \(y'_0\); nous aurons alors la valeur de la fonction
\[Z=X+iY\]
en tous les points de la ligne \(l\), intersection de la surface \(s\) avec le plan à 2 dimensions
\[x'=x'_0,\quad y'=y'_0.\]

Or quand on connaît une fonction \emph{analytique} d'une variable le long d'une ligne, on la connaît dans tout le plan. Nous connaîtrons donc la fonction \(Z\) pour toutes les valeurs de \(z\), quand on aura \(z'=x'_0+iy'_0\), mais comme \(x'_0\) et \(y'_0\) ont des valeurs arbitraires quelconques, nous connaîtrons \(Z\) pour toutes les valeurs de \(z\) et de \(z'\). Nous savons que \(Z\) est fonction analytique de \(z\), c'est-à-dire que l'on a
\[\frac{dZ}{dz_0}=0,\]
en supposant \(Z\) exprimé en fonction de \(z=x+iy\), de \(z_0=x-iy\), de \(z'\) et de \(z'_0\). \NFolio{PO07b}{200}Cette équation a lieu en tous les points de l'espace, et nous en déduisons:
\[\frac{d^{2}Z}{dz_0dz'_0}=0,\]
ce qui nous apprend que \(\frac{dZ}{dz'_0}\) est fonction analytique de \(z\). Il reste à montrer que \(Z\) est fonction analytique de \(z'\), ce qui s'exprimerait par la relation
\[\frac{dZ}{dz'_0}=0.\]

La fonction \(X+iY\) étant définie par l'équation \Go{or-eq-2012-3}{(3)}, nous aurons, \emph{non pas dans tout l'espace, mais en tous les points de \(s\):}
\[\begin{gathered} \frac{dX}{dx}=A\frac{dF}{dx};\quad \frac{dY}{dx}=B\frac{dF}{dx}+C\frac{dF}{dy}, \\ \frac{dX}{dy}=A\frac{dF}{dy};\quad \frac{dY}{dy}=B\frac{dF}{dy}-C\frac{dF}{dx}, \\ \frac{dX}{dx'}=A\frac{dF}{dx'};\quad \frac{dY}{dx'}=B\frac{dF}{dx'}+C\frac{dF}{dy'}, \\ \frac{dX}{dy'}=A\frac{dF}{dy'};\quad \frac{dY}{dy'}=B\frac{dF}{dy'}-C\frac{dF}{dx'}, \end{gathered}\]
\(A\), \(B\), \(C\) étant des fonctions indéterminées.

Mais l'equation\Sic{270} \(\frac{dZ}{dz_0}=0\) équivaut à
\[\frac{dX}{dx}=\frac{dY}{dy},\quad \frac{dX}{dy}=-\frac{dY}{dx},\]
ou
\[\begin{gathered} (A+C)\frac{dF}{dx}-B\frac{dF}{dy}=0, \\ B\frac{dF}{dx}+(A+C)\frac{dF}{dy}=0; \end{gathered}\]
d'où
\[(A+C)^{2}+B^{2}=0,\]
ou, puisque \(A\), \(B\) et \(C\) sont essentiellement réels:
\[A+C=B=0,\]
d'où
\[\frac{dX}{dx'}=\frac{dY}{dy'},\quad \frac{dX}{dy'}=-\frac{dY}{dx'},\]
ce qui équivaut à
\[\frac{dZ}{dz'}\Sic{271}=0,\]
équation qui est ainsi satisfaite en tous les points de \(s\). Or nous avons vu que \(\frac{dZ}{dz'}\Sic{272}\) est une fonction analytique de \(z\), et cette fonction étant nulle en tous les points de \(s\) \NFolio{PO07b}{201}devra être identiquement nulle. De sorte que l'équation \(\frac{dZ}{dz'}\Sic{273}=0\) devra être satisfaite dans tout l'espace. \Name{c. q. f. d.}

On peut remarquer que l'équation \Go{or-eq-2012-3}{(3)} admet une infinité de solutions et que \(Y\) peut être remplacé par une fonction arbitraire \emph{réelle} quelconque de \(Y\). Dans ces condictions\Sic{274} \(Z\) se trouve remplacé par une fonction arbitraire réelle quelconque de \(Z\). Quant à la seconde fonction \(Z'=X'+iY'\), elle peut évidemment, dans le cas qui nous occupe, être tout à fait quelconque.

\Head{\SecKey{5-s6}\HeadMark{5-h2018}{§ 6. Le problème mixte}§ 6. Le problème mixte.}
Nous allons introduire un problème nouveau que nous appellerons le \emph{problème mixte} parce qu'il tient pour ainsi dire le milieu entre le problème local et le problème étendu.

Supposons que les surfaces \(s\) et \(S\) ne présentent pas de point singulier.

Supposons que le problème local puisse être résolu dans le voisinage de chacun des points \(m\) de la surface \(s\). Si alors
\[\varphi(z,z',z_0,z'_0)=0\]
est l'équation de la surface \(s\) et
\[\Phi(Z,Z',Z_0,Z'_0)=0\]
celle de la surface \(S\), on peut trouver des fonctions
\[\EqKey{or-eq-2021-1}Z=f(z,z'),\quad Z'=f'(z,z'),\tag{1}\]
analytiques dans le voisinage du point \(m\), et telle\Sic{275} que l'on ait identiquement dans le voisinage de ce point \(m\):
\[\EqKey{or-eq-2021-2}\Phi[f(z,z'),f'(z,z'),f_0(z_0,z'_0),f'_0(z_0,z'_0)]=\varphi(z,z',z_0,z'_0)\psi(z,z',z_0,z'_0),\tag{2}\]
\(\psi\) étant une fonction analytique de \(z\), \(z'\), \(z_0\), \(z'_0\) dans le voisinage du point \(m\).

Nous devrons supposer de plus que le déterminant fonctionnel
\[\frac{dZ}{dz}\frac{dZ'}{dz'}-\frac{dZ'}{dz}\frac{dZ}{dz'}\]
ne s'annule pas au point \(m\), sans quoi, en résolvant les équations \Go{or-eq-2021-1}{(1)} on ne trouverait pas pour \(z\) et \(z'\) des fonctions analytiques de \(Z\) et de \(Z'\). Il s'ensuit que la fonction \(\psi\), qui est finie et analytique au point \(m\), ne s'annule pas au point \(m\).

Les fonctions \(f\), \(f'\), \(\psi\) dépendant du point \(m\), nous mettrons ce fait en évidence en posant:
\[f(z,z')=Z(m);\quad f'(z,z')=Z'(m);\quad f_0(z_0,z'_0)=Z_0(m);\quad f'_0(z_0,z'_0)=Z'_0(m)\]
et en écrivant \(\psi(m;z,\penalty300 z',\penalty300 z_0,\penalty300 z'_0)\), ou simplement \(\psi(m)\), au lieu de \(\psi(z,\penalty300 z',\penalty300 z_0,\penalty300 z'_0)\). Nous retenons donc que la fonction \(\psi(m)\) est finie, analytique et différente de zéro dans le voisinage de \(m\).

D'autre part il peut se faire que le problème local admette plusieurs solutions ou \NFolio{PO07b}{202}une infinité de solutions. C'est même seulement dans ce cas que la question dont nous allons nous occuper peut présenter de l'intérêt. S'il en est ainsi, nous désignerons par \(Z(m)\), \(Z'(m)\), l'une des solutions du problème local au point \(m\) et nous choisirons cette solution arbitrairement, mais une fois pour toutes.

Nous devons nous demander maintenant s'il existe des fonctions
\[f(z,z'),\quad f'(z,z')\]
qui restent analytiques en tous les points de \(s\) et telles que l'on ait une identité de la forme \Go{or-eq-2021-1}{(1)}\Sic{276} où la fonction \(\psi\) reste analytique, finie, et différente de zéro en tous les points de \(s\). C'est là ce que nous appellerons le \emph{problème mixte.}

Nous supposerons que les deux surfaces \(s\) et \(S\) sont continues au point de vue analytique, de telle sorte que les fonctions \(\varphi\) et \(\Phi\) soient analytiques pour toutes les valeurs des variables que nous avons à envisager.

Si le problème local n'admettait qu'une seule solution, c'est-à-dire si la surface \(s\) n'admettait aucune transformation en elle-même, le problème mixte doit évidemment être résolu par l'affirmative. Soient en effet \(Z(m)\) et \(Z'(m)\) les fonctions relatives à un point \(m\) de \(s\); soient \(Z(m')\), \(Z'(m')\) celles qui sont relatives à un autre point \(m'\) de \(s\), et qui existent d'après nos hypothèses. Ces fonctions substituées à la place de \(f(z,z')\), \(f'(z,z')\) satisfont à la condition \Go{or-eq-2021-1}{(1)}\Sic{277}; il doit en être de même, par continuité analytique, des fonctions qui sont la continuation analytique de \(Z(m)\), \(Z'(m)\). Or si le problème local n'admet qu'une solution, ces deux solutions doivent être identiques, d'où il suit que \(Z(m')\), \(Z'(m')\) ne peuvent être autre chose que la continuation analytique de \(Z(m)\), \(Z'(m)\).

Comme nous supposons que le problème local admet une solution en tous les points de \(s\), nous savons que les fonctions \(Z(m')\), \(Z'(m')\) sont analytiques et ne présentent aucune singularité dans le voisinage du point \(m'\). Donc on peut poursuivre la continuation analytique de \(Z(m)\), \(Z'(m)\) sur toute la surface \(s\) sans rencontrer aucune singularité. Ces fonctions avec leur continuation analytique nous donnent donc la solution du problème mixte.

Mais il n'en est plus de même si la surface \(s\) admet des transformations en elle-même, la solution du problème n'étant plus unique; nous savons bien que \(Z(m')\), \(Z'(m')\) n'ont pas de singularité près de \(m'\), nous savons bien que l'on peut poursuivre par continuation analytique les fonctions \(Z(m)\), \(Z'(m)\); mais nous ne savons plus si \(Z(m')\), \(Z'(m')\) sont les continuations analytiques de \(Z(m)\), \(Z'(m)\). La question est donc de savoir si ces continuations analytiques de \(Z(m)\), \(Z'(m)\) (nous dirons simplement désormais si « les fonctions \(Z(m)\) et \(Z'(m)\) ») peuvent présenter des singularités sur la surface \(s\).

Il s'agit de savoir quelles peuvent être ces singularités. A cet effet, nous remarquerons que si nous posons:
\[Z(m)=F[Z(m'),Z'(m')],\quad Z'(m)=F'[Z(m'),Z'(m')],\]
la substitution:
\[\left[Z,Z',Z_0,Z_0\Sic{278};F[Z,Z'],F'[Z,Z'],F_0[Z'_0\Sic{279},Z'_0],F'_0[Z_0,Z'_0]\right]\] \NFolio{PO07b}{203}sera une substitution du groupe fondamental \(G\) relatif à la surface \(S\). D'ailleurs, si \(Z(m)\), \(Z'(m)\), considérées comme fonctions de \(z\) et de \(z'\), présentent une singularité dans le voisinage du point \(m'\); comme d'autre part dans le voisinage de ce point \(Z(m')\), \(Z'(m')\) sont des fonctions analytiques régulières de \(z\) et de \(z'\) et que réciproquement \(z\) et \(z'\) sont des fonctions analytiques régulières de \(Z(m')\), \(Z'(m')\), il faudra bien que les fonctions
\[F(Z,Z'),\quad F'(Z,Z')\]
[c'est-à-dire \(Z(m)\), \(Z'(m)\) considérées comme fonctions de \(Z(m')\), \(Z'(m')\)] présentent une singularité. Nous sommes donc encore ramenés à l'étude du groupe fondamental \(G\) de la surface \(S\).

Nous pouvons déjà tirer de là la conclusion suivante. Supposons que pour aucune des substitutions du groupe \(G\), les fonctions
\[F(Z,Z'),\quad F'(Z,Z')\]
ne présentent aucune singularité en aucun point de la surface \(S\). C'est ce qui arrivera dans un très grand nombre de cas et qui sont précisément les plus importants. Nous verrons en particulier que c'est ce qui arrive si la surface \(S\) est une hypersphère. C'est là ce que nous appellerons la condition \(A\).

Il arrivera alors que les fonctions \(Z(m)\), \(Z'(m)\) peuvent être prolongées analytiquement sur toute la surface \(s\) sans présenter aucune singularité en aucun point de cette surface. Il reste à montrer que ces fonctions sont uniformes. C'est ce qui arrivera \emph{si nous supposons de plus que la surface \(s\) est simplement connexe;} dans ce cas en effet si la fonction \(Z(m)\) n'était pas uniforme, deux de ses déterminations ne pourraient s'échanger qu'en tournant autour d'un point singulier et nous avons vu qu'il n'y en avait pas.

Donc, pour les surfaces simplement connexes qui satisferont à la condition \(A\), toutes les fois que le problème local pourra être résolu en chaque point de la surface, le problème mixte admettra une solution.

Je n'ai pas l'intention de pousser jusqu'au bout la discussion de la condition \(A\). Je me bornerai à quelques remarques:

1° Je suppose que les fonctions \(Z(m)\), \(Z'(m)\) puissent être définies de façon à être des fonctions continues du point \(m\). En d'autres termes nous savons que le problème local admet une solution autour de chaque point de \(s\); et je suppose de plus que les deux solutions de ce problème qui correspondent à deux points infiniment voisins soient infiniment peu différentes l'une de l'autre. Soit encore:
\[Z(m)=F[Z(m'),Z'(m')],\quad Z'(m)=F'[Z(m'),Z'(m')].\]

Nous avons vu que la substitution définie par les deux fonctions \(F\) et \(F'\) appartient au groupe \(G\) de \(S\); mais nous devons distinguer dans ce groupe les transformations infinitésimales et leurs combinaisons qui forment un groupe \emph{continu} \(G_0\) faisant partie de \(G\).

Je dis qu'avec notre nouvelle hypothèse, la substitution \(F\), \(F'\) fait partie non-seulement \NFolio{PO07b}{204}de \(G\), mais de \(G_0\). Et en effet cette substitution peut être désignée par \((m,m')\) puisqu'elle dépend, d'après sa définition, des deux points \(m\) et \(m'\).

Joignons \(m\) et \(m'\) par un arc de courbe quelconque situé sur \(s\) et décomposons cet arc en une infinité d'arcs infiniment petits
\[mm_1,m_1m_2,\ldots,m_{n-1}m_n,m_nm'.\]

Alors la substitution \((m,m')\) pourra être regardée comme la combinaison des substitutions:
\[(m,m_1),(m_1,m_2),\ldots,(m_{n-1},m_n),(m_n,m'),\]
qui sont infinitésimales. Elle appartient donc à \(G_0\). Il suffit donc alors que la condition \(A\) soit remplie par toutes les transformations de \(G_0\).

2° Je suppose que la condition \(A\) soit remplie par toutes les transformations \emph{infinitésimales} de \(G\), je dis qu'elle le sera encore pour toutes les transformations \emph{finies} de \(G_0\). Et en effet si elle l'est pour deux transformations, elle le sera également par leurs produits. Le théorème de \Name{Cauchy} sur l'intégrabilité des équations différentielles permet de compléter aisément la démonstration.

3° Il est aisé de voir que les substitutions de \(G\) ne peuvent jamais présenter certains genres de singularité; par exemple elles n'auront jamais de pôle si la surface \(S\) est tout entière à distance finie; car, le point
\[Z(m),\quad Z'(m),\quad Z_0(m),\quad Z'_0(m)\]
devant se trouver sur la surface \(S\), ses coordonnées ne pourront devenir infinies.

4° Elles ne pourront pas non plus, au moins dans des cas très étendus, présenter de points de ramification algébrique, mais ceci exige plus d'attention. Pour pouvoir l'exposer plus facilement, je vais changer pour un instant de notation et écrire: \(x_1\) et \(y_1\) au lieu de \(Z(m')\), \(Z'(m')\); et \(x\) et \(y\) au lieu de \(Z(m)\), \(Z'(m)\). Alors on aura:
\[x=F(x_1,y_1),\quad y=F'(x_1,y_1),\]
d'où l'on tirera
\[x_1=\theta(x,y),\quad y_1=\theta'(x,y);\]
et pour l'équation de la surface \(S\):
\[\Phi(x,y,x_0,y_0)=0.\]

Je poserai ensuite:
\[\begin{gathered} x_2=\theta(x_1,y_1),\quad y_2=\theta'(x_1,y_1) \\ x_3=\theta(x_2,y_2),\quad y_3=\theta'(x_2,y_2) \\ \ldots \\ \Phi_n=\Phi(x_n,y_n,x_n^0,y_n^0), \end{gathered}\]
\(x_n^0\) et \(y_n^0\) étant les imaginaires conjuguées de \(x_n\) et \(y_n\). On aura alors l'identité
\[\Phi_1=\Phi\psi(x,y,x_0,y_0),\]
\(\psi\) étant une fonction régulière et différente de zéro au point considéré.

Soient \(a\), \(b\) les valeurs de \(Z(m)\), \(Z'(m)\) qui correspondent au point \(m'\) de la surface \(s\); soient \(a_1\), \(b_1\) les valeurs de \(Z(m')\), \(Z'(m')\) qui correspondent à ce même point \(m'\). \NFolio{PO07b}{205}Ce que nous appelons le « point considéré » c'est le point \(x=a\), \(y=b\), \(x_1=a_1\), \(y_1=b_1\).

Dans des cas très étendus, le groupe \(G\) relatif à la surface \(S\) comprendra une substitution:
\[T=(Z,Z',Z_0,Z'_0;Z_1,Z'_1,Z_1^0,Z_1'^0),\]
qui, changeant la surface \(S\) en elle-même, changera le point \(Z=a\), \(Z'=b\), en \(Z_1=a_1\), \(Z'_1=b_1\); et de telle façon que dans le voisinage de \(Z=a\), \(Z'=b\), les fonctions \(Z_1\), \(Z'_1\) soient analytiques en \(Z\) et \(Z'\) et, réciproquement, que dans le voisinage de \(Z_1=a_1\), \(Z'_1=b_1\), les fonctions \(Z\), \(Z'\) soient analytiques en \(Z_1\) et \(Z'_1\). Si cette condition est remplie nous pourrons toujours supposer que
\[a=a_1,\quad b=b_1.\]

Si en effet il n'en était pas ainsi, nous pourrions appliquer à \(Z(m')\), \(Z'(m')\) la substitution inverse de \(T\) et nous obtiendrons de nouvelles fonctions \(Y(m')\) \(Y'(m')\), telles que l'on ait:
\[Y(m')=a,\quad Y'(m')=b\]
pour
\[Z(m')=a_1,\quad Z'(m')=b_1,\]
c'est-à-dire pour
\[Z(m)=a,\quad Z'(m)=b,\]
tandis que \(Z(m)\), \(Z'(m)\), considérées comme fonctions de \(Y(m')\), \(Y'(m')\), présenteraient un point de ramification.

Nous pourrons alors, sans restreindre la généralité, supposer:
\[a=b=a_1=b_1=0.\]

S'il en est ainsi, les fonctions \(F(x_1,y_1)\), \(F'(x_1,y_1)\) s'annulent et présentent un point de ramification pour \(x_1=y_1=0\). Si nous envisageons les fonctions inverses:
\[x_1=\theta(x,y),\quad y_1=\theta'(x,y),\]
ces fonctions seront développables suivant les puissances de \(x\) et de \(y\). Pour \(x=y=0\) elles s'annuleront \emph{ainsi que le déterminant fonctionnel:}
\[\Delta=\frac{dx_1}{dx}\frac{dy_1}{dy}-\frac{dx_1}{dy}\frac{dy_1}{dx}=\frac{\partial(x_1,y_1)}{\partial(x,y)}.\]
Cela posé, nous aurons successivement:
\[\Phi_1=\Phi\psi,\quad \Phi_2=\Phi_1\psi_1,\ldots,\Phi_{n+1}=\Phi_n\psi_n,\]
où l'on a posé pour abréger:
\[\psi_n=\psi(x_n,y_n,x_n^0,y_n^0).\]
Cela nous permet d'écrire:
\[\Phi_n=\Phi H_n,\]
où
\[H_1=\psi,\quad H_2=\psi\psi_1,\ldots,H_n=\psi\psi_1\ldots\psi_{n-1}.\]
La fonction \(\psi\) ne s'annulant pas à l'origine par hypothèse, il en est de même de \(\psi_n\) et par conséquent de \(H_n\).

\NFolio{PO07b}{206}Soit:
\[\Delta_n=\frac{\partial(x_n,y_n)}{\partial(x,y)}=\frac{\partial(x_n,y_n)}{\partial(x_{n-1},y_{n-1})}\cdots\frac{\partial(x_2,y_2)}{\partial(x_1,y_1)}\frac{\partial(x_1,y_1)}{\partial(x,y)}.\]
Il est clair que \(\Delta_n\) présente un zéro d'ordre \(n\) pour \(x=y=0\).

Nous pouvons toujours supposer
\[x_1=\alpha x+\eta_2,\quad y\Sic{280}=\eta'_2,\]
\(\eta_2\) et \(\eta'_2\) étant des séries développées suivant les puissances de \(x\) et de \(y\) et commençant par des termes du \(2^{\text{d}}\) degré. Car on peut toujours ramener les fonctions \(\theta\) et \(\theta'\) à cette forme par un changement linéaire de variables. Mais nous allons faire d'abord une hypothèse de plus; nous allons supposer que \(x_1\) et par conséquent \(x_n\) est fonction seulement de \(x\). On a alors:
\[\Delta_n=\frac{dx_n}{dx}\frac{dy_n}{dy};\]
et comme pour \(x=y=0\) on a \(\frac{dx_n}{dx}=\alpha^{n}\), on voit que \(\frac{dy_n}{dy}\) doit présenter un zéro d'ordre \(n\). Il vient alors en différentiant \(\Phi_n=\Phi H_n\):
\[\frac{d\Phi_n}{dy_n}\frac{dy_n}{dy}=H_n\frac{d\Phi}{dy}+\Phi\frac{dH_n}{dy}.\]

Le \(1^{\text{er}}\) membre présente un zéro d'ordre \(n\), et \(H_n\) ne s'annule pas. Il faut donc que l'équation \(\Phi=0\), entraine\Sic{281} \(\frac{d\Phi}{dy}=0\) aux quantités près d'ordre \(n\) en \(x\), \(y\), \(x_0\), \(y_0\); c'est-à-dire que les deux surfaces
\[\Phi=0,\quad \frac{d\Phi}{dy}=0\]
présentent un contact d'ordre \(n\). Comme on peut prendre l'entier \(n\) ainsi\Sic{282} grand que l'on veut, on doit conclure que l'équation \(\Phi=0\) entraine\Sic{283} \(\frac{d\Phi}{dy}=0\). Pour la même raison, elle doit entraîner \(\frac{d\Phi}{dy_0}=0\).

Mais cela n'est possible que si l'on a:
\[\Phi=f(x,x_0)f_1(x,y,x_0,y_0),\]
\(f_1\) ne s'annulant pas pour \(x=y=x_0=y_0=0\); c'est-à-dire si l'équation de la surface \(S\) se réduit à
\[f(x,x_0)=0.\]
C'est là une forme d'équation très particulière et admettant un groupe \(G\) continu d'ordre infini.

Seulement nous avons fait au début une hypothèse très particulière, à savoir que \(x_1\) est fonction de \(x\) seulement et il reste à faire voir que l'on peut toujours, par un changement de variables convenable, ramener au cas où cette hypothèse est vérifiée.

Je veux montrer qu'il existe une fonction \(\xi(x,y)\) développable suivant les puissances de \(x\) et \(y\), et telle que l'on ait identiquement
\[\xi(x_1,y_1)=F[\xi(x,y)],\] \NFolio{PO07b}{207}\(F\) étant développable suivant les puissances de \(\xi\). Posons:
\[\begin{aligned} \xi(x,y)&=\xi_1+\xi_2+\xi_3+\cdots, \\ F&=\beta_1\xi+\beta_2\xi^{2}+\beta_3\xi^{3}+\cdots, \end{aligned}\]
\(\xi_n\) étant homogène de degré \(n\) en \(x\) et \(y\). Nous aurons d'abord:
\[\xi_1=x,\quad \beta_1=\alpha.\]
Nous déterminerons ensuite par approximations successives \(\xi_2\) et \(\beta_2\), puis \(\xi_3\) et \(\beta_3\), etc. Pour déterminer \(\xi_n\) et \(\beta_n\) nous aurons une identité de la forme:
\[\xi_1\Sic{284}(\alpha x,0)=\alpha\xi_n(x,y)+\beta_nx^{n}+\text{ termes connus}\]
et on pourra déterminer \(\xi_n\) et \(\beta_n\) sans difficulté. On pourrait même supposer \(\beta_n=0\) à moins que l'on n'ait:
\[\alpha^{n-1}=1.\]

Quant à la convergence des séries, on l'établirait par la méthode des fonctions majorantes.

On pourrait alors prendre pour variables nouvelles \(\xi\) et \(y\) au lieu de \(x\) et \(y\) et recommencer le raisonnement précédent. On verrait ainsi que l'équation de \(S\) doit être de la forme:
\[f[\xi(x,y),\xi_0(x_0,y_0)]=0.\]

5° Comme les deux surfaces \(s\) et \(S\) jouent un rôle identique, il est clair qu'au lieu d'envisager le groupe \(G\) de la surface \(S\), on aurait pu tout aussi bien envisager le groupe \(g\) de la surface \(s\).

\Head{\SecKey{5-s7}\HeadMark{5-h2058}{§ 7. Transformations de l’hypersphère}§ 7. Transformations de l'hypersphère.}
Je suppose que la surface \(s\) soit « l'hypersphère »:
\[\EqKey{or-eq-2059-1}zz_0+z'z'_0=1\tag{1}\]
et je me propose de déterminer le groupe \(G\) correspondant. J'observe d'abord que cette hypersphère se change en elle-même par les substitutions linéaires:
\[\EqKey{or-eq-2059-2}\left(z,z';\frac{az+bz'+c}{a''z+b''z'+c''},\frac{a'z+b'z'+c'}{a''z+b''z'+c''}\right),\tag{2}\]
pourvu que les coefficients \(a\), \(b\), \(\ldots\) satisfassent aux conditions:
\[\EqKey{or-eq-2059-3}\left\{\begin{aligned} &aa_0+a'a'_0-a''a''_0=bb_0+b'b'_0-b''b''_0=-cc_0-c'c'_0+c''c''_0, \\ &ab_0+a'b'_0-a''b''_0=bc_0+b'c'_0-b''c''_0=ca_0+c'a'_0-c''a''_0=0, \\ &a_0b+a'_0b'-a''_0b''=b_0c+b'_0c'-b''_0c''=c_0a+c'_0a'-c''_0a''=0. \end{aligned}\right.\tag{3}\]

Les substitutions \Go{or-eq-2059-2}{(2)} forment évidemment un groupe que j'appellerai \(\Gamma\). C'est un groupe continu d'ordre 8 qui est précisément le groupe \Go{or-eq-1951-4}{(4)} du \Go{or-5-s3}{§ 3}. Les groupes discontinus contenus dans ce groupe \(\Gamma\) sont précisément les groupes hyperfuchsiens découverts par M. \Name{Picard}.

Il reste à savoir si \(\Gamma\) est identique à \(G\), ou si \(\Gamma\) est un sous-groupe de \(G\). J'établirai d'abord que \emph{\(G\) ne contient pas d'autre substitution infinitésimale que celles de \(\Gamma\).}

\NFolio{PO07b}{208}A cet effet, j'aurai avantage à transformer l'équation de l'hypersphère en posant:
\[z=\frac{1+x}{1-x},\quad z_0=\frac{1+x_0}{1-x_0},\quad z'=\frac{y\sqrt{2}}{1-x},\quad z'_0=\frac{y_0\sqrt{2}}{1-x_0},\]
d'où:
\[zz_0+z'z'_0-1=\frac{2(x+x_0+yy_0)}{(1-x)(1-x_0)}.\]

L'équation de l'hypersphère devient ainsi:
\[x+x_0+yy_0=0.\tag{4}\]
Appliquons à nos variables une transformation infinitésimale en changeant \(x\) et \(y\) en \(x+\xi\) et \(y+\eta\). Pour que cette transformation n'altère pas l'hypersphère, il faut que l'on ait l'identité:
\[\EqKey{or-eq-2063-5}\xi+\xi_0+\eta y_0+\eta_0y=(x+x_0+yy_0)\psi,\tag{5}\]
\(\psi\) étant une fonction analytique de \(x\), \(x_0\), \(y\), \(y_0\).

Développons \(\xi\), \(\eta\), \(\xi_0\), \(\eta_0\), \(\psi\) suivant les puissances de \(y\) et de \(y_0\) et écrivons:
\[\xi=\sum\xi_{\mu\nu},\quad \eta=\sum\eta_{\mu\nu},\quad \xi_0=\sum\xi_{\mu\nu}^0,\quad \eta_0=\sum\eta_{\mu\nu}^0,\quad \psi=\sum\psi_{\mu\nu},\]
\(\xi_{\mu\nu}\), \(\ldots\), \(\psi_{\mu\nu}\) représentant l'ensemble des termes en \(y^{\mu}y_0^{\nu}\).

L'identité \Go{or-eq-2063-5}{(5)} nous donnera en égalant les termes en \(y^{\mu}y_0^{\nu}\):
\[\EqKey{or-eq-2065-6}\xi_{\mu\nu}+\xi_{\mu\nu}^0+\eta_{\mu.\nu-1}y_0+\eta_{\mu-1.\nu}^0y=(x+x_0)\psi_{\mu\nu}+yy_0\psi_{\mu-1.\nu-1}.\tag{6}\]

On voit que l'on peut avoir une série d'identités de la forme \Go{or-eq-2065-6}{(6)} où figureront seulement des fonctions
\[\EqKey{or-eq-2066-7}\xi_{\mu\nu},\quad \xi_{\mu\nu}^0,\quad \eta_{\mu.\nu-1},\quad \eta_{\mu-1.\nu}^0,\quad \psi_{\mu.\nu},\tag{7}\]
\emph{pour lesquelles la différence \(\mu-\nu\) sera constante.} Nous pourrons donc considérer séparément les fonctions de la forme \Go{or-eq-2066-7}{(7)} correspondant à une différence donnée \(\mu-\nu\).

Nous devons observer de plus que dans \(\xi_{\mu.\nu}\) l'indice \(\nu\) doit être nul, car la fonction \(\xi\) ne dépend que de \(x\) et de \(y\). Inversement, dans \(\xi_{\mu\nu}^0\) l'indice \(\mu\) doit être nul. De même dans \(\eta_{\mu.\nu-1}\) on doit avoir \(\nu=1\); dans \(\eta_{\mu-1.\nu}^0\) on doit avoir \(\mu=1\). Donc on aura \(\xi_{\mu\nu}=0\) par exemple si \(\nu\) n'est pas nul.

Faisons d'abord \(\mu-\nu=0\), nous aurons la série d'identités:
\[\begin{gathered} \xi_{00}+\xi_{00}^0=(x+x_0)\psi_{00},\quad \eta_{10}y_0+\eta_{01}^0y=(x+x_0)\psi_{11}+yy_0\psi_{00}, \\ 0=(x+x_0)\psi_{22}+yy_0\psi_{11}=(x+x_0)\psi_{33}+yy_0\psi_{22}=\ldots=(x+x_0)\psi_{\mu\mu}+y_0\Sic{285}\psi_{\mu-1.\mu-1}. \end{gathered}\]

On voit que les rapports \(\frac{\psi_{11}}{\psi_{22}}\), \(\frac{\psi_{22}}{\psi_{33}}\), \(\ldots\), \(\frac{\psi_{\mu-1.\mu-1}}{\psi_{\mu.\mu}}\) sont divisibles par \(x+x_0\).

Donc \(\psi_{11}\) sera divisible par \((x+x_0)^{\mu-1}\) et cela quelque grand que soit \(\mu\), c'est-à-dire que l'on devra avoir
\[\psi_{11}=0,\]
d'où:
\[\xi_{00}+\xi_{00}^0=(x+x_0)\psi_{00},\quad \eta_{10}y_0+\eta_{01}\Sic{286}y=yy_0\psi_{00}\]
ou, en posant \(\eta_{10}=\zeta y\), \(\eta_{01}^0=\zeta_0y_0\):
\[\zeta+\zeta_0=\psi_{00}.\]

\NFolio{PO07b}{209}Nous aurons d'ailleurs
\[\xi=\xi_{00},\quad \xi_0=\xi_{00}^0,\]
puisque \(\xi\) ne contient pas d'autre terme, et il restera:
\[\xi+\xi_0=(x+x_0)(\zeta-\zeta_0\Sic{287}),\tag{8}\]
où \(\xi\) et \(\zeta\) dépendent seulement de \(x\); \(\xi_0\) et \(\zeta_0\) seulement de \(x_0\).

Cela n'est possible que si
\[\frac{d\zeta}{dx}=-\frac{d\zeta_0}{dx_0}=\text{const.}\]

Ce qui nous donne les 4 solutions suivantes:
\[\EqKey{or-eq-2073-9}\left\{\begin{aligned} &1°\quad \zeta=ix,\quad \zeta_0=-ix_0,\quad \xi=ix^{2},\quad \xi_0=-ix_0^{2},\quad \eta=ixy,\quad \eta_0=-ix_0y_0 \\ &2°\quad \zeta=\zeta_0=1,\quad \xi=2x,\quad \xi_0=2x_0,\quad \eta=y,\quad \eta_0=y_0 \\ &3°\quad \zeta=i,\quad \zeta_0=-i,\quad \xi=\xi_0=0,\quad \eta=iy,\quad \eta_0=-iy_0 \\ &4°\quad \zeta=\zeta_0=0,\quad \xi=i,\quad \xi_0=-i,\quad \eta=\eta_0=0. \end{aligned}\right.\tag{9}\]

Supposons maintenant:
\[\mu=\nu+1;\]
nous aurons la suite d'identités:
\[\begin{gathered} \xi_{10}+\eta_{00}^0y=(x+x_0)\psi_{10},\quad \eta_{20}y_0=(x+x_0)\psi_{21}+yy_0\psi_{10} \\ 0=(x+x_0)\psi_{32}+\psi_{21}=(x+x_0)\psi_{43}+\psi_{32}\Sic{288}=\cdots \end{gathered}\]

On verrait comme plus haut que \(\psi_{21}=0\), et on en déduirait
\[\xi_{10}=\alpha y,\quad \eta_{00}^0=\beta_0,\quad \eta_{20}=y^{2}\gamma,\quad \psi_{10}=y\gamma,\]
\(\alpha\) et \(\gamma\) dépendant seulement de \(x\), et \(\beta_0\) de \(x_0\). Il reste alors:
\[\alpha+\beta_0=(x+x_0)\gamma;\]
ce qui comporte les 4 solutions suivantes:
\[\EqKey{or-eq-2075-10}\left\{\begin{array}{lllllll} \gamma=1, & \alpha=x, & \beta_0=x_0, & \xi=xy, & \xi_0=0, & \eta=y^{2}, & \eta_0=x_0 \\ \gamma=0, & \alpha=i, & \beta_0=-i, & \xi=iy, & \xi_0=0, & \eta=0, & \eta_0=-i \\ \gamma=0, & \alpha=1, & \beta_0=-1, & \xi=y, & \xi_0=0, & \eta=0, & \eta_0=-1 \\ \gamma=i, & \alpha=ix, & \beta_0=ix_0, & \xi=ixy, & \xi_0=0, & \eta=iy^{2}, & \eta_0=ix_0. \end{array}\right.\tag{10}\]

Ces solutions ne conviennent pas, car elles ne donnent pas pour \(\xi\) et \(\xi_0\) d'une part, pour \(\eta\) et \(\eta_0\) d'autre part, des fonctions imaginaires conjuguées. Mais en faisant \(\mu=\nu-1\) on trouve 4 nouvelles solutions:
\[\left\{\begin{array}{llll} \xi=0, & \xi_0=x_0y_0, & \eta=x, & \eta_0=y_0^{2} \\ \xi=0, & \xi_0=-iy_0, & \eta=i, & \eta_0=0 \\ \xi=0, & \xi_0=y_0, & \eta=-1, & \eta_0=0 \\ \xi=0, & \xi_0=-ix_0y_0, & \eta=-ix, & \eta_0=-iy_0^{2} \end{array}\right.\tag{$10^{\text{bis}}$}\]
qui sont imaginaires conjuguées des précédentes. En ajoutant les solutions \Go{or-eq-2075-10}{(10)} et \NFolio{PO07b}{210}\((10^{\text{bis}})\) on trouve 4 nouvelles solutions:
\[\EqKey{or-eq-2076-11}\left\{\begin{array}{lllll} 5° & \xi=xy, & \xi_0=x_0y_0, & \eta=y^{2}+x, & \eta_0=y_0^{2}+x_0 \\ 6° & \xi=iy, & \xi_0=-iy_0, & \eta=1\Sic{289}, & \eta_0=-i \\ 7° & \xi=y, & \xi_0=y_0, & \eta=-1, & \eta_0=-1 \\ 8° & \xi=ixy, & \xi_0=-ix_0y_0, & \eta=-ix+iy^{2}, & \eta_0=ix_0-iy_0^{2} \end{array}\right.\tag{11}\]
qui conviennent au problème.

Si nous faisons maintenant \(\mu=\nu+h\), il vient, en supposant \(h>0\),
\[\xi_{h0}=(x+x_0)\psi_{h0},\quad \eta_{h+1.0}y_0=(x+x_0)\psi_{h+1.1}+yy_0\psi_{hh0}\Sic{290}.\]

On verrait comme plus haut que \(\psi_{h+1.1}\) est nul et on en déduirait:
\[y\xi_{h0}=(x+x_0)\eta_{h+1.0}.\]

Le \(1^{\text{er}}\) membre ne dépendant pas de \(x_0\), il doit en être de même du second; ce qui entraîne
\[\eta_{h+1.0}=\xi_{h0}=0:\]
il n'y a pas de solution. Si on supposait \(h<0\), on arriverait au même résultat, car on obtiendrait des relations qui seraient imaginaires conjuguées des précédentes. Le problème ne comporte donc pas d'autres solutions que les solutions \Go{or-eq-2073-9}{(9)} et \Go{or-eq-2076-11}{(11)}. Ces solutions sont au nombre de huit, elles ne peuvent donc être autres que les huit transformations infinitésimales du groupe \(\Gamma\) qui est d'ordre 8. \Name{c. q. f. d.}

Je mets maintenant de nouveau l'équation de l'hypersphère sous la forme \Go{or-eq-2059-1}{(1)} et je me propose de démontrer que le groupe \(G\) ne contient pas d'autres transformations \emph{finies} que celles de \(\Gamma\). Soit en effet
\[T=(z,z';Z,Z')\]
une pareille transformation. Je ne restreindrai pas la généralité en supposant que pour \(z=z'=0\), on a \(Z=Z'=0\).

Supposons en effet que cette transformation \(T\) transforme le point \(z=\alpha\), \(z'=\alpha'\) dans le point \(Z=\beta\), \(Z'=\beta'\); je supposerai de plus qu'aucun de ces deux points n'est sur l'hypersphère. Je supposerai encore que le déterminant fonctionnel de la transformation \(T\), c'est-à-dire le déterminant fonctionnel de \(Z\) et \(Z'\) par rapport à \(z\) et \(z'\), ne s'annule pas pour \(z=\alpha\), \(z'=\alpha'\). Cela est permis puisque ce déterminant n'est pas identiquement nul et que le point \(\alpha\), \(\alpha'\) est arbitraire.

Parmi les substitutions du groupe \(\Gamma\), il y en a une qui change l'origine en un point quelconque \(z=c\), \(z'=c'\), pourvu que ce point ne soit pas sur l'hypersphère; ce qui veut dire que l'on peut choisir les coefficients \(a\), \(b\), \(\ldots\) de la substitution \Go{or-eq-2059-2}{(2)} de telle façon que les relations \Go{or-eq-2059-3}{(3)} soient satisfaites, que \(c''=1\) et que \(c\) et \(c'\) aient des valeurs quelconques, pourvu que ces valeurs ne satisfassent pas à l'égalité
\[cc_0+c'c'_0=1.\]

Soient alors \(A\) et \(B\) celles des substitutions du groupe \(\Gamma\) qui changent l'origine en le point \(\alpha\), \(\alpha'\) pour \(A\), ou en le point \(\beta\), \(\beta'\) pour \(B\). Alors la substitution
\[ATB^{-1}\] \NFolio{PO07b}{211}transformera le point \(z=z'=0\) en lui-même. Elle fera d'ailleurs partie du groupe \(G\) puisque \(A\), \(T\) et \(B\) en font partie; elle pourra donc être substituée à \(T\). D'ailleurs son déterminant fonctionnel ne s'annule pas à l'origine. \Name{c. q. f. d.}

Soient \(G_1\) et \(\Gamma_1\) les sous-groupes formés des substitutions de \(G\) et de \(\Gamma\) qui changent l'origine en elle-même. Il est clair que \(\Gamma_1\) sera un sous-groupe de \(G_1\) et, d'après l'hypothèse que nous venons de justifier, \(T\) fait partie de \(G_1\). Quant au groupe \(\Gamma_1\), il est formé de toutes les substitutions \Go{or-eq-2059-2}{(2)} qui sont telles que
\[c=c'=0,\]
d'où
\[a''=b''=0,\quad c''=1.\]

Nous ne restreindrons pas non plus la généralité en supposant que \(T\) est tel que l'on ait (pour \(z=z'=0\), c'est-à-dire à l'origine)
\[\frac{dZ}{dz'}=0.\]

Supposons en effet que l'on ait à l'origine:
\[\frac{dZ}{dz}=A,\quad \frac{dZ}{dz'}=B,\quad \frac{dZ'}{dz}=A',\quad \frac{dZ'}{dz'}=B'.\]
Nous pourrons combiner la substitution \(T\) avec une substitution du groupe \(\Gamma_1\), et nous obtiendrons ainsi une substitution \(T_1\) appartenant comme \(T\) au groupe \(G_1\) et qui changera \(z\) et \(z'\) en
\[\begin{aligned} Z_1&=aZ+bZ', \\ Z'_1&=a'Z+b'Z'. \end{aligned}\]

Les coefficients \(a\), \(b\), \(a'\), \(b'\) sont assujettis aux conditions:
\[\EqKey{or-eq-2087-12}\left\{\begin{aligned} &aa_0+a'a'_0=bb_0+b'b'_0=1, \\ &ab_0+a'b'_0=a_0b+a'_0b'=0, \end{aligned}\right.\tag{12}\]
qui ne sont autre chose que les conditions \Go{or-eq-2059-3}{(3)}; il faut choisir \(a\), \(b\) de façon que ces conditions \Go{or-eq-2059-3}{(3)} soient remplies et que l'on ait:
\[aA+bA'\Sic{291}=0.\]

Cela est toujours possible. La substitution \(T_1\) satisfait d'ailleurs à la condition imposée \(\frac{dZ_1}{dz'}=0\). \Name{c. q. f. d.}

Ajoutons que le déterminant fonctionnel de \(Z_1\) et \(Z'_1\) par rapport à \(z\) et à \(z'\) ne s'annule pas à l'origine, puisque celui de \(T\) ne s'annule pas.

Soient \(G_2\) et \(\Gamma_2\) les sous-groupes formés des substitutions de \(G_1\) et \(\Gamma_1\) qui satisfont à l'origine à la condition
\[\frac{dZ}{dz'}=0.\]

Il est clair que \(\Gamma_2\) sera un sous-groupe de \(G_2\) et, d'après l'hypothèse que nous venons de justifier, \(T\) fait partie de \(G_2\). Quant à \(\Gamma_2\), il est formé de toutes les substitutions \NFolio{PO07b}{212}de \(\Gamma_1\) pour lesquelles on a:
\[b=b_0=0,\]
d'où, d'après les conditions \Go{or-eq-2087-12}{(12)},
\[a'=a'_0=0.\]

Il se compose donc des substitutions qui changent \(z\) et \(z'\) en
\[az,\quad b'z',\]
où
\[aa_0=b'b'_0=1.\]

Ainsi \(T\) fait partie de \(G\), de \(G_1\) et de \(G_2\). D'ailleurs: \(\Gamma\) est le plus grand groupe continu contenu dans \(G\); \(\Gamma_1\) est le plus grand groupe continu contenu dans \(G_1\); \(\Gamma_2\) est le plus grand groupe continu contenu dans \(G_2\). Comme \(T\) fait partie de \(G\), il change tout groupe continu contenu dans \(G\) en un groupe continu contenu dans \(G\); donc tout sous-groupe de \(\Gamma\) en un sous-groupe de \(\Gamma\); donc \(\Gamma\) en lui-meme\Sic{292}. De même \(T\) change \(\Gamma_1\) en lui-même et \(\Gamma_2\) en lui-même.

Si donc on a
\[Z=f(z,z'),\quad Z'=f'(z,z'),\]
on devra avoir identiquement
\[f(az,b'z')=Af(z,z'),\quad f'(az,b'z')=B'f'(z,z'),\]
\(A\) et \(B'\) étant des constantes de module \(1\), si \(a\) et \(b'\) sont des constantes quelconques de module \(1\). Cela n'est possible que si l'on a:
\[Z=\lambda z^{n},\quad Z'=\lambda'z'^{p}.\]

Il est aisé de vérifier que l'équation de l'hypersphère ne pourra rester inaltérée que si les constantes \(n\) et \(p\) se réduisent à l'unité, c'est-à-dire si \(T\) fait partie de \(\Gamma_2\).

Donc il n'existe pas d'autre substitution qui n'altère pas l'hypersphère que celles du groupe \(\Gamma\). \emph{Les deux groupes \(G\)} et \(\Gamma\) \emph{sont identiques.} \Name{c. q. f. d.}

Nous allons maintenant vérifier que les fonctions
\[Z=\frac{az+bz'+c}{a''z+b''z'+c''},\quad Z'=\frac{a'z+b'z'+c'}{a''z+a''z'+c''}\Sic{293}\]
ne présentent aucune singularité en dehors de\Sic{294} l'hypersphère.

La seule singularité possible serait obtenue pour
\[\EqKey{or-eq-2098-14}a''z+b''z'+c''=0.\tag{14}\]
Mais en vertu des relations \Go{or-eq-2059-3}{(3)} l'équation de l'hypersphère peut s'écrire:
\[\EqKey{or-eq-2098-15}\left\{\begin{aligned} (az+bz'+c)(a_0z_0+b_0z'_0+c_0)&+(a'z+b'z'+c')(a'_0z_0+b'_0z'_0+c'_0) \\ &=(a''z+b''z'+c'')(a''_0z_0+b''_0z'_0+c''_0). \end{aligned}\right.\tag{15}\]
Si l'équation \Go{or-eq-2098-14}{(14)} était satisfaite, le second membre de \Go{or-eq-2098-15}{(15)} devrait s'annuler, ce qui est impossible, car le \(1^{\text{er}}\) membre est essentiellement positif.

Comme d'ailleurs l'hypersphère est simplement connexe, les conditions du § précédent sont remplies; c'est-à-dire que si l'une des deux surfaces \(s\) et \(S\) est une hypersphère et si le problème local peut être résolu dans le voisinage de chaque point, le problème mixte comportera une solution.

\NFolio{PO07b}{213}\Head{\SecKey{5-s8}\HeadMark{5-h2100}{§ 8. Le problème étendu}§ 8. Le problème étendu.}
Reprenons notre surface \(s\) limitant un domaine \(d\) et notre surface \(S\) limitant un domaine \(D\). Nous supposons le problème mixte résolu; nous connaissons donc des fonctions \(Z\) et \(Z'\), analytiques en tous les points \(z\), \(z'\) de la surface \(s\) et transformant \(s\) en \(S\). Pouvons-nous en déduire la solution du problème étendu, c'est-à-dire pouvons-nous trouver des fonctions, analytiques, non-seulement en tous les points de la surface \(s\), mais en tous les points du domaine \(d\) limité par cette surface et transformant \(s\) en \(S\) et \(d\) en \(D\)? Les fonctions \(Z\) et \(Z'\), qui nous fournissent la solution du problème mixte et qui sont régulières sur la surface \(s\), présentent-elles des singularités à l'intérieur de \(d\)?

La réponse nous est fournie par un théorème de M. \Name{Hartogs} \Fn{\Name{Hartogs}, \emph{Einige Folgerungen aus der} \Name{Cauchy}\emph{schen Integralformel bei Funktionen mehrerer Veränderlichen} [Sitzungsb. der math.-physik. Klasse der K. B. Akademie der Wissenschaften zu München, t. XXXVI (1906), pp. 223-242].}.

D'après ce théorème, une fonction de deux variables \(z\) et \(z'\) sera analytique à l'intérieur d'un domaine \(d\) à 4 dimensions, pourvu qu'elle le soit sur la surface \(s\) à 3 dimensions qui limite ce domaine.

La démonstration pourrait se rattacher à des considérations que j'ai développées à propos d'une question entièrement différente dans le Bulletin Astronomique, tome XVI. Voir aussi mes \emph{Leçons de Mécanique céleste,} tome II. Soit \(F(z,z')\) la fonction en question. Par hypothèse, elle est régulière dans un domaine \(\delta\) comprenant tous les points de \(s\) et les points suffisamment voisins; je dis qu'elle est régulière dans tout le domaine \(d\).

Considérons un contour \(\gamma\) dans le plan des \(z\) et l'aire \(\beta\) limitée par ce contour. Je dirai qu'un point \(z=a\) satisfait à la condition \(A\), s'il existe une valeur \(a'\) de \(z'\) telle que le point \(a\), \(a'\) appartienne à \(d\); je dirai que l'aire \(\beta\) satisfait à la condition \(A\) si tous ses points satisfont à la condition \(A\). Je dirai qu'un point \(z=a\) satisfait à la condition \(B\), s'il existe des valeurs \(a'\) de \(z'\) telles que le point \(a\), \(a'\) fasse partie de \(\delta\). Je dirai que l'aire \(\beta\) satisfait à la condition \(B\), s'il existe des valeurs de \(z'\) qui associées à un point quelconque de \(\beta\) donnent un point appartenant au domaine \(\delta\).

L'ensemble de ces valeur\Sic{295} de \(z'\) forment alors dans le plan des \(z'\) une certaine aire \(\beta'\), et en associant un point quelconque de \(\beta\) avec un point quelconque de \(\beta'\), on obtiendra un domaine à 4 dimensions \(\beta\beta'\) faisant partie de \(\delta\). Il est clair qu'un point \(z=a\) quelconque satisfait à la condition \(B\) s'il satisfait à la condition \(A\). Soit en effet
\[\Phi(z,z_0,z',z'_0)=0\]
l'équation de \(s\); le domaine \(d\) pourra être défini par l'inégalité
\[\Phi>0\]
et le domaine \(\delta\) par les inégalités
\[\Phi>-\varepsilon,\quad \Phi<\varepsilon.\]

\NFolio{PO07b}{214}Soit \(z=a\); nous aurons par hypothèse des valeurs de \(z'\) pour lesquelles \(\Phi>0\); d'autre part pour \(z'\) très grand on aura \(\Phi<0\), puisque la surface \(s\) est fermée, d'où il résulte que le domaine \(d\) ne s'étend pas à l'infini. Donc par continuité \(\Phi\) pourra prendre des valeurs comprises entre \(-\varepsilon\) et \(\varepsilon\). \Name{c. q. f. d.}

On déduira de là que dans le voisinage de tout point \(z=a\) satisfaisant à la condition \(A\) il y a une aire \(\beta\) satisfaisant à la condition \(B\), et par conséquent que toute aire \(\beta\) satisfaisant à la condition \(A\) peut être décomposée en aires plus petites satisfaisant à la condition \(B\).

Je dis maintenant que la fonction \(F\) est uniforme dans \(d\). Considérons en effet un contour fermé \(\gamma\) dans le plan des \(z\), soit \(F_0\) la valeur initiale de \(F\) quand on part d'un certain point de ce contour, et \(F_1\) la valeur finale quand on en a fait tout le tour. Il faut démontrer que
\[F_1=F_0.\]

D'abord la différence \(F_1-F_0\) est une fonction de \(z'\), susceptible d'être poursuivie par continuation analytique. Supposons d'abord que l'aire \(\beta\) limitée par le contour \(\gamma\) satisfasse à la condition \(B\), alors pour les valeurs de \(z'\) appartenant à l'aire \(\beta'\), on aura:
\[F_1-F_0=0,\]
puisque la fonction \(F\) est uniforme dans le domaine \(\delta\) et par conséquent dans le domaine \(\beta\beta'\).

Cette différence sera donc encore nulle pour toutes les valeurs de \(z'\).

Si l'aire \(\beta\) ne satisfait pas à la condition \(B\), on la décomposera en aires plus petites satisfaisant à cette condition.

La fonction \(F\) est donc uniforme, il reste à montrer qu'elle ne présente pas de singularité, c'est-à-dire que l'intégrale
\[\int(z-a)^{p}Fdz,\]
où \(a\) est un point quelconque satisfaisant à la condition \(A\), où \(p\) est un entier positif\Sic{296} quelconque, intégrale prise le long d'un contour fermé quelconque entourant le point \(a\); que cette intégrale, dis-je, est toujours nulle. Or c'est ce que l'on verrait en raisonnant sur cette intégrale comme nous avons raisonné sur la différence \(F_1-F_0\).

Il ne sera pas inutile de donner une démonstration spéciale pour le cas où la surface \(s\) est une hypersphère. Soit
\[Z=F(z,z')=X+iY.\]

Sa partie réelle \(X\) satisfera aux équations:
\[\EqKey{or-eq-2115-1}\frac{d^{2}X}{dzdz_0}=\frac{d^{2}X}{dz'dz_0}=\frac{d^{2}X}{dzdz'_0}=\frac{d^{2}X}{dz'dz'_0}=0\tag{1}\]
et par conséquent à l'équation
\[\EqKey{or-eq-2115-2}\frac{d^{2}X}{dzdz_0}+\frac{d^{2}X}{dz'dz'_0}=0.\tag{2}\] \NFolio{PO07b}{215}Si alors nous faisons
\[\begin{gathered} z=x+iy,\quad z_0=x-iy, \\ z'=x'+iy',\quad z_0'=x'-iy', \end{gathered}\]
l'équation \Go{or-eq-2115-2}{(2)} pourra s'écrire:
\[\EqKey{or-eq-2115-3}\Delta X=\frac{d^{2}X}{dx^{2}}+\frac{d^{2}X}{dy^{2}}+\frac{d^{2}X}{dx'^{2}}+\frac{d^{2}X}{dy'^{2}}=0. \tag{3}\]
C'est l'équation de \Name{Laplace}; la fonction \(X\) étant par hypothèse régulière dans le domaine \(\delta\), c'est-à-dire pour les points voisins de l'hypersphère
\[zz_0+z'z_0'=1,\]
pourra s'exprimer à l'aide des fonctions sphériques, ou plutôt de leur généralisation pour 4 dimensions; nous pourrons donc écrire:
\[\EqKey{or-eq-2115-4}X=\sum P_n+\sum Q_n(zz_0+z'z_0')^{-1-n}, \tag{4}\]
\(P_n\) et \(Q_n\) étant des polynômes homogènes d'ordre \(n\) en \(x\), \(y\), \(x'\), \(y'\) satisfaisant à l'équation \Go{or-eq-2115-3}{(3)}; ou ce qui revient au même en \(z\), \(z_0\), \(z'\), \(z_0'\) satisfaisant à l'équation \Go{or-eq-2115-2}{(2)}. La fonction \(X\) ne peut d'ailleurs être développée sous cette forme que d'une seule manière.

Soient alors \(D_1X\), \(D_2X\), \(D_3X\), \(D_4X\) les 4 derivées\Sic{297} partielles de \(X\) qui s'annulent en vertu des équations \Go{or-eq-2115-1}{(1)}, il viendra:
\[\sum DP_n+\sum D[Q_n(zz_0+z'z_0')^{-1-n}]=0.\]

Nous remarquerons que \(DP_n\) et \(DQ_n\) sont des polynômes sphériques d'ordre \(n-2\); c'est-à-dire que l'on a:
\[\Delta(DP_n)=\Delta(DQ_n)=0.\]

Posons pour abréger
\[-1-n=k,\quad R=zz_0+z'z_0'\]
et supprimons l'indice \(n\) de \(Q\) quand il ne sera pas indispensable. Il viendra:
\[\begin{aligned} D_1(QR^{k})&=R^{k}DQ+kR^{k-1}\left(z\frac{dQ}{dz}+z_0\frac{dQ}{dz_0}\right)+kQR^{k-1}+k(k-1)zz_0QR^{k-2}, \\ D_2(QR^{k})&=R^{k}DQ+kR^{k-1}\left(z\frac{dQ}{dz'}+z_0'\frac{dQ}{dz_0}\right)+k(k-1)zz_0'QR^{k-2}, \\ D_3(QR^{k})&=R^{k}DQ+kR^{k-1}\left(z'\frac{dQ}{dz}+z_0\frac{dQ}{dz_0'}\right)+k(k-1)z'z_0QR^{k-2}, \\ D_4(QR^{k})&=R^{k}DQ+kR^{k-1}\left(z'\frac{dQ}{dz'}+z_0'\frac{dQ}{dz_0'}\right)+kQR^{k-1}+k(k-1)z'z_0'QR^{k-2}. \end{aligned}\]

En combinant la \(1^{\text{ère}}\) et la \(4^{\text{ème}}\) de ces relations et appliquant à \(Q\) le théorème des fonctions homogènes, on trouve:
\[\Delta(QR^{k})=R^{k}\Delta Q+kR^{k-1}(nQ)+2kQR^{k-1}+k(k-1)(zz_0+z'z_0')QR^{k-2},\]
ou, en remarquant que \(\Delta Q=0\), \(zz_0+z'z_0'=R\):
\[\Delta(QR^{k})=nkR^{k-1}Q+k(k+1)QR^{k-1},\] \NFolio{PO07b}{216}d'où
\[\Delta(QR^{k})=0\quad\text{ puisque }\quad k+1=-n.\]

Il est clair que l'on aura:
\[\Delta[D(QR^{k})]=0\]
et que \(D(QR^{k})\) est homogène d'ordre \(-n-4\); on a donc:
\[D_i(Q_nR^{k})=H_n^{i}R^{k-2},\]
\(H_n^{i}\) étant un polynôme sphérique d'ordre \(n+2\), dont l'expression est donnée par les formules précédentes. Dans ces conditions, les équations \Go{or-eq-2115-1}{(1)} peuvent s'écrire:
\[0=\sum D_iP_n+\sum H_n^{i}R^{k-2}\]
et comme une fonction ne peut se développer que d'une seule manière en série de la forme \Go{or-eq-2115-4}{(4)}, on devra avoir séparément:
\[D_iP_n=0,\quad H_n^{i}=0,\quad D_i(Q_nR^{k})=0.\]

On aura donc:
\[\EqKey{or-eq-2121-5}Q_nR^{k}=Y+Y_0, \tag{5}\]
\(Y\) étant fonction de \(z\) et \(z'\) seulement, \(Y_0\) fonction de \(z_0\) et \(z_0'\) seulement. On en tire:
\[Q_n=(Y+Y_0)(zz_0+z'z_0')^{n+1}.\]
\(Q_nR^{k}\) est une fonction rationnelle. Donc il en est de même de \(Y\); il suffit pour s'en assurer de donner à \(z_0\) et \(z_0'\) des valeurs constantes dans l'identité \Go{or-eq-2121-5}{(5)}. Il en est de même de \(Y_0\). Posons donc:
\[Y=\frac{U}{V},\quad Y_0=\frac{U_0}{V_0},\]
\(U\), \(V\), \(U_0\), \(V_0\) étant des polynômes premiers entre eux; il viendra:
\[\EqKey{or-eq-2121-6}Q_nVV_0=(UV_0+U_0V)(zz_0+z'z_0')^{n+1}. \tag{6}\]
\(V\) divise le \(1^{\text{er}}\) membre, il est premier avec \(U\) et avec \(V_0\), donc avec \(UV_0\) et avec \(UV_0+U_0V\); donc il divisera le facteur \((zz_0+z'z_0')^{n+1}\). Or ce facteur n'admet aucun diviseur dépendant seulement de \(z\) et \(z'\); il faut donc que l'on ait
\[V=V_0=1,\]
ce qui est impossible, puisque \(Q_n\) est de degré \(n\), et que le second membre contient un facteur de degré \(2n+2\). On a donc:
\[Q_n=0\]
et par conséquent
\[X=\sum P_n,\]
ce qui montre que \(X\) reste régulier dans tout le domaine \(d\) intérieur a\Sic{298} l'hypersphère.

\Right{C. Q. F. D.}
On voit la différence avec le cas des fonctions d'une seule variable. Dans ce cas l'équation \Go{or-eq-2115-4}{(4)} deviendrait:
\[X=\sum P_n+\sum Q_n(zz_0)^{-n}\]
et l'équation \Go{or-eq-2121-6}{(6)}:
\[Q_nVV_0=(UV_0+U_0V)(zz_0)^{n};\] \NFolio{PO07b}{217}\(V\) serait un diviseur de \(z^{n}\), \(V_0\) un diviseur de \(z_0^{n}\) et il n'y aurait pas de raison pour que \(Q_n\) soit nul; on trouverait au contraire:
\[V=z^{n},\quad V_0=z_0^{n},\quad U=U_0=1,\quad Q_n=z^{n}+z_0^{n},\]
ou bien
\[V=z^{n},\quad V_0=z_0^{n},\quad U=i,\quad U_0=-i,\quad Q_n=i(z^{n}-z_0^{n}).\]

\Head{\SecKey{5-s9}\HeadMark{5-h2124}{§ 9. Le problème sur l’hypersphère}§ 9. Le problème sur l'hypersphère.}
Supposons que la surface \(s\) soit une hypersphère et la surface \(S\) une surface infiniment voisine de l'hypersphère. Soit
\[zz_0+z'z_0'=1\]
l'équation de \(s\); soit
\[ZZ_0+Z'Z_0'=1+\psi\]
celle de \(S\), \(\psi\) étant très petit. Nous poserons
\[\begin{aligned} Z&=z+\zeta,\quad & Z'&=z'+\zeta', \\ Z_0&=z_0+\zeta_0,\quad & Z_0'&=z_0'+\zeta_0', \end{aligned}\]
\(\zeta\) etc. étant très petits. Il s'agit de savoir si l'on peut trouver des fonctions
\[\theta,\quad \zeta,\quad \zeta',\quad \zeta_0,\quad \zeta_0'\]
satisfaisant à l'identité
\[z\zeta_0+z_0\zeta+z'\zeta_0'+z_0'\zeta'=\psi+(zz_0+z'z_0'-1)\theta=\varphi. \tag{1}\]

Nous avons, pour écrire cette identité, négligé les carrés de \(\zeta\). J'ajoute que \(\zeta\) et \(\zeta'\) doivent être fonctions seulement de \(z\) et de \(z'\), et \(\zeta_0\) et \(\zeta_0'\) de \(z_0\) et \(z_0'\).

En différentiant cette identité, on trouve:
\[\left\{\begin{aligned} \zeta_0+z_0\frac{d\zeta}{dz}+z_0'\frac{d\zeta'}{dz}&=\frac{d\psi}{dz}+z_0\theta=\frac{d\varphi}{dz}, \\ \zeta_0'+z_0\frac{d\zeta}{dz'}+z_0'\frac{d\zeta'}{dz'}&=\frac{d\psi}{dz'}+z_0'\theta=\frac{d\varphi}{dz'}, \\ \zeta+z\frac{d\zeta_0}{dz_0}+z'\frac{d\zeta_0'}{dz_0}&=\frac{d\psi}{dz_0}+z\theta=\frac{d\varphi}{dz_0}, \\ \zeta'+z\frac{d\zeta_0}{dz_0'}+z'\frac{d\zeta_0'}{dz_0'}&=\frac{d\psi}{dz_0'}+z'\theta=\frac{d\varphi}{dz_0'}. \end{aligned}\right. \tag{2}\]

En différentiant une fois de plus on trouve:
\[\EqKey{or-eq-2128-3}\left\{\begin{aligned} D_1\varphi&=\frac{d\zeta}{dz}+\frac{d\zeta_0}{dz_0}, \\ D_2\varphi&=\frac{d\zeta}{dz'}+\frac{d\zeta_0'}{dz_0}, \\ D_3\varphi&=\frac{d\zeta'}{dz}+\frac{d\zeta_0}{dz_0'}, \\ D_4\varphi&=\frac{d\zeta'}{dz'}+\frac{d\zeta_0'}{dz_0'}, \end{aligned}\right. \tag{3}\]
\(D_1\), \(D_2\), \(D_3\), \(D_4\) ayant (ainsi que \(\Delta\)) la même signification que dans le § précédent.

\NFolio{PO07b}{218}On en conclut qu'on a pour des indices \(i\) et \(k\) quelconques:
\[D_iD_k\varphi=0\]
et par conséquent
\[\EqKey{or-eq-2129-4}\Delta\Delta\varphi=0, \tag{4}\]
ou bien encore
\[D_i\Delta\varphi=\Delta D_i\varphi=0. \tag{$4^{\text{bis}}$}\]

La solution générale de l'équation \Go{or-eq-2129-4}{(4)} est
\[\varphi=\sum X_n+\sum Y_nR+\sum U_nR^{-n}+\sum V_nR^{-1-n},\]
\(X_n\), \(Y_n\), \(U_n\), \(V_n\) désignant des polynômes sphériques d'ordre \(n\) et d'ailleurs
\[R=zz_0+z'z_0'.\]
Comme la fonction \(\varphi\) doit rester régulière pour \(R=0\), il restera:
\[\varphi=\sum X_n+\sum Y_nR,\]
ou
\[\EqKey{or-eq-2130-5}\varphi=X+YR, \tag{5}\]
avec
\[X=\sum X_n,\quad Y=\sum Y_n,\quad \Delta X=0,\quad \Delta Y=0.\]

Les équations (\(4^{\text{bis}}\)) nous donnent:
\[D_i\Delta(YR)=0.\]

Nous avons d'ailleurs:
\[\Delta\varphi=\sum\Delta(Y_nR)=\sum(2+n)Y_n,\]
de sorte que les équations (\(4^{\text{bis}}\)) deviennent
\[\sum(2+n)D_i(Y_n)=0,\]
ce qui exige que l'on ait séparément
\[D_i(Y_n)=0,\quad D_i(Y)=0.\]

Calculons maintenant \(D_iD_k(YR)\); nous trouvons, en nous reportant aux formules qui donnent \(D_i(QR^{k})\) et y faisant \(k=1\), \(Q=Y\), \(D_iY=0\):
\[\EqKey{or-eq-2133-6}\left\{\begin{aligned} D_1(YR)&=z\frac{dY}{dz}+z_0\frac{dY}{dz}\Sic{299}+Y, \\ D_2(YR)&=z\frac{dY}{dz'}+z_0'\frac{dY}{dz_0}, \\ D_3(YR)&=z'\frac{dY}{dz}+z_0\frac{dY}{dz_0'}, \\ D_4(YR)&=z'\frac{dY}{dz'}+z_0'\frac{dY}{dz_0'}+Y. \end{aligned}\right. \tag{6}\]

Les équations \(D_i(Y)=0\) nous apprennent que \(Y\) est la somme d'une fonction de \(z\) et de \(z'\) et d'une fonction de \(z_0\) et \(z_0'\). Il en résulte immédiatement qu'il en est de même des seconds membres des équations \Go{or-eq-2133-6}{(6)} et par conséquent que l'on a
\[D_iD_k(YR)=0.\]

\NFolio{PO07b}{219}Comme \(D_iD_k\varphi=0\), on aura de même:
\[\EqKey{or-eq-2135-7}D_iD_kX=D_iD_kY=0. \tag{7}\]

Pour \(R=1\), \(\varphi\) se réduit à \(\psi\) \emph{qui est une fonction connue,} et on a d'ailleurs
\[\varphi=X+Y.\]

Si donc nous posons:
\[Q=X+Y,\]
la fonction \(Q\) régulière à l'intérieur de l'hypersphère et satisfaisant à \(\Delta Q=0\) se réduira à \(\psi\) sur la surface de l'hypersphère. \emph{La fonction \(Q\) est donc entièrement déterminée et peut être regardée comme une donnée de la question.}

A cause des équations \Go{or-eq-2135-7}{(7)} on devra avoir:
\[D_iD_kQ=0. \tag{8}\]

\emph{C'est là une première condition pour que le problème étendu comporte une solution.}

Nos équations prouvent que \(Y\), \(D_1X\), \(D_2X\), \(D_3X\), \(D_4X\) sont égaux à une fonction de \(z\) et de \(z'\), plus une fonction de \(z_0\) et de \(z_0'\); écrivons donc:
\[Y=U+U_0,\quad D_i(X)=V_i+V_i^{0},\]
où \(U\) et \(V_i\) sont fonctions de \(z\) et \(z'\), \(U_0\) et \(V_i^{0}\) fonctions de \(z_0\) et \(z_0'\).

Nous pourrons écrire:
\[D_i\varphi=W_i+W_i^{0},\]
où \(W_i\) dépend de \(z\) et \(z'\), et \(W_i^{0}\) de \(z_0\) et \(z_0'\). On a alors:
\[\EqKey{or-eq-2141-9}\left\{\begin{aligned} W_1&=V_1+U+z\frac{dU}{dz},\quad & W_2&=V_2+z\frac{dU}{dz'}, \\ W_3&=V_3+z'\frac{dU}{dz},\quad & W_4&=V_4+U+z'\frac{dU}{dz'}. \end{aligned}\right. \tag{9}\]

Quant à \(W_1^{0}\), \(W_2^{0}\), \(W_3^{0}\), \(W_4^{0}\), il\Sic{300} sont naturellement imaginaires conjugués de \(W_1\), \(W_2\), \(W_3\), \(W_4\) et nous ne les écrirons pas explicitement.

On a
\[D_iX=D_iQ=V_i+V_i^{0}\]
et comme \(Q\) est une fonction connue, les fonctions \(V_i\) doivent être regardées comme connues.

La comparaison des équations \Go{or-eq-2128-3}{(3)} et \Go{or-eq-2141-9}{(9)} nous donne alors:
\[\begin{aligned} \frac{d\zeta}{dz}&=V_1+U+z\frac{dU}{dz}+C_1,\quad & \frac{d\zeta}{dz'}&=V_2+z\frac{dU}{dz'}+C_2, \\ \frac{d\zeta'}{dz}&=V_3+z'\frac{dU}{dz}+C_3,\quad & \frac{d\zeta'}{dz'}&=V_3\Sic{301}+U+z'\frac{dU}{dz'}+C_4, \end{aligned}\]
les \(C\) étant des constantes; on tire de là par intégration:
\[\EqKey{or-eq-2144-10}\left\{\begin{aligned} \zeta&=Uz+C_1z+C_2z'+\int(V_1dz+V_2dz'), \\ \zeta'&=Uz'+C_3z+C_4z'+\int(V_3dz+V_4dz'). \end{aligned}\right. \tag{10}\]

\NFolio{PO07b}{220}Il faut donc que
\[V_1dz+V_2dz',\quad V_3dz+V_4dz'\]
soient des différentielles exactes, et \emph{c'est là la seconde condition pour que le problème soit possible.}

Posons ensuite:
\[\begin{gathered} C_1z+C_2z'+\int(V_1dz+V_2dz')=\eta, \\ C_3z+C_4z'+\int(V_3dz+V_4dz')=\eta'. \end{gathered}\]

Les fonctions \(\eta\) et \(\eta'\) dépendent seulement de \(z\) et \(z'\) et elles sont entièrement déterminées, \emph{à trois constantes près pour chacune d'elles} (à savoir pour \(\eta\), \(C_1\), \(C_2\) et la constante d'intégration).

Cela posé, les équations \Go{or-eq-2144-10}{(10)} nous donnent:
\[\varphi=(U+U_0)R+\eta z_0+\eta_0z+\eta'z_0'+\eta_0'z'\]
et comme \(Y=U+U_0\), on aura, d'après \Go{or-eq-2130-5}{(5)}:
\[\EqKey{or-eq-2148-11}\left\{\begin{aligned} X&=\eta z_0+\eta_0z+\eta'z_0'+\eta_0'z', \\ Y&=Q-\eta z_0-\eta_0z-\eta'z_0'-\eta_0'z'. \end{aligned}\right. \tag{11}\]

Les fonctions \(X\) et \(Y\) seront donc déterminées à un certain nombre de constantes près. Pour que le problème se trouve résolu, il faut et il suffit que la valeur de \(Y\) déduite des équations \Go{or-eq-2148-11}{(11)} satisfasse aux conditions
\[D_iY=0.\]
Car alors on pourra poser \(Y=U+U_0\) et les équations \Go{or-eq-2144-10}{(10)} nous donneront la solution du problème. Mais il est aisé de voir que l'on trouve:
\[D_1Y=D_1Q-\frac{d\eta}{dz}-\frac{d\eta_0}{dz_0}=V_1+V_1^{0}-V_1-V_1^{0}-C_1-C_1^{0}\]
avec trois autres équations analogues, et par conséquent que l'on peut choisir les constantes de façon que
\[D_iY=0.\]
\emph{Les deux conditions énoncées plus haut sont donc suffisantes.}

Quelque incomplets qu'ils soient, les résultats précédents suffiront, je pense, pour montrer à quel point le problème qui nous occupe se présente sous un jour différent pour les fonctions d'une variable et pour celles de deux variables. J'espère pourtant que, quand on aura mis la chose au point, les considérations de ce genre rendront pour les fonctions de deux variables des services analogues à ceux qu'elles ont déjà rendus pour les fonctions d'une variable.

\Right{Paris, janvier 1907.}
\Right{H. \Name{Poincaré}.}
\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{6}{No. 6}{6. Fonctions modulaires et fuchsiennes (1911)}
\Source{\emph{Ann.\ Fac.\ Sci.\ Toulouse} (3) 3 (1911), pp.~125--149}
\PaperTitle{\NFolio{PO11}{125}FONCTIONS MODULAIRES ET FONCTIONS FUCHSIENNES}
\Center{\Name{Par} H. POINCARÉ\Fn{H. \Name{Poincaré} n'a pu corriger les épreuves de ce Mémoire, dont il avait envoyé le manuscrit à l'impression le 7 juillet 1912.}.}
\Head{\HeadMark{6-h2154}{N° 1. — Séries a indice négatif}N° 1. --- Séries \(\psi\) a indice négatif.}
Les fonctions modulaires ne sont qu'un cas particulier des fonctions fuchsiennes; le groupe fuchsien correspondant est celui des substitutions \(\left(z,\frac{\alpha z+\beta}{\gamma z+\delta}\right)\) où \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sont des \emph{entiers} tels que \(\alpha\delta-\beta\gamma=1\). Le cercle fondamental se réduit à une droite, axe des quantités réelles, de telle façon que les fonctions n'existent qu'au-dessus de cet axe. Il est clair que les propriétés générales des fonctions fuchsiennes s'appliquent aux fonctions modulaires; je me suis déjà occupé de cette application dans un mémoire intitulé \emph{Sur les invariants arithmétiques}, inséré au tome CXXIX du \emph{Journal de Crelle}, mais j'ai laissé dans l'ombre un certain nombre de points sur lesquels je voudrais revenir. Dans les renvois qui vont suivre, la lettre A se rapportera au mémoire \emph{Sur les fonctions fuchsiennes} (\emph{Acta Mathematica}, tome I) et la lettre C au mémoire \emph{Sur les invariants arithmétiques} que je viens de citer.

Rappelons d'abord les principes fondamentaux en quelques mots:

1° Une fonction fuchsienne est une fonction de \(z\), méromorphe dans tout l'intérieur du cercle fondamental (ici pour tout point situé au-dessus de l'axe des quantités réelles, cet axe étant exclu) et satisfaisant à la condition
\[f(z)=f\left(\frac{\alpha z+\beta}{\gamma z+\delta}\right).\tag{1}\]

\NFolio{PO11}{126}2° Une fonction thétafuchsienne est une fonction de \(z\), méromorphe à l'intérieur du cercle fondamental et satisfaisant à la condition
\[\EqKey{or-eq-2158-2}\Theta\left(\frac{\alpha z+\beta}{\gamma z+\delta}\right)=\Theta(z)(\gamma z+\delta)^{2m}\tag{2}\]
(la fonction est alors d'ordre \(m\)).

On peut avoir avantage à mettre une fonction thétafuchsienne sous la \emph{forme homogène}. Posons \(z=\frac{\xi}{\eta}\) et
\[\Theta(\xi,\eta)=\eta^{-2m}\Theta\left(\frac{\xi}{\eta}\right);\]
\(\Theta(\xi,\eta)\) sera une fonction homogène d'ordre \(-2m\) en \(\xi\) et \(\eta\) et la relation \Go{or-eq-2158-2}{(2)} deviendra
\[\Theta(\alpha\xi+\beta\eta,\gamma\xi+\delta\eta)=\Theta(\zeta\Sic{302},\eta).\tag{2 \emph{bis}}\]

Pour revenir d'ailleurs de la forme homogène à la forme ordinaire, il suffit de faire \(\xi=z\), \(\eta=1\).

3° Une fonction thétafuchsienne s'exprime facilement à l'aide des fonctions fuchsiennes; donnons en particulier cette expression dans le cas des fonctions modulaires. Dans ce cas, le polygone fuchsien est un quadrilatère formé de deux triangles égaux (au point de vue non euclidien) et dont les angles sont \(0\), \(\frac{\pi}{2}\) et \(\frac{\pi}{3}\). Soient \(A\), \(B\), \(C\) les trois sommets de ce triangle, le sommet \(A\) est sur le cercle fondamental (je puis choisir mon polygone fuchsien de façon que ce sommet soit le point \(z=\infty\)). Il existera une fonction fuchsienne
\[x=f(z)\]
à l'aide de laquelle toutes les autres pourront s'exprimer rationnellement et telle que l'on ait
\[x=\infty\text{ en }A,\quad x=0\text{ en }B,\quad x=1\text{ en }C;\]
on aura alors pour une fonction thétafuchsienne quelconque d'ordre \(m\):
\[\EqKey{or-eq-2161-3}\Theta(z)=\left(\frac{dx}{dz}\right)^{m}R(x),\tag{3}\]
\(R\) étant une fonction rationnelle de \(x\); mais il convient de distinguer quatre espèces de fonctions thétafuchsiennes:

1° Celles de la première ou de la quatrième espèce seront celles qui deviennent infinies à l'intérieur du cercle fondamental. La condition pour qu'une fonction \(\Theta\) ne puisse pas devenir infinie à l'intérieur de ce cercle, c'est d'abord que \(R\) ne puisse \NFolio{PO11}{127}devenir infinie que quand \(\frac{dx}{dz}\) s'annule, c'est-à-dire pour \(x=0\) ou \(x=1\), et que l'ordre d'infinitude de \(R\) soit moindre que l'ordre de petitesse de l'autre facteur \(\left(\frac{dx}{dz}\right)^{m}\); on devra donc avoir
\[\EqKey{or-eq-2162-4}R=\frac{P}{x^{\lambda_1}(x-1)^{\lambda_2}};\tag{4}\]
\(P\) étant un polynôme et \(\lambda_1\) et \(\lambda_2\) étant des entiers tels que
\[\lambda_1\leqq\frac{m}{2},\quad \lambda_2\leqq\frac{2m}{3}.\tag{4 \emph{bis}}\]

2° Si les conditions \Go{or-eq-2162-4}{(4)} et (4 \emph{bis}) sont remplies, la fonction \(\Theta\) est de deuxième ou de troisième espèce; mais une autre distinction est nécessaire. On a démontré (A, p. 275; A, p. 215) que pour qu'une fonction thétafuchsienne de la forme \Go{or-eq-2161-3}{(3)} puisse être représentée par une série thétafuchsienne, l'expression \(x^{m}R\) doit tendre vers zéro quand \(x\) croît indéfiniment, si \(x=\infty\) correspond à un sommet situé sur le cercle fondamental, ce qui est ici le cas. Cela nous conduit à la condition
\[\EqKey{or-eq-2163-5}p\leqq\lambda_1+\lambda_2-m-1.\tag{5}\]

Si plus généralement on a:
\[R=\frac{P}{Qx^{\lambda_1}(x-1)^{\lambda_2}},\]
\(P\) et \(Q\) étant des polynômes de degrés \(p\) et \(q\) ne s'annulant ni pour \(x=0\), ni pour \(x=1\), on devra avoir
\[p-q\leqq\lambda_1+\lambda_2-m-1.\tag{5 \emph{bis}}\]

Si les conditions \Go{or-eq-2163-5}{(5)} ou (5 \emph{bis}) sont remplies, la fonction est de première ou de seconde espèce; dans le cas contraire, elle est de troisième ou quatrième espèce.

4° Une série thétafuchsienne est une série de la forme suivante; soit \(H(\xi,\eta)\) une fonction rationnelle homogène de degré \(-2m\) en \(\xi\) et en \(\eta\); la série en question est
\[\sum H(\alpha\xi+\beta\eta,\gamma\zeta\Sic{303}+\delta\eta),\]
la sommation étant étendue à toutes les substitutions du groupe fuchsien. Pour que cette série converge, il faut que \(m\) soit au moins égal à 2 et que la fonction \(H(\xi,\eta)\) ne devienne infinie pour aucune valeur de \(\frac{\xi}{\eta}\) située sur le cercle fondamental. Dans le cas particulier qui nous occupe et où le cercle fondamental se réduit à l'axe des quantités réelles, cette seconde condition doit s'énoncer ainsi: la fonction rationnelle \(H(\zeta\Sic{304},\eta)\) ne doit devenir infinie pour aucun système de valeurs \emph{réelles} de \(\xi\) et de \(\eta\), le système \(\xi=0\), \(\eta=0\) étant mis à part.

\NFolio{PO11}{128}Je suis obligé d'insister sur ce point à cause d'une inadvertance que j'ai commise dans le mémoire cité (C., p. 92). J'ai dit que \(H(\xi,\eta)\) devait avoir un zéro d'ordre \(2k\) au moins pour \(\eta=0\); cette conclusion n'était nullement justifiée par le raisonnement qui précédait et qui conduisait tout simplement à l'énoncé que je viens de donner; je n'en ai heureusement fait aucun usage et le reste du mémoire a été écrit sans en tenir aucun compte.

Quoi qu'il en soit, nous devons distinguer deux espèces de séries thétafuchsiennes: celles où \(H\) devient infini à l'intérieur du cercle fondamental, et celles où \(H\) n'y devient jamais infini. Les premières seules peuvent devenir infinies à l'intérieur du cercle fondamental. Les séries thétafuchsiennes de première espèce représentent des fonctions de première espèce, les séries de deuxième espèce représentent des fonctions de deuxième espèce; les fonctions de troisième et de quatrième espèces ne peuvent être représentées par des séries thétafuchsiennes.

5° Mais outre les séries thétafuchsiennes, nous avons d'autres séries qui peuvent représenter des fonctions thétafuchsiennes. Nous avons en premier lieu les séries
\[\sum\frac{1}{(\alpha\xi+\beta\eta)^{2m}}\]
convergentes si \(m\) est au moins égal à 2. On doit y donner à \(\alpha\) et \(\beta\) toutes les valeurs entières \emph{premières entre elles.} Ces séries ne diffèrent que par un facteur constant simple de celles que l'on obtiendrait en donnant à \(\alpha\) et \(\beta\) toutes les valeurs entières sans exception, sauf bien entendu le système \(\alpha=\beta=0\).

A chaque substitution du groupe correspond un système de valeurs entières et premières entre elles de \(\alpha\) et \(\beta\); réciproquement à chaque pareil système, correspondent une infinité de substitutions du groupe, comprises dans la formule
\[\left(z,\Sic{305}\frac{\gamma z+\delta}{\alpha z+\beta}+\mu\right),\]
\(\gamma\) et \(\delta\) étant deux entiers tels que \(\alpha\delta-\beta\gamma=1\), et \(\mu\) étant un autre entier arbitraire. Nous avons ensuite les séries
\[\psi(\xi,\eta;q,m)=\sum\frac{1}{(\alpha\xi+\beta\eta)^{2m}}e^{2qi\pi\frac{\gamma\xi+\delta\eta}{\alpha\xi+\beta\eta}}.\tag{6}\]

Ici encore \(m\) et \(q\) sont des entiers, le premier au moins égal à 2, le second positif ou négatif; nous donnons à \(\alpha\) et \(\beta\) tous les systèmes de valeurs entières premières entre elles; enfin \(\gamma\) et \(\delta\) sont des entiers tels que \(\alpha\delta-\beta\gamma=1\). Peu importe d'ailleurs la façon dont on choisit \(\gamma\) et \(\delta\), car si l'on change \(\gamma\) et \(\delta\) en \(\gamma+\mu\alpha\) et \(\delta+\mu\beta\), \(\mu\) étant entier, l'exponentielle
\[e^{2qi\pi\frac{\gamma\xi+\delta\eta}{\alpha\xi+\beta\eta}}\] \NFolio{PO11}{129}ne change pas. Il est clair que les séries \(\sum\frac{1}{(\alpha\xi+\beta\eta)^{2m}}\) rentrent dans le même type et peuvent s'écrire
\[\psi(\xi,\eta;0,m).\]

Cela posé, considérons la fonction rationnelle \(H(\xi,\eta)\) qui sert à former la série thétafuchsienne et décomposons-la en éléments simples par rapport à \(\xi\); nous aurons, si tous les infinis sont simples
\[\EqKey{or-eq-2172-7}H(\xi,\eta)=\sum\frac{B_k}{\eta^{2m-1}(\xi-a_k\eta)}.\tag{7}\]

S'il y a des infinis multiples, nous aurons des termes de la forme
\[\EqKey{or-eq-2173-8}\frac{C}{\eta^{2m-q}(\xi-a_k\eta)^{q}},\tag{8}\]
\(q\) pouvant être d'ailleurs plus grand que \(2m\). Nous n'avons pas à nous inquiéter de la partie entière (par rapport à \(\xi\)) de la décomposition de \(H\) en éléments simples. Cette partie entière n'existe pas; car \(H\) ne doit pas devenir infinie pour \(\eta=0\).

Nous ne pouvons pas nous servir de l'un des éléments simples du second membre de \Go{or-eq-2172-7}{(7)} pour construire une série thétafuchsienne, car ces éléments simples deviennent infinis pour \(\eta=0\), Il n'en serait pas de même de l'élément simple \Go{or-eq-2173-8}{(8)} si \(q\) était au moins égal à \(2m\).

D'ailleurs, pour que \(H\) ne devienne pas infinie pour \(\eta=0\), il faut certaines relations entre les résidus \(B_k\), à savoir
\[\sum B_k a_k^{q}=0.\quad (q=0,1,2,\ldots,2m-2)\tag{9}\]

Considérons alors la série thétafuchsienne
\[\sum H(\alpha\xi+\beta\eta,\gamma\xi+\delta\eta);\]
nous pouvons, en groupant les termes d'une manière convenable, la décomposer en séries partielles; à cet effet, nous grouperons ensemble toutes les substitutions qui correspondent aux mêmes valeurs de \(\gamma\) et de \(\delta\), l'ensemble des termes correspondants s'écrira
\[\sum H(\alpha\xi+\beta\eta+p(\gamma\xi+\delta\eta),\gamma\xi+\delta\eta),\]
les entiers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) ayant des valeurs déterminées, tandis que l'entier \(p\) est quelconque. Envisageons séparément les divers éléments simples de \(H\); l'un de ces éléments nous donnera
\[\frac{B_k}{(\gamma\xi+\delta\eta)^{2m-1}}\sum\frac{1}{(\alpha\xi+\beta\eta)+(p-q_k)(\gamma\xi+\delta\eta)}\Sic{306},\] \NFolio{PO11}{130}et il faut sommer par rapport à l'entier \(p\); la sommation est aisée, on trouve
\[\EqKey{or-eq-2176-10}\frac{\pi B_k}{(\gamma\xi+\delta\eta)^{2m}}\operatorname{cotg}\pi\left(\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}-a_k\right).\tag{10}\]

Or, la cotangente de \(x\) peut être développée suivant les puissances soit croissantes, soit décroissantes de \(e^{2ix}\), suivant que le module de cette exponentielle est très petit ou très grand; nous aurons, dans le premier cas:
\[\pi\operatorname{cotg}\pi x=\sum\lambda_p e^{2ip\pi x}\quad \begin{aligned}&\text{(d'ailleurs }\lambda_p=+i\Sic{307}\pi\text{ pour }p=0\\&\text{et }\Sic{308}2i\pi\text{ pour }p>0)\end{aligned}\]
et dans le second:
\[\pi\operatorname{cotg}\pi x=-\sum\lambda_p e^{-2ip\pi x}.\]

L'expression \Go{or-eq-2176-10}{(10)} s'écrira donc, si la partie imaginaire de \(a_k\) est grande et négative:
\[B_k\sum\lambda_p e^{-2ip\pi a_k}(\gamma\xi+\delta\eta)^{-2m}e^{2ip\pi\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}},\]
et, si elle est grande et positive:
\[-B_k\sum\lambda_p e^{2ip\pi a_k}(\gamma\xi+\delta\eta)^{-2m}e^{-2ip\pi\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}}.\]

Il nous faut sommer, par rapport à \(p\) et par rapport à \(k\), ainsi que par rapport aux systèmes d'entiers \(\gamma\) et \(\delta\). Nous observerons à l'égard de cette seconde sommation que
\[\sum(\gamma\xi+\delta\eta)^{-2m}e^{2ip\pi\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}}=\psi(\xi,\eta;-p,m)\]
à cause de la permutation du rôle des entiers \(\alpha\), \(\beta\) avec celui des entiers \(\gamma\), \(\delta\).

Nous aurons donc, à supposer que tous les \(a_k\) aient leur partie imaginaire grande:
\[\EqKey{or-eq-2180-11}\Theta=\sum B_k\lambda_p e^{-2ip\pi a_k}\psi(\xi,\eta;-p,m)-\sum B_k\lambda_p e^{2ip\pi a_k}\psi(\xi,\eta;p,m);\tag{11}\]
le premier terme du second membre se rapporte aux \(a_k\) dont la partie imaginaire est négative et le second terme aux \(a_k\) dont la partie imaginaire est positive.

Dans le cas où nous aurions des infinis multiples, nous n'aurions qu'à remarquer que \Go{or-eq-2173-8}{(8)} n'est, à un facteur constant près, que la dérivée \((q-1)^{e}\) du terme général du second membre de \Go{or-eq-2172-7}{(7)}, dérivée prise par rapport à \(a_k\); nous introduirions ainsi, par exemple, dans le second membre de \Go{or-eq-2180-11}{(11)}, des termes de la forme
\[M\sum Cp^{q-1}\lambda_p e^{-2ip\pi a_k}\psi(\xi,\eta;-p,m),\tag{11 \emph{bis}}\]
\(M\) étant un facteur numérique simple dépendant de \(q\).

\NFolio{PO11}{131}Il importe de nous rendre compte de ce que nous devons entendre par \emph{grande}, quand il s'agit de la partie imaginaire de \(a_k\). Les deux développements de \(\operatorname{cotg}\pi x\) sont toujours valables, le premier toutes les fois que la partie imaginaire de \(x\) est positive, le second toutes les fois qu'elle est négative. Considérons, d'autre part, les différentes valeurs que peut prendre l'expression
\[\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}\]
pour les différentes substitutions du groupe; ce sont les différents transformés du point \(z=\frac{\xi}{\eta}\). Ils sont tous au-dessus de l'axe des quantités réelles, leur partie imaginaire est toujours positive et elle peut varier depuis 0 jusqu'à une certaine limite supérieure \(L\) qui correspond à ceux des transformés de \(z\) qui se trouvent dans ceux des polygones fuchsiens transformés du polygone fuchsien fondamental qui s'étendent à l'infini. Toutes les expressions
\[\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}-a_k\]
devront donc avoir leurs parties imaginaires de même signe, c'est-à-dire que \(a_k\) devra avoir sa partie imaginaire négative ou bien plus grande que \(L\).

Supposons d'abord que tous les \(a_k\) aient leur partie réelle\Sic{309} négative. Dans ce cas, la série thétafuchsienne sera de seconde espèce et ne pourra représenter qu'une fonction de seconde espèce; mais nous savons que le nombre des fonctions thétafuchsiennes de seconde espèce linéairement indépendantes est limité. Ce nombre est égal à
\[n,\quad n,\quad n,\quad n,\quad n+1,\quad n\]
pour
\[m=6n+2,\quad 6n+3,\quad 6n+4,\quad 6n+5,\quad 6n+6,\quad 6n+7.\]
(C., p. 100; A., pp. 236, 275.)

\noindent Donc, pour \(m=2\), 3, 4, 5 et 7, il n'y a pas de fonction de seconde espèce et toute série de seconde espèce est identiquement nulle. Nous considérerons en particulier la série formée avec une fonction rationnelle \(H\) présentant un seul infini \(a\) d'ordre \(2m\)
\[H=\frac{1}{(\xi-a\eta)^{2m}}.\]
Si nous lui appliquons la formule \Go{or-eq-2180-11}{(11)} convenablement modifiée, il viendra
\[\EqKey{or-eq-2184-12}\Theta=M\sum p^{2m-2}\Sic{310}\lambda_p e^{-2ip\pi a}\psi(\xi,\eta;-p,m).\tag{12}\]
Cette expression, qui est développée suivant les puissances de \(e^{-2ia\pi}\), doit être identiquement \NFolio{PO11}{132}nulle, quel que soit \(a\); il faut donc que tous les coefficients de la série soient identiquement nuls; la série commence par le terme où \(p=1\), le terme où \(p=0\) est nul à cause du facteur \(p^{2m-2}\Sic{311}\). Donc \emph{l'expression}
\[\psi(\xi,\eta,p,m)\]
\emph{est nulle identiquement toutes les fois que \(p\) est négatif et que \(m=2\), 3, 4, 5 ou 7.}

Pour d'autres valeurs de \(m\), il y a des fonctions de première\Sic{312} espèce, mais il n'y en a qu'un nombre fini; l'expression \Go{or-eq-2184-12}{(12)} doit donc s'écrire
\[\Theta=K_1\Theta_1+K_2\Theta_2+\ldots+K_q\Theta_q,\tag{12 \emph{bis}}\]
où \(q\) est le nombre des fonctions de seconde espèce linéairement indépendantes, où les \(\Theta_i\) sont ces fonctions elles-mêmes, où les \(K_i\) sont des coefficients qui dépendent seulement de \(a\). En identifiant les expressions \Go{or-eq-2184-12}{(12)} et (12 \emph{bis}), nous voyons que, l'identité devant subsister, quels que soient \(\xi\) et \(\eta\), d'une part, et quel que soit \(a\), d'autre part, les coefficients \(K_i\) sont développables suivant les puissances de \(e^{-2ia\pi}\) et qu'en identifiant les coefficients des puissances de cette variable on trouve
\[\psi(\xi,\eta;-p,m)=k_1\Theta_1+k_2\Theta_2+\ldots+k_q\Theta_q,\]
les \(k\) étant des coefficients constants; donc:

1° \emph{Quel que soit \(m\), l'expression \(\psi(\xi,\eta;p,m)\), où \(p\) est négatif, représente une fonction thétafuchsienne de seconde espèce.}

2° \emph{Il y a toujours une relation linéaire entre \(q+1\) de ces expressions si \(p\) est négatif.}

Il resterait à former effectivement ces relations linéaires.

\Head{\HeadMark{6-h2189}{N° 2. — Séries a indice positif}N° 2. --- Séries \(\psi\) a indice positif.}
Pour pouvoir aborder l'étude des expressions \(\psi\) quand \(p\) est positif, il faut nous placer un instant à un autre point de vue. Considérons la fonction
\[x=f(z)\]
pour \(z=\infty\), c'est-à-dire pour le sommet \(A\) du polygone fuchsien; on aura \(x=\infty\). Je puis même écrire
\[\EqKey{or-eq-2190-1}\frac{1}{x}=\sum\mu_q e^{2iqz\pi}\tag{1}\]
en développant \(x\)\Sic{313} suivant les puissances de \(e^{2iz\pi}\); le développement commence par un \NFolio{PO11}{133}terme du premier degré, je veux dire que \(\mu_0=0\), \(\mu_1\gtrless 0\) (A., p. 274). Je puis d'ailleurs renvoyer, pour le cas particulier des fonctions modulaires, aux relations connues entre le module et les périodes. On tire de là un autre développement:
\[\EqKey{or-eq-2190-2}\frac{dx}{dz}=e^{-2iz\pi}\sum\nu_q e^{2iqz\pi};\quad (\nu_0\gtrless 0)\tag{2}\]
donc le développement de \(\frac{dx}{dz}\) commence par un terme de degré \(-1\) en \(e^{2iz\pi}\).

Soit alors une fonction \(R\) quelconque, et
\[\Theta=\left(\frac{dx}{dz}\right)^{m}R.\]

Nous prendrons, par exemple:
\[R=\frac{P(x)}{x^{\lambda_1}(x-1)^{\lambda_2}(x-c)},\]
les entiers \(\lambda_1\) et \(\lambda_2\) et le degré \(p\) du polynôme \(P\) satisfaisant aux conditions
\[\lambda_1\leqq\frac{m}{2},\quad \lambda_2\leqq\frac{2m}{3},\quad p=\lambda_1+\lambda_2-m.\tag{3}\]
Cette fonction \(\Theta\) ne pourra devenir infinie à l'intérieur du cercle fondamental que pour la valeur \(z=a\) qui correspond à \(x=c\). Si nous voulons former la série thétafuchsienne correspondante, il faudra donc que nous prenions (en renonçant à l'homogénéité et faisant, par conséquent, \(\xi=z\), \(\eta=1\))
\[H=\sum\frac{B_k'}{z-a_k'}+\frac{B}{z-a}.\]
Les \(a_k'\) sont les pôles de \(H\) qui sont à l'extérieur du cercle fondamental, les \(B_k'\) sont les résidus correspondants; \(a\) est le pôle unique intérieur au cercle fondamental et \(B\) est le résidu correspondant.

Appliquons la formule \Go{or-eq-2180-11}{(11)} du numéro précédent à cette série thétafuchsienne, il viendra
\[\EqKey{or-eq-2193-4}\Theta=\sum B_k'\lambda_p e^{-2ip\pi a_k'}\psi(-p)-B\sum\lambda_p e^{2ip\pi a}\psi(p).\tag{4}\]
Nons\Sic{314} écrivons pour abréger \(\psi(p)\) au lieu de \(\psi(\xi,\eta;p,m)\).

Le premier terme du second membre de \Go{or-eq-2193-4}{(4)} représente une fonction thétafuchsienne de seconde espèce, que nous pourrons écrire
\[K_1\Theta_1+K_2\Theta_2+\ldots+K_q\Theta_q,\]
\(q\) étant le nombre des fonctions de seconde espèce, les \(\Theta_i\) ces fonctions elles-mêmes et les \(K\) des coefficients qui dépendent de \(a\).

Nous savons, par les développements \Go{or-eq-2190-1}{(1)} et \Go{or-eq-2190-2}{(2)}, que \(c\)\Sic{315} et \(\frac{dc}{da}\) sont développables \NFolio{PO11}{134}suivant les puissances de \(e^{2i\pi a}\), le premier développement commençant par un terme de degré 1 et le second par un terme de degré \(-1\). Nous aurons donc
\[\Theta=-\sum\left(\frac{dx}{dz}\right)^{m}\frac{P(x)}{x^{\lambda_1}(x-1)^{\lambda_2}}\frac{x^{h}}{c^{h+1}}.\]

On peut développer \(\frac{1}{c^{h+1}}\) suivant les puissances de \(e^{2i\pi a}\), le développement commencera par un terme de degré \(h+1\); nous en déduirons
\[\Theta=-\sum\left(\frac{dx}{dz}\right)^{m}\frac{P_k}{x^{\lambda_1}(x-1)^{\lambda_2}}e^{2ik\pi a},\]
le polynôme \(P_k\) étant de degré \(p+k-1\).

D'autre part, nous avons
\[B=\left(\frac{dc}{da}\right)^{m-1}\frac{P(c)}{c^{\lambda_1}(c-1)^{\lambda_2}}.\]

Développons encore suivant les puissances de \(e^{2i\pi a}\); nous voyons que le développement du premier facteur \(\left(\frac{dc}{da}\right)^{m-1}\) commence par un terme de degré \(1-m\) et celui du second facteur par un terme de degré \(\lambda_1+\lambda_2-p\); donc le développement de \(B\) commencera par un terme de degré
\[(1-m)+(\lambda_1+\lambda_2-p)=1,\]
et nous pourrons écrire
\[B=\sum b_j e^{2i\pi ja}.\quad (b_0=0,\quad b_1\gtrless 0.)\]

De plus, les coefficients \(K_i\) pourront aussi être développés sous la forme
\[K_i=-\sum k_{i.q}e^{2i\pi qa},\]
de sorte que l'équation \Go{or-eq-2193-4}{(4)} deviendra
\[\sum\left(\frac{dx}{dz}\right)^{m}\frac{P_q}{x^{\lambda_1}(x-1)^{\lambda_2}}e^{2i\pi qa}=\sum k_{iq}\Theta_i e^{2i\pi qa}+\sum b_j\lambda_{q-j}\psi(q-j)e^{2i\pi qa},\]
d'où
\[\sum b_j\lambda_{q-j}\psi(q-j)=\left(\frac{dx}{dz}\right)^{m}\frac{P_q}{x^{\lambda_1}(x-1)^{\lambda_2}}-\sum k_{iq}\Theta_i\]
(le nombre \(j\) peut prendre les valeurs 1, 2, \(\ldots\), \(q\)). On en déduit aisément
\[\EqKey{or-eq-2199-5}\psi(q)=\left(\frac{dx}{dz}\right)^{m}\frac{Q_q}{x^{\lambda_1}(x-1)^{\lambda_2}}+\sum g_i\Theta_i,\tag{5}\]
\(Q_q\) étant un polynôme en \(x\) entièrement déterminé de degré \(p+q-1\) et les \(g_i\) des coefficients indéterminés.

La formule \Go{or-eq-2199-5}{(5)} donne donc la valeur de la fonction \(\psi(q)\) pour \(q\) nul ou positif \emph{à une fonction thétafuchsienne de seconde espèce près.}

\NFolio{PO11}{135}\Head{\HeadMark{6-h2201}{N° 3. — Convergence des séries thétafuchsiennes}N° 3. --- Convergence des séries thétafuchsiennes.}
Jusqu'à présent, nous nous sommes astreints, dans la formation des séries thétafuchsiennes, à l'hypothèse que \(H\) ne peut devenir infinie sur le cercle fondamental; nous savons, en effet, que cette hypothèse est suffisante pour que la série converge (A., 208). Mais elle n'est pas nécessaire et il est possible de l'étendre; pour chercher les conditions de convergence, nous montrons, en effet, que
\[\sum|\gamma z+\delta|^{-2m}\]
converge (A., 196), et nous en avons conclu que la série thétafuchsienne
\[\sum H\left(\frac{\alpha z+\beta}{\gamma z+\delta}\right)(\gamma z+\delta)^{-2m}\]
converge également, pourvu que l'on puisse assigner une limite supérieure au module de \(H\), ce qui arrive quand \(H\) ne devient pas infinie sur le cercle fondamental.

Supposons maintenant que \(H\) devienne infinie au point \(z=a\) situé sur le cercle fondamental; alors il pourra se faire que parmi les expressions
\[\frac{\alpha z+\beta}{\gamma z+\delta}\]
il y en ait une infinité qui soient infiniment près de \(a\), auquel cas les valeurs correspondantes de \(H\) pourront devenir infiniment grandes. Mais si le cercle fondamental a pour centre l'origine et pour rayon l'unité, on a
\[|\gamma z+\delta|^{-2}=\frac{1-\left|\frac{\alpha z+\beta}{\gamma z+\delta}\right|^{2}}{1-|z|^{2}}\]
(A., 204, lemme V); de plus, il est clair que
\[\left|\frac{\alpha z+\beta}{\gamma z+\delta}-a\right|>|a|-\left|\frac{\alpha z+\beta}{\gamma z+\delta}\right|=1-\left|\frac{\alpha z+\beta}{\gamma z+\delta}\right|>\frac{1}{2}-\frac{1}{2}\left|\frac{\alpha z+\beta}{\gamma z+\delta}\right|^{2};\]
donc
\[\left|\frac{\alpha z+\beta}{\gamma z+\delta}-a\right|>\frac{1}{2}(1-|z|^{2})|\gamma z+\delta|^{-2}.\]

Si donc \(H\) devient infinie du premier ordre pour \(z=a\), l'expression \(H\left(\frac{\alpha z+\beta}{\gamma z+\delta}\right)\) \NFolio{PO11}{136}sera de l'ordre de \(|\gamma z+\delta|^{2}\) et le terme général de la série thétafuchsienne sera de l'ordre de
\[|\gamma z+\delta|^{2-2m}.\]
Donc \emph{la série convergera encore, pourvu que \(m\) soit au moins égal à 3.}

Le nombre \(m\) devrait pour la convergence être au moins égal à 4 ou à 5, si \(H\) possédait sur le cercle fondamental des infinis doubles ou triples.

Si nous appliquons ce principe en particulier à l'hypothèse
\[H=\frac{C}{\eta^{2m-q}(\xi-a_k\eta)^{q}}\]
(formule 8 du n° 1), nous voyons que \(H\) a un infini d'ordre \(2m-q\) sur le cercle fondamental; la condition de convergence serait
\[m\geqq 2+2m-q\]
ou
\[q\geqq m+2.\]
Nous n'aurions ainsi qu'une idée inexacte de la véritable limite de convergence; en effet, si \(a\) est un point double d'une substitution parabolique appartenant au groupe fuchsien, la différence
\[\frac{\alpha z+\beta}{\gamma z+\delta}-a\]
n'est pas de l'ordre de \((\gamma z+\delta)^{-2}\) comme dans le cas général, mais seulement de l'ordre de \((\gamma z+\delta)^{-1}\); on s'en rendra compte de la façon suivante: je puis d'abord supposer \(a=0\); soient ensuite
\[z_1,z_2,\ldots,z_i,\ldots\]
une infinité de transformés de \(z\), choisis de telle sorte que tout transformé de \(z\) par le groupe fuchsien puisse être regardé d'une manière et d'une seule comme le transformé de l'un des \(z_i\) par une des puissances de la substitution parabolique; tous ces transformés de \(z\) seront donc de la forme
\[\frac{\alpha z+\beta}{\gamma z+\delta}=\frac{z_i}{mhz_i+1},\]
\(m\) étant un entier (qui est l'exposant de la puissance à laquelle est élevée la substitution parabolique) et \(h\) une constante; on aura d'ailleurs
\[\frac{1}{(\gamma z+\delta)^{2}}=\frac{dz_i}{dz}\frac{1}{(mhz_i+1)^{2}}.\]
On peut choisir les \(z_i\) de façon qu'ils soient tous à distance finie du cercle fondamental. Dans ces conditions, \(z_i\) et \(\frac{dz_i}{dz}\) sont finis; on voit que \(\frac{\alpha z+\beta}{\gamma z+\delta}\) est de l'ordre de \((mhz_i+1)^{-1}\) et que \((\gamma z+\delta)^{-2}\) est de l'ordre de \((mhz_i+1)^{-2}\), c'est-à-dire que \(\frac{\alpha z+\beta}{\gamma z+\delta}\) est de l'ordre de \((\gamma z+\delta)^{-1}\). C. q. f. d.

\NFolio{PO11}{137}Nous nous en rendrons d'ailleurs mieux compte en revenant à l'hypothèse
\[H=\frac{C}{\eta^{2m-q}(\xi-a\eta)^{q}}\]
dans le cas particulier du groupe modulaire.

Le terme général de la série est
\[\frac{C}{(\gamma\xi+\delta\eta)^{2m-q}[(\alpha\xi+\beta\eta)-a(\gamma\xi+\delta\eta)]^{q}}.\]

Dans le cas du groupe modulaire, \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sont des entiers tels que \(\alpha\delta-\beta\gamma=1\). Nous pouvons grouper les termes qui correspondent à un même système de valeurs de \(\gamma\) et \(\delta\); tous ces termes se déduisent de l'un d'entre eux en changeant \(\alpha\) et \(\beta\) en \(\alpha+p\gamma\) et \(\beta+p\delta\), \(p\) étant un entier. Le terme général est alors
\[\EqKey{or-eq-2209-1}\frac{C}{(\gamma\xi+\delta\eta)^{2m}}\frac{1}{\left[\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}+p-a\right]^{q}}.\tag{1}\]

L'expression
\[\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}+p-a\]
ne peut s'annuler ni devenir infinie; et en effet nous pouvons toujours choisir \(\alpha\) et \(\beta\), de telle façon que \(\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}\) ait sa partie réelle comprise entre 0 et 1; de plus, cette expression est imaginaire, mais il n'y a qu'un nombre fini de ses déterminations dont la partie imaginaire dépasse une limite donnée; de plus, \(a\) est imaginaire; nous pouvons donc assigner une limite supérieure et une limite inférieure au module du rapport
\[\frac{1}{p}\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}+1-\frac{a}{p},\]
d'où l'on conclura que le second facteur de \Go{or-eq-2209-1}{(1)} est de l'ordre de \(p^{-q}\); de sorte que la série sera convergente ou divergente avec celle dont le terme général est
\[\frac{C}{(\gamma\xi+\delta\eta)^{2m}}\frac{1}{p^{q}}.\tag{2}\]

Celle-ci se présente comme le produit de deux séries, dont la première converge si \(m\geqq 2\) et la seconde si \(q\geqq 2\).

Notre série convergera donc pourvu que \(q\) soit au moins égal à 2. Pour \(q=1\) elle ne convergerait plus absolument, mais on pourrait en grouper les termes de façon à obtenir une série semi-convergente.

Nous pouvons définir par là des séries thétafuchsiennes que nous appellerons de troisième et de quatrième espèces. Celles de troisième espèce seront celles où \(H\) aura \NFolio{PO11}{138}des infinis sur le cercle fondamental et à l'extérieur, mais pas à l'intérieur; celles de quatrième seront celles où \(H\) aura des infinis sur le cercle et à l'intérieur, et pourra en avoir aussi à l'extérieur. Il est clair qu'une série de quatrième espèce peut toujours être regardée comme la somme d'une série de première espèce et d'une série de troisième espèce.

Pour rechercher ce que représente une série de troisième espèce, il faut distinguer deux cas. Soit \(a\) la valeur de \(z\) située sur le cercle fondamental et pour laquelle \(H\) devient infinie; de deux choses l'une, ou bien \(a\) n'est pas un sommet du polygone fuchsien fondamental, ou bien c'est un sommet de ce polygone.

Dans le premier cas, la série \(\Theta\) ne devient infinie pour aucun point du polygone fuchsien, ni par conséquent pour aucune valeur de la fonction fuchsienne \(x\); elle représente donc une fonction thétafuchsienne de seconde espèce.

Dans le second cas, elle représentera encore une fonction thétafuchsienne, qui ne pourra pas devenir infinie à l'intérieur du cercle fondamental, ni par conséquent pour aucune valeur finie de \(x\); elle satisfera donc aux conditions \Go{or-eq-2193-4}{(4)} et (4 \emph{bis}) du n° 1. Mais elle ne satisfera plus à la condition \Go{or-eq-2199-5}{(5)}; il n'est plus vrai en effet que \(x^{m}R\) tende vers 0 quand \(x\) croît indéfiniment, car la démonstration qui en a été donnée (A., p. 215) suppose expressément que \(H\) ne devient pas infinie sur le cercle fondamental. La série représente donc une fonction de troisième espèce.

\Head{\HeadMark{6-h2217}{N° 4. — Introduction des fonctions }N° 4. --- Introduction des fonctions \(\Lambda\).}
Le procédé du n° 2 nous donne la somme des séries \(\psi(p)\) à \emph{une fonction près de seconde espèce}, laquelle fonction reste d'ailleurs indéterminée. On peut aller plus loin en se servant des fonctions \(\Lambda\) (A., p. 238); ces fonctions nous permettent en effet de calculer la somme exacte de certaines séries thétafuchsiennes. Soit donc
\[\Lambda=\left(\frac{dz}{dx}\right)^{m-1}\frac{x^{\lambda_1}(x-1)^{\lambda_2}}{(x-c_1)(x-c_2)\ldots(x-c_q)},\]
où \(\lambda_1\) et \(\lambda_2\) sont les plus grands entiers contenus respectivement dans \(\frac{m}{2}\) et \(\frac{2m}{3}\) et où le nombre \(q\) des infinis du dénominateur est égal à
\[q=\lambda_1+\lambda_2-m+1\]
(C., p. 99). Nous poserons d'ailleurs:
\[\frac{1}{(x-c_1)(x-c_2)\ldots(x-c_q)}=\sum\frac{B_k}{x-c_k}.\]

\NFolio{PO11}{139}Les résidus \(B_k\) sont alors liés par les relations
\[\EqKey{or-eq-2219-1}\sum B_k c_k^{h}=0.\quad (h=0,1,2,\ldots,q-2)\tag{1}\]

Nous savons ensuite (A., pp. 239 sqq.) que la fonction \(\Lambda\) peut être décomposée en éléments simples sous la forme suivante:
\[\EqKey{or-eq-2220-2}\Lambda=\sum\frac{A_k}{z-a_k}.\tag{2}\]

Nous pouvons grouper ensemble tous les termes du second nombre\Sic{316} de \Go{or-eq-2220-2}{(2)} qui correspondent à une même valeur de \(c_k\); nous trouverons ainsi
\[\EqKey{or-eq-2221-3}\Lambda=\sum A_k\Phi(z,a_k),\tag{3}\]
où
\[\Phi(z,\alpha_k\Sic{317})=\sum\frac{1}{(\gamma a_k+\delta)^{2m}}\frac{1}{z-\frac{\alpha a_k+\beta}{\gamma a_k+\delta}}\]
est une fonction thétafuchsienne par rapport à \(a_k\).

Différentions l'équation \Go{or-eq-2221-3}{(3)} \(2m-1\) fois par rapport à \(z\), nous aurons
\[D\Lambda=\sum A_k D\Phi(z,a_k),\tag{4}\]
où \(D=\frac{d^{2m-1}}{dz^{2m-1}}\) est le symbole de \(2m-1\) différentiations par rapport à \(z\) et où
\[D\Phi(z,a_k)=M\sum\frac{1}{[z(\gamma a_k+\delta)-(\alpha a_k+\beta)]^{2m}}\]
est une fonction thétafuchsienne tant par rapport à \(z\) que par rapport à \(a_k\). D'ailleurs
\[M=(-1)(2m-1)!\]
est une constante purement numérique.

Nous appliquerons à \(D\Phi(z,a_k)\) les formules \Go{or-eq-2180-11}{(11)} et (11 \emph{bis}) du n° 1 et nous trouverons
\[D\Phi=+\sum\lambda_p\mu_p e^{2ip\pi a_k}\psi(p),\tag{5}\]
où \(\lambda_p\) a le même sens que dans le numéro cité et où \(\mu_p=+p^{2m-1}(2i\pi)^{2m-1}\). On trouve ainsi
\[\EqKey{or-eq-2223-6}D\Lambda=\sum\lambda_p\mu_p\psi(p)\left[\sum A_k e^{2ip\pi a_k}\right].\tag{6}\]

D'autre part, en égalant les résidus, on trouve
\[A_k=B_k\left(\frac{da_k}{dc_k}\right)^{m}c_k^{\lambda_1}(c_k-1)^{\lambda}\Sic{318}.\]

\NFolio{PO11}{140}Mais d'après les formules \Go{or-eq-2219-1}{(1)} et \Go{or-eq-2220-2}{(2)} du n° 2, \(\frac{1}{c_k}\) est développable suivant les puissances de \(e^{2i\pi a_k}\), le développement commençant par un terme du premier degré; réciproquement, \(e^{2i\pi a_k}\) est développable suivant les puissances de \(\frac{1}{c_k}\) et le développement commence par un terme du premier degré; on a donc
\[\EqKey{or-eq-2225-7}e^{2i\pi pa_k}=\sum\gamma_{ph}\frac{1}{c_k^{h}},\tag{7}\]
les \(\gamma\) étant des coefficients connus et tels que \(\gamma_{ph}=0\) si \(h<p\). D'autre part, les développements de
\[\left(\frac{da_k}{dc_k}\right)^{m},\quad c_k^{\lambda_1},\quad (c_k-1)^{\lambda_2},\quad \frac{A_k}{B_k}\]
suivant les puissances de \(e^{2i\pi a_k}\) commencent respectivement par des termes de degré
\[m,\quad -\lambda_1,\quad -\lambda_2,\quad m-\lambda_1-\lambda_2=1-q.\]

On aura donc:
\[\EqKey{or-eq-2226-8}\frac{A_k}{B_k}=\sum\delta_j c_k^{-j}\quad \text{ où }\quad j\geqq 1-q.\tag{8}\]

Si nous substituons les développements \Go{or-eq-2225-7}{(7)} et \Go{or-eq-2226-8}{(8)} dans le second membre de \Go{or-eq-2223-6}{(6)}, il vient
\[D\Lambda=\sum\lambda_p\mu_p\psi(p)\gamma_{ph}\delta_j\left[\sum B_k c_k^{-h-j}\right],\tag{9}\]
où
\[p\geqq 1,\quad h\geqq p,\quad j\geqq 1-q.\]

Cela nous permet d'écrire
\[\EqKey{or-eq-2228-10}D\Lambda=\sum\Omega(n)\left[\sum B_k c_k^{-n}\right],\tag{10}\]
avec
\[\Omega(n)=\sum\lambda_p\mu_p\psi(p)\gamma_{ph}\delta_j,\]
où
\[p\geqq 1,\quad h\geqq p,\quad j\geqq 1-q,\quad h+j=n;\]
d'où
\[n\geqq p+1-q,\quad n\geqq 2-q,\]
ce qui prouve que \(\Omega(n)\) est une combinaison linéaire de
\[\psi(1),\psi(2),\ldots,\psi(n+q-1),\]
dont les coefficients peuvent être regardés comme connus.

\NFolio{PO11}{141}D'autre part, nous avons
\[\Lambda=\left(\frac{dz}{dx}\right)^{m-1}x^{-\lambda_1}(x-1)^{-\lambda_2}\Sic{319}\sum\frac{B_k}{x-c_k}=\sum P_n\left[\sum B_k c_k^{-n}\right],\]
où
\[P_n=-\left(\frac{dz}{dx}\right)^{m-1}x^{n-1-\lambda_1}(x-1)^{-\lambda_2}\Sic{320}\quad (n\geqq 1).\]

En rapprochant de \Go{or-eq-2228-10}{(10)} on trouve
\[\EqKey{or-eq-2230-11}\sum DP_n\left[\sum B_k c_k^{-n}\right]=\sum\Omega(n)\left[\sum B_k c_k^{-n}\right].\tag{11}\]

Dans le premier membre, \(n\) prend toutes les valeurs à partir de 1, et dans le second membre, à partir de \(2-q\). Cela ne fait rien, car les termes du second membre correspondant à
\[n=0,-1,-2,\ldots,2-q\]
disparaissent en vertu des relations \Go{or-eq-2219-1}{(1)}. Je dis que pour \(n\geqq 1\), on aura
\[\Omega(n)=DP_n.\]

Soit en effet:
\[F(c)=\sum_{n=1}^{\infty}[\Omega(n)-DP_n]c^{-n}.\]

La relation \Go{or-eq-2230-11}{(11)} pourra s'écrire
\[\sum B_k F(c_k)=0\]
et elle devra avoir lieu non pas quels que soient les \(B_k\) et les \(c_k\), mais toutes les fois que les \(B_k\) et les \(c_k\) satisferont aux relations \Go{or-eq-2219-1}{(1)}; il faut donc que le déterminant des
\[1,c_k,c_k^{2},\ldots,c_k^{q-2},F(c_k)\]
s'annule identiquement, quels que soient les \(c_k\). En écrivant que ce déterminant est nul et donnant à \(c_2\), \(c_3\), \(\ldots\), \(c_q\) des valeurs constantes quelconques, on obtiendra une relation linéaire entre
\[1,c_1,c_1^{2},\ldots,c_1^{q-2},F(c_1),\]
c'est-à-dire que \(F(c)\) devra être égal à un polynôme entier de degré \(q-2\) en \(c\). Mais \(F(c)\) est développable suivant les puissances \emph{positives} de \(\frac{1}{c}\); l'égalité n'est donc possible que si le polynôme entier est identiquement nul, ce qui entraîne
\[F(c)=0.\]
Tous les coefficients de \(F(c)\) devant être nuls, on aura
\[\EqKey{or-eq-2233-12}\Omega(n)=DP_n.\tag{12}\] \NFolio{PO11}{142}Cela permet de sommer exactement non pas sans doute les séries \(\psi(p)\), mais certaines combinaisons linéaires de ces séries. Rendons-nous compte du progrès accompli; au n° 2, nous avions trouvé la somme des séries \(\psi(p)\) \emph{à une fonction près de seconde espèce.} Pour achever la détermination, il aurait donc fallu connaître pour \emph{chacune} des séries \(\psi(p)\) un certain nombre de constantes arbitraires, de sorte que le nombre de ces constantes restées inconnues pour \emph{toutes} les séries \(\psi(p)\) aurait été infini.

Mais maintenant que la formule \Go{or-eq-2233-12}{(12)} est démontrée, supposons que l'on ait déterminé ces constantes pour
\[\EqKey{or-eq-2234-13}\psi(0),\psi(1),\psi(2),\ldots,\psi(q-1),\tag{13}\]
la formule \Go{or-eq-2233-12}{(12)} nous donnera exactement \(\Omega(1)\), qui est une combinaison des fonctions \Go{or-eq-2234-13}{(13)} et de \(\psi(q)\); les constantes pourront donc être regardées comme déterminées pour \(\psi(q)\). La formule \Go{or-eq-2233-12}{(12)} nous donnera ensuite \(\Omega(2)\), qui est une combinaison linéaire des fonctions \Go{or-eq-2234-13}{(13)}, de \(\psi(q)\) et de \(\psi(q+1)\); les constantes pourront donc être regardées comme déterminées pour \(\psi(q+1)\), et ainsi de suite.

Si donc nous connaissons les constantes pour les fonctions \Go{or-eq-2234-13}{(13)}, nous les connaîtrons pour \emph{toutes} les séries \(\psi(p)\). Pour déterminer toutes ces séries, il suffirait donc de déterminer un nombre \emph{fini} de constantes jusqu'ici inconnues. Ces constantes paraissent d'ailleurs être transcendantes.

Si nous considérons une série thétafuchsienne quelconque de première espèce et, d'autre part, une fonction thétafuchsienne de première espèce qui ait les mêmes infinis à l'intérieur du cercle fondamental avec les mêmes résidus, cette série sera égale à cette fonction \emph{à une fonction près de seconde espèce}, c'est-à-dire que sa somme serait entièrement déterminée si l'on connaissait la valeur d'un certain nombre de constantes transcendantes qui restent inconnues jusqu'ici.

Mais la série thétafuchsienne peut être développée suivant les \(\psi(p)\) par la formule \Go{or-eq-2230-11}{(11)} du n° 1. On connaîtra donc les constantes transcendantes dont dépend la somme de la série thétafuchsienne quand on connaîtra celles dont dépendent les séries \(\psi(p)\) et, par conséquent, quand on connaîtra celles dont dépendent les fonctions \Go{or-eq-2234-13}{(13)}.

Pour achever la détermination de \emph{toutes} les séries thétafuchsiennes (pour une valeur donnée de \(m\), bien entendu), il nous suffirait donc de connaître un nombre \emph{fini} de constantes transcendantes. Ces constantes sont évidemment apparentées avec ce que j'ai appelé les \emph{périodes} de certaines expressions que j'ai considérées comme la généralisation des intégrales abéliennes de première et de seconde espèce (C., p. 104 à 108).

\NFolio{PO11}{143}\Head{\HeadMark{6-h2239}{N° 5. — Extension aux séries d’indice négatif}N° 5. --- Extension aux séries \(\psi\) d'indice négatif.}
Cherchons maintenant à obtenir des résultats analogues en ce qui concerne les fonctions \(\psi(p)\) où \(p\) est négatif. Reprenons la formule \Go{or-eq-2221-3}{(3)} du numéro précédent:
\[\Lambda=\sum A_k\Phi(z,a_k),\]
où
\[\Phi(z,a_k)=\sum\frac{1}{(\gamma a_k+\delta)^{2m}}\frac{1}{z-\frac{\alpha a_k+\beta}{\gamma a_k+\delta}}\]
est une série thétafuchsienne en \(a_k\) engendrée par la fonction rationnelle
\[H(a_k)=\frac{1}{z-a_k},\]
de telle sorte que
\[\Phi(z,a_k)=\sum(\gamma a_k+\delta)^{-2m}H\left(\frac{\alpha a_k+\beta}{\gamma a_k+\delta}\right);\]
c'est ce que j'exprimerai d'une façon abrégée en écrivant avec des crochets carrés:
\[\Phi(z,a_k)=\Theta[H(a_k)]=\Theta\left[\frac{1}{z-a_k}\right].\]
Nous aurons donc, avec cette notation:
\[\Lambda=\sum A_k\Theta\left[\frac{1}{z-a_k}\right].\]

Mais ce n'est pas tout. Soit \(\varphi(z)\) une fonction rationnelle quelconque n'ayant pas d'infini à l'intérieur du cercle fondamental; on aura (A., p. 239 sqq.)
\[\varphi(z)\Lambda(z)=\sum A_k\Theta\left[\frac{\varphi(a_k)}{z-a_k}\right].\]
On en déduit
\[\EqKey{or-eq-2241-1}\sum A_k\Theta\left[\frac{\varphi(z)-\varphi(a_k)}{z-a_k}\right]=0.\tag{1}\]

Soit maintenant \(H(a_k)\) une fonction rationnelle quelconque de \(a_k\) ayant tous ses infinis à l'extérieur du cercle fondamental et s'annulant pour \(a_k=\infty\), engendrant, par conséquent, une série thétafuchsienne de seconde espèce; soit \(z_0\) une valeur quelconque de \(z\) intérieure au cercle fondamental; soit
\[\varphi(a_k)=(a_k-z_0)H(a_k);\] \NFolio{PO11}{144}\(\varphi(a_k)\) sera une fonction rationnelle de \(a_k\) n'ayant pas d'infini à l'intérieur du cercle fondamental et on aura
\[\varphi(z_0)=0,\]
et par conséquent
\[H(a_k)=\frac{\varphi(z_0)-\varphi(a_k)}{z_0-a_k}\]
et
\[\EqKey{or-eq-2242-2}\sum A_k\Theta[H(a_k)]=0.\tag{2}\]

Soit maintenant \(H(\xi,\eta)\) une fonction rationnelle quelconque homogène de degré \(-2m\) en \(\xi\), et \(\eta\), ayant tous ses infinis extérieurs au cercle fondamental (ce qui veut dire, dans le cas qui nous occupe, que tous ses infinis ont leur partie imaginaire négative) de façon à engendrer une série de seconde espèce; on aura
\[\eta^{2m}H(\xi,\eta)=H\left(\frac{\xi}{\eta},1\right);\]
on voit que, quand \(\eta\) tendra vers zéro, \(\frac{\xi}{\eta}\) deviendra infini, le facteur \(\eta^{2m}\) du premier membre s'annulera, le second facteur \(H\) restera fini, puisque \(H\) ne doit pas avoir d'infini sur le cercle fondamental, qui se réduit dans le cas particulier à l'axe des quantités réelles, ni en particulier pour \(\eta=0\); donc le second membre s'annule. Donc
\[H(\infty,1)=0.\]

Toute fonction rationnelle \(H(a_k)\) susceptible d'engendrer une série de seconde espèce satisfera donc bien à la condition de s'annuler pour \(a_k=\infty\) et, par conséquent, à la condition \Go{or-eq-2242-2}{(2)}; nous pouvons donc écrire
\[\sum A_k\theta\Sic{321}(a_k)=0,\tag{3}\]
\(\Theta\) étant le symbole d'une fonction thétafuchsienne \emph{quelconque} de seconde espèce.

Reprenons maintenant la formule \Go{or-eq-2245-4}{(4)} du numéro précédent:
\[D\Lambda=\sum A_k D\Phi(z,a_k)\]
et voyons ce que devient le second membre quand la partie imaginaire de \(z\) est négative. L'expression \(D\Phi(z,a_k)\) est une série thétafuchsienne en \(a_k\); elle ne peut devenir infinie que pour \(a_k=z\) et pour ses transformés, c'est-à-dire pour
\[a_k=\frac{-\delta z+\beta}{\gamma z-\alpha}.\] \NFolio{PO11}{145}Si donc la partie imaginaire de \(z\) est négative, tous ces infinis seront extérieurs a\Sic{322} cercle fondamental et la série sera de seconde espèce; on aura donc
\[\EqKey{or-eq-2245-4}\sum A_k D\Phi(z,a_k)=0.\tag{4}\]
Mais \(D\Phi(z,a_k)\) est une série tétafuchsienne\Sic{323} non seulement par rapport à \(a_k\), mais par rapport à \(z\). Nous pourrons lui appliquer les formules \Go{or-eq-2230-11}{(11)} et (11 \emph{bis}) du n° 1 et nous retrouverons la formule \Go{or-eq-2245-5}{(5)} du numéro précédent:
\[\EqKey{or-eq-2245-5}D\Phi=\sum\lambda_p\mu_p e^{2ip\pi a_k}\psi(p).\tag{5}\]

L'analyse du numéro précédent nous donnait la formule suivante, équivalente à la formule \Go{or-eq-2228-10}{(10)} du numéro précédent:
\[\EqKey{or-eq-2246-6}\sum\Omega(n)\left[\sum B_k c_k^{-n}\right]=0,\tag{6}\]
où \(\Omega(n)\) est une combinaison linéaire à coefficients connus de
\[\psi(1),\psi(2),\ldots,\psi(n+q-1).\]

Dans la formule \Go{or-eq-2246-6}{(6)}, \(n\) prend toutes les valeurs à partir de \(2-q\), mais pour
\[n=0,-1,\ldots,2-q\]
le coefficient \(\sum B_k c_k^{-n}\) s'annule; comme la relation \Go{or-eq-2246-6}{(6)} doit avoir lieu pour toutes les valeurs des \(c_k\) et des \(B_k\) qui satisfont aux conditions \Go{or-eq-2241-1}{(1)} du numéro précédent, on verrait, comme dans le numéro précédent, que l'on aura
\[\Omega(n)=0.\quad (\text{pour }n\geqq 1)\tag{7}\]
Cela a lieu pour toutes les valeurs de \(z\) dont la partie imaginaire est négative. Or, si \(z\) et \(z_0\) sont imaginaires conjuguées, \(\psi(z,1;p,m)\) et \(\psi(z_0,1;-p,m)\) seront imaginaires conjuguées.

Soit alors
\[\Omega(n)=\sum\varepsilon_{n.p}\psi(p),\]
les \(\varepsilon\) étant des coefficients numériques.

Soit, d'autre part,
\[\Omega'(n)=\sum\varepsilon'_{n.p}\psi(-p),\]
\(\varepsilon'_{n.p}\) étant imaginaire conjugué de \(\varepsilon_{n.p}\); alors \(\Omega'(z_0,n)\) sera imaginaire conjugué de \(\Omega(z,n)\). Si donc \(\Omega(n)\) s'annule quand la partie imaginaire de \(z\) est négative, \(\Omega'(n)\) s'annulera quand elle sera positive. On aura donc
\[\EqKey{or-eq-2249-8}\Omega'(n)=0,\tag{8}\] \NFolio{PO11}{146}cette fois pour toutes les valeurs de \(z\) intérieures au cercle fondamental. C'est une relation linéaire entre
\[\psi(-1),\psi(-2),\ldots,\psi(1-n-q).\]

Nous avons vu au n° 1 que toutes les \(\psi(p)\) d'indice négatif sont des fonctions de seconde espèce; elles sont donc déterminées à un certain nombre de constantes transcendantes près; mais si ces constantes sont déterminées pour
\[\psi(-1),\psi(-2),\ldots,\psi(1-q),\]
les relations \Go{or-eq-2249-8}{(8)} permettront de les déterminer pour toutes les autres fonctions \(\psi\) d'indice négatif. Donc la somme de \emph{toutes} les séries \(\psi\) d'indice négatif, et par conséquent celle de \emph{toutes} les séries thétafuchsiennes de seconde espèce (pour une valeur donnée de \(m\), bien entendu), ne dépend que d'un nombre fini de constantes transcendantes jusqu'ici inconnues.

\Head{\HeadMark{6-h2251}{N° 6. — Développement suivant les puissances de q}N° 6. --- Développement suivant les puissances de \(q\).}
Pour aller plus loin, je vais chercher à développer les fonctions
\[\psi(z,1;p,m)\]
suivant les puissances de \(e^{2i\pi z}\), qui n'est autre chose que le \(q\) de Jacobi. Soit donc
\[\psi=\sum\frac{1}{(\gamma z+\delta)^{2m}}e^{-2pi\pi\frac{\alpha z+\beta}{\gamma z+\delta}}.\]
A chaque terme correspond un couple de nombres premiers entre eux, \(\gamma\) et \(\delta\), et inversement. Nous allons grouper ensemble les termes qui correspondent à une même valeur de \(\gamma\) et à des valeurs de \(\delta\) congrues entre elles suivant le module \(\gamma\). J'appellerai
\[\omega(\gamma,\delta)\]
l'ensemble de ces termes, et comme
\[\frac{\alpha z+\beta}{\gamma z+\delta}=\frac{\alpha}{\gamma}-\frac{1}{\gamma(\gamma z+\delta)},\]
il viendra
\[\omega(\gamma,\delta)=e^{-2i\pi p\frac{\alpha}{\gamma}}\sum\frac{1}{(\gamma z+\delta)^{2m}}e^{\frac{2pi\pi}{\gamma(\gamma z+\delta)}},\]
ou, en développant l'exponentielle,
\[\omega(\gamma,\delta)=e^{-2i\pi p\frac{\alpha}{\gamma}}\sum\sum\left(\frac{2pi\pi}{\gamma}\right)^{h}\frac{1}{(\gamma z+\delta)^{2m+h}}\frac{1}{h!}.\] \NFolio{PO11}{147}L'un des deux signes \(\sum\) se rapporte à \(h\), qui prend toutes les valeurs entières de 0 à \(\infty\), l'autre à \(\delta\), qui prend toutes les valeurs congrues entre elles suivant le module \(\gamma\). Si nous posons, pour abréger,
\[e^{-2i\pi p\frac{\alpha}{\gamma}}=A,\quad \frac{2pi\pi}{\gamma^{2}}=B,\]
nous pourrons écrire
\[\omega(\gamma,\delta)=A\sum B^{h}\frac{1}{(z+\frac{\delta}{\gamma}+n)^{2m+h}}\frac{1}{h!}.\]

Nous devrons faire varier sous le signe \(\sum\) l'entier \(h\) de 0 à \(\infty\) et l'entier \(n\) depuis \(-\infty\) jusqu'à \(+\infty\) et attribuer à \(\delta\) une valeur constante.

Rappelons que nous avons
\[\sum\frac{1}{z+n}=\pi\operatorname{cotg}z\pi=\sum\lambda_j e^{2ij\pi z},\]
et par conséquent, en différentiant \(2m+h-1\) fois par rapport à \(z\),
\[\sum\frac{1}{(z+n)^{2m+h}}=\frac{(-1)^{h-1}}{(2m+h-1)!}\Sic{324}\lambda_j(2ij\pi)^{2m+h-1}e^{2ij\pi z}.\]
Nous n'avons qu'à substituer, en remplaçant \(z\) par \(z+\frac{\delta}{\gamma}\), ce qui revient à remplacer \(e^{2ij\pi z}\) par \((qC)^{j}\) en posant
\[C=e^{2i\pi\frac{\delta}{\gamma}};\]
on trouve ainsi
\[\omega=-A\sum\lambda_j(2ij\pi)^{2m-1}(-2ij\pi B)^{h}\frac{q^{j}C^{j}}{h!(2m+h-1)!}.\]
Le coefficient de \(q^{j}\) dans \(\omega(\gamma,\delta)\) s'écrira donc
\[-E\lambda_j(2ij\pi)^{2m-1}\sum\frac{G^{h}}{h!(2m+h-1)!},\]
où
\[E=AC^{j}=e^{\frac{2i\pi}{\gamma}(j\delta-p\alpha)};\quad G=-2ij\pi B=\frac{4pj\pi^{2}}{\gamma^{2}}.\]

Le coefficient \(-\lambda_j(2ij\pi)^{2m-1}\) est une constante que je puis appeler \(\mu_j\); quant à l'expression
\[\sum\frac{G^{h}}{h!(2m+h-1)!},\] \NFolio{PO11}{148}c'est une fonction qui se déduit immédiatement des fonctions de Bessel et que j'écrirai \(J(m,G)\); on aura donc
\[\omega(\gamma,\delta)=\sum\mu_j Eq^{j}J(m,G).\]
Nous allons maintenant grouper ensemble les termes qui correspondent aux diverses valeurs de \(\delta\) non congrues entre elles suivant le module \(\gamma\). Si nous appelons \(\omega(\gamma)\) la somme de ces termes, le coefficient de \(q^{j}\) dans \(\omega(\gamma)\) sera
\[\mu_j J(m,G)\sum E.\]
Il faut donc calculer \(\sum E\), c'est-à-dire
\[\sum e^{\frac{2i\pi}{\gamma}(j\delta-p\alpha)}.\]
Les entiers \(j\), \(p\) et \(\gamma\) sont donnés; mais on donne à \(\alpha\) toutes les valeurs entières premières avec \(\gamma\) et incongrues entre elles par rapport au module \(\gamma\), et à \(\delta\) les valeurs correspondantes, de telle façon que
\[\alpha\delta\equiv 1\quad \ModB{\mon{\gamma}}.\]

Je me bornerai à constater que \(\sum E\) n'est pas nul en général. Il reste à sommer par rapport à \(\gamma\) et notre coefficient s'écrit:
\[\sum\nolimits_{\gamma}\mu_j\left[\sum E\right]J\left(m,\frac{4pj\pi^{2}}{\gamma^{2}}\right).\]

Il n'y a aucune raison pour qu'il y ait des relations linéaires entre les valeurs des fonctions de Bessel \(J\left(m,\frac{4pj\pi^{2}}{\gamma^{2}}\right)\) correspondant aux différentes valeurs de \(\gamma\). Il n'y a donc aucune raison pour que ce coefficient s'annule.

Il en va tout différemment dans le cas de \(p=0\); nos fonctions \(J\) se réduisent à une constante simple que je puis faire sortir du signe \(\sum\), de sorte que notre coefficient s'écrit:
\[\mu_j J(m,0)\sum\nolimits_{\gamma}\left[\sum E\right].\]
Ici
\[\sum E=\sum e^{\frac{2i\pi j}{\gamma}\delta},\]
\(\delta\) prenant toutes les valeurs entières premières à \(\gamma\). Soit \(\gamma'\) un diviseur quelconque de \(\gamma\), de telle sorte que \(\gamma=\gamma'\varepsilon\); la valeur correspondante de \(\sum E\) sera
\[\sum E=\sum e^{\frac{2i\pi j\delta'}{\gamma'}}=\sum e^{\frac{2i\pi j\delta'\varepsilon}{\gamma}},\] \NFolio{PO11}{149}où \(\delta'\) est premier à \(\gamma'\) et où, par conséquent, \(\delta'\varepsilon\) et \(\gamma\) ont pour plus grand commun diviseur \(\varepsilon\). Si nous prenons en particulier \(\gamma'=1\), nous aurons \(\delta'=0\) et
\[\sum E=1.\]
Si donc nous réunissons tous les \(\sum E\) relatifs au nombre \(\gamma\) et à \emph{tous} ses diviseurs, un compris, il viendra
\[\sum\sum E=\sum e^{\frac{2i\pi j}{\gamma}\delta},\]
\(\delta\) prenant cette fois toutes les valeurs entières incongrues par rapport au module \(\gamma\), qu'elles soient ou non premières avec \(\gamma\).

Cette expression est nulle, à moins que \(j\) ne soit divisible par \(\gamma\). Donc, dans le calcul du coefficient
\[\mu_j J(m,0)\sum\nolimits_{\gamma}\left[\sum E\right],\]
il suffira de donner à \(\gamma\) les valeurs qui divisent \(j\) et \emph{qui sont en nombre fini.} Ce coefficient sera donc une constante \emph{qui ne sera pas transcendante.}

Ainsi s'explique la différence qu'il y a entre \(\psi(0)\) et les autres \(\psi(p)\). Pour la première, les constantes non encore déterminées dont il a été question dans les numéros précédents ne sont pas transcendantes et on peut en achever la détermination, comme on le fait facilement par la théorie des fonctions elliptiques. Pour les autres \(\psi(p)\), ces constantes sont effectivement transcendantes et on ne peut pas aller plus loin.

Voilà ce que l'on peut dire au sujet de la sommation des séries
\[\psi(p)=\sum\frac{1}{(\gamma z+\delta)^{2m}}e^{-2pi\pi\frac{\alpha z+\beta}{\gamma z+\delta}}\]
et sur leurs relations avec les séries thétafuchsiennes des diverses espèces. Je me suis borné aux fonctions modulaires, mais on verra sans peine à quelles catégories de fonctions fuchsiennes chacun des résultats peut être étendu.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{7}{No. 7}{7. Un théorème de Géométrie (1912)}
\Source{\emph{Rend.\ Circ.\ Mat.\ Palermo} 33 (1912), pp.~375--407}
\PaperTitle{\NFolio{PO12}{499}SUR UN THÉORÈME DE GÉOMÉTRIE}
\Center{\emph{Rendiconti del Circolo matematico di Palermo}, t. 33, p. 375--407 (1912).}
\Head{\SecKey{7-s1}\HeadMark{7-h2263}{§ 1. Introduction}§ 1. Introduction.}
Je n'ai jamais présenté au public un travail aussi inachevé; je crois donc nécessaire d'expliquer en quelques mots les raisons qui m'ont déterminé à le publier, et d'abord celles qui m'avaient engagé à l'entreprendre. J'ai démontré, il y a longtemps déjà, l'existence des solutions périodiques du problème des trois corps; le résultat laissait cependant encore à désirer; car, si l'existence de chaque sorte de solution était établie pour les petites valeurs des masses, on ne voyait pas ce qui devait arriver pour des valeurs plus grandes, quelles étaient celles de ces solutions qui subsistaient et dans quel ordre elles disparaissaient. En réfléchissant à cette question, je me suis assuré que la réponse devait dépendre de l'exactitude ou de la fausseté d'un certain théorème de géométrie dont l'énoncé est très simple, du moins dans le cas du problème restreint et des problèmes de Dynamique où il n'y a que deux degrés de liberté.

J'ai donc été amené à rechercher si ce théorème est vrai ou faux, mais j'ai rencontré des difficultés auxquelles je ne m'attendais pas. J'ai été obligé d'envisager séparément un très grand nombre de cas particuliers; mais les cas possibles sont trop nombreux pour que j'aie pu les étudier tous. J'ai reconnu l'exactitude du théorème dans tous ceux que j'ai traités. Pendant deux ans, je me suis efforcé sans succès, soit de trouver une démonstration générale, soit de découvrir un exemple où le théorème soit en défaut.

Ma conviction qu'il est toujours vrai s'affermissait de jour en jour, mais je restais incapable de l'asseoir sur des fondements solides.

\NFolio{PO12}{500}Il semble que dans ces conditions, je devrais m'abstenir de toute publication tant que je n'aurai pas résolu la question; mais après les inutiles efforts que j'ai faits pendant de longs mois, il m'a paru que le plus sage était de laisser le problème mûrir, en m'en reposant durant quelques années; cela serait très bien si j'étais sûr de pouvoir le reprendre un jour; mais à mon âge je ne puis en répondre. D'un autre côté, l'importance du sujet est trop grande (et je chercherai plus loin à la faire comprendre) et l'ensemble des résultats obtenus trop considérable déjà, pour que je me résigne à les laisser définitivement infructueux. Je puis espérer que les géomètres qui s'intéresseront à ce problème et qui seront sans doute plus heureux que moi, pourront en tirer quelque parti et s'en servir pour trouver la voie dans laquelle ils doivent se diriger.

Je pense que ces considérations suffisent à me justifier.

\Head{\SecKey{7-s2}\HeadMark{7-h2269}{§ 2. Énoncé du théorème}§ 2. Énoncé du théorème.}
Je désigne par \(x\) et \(y\) les coordonnées polaires d'un point et je considère une couronne circulaire comprise entre deux circonférences extrêmes, l'une extérieure \(x=a\), l'autre intérieure \(x=b\). Je considère une transformation ponctuelle biunivoque \(T\) de cette couronne en elle-même. Je désigne par \(x\) et \(y\) les coordonnées du point \(M\), par \(X\) et \(Y\) celles de son transformé; et je fais les deux hypothèses suivantes:

\emph{Première condition.} --- Comme \(T\) transforme la couronne en elle-même, elle transformera en elles-mêmes les deux circonférences extrêmes \(x=a\) et \(x=b\), de sorte que l'on aura \(X=x\) si l'on a \(x=a\) ou \(x=b\); mais on aura \(Y<y\) sur \(x=a\) et \(Y>y\) sur \(x=b\) ou inversement; c'est-à-dire que la transformation fait tourner sur elle-même chacune des circonférences extrêmes, tous les points de \emph{chacune} des circonférences avançant \emph{dans le même sens}, quoique en général de quantités inégales, mais de façon que les rotations des \emph{deux} circonférences se fassent \emph{en sens contraire}. On pourrait croire que cet énoncé n'a aucun sens, puisque \(y\) et \(Y\) ne sont définis qu'à un multiple de \(2\pi\) près; mais si nous nous donnons, par une convention arbitraire, la valeur exacte de \(Y-y\) en un point quelconque de la couronne, la valeur de \(Y-y\) sera entièrement déterminée \emph{par continuité}, en tous les points de la couronne.

\emph{Deuxième condition.} --- La transformation conserve les aires ou, plus généralement, \NFolio{PO12}{501}elle admet un invariant intégral positif, c'est-à-dire qu'il existe une fonction positive \(f(x, y)\), telle que l'on ait
\[\iint f(x, y) dx dy=\iint f(X, Y) dX dY,\]
les deux intégrales étant étendues à une aire quelconque et à sa transformée.

\emph{Si ces deux conditions sont remplies, je dis qu'il existera toujours à l'intérieur de la couronne deux points qui ne seront pas altérés par la transformation.}

Je supposerai, et\Sic{325} général, pour simplifier, que la transformation est analytique; mais cela n'a rien d'essentiel.

On pourrait être tenté d'essayer une démonstration dans la voie suivante. Il suffira de l'expliquer dans le cas simple où \(f(x, y)=1\). Alors \(X\) et \(Y\), considérés comme fonctions de \(x\) et \(y\), doivent satisfaire à l'équation aux dérivées partielles
\[\frac{\partial X}{\partial x}\frac{\partial Y}{\partial y}-\frac{\partial X}{\partial y}\frac{\partial Y}{\partial x}=1,\]
c'est-à-dire que
\[dZ=(X-x) dy-dX(Y-y)\]
est une différentielle exacte.

On voit sans peine que \(Z\) est une fonction uniforme de \(x\) et \(y\), périodique par rapport à \(y\); elle doit avoir un maximum et un minimum qui ne peuvent être atteints sur les circonférences extrêmes. Si donc \(x\) et \(y\) étaient fonctions uniformes de \(X\) et de \(y\), le maximum ne pourrait être atteint que pour
\[X=x,\quad Y=y\]
et l'on pourrait conclure qu'il existe à l'intérieur de la couronne deux points tels que \(X=x\), \(Y=y\); c'est-à-dire deux points invariants. Mais il n'en est pas toujours ainsi et le maximum pourrait encore avoir lieu pour des points tels que
\[\frac{\partial X}{\partial x}=\left[(X-x)-(Y-y)\frac{\partial X}{\partial y}\right]=0,\]
et c'est ce qui fait que la démonstration n'est applicable qu'aux transformations infinitésimales.

Le théorème peut être présenté sous une autre forme, tout à fait équivalente, mais en quelque sorte inverse de la précédente. Imaginons que la transformation \NFolio{PO12}{502}\(T\) remplisse toujours la première condition énoncée plus haut, \emph{mais non pas la seconde}, en revanche elle satisfera à une

\emph{Troisième condition. --- Il n'existe pas dans toute la couronne de point invariant.}

\emph{Je dis que s'il en est ainsi, la transformation} \(T\) \emph{ne saurait} satisfaire à la \Name{seconde condition}, c'est-à-dire \emph{posséder un invariant intégral positif.}

Il est clair que les deux énoncés sont équivalents; si toute transformation qui satisfait aux conditions \textbf{1} et \textbf{3}, ne saurait satisfaire à la condition \textbf{2}, toute transformation qui satisfera aux conditions \textbf{1} et \textbf{2} ne pourra satisfaire à la condition \textbf{3}; elle aura donc au moins un point invariant et, par conséquent, elle en aura au moins deux, puisque l'\emph{Analysis situs} (et, en particulier, le théorème de Kronecker) nous montre immédiatement qu'elle doit en avoir un nombre pair.

Pour faire voir maintenant que la seconde condition ne peut être remplie quand la première et la troisième le sont, je chercherai à montrer que l'on peut construire un contour fermé \(C\) jouissant des propriétés suivantes: 1° Il entoure la circonférence extrême intérieure \(x=b\), de sorte que, quand on en fait le tour, \(y\) varie de \(0\) à \(2\pi\); 2° Il ne coupe pas son transformé \(C'\), de telle façon qu'il lui est, ou tout entier intérieur, ou tout entier extérieur. S'il en est ainsi, l'aire annulaire comprise entre \(C\) et \(x=b\) a pour transformée l'aire comprise entre \(C'\) et \(x=b\).

Or, l'une de ces aires est une partie de l'autre. Si, par exemple, \(C'\) est tout entier extérieur à \(C\), l'aire comprise entre \(C'\) et \(x=b\) se compose de l'aire comprise entre \(C'\) et \(C\), plus l'aire comprise entre \(C\) et \(x=b\). Il n'est donc pas possible que la transformation conserve les aires; elle ne peut pas non plus admettre d'invariant intégral positif.

Dans les tentatives de démonstration qui vont suivre, je prendrai ordinairement le théorème sous sa seconde forme; j'envisagerai donc les transformations qui satisfont aux conditions \textbf{1} et \textbf{3}; j'en ferai une classification et, pour chaque classe, je chercherai à former le contour \(C\) défini plus haut. Au contraire, dans les applications il sera plus commode d'utiliser le théorème sous sa première forme.

\Head{\SecKey{7-s3}\HeadMark{7-h2284}{§ 3. Applications du théorème}§ 3. Applications du théorème.}
Si le théorème pouvait être établi, il comporterait plusieurs généralisations immédiates.

\NFolio{PO12}{503}Imaginons, en effet, d'abord que la circonférence extrême intérieure \(x=b\) vienne à se réduire à un point, notre couronne circulaire se réduira à un cercle. Si alors sur la circonférence extérieure \(x=a\), on a toujours \(Y>y\), et dans le voisinage du centre \(Y<y\) ou inversement; si, de plus, la transformation admet un invariant intégral, il y aura à l'intérieur du cercle au moins deux points inaltérés par la transformation. D'autre part, nous pouvons appliquer les mêmes principes à une puissance quelconque \(T^{n}\) de la transformation \(T\).

Voyons maintenant comment cela peut être appliqué aux problèmes de Dynamique où il y a deux degrés de liberté. Pour simplifier l'exposition, j'envisagerai particulièrement le plus simple de ces problèmes, celui des lignes géodésiques d'une surface convexe. J'ai écrit sur ce sujet un Mémoire\Fn{\emph{Sur les lignes géométriques\Sic{326} des surfaces convexes} (\emph{Trans. Amer. Math. Soc.}, t. 6, 1905, p. 237-274).}. Il nous faut d'abord trouver une représentation géométrique convenable pour notre objet; définissons ce que nous appellerons un \emph{élément}; et cherchons à faire correspondre à un chacun de ces éléments un point de l'espace. Un élément, ce sera l'ensemble d'une géodésique et d'un point de cette géodésique; une même courbe géodésique devra être regardée comme deux géodésiques distinctes suivant qu'elle sera parcourue dans un sens ou dans l'autre. A chaque élément correspond un trièdre défini comme il suit: nous aurons d'abord la normale à la surface au point considéré, normale menée du côté extérieur; en second lieu la tangente à la géodésique, dans le sens où cette géodésique doit être parcourue; enfin une perpendiculaire à ces deux droites menée aussi dans un sens déterminé; nous transporterons ensuite par translation ce trièdre trirectangle de façon que son sommet vienne à l'origine. A tout trièdre trirectangle ayant son sommet à l'origine correspond ainsi un \emph{élément} et un seul; et d'abord la surface étant convexe, il n'y a que deux points où le plan tangent soit perpendiculaire à la première arête du trièdre; il n'y a qu'un de ces points où la normale \emph{extérieure} soit parallèle à cette arête et \emph{de même sens}.

En second lieu, par ce point passe une géodésique et une seule dont la tangente soit parallèle à la seconde arête du trièdre; le sens dans lequel cette géodésique est parcourue est également défini.

Cela posé, chaque trièdre sera défini par le quaternion:
\[\lambda, \mu, \nu, \rho (\lambda^{2}+\mu^{2}+\nu^{2}+\rho^{2}=1),\]
qui définit la rotation nécessaire pour amener le trièdre d'une position initiale, \NFolio{PO12}{504}déterminée une fois pour toutes, à la position actuelle. Alors le demi-angle de cette rotation a pour cosinus \(\lambda\) et pour sinus \(\sqrt{\mu^{2}+\nu^{2}+\rho^{2}}\); et l'axe de rotation a ses cosinus directeurs proportionnels à \(\mu\), \(\nu\), \(\rho\).

Nous remarquerons toutefois que les deux quaternions: \(\lambda\), \(\mu\), \(\nu\), \(\rho\) et \(-\lambda\), \(-\mu\), \(-\nu\), \(-\rho\) représentent la même rotation et, par conséquent, le même trièdre et le même \emph{élément}.

Nous poserons ensuite
\[\begin{aligned}\lambda&=\frac{1-\xi^{2}-\eta^{2}-\zeta^{2}}{1+\xi^{2}+\eta^{2}+\zeta^{2}},&\quad \mu&=\frac{2\xi}{1+\xi^{2}+\eta^{2}+\zeta^{2}},\\ \nu&=\frac{2\eta}{1+\xi^{2}+\eta^{2}+\zeta^{2}},&\quad \rho&=\frac{2\zeta}{1+\xi^{2}+\eta^{2}+\zeta^{2}}\end{aligned}\]
et nous représenterons notre élément par le point de l'espace dont les coordonnées rectangulaires sont \(\xi\), \(\eta\), \(\zeta\). A tout point de l'espace correspond un élément et un seul; à tout élément correspondent \emph{deux} points de l'espace, que l'on peut déduire l'un de l'autre par une inversion ayant pour pôle l'origine et pour puissance \(-1\).

Une géodésique formée par une infinité de pareils éléments, sera représentée dans cet espace par une courbe. Par chaque point de cet espace passe une de ces courbes et une seule, et le sens dans lequel cette courbe doit être parcourue est également déterminé. Je les appellerai les courbes \(C\).

Dans le cas de la sphère, les géodésiques sont les grands cercles, et les courbes \(C\) forment une famille de cercles, dont les plans passent par l'origine et qui ont pour puissance \(-1\) par rapport à cette origine. Deux de ces cercles \(C\) ne peuvent se rencontrer, et ils \emph{s'entrelacent} toujours. Dans le cas général, à toute solution périodique du problème, c'est-à-dire à toute géodésique fermée, correspondra une courbe \(C\) fermée.

Je prendrai comme second exemple le cas particulier du problème des trois corps connu sous le nom de \emph{problème restreint}. Nous rapporterons le système des trois corps à des axes tournants, ainsi qu'on le fait d'ordinaire, et nous écrirons l'intégrale de Jacobi (ou intégrale des forces vives dans le mouvement relatif) sous la forme
\[J=c,\]
\(c\) étant une constante et \(J\) une fonction de nos quatre variables, qui sont: \(x\) et \(y\) coordonnées du corps troublé; \(x'\) et \(y'\) composantes de sa vitesse. Si \(c\) est considérée comme une constante donnée, trois seulement de ces variables sont indépendantes.

\NFolio{PO12}{505}Nous pourrons écrire
\[J=\frac{x'^{2}+y'^{2}}{2}+H,\]
\(H\) ne dépendant que de \(x\) et de \(y\). Dans ces conditions, on aura
\[H<c.\]

Cette inégalité définit une région du plan et dans certains cas, auxquels nous nous restreindrons, cette région \(\beta\) est limitée par une courbe fermée \(\alpha\); en chaque point de la région \(\beta\), la vitesse est déterminée en grandeur par l'équation de Jacobi; mais sa direction reste arbitraire; en chaque point de la courbe \(\alpha\), cette vitesse est nulle, de sorte que sa direction importe peu. Donc, à chaque point de \(\beta\) correspondront une infinité d'\emph{éléments}, à chaque point de \(\alpha\) un seul élément; c'est ce qui nous a conduit à la représentation géométrique suivante:

Nous pouvons faire correspondre point par point à l'aire \(\beta\) l'intérieur d'un cercle \(\beta'\), et à la courbe \(\alpha\) sa circonférence \(\alpha'\). Cela posé, imaginons un cercle \(\gamma\) dont le plan soit perpendiculaire à celui du cercle \(\beta'\) et dont la puissance par rapport au centre de \(\beta'\) soit le carré du rayon de \(\beta'\); il coupera le plan de \(\beta'\) en deux points, l'un intérieur, l'autre extérieur à la circonférence \(\alpha\)\Sic{327}; soit \(M\) le premier de ces points et \(x\), \(y\) le point correspondant de l'aire \(\beta\). Nous représenterons alors les divers \emph{éléments} par un point de l'espace de la façon suivante: Quand le point représentatif décrira le cercle \(\gamma\), \(x\) et \(y\) conserveront des valeurs constantes, celles qui correspondent au point \(M\); et l'angle \(\operatorname{arc\,tg}\frac{y'}{x'}\) qui définit la direction de la vitesse variera de \(0\) à \(2\pi\). A chaque point de \(\beta\) correspondent donc ainsi une infinité d'éléments représentés par les divers points d'un cercle \(\gamma\). Quand le point \(M\) est sur \(\alpha'\) et, par conséquent, le point correspondant sur \(\alpha\), le cercle \(\gamma\) se réduit à un point et c'est en effet ce qui convient, puisqu'à tout point de \(\alpha\) correspond un seul élément.

A tout élément correspond donc un point de l'espace et un seul, et inversement.

Une trajectoire sera représentée par une courbe gauche \(C\), et par chaque point de l'espace passe une de ces courbes et une seule. Le sens dans lequel cette courbe doit être parcourue est également déterminé. Les courbes \(C\) fermées représentent les solutions périodiques.

Imaginons maintenant, dans l'un des deux exemples précédents, une \NFolio{PO12}{506}courbe \(C_{0}\) fermée représentant une solution périodique, et une aire \(A\) limitée par cette courbe.

Nous supposerons que cette aire \(A\) est simplement connexe et ne se recoupe pas elle-même, et de plus qu'elle est \emph{sans contact}, c'est-à-dire qu'en aucun point de cette aire, une courbe \(C\) ne vient toucher la surface courbe dont cette aire fait partie.

Soit alors \(P\) un point quelconque de \(A\); par ce point passe une courbe \(C\) et une seule; suivons cette courbe jusqu'à ce qu'elle rencontre de nouveau \(A\) en \(P'\); le point \(P'\) pourra s'appeler \emph{le conséquent de} \(P\); la transformation \(T\) qui fait passer d'un point à son conséquent est une transformation ponctuelle de l'aire \(A\) en elle-même. Il importe de remarquer que le point \(P'\) varie d'une manière continue quand \(P\) varie d'une manière continue. En effet, on pourrait concevoir que la variation est discontinue dans l'une des circonstances suivantes:

1° Si, envisageant les points successifs \(P\), \(P'\), \(P''\), \(P'''\), \(\ldots\) d'intersection de \(C\) avec \(A\), on voyait à un certain moment \(P'\) et \(P''\) se confondre puis devenir imaginaires, de façon qu'à partir de ce moment le premier point d'intersection de \(C\) avec \(A\) fût \(P'''\) et non plus \(P'\);

2° Si, au contraire, à un certain moment deux points nouveaux d'intersection \(P_{1}\) et \(P_{2}\) apparussent de telle sorte que la première intersection de \(C\) avec \(A\) fût désormais \(P_{1}\) et non plus \(P'\);

3° Si à un moment donné \(P'\) venait à sortir de l'aire \(A\) et que la première intersection fût désormais \(P''\) et non plus \(P'\); ou inversement si un nouveau point d'intersection \(P_{1}\) venait à entrer dans l'aire \(A\) et à s'intercaler entre \(P\) et \(P'\).

Ici aucune de ces circonstances ne pourra se présenter, les deux premières parce que la courbe \(C\) ne peut devenir tangente à \(A\) qui est \emph{sans contact}; la troisième parce que par un point de \(C_{0}\), c'est-à-dire de la courbe qui limite \(A\), ne peut jamais passer une courbe \(C\) autre que \(C_{0}\).

Si le point \(P\) se confond avec son premier conséquent \(P'\), ou avec un quelconque de ses conséquents successifs, la courbe \(C\) est fermée et la solution périodique. Observons, de plus, que la transformation \(T\) admet un invariant intégral positif d'après des principes que j'ai exposés ailleurs\Fn{\emph{Les méthodes nouvelles de la Mécanique céleste}: Tome I (1892), \emph{Solutions périodiques Non-existence des intégrales uniformes. Solutions asymptotiques}; Tome II (1893), \emph{Méthodes} \emph{de Newcomb, Gyldén, Lindstedt et Bohlin}; Tome III et dernier (1899), \emph{Invariants intégraux. Solutions périodiques du deuxième genre. Solutions doublement asymptotiques}, Paris, Gauthier-Villars.}.

\NFolio{PO12}{507}Nous devons maintenant faire intervenir la notion des exposants caractéristiques et de la stabilité des solutions périodiques. On sait que toute solution périodique admet deux exposants caractéristiques égaux et de signe contraire [\emph{loc. cit.} (\({}^{2}\)), t. I, chap. IV; \emph{loc. cit.} (\({}^{1}\)), p. 61]. Si la solution périodique est stable, ces deux exposants sont imaginaires conjugués.

Dans ce cas, nous pourrons introduire la notion de l'argument réduit [\emph{loc. cit.} (\({}^{1}\)), p. 62; \emph{loc. cit.} (\({}^{2}\)), t. III, n° \textbf{347}] et celle des foyers cinétiques, qui nous fera connaître de quelle manière varie le point \(P'\) quand le point \(P\) est très voisin de la courbe limite \(C_{0}\). Qu'est-ce, en effet, qu'un foyer cinétique? Considérons une courbe \(C_{1}\), très peu différente de \(C_{0}\), représentant une trajectoire ou une géodésique très peu différente de celle que représente \(C_{0}\). Soient \(G_{0}\) et \(G_{1}\) les deux géodésiques et les deux trajectoires représentées respectivement par \(C_{0}\) et \(C_{1}\).

Pour écrire l'équation de la courbe \(C_{1}\), nous prendrons un système particulier de coordonnées \(u\), \(v\), \(w\), de telle façon: 1° que les coordonnées d'un point de la trajectoire ou de la géodésique envisagées dépendent seulement de \(u\) et de \(v\), tandis que la direction de la tangente dépend à la fois de \(u\), \(v\) et \(w\); 2° que les équations de la courbe \(C_{0}\) soient \(v=w=0\) et que \(u\) varie depuis \(0\) jusqu'à \(2\pi\) quand on fait le tour de la courbe fermée \(C_{0}\). Dans ces conditions, on verra [\emph{loc. cit.} (\({}^{1}\)), (\({}^{2}\))] que si la courbe \(C_{0}\) correspond à une trajectoire \emph{stable}, les équations de la courbe \(C_{1}\) très peu différente de \(C_{0}\) pourront s'écrire
\[\frac{v}{a}=\rho\sin(\theta+h),\quad \frac{w}{a}=\rho_{1}\sin(\theta+h)+\rho_{2}\cos(\theta+h),\]
où \(a\) et \(h\) sont des constantes d'intégration, la première très petite; \(\rho\), \(\rho_{1}\), \(\rho_{2}\) des fonctions périodiques de \(u\); \(\theta\) une fonction de \(u\), \emph{toujours croissante}, et dont la dérivée est périodique. On pourra écrire
\[\theta=\alpha u+\varphi(u),\]
\(\varphi(u)\) étant périodique; et alors \(i\alpha\) représentera ce qu'on appelle l'exposant caractéristique.

On obtiendra les points d'intersection de \(G_{1}\) avec \(G_{0}\) en écrivant que \(v\) s'annule, ce qui donne
\[\theta+h=K\pi,\] \NFolio{PO12}{508}\(K\) étant un entier. Si \(M\) est un point d'intersection de \(G_{0}\) avec \(G_{1}\), et \(M'\) le point d'intersection suivant, \(M'\) s'appelle le premier foyer cinétique de \(M\), et alors si \(\theta\) et \(\theta'\) sont les valeurs correspondantes de \(\theta\), on aura
\[\theta'-\theta=\pi.\]

Écrivons maintenant l'équation de notre aire \(A\) sous la forme
\[F(u, v, w)=0;\]
si nous développons le premier membre suivant les puissances de \(v\) et de \(w\), le terme de degré zéro sera nul, puisque l'aire \(A\) passe par la courbe \(C_{0}\); nous pouvons négliger les termes d'ordre supérieur au premier puisque nous ne devons donner à \(v\) et à \(w\) que des valeurs très petites, et il restera
\[gv+g_{1}w=0,\]
\(g\) et \(g_{1}\) étant des fonctions périodiques de \(u\). Si nous remplaçons \(v\) et \(w\) par leurs valeurs, il viendra
\[p\sin(\theta+h)+p_{1}\cos(\theta+h)=0,\]
\(p\) et \(p_{1}\) étant de nouvelles fonctions périodiques de \(u\). Si nous posons
\[\frac{p_{1}}{p}=\operatorname{tg}\lambda,\]
\(\lambda\) sera une fonction de \(u\) dont la dérivée sera périodique et qui ne pourra différer d'une fonction périodique de \(u\) que par un multiple de \(u\), que j'appelle \(mu\); notre équation deviendra alors
\[\sin(\theta+\lambda+h)=0.\]

On obtiendra donc les points d'intersection successifs de \(C_{1}\) avec \(A\), en écrivant que ce sinus s'annule; l'argument du sinus doit être un multiple de \(\pi\); mais on doit observer que l'aire \(A\) est \emph{limitée} par \(C_{0}\) et ne s'étend pas au delà de cette courbe; les multiples pairs conviennent donc seuls, et l'on doit écrire
\[\theta+\lambda+b\Sic{328}=2k\pi.\]

Si alors \(P\) et \(P'\) sont deux points d'intersection consécutifs, et si \(\theta\), \(\lambda\) et \(\theta'\) \(\lambda'\) sont les valeurs correspondantes de \(\theta\) et de \(\lambda\), on aura
\[(\theta'+\lambda')-(\theta+\lambda)=2\pi.\]

Il importe de remarquer que \(\theta+\lambda\) est une fonction constamment croissante de \(u\); en effet, pour \(v\) et \(w\) très petits, on peut écrire
\[F(u, v, w)=R\sin(\theta+\lambda+h),\] \NFolio{PO12}{509}où \(R=\sqrt{p^{2}+p_{1}^{2}}\) est une fonction périodique de \(u\). On obtiendra alors les intersections de \(C_{1}\) avec \(A\), en écrivant que \(F\) est nul, et les \emph{contacts} de \(C_{1}\) avec \(A\) en écrivant
\[F=F'=0,\]
\(F'\) étant la dérivée de \(F\) par rapport à \(u\); cela donne
\[\begin{aligned}F&=R\sin(\theta+\lambda+h)=0,\\ F'&=R'\sin(\theta+\lambda+h)+R(\theta'+\lambda')\cos(\theta+\lambda+h)=0.\end{aligned}\]

Si l'on avait \(\theta'+\lambda'=0\), on pourrait prendre \(h=-\theta-\lambda\) et les conditions seraient remplies. Or cela est impossible, parce que l'aire \(A\) est supposée \emph{sans contact}. La dérivée de \(\theta+\lambda\) ne peut donc s'annuler et \(\theta+\lambda\) varie toujours dans le même sens: on peut toujours s'arranger pour que ce soit en croissant.

La fonction \(\frac{\theta+\lambda}{\alpha+m}\) peut s'appeler \emph{l'argument réduit}, en généralisant un peu cette notion. La quantité \(\alpha+m\) ne diffère de \(\alpha\) que par l'entier
\[m=\frac{\lambda(u+2\pi)-\lambda(u)}{2\pi},\]
qui se trouve être nul dans les deux exemples choisis. L'argument réduit augmente de \(2\pi\) quand on fait le tour de \(C_{0}\) et comme c'est une fonction croissante de \(u\), il peut servir à définir la position d'un point sur \(C_{0}\); lorsque \(P\) est très voisin de \(C_{0}\), l'argument réduit de \(P\) et celui de son transformé \(P'\) diffèrent de \(\frac{2\pi}{\alpha+m}\).

Cela posé, nous pouvons assimiler l'aire \(A\) à l'aire d'un cercle au point de vue de l'\emph{Analysis situs}. Nous pouvons donc définir la position d'un point de cette aire par un système de coordonnées \(x\) et \(y\) analogues aux coordonnées polaires, de telle façon que l'équation de la courbe \(C_{0}\) soit
\[x=a\]
et que, sur cette courbe, \(y\) soit égal à l'argument réduit. Notre transformation \(T\) conserve donc la courbe \(x=a\) et elle est telle que l'on ait
\[Y-y=\frac{2\pi}{\alpha+m}=\text{const.}\]

Le théorème de Kronecker nous enseigne alors qu'il y a, à l'intérieur de \(A\), un nombre \emph{impair} de points inaltérés par la transformation; à chacun de ses\Sic{329} points correspond une trajectoire périodique; une au moins de ces trajectoires est stable.

\NFolio{PO12}{510}Soit \(P_{0}\) le point correspondant; nous pouvons choisir notre système de coordonnées de façon que ce point corresponde au pôle
\[x=0.\]

La transformation \(T\) conserve alors non seulement la circonférence \(x=a\), mais aussi la circonférence extrême intérieure \(x=0\) qui se trouve réduite à un point.

Soit \(C_{0}'\) la courbe \(C\) fermée qui passe en \(P_{0}\); introduisons un système de coordonnées \(u'\), \(v'\), \(w'\) qui soit à \(C_{0}'\) ce que le système \(u\), \(v\), \(w\) est à \(C_{0}\). Nous supposerons, de plus, que dans ce système l'équation de \(A\) soit \(u'=0\); nous pouvons le faire, mais à la condition de renoncer à la première hypothèse que nous avions faite au sujet de \(u\), \(v\), \(w\) (à savoir que le point de la géodésique ou de la trajectoire ne change pas, la direction de la tangente variant seule, quand on fait varier \(w\), tandis que \(u\) et \(v\) restent constants). A vrai dire, cette hypothèse ne joue aucun rôle essentiel, et nous ne l'avons faite que pour faciliter l'énoncé de la définition des foyers cinétiques. Dans ces conditions, les équations d'une courbe \(C\) voisine de \(C_{0}'\) seront
\[\frac{v'}{a'}=\rho'\sin(\theta'+h'),\quad \frac{w'}{a'}=\rho_{1}'\sin(\theta'+h')+\rho_{2}'\cos(\theta'+h')\]
et l'on aura
\[\theta'=\beta u'+\varphi'(u'),\]
\(\varphi'\) étant périodique; \(i\beta\) est l'exposant caractéristique, de sorte que, quand \(u'\) augmente de \(2\pi\), \(\theta'\) augmente de \(2\beta\pi\). Nous pourrons choisir notre système de coordonnées \(x\), \(y\) de telle sorte que l'on ait sensiblement dans le voisinage de \(P_{0}\), c'est-à-dire pour \(x\) très petit
\[\frac{v'}{x}=\rho'\sin y,\quad \frac{w'}{x}=\rho_{1}'\sin y+\rho_{2}'\cos y,\]
en donnant aux fonctions \(\rho'\), \(\rho_{1}'\), \(\rho_{2}'\) les valeurs qu'elles prennent pour \(u'=0\).

Alors, quand \(u'\) augmentera de \(2\pi\), c'est-à-dire quand on passera du point \(P\) au point \(P'\), \(y=\theta'+h'\) augmentera de \(2\beta\pi\), ou plutôt (car \(y\) n'est déterminé qu'à un multiple près de \(2\pi\)) se changera en \(2\pi(\beta+n)\Sic{330}\), \(n\) étant un entier; on aura donc
\[Y-y=2\pi(\beta+n).\]

Il semble d'abord que l'entier \(n\) soit arbitraire, tandis que \(m\) ne l'était pas; mais si l'on parcourt l'aire \(A\) tout entière, la différence \(Y-y\) devra varier d'une manière continue, ce qui détermine \(n\).

\NFolio{PO12}{511}Cela posé, envisageons la transformation \(T^{p}\), puissance \(p^{\text{ième}}\) de \(T\); cette transformation conservera \(x=a\) et \(x=0\), et \emph{elle admettra}, comme \(T\), \emph{un invariant intégral positif}, d'après les principes exposés dans mon livre [\emph{loc. cit.} (\({}^{2}\))]; elle nous donnera, d'autre part, sur \(x=a\)
\[Y-y=2\pi\frac{p}{\alpha+m}\]
et sur \(x=0\)
\[Y-y=2\pi p(\beta+n).\]

Elle ne différera pas essentiellement de celle qu'on en déduit en changeant \(Y\) en \(Y+2q\pi\), \(q\) étant un entier, puisque \(Y\) n'est déterminé qu'à un multiple près de \(2\pi\). Pour cette nouvelle transformation, on aura sur \(x=a\)
\[Y-y=2\pi\left(\frac{p}{\alpha+m}+q\right)\]
et sur \(x=0\)
\[Y-y=2\pi[p(\beta+n)+q].\]

A moins que
\[(\beta+n)(\alpha+m)=1,\]
on pourra trouver une infinité de couples de nombres entiers \(p\) et \(q\), tels que
\[\left(\frac{p}{\alpha+m}+q\right)[p(\beta+n)+q]<0,\]
c'est-à-dire
\[\frac{1}{\alpha+m}>-\frac{q}{p}>\beta+n\]
ou
\[\frac{1}{\alpha+m}<-\frac{q}{p}<\beta+n.\]

Le théorème sera donc applicable, et il y aura au moins deux points inaltérés par notre transformation. Ces deux points nous donneront autant de solutions périodiques.

Comme \(p\) et \(q\) peuvent prendre une infinité de valeurs, cela nous fait \emph{une infinité de solutions périodiques} (ce qui n'était démontré jusqu'ici que pour de petites valeurs des masses).

Supposons que, pour certaines valeurs des données du problème, on ait construit les courbes \(C_{0}\) et \(C_{0}'\), ainsi que l'aire \(A\). Faisons varier maintenant les données du problème. \(C_{0}\) variera d'une manière continue; on pourra également faire varier \(A\) d'une manière continue et en lui conservant ses propriétés essentielles, en particulier celle d'être sans contact; sous ce rapport on ne sera \NFolio{PO12}{512}jamais arrêté tant que \(C_{0}\) existera. Donc, tant que \(C_{0}\) et \(C_{0}'\) existeront, tout ce que nous avons dit subsistera. Les solutions périodiques correspondant au couple d'entiers \(p\), \(q\) ne pourront disparaître toutes qu'en se confondant avec \(C_{0}\) ou \(C_{0}'\), ce qui arrive pour
\[-\frac{q}{p}=\frac{1}{\alpha+m}\text{ ou }\beta+n.\]

Cela nous donne des renseignements sur les rapports mutuels de ces solutions périodiques et cela s'appliquerait de même à l'étude des solutions périodiques du second genre.

J'entrevois aussi, mais d'une façon beaucoup plus vague, que l'on pourrait se servir de cela pour montrer que les solutions périodiques sont partout denses.

Voyons ce qui arrive dans les deux exemples particuliers que nous avons cités au début, et d'abord dans celui des géodésiques. Supposons que la surface diffère très peu d'une sphère; nous avons vu alors que les géodésiques fermées sans point double [\emph{loc. cit.} (\({}^{1}\)), p. 53] correspondent aux maxima, minima et minimax d'une certaine quantité qui n'est autre que la longueur d'un « grand cercle astronomique ».

Ces maxima, etc., sont au nombre de \(4n+2\), \(n\) étant entier; mais si l'on ne considérait pas comme distinctes deux géodésiques, identiques d'ailleurs, mais parcourues en sens contraire, cela ne nous donnerait qu'un nombre impair \(2n+1\) de géodésiques; c'est ce que j'avais fait dans le Mémoire cité (\({}^{1}\)). Ici, au contraire, deux géodésiques qui ne diffèrent que par le sens du parcours nous donnent deux courbes \(C\) différentes. Le nombre des courbes \(C\) fermées de cette catégorie est donc pair; toutes coupent \(A\) en un point, sauf \(C_{0}\) qui limite \(A\); le nombre des courbes \(C\) qui coupent \(A\) est donc impair, ainsi qu'il convient. On peut, si l'on veut, choisir \(C_{0}'\) de telle sorte que \(C_{0}\) et \(C_{0}'\) correspondent à deux géodésiques ne différant que par le sens du parcours.

Si la surface \(S\) se réduit à une sphère, la courbe \(C_{0}\) est une circonférence et l'on peut prendre pour \(A\) l'aire plane limitée par cette circonférence.

Dans le cas du problème restreint, partons du cas où la masse troublante est nulle; il y aura alors, pour le corps troublé, deux orbites circulaires compatibles avec l'équation de Jacobi (\emph{voir} plus haut). Ce sont ces deux orbites qui correspondront à \(C_{0}\) et \(C_{0}'\).

\NFolio{PO12}{513}\Head{\SecKey{7-s4}\HeadMark{7-h2337}{§ 4. Définitions et notations}§ 4. Définitions et notations.}
Après avoir expliqué le parti que l'on pourrait tirer du théorème s'il était vrai, je dois exposer les raisons qui me portent à croire qu'il est vrai. Je prendrai alors le théorème sous sa seconde forme; c'est-à-dire que je supposerai que la transformation \(T\) ne laisse aucun point inaltéré et que je me proposerai d'établir qu'elle ne peut admettre d'invariant intégral.

J'emploierai pour certaines raisons de commodité deux modes de représentation: Tantôt je me servirai de la couronne circulaire elle-même, de sorte que \(x\) et \(y\) seront des coordonnées polaires; c'est ce que j'appellerai l'\emph{image circulaire}. Tantôt je considérerai \(x\) et \(y\) comme des coordonnées \emph{rectangulaires}, en supposant, contrairement à l'usage, l'axe des \(x\) vertical et l'axe des \(y\) horizontal; c'est ce que j'appellerai l'\emph{image rectifiée}. Il est aisé de passer d'une image à l'autre; les courbes \(x=\text{const.}\) sont des circonférences sur l'une, des horizontales sur l'autre; les courbes \(y=\text{const.}\) sont des rayons vecteurs sur l'une, des verticales sur l'autre.

Il importe toutefois de remarquer qu'à un point de l'image circulaire correspondent une infinité de points de l'image rectifiée (\(x\), \(y\); \(x\), \(y+2\pi\); \(x\), \(y+4\pi\); \(\ldots\)).

On est ainsi amené à distinguer les courbes fermées \emph{au sens large} et \emph{au sens étroit}, les premières sont fermées sur l'image circulaire et ne le sont pas sur l'image rectifiée; les secondes le sont sur les deux images.

La transformation \(T\) sera toujours supposée biunivoque; le point \(M\) aura pour coordonnées \(x\) et \(y\) et son transformé \(M'\) aura pour coordonnées \(X\) et \(Y\); son transformé par la transformation inverse \(T^{-1}\) aura pour coordonnées \((X)\) et \((Y)\).

Notre couronne circulaire est limitée par les deux circonférences extrêmes
\[x=X=a,\quad x=X=b,\]
la première extérieure, la seconde intérieure; toutes deux sont conservées par la transformation.

Les courbes remarquables que nous aurons à envisager sont les suivantes:

1° Les circonférences (ou horizontales) \(x=c\);

2° Les courbes \(X=c\) dont les courbes \(x=c\) sont les transformées et qui doivent être comme elles des courbes fermées au sens étroit\Sic{331};

3° Les courbes \(X=x\), en regardant comme distinctes deux de ces courbes, \NFolio{PO12}{514}bien qu'elles aient même équation, si l'on ne peut passer de l'une à l'autre par un trait continu satisfaisant à cette même équation;

4° Leurs transformées \((X)=x\).

Si nous envisageons les trois courbes \(X=x\), \(X=c\), \(x=c\), tout point qui appartient à deux d'entre elles appartient à la troisième, et si deux d'entre elles s'y touchent, la troisième les touche également.

Sur une courbe \(X=x\), il ne peut y avoir de point où \(Y=y\); car ce point, où l'on aurait \(X=x\), \(Y=y\), serait un point inaltéré par \(T\), et nous avons supposé qu'il n'y en avait pas. Donc \(Y-y\) conserve le même signe tout le long d'une même courbe \(X=x\), ce qui m'amène à distinguer deux sortes de courbes \(X=x\); les courbes \emph{positives} et \emph{négatives}, suivant que \(Y-y\) est lui-même positif ou négatif. Par hypothèse \(Y-y\) est toujours positif sur l'une des circonférences extrêmes, et négatif sur l'autre. Toutes les courbes \(X=x\) qui aboutissent à l'une de ces circonférences sont donc positives, toutes celles qui aboutissent à l'autre sont négatives et aucune courbe \(X=x\) ne peut aller d'une circonférence à l'autre.

Les courbes \(X=x\) se répartissent donc en trois catégories:

1° Les courbes ouvertes dont les deux extrémités sont sur une même circonférence extrême;

2° Les courbes fermées au sens large;

3° Les courhes\Sic{332} fermées au sens étroit.

Nous ne restreignons pas essentiellement la généralité en supposant qu'aucune de ces courbes ne présente de point double.

Considérons l'image rectifiée, et sur cette image les points où la tangente à une courbe \(X=x\) est horizontale; ces points s'appelleront \emph{fonds} ou \emph{sommets} suivant que l'altitude (mesurée par la coordonnée \(x\)) y est maximum ou minimum\Sic{333}. La partie d'une courbe \(X=x\) comprise entre un fond et un sommet consécutifs, et sur laquelle, par conséquent, ne se trouve ni un autre fond, ni un autre sommet, s'appellera une \emph{branche} de la courbe \(X=x\) et j'emploierai toujours le mot branche dans ce sens spécial.

Si \(M\)\Sic{334} un point de \(X=x\); son transformé \(M'\) aura même altitude (c'est précisément ce qu'exprime l'équation \(X=x\)) et il se trouvera sur la transformée \((X)=x\), d'où les conséquences suivantes: 1° tout fond ou tout sommet de \(X=x\) aura pour transformé un fond ou un sommet de \((X)=x\) ayant \NFolio{PO12}{515}même altitude;\Sic{335} toute branche de \(X=x\) parcourue, par exemple, en montant, aura pour transformée une branche de \((X)=x\) parcourue en montant.

Si une branche \(X=x\) est positive, sa transformée \((X)=x\) ne pourra la couper et sera tout entière à sa droite (toujours sur l'image rectifiée); elle pourra aussi être dite positive; elle serait au contraire tout entière à gauche si la courbe \(X=x\) était négative.

\Head{\SecKey{7-s5}\HeadMark{7-h2359}{§ 5. Intersection de deux courbes fermées}§ 5. Intersection de deux courbes fermées.}
Considérons la circonférence \(x=c\) et sa transformée inverse \(X=c\), qui est aussi une courbe fermée au sens large; ces deux courbes admettront sur l'image circulaire un nombre pair \(m\) de points d'intersection, mais ces points seront représentés par un nombre infini de points sur l'image rectifiée. Commençons par numéroter ces points d'intersection en suivant la courbe \(X=c\) dans le sens des \(Y\) croissants. Si nous parcourons ensuite \(x=c\) dans le sens des \(y\) croissants, nous rencontrerons tous ces points d'intersection, mais en général dans un ordre différent; dans le cas où ils se succèdent précisément dans l'ordre de leur numérotage, nous dirons que la distribution est \emph{normale}.

Nous avons dit que le nombre \(m\) des points d'intersection réellement distincts est toujours pair; en parcourant \(x=c\), depuis \(y=y_{0}\) jusqu'à \(y=y_{0}+2\pi\), nous rencontrerons successivement les points numérotés
\[\EqKey{or-eq-2361-1}\alpha_{1},\quad \alpha_{2},\quad \ldots,\quad \alpha_{m}.\tag{1}\]
La suite \Go{or-eq-2361-1}{(1)} définit le mode de distribution des points d'intersection; elle peu\Sic{336} évidemment être remplacée par la suivante:
\[\alpha_{1}+m,\quad \alpha_{2}+m,\quad \ldots,\quad \alpha_{m}+m,\]
qui sont les numéros des points que l'on rencontrerait en parcourant \(x=c\) depuis \(y=y_{0}+2\pi\) jusqu'à \(y=y_{0}+4\pi\). Si la distribution est normale, les nombres de la suite \Go{or-eq-2361-1}{(1)} sont \(m\) entiers consécutifs. Dans tous les cas, ces nombres seront alternativement pairs et impairs.

Un arc de \(X=c\), compris entre deux de ces points d'intersection, sera dit \emph{élémentaire} si, ayant d'ailleurs ses deux extrémités sur \(x=c\) il ne coupe pas \(x=c\). Les arcs élementaires\Sic{337} seront \emph{extérieurs} ou \emph{intérieurs} suivant que sur l'image circulaire ils seront à l'extérieur ou à l'intérieur de la circonférence \(x=c\). On peut supposer que \emph{les deux extrémités d'un arc élémentaire extérieur} \NFolio{PO12}{516}\emph{soient toujours numérotées \(2n-1\) et \(2n\)}, et que celles d'un arc élémentaire intérieur soient toujours numérotées \(2n\) et \(2n+1\).

Un arc élémentaire est \emph{direct} si son extrémité de numéro le plus élevé est sur l'image rectifiée à droite de l'autre extrémité, il est \emph{inverse} dans le cas contraire; en d'autres termes, si l'arc est direct, \(Y\) et \(y\) varient dans le même sens quand on passe d'une extrémité à l'autre.

La courbe \(X=c\) transformée inverse d'une courbe \(x=c\) sans point double, n'a pas non plus de point double. Il en résulte que deux de ses arcs élémentaires ne peuvent se couper; ce qui peut s'exprimer de la façon suivante: si \(A\), \(B\) et \(C\), \(D\) sont les extrémités de deux arcs élémentaires extérieurs (ou de deux arcs élémentaires intérieurs), les deux segments \(AB\) et \(CD\) (pris sur l'horizontale \(x=c\) dans l'image rectifiée) ne peuvent \emph{chevaucher} l'un sur l'autre, c'est-à-dire que \(C\) et \(D\) sont tous deux intérieurs, ou tous deux extérieurs à l'intervalle \(AB\).

Cette condition peut encore s'énoncer d'une autre manière. Considérons la suite \Go{or-eq-2361-1}{(1)} et complétons-la en y adjoignant le nombre \(\alpha_{1}+m\) de façon à constituer une sorte de cycle fermé (je rappelle, en effet, que les points numérotés \(\alpha_{1}\) et \(\alpha_{1}+m\) sont identiques, sinon\Sic{338} l'image rectifiée, du moins sur l'image circulaire). Dans la suite ainsi complétée, je puis distinguer \(\frac{m}{2}\) couples de deux nombres consécutifs, dont le premier soit impair et le second pair. Il faut alors que, si l'on envisage deux quelconques de ces couples, les deux nombres de l'un des couples soient \emph{tous deux} compris entre les deux nombres de l'autre ou n'y soient compris \emph{ni l'un ni l'autre}. (Un de ces couples ne peut pas, par exemple, être 14 et l'autre 52). Il existe également dans notre suite \(\frac{m}{2}\) couples de deux nombres consécutifs dont le premier est pair et le second impair. La même condition doit encore être remplie pour deux quelconques de ces couples.

Voilà donc deux énoncés de la condition nécessaire et suffisante pour que la suite \Go{or-eq-2361-1}{(1)} soit \emph{possible}. Ces deux énoncés sont équivalents, ils s'appliquent d'ailleurs à l'intersection de deux courbes fermées quelconques sans point double. Dans le premier énoncé, on considère les deux courbes fermées (au sens large) \(X=c\) et \(x=c\), et l'on suppose \(X=c\) décomposée en arcs élémentaires; dans le second, on intervertit les rôles des deux courbes et c'est \(x=c\) que l'on décompose en arcs élémentaires.

Considérons deux arcs élémentaires extérieurs \(AB\) et \(CD\). Si les deux \NFolio{PO12}{517}extrémités \(C\) et \(D\) sont comprises sur le segment \(AB\) de l'horizontale \(x=c\) sur l'image rectifiée, de façon que l'arc \(CD\) soit tout à fait compris dans l'aire limitée par l'arc \(AB\) et par sa corde, nous dirons que \(CD\) est \emph{recouvert} par \(AB\). La même définition s'appliquera naturellement aux arcs intérieurs.

Un arc élémentaire sera dit \emph{primaire} s'il n'est recouvert par aucun autre et \emph{ultime} s'il n'en recouvre aucun autre. L'arc \(CD\) sera \emph{immédiatement} recouvert par \(AB\), s'il n'existe aucun arc élémentaire qui recouvre \(CD\) et soit recouvert par \(AB\).

\Figs{\OneFig{PO12_517.1}{1}}
De ces définitions, on déduit facilement les propositions suivantes:

1° Si deux arcs se recouvrent immédiatement, l'un est direct et l'autre inverse.

2° Tout arc primaire est direct.

3° Si la distribution est normale, tous les arcs sont à la fois primaires et ultimes.

4° Prolongeons indéfiniment la suite \Go{or-eq-2361-1}{(1)}, en y adjoignant celles que l'on en déduit en changeant \(\alpha_{i}\) en \(\alpha_{i}+km\), où \(k\) est un entier positif ou négatif; ou, ce qui revient au même, formons cette suite \Go{or-eq-2361-1}{(1)} prolongée en écrivant les numéros de tous les points que nous rencontrerons successivement en parcourant l'horizontale \(x=c\) depuis \(y=-\infty\) jusqu'à \(y=+\infty\).

Si dans cette suite prolongée nous considérons les numéros qui correspondent \NFolio{PO12}{518}aux extrémités des arcs primaires extérieurs, ces numéros se suivront dans l'ordre numérique croissant.

5° La différence des numéros\Sic{339} des deux extrémités d'un arc primaire (et à fortiori d'un arc quelconque) est au plus égale à \(m-1\).

Le \emph{rang} d'un point d'intersection sera, par définition, la place qu'occupe son numéro dans la suite \Go{or-eq-2361-1}{(1)}. Ce qui caractérise un arc ultime, c'est que les rangs de ses deux extrémités sont consécutifs, ainsi que leurs numéros. Ce qui caractérise la distribution normale, c'est que les rangs se suivent dans le même ordre que les numéros, et que l'on peut toujours s'arranger pour que le rang d'un point soit égal à son numéro.

On se rendra mieux compte de ce qui précède en se reportant à la figure 1; sur cette figure on s'est servi de l'image circulaire; les deux circonférences extrêmes \(x=a\) et \(x=b\) sont représentées en trait plein; il en est de même de la courbe \(X=c\); quant à la circonférence \(x=c\), elle est en trait pointillé; on voit que les arcs élémentaires extérieurs sont 12, 34, 56 et 78, et les arcs élémentaires intérieurs 23, 45, 67 et 81; les arcs 12, 78, 67, 23 sont primaires, les arcs 34, 78, 45, 81 sont ultimes. 34 est recouvert par 56, et 56 par 12.

\Head{\SecKey{7-s6}\HeadMark{7-h2379}{§ 6. Numérotage des branches}§ 6. Numérotage des branches.}
Considérons sur l'image rectifiée les différentes \emph{branches} \(X=x\); faisons correspondre à chaque branche \((A)\) un nombre \(n(A)\), en nous assujettissant à la condition suivante:

Si une horizontale \(x=c\) coupe deux branches \((A)\) et \((B)\), et que son intersection avec \((A)\) soit à gauche de son intersection avec \((B)\), on devra avoir
\[n(A)<n(B).\]

Il est aisé de vérifier que cette hypothèse n'implique aucune contradiction et qu'il est possible de choisir les nombres \(n(A)\) de façon à satisfaire à la fois à toutes ces inégalités. Le nombre \(n(A)\) s'appellera le \emph{rang} de la branche \((A)\). On peut choisir ces nombres de façon qu'ils représentent toute la série des nombres entiers depuis \(-\infty\) jusqu'à \(+\infty\) et cela \emph{sans lacune}; car s'il existait des lacunes, il suffirait pour les combler de faire « serrer les rangs ».

Sur l'image rectifiée, le nombre des branches est infini et les rangs se succèdent depuis \(-\infty\) jusqu'à \(+\infty\); mais ces branches ne correspondent qu'à un nombre fini de branches sur l'image circulaire, puisqu'à tout point de \NFolio{PO12}{519}l'image circulaire correspondent une infinité de points de l'image rectifiée. Il suffira donc de représenter la portion de l'image rectifiée comprise entre \(y=y_{0}\) et \(y=y_{0}+2\pi\) et ne contenant qu'un nombre fini de branches, puisque l'image rectifiée se reproduit périodiquement quand \(y\) augmente de \(2\pi\).

On définirait de la même façon les \emph{rangs} des branches \((X)=x\). Le \emph{numéro} d'une branche \(X=x\) sera le rang de la branche \((X)=x\) qui en est la transformée; le \emph{numéro} d'une branche \((X)=x\) sera le rang de la branche \(X=x\) qui en est la transformée inverse.

Il est aisé de se rendre compte des relations de ce numérotage des branches \(X=x\) avec le numérotage des intersections de \(X=c\) et de \(x=c\) étudié au paragraphe précédent.

Considérons la circonférence \(x=c\) représentée sur notre image rectifiée par une horizontale; ses intersections avec \(X=c\) seront sur une branche \(X=x\).

L'horizontale \(x=c\) ne rencontrera pas toutes les branches \(X=x\), mais tous ses points d'intersection avec l'une de ces branches seront sur \(X=c\); les numéros et les rangs de ses points d'intersection avec \(X=c\) se succéderont dans le même ordre que les numéros et les rangs des branches \(X=x\) correspondantes. Mais, tandis que la suite des numéros (ou celle des rangs) des points d'intersection \(X=c\) et \(x=c\) ne présente pas de lacune, la suite des numéros (ou celle des rangs) des branches \(X=x\) correspondantes en pourra présenter, puisque \(x=c\) ne coupe pas toutes les branches. Pour passer de la seconde suite à la première, il suffira donc de « serrer les rangs ». Il importe de remarquer qu'en « serrant les rangs » on n'altérera pas la parité des numéros (pas plus que celle des rangs).

Nous conviendrons de dire que les numéros (ou les rangs) de deux branches sont \emph{consécutifs au niveau d'une horizontale \(x=c\) donnée}, si cette horizontale ne coupe aucune branche dont les numéros (ou les rangs) soient compris entre ceux de ces deux branches.

D'après toutes ces conventions, le numéro d'une branche \(X=x\), son rang et le numéro du point correspondant d'intersection entre \(X=c\) et \(x=c\) seront toujours de même parité.

Les courbes \(X=x\) partagent la couronne circulaire (ou son image rectifiée) en régions; on a \(X>x\) dans les unes et \(X<x\) dans les autres. Il résulte des conventions de ce paragraphe et de celles du paragraphe précédent, que \emph{les régions \(X>x\) sont bornées à gauche par des branches de numéro pair et} \NFolio{PO12}{520}\emph{à droite par des branches de numéro impair.} C'est le contraire pour les régions \(X<x\).

Considérons un fond (ou un sommet) où viennent se raccorder deux branches; soient \(\alpha_{0}\) et \(\beta_{0}\) le numéro et le rang de celle de gauche; \(\alpha_{1}\) et \(\beta_{1}\) le numéro et le rang de celle de droite; les deux numéros \(\alpha_{0}\) et \(\alpha_{1}\), de même que les deux rangs \(\beta_{0}\) et \(\beta_{1}\) devront être \emph{consécutifs au niveau de ce fond} (ou de ce sommet). Nous dirons que ce fond (ou ce sommet) est \emph{impair} si \(\alpha_{0}\) est impair, et \emph{pair} si \(\alpha_{0}\) est pair.

Nous dirons que le fond (ou le sommet) est \emph{direct} si \(\alpha_{0}<\alpha_{1}\) et \emph{inverse} si \(\alpha_{0}>\alpha_{1}\).

\Head{\SecKey{7-s7}\HeadMark{7-h2393}{§ 7. Régions interdites}§ 7. Régions interdites.}
Considérons sur l'image rectifiée les deux courbes \(x=c\) et \(X=c\), et les diverses régions qu'elles déterminent. Nous distinguerons les \emph{régions permises} où le signe de \(X-c\) est le même que le signe\Sic{340} \(x-c\), et les régions interdites où ces deux signes sont différents et où, par conséquent, les courbes \(X=x\) ne peuvent pénétrer. La région comprise entre un arc élémentaire \(HK\) de \(X=c\), et les arcs qu'il recouvre immédiatement (au sens du paragraphe \textbf{5}) est permise si \(HK\) est inverse, et interdite si \(HK\) est direct.

Cela posé, soit \(S\) un sommet quelconque d'une courbe \(X=x\) quelconque; soit \(x=c\) une horizontale située au-dessous de ce sommet et coupant \(X=x\) en deux points \(A\) et \(B\) très voisins de ce sommet. Soit \(AMB\) l'arc élémentaire de la courbe \(X=c\) qui va de \(A\) en \(B\) et \(R\) la région comprise entre cet arc et l'horizontale \(AB\). Si cet arc est inverse (c'est-à-dire si le sommet \(S\) est inverse), la région \(R\) est permise et les régions limitrophes interdites, de telle sorte que l'arc \(ASB\) de la courbe \(X=x\) doit traverser cette région, qui se trouve ainsi partagée en deux régions partielles \(AMBS\) et \(ASBA\).

Dans la première on aura \(x>X>c\) et dans la seconde \(X>x>c\); alors la branche \(AS\) bornant à gauche une région \(X>x\) est de numéro pair, c'est-à-dire que le sommet \(S\) est pair. \emph{Il ne peut donc y avoir de sommet inverse impair} et l'on verrait de même qu'\emph{il ne peut y avoir de fond inverse pair.}

Il est aisé de voir, d'autre part, que \emph{le sommet le plus élevé d'une courbe} \(X=x\) \emph{quelconque est toujours direct}; il en est de même du fond le plus bas.

Soit en effet \(R\) la région enveloppée par la courbe \(X=x\) envisagée, si cette courbe est fermée au sens étroit, ou bien comprise entre cette courbe et l'horizontale \NFolio{PO12}{521}\(x=b\) (qui correspond sur l'image circulaire à la circonférence extrême intérieure). Soit \(R'\) la transformée de \(R\); soit \(S\) le sommet le plus élévé\Sic{341} de notre courbe; son transformé \(S'\) sera le sommet le plus élevé de la courbe \((X)=x\) qui limite \(R'\). Soit \(M\) un point qui décrit le contour de \(R\) en laissant cette région à sa droite; son transformé \(M'\) décrira le contour de \(R'\) en laissant cette région à sa droite; quand \(M\) arrivera en \(S\), il marchera de gauche à droite, puisque \(S\) est le point le plus élévé\Sic{342} du contour de \(R\); à ce moment, \(M'\) arrivera

\Figs{\OneFig{PO12_521.2}{2}}
\noindent en \(S'\) et marchera de gauche à droite pour la même raison. Dire que les deux mobiles marchent dans le même sens, c'est dire que le sommet est direct.

\Right{C. Q. F. D.}
\Head{\SecKey{7-s8}\HeadMark{7-h2402}{§ 8. Conditions de possibilité}§ 8. Conditions de possibilité.}
Une transformation \(T\) sera alors caractérisée par les données suivantes, faciles à reconnaître sur l'image rectifiée:

1° La \emph{forme} des courbes \(X=x\), le nombre et la disposition des branches de chacune d'elles, l'altitude relative des divers sommets ou fonds. Quand on s'est donné ainsi la forme de ces courbes, le \emph{rang} de chaque branche se trouve déterminé, puisqu'il ne dépend que de la position géométrique relative de ces branches.

2° Le \emph{numéro} de chaque branche.

3° Le \emph{signe} de chacune des courbes \(X=x\), qui peuvent être positives ou négatives au sens du paragraphe \textbf{4}.

Ces données toutefois ne peuvent être choisies arbitrairement. Elles doivent satisfaire à un certain nombre de conditions que je vais énumérer:

1° Supposons que l'on coupe nos courbes \(X=x\) par une horizontale quelconque \(x=c\). Cette horizontale ne coupera pas toutes les branches de ces \NFolio{PO12}{522}courbes; mais si nous écrivons les numéros des branches qu'elle coupe dans l'ordre ou\Sic{343} elle les rencontre, ou, ce qui revient au même, dans l'ordre des rangs, nous obtiendrons une suite indéfinie.

A chacune des branches ainsi coupées correspond un des points d'intersection de \(X=c\) et \(x=c\); le numéro de cette branche n'est pas égal en général au numéro de ce point d'intersection, puisque la série des numéros des branches comporte des lacunes correspondant aux branches qui ne sont pas coupées par \(x=c\), tandis que la série des numéros des points d'intersection n'en comporte pas; mais ces deux séries de numéros se suivent dans le même ordre (de telle sorte qu'on peut passer de l'une à l'autre en « serrant les rangs »). La première de ces séries doit donc satisfaire comme la seconde à la condition du paragraphe \textbf{5}, que l'on peut énoncer ainsi:

Considérons cette série de numéros, qui sont alternativement pairs et impairs; distinguons-y deux couples de numéros consécutifs, tels que dans chacun d'eux le premier numéro soit pair et le second impair; ces deux couples ne devront pas \emph{chevaucher} l'un sur l'autre au sens du paragraphe \textbf{5}; et il en devra être de même pour deux couples de numéros consécutifs où le premier est impair et le second pair.

2° Les numéros et les rangs des deux branches qui se raccordent en un sommet ou en un fond, doivent être \emph{consécutifs} au niveau de ce sommet ou de ce fond, au sens du paragraphe \textbf{6}.

3° Il ne doit y avoir ni \emph{fond inverse pair}, ni \emph{sommet inverse impair}.

4° Dans le voisinage des horizontales extrêmes \(x=a\) et \(x=b\), les numéros des diverses branches doivent se succéder dans le même ordre que leurs rangs; et en effet \(X=a\), par exemple, se confond avec \(x=a\); donc, si \(c\) est voisin de \(a\), \(X=c\) s'écartera peu de \(x=c\) et de telle façon qu'une tangente quelconque à \(X=c\) fasse toujours un angle très petit avec l'horizontale \(x=c\) et, lorsque deux courbes fermées s'écartent peu l'une de l'autre, la distribution de leurs points d'intersection est normale au sens du paragraphe \textbf{5}.

5° Deux branches qui appartiennent à une même courbe et, en particulier, deux branches qui aboutissent à un même sommet ou à un même fond, doivent être \emph{de même signe}.

6° Nous avons vu que si une branche \(X=x\) est positive, sa transformée \((X)=x\) doit être située à sa droite. Soient donc deux branches \(A\) et \(B\) de \(X=x\); supposons qu'elles soient « interverties », c'est-à-dire que le numéro de \(A\) soit \emph{plus grand} que celui de \(B\) et le rang de \(A\) \emph{plus petit} que celui de \(B\); et de plus \NFolio{PO12}{523}qu'elles soient de \emph{signe contraire}. Il faut alors que \(A\) soit positive et \(B\) négative. Il ne pourrait pas se faire que \(A\) fût négative et \(B\) positive; s'il en était ainsi en effet, \(A\) serait à droite de sa transformée \(A'\), et \(B\) à gauche de sa transformée \(B'\); cela ne se peut pas, car \(A\) est à gauche de \(B\) puisque son rang est plus petit, et \(A'\) à droite de \(B'\) puisque le numéro de \(A\) est le plus grand.

\Head{\SecKey{7-s9}\HeadMark{7-h2416}{§ 9. Arcs positifs et négatifs}§ 9. Arcs positifs et négatifs.}
Pour aller plus loin, je vais introduire une notion nouvelle. Considérons un contour fermé \(C\) parcouru dans un sens déterminé par un point mobile \(P\) et un point \(M\); le \emph{coefficient} du contour \(C\) sera le nombre \(m\) si l'angle du vecteur \(MP\) avec une direction fixe augmente de \(2m\pi\) quand le point \(P\) décrit le contour \(C\)

\Figs{\OneFig{PO12_523.3}{3}}
\noindent tout entier. Les angles seront comptés dans le sens opposé au sens trigonométrique. Un contour sera \emph{positif} si son coefficient par rapport à un point quelconque du plan est toujours positif ou nul; il sera dit \emph{négatif} si ce coefficient est toujours négatif ou nul; il sera \emph{défini} s'il est positif ou négatif.

Soient \(ABCDA\) et \(ECBFE\) deux contours fermés; on peut les réunir et obtenir un contour résultant \(ABFECDA\) en supprimant les parties communes \(BC\) et \(CB\) qui, dans les deux contours composants, étaient parcourues en sens contraire. On écrira alors
\[ABCDA+ECBFE=ABFECDA\]
ou
\[ABCDA=ABFECDA-ECBFE.\]

On aura ainsi défini la \emph{somme} ou la \emph{différence} de deux contours et l'on définirait de même celle de plusieurs contours. Il est clair que si un contour est la somme de plusieurs autres, son coefficient par rapport à un point quelconque \(M\) sera la somme des coefficients des contours composants.

\NFolio{PO12}{524}Définissons maintenant le signe d'un arc \(X=x\), ou d'un arc \(X=c\). Un arc \(X=x\) sera \emph{positif} s'il appartient à une branche positive \emph{parcourue en montant} ou à une branche négative parcourue en descendant; il sera \emph{négatif} s'il appartient à une branche négative parcourue en montant ou à une branche positive parcourue en descendant. Le mot positif n'a donc pas le même sens selon qu'il s'agit d'une branche ou d'un arc, puisque dans le cas d'une branche (\emph{cf.} \Go{or-7-s4}{§ \textbf{4}}) le signe ne dépend pas du sens du mouvement.

Soit \(AB\) un arc positif appartenant à une branche positive \(X=x\) parcourue en montant comme l'indique la flèche sur la figure 3. Son transformé \(A'B'\) sera donc à sa droite; fermons le contour \(ABB'A'A\) en traçant les horizontales \(BB'\) et \(A'A\) (ce sont des horizontales de l'image rectifiée ayant pour équations \(x=\text{const.}\)). On voit que le contour ainsi défini est \emph{positif}, et c'est ce que\Sic{344} justifie la dénomination d'arc positif.

On peut généraliser et introduire des arcs \(X=x\) positifs ou négatifs \emph{par compensation}.

\Figs{\OneFig{PO12_524.4}{4}}
Soit un arc \(DCBA\) appartenant à une courbe \(X=x\) \emph{positive} et présentant un sommet \emph{inverse} \(C\) et un fond \emph{inverse} \(B\), de telle façon que \(A\) soit au-dessus de \(D\), tandis que \(C\) et \(B\) sont à une altitude intermédiaire; cet arc est parcouru dans le sens de la flèche. On peut construire alors le transformé \(D'C'B'A'\), qui est disposé comme sur la figure, et fermer par les horizontales \(AA'\) et \(D'D\). Il est clair alors que le contour \(DCBAA'B'C'D'D\) est positif et l'arc \(DCBA\) est dit \emph{positif par compensation}. Nous ne ferons toutefois aucun usage, dans ce qui va suivre, des arcs positifs par compensation.

Passons aux arcs \(X=c\). Soit \(AMB\) un de ces arcs parcouru dans le sens \(AMB\).

\NFolio{PO12}{525}Considérons sur l'image rectifiée la corde \(BA\) de cet arc, elle appartiendra à l'horizontale \(x=c\) si, comme nous le supposerons les deux extrémités \(A\) et \(B\) sont deux points d'intersection de \(X=c\) et de \(x=c\). Considérons le contour \(AMBA\) formé par cet arc et sa corde. L'arc sera dit \emph{défini}, \emph{positif} ou \emph{négatif}, si ce contour est lui-même défini, positif ou négatif.

Les arcs élémentaires sont toujours \emph{définis}; le signe de l'arc \(AMB\) sera celui du produit \(\alpha\beta\gamma\), où:

\(\alpha=+1\) si le numéro et le rang de \(A\) sont impairs, et \(-1\) s'ils sont pairs;

\(\beta=+1\) si le rang de \(A\) est plus petit que celui de \(B\), et \(-1\) dans le cas contraire;

\(\gamma=+1\) si le numéro de \(A\) est plus petit que celui de \(B\), et \(-1\) dans le cas contraire; et en effet l'arc \(AMB\) est parcouru de gauche à droite si \(\beta=+1\), et il est au-dessus de sa corde si \(\alpha\gamma=+1\).

Comme second exemple, nous prendrons celui d'un arc \(AMB\) tel que les rangs de \(A\) et \(B\) soient consécutifs au niveau considéré; un pareil arc est toujours \emph{défini}; son signe sera encore celui du produit \(\alpha\beta\gamma\).

\Head{\SecKey{7-s10}\HeadMark{7-h2434}{§ 10. Le contour C}§ 10. Le contour C.}
Imaginons un contour \(C\), fermé au sens large et formé exclusivement d'arcs \(X=x\) et d'arcs \(X=c\), soit \emph{tous positifs}, soit \emph{tous négatifs}; le sens dans lequel \(C\) est parcouru est donné. Soit \(C'\) le transformé de \(C\), il sera formé d'arcs \((X)=x\) et d'arcs \(x=c\).

\emph{Je dis que pour établir le théorème qui est l'objet de ce Mémoire, il suffirait d'établir l'existence de ce contour} \(C\).

Pour cela je m'en vais déterminer les coefficients du contour \(C-C'\) par rapport à un point du plan, mais je me servirai de l'image circulaire afin que les contours \(C\) et \(C'\) soient fermés.

Soit alors
\[A_{1}B_{1}M_{1}A_{2}B_{2}M_{2}\ldots A_{n}B_{n}M_{n}A_{1}\]
le contour \(C\), et
\[A_{1}'B_{1}'M_{1}'\ldots M_{n}'A_{1}'\]
son transformé \(C'\); les arcs \(A_{i}B_{i}\) seront des arcs \(X=x\) tous \emph{positifs}, pour fixer les idées, les arcs \(B_{i}M_{i}A_{i+1}\) seront des arcs \(X=\text{const.}\) tous positifs également; les arcs \(A_{i}'B_{i}'\) seront des arcs \((X)=x\), et les arcs \(B_{i}'M_{i}'A_{i+1}'\) des arcs \(x=c\). Les \NFolio{PO12}{526}points \(A_{i}\) et \(A_{i}'\) (ou bien \(B_{i}\) et \(B_{i}'\)) seront à une même altitude sur l'image rectifiée, de sorte que nous pourrons tracer des arcs \(A_{i}A_{i}'\) et \(B_{i}B_{i}'\) qui seront des arcs \(x=c\), c'est-à-dire des horizontales sur l'image rectifiée et des circonférences sur l'image circulaire. Nous aurons alors
\[\begin{aligned}C-C'={}&A_{1}B_{1}B_{1}'A_{1}'A_{1}+B_{1}M_{1}A_{2}A_{2}'M_{1}'B_{1}'B_{1}+A_{2}B_{2}B_{2}'A_{2}'A_{2}\\ &+B_{2}M_{2}A_{3}A_{3}'M_{2}'B_{2}'B_{2}+\ldots+B_{n}M_{n}A_{1}A_{1}'M_{n}'B_{n}'B_{n}.\end{aligned}\]

Si nous envisageons, en effet, les divers termes du second membre, nous voyons que l'arc \(B_{1}B_{1}'\) du premier est détruit par l'arc \(B_{1}'B_{1}\) du second, l'arc \(A_{2}A_{2}'\) du second par l'arc \(A_{2}'A_{2}\) du troisième, etc., et enfin l'arc \(A_{1}A_{1}'\) du dernier par l'arc \(A_{1}'A_{1}\) du premier.

Le contour \(A_{1}B_{1}B_{1}'A_{1}'A_{1}\) est analogue (si l'on revient à l'image rectifiée) au contour de la figure\Sic{345}; le contour \(B_{1}M_{1}A_{2}A_{2}'M_{1}'B_{1}'B_{1}\) est formé par l'arc \(B_{1}M_{1}A_{2}\) et sa corde (toujours sur l'image rectifiée), etc. \emph{Tous ces contours sont positifs}, puisque les arcs \(A_{1}B_{1}\), \(B_{1}M_{1}A_{2}\), \(\ldots\), sont positifs.

Donc le contour \(C-C'\) est positif. Je dis que cela prouve qu'\emph{il ne peut pas y avoir d'invariant intégral positif.} Soit, en effet, \(I\) un pareil invariant. Soit \(I(R)\) ce que donne cet invariant quand l'intégration est étendue à la région \(R\).

Les contours \(C\) et \(C'\) partageront le plan (sur l'image circulaire) en un certain nombre de régions \(R_{k}\); nous poserons
\[I(C)=\sum N_{k}I(R_{k}),\quad I(C')=\sum N_{k}'I(R_{k}),\]
\(N_{k}\) étant le coefficient du contour \(C\) et \(N_{k}'\) celui du contour \(C'\) par rapport à un point quelconque de la région \(R_{k}\) (il est clair que ces coefficients sont les mêmes pour deux points appartenant à une même région \(R_{k}\)). Comme \(I\) est un invariant, on devra avoir
\[I(C)=I(C').\]

D'autre part, comme le contour \(C-C'\) est positif, on aura
\[N_{k}\geqq N_{k}'\]
sans que l'égalité puisse subsister pour toutes les régions, puisque les deux contours ne coïncident pas; d'autre part, comme l'invariant est positif, on aura
\[I(R_{k})>0\]
et, par conséquent,
\[I(C)>I(C'),\]
ce qui est une contradiction.

\NFolio{PO12}{527}Si, en particulier, le contour \(C\) est sans point double (sur l'image circulaire), il ne pourra couper son transformé \(C'\), de telle sorte que l'un de ces contours sera tout entier à l'intérieur de l'autre; c'est ce qui arrivera dans la plupart des exemples que nous envisagerons dans la suite.

Outre les contours \(C\) et \(C'\) nous envisagerons d'autres contours \(C''\) et \(C'''\), définis comme il suit. Le contour \(C''\) se déduira du contour \(C\) en y remplaçant chacun des arcs \(X=c\) par sa corde (sur l'image rectifiée); le contour \(C'''\) sera son transformé, de sorte que
\[\begin{array}{lcccc}C&\text{sera formé d'arcs}&X=x&\text{et d'arcs}&X=c.\\ C'&\text{»}&(X)=x&\text{»}&x=c,\\ C''&\text{»}&X=x&\text{»}&x=c,\\ C'''&\text{»}&(X)=x&\text{»}&(X)=c,\end{array}\]

Les contours \(C'''\) et \(C''\) sont donc à la transformation inverse \(T^{-1}\) ce que \(C\) et \(C'\) sont à \(T\). On passe, en effet, d'un cas à l'autre en faisant jouer à \((X)\) le rôle de \(X\), et inversement.

Je dis maintenant que si les arcs dont est formé \(C\) sont tous de même signe, tous positifs par exemple, ceux dont va être formé \(C'''\) seront aussi tous de même signe, je veux dire tous négatifs.

Si \(A\) est un arc de \(C\) appartenant, par exemple, à une courbe \(X=x\) positive et parcourue en montant, son transformé \(A'\) fera partie de \(C'''\), il sera aussi parcouru en montant; mais par rapport à \(T^{-1}\), il appartiendra à une courbe \((X)=x\) négative; si en effet \(A'\), transformé de \(A\) par \(T\), est à droite de \(A\), c'est que \(A\), transformé de \(A'\) par \(T^{-1}\), est à gauche de \(A'\).

Soit maintenant \(AMB\) un arc \(X=c\) faisant partie de \(C\) et \(AB\) sa corde qui fait partie de \(C''\); soient \(A'M'B'\) et \(A'B'\) leurs transformés qui font respectivement partie de \(C'\) et de \(C'''\). Alors \(AB\) et \(A'M'B'\) feront partie de \(x=c\) et \(A'B'\) de \((X)=c\), de sorte que sur l'image rectifiée \(AB\) sera la corde de \(AMB\), tandis que \(A'M'B'\) sera la corde de \(A'B'\). Si alors le contour \(AMBA\) formé par \(AMB\) et sa corde est positif, son transformé \(A'M'B'A'\) sera positif, et le contour inverse \(A'B'M'A'\) formé par l'arc \(A'B'\) et sa corde sera négatif.

\Right{C. Q. F. D.}
On voit donc que si \(C-C'\) est positif, il en est de même de \(C''-C'''\); il est donc indifférent d'envisager \(C\), \(C'\) et \(T\), ou bien \(C'''\), \(C''\) et \(T^{-1}\).

\NFolio{PO12}{528}\Head{\SecKey{7-s11}\HeadMark{7-h2452}{§ 11. Le réseau}§ 11. Le réseau.}
Imaginons un réseau construit de la façon suivante: Envisageons l'image circulaire; traçons, outre les circonférences extrêmes, les circonférences \(x=c\) qui sont tangentes (soit en un sommet, soit en un fond) à une courbe \(X=x\). Chacune de ces circonférences coupera les diverses courbes \(X=x\) et touchera l'une d'elles. A chacun des points d'intersection ou de contact correspondra une \emph{station} du réseau. Nous joindrons ces stations par des voies correspondant aux arcs définis, dont nous avons parlé au paragraphe \textbf{9}. Considérons, par exemple, l'une des circonférences \(x=c\) que nous venons de tracer; nous tracerons des voies correspondant à tous les arcs positifs et négatifs de la courbe \(X=c\) correspondante. (Il y aura donc des voies correspondant à tous les arcs élémentaires de cette courbe qui, nous l'avons dit, sont tous définis; il y en aura qui correspondront à tous les arcs de cette courbe dont les extrémités ont des numéros\Sic{346} consécutifs au niveau considéré; mais il y en aura encore d'autres, puisqu'il y a en général d'autres arcs définis.) Ce sont les \emph{voies horizontales} du réseau. Nous joindrons, en outre, les stations de \(x=c\) à celles de la circonférence immédiatement extérieure, ou immédiatement intérieure, par des \emph{voies inclinées} et qui correspondront aux arcs définis des courbes \(X=x\) dont une des extrémités se trouve en l'une de ces stations.

Nous conviendrons que chacune de ces voies ne peut être parcourue que dans un seul sens, à savoir: ou bien \emph{toutes} dans le sens où elles correspondent à un arc positif, ou bien \emph{toutes} dans le sens opposé. Voici comment nous ferons le choix entre ces deux conventions: les branches \(X=x\) qui aboutissent à la circonférence extrême extérieure \(x=a\) sont toutes de même signe (\emph{cf.} \Go{or-7-s3}{§ \textbf{3}\Sic{347}}), tandis que celles qui aboutissent à \(x=b\) sont toutes de signe opposé. Si les premières sont toutes positives, nous conviendrons que toutes les voies doivent être parcourues dans le sens des arcs positifs; ce sera le contraire dans le cas opposé.

Donc, toute voie inclinée aboutissant à \(x=b\) (qui correspond sur l'image rectifiée au niveau le plus bas, et sur l'image circulaire à la circonférence extrême intérieure) devra être parcourue en montant; toute voie inclinée aboutissant à \(x=a\) devra être parcourue en descendant.

Pour que notre théorème soit vrai, c'est-à-dire que le contour \(C\) existe, \emph{il suffit que l'on puisse revenir au point de départ en parcourant des voies du réseau dans le sens prescrit.}

\NFolio{PO12}{529}D'où la règle suivante: Appelons \emph{cul-de-sac convergent} toute station du réseau où aboutissent certaines voies, mais \emph{d'où ne part aucune voie}. Supprimons dans notre réseau tous les culs-de-sac convergents, ainsi que toutes les voies qui y aboutissent. Il peut se faire que le réseau ainsi modifié admette des culs-de-sac convergents qui n'appartenaient pas au réseau primitif. Nous opérerons sur ces culs-de-sac \emph{induits} comme nous avons opéré sur les culs-de-sac \emph{primitifs} et nous poursuivrons l'opération jusqu'à ce que nous soyons arrêtés, ce qui pourra se faire de deux manières:

1° Ou bien nous serons arrêtés parce que nous arriverons à un réseau modifié ne présentant plus de cul-de-sac convergent, ni induit ni primitif. Dans ce cas, notre théorème sera vrai pour la transformation \(T\) considérée. Partons, en effet, d'une station quelconque; cela est possible, puisque ce n'est pas un cul-de-sac; nous arriverons à une seconde station d'où nous pourrons également partir; nous continuerons ainsi jusqu'à ce que nous revenions à une station déjà visitée, ce qui arrivera, puisque ces stations sont en nombre fini. Nous aurons ainsi décrit un contour fermé, en parcourant les voies dans le sens prescrit, et ce contour sera le contour \(C\).

2° Ou bien nous serons arrêtés parce que nous aurons supprimé toutes les stations. On pourrait alors démontrer que l'on peut construire des transformations \(T\) pour lesquelles notre théorème n'est pas vrai.

Voici donc comment nous devrons opérer: nous construirons de toutes les manières possibles les courbes \(X=x\) \emph{en nous assujettissant aux conditions du paragraphe} \textbf{8}; nous construirons ensuite le réseau que nous venons de définir, et nous opérerons sur ce réseau comme nous venons de le dire. Si, dans tous les cas, nous sommes arrêtés de la première manière, notre théorème est vrai; un seul cas d'exception suffirait pour qu'il fût faux.

\Head{\SecKey{7-s12}\HeadMark{7-h2461}{§ 12. Cas particuliers}§ 12. Cas particuliers.}
\emph{Premier cas particulier.} --- Le premier cas particulier que nous examinerons est celui où la \emph{distribution est normale}, c'est-à-dire celui où les points d'intersection de chacune des courbes \(x=c\) avec la courbe \(X=c\) correspondante sont distribués d'une façon normale au sens du paragraphe \textbf{4\Sic{348}}; ou, ce qui revient au même, celui où le numéro de chaque branche est égal à son rang (et où il n'y a, par conséquent, ni fond inverse ni sommet inverse).

\NFolio{PO12}{530}Dans ce cas, je dis que notre réseau ne comporte pas de cul-de-sac convergent, et que l'on peut, par conséquent, former le contour \(C\). En effet, si nous envisageons une courbe \(X=c\), cette courbe ne comportera d'autre arc défini que les arcs élémentaires qui seront à la fois primaires et ultimes, et qui seront alternativement positifs et négatifs (si l'on convient de parcourir \(X=c\) dans le sens des \(Y\) croissants). Il y aura exception quand la courbe \(x=c\) \emph{touchera} la courbe \(X=c\) et, par conséquent, la courbe \(X=x\) en un fond ou en un sommet. Dans ce cas, en effet, deux des points d'intersection se confondront, l'arc élémentaire qui allait de l'un à l'autre disparaîtra, de sorte que nous aurons deux arcs consécutifs de même signe; ce qui veut dire que, des deux voies horizontales qui aboutissent à un fond ou à un sommet, l'une s'en éloigne et l'autre s'en approche.

Il ne peut donc y avoir de cul-de-sac convergent ni dans une station qui n'est ni fond ni sommet, parce qu'une des deux voies inclinées qui y aboutissent s'en éloigne; ni en un fond ou en un sommet, parce qu'une des deux voies horizontales qui y aboutissent s'en éloigne.

\emph{Deuxième cas particulier.} --- Supposons que nous n'ayons que deux sortes de courbes \(X=x\), les courbes \(L\) aboutissant à la circonférence extérieure \(x=a\) et les courbes \(K\) aboutissant à \(x=b\).

Supposons qu'en parcourant les courbes \(L\) d'un bout à l'autre, on rencontre des branches de rang sans cesse croissant, et qu'il en soit de même quand on parcourt les courbes \(K\). (Cela arrivera, en particulier, si nous supposons qu'en aucun point des courbes \(L\) et \(K\) la tangente ne soit verticale sur l'image rectifiée.)

Cela posé, voici comment nous pourrons construire le contour \(C'\); soient \(L'\) et \(K'\) les transformées des courbes \(L\) et \(K\); quand on parcourra une courbe \(L\) de gauche à droite (sur l'image rectifiée), toutes les branches que l'on parcourra en descendant seront, par exemple, paires (c'est-à-dire de numéro ou de rang pair), et toutes celles que l'on parcourra en montant seront impaires; ce sera le contraire pour les courbes \(K\).

Les courbes \(L\) ne pourront avoir que des fonds pairs et des sommets impairs; elles n'auront donc ni fond inverse, ni sommet inverse, c'est-à-dire que les numéros s'y succéderont dans le même ordre que les rangs. Si, au contraire, c'est sur les courbes \(L\) que les branches descendantes sont impaires et sur les courbes \(K\) qu'elles sont paires, ce sont les courbes \(K\) pour lesquelles les \NFolio{PO12}{531}numéros se succéderont dans le même ordre que les rangs; mais nous nous placerons dans le premier cas.

Je suppose alors (toujours sur l'image rectifiée) que les courbes \(L'\) soient lumineuses et les courbes \(K\)\Sic{349} opaques; les courbes \(L\)\Sic{350} sont lumineuses, mais chacun de leurs points ne peut pas envoyer de lumière dans tous les sens; il ne peut en envoyer qu'horizontalement (vers la droite si les courbes \(L\) sont négatives et les courbes \(K\) positives, vers la gauche dans le cas contraire). Tout se passe comme si en chacun de ces points il y avait un petit réflecteur parabolique émettant un faisceau de rayons parallèles. Dans ces conditions, une partie du plan sera éclairée, une partie dans l'ombre. \emph{La limite de l'ombre ne sera autre chose que le contour} \(C'\). Je ne donne pas la démonstration qui est longue.

\emph{Troisième cas particulier.} --- Il n'y a que deux sortes de courbes \(X=x\): les courbes \(L\) aboutissant à \(x=a\), les courbes \(K\) aboutissant à \(x=b\); sur chacune de ces courbes, parcourue de gauche à droite, on rencontre des branches de \emph{numéro} sans cesse croissant.

Ce troisième cas est à \(T^{-1}\) ce que le deuxième était à \(T\). On construira donc le contour \(C''\) (d'où l'on peut déduire \(C\) et \(C'\)) en envisageant les courbes \(K\) par exemple comme opaques, tandis que les courbes \(L\) émettent des rayons lumineux horizontaux \emph{dans un sens convenable}. La limite de l'ombre sera le contour \(C''\).

\Head{\SecKey{7-s13}\HeadMark{7-h2472}{§ 13. Explication des figures}§ 13. Explication des figures.}
Outre les trois cas examinés dans le paragraphe précédent et qui présentent un certain caractère de généralité, j'ai étudié un grand nombre de cas particuliers et je suis toujours arrivé à former les contours \(C\), \(C'\), \(C''\), \(C'''\). Je ne puis songer à les reproduire ici tous; j'en donne quelques exemples dans les figures ci-jointes qui nécessitent quelques explications.

Je m'y suis servi de l'image rectifiée; on sait que sur cette image les courbes se reproduisent périodiquement, puisqu'on retrouve les mêmes figures quand \(y\) se change en \(y+2\pi\); \emph{je n'ai représenté qu'une période}, et il est aisé de suppléer aux autres.

Le contour représenté sur chaque figure est le contour \(C''\), formé d'arcs \(X=x\) et d'arcs \(x=c\) représentés par des segments horizontaux. Les horizontales extrêmes \(x=a\) et \(x=b\) sont en trait plein \emph{ainsi que le contour} \(C''\); au \NFolio{PO12}{532}contraire, la portion des courbes \(X=x\) qui ne fait pas partie de \(C''\) est en trait pointillé. Le chiffre qui se trouve à côté de chaque branche \(X=x\) est son

\Figs{\OneFig{PO12_532.5}{5}}
\Figs{\OneFig{PO12_532.6}{6}}
\Figs{\OneFig{PO12_532.7}{7}}
\Figs{\OneFig{PO12_532.8}{8}}
\noindent numéro. A côté de chaque courbe \(X=x\) se trouve le signe \(+\) ou le signe \(-\) suivant qu'elle est positive ou négative.

Il est aisé de vérifier sur chaque figure que les six conditions du paragraphe \textbf{8} \NFolio{PO12}{533}sont satisfaites; en ce qui concerne la première, on coupera par une horizontale quelconque, et l'on obtiendra ainsi une suite de numéros dans un certain

\Figs{\OneFig{PO12_533.9}{9}}
\Figs{\OneFig{PO12_533.10}{10}}
\Figs{\OneFig{PO12_533.11}{11}}
\Figs{\OneFig{PO12_533.12}{12}}
\noindent ordre, en ne tenant compte que des branches coupées par cette horizontale; on verra ensuite que si l'on trace une courbe qui va couper l'horizontale aux points d'intersection en suivant l'ordre numérique de ces numéros, cette courbe ne se recoupe pas elle-même.

\NFolio{PO12}{534}En ce qui concerne la seconde, on constatera, par exemple sur la figure 14, qu'au sommet 63 se raccordent les branches 6 et 3, mais que le sommet 45

\Figs{\OneFig{PO12_534.13}{13}}
\Figs{\OneFig{PO12_534.14}{14}}
\Figs{\OneFig{PO12_534.15}{15}}
\Figs{\OneFig{PO12_534.16}{16}}
\noindent étant d'altitude plus basse, l'horizontale du sommet 63 ne rencontre pas les branches 4 et 5, de sorte qu'à ce niveau les numéros 6 et 3 sont consécutifs.

\NFolio{PO12}{535}Pour la troisième, on verra sur la figure 8, par exemple, que le fond 98, qui est inverse, est impair, tandis que le sommet 87, qui est inverse, est pair.

\Figs{\OneFig{PO12_535.17}{17}}
\Figs{\OneFig{PO12_535.18}{18}}
\Figs{\OneFig{PO12_535.19}{19}}
\Figs{\OneFig{PO12_535.20}{20}}
Je n'insisterai ni sur la quatrième ni sur la cinquième dont la vérification est aisée. Pour la sixième, nous prendrons pour exemple la figure 21; nous voyons que les branches 8 et 7 sont positives, et les branches 3, 6, 5, 4 négatives; le \NFolio{PO12}{536}rang des deux premières est plus petit; mais, comme ce sont les branches dont le numéro est le plus grand (et le rang le plus petit) qui sont positives, la condition est remplie.

Nous supposerons notre contour parcouru de gauche à droite; dans ces conditions, les arcs \(X=x\) qui font partie de \(C''\), et les arcs \(x=c\) de ce même contour, ou plutôt les arcs \(X=c\) correspondants, sont tous définis et de même signe, à savoir:

positifs sur les figures 5 à 7, 10 à 11, 18, 20, 23;

négatifs sur les figures 8 à 9, 12 à 17, 19, 21 à 22, 24.

On voit, en effet, sur la figure 5, par exemple, que les branches \(X=x\) positives sont parcourues en montant et les branches négatives en descendant.

D'autre part, les arcs \(x=c\), ou plutôt les arcs \(X=c\) correspondants sont tous définis; considérons, par exemple, la figure 5, nous y voyons trois horizontales; la première, que j'appellerai 12, va de la branche 1 à la branche 2, la seconde de 3 à 4, la troisième part de la branche 5, et si on la prolongeait elle irait à une branche numérotée 6 (qui n'est pas représentée sur la figure), qui différerait d'une période de la branche numérotée 0, que l'on voit sur la figure; cette horizontale est arrêtée en \(A\) sur la figure, mais il faudrait la compléter par un segment horizontal qui différerait d'une période de celui qui est représenté sur la figure et qui va du point \(B\) à la branche 0. Toutes ces horizontales correspondent à des arcs élémentaires et, par conséquent, définis, puisque les numéros de leurs extrémités sont consécutifs. Il en serait encore de même pour la figure 8, par exemple pour l'horizontale 25, car les numéros 2 et 5 sont consécutifs au niveau de cette horizontale qui ne coupe pas les branches 3 et 4,

Considérons maintenant sur la figure 9, l'horizontale 69; si on la prolonge, elle coupe certaines branches \(X=x\), mais aucun point d'intersection ne se trouve entre 6 et 9; les \emph{rangs} des extrémités sont donc consécutifs au niveau considéré; l'arc correspondant est donc encore défini. Sur la figure 19, l'horizontale 10\Sic{351}.13 qui va de la branche 10 à une branche 13, différant d'une période de la branche 1, correspond encore à un arc défini; en effet, entre les extrémités 10 et 13 se trouvent les points d'intersection 5 et 4, mais leurs numéros ne sont pas compris entre 10 et 13; il en résulte que l'arc \(X=c\) correspondant ne coupe pas sa corde (sur l'image rectifiée).

Il reste à déterminer le signe de ces divers arcs. Je prendai\Sic{352} pour exemple la \NFolio{PO12}{537}figure 8; l'arc 25 est négatif parce qu'il est parcouru de gauche à droite, et que 2 est pair et \(<5\); 67 est négatif parce qu'il est parcouru vers la droite, et

\Figs{\OneFig{PO12_537.21}{21}}
\Figs{\OneFig{PO12_537.22}{22}}
\Figs{\OneFig{PO12_537.23}{23}}
\Figs{\OneFig{PO12_537.24}{24}}
\noindent que 6 est pair et \(<7\); 78 est négatif parce qu'il est parcouru vers la \emph{gauche} et que 7 est \emph{impair} et \(<8\); enfin 10.11 est négatif pour les mêmes raisons que 25 et 67.

\NFolio{PO12}{538}Les figures 5 à 7 correspondent au premier cas particulier du paragraphe \textbf{12} (distribution normale); les figures 8 et 9 au troisième cas du paragraphe \textbf{12}; on y reconnaît aisément les contours d'ombre définis dans ce paragraphe; les figures 10, 11 et 20 correspondent au deuxième cas du paragraphe \textbf{12}; les figures 10 et 11 se déduisent de 8 et 9 en passant de \(T\) à la transformation inverse \(T^{-1}\). Enfin, les figures 12 et 13 montrent comment les contours d'ombre du paragraphe \textbf{12} doivent être modifiés quand interviennent des \emph{iles\Sic{353}}, c'est-à-dire des courbes \(X=x\) fermées au sens étroit.

%% file: english.tex
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{No. 1}{1. Fuchsian functions and arithmetic (1887)}
\Source{\emph{J.\ Math.\ Pures Appl.} (4) 3 (1887), pp.~405--464}
\PaperTitle{\NFolio{PO87}{405}Fuchsian Functions and Arithmetic;}
\Center{By M. H. POINCARÉ.}
\Head{\HeadMark{1-h1}{I. — Notation and Definitions}I. --- Notation and Definitions.}
In the paper that follows, which concerns the arithmetic of Fuchsian functions, we will use a system of abbreviated notation that has already been used fairly often.

We will denote any linear substitution by a single letter.

Thus let
\[F(x, y, z)\]
be a homogeneous form in \(x\), \(y\), and \(z\).

Consider a linear substitution on these three variables, defined by the array of nine coefficients
\[\begin{vmatrix} a_1 & b_1 & c_1 \\ a_2 & b_2 & c_2 \\ a_3 & b_3 & c_3 \end{vmatrix}.\]

We will denote this substitution, for example, by the letter \(S\).

Then the notation
\[F\cdot S\]
will denote the form
\[F(a_1x+b_1y+c_1z, a_2x+b_2y+c_2z, a_3x+b_3y+c_3z).\]

\NFolio{PO87}{406}Since \(F\cdot S\) will also be a homogeneous form in \(x\), \(y\), \(z\), we can apply another linear substitution to it:
\[S'=\begin{vmatrix} a_1' & b_1' & c_1' \\ a_2' & b_2' & c_2' \\ a_3' & b_3' & c_3' \end{vmatrix}.\]

We will thus get the form
\[F\begin{bmatrix} a_1(a_1'x+b_1'y+c_1'z)+b_1(a_2'x+b_2'y+c_2'z)+c_1(a_3'x+b_3'y+c_3'z) \\ a_2(a_1'x+b_1'y+c_1'z)+b_2(a_2'x+b_2'y+c_2'z)+c_2(a_3'x+b_3'y+c_3'z) \\ a_3(a_1'x+b_1'y+c_1'z)+b_3(a_2'x+b_2'y+c_2'z)+c_3(a_3'x+b_3'y+c_3'z) \end{bmatrix},\]
which we will denote by
\[(F\cdot S)S'\]
or, more simply, by
\[F\cdot S\cdot S'.\]

This also defines the substitution \(SS'\) and shows that
\[F(SS')=(FS)S'.\]

We will consider in particular the quadratic form
\[\Phi=Y^2-XZ,\]
which depends on the three independent variables \(X\), \(Y\), and \(Z\), and its transforms by various linear substitutions \(S\). It is easy to find all the linear substitutions \(S\) that leave \(\Phi\) unchanged, that is, for which
\[\Phi\cdot S=\Phi.\]

But first we should distinguish two kinds of substitution.

A transformation that leaves a quadratic form unchanged can \NFolio{PO87}{407}be written as
\[\begin{vmatrix} a_1 & b_1 & c_1 \\ a_2 & b_2 & c_2 \\ a_3 & b_3 & c_3 \end{vmatrix}.\]

Let us form the cubic equation in \(S\),
\[\begin{vmatrix} a_1-S & b_1 & c_1 \\ a_2 & b_2-S & c_2 \\ a_3 & b_3 & c_3-S \end{vmatrix}=0.\]
This equation will have a root equal to \(+1\), or a root equal to \(-1\). In the first case the transformation will be called right; in the second it will be left.

In what follows we will deal only with right transformations, of determinant \(+1\). It is then easy to see that the right similar substitutions of the form \(\Phi\) can be written as
\[S=\begin{vmatrix} \delta^2 & -\delta\gamma & \gamma^2 \\ -2\delta\beta & \alpha\delta+\beta\gamma & -2\alpha\gamma \\ \beta^2 & -\alpha\beta & \alpha^2 \end{vmatrix},\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are any four quantities such that
\[(\alpha\delta-\beta\gamma)^6=1.\]

We will consider only substitutions with real coefficients. We will therefore suppose that \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are real, so that we must have
\[\alpha\delta-\beta\gamma=\pm 1.\]

We will also exclude substitutions of determinant \(-1\), so that in the end we have
\[\alpha\delta-\beta\gamma=1.\]

We have used the name \emph{Fuchsian substitutions} for substitutions of the \NFolio{PO87}{408}form
\[\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right),\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are real quantities such that
\[\alpha\delta-\beta\gamma=1.\]

We thus see that the substitution \(S\) will have a corresponding Fuchsian substitution
\[s=\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right).\]

If \(S\) and \(S'\) are two linear transformations that leave \(\Phi\) unchanged, and \(s\) and \(s'\) are the corresponding Fuchsian substitutions, the transformation \(SS'\) will correspond to the Fuchsian substitution \(ss'\).

To every discontinuous group of transformations leaving \(\Phi\) unchanged there will correspond a Fuchsian group, and conversely.

Now let \(T\) be a linear transformation of arbitrary determinant that changes \(\Phi\). Set
\[F=\Phi\cdot T.\]

The quadratic form \(F\) will be left unchanged by certain linear substitutions of determinant \(1\), which, to use an established expression, we will call \emph{similar transformations of} \(F\).

To every similar transformation of \(F\) there will correspond a similar transformation of \(\Phi\).

Indeed, if \(S\) is a similar transformation of \(\Phi\), then \(T^{-1}ST\) will be a similar transformation of \(F\).

Thus every discontinuous group of similar transformations of \(F\) will correspond to a group of similar transformations of \(\Phi\), and consequently to a Fuchsian group; and conversely.

Suppose \(F\) has integer coefficients. Among the similar transformations of \(F\) we will single out those whose coefficients are integers. They form a discontinuous group that has already drawn the attention of many number theorists eager to follow the path M. Hermite opened.

\NFolio{PO87}{409}To this discontinuous group, then, there will correspond a Fuchsian group and consequently a system of Fuchsian functions. Such Fuchsian functions may be called \emph{arithmetic Fuchsian functions} (cf. \emph{Bulletin de l'Association française pour l'avancement des Sciences}, vol. X, pp. 132 and 138, and \emph{Comptes rendus de l'Académie des Sciences}, note of March 29, 1886).

The aim of this paper is to study these arithmetic Fuchsian functions and their applications to number theory.

In particular, I intend to establish that these functions admit a theorem that can be viewed as a generalization of the addition theorem for elliptic functions, which does not seem to be the case for ordinary Fuchsian functions.

To complete the set of definitions I will need in what follows, I will recall what is meant by the \emph{index} of a subgroup.

We can find in the principal group a certain number of substitutions
\[\EqKey{en-eq-32-1}S_1,\quad S_2,\quad \ldots,\quad S_n \tag{1}\]
such that every substitution in the principal group can be written in one and only one way in the form
\[T_iS_k,\]
with \(T_i\) a substitution in the subgroup and \(S_k\) a substitution in the system \Go{en-eq-32-1}{(1)}.

The number of substitutions in this system (which, incidentally, can be infinite) is the index of the subgroup.

The \emph{common group} of two groups \(G\) and \(G'\) is the group formed by all the substitutions common to \(G\) and \(G'\).

Two groups are \emph{commensurable} when their common group is a subgroup of finite index in each of them.

We could define in the same way the common group of three groups, or the commensurability of three groups.

Here are some propositions that follow immediately from these definitions.

\NFolio{PO87}{410}1° Let \(G\) and \(G'\) be any two groups and \(C\) their common group. Let \(g\) be a subgroup of finite index in \(G\), and let \(c\) be the common group of \(g\) and \(G'\). Then \(c\) will be a subgroup of \(C\); I say it will be a subgroup of finite index.

Let \(n\) be the index of the subgroup \(g\).

Let
\[S_1,\quad S_2,\quad \ldots,\quad S_n\]
be \(n\) suitably chosen substitutions in the group \(G\). Every substitution in \(G\) can be written in the form
\[T_iS_k\quad (k=1, 2, \ldots, n),\]
with \(T_i\) a substitution in \(g\).

We may always suppose that \(S_1\) is simply the identity substitution
\[S_1=1.\]

Let us draw up the table of substitutions in \(C\), that is, of the substitutions common to \(G\) and \(G'\). We can arrange them in \(n\) classes. Each of these substitutions can, in fact, be written in the form \(T_iS_k\), and \(k\) can take \(n\) different values. It may happen, however, that one or more of the classes so defined contains no substitution.

Let
\[T_1,\quad T_2,\quad \ldots,\quad T_i,\quad \ldots,\quad \text{to infinity}\]
be the substitutions of the first class, corresponding to the case in which \(k=1\) and
\[S_k=S_1=1.\]

By definition these will be the substitutions of the subgroup \(c\).

We may suppose that
\[T_1=1.\]

Now let
\[T_1'S_2,\quad T_2'S_2,\quad \ldots,\quad T_i'S_2,\quad \ldots\]
be the substitutions of the second class.

\NFolio{PO87}{411}I say that all these substitutions can be written in the form
\[T_iT_1'S_2,\]
with \(T_i\) a substitution of the first class, that is, of the group \(c\).

I say, for example, that we will have
\[T_i'S_2=T_iT_1'S_2\]
with \(T_i\) in \(c\); this amounts to saying that
\[T_i'T_1'^{-1}\]
belongs to \(c\). Indeed, since \(T_i'\) and \(T_1'\) belong by hypothesis to \(g\), so does \(T_i'T_1'^{-1}\); moreover, since \(T_i'S_2\) and \(T_1'S_2\) belong to \(G'\), so does
\[T_i'S_2(T_1'S_2)^{-1}=T_i'T_1'^{-1}.\]

Since this last substitution belongs to both \(g\) and \(G'\), it belongs to their common group \(c\).

Thus the table of substitutions of the group \(C\), arranged in \(n\) classes, can be written as
\[\begin{array}{lllll} T_1, & T_2 & \ldots, & T_i & \ldots, \\ T_1'S_2, & T_2T_1'S_2, & \ldots, & T_iT_1'S_2, & \ldots, \\ T_1''S_3, & T_2T_1''S_3, & \ldots, & T_iT_1''S_3, & \ldots, \\ \ldots, & \ldots, & \ldots, & \ldots, & \ldots, \\ T_1^{(n)}S_n, & T_2T_1^{(n)}S_n, & \ldots, & T_iT_1^{(n)}S_n, & \ldots, \end{array}\]
with some of the classes possibly missing.

Consequently, the index of \(c\) in \(C\) is at most the index of \(g\) in \(G\).

2° If \(g\) and \(g'\) are subgroups of finite index in \(G\) and \(G'\), their common group will be a subgroup of finite index in the common group of \(G\) and \(G'\).

This proposition follows immediately from the preceding one.

\NFolio{PO87}{412}3° If \(g\) and \(g'\) are subgroups of finite index in the same group \(G\), their common group will again be a subgroup of finite index in \(G\).

4° If two groups \(G\) and \(G'\) are commensurable with the same third group \(G''\), they will be commensurable with each other, and the three groups together will also be commensurable.

Indeed, let \(C_1\), \(C_2\), and \(C_3\) be the common groups of \(G'\) and \(G''\), of \(G''\) and \(G\), and finally of \(G\) and \(G'\), in that order.

Finally, let \(c\) be the common group of the three groups \(G\), \(G'\), and \(G''\); then \(c\) will obviously also be the common group of any two of the three groups \(C_1\), \(C_2\), and \(C_3\).

By hypothesis, the indices of \(C_1\) in \(G'\) and \(G''\), and of \(C_2\) in \(G\) and \(G''\), are finite.

I say that \(c\) is a subgroup of finite index in \(G''\); it is, in fact, the common group of \(C_1\) and \(C_2\), which are subgroups of finite index in \(G''\).

I say also that \(c\) is a subgroup of finite index in \(G'\). Indeed, \(c\) is the common group of \(G'\) and \(C_2\), and \(C_2\) is a subgroup of finite index in \(G''\). So the index of \(c\) in the common group of \(G'\) and \(G''\), that is, in \(C_1\), is finite. Now the index of \(C_1\) in \(G'\) is itself finite. So the index of \(c\) in \(G'\) is again finite.

Besides, there is nothing to distinguish \(G\) from \(G'\). So the index of \(c\) in each of the three groups \(G\), \(G'\), and \(G''\) is finite; so the three groups are commensurable together. \Name{q. e. d.}

Since \(C_3\) contains \(c\), it will obviously have finite index in \(G\) and \(G'\); hence these last two groups are also commensurable with each other.

\Head{\HeadMark{1-h63}{II. — Reduction of Forms}II. --- Reduction of Forms.}
In my Mémoire sur les groupes kleinéens (\emph{Acta mathematica}, vol. III, \emph{Fig.} 1, § 2), I explained the distinction between properly discontinuous and improperly discontinuous groups. We saw that a group can be properly discontinuous in one region of space and improperly discontinuous in another.

Here we are considering ternary quadratic forms with six \NFolio{PO87}{413}coefficients. They can therefore be regarded as six-dimensional sets (or only five-dimensional if we take the discriminant as given). Thus the groups we are considering can be properly discontinuous when the six coefficients are subject to certain inequalities, and only improperly discontinuous when these inequalities cease to hold. For example, they may be properly discontinuous for definite forms and improperly discontinuous for indefinite forms.

Let us therefore consider a group \(G\) made up of linear substitutions and properly discontinuous for all definite ternary quadratic forms. Let \(F\) and \(F'\) be two definite ternary quadratic forms. I will say that these two forms are equivalent under the group \(G\) when we can pass from one to the other by a substitution in this group. Among the forms equivalent to \(F\), there will be one that we regard as simpler than all the others and call the \emph{reduced form of} \(F\).

This definition obviously leaves a great deal to choice. There are infinitely many ways to find inequalities such that, among the forms equivalent to \(F\), one and only one satisfies them (whatever \(F\) may be). These inequalities are then the conditions for reduction.

In other words, to put it geometrically, let us consider the six coefficients of our quadratic form as the coordinates of a point in six-dimensional space. This space will be divided into two regions, \(R\) corresponding to definite forms and \(R'\) to indefinite forms. Our group \(G\) will be properly discontinuous in \(R\) and improperly discontinuous in \(R'\). We can therefore divide \(R\) into infinitely many subregions \(r_1\), \(r_2\), \(\ldots\), \emph{ad inf.;} the division will be such that the substitutions of \(G\) carry these subregions into one another. This subdivision will be entirely analogous to the subdivision of the plane, or part of the plane, into infinitely many curvilinear polygons in the theory of Fuchsian groups. The reduced forms for the group \(G\) will then be those that correspond to points inside the first subregion \(r_1\).

This definition of reduction under a group \(G\) is an immediate generalization of the definition of arithmetic reduction. In \NFolio{PO87}{414}the case of arithmetic reduction, in fact, \(G\) is none other than the \emph{arithmetic group}, made up of the linear substitutions with integer coefficients and determinant \(1\). We can then take as our conditions for reduction either those adopted by Mr. Selling or those of Messrs. Korkin and Zolotarev. But we could devise infinitely many others.

Another interesting special case is that in which \(G\) is a subgroup of finite index in the arithmetic group. Then any substitution in the arithmetic group can be written in one and only one way in the form
\[T_iS_k,\]
where \(T_i\) is a substitution in \(G\) and
\[S_1,\quad S_2,\quad \ldots,\quad S_n\]
are substitutions in the arithmetic group whose number \(n\) is precisely the index of the subgroup.

If \(F\) is then any definite form, its arithmetically reduced form will be written as
\[FT_iS_k,\]
and we can agree, in defining reduction under the group \(G\), to call \(FT_i\) its reduced form under that group.

None of this can be extended to the case of indefinite forms, for the groups it might be interesting to consider, and the arithmetic group in particular, are improperly discontinuous for these indefinite forms, that is, in the region we have called \(R'\).

But every number theorist knows the ingenious device by which M. Hermite, introducing continuous variables into number theory, was the first to triumph over this difficulty.

Alongside the indefinite form
\[\Phi=Y^2-XZ\]
let us consider the form
\[H=Y^2+\frac{X^2}{2}+\frac{Z^2}{2},\]
\NFolio{PO87}{415}which is definite. If \(T\) is a linear substitution and \(HT\) is a definite form reduced under the group \(G\), we will say that the substitution \(T\) is reduced under \(G\) and that the indefinite form \(\Phi T\) is also reduced under \(G\).

Here is how we can now find the reduced forms of an indefinite form
\[F=\Phi\tau.\]

We will also have
\[F=\Phi S\tau,\]
where \(S\) is any one of the substitutions
\[\begin{vmatrix} \delta^2 & -\delta\gamma & \gamma^2 \\ -2\delta\beta & \alpha\delta+\beta\gamma & -2\alpha\gamma \\ \beta^2 & -\alpha\beta & \alpha^2 \end{vmatrix},\]
and \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are any four real quantities such that:

This group of substitutions \(S\), which leave \(\Phi\) unchanged, will be called the \emph{reproductive group of} \(\Phi\).

Consider the definite form \(HS\tau\). From what precedes, there will always be a substitution \(T\) in the group \(G\) that reduces this definite quadratic form under the group \(G\). The form \(HS\tau T\) will then be reduced. The substitution \(S\tau T\) will be reduced, and the indefinite form
\[\Phi S\tau T=FT\]
will be reduced. The substitution \(T\) will then be one of the reducing substitutions for \(F\). Since there are infinitely many substitutions \(S\), the form \(F\) will in general admit infinitely many reducing substitutions.

It may happen that two reducing substitutions \(T\) and \(T'\) lead to the same reduced form, and that
\[FT=FT'.\]
In that case, \(T'T^{-1}\) is one of the substitutions in \(G\) that leave \(F\) unchanged.

Thus there may be only finitely many reduced forms, even though \NFolio{PO87}{416}there are infinitely many reducing substitutions. This happens, for example, if \(F\) has integer coefficients and \(G\) is the arithmetic group.

The same is true if the coefficients of \(F\) are integers and \(G\) is a subgroup of finite index in the arithmetic group.

I will call the group of linear substitutions of determinant \(+1\) that leave \(F\) unchanged the \emph{reproductive group of} \(F\). It will be the transform of the reproductive group of \(\Phi\) by the substitution \(\tau\), for every substitution that leaves \(F\) unchanged can be written in the form
\[\tau^{-1}S\tau,\]
with \(S\) leaving \(\Phi\) unchanged.

I will call the common group of \(G\) and the reproductive group of \(F\) the \emph{preserving subgroup} of \(G\) for \(F\). The transform of this subgroup by the substitution \(\tau^{-1}\) will be the \emph{transformed preserving group} relative to \(G\) and \(F\). It will be a subgroup of the reproductive group of \(\Phi\).

We saw in the preceding section that every substitution in the reproductive group of \(\Phi\) has a corresponding Fuchsian substitution \(s\). So the transformed preserving group relative to \(G\) and \(F\) will have a certain Fuchsian group corresponding to it, which I will call the \emph{Fuchsian group relative to \(G\) and to} \(F\).

We will adopt special names, for brevity, when \(G\) is the arithmetic group. The preserving subgroup will be called the \emph{principal group of} \(F\); the transformed preserving group will be called the \emph{principal transformed group of} \(F\); finally, the Fuchsian group relative to \(F\) and the arithmetic group will be called the \emph{principal Fuchsian group of} \(F\).

It follows that to study the principal group of \(F\), made up of the similar substitutions of \(F\), it is enough to study the principal Fuchsian group of \(F\).

We will adopt the following way of representing this geometrically.

We will consider a plane representing the complex variable \(z\). To the substitution \(S\) we will assign the substitution
\[s=\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right),\]
\NFolio{PO87}{417}which in turn we will represent by the point in the \(z\)-plane whose affix is
\[\frac{\alpha\sqrt{-1}+\beta}{\gamma\sqrt{-1}+\delta}.\]
This point lies in the half-plane situated above the axis of real quantities. Each substitution \(S\) will have a corresponding point in this half-plane, but each point in the half-plane will have infinitely many corresponding substitutions \(S\) belonging to the reproductive group of \(\Phi\).

We will take as given the group \(G\) and the transformation \(\tau\) that changes \(\Phi\) into \(F\).

Here, then, is how we will represent the reduction of \(F\) under \(G\) geometrically:

Each substitution \(S\), and consequently each definite quadratic form \(H\cdot S\), will have a corresponding point in our half-plane. I say now that each point in this half-plane, although it has infinitely many corresponding substitutions \(S\), will nevertheless have only one corresponding definite form \(H\cdot S\).

Indeed, let \(S\) and \(S'\) be two substitutions corresponding to the same point \(P\) in our half-plane. I say that
\[H\cdot S=HS',\]
that is,
\[H\cdot SS'^{-1}=H.\]

Indeed, the Fuchsian substitutions \(s\) and \(s'\), corresponding to \(S\) and \(S'\) respectively, both send the point \(\sqrt{-1}\) to the point \(P\). So the substitution \(ss'^{-1}\) will leave the point \(\sqrt{-1}\) unchanged.

We will conclude that the values of the four quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) corresponding to \(ss'^{-1}\), or equivalently to \(SS'^{-1}\), are
\[\alpha=\cos\varphi,\quad \beta=\sin\varphi,\quad \gamma=-\sin\varphi,\quad \delta=\cos\varphi,\]
where \(\varphi\) is any angle. From this we easily deduce that the substitution \NFolio{PO87}{418}\(SS'^{-1}\) is written as
\[\begin{vmatrix} \cos^2\varphi & +\frac{1}{2}\sin 2\varphi & \sin^2\varphi \\ -\sin 2\varphi & \cos 2\varphi & \sin 2\varphi \\ \sin^2\varphi & -\frac{1}{2}\sin 2\varphi & \cos^2\varphi \end{vmatrix},\]
and consequently that it leaves \(H\) unchanged. \Name{q. e. d.}

Each point in the half-plane therefore corresponds to just one form \(H\cdot S\), and consequently to just one form \(\Phi S\). Knowing the definite form \(HS\tau\), we will know the reducing substitution \(T\) that belongs to the group \(G\) and reduces \(HS\tau\) under \(G\).

In this way each point in the half-plane will correspond to one and only one reducing substitution. We can therefore subdivide this half-plane into infinitely many regions so that the reducing substitution is the same for every point in any one region.

This way of representing things geometrically is analogous, but not identical, to the one Mr. Selling used.

We saw that in some cases, although there are infinitely many reducing substitutions, there are only finitely many reduced forms. What happens then? Let \(f_1\), \(f_2\), \(\ldots\), \(f_n\) be our \(n\) reduced forms. We have subdivided the plane into infinitely many regions corresponding to the different reducing substitutions. Let \(r_{10}\), \(r_{11}\), \(r_{12}\), \(\ldots\), \(r_{1i}\) be infinitely many of these regions corresponding to the reduced form \(f_1\). They will be transforms of one another by the various substitutions of the Fuchsian group relative to \(F\) and \(G\). Similarly, let \(r_{20}\), \(r_{21}\), \(\ldots\), \(r_{2i}\) be the regions corresponding to the reduced form \(f_2\), \(\ldots\). Finally, let \(r_{n0}\), \(r_{n1}\), \(\ldots\) be the regions corresponding to the reduced form \(f_n\).

We may always suppose that the indices have been chosen so that \(r_{2i}\), \(\ldots\), \(r_{ni}\) are the transforms of \(r_{20}\), \(\ldots\), \(r_{n0}\) by the same substitution that changes \(r_{10}\) into \(r_{1i}\).

With that understood, let us combine \(r_{10}\), \(r_{20}\), \(\ldots\), \(r_{n0}\) into a single region \(R_0\), and likewise \(r_{1i}\), \(r_{2i}\), \(\ldots\), \(r_{ni}\) into a single region \(R_i\). The various regions \(R_i\) will be transforms of one another by the various substitutions of the Fuchsian group relative to \(F\) and \(G\).

It would be easy to turn these regions \(R_0\), \(\ldots\), \(R_i\), \(\ldots\) into \NFolio{PO87}{419}curvilinear polygons, as I explained in § V of my Mémoire sur les groupes fuchsiens (\emph{Acta math.}, vol. I).

Before I end this section, I must make one last remark. We have taken as given the substitution \(\tau\) that changes \(\Phi\) into \(F\). It is not enough, for this purpose, to specify \(F\). Indeed, this form can be derived from \(\Phi\) in infinitely many ways: we have not only
\[F=\Phi\tau\]
but also
\[F=\Phi\cdot S\cdot \tau,\]
with \(S\) any substitution in the reproductive group of \(\Phi\).

It is clear from the preceding definitions that the Fuchsian group relative to \(F\) and \(G\) will not be the same when we regard \(F\) as derived from \(\Phi\) by the substitution \(\tau\) as when we regard it as derived by the substitution \(S\tau\).

When necessary, to avoid any confusion, we will distinguish these two cases by speaking in the first of the Fuchsian group relative to \(G\) and \(F=\Phi\tau\), and in the second of the Fuchsian group relative to \(G\) and \(F=\Phi S\tau\).

The Fuchsian group relative to \(G\) and \(F=\Phi S\tau\) will be the transform of the Fuchsian group relative to \(G\) and \(F=\Phi\tau\) by the substitution \(s^{-1}\), where \(s\) is the Fuchsian substitution corresponding to \(S\) under our conventions. In particular, the principal Fuchsian group of \(F=\Phi S\tau\) will be the transform of the principal Fuchsian group of \(F=\Phi\tau\) by \(s^{-1}\).

\Head{\HeadMark{1-h106}{III. — Various Lemmas}III. --- Various Lemmas.}
\Name{Lemma I.} --- \emph{If \(g\) is a subgroup of finite index in \(G\), the Fuchsian group relative to \(g\) and \(F\) will be a subgroup of finite index in the Fuchsian group relative to \(G\) and \(F\).}

This follows from the lemmas proved at the end of § I and the definitions in § II.

\Name{Lemma II.} --- \emph{If \(G\) and \(G'\) are two commensurable groups, the} \NFolio{PO87}{420}\emph{Fuchsian groups of \(F\) relative to \(G\) and to \(G'\) are also commensurable.}

This lemma follows immediately from the preceding one and the definitions.

\Name{Lemma III.} --- \emph{Let \(F=\Phi\tau\); next let \(T'\) be a substitution in \(G\), and \(F'=\Phi\tau T'\) a form equivalent to \(F\) under the group \(G\). The two forms \(F\) and \(F'\) will have the same Fuchsian group relative to \(G\).}

Indeed, the preserving subgroup \(g'\) of \(G\) for \(F'\) will be the transform by the substitution \(T'\) of the preserving subgroup \(g\) of \(G\) for \(F\).

For if \(U\) is a substitution in the second subgroup \(g\), so that
\[F=FU,\]
we will have
\[F'=FT'=FUT'=F'T'^{-1}UT',\]
so that \(T'^{-1}UT'\) will belong to the first subgroup \(g'\).

The transformed preserving group of \(F\) will be the transform of \(g\) by \(\tau^{-1}\), and will therefore be
\[\tau g\tau^{-1}.\]

Similarly, the transformed preserving group of \(F'=\Phi\tau T'\) will be
\[\tau T'g'T'^{-1}\tau^{-1}.\]
But we have just seen that
\[g'=T'^{-1}gT'.\]
It follows that
\[\tau T'g'T'^{-1}\tau^{-1}=\tau g\tau^{-1},\]
so that the two transformed preserving groups coincide.

The two Fuchsian groups will therefore coincide as well.

\Right{\Name{c. q. f. d.}}
\NFolio{PO87}{421}In particular, if \(G\) is the arithmetic group, the Fuchsian group of \(F=\Phi\tau\) relative to a group commensurable with \(G\) will be commensurable with the principal Fuchsian group of \(F=\Phi\tau\).

If \(T'\) is a substitution with integer coefficients, the two equivalent forms \(F=\Phi\tau\) and \(F'=\Phi\tau T'\) will have the same principal Fuchsian group.

\Name{Lemma IV.} --- \emph{If \(G\) and \(G'\) are two commensurable groups, and \(S\) is a substitution in \(G'\), one of the integer powers of \(S\) (with exponent other than \(0\)) will belong to \(G\).}

Indeed, let \(g\) be the common group of \(G\) and \(G'\), and let \(n\) be the index of the subgroup \(g\) in \(G'\). This index is finite by hypothesis.

If we now pick \(n+1\) substitutions at random in \(G'\) (we may always suppose that they include the identity substitution \(1\)), we will always be able to find two among them, \(S_i\) and \(S_k\), such that
\[S_iS_k^{-1}\]
belongs to \(g\) and consequently to \(G\).

Take, for example,
\[S^0=1,\quad S,\quad S^2,\quad S^3,\quad \ldots,\quad S^n,\]
which all belong to the group \(G'\); then let
\[S_i=S^i,\quad S_k=S^k.\]

Then
\[S_iS_k^{-1}=S^{i-k}\]
will belong to \(G\). \Name{q. e. d.}

We will now study some of the subgroups of the arithmetic group. By definition, this group consists of all the substitutions
\[\begin{vmatrix} a_1 & a_2 & a_3 \\ b_1 & b_2 & b_3 \\ c_1 & c_2 & c_3 \end{vmatrix}\]
whose coefficients are integers and whose determinant is equal to \(1\).

\NFolio{PO87}{422}To define a subgroup of the arithmetic group, then, we must impose further conditions on the integer coefficients \(a\), \(b\), \(c\).

I will single out the \emph{congruence subgroups}, in which the nine coefficients \(a\), \(b\), \(c\) are required to satisfy certain congruences for a certain modulus \(q\), prime or composite.

\Name{Lemma V.} --- \emph{A congruence subgroup is always a subgroup of finite index in the arithmetic group.}

Indeed, let \(g\) be a subgroup defined by the \(k\) congruences
\[\EqKey{en-eq-129-1}P_1\equiv P_2\equiv\ldots\equiv P_k\equiv 0\quad \ModB{\mon{q}}, \tag{1}\]
where the \(P\) are polynomials in \(a\), \(b\), \(c\).

The congruences \Go{en-eq-129-1}{(1)} must be satisfied if we set
\[\EqKey{en-eq-130-2}\left\{\begin{aligned} & a_1\equiv b_2\equiv c_3\equiv 1, \\ & a_2\equiv a_3\equiv b_1\equiv b_3\equiv c_1\equiv c_2\equiv 0 \end{aligned}\right\}\quad \ModB{\mon{q}}; \tag{2}\]
indeed, the identity substitution
\[\begin{vmatrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & 0 & 1 \end{vmatrix}\]
must belong to \(g\).

Thus the subgroup \(g'\) defined by the congruences \Go{en-eq-130-2}{(2)} will be a subgroup of the group \(g\), which is itself a subgroup of the arithmetic group.

It is obvious that \(g'\) will be a subgroup of finite index in the arithmetic group. This index will certainly be less than \(q^9\) (it will come down to \(q^8\) if \(q\) is prime), since each of the nine coefficients \(a\), \(b\), \(c\) can take \(q\) values that are incongruent for the modulus \(q\).

So \emph{a fortiori} \(g\) will be a subgroup of finite index in the arithmetic group. \Name{q. e. d.}

Now consider a transformation \(T'\) with integer coefficients but with determinant equal to an integer \(\Delta\) greater than \(1\).

\NFolio{PO87}{423}Let \(G\) be the arithmetic group, \(G'\) its transform by \(T'\), and \(g\) the common group of \(G\) and \(G'\). I say that \(g\) will be a congruence subgroup.

Indeed, let
\[S=\begin{vmatrix} a_1 & a_2 & a_3 \\ b_1 & b_2 & b_3 \\ c_1 & c_2 & c_3 \end{vmatrix}\]
be a substitution with integer coefficients belonging to \(G\).

Let
\[T'=\begin{vmatrix} \alpha_1 & \alpha_2 & \alpha_3 \\ \beta_1 & \beta_2 & \beta_3 \\ \gamma_1 & \gamma_2 & \gamma_3 \end{vmatrix}\]
be the substitution defined above.

The transform of \(S\) by \(T'\) will be written as
\[T'^{-1}ST'=\begin{vmatrix} \frac{P_1}{\Delta} & \frac{P_2}{\Delta} & \frac{P_3}{\Delta} \\ \frac{P_4}{\Delta} & \frac{P_5}{\Delta} & \frac{P_6}{\Delta} \\ \frac{P_7}{\Delta} & \frac{P_8}{\Delta} & \frac{P_9}{\Delta} \end{vmatrix},\]
where the \(P\) are homogeneous polynomials of the first degree in \(a\), \(b\), and \(c\), and their coefficients depend on the \(\alpha\), \(\beta\), and \(\gamma\).

For this substitution to belong to \(g\), it is necessary and sufficient that its coefficients be integers, which is expressed by the nine congruences
\[P_i\equiv 0\quad \ModB{\mon{\Delta}}.\]

This shows that \(g\) is a congruence subgroup, from which the following lemma is easily deduced:

\Name{Lemma VI.} --- \emph{The arithmetic group is commensurable with its transform by a substitution with integer coefficients and determinant greater than \(1\).}

\NFolio{PO87}{424}Or, what amounts to the same thing,

\emph{The arithmetic group is commensurable with its transform by a substitution with rational coefficients.}

Now let \(T'\) be a substitution with rational coefficients. I will say that \emph{the form \(F\) is commensurable} with its transform \(FT'\) by the substitution \(T'\).

\Name{Lemma VII.} --- \emph{Consider two commensurable forms \(F\) and \(FT'\). The principal Fuchsian group of \(F=\Phi\tau\) will be commensurable with the principal Fuchsian group of \(FT'=\Phi\tau T'\).}

Indeed, the arithmetic group is commensurable with the group \(G\) that is its transform by \(T'^{-1}\).

Let \(g\) be the preserving subgroup of \(G\) for \(F\). It will be commensurable with the principal group of \(F\).

On the other hand, the principal group of \(FT'\) will be the transform of \(g\) by \(T'\).

The principal transformed group of \(F=\Phi\tau\) will be the transform by \(\tau^{-1}\) of the principal group of \(F\). The principal transformed group of \(FT'=\Phi\tau T'\) will be the transform by \((\tau T')^{-1}=T'^{-1}\tau^{-1}\) of the principal group of \(FT'\), and consequently the transform by \(\tau^{-1}\) of the group \(g\).

Now \(g\) and the principal group of \(F\) are commensurable.

So the principal transformed groups of \(F=\Phi\tau\) and \(FT'=\Phi\tau T'\) are commensurable as well.

So the principal Fuchsian groups of \(F=\Phi\tau\) and \(FT'=\Phi\tau T'\) are commensurable. \Name{q. e. d.}

\Head{\HeadMark{1-h153}{IV. — Rational Substitutions}IV. --- Rational Substitutions.}
We might ask which substitutions with rational coefficients leave a form \(F\) with integer coefficients unchanged or, in other words, what the rational similar transformations of \(F\) are. It is easy to foresee, moreover, that the group formed by these transformations will not be a discontinuous group.

\NFolio{PO87}{425}We can also see at once that from the rational similar substitutions of \(F\) we can deduce those of a form \(F'=FT'\) commensurable with \(F\). Indeed, the latter will be the transforms of the former by the transformation \(T'\).

Let us then find the rational similar substitutions of the form
\[F=Ax^2+A'y^2+A''z^2+2Byz+2B'xz+2B''xy.\]
We have
\[\begin{aligned} A(AA'-B''^2)F= & (AA'-B''^2)(Ax+B''y+B'z)^2 \\ & +[(AA'-B''^2)y+(AB-B''B')z]^2+A\Delta z^2, \end{aligned}\]
where \(\Delta\) denotes the discriminant of \(F\), so that, apart from a constant factor, the form \(F\) is commensurable with
\[F'=(AA'-B''^2)x^2+y^2+A\Delta z^2.\]

We are therefore left with studying the rational similar substitutions of forms such as
\[Ax^2+By^2+Cz^2,\]
or rather, since we are dealing with an indefinite form, and if we want to show the signs explicitly,
\[Ax^2+By^2-Cz^2.\]

We will first ask the following question:

\emph{Which rational substitutions leave both \(z\) and} \(Ax^2+By^2\) unchanged?

We must then find four rational numbers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) such that
\[A(\alpha x+\beta y)^2+B(\gamma x+\delta y)^2=Ax^2+By^2.\]

We will write the four numbers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) in the form
\[\alpha=\frac{\alpha_1}{\varepsilon},\quad \beta=\frac{\beta_1}{\varepsilon},\quad \gamma=\frac{\gamma_1}{\varepsilon},\quad \delta=\frac{\delta_1}{\varepsilon}.\]
\NFolio{PO87}{426}The numbers \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\delta_1\), \(\varepsilon\) may be integers or rational numbers, and we can always suppose that \(\alpha_1\), \(\gamma_1\), and \(\varepsilon\) are integers. We will then have
\[\begin{aligned} \alpha_1\delta_1-\beta_1\gamma_1 & =\varepsilon^2, \\ A\alpha_1^2+B\gamma_1^2 & =A\varepsilon^2, \\ A\alpha_1\beta_1+B\gamma_1\delta_1 & =0, \\ A\beta_1^2+B\delta_1^2 & =B\varepsilon^2. \end{aligned}\]

Suppose we have found three integers \(\alpha_1\), \(\gamma_1\), and \(\varepsilon\) that satisfy
\[A\alpha_1^2+B\gamma_1^2=A\varepsilon^2.\]
It will be enough to take
\[\beta_1=-\frac{B\gamma_1}{A},\quad \delta_1=\alpha_1\]
to satisfy the other three equations.

It remains, then, to solve the equation
\[B\gamma_1^2=A(\varepsilon-\alpha_1)(\varepsilon+\alpha_1).\]

We will therefore multiply \(B\) by any square \(\gamma_1^2\), but in such a way that \(B\gamma_1^2\) is divisible by \(A\) and is also odd or divisible by \(4\) (thus, if \(B\) is a multiple of \(4+2\), \(\gamma_1\) must be even; if \(A=A_1A_2^2\), with \(A_1\) divisible by no square, \(\gamma_1\) must be divisible by \(A_1A_2\)).

It will then be easy to split \(\frac{B\gamma_1^2}{A}\) into two factors, both even or both odd, \(\varepsilon-\alpha_1\) and \(\varepsilon+\alpha_1\), and to deduce from them two integer values for \(\varepsilon\) and \(\alpha_1\).

This, then, is how to form the rational similar substitutions of the binary form
\[Ax^2+By^2.\]

To study them more fully, we will suppose that \(A=1\). We can always make this assumption, for if we had \(A>1\), we would multiply the form by \(A\) and then change variables by setting \(Ax=x'\).

\NFolio{PO87}{427}Consider our rational substitution
\[\begin{vmatrix} \alpha & \beta \\ \gamma & \delta \end{vmatrix}=\begin{vmatrix} \frac{\alpha_1}{\varepsilon} & -\frac{B\gamma_1}{\varepsilon} \\ \frac{\gamma_1}{\varepsilon} & \frac{\alpha_1}{\varepsilon} \end{vmatrix}\]
and the corresponding Fuchsian substitution. The latter will obviously be an elliptic substitution that leaves a certain point in the plane unchanged. This point, which I call \(P\), is easily determined, and we find that it is the same for all rational substitutions of our form
\[x^2+By^2.\]

To specify an elliptic Fuchsian substitution, we need to give not only the point \(P\) that the substitution leaves unchanged, but also the angle of rotation \(\varphi\).

Here we have
\[\cos\varphi=\alpha=\frac{\alpha_1}{\varepsilon},\]
from which we deduce
\[\sin\varphi=\frac{\gamma_1\sqrt{B}}{\varepsilon}.\]
We will then have
\[(\alpha_1+\gamma_1\sqrt{-B})(\alpha_1-\gamma_1\sqrt{-B})=\varepsilon^2.\]

We must suppose that \(\alpha_1\), \(\gamma_1\), and \(\varepsilon\) are relatively prime, and consequently that \(\alpha_1\) and \(\gamma_1\) are relatively prime. The two complex numbers
\[\alpha_1+\gamma_1\sqrt{-B}\text{ and }\alpha_1-\gamma_1\sqrt{-B}\]
will then also be relatively prime, and we will have
\[\varepsilon=MN,\quad \alpha_1+\gamma_1\sqrt{-B}=M^2,\quad \alpha_1-\gamma_1\sqrt{-B}=N^2,\]
where \(M\) and \(N\) are two numbers, actual complex numbers or ideal numbers, conjugate to each other and also relatively prime.

\NFolio{PO87}{428}With this established, let us first see whether \(\varphi\) can be commensurable with \(2\pi\). If it could, we would find an integer \(m\) such that
\[(\alpha_1+\gamma_1\sqrt{-B})^m=\varepsilon^m,\]
or such that
\[M^m=N^m.\]
Since \(M\) and \(N\) are relatively prime, this equality is impossible. The only exception would be if \(\varepsilon\) were equal to \(1\) and \(\alpha_1+\gamma_1\sqrt{-B}\) were a complex unit.

But we must pay attention to the sense in which this word is to be understood. For the theory of ideal complex numbers to apply, we must take \(\sqrt{-B}\) as the basis of the system if \(+B\) (which in any case we will suppose is divisible by no square) is a multiple of \(4\) plus \(2\) or plus \(1\); we must instead take
\[\frac{1+\sqrt{-B}}{2}\]
if \(B\) is a multiple of \(4\) plus \(3\). In the latter case,
\[\frac{\alpha+\beta\sqrt{-B}}{2}\]
is considered a complex integer if \(\alpha+\beta\) is even (\emph{see} \Name{Dedekind}, \emph{Théorie des nombres entiers algébriques}, p. 91. Paris, Gauthier-Villars; 1877).

We then have the following complex units:
\[\pm 1,\quad \pm\sqrt{-1},\quad \frac{\pm 1\pm\sqrt{-3}}{2}.\]

We must therefore conclude from this discussion that the angle \(\varphi\) can be commensurable with \(2\pi\) only if it is equal to \(\pi\), to \(\pm\frac{\pi}{2}\), to \(\pm\frac{\pi}{3}\), or to \(\pm\frac{2\pi}{3}\).

We see, moreover, that the rational substitutions that reproduce both forms
\[z\text{ and }x^2+By^2\]
\NFolio{PO87}{429}correspond to the various complex integers formed with \(\sqrt{-B}\), and that their theory depends closely on that of these complex numbers and the corresponding ideals.

Here, then, is a first category of rational substitutions leaving the form
\[x^2+By^2-Cz^2.\]
unchanged.

Another category will consist of substitutions that leave both \(y\) and \(x^2-Cz^2\) unchanged (not to mention another category, which will likewise consist of substitutions that leave both \(x\) and \(By^2-Cz^2\) unchanged). These substitutions will correspond to the complex numbers formed with \(\sqrt{C}\), just as those in the first category corresponded to the complex numbers formed with \(\sqrt{-B}\). But the analogy between these three categories of rational substitutions is too obvious to dwell on.

I say now that every rational substitution can always be reduced to those we have just studied.

Indeed, let
\[S=\begin{vmatrix} a_1 & b_1 & c_1 \\ a_2 & b_2 & c_2 \\ a_3 & b_3 & c_3 \end{vmatrix}\]
be any rational substitution that leaves a certain quadratic form \(F\) with integer or commensurable coefficients unchanged. I will suppose, in addition, that this substitution is right in the sense given to the word in the first section of this paper.

We will then be able to find a linear form
\[\alpha_1x+\beta_1y+\gamma_1z\]
with integer coefficients that the substitution leaves unchanged.

We will then be able to find two more linear forms
\[\begin{aligned} & \alpha_2x+\beta_2y+\gamma_2z, \\ & \alpha_3x+\beta_3y+\gamma_3z \end{aligned}\]
\NFolio{PO87}{430}with integer coefficients and such that we can write
\[\begin{aligned} F= & A_1(\alpha_1x+\beta_1y+\gamma_1z)^2 \\ & +A_2(\alpha_2x+\beta_2y+\gamma_2z)^2 \\ & +A_3(\alpha_3x+\beta_3y+\gamma_3z)^2, \end{aligned}\]
where \(A_1\), \(A_2\), and \(A_3\) are commensurable quantities, positive or negative.

Let us now make a linear change of variables by setting
\[\begin{aligned} x' & =\alpha_1x+\beta_1y+\gamma_1z, \\ y' & =\alpha_2x+\beta_2y+\gamma_2z, \\ z' & =\alpha_3x+\beta_3y+\gamma_3z. \end{aligned}\]
We get
\[F=A_1x'^2+A_2y'^2+A_3z'^2,\]
so that if we use \(T\) to denote the linear substitution
\[\begin{vmatrix} \alpha_1 & \beta_1 & \gamma_1 \\ \alpha_2 & \beta_2 & \gamma_2 \\ \alpha_3 & \beta_3 & \gamma_3 \end{vmatrix},\]
we will have
\[FT^{-1}=A_1x^2+A_2y^2+A_3z^2.\]

The substitution
\[TST^{-1}\]
will be rational and will leave \(FT^{-1}\) unchanged. But more than that, it will leave \(x\) unchanged, and therefore also
\[A_2y^2+A_3z^2.\]

We are thus back to the preceding case.

To complete this theory, it might be appropriate to say a few words about rational left substitutions that leave a quadratic form unchanged. But I do not think I should dwell on them for now. I will merely point out that if \(S\) is a \NFolio{PO87}{431}rational left substitution leaving \(F\) unchanged, \(S^2\) will be a rational right substitution that likewise leaves \(F\) unchanged.

\Head{\HeadMark{1-h187}{V. — Calculation of Multipliers}V. --- Calculation of Multipliers.}
Let
\[S=\begin{vmatrix} a_1 & b_1 & c_1 \\ a_2 & b_2 & c_2 \\ a_3 & b_3 & c_3 \end{vmatrix}\]
be a linear substitution of determinant \(1\), and let
\[T^{-1}ST=\begin{vmatrix} a_1' & b_1' & c_1' \\ a_2' & b_2' & c_2' \\ a_3' & b_3' & c_3' \end{vmatrix}\]
be its transform by any linear substitution \(T\). We will have
\[a_1+b_2+c_3=a_1'+b_2'+c_3'.\]

In other words, the sum \(a_1+b_2+c_3\) will be an invariant. We can choose the substitution \(T\) so that \(T^{-1}ST\) has the canonical form
\[\begin{vmatrix} \lambda_1 & 0 & 0 \\ 0 & \lambda_2 & 0 \\ 0 & 0 & \lambda_3 \end{vmatrix}.\]

Then \(\lambda_1\), \(\lambda_2\), and \(\lambda_3\) will be the multipliers of the substitution \(S\); these multipliers will be the roots of the equation in \(\lambda\),
\[\begin{vmatrix} a_1-\lambda & b_1 & c_1 \\ a_2 & b_2-\lambda & c_2 \\ a_3 & b_3 & c_3-\lambda \end{vmatrix}=0,\]
and we will have
\[\lambda_1+\lambda_2+\lambda_3=a_1+b_2+c_3.\]

\NFolio{PO87}{432}If, in particular, \(S\) leaves a quadratic form unchanged and is a right substitution, one of the multipliers is equal to \(1\), and the product of the other two is also equal to \(1\).

Then let
\[\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right)\]
be the Fuchsian substitution corresponding to \(S\). The sum \(\alpha+\delta\) will be an invariant for this substitution, just as \(a_1+b_2+c_3\) was for \(S\), and we will also have
\[(\alpha+\delta)^2=a_1+b_2+c_3+1.\]

It follows that knowing \(\alpha+\delta\) is enough to determine the three multipliers, which must satisfy the cubic equation
\[\lambda^3-1-[(\alpha+\delta)^2-1](\lambda^2-\lambda)=0.\]

If \(S\) is a substitution with integer coefficients, the sum \(a_1+b_2+c_3\) must be an integer, and consequently \(\alpha+\delta\) must be the square root of an integer.

The sum \(\alpha+\delta\) will be called the \emph{invariant of the substitution} \(S\), and for brevity we will write it as \([S]\).

We will now take up the following problem:

\emph{We are given \([A]\), \([B]\), and the invariant \([AB]\) of the combination \(AB\) of the two substitutions \(A\) and \(B\). We are asked to calculate the invariant of any combination of these two substitutions}
\[A^mB^n,\quad A^mB^nA^p,\quad A^mB^nA^pB^q,\quad \ldots,\]
\emph{where \(m\), \(n\), \(p\), \(q\) are arbitrary positive or negative integers.}

First of all, it is obvious that two substitutions inverse to each other will have the same invariant. We will have
\[[A]=[A^{-1}],\quad [B]=[B^{-1}],\quad \ldots..\]

Moreover, a substitution will have the same invariant as its transform \NFolio{PO87}{433}by any substitution; thus
\[\begin{gathered}{} [A]=[B^{-1}AB], \\{} [A^mB^nA^pB^q]=[B^qA^mB^nA^p], \end{gathered}\]
and in particular
\[[BA]=[AB]=[A^{-1}B^{-1}]=[B^{-1}A^{-1}].\]

I will now look for a relation among
\[[A],\quad [B],\quad [AB]\text{ and }[AB^2].\]

By a suitable transformation we can always put the Fuchsian substitution corresponding to \(B\) in the form
\[\left[z, \frac{\lambda z}{\left(\frac{1}{\lambda}\right)}\right].\]

Next let
\[\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right)\]
be the Fuchsian substitution corresponding to \(A\). Then
\[\left(z, \frac{\alpha\lambda z+\beta\lambda}{\frac{\gamma}{\lambda}z+\frac{\delta}{\lambda}}\right)\text{ and }\left(z, \frac{\alpha\lambda^2z+\beta\lambda^2}{\frac{\gamma}{\lambda^2}z+\frac{\delta}{\lambda^2}}\right)\]
will be the Fuchsian substitutions corresponding to \(AB\) and \(AB^2\), respectively, so that
\[\begin{gathered} \left(\lambda+\frac{1}{\lambda}\right)=[B],\quad \alpha+\delta=[A], \\ \alpha\lambda+\frac{\delta}{\lambda}=[AB],\quad \alpha\lambda^2+\frac{\delta}{\lambda^2}=[AB^2]. \end{gathered}\]

By eliminating \(\alpha\), \(\delta\), and \(\lambda\), we easily deduce
\[[AB][B]=[A]+[AB^2].\]

\NFolio{PO87}{434}If we replace \(A\) by \(AB^n\) in the preceding formula, we get
\[[AB^{n+2}]=[AB^{n+1}][B]-[AB^n].\]
This is a recurrence formula that lets us calculate \([AB^n]\), where \(n\) is any positive or negative integer, when we know \([A]\), \([B]\), and \([AB]\).

So, knowing \([A]\), \([B]\), and \([AB]\), we can deduce \([AB^n]\) and consequently \([B^nA]\), since
\[[B^nA]=[AB^n].\]

We thus know
\[[B^nA],\quad [B^n]\text{ and }[A],\]
which lets us calculate \([B^nA^m]\), where \(m\) and \(n\) are any integers, by the recurrence formula
\[[B^nA^{m+2}]=[B^nA^{m+1}][A]-[B^nA^m].\]
We also have
\[[B^nA^m]=[A^mB^n]=[A^{m-p}B^nA^p]=[B^pA^mB^{n-p}],\]
which lets us calculate
\[[A^mB^nA^p]\text{ and }[B^mA^nB^p],\]
where \(m\), \(n\), \(p\) are any integers.

Let us now find
\[[A^mB^nA^pB^q],\]
where the four exponents are integers. We see, to begin with, that our recurrence formula will let us calculate this invariant for any \(q\), provided we know, in addition to \([B]\),
\[[A^mB^nA^p]\text{ and }[A^mB^nA^pB].\]

\NFolio{PO87}{435}The first of these two expressions is known from what precedes. It remains, then, to calculate
\[[A^mB^nA^pB]=[BA^mB^nA^p].\]

We would see in the same way that calculating
\[[BA^mB^nA^p]\]
reduces to calculating
\[[BA^mB^nA]=[ABA^mB^n],\]
which in turn reduces to calculating
\[[ABA^mB]=[BABA^m],\]
or ultimately to calculating
\[[BABA].\]
Now this last invariant is known, since it is that of \((BA)^2\) and we know that of \(BA\).

This is enough to show how we would calculate the invariant of any combination of the two substitutions \(A\) and \(B\).

Suppose now that \(A\) and \(B\) are substitutions with integer coefficients and determinant \(1\). The same will be true of all their combinations. Then, in the formula
\[[AB^2]+[A]=[AB][B],\]
the two terms on the left-hand side, as well as the single term on the right-hand side, must each be the square root of an integer.

But it is easy to see that if we have
\[\sqrt{\mu_1}+\sqrt{\mu_2}=\sqrt{\mu_3}\]
(where the \(\mu\) are integers), the three expressions
\[\sqrt{\mu_2\mu_3},\quad \sqrt{\mu_3\mu_1},\quad \sqrt{\mu_1\mu_2}\]
must be integers.

\NFolio{PO87}{436}It follows that the products
\[[A][AB^2],\quad [A][AB][B],\quad [AB^2][AB][B]\]
are integers.

It is easy to deduce that if \([A]\) is equal to a commensurable number times \(\sqrt{\alpha}\), and \([B]\) to a commensurable number times \(\sqrt{\beta}\), then \([AB]\) must be equal to a commensurable number times \(\sqrt{\alpha\beta}\), and \([AB^2]\) to a commensurable number times \(\sqrt{\alpha}\) or, what amounts to the same thing, to a commensurable number times \(\sqrt{\alpha\beta^2}\).

More generally, we will have
\[[A^mB^nA^pB^q]=\mu_1\sqrt{\alpha^{m+p}\beta^{n+q}}=\mu_2\sqrt{\alpha^h\beta^k},\]
where \(\mu_1\) and \(\mu_2\) are commensurable, and \(h\) and \(k\) are each equal to either \(0\) or \(1\), according to the parity of the two numbers \(m+p\) and \(n+q\), so that
\[h\equiv m+p,\quad k\equiv n+q\quad \ModB{\mon{2}}.\]

This can be stated another way.

Consider the group generated by the two linear substitutions \(A\) and \(B\). For all substitutions in this group to have invariants equal to the square root of an integer, it is necessary and sufficient that
\[[A]^2,\quad [B]^2\text{ and }[A][B][AB]\]
be integers.

We will now consider a group generated by three linear substitutions \(A\), \(B\), and \(C\). I say that we can use the recurrence relation proved above to calculate the invariants of all substitutions in this group from seven invariants
\[[A],\quad [B],\quad [C],\quad [AB],\quad [BC],\quad [CA],\quad [ABC].\]

To prove this, I first recall that this recurrence relation lets us calculate, with \(M\), \(N\), \(P\) any substitutions,
\[[MN^p]\]
\NFolio{PO87}{437}(where \(p\) is a positive or negative integer) when we know
\[[M],\quad [N]\text{ and }[MN],\]
or more generally calculate
\[[MN^pP]\]
when we know
\[[MP],\quad [N]\text{ and }[MNP].\]

Thus, knowing \([A]\), \([B]\), and \([AB]\), we can use it to calculate the invariants of all combinations of \(A\) and \(B\), or, using our seven invariants, to calculate those of all combinations of \(A\), \(B\), and \(C\) in which one of these three substitutions does not occur.

I say that we can find in the same way
\[[A^mB^nC^p].\]

Indeed, calculating this invariant reduces to calculating \([A^mB^n]\), which is known, and \([A^mB^nC]\). The latter reduces to \([A^mC]\), which is known, and to \([A^mBC]\). That in turn reduces to \([BC]\) and \([ABC]\), which are both assumed known.

Now consider any combination
\[[A^mB^nC^pB^qA^rC^sB^tC^u].\]

By the same procedure we can reduce the calculation of this invariant to that of
\[[ABCBACBC],\]
where the letters are the same and remain in the same order, but all the exponents have been reduced to one.

I say now that we can reduce the calculation of this invariant to that of
\[[ABC(AB)CBC],\]
where two of the letters have been interchanged.

\NFolio{PO87}{438}Indeed, our recurrence formula lets us reduce the calculation of
\[[ABC(BA)CBC]\]
to that of
\[[ABC\cdot CBC]\]
(which has fewer letters and which we can therefore suppose has already been calculated), and to that of
\[[ABC(BA)^{-1}CBC]=[ABCA^{-1}B^{-1}CBC].\]
On reducing the exponents to one, the latter becomes
\[[ABCABCBC].\]

It is clear that by suitably applying the two procedures that let us interchange any two letters and reduce the exponents to one, we will cut down the number of letters further and further until we are left with the known invariant \([ABC]\).

We will thus know the invariant of any substitution in the group.

We can conclude the following:

For all substitutions in the group to have the square root of an integer as their invariant (which necessarily happens when the substitutions \(A\), \(B\), \(C\) have integer coefficients), it is necessary and sufficient that
\[[A]^2\quad [B]^2,\quad [C]^2,\quad [A][B][AB],\quad [B][C][BC],\quad [C][A][CA]\]
and
\[[A][B][C][ABC]\]
be integers.

But our seven invariants are not themselves independent of one another. There is an algebraic relation between them.

This relation takes a more symmetric form when, instead of our seven invariants, we consider the following seven (which \NFolio{PO87}{439}in fact amounts to the same thing):
\[\begin{gathered}{} [A]=\alpha,\quad [B]=\beta,\quad [C]=\beta',\quad [C^{-1}B^{-1}]=\beta'', \\{} [BA]=\gamma,\quad [CA]=\gamma',\quad [C^{-1}B^{-1}A]=\gamma''. \end{gathered}\]

For brevity, I have represented the seven invariants by the letters \(\alpha\), \(\beta\), \(\gamma\).

The relation is then written as
\[\begin{aligned} & \alpha^2+\beta^2+\gamma^2+\beta'^2+\gamma'^2+\beta''^2+\gamma''^2-4 \\ & =\alpha\beta\gamma+\alpha\beta'\gamma'+\alpha\beta''\gamma''+\beta\gamma'\gamma''+\beta'\gamma\gamma''+\beta''\gamma\gamma' \\ & -\alpha\beta\beta'\gamma''-\alpha\beta\beta''\gamma'-\alpha\beta'\beta''\gamma+\alpha^2\beta\beta'\beta''-\beta\beta'\beta''. \end{aligned}\]

We reach a similar result for a group generated by four substitutions or by a larger number.

\emph{Let a group be generated by \(n\) substitutions}
\[A_1,\quad A_2,\quad \ldots,\quad A_n.\]

\emph{For all substitutions in the group to have the square root of an integer as their invariant, it is necessary and sufficient that}
\[[A_1]^2,\quad [A_2]^2,\quad \ldots,\quad [A_n]^2,\]
\emph{as well as all the combinations}
\[[A_1^{\varepsilon_1}A_2^{\varepsilon_2}A_3^{\varepsilon_3}\ldots A_n^{\varepsilon_n}][A_1]^{\varepsilon_1}[A_2]^{\varepsilon_2}\ldots[A_n]^{\varepsilon_n}\]
\emph{(where the exponents \(\varepsilon\) are equal to either \(0\) or \(1\)), be integers.}

\Head{\HeadMark{1-h238}{VI. — Reduction of Substitutions}VI. --- Reduction of Substitutions.}
Here is the question I intend to take up in this section.

Let \(S\) be a substitution with integer coefficients and determinant \(1\), and let \(T\) be another substitution with integer coefficients and determinant \(1\). \NFolio{PO87}{440}I will say that the substitution \(S\) and its transform
\[T^{-1}ST\]
are homologous and belong to the same class.

With that understood, among all the substitutions in a given class, one is simpler than all the others, and I will call it the \emph{reduced substitution}.

Given a substitution \(S\), we may ask how to find the reduced substitution in the same class or, in other words, how to \emph{reduce} the substitution \(S\).

We see at once, to begin with, that two homologous substitutions have the same multipliers. I will suppose, as I have done so far, that one multiplier is equal to \(1\), as is the product of the other two.

It follows that there will be a linear form
\[\lambda_1x+\lambda_2y+\lambda_3z\]
with relatively prime integer coefficients that the substitution leaves unchanged.

We can then form a linear substitution
\[T=\begin{vmatrix} \lambda_1 & \lambda_2 & \lambda_3 \\ \mu_1 & \mu_2 & \mu_3 \\ \nu_1 & \nu_2 & \nu_3 \end{vmatrix}\]
with integer coefficients and determinant \(1\).

The substitution \(TST^{-1}\), the transform of \(S\) by \(T^{-1}\), will then have the form
\[S'=\begin{vmatrix} 1 & 0 & 0 \\ b_1 & b_2 & b_3 \\ c_1 & c_2 & c_3 \end{vmatrix},\]
which gives us a first reduction.

Suppose first that \(b_1\) and \(c_1\) are zero and that the substitution \(S\) \NFolio{PO87}{441}is written as
\[S=\begin{vmatrix} 1 & 0 & 0 \\ 0 & a & b \\ 0 & c & d \end{vmatrix},\]
with the condition
\[ad-bc=1.\]

If we then transform \(S\) by a substitution \(T\) of the form
\[T=\begin{vmatrix} 1 & 0 & 0 \\ 0 & \lambda & \mu \\ 0 & \lambda' & \mu' \end{vmatrix},\]
with integer coefficients and determinant \(1\), the substitution \(S\) will retain the same form after this transformation.

Consider the binary quadratic form
\[\psi=c\xi^2+(d-a)\xi\eta-b\eta^2,\]
which is left unchanged by the linear substitution
\[\begin{vmatrix} a & b \\ c & d \end{vmatrix}.\]

What will become of this form when we replace \(S\) by its transform
\[T^{-1}ST?\]
?

Everything will happen just as if we had applied the substitution
\[\begin{vmatrix} \lambda & \mu \\ \lambda' & \mu' \end{vmatrix}.\]
to this form.

Hence the following conclusion:

For two substitutions
\[S=\begin{vmatrix} 1 & 0 & 0 \\ 0 & a & b \\ 0 & c & d \end{vmatrix},\quad S'=\begin{vmatrix} 1 & 0 & 0 \\ 0 & a' & b' \\ 0 & c' & d' \end{vmatrix}\]
\NFolio{PO87}{442}to belong to the same class, it is necessary and sufficient that the two forms
\[c\xi^2+(d-a)\xi\eta-b\eta^2\]
and
\[c'\xi^2+(d'-a')\xi\eta-b'\eta^2\]
be equivalent.

We are thus led to say by definition that the substitution \(S\) is reduced when the form \(\psi\) is itself reduced.

The sum of the multipliers of \(S\) is
\[a+d+1,\]
and its invariant is
\[\sqrt{a+d+2}.\]

The substitution is elliptic if
\[(a+d)^2<4,\quad \text{hence}\quad (a+d)=0,\quad (a+d)=\pm 1,\]
parabolic if
\[(a+d)^2=4,\quad \text{hence}\quad a+d=\pm 2,\]
and hyperbolic if
\[(a+d)^2>4.\]

The form \(2\psi\) has discriminant
\[(d-a)^2+4bc=(a+d)^2-4.\]

It follows that the discriminant of \(\psi\) is a function of the invariant of \(S\), and consequently that \emph{the substitutions \(S\) with a given invariant fall into a finite number of classes.}

The substitution \(S\) will be elliptic if \(\psi\) is definite. The conditions for reduction can then be written as
\[|d-a|<|b|<|c|.\]
Moreover, \(b\) and \(c\) will always have opposite signs.

\NFolio{PO87}{443}The substitution \(S\) will be hyperbolic if \(\psi\) is indefinite. In that case each class of substitutions will contain several reduced substitutions, as happens for indefinite forms.

We will then take as the sole condition for reduction that \(b\) and \(c\) have the same sign.

Finally, the substitution \(S\) will be parabolic if \(\psi\) reduces to a perfect square. We will say that \(\psi\) is reduced if it is written as \(\psi=c\xi^2\), so that the conditions for reducing \(S\) are expressed as follows:
\[b=0,\quad \text{hence}\quad a=d=\pm 1.\]

Let us now list the reduced elliptic substitutions.

For \(a+d=0\), the discriminant of \(2\psi\) is equal to \(-4\), and that of \(\psi\) to \(-1\). So if \(\psi\) is a reduced form, we have
\[\psi=\xi^2+\eta^2.\]

The reduced substitution \(S\) is then written as
\[S_1=\begin{vmatrix} 1 & 0 & 0 \\ 0 & 0 & -1 \\ 0 & 1 & 0 \end{vmatrix}.\]

For \(a+d=1\), the discriminant of \(2\psi\) is equal to \(-3\), and this form \(2\psi\) is improperly primitive. If \(2\psi\) is reduced, we then have
\[\psi=\xi^2+\xi\eta+\eta^2,\]
so that for \(S\) we find
\[S_2=\begin{vmatrix} 1 & 0 & 0 \\ 0 & 0 & -1 \\ 0 & 1 & 1 \end{vmatrix}.\]

For \(a+d=-1\), we again find
\[\psi=\xi^2+\xi\eta+\eta^2,\]
\NFolio{PO87}{444}which gives
\[S_3=\begin{vmatrix} 1 & 0 & 0 \\ 0 & -1 & -1 \\ 0 & 1 & 0 \end{vmatrix}.\]

We will also class the following substitution among the elliptic substitutions:
\[S_4=\begin{vmatrix} 1 & 0 & 0 \\ 0 & -1 & 0 \\ 0 & 0 & -1 \end{vmatrix}.\]
Its form \(\psi\) is identically zero and can be regarded as neither definite nor indefinite.

There will thus be four classes of elliptic substitutions in all.

We note that the substitution \(S_3\) is none other than the square of the substitution \(S_2\).

As for the reduced parabolic substitutions, they will be written either as
\[S_5=\begin{vmatrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & c & 1 \end{vmatrix}\]
or as
\[S_6=\begin{vmatrix} 1 & 0 & 0 \\ 0 & -1 & 0 \\ 0 & c & -1 \end{vmatrix},\]
where \(c\) is any integer.

Let us no longer suppose that \(b_1\) and \(c_1\) are zero, and let us write our substitution \(S\) in the following form:
\[\begin{vmatrix} 1 & 0 & 0 \\ b_1 & a & b \\ c_1 & c & d \end{vmatrix},\]
\NFolio{PO87}{445}with the condition
\[ad-bc=1.\]

We can suppose that the reduction has been carried out as if \(b_1\) and \(c_1\) were zero, and consequently that we have
\[\EqKey{en-eq-273-1}|d-a|<|b|<|c| \tag{1}\]
or
\[\EqKey{en-eq-273-2}d=a=-1,\quad b=c=0 \tag{2}\]
if the substitution is elliptic,
\[\EqKey{en-eq-273-3}bc>0 \tag{3}\]
if it is hyperbolic, and
\[\EqKey{en-eq-273-4}b=0 \tag{4}\]
if it is parabolic.

We now have to reduce the coefficients \(b_1\) and \(c_1\) as far as possible.

To do so, let us write the equations defining the substitution \(S\) as follows:
\[\begin{aligned} x'&=x, \\ y'&=b_1x+ay+bz, \\ z'&=c_1x+cy+dz. \end{aligned}\]

Next set
\[y=y_1+\alpha x,\quad z=z_1+\beta x,\]
so that
\[y'=y_1'+\alpha x',\quad z'=z_1'+\beta x'.\]

The last two equations will then be written as
\[\begin{aligned} y_1'&=x[b_1+(a-1)\alpha+b\beta]+ay_1+bz_1, \\ z_1'&=x[c_1+c\alpha+(d-1)\beta]+cy_1+dz_1. \end{aligned}\]

\NFolio{PO87}{446}In other words, this transformation has not changed the coefficients of the substitution \(S\), except that \(b_1\) and \(c_1\) have become
\[\begin{gathered} b_1+(a-1)\alpha+b\beta, \\ c_1+c\alpha+(d-1)\beta. \end{gathered}\]

The problem is to determine the integers \(\alpha\) and \(\beta\) so as to make \(b_1\) and \(c_1\) as small as possible. I will say that two systems of numbers \((b_1, c_1)\) and \((b_1', c_1')\) belong to the same class if we can find two integers \(\alpha\) and \(\beta\) such that
\[\begin{aligned} b_1'&=b_1+(a-1)\alpha+b\beta, \\ c_1'&=c_1+c\alpha+(d-1)\beta. \end{aligned}\]

The number of classes into which the systems \((b_1, c_1)\) fall is then equal to
\[\begin{vmatrix} (a-1) & b \\ c & (d-1) \end{vmatrix}=|2-a-d|.\]

Among the systems \((b_1, c_1)\) in any one class, one will be regarded as simpler than all the others and will be called a reduced system; the number of reduced systems is finite.

Thus for a substitution
\[\begin{vmatrix} 1 & 0 & 0 \\ b_1 & a & b \\ c_1 & c & d \end{vmatrix}\]
to be reduced, not only must the four integers \(a\), \(b\), \(c\), \(d\) satisfy conditions \Go{en-eq-273-1}{(1)}, \Go{en-eq-273-2}{(2)}, \Go{en-eq-273-3}{(3)}, or \Go{en-eq-273-4}{(4)} stated above, but the system \((b_1, c_1)\) must also be reduced.

We saw above that if \(b_1\) and \(c_1\) are zero, the substitutions \(S\) with a given invariant fall into a finite number of classes. From what precedes, this is still true if \(b_1\) and \(c_1\) are not zero.

\NFolio{PO87}{447}Let us return to the case of elliptic substitutions and try to determine the reduced systems \((b_1, c_1)\). There are four cases to consider, since the elliptic substitutions fall into four classes when \(b_1=c_1=0\).

\emph{First case:}
\[a=d=0,\quad b=-1,\quad c=1;\]
\(2-a-d=2\); there are two reduced systems
\[b_1=c_1=0,\quad b_1=1,\quad c_1=0.\]

\emph{Second case:}
\[a=0,\quad c=d=1,\quad b=-1;\]
\(2-a-d=1\); there is only one reduced system
\[b_1=c_1=0.\]

\emph{Third case:}
\[a=b=-1,\quad c=1,\quad d=0;\]
\(2-a-d=3\); there are three reduced systems
\[b_1=0,\quad c_1=0,\quad b_1=1,\quad c_1=0,\quad b_1=2,\quad c_1=0.\]

\emph{Fourth case:}
\[a=d=-1,\quad b=c=0;\]
\(2-a-d=4\); there are four reduced systems
\[b_1=0 \text{ or } 1,\quad c_1=0 \text{ or } 1.\]

But if we notice that applying a linear transformation to \(y\) and \(z\) applies the same transformation to \(b_1\) and \(c_1\) without changing the other coefficients of \(S\), we will see that these four systems can be reduced to two.

\NFolio{PO87}{448}There are thus eight reduced elliptic substitutions, which I will list:
\[\begin{aligned} S_1&=\begin{vmatrix} 1 & 0 & 0 \\ 0 & 0 & -1 \\ 0 & 1 & 0 \end{vmatrix}, & S_1'&=\begin{vmatrix} 1 & 0 & 0 \\ 1 & 0 & -1 \\ 0 & 1 & 0 \end{vmatrix}, \\ S_2&=\begin{vmatrix} 1 & 0 & 0 \\ 0 & 0 & -1 \\ 0 & 1 & 1 \end{vmatrix}, & S_3&=\begin{vmatrix} 1 & 0 & 0 \\ 0 & -1 & -1 \\ 0 & 1 & 0 \end{vmatrix}, \\ S_3'&=\begin{vmatrix} 1 & 0 & 0 \\ 1 & -1 & -1 \\ 0 & 1 & 0 \end{vmatrix}, & S_3''&=\begin{vmatrix} 1 & 0 & 0 \\ 2 & -1 & -1 \\ 0 & 1 & 0 \end{vmatrix}, \\ S_4&=\begin{vmatrix} 1 & 0 & 0 \\ 0 & -1 & 0 \\ 0 & 0 & -1 \end{vmatrix}, & S_4'&=\begin{vmatrix} 1 & 0 & 0 \\ 1 & -1 & 0 \\ 1 & 0 & -1 \end{vmatrix}. \end{aligned}\]

We can make a similar classification for the parabolic substitutions, but the number of classes is infinite. We must first consider the case in which all three multipliers are equal to 1. We then find that the substitution must have the form
\[S_5'=\begin{vmatrix} 1 & 0 & 0 \\ a & 1 & 0 \\ b & c & 1 \end{vmatrix}.\]

The transformations we can make cannot change the value of \(a\) or of \(c\). The only reduction possible is to make \(b\) less than the greatest common divisor of \(a\) and \(c\) (and consequently zero if \(a\) and \(c\) are relatively prime); we can also suppose that \(c\) is not zero.

We will next consider the case in which two of the multipliers are equal to \(-1\). We then have
\[a=d=-1,\quad 2-a-d=4.\]

\NFolio{PO87}{449}Thus we have four reduced systems \((b_1, c_1)\) and four reduced substitutions
\[\begin{aligned} S_6&=\begin{vmatrix} 1 & 0 & 0 \\ 0 & -1 & 0 \\ 0 & c & -1 \end{vmatrix}, & S_6'&=\begin{vmatrix} 1 & 0 & 0 \\ 0 & -1 & 0 \\ 1 & c & -1 \end{vmatrix}, \\ S_6''&=\begin{vmatrix} 1 & 0 & 0 \\ 1 & -1 & 0 \\ 0 & c & -1 \end{vmatrix}, & S_6'''&=\begin{vmatrix} 1 & 0 & 0 \\ 1 & -1 & 0 \\ 1 & c & -1 \end{vmatrix}. \end{aligned}\]

\Head{\HeadMark{1-h295}{VII. — Elliptic Substitutions}VII. --- Elliptic Substitutions.}
In this section we will look for the condition under which a quadratic form admits an elliptic similar substitution, and first for the forms left unchanged by the eight reduced substitutions \(S_1\), \(S_1'\), \(S_2\), \(S_3\), \(S_3'\), \(S_3''\), \(S_4\), and \(S_4'\) defined in the preceding section.

These various substitutions satisfy the following relations:
\[\begin{aligned} &S_1^2=S_4, & &S_1'^2=S_4', & &S_4^2=1, & &S_4'^2=1, & &S_2^2=S_3, \\ &S_2^3=S_4, & &S_3^3=1, & &S_3'^3=1, & &S_3''^3=1 & &S_2^6=1. \end{aligned}\]

With that established, we will solve the following problems in turn:

1° \emph{Forms left unchanged by \(S_4\).} --- They are the forms
\[Ax^2+A'y^2+2Byz+A''z^2;\]

2° \emph{Forms left unchanged by \(S_4'\).} --- They are the forms
\[Ax^2+A'y^2+2Byz+A''z^2-(A'+B)xy-(A''+B)xz,\]
where we must have
\[A'\equiv A''\equiv B\quad \ModB{\mon{2}}.\]

3° \emph{Forms left unchanged by \(S_1\) and consequently by \(S_4\).} --- They are the forms
\[Ax^2+A'(y^2+z^2).\]

\NFolio{PO87}{450}4° \emph{Forms left unchanged by \(S_1'\) and consequently by \(S_4'\).} --- They are the forms
\[Ax^2+A'(y^2+z^2-xy-xz),\]
where \(A'\) must be even.

5° \emph{Forms left unchanged by \(S_2\) and consequently by \(S_3\) and by \(S_4\).} --- They are the forms
\[Ax^2+A'(y^2+yz+z^2),\]
where \(A'\) must be even.

There is, moreover, no other form left unchanged by \(S_3\).

6° \emph{Forms left unchanged by \(S_3'\).} --- They are the forms
\[Ax^2+A'(y^2+yz+z^2-xy-xz),\]
where \(A'\) is even.

7° \emph{Forms left unchanged by \(S_3''\).} --- They are the forms
\[Ax^2+A'(y^2+yz+z^2-2xy-2xz),\]
where \(A'\) is even.

We will now see whether a given quadratic form admits an elliptic substitution. For this it is obviously necessary and sufficient that it be equivalent to one of the seven forms I have just listed.

I say first that we will be able to tell whether this is so in a limited number of trials.

Indeed, let us begin with the first form
\[Ax^2+A'y^2+2Byz+A''z^2.\]

Its determinant is
\[A(A'A''-B^2).\]

So we will split the discriminant \(\Delta\) of the given form into two factors
\[\Delta=AD,\]
which can be done in only a limited number of ways. We will \NFolio{PO87}{451}then construct a \emph{reduced} binary form
\[A'y^2+2Byz+A''z^2\]
of determinant \(D\), which again can be done in only a limited number of ways. All that remains is to see whether the form
\[Ax^2+A'y^2+2Byz+A''z^2\]
constructed in this way is equivalent to the given form.

The same method applies without change to the third and fifth forms
\[Ax^2+A'(y^2+z^2) \text{ and } Ax^2+A'(y^2+yz+z^2).\]

But the number of trials is still more limited. The determinant of the third form is equal to \(AA'^2\) and that of the fifth to \(3AB^2\) (on setting \(A'=2B\)), so that a form can admit a similar substitution equivalent to \(S_2\) only if its discriminant is divisible by 3.

For the second form
\[Ax^2+A'y^2+2Byz+A''z^2-(A'+B)xy-(A''+B)xz,\]
which can be written as
\[\EqKey{en-eq-314-1}Ax^2-(2B''+B)y^2+2Byz-(2B'+B)z^2+2B''xy+2B'xz, \tag{1}\]
the number of trials is again limited. Indeed, its determinant is written as
\[(2A+B'+B'')(2B'B''+BB'+BB'').\]
So we will split the determinant \(\Delta\) into two factors
\[\Delta=CD.\]
Then \(2D\) denotes the determinant of the binary form
\[-(2B''+B)y^2+2Byz-(2B'+B)z^2.\]
\NFolio{PO87}{452}The binary forms we might have to try thus fall into a finite number of classes.

If we apply a linear transformation of determinant 2 to form \Go{en-eq-314-1}{(1)} by setting
\[y=y_1+x_1,\quad z=z_1+x_1,\quad x=2x_1,\]
it will become
\[\EqKey{en-eq-315-2}(4A+2B'+2B'')x_1^2-(2B''+B)y_1^2+2By_1z_1-(2B'+B)z_1^2. \tag{2}\]
We can also suppose that the binary form
\[(2B''+B)y^2-2Byz+(2B'+B)z^2 \tag{3}\]
has been reduced as far as possible by a substitution on \(y\) and \(z\) alone.

If \(B\) is even, we can apply any linear substitution to this binary form without losing its distinguishing property, namely that the coefficients of \(y^2\), \(z^2\), and \(2yz\) have the same parity.

We can therefore always suppose that this form is reduced in the ordinary sense of the word, that is, if we suppose it definite, that we have
\[|2B|<|2B''+B|<|2B'+B|.\]
We will thus be able to construct only finitely many forms \Go{en-eq-315-2}{(2)}, and consequently only finitely many forms \Go{en-eq-314-1}{(1)}, satisfying all the conditions
\[\begin{gathered} \Delta=(2A+B'+B'')(2B'B''+BB'+BB''), \\ B\equiv 0\quad \ModB{\mon{2}},\quad |2B|<|2B''+B|<|2B'+B|. \end{gathered}\]

So we will have only a limited number of trials to make to tell whether one of these forms is equivalent to the given form.

Suppose now that \(B\) is odd. For our binary form
\[\EqKey{en-eq-319-3}(2B''+B)y^2-2Byz+(2B'+B)z^2, \tag{3}\]
\NFolio{PO87}{453}we cannot use just any linear substitution without losing the property that the three coefficients of \(y^2\), \(2yz\), and \(z^2\) are all odd. For a substitution
\[\begin{vmatrix} \alpha & \beta \\ \gamma & \delta \end{vmatrix}\]
to preserve this property, we must have
\[\begin{vmatrix} \alpha & \beta \\ \gamma & \delta \end{vmatrix}\equiv\begin{vmatrix} 1 & 0 \\ 0 & 1 \end{vmatrix} \text{ or } \equiv\begin{vmatrix} 0 & 1 \\ 1 & 0 \end{vmatrix}\quad \ModB{\mon{2}}.\]

The substitutions that satisfy one of these two conditions form a group \(G\) that is a congruence subgroup of the arithmetic group.

Here, then, we can no longer suppose that form \Go{en-eq-319-3}{(3)} is reduced in the ordinary sense of the word, that is, under the arithmetic group, but only that it is reduced under the group \(G\).

It is easy to see that the conditions for reduction are then written as
\[|B|<|2B''+B|<|2B'+B|.\]

Obviously we will be able to find only a limited number of forms \Go{en-eq-315-2}{(2)} or \Go{en-eq-314-1}{(1)} satisfying all the conditions
\[\begin{gathered} \Delta=(2A+B'+B'')(2B'B''+BB'+BB''), \\ B\equiv 1\quad \ModB{\mon{2}},\quad |B|<|2B''+B|<|2B'+B|. \end{gathered}\]

So again we will have only a limited number of trials to make to tell whether one of these forms is equivalent to the given form.

What I have just said applies without change to the form
\[Ax^2+A'(y^2+z^2-xy-xz)\]
that can be reproduced by \(S_1'\).

It remains to see how we can tell whether a given form can be reproduced by a substitution homologous \NFolio{PO87}{454}to \(S_3'\) or to \(S_3''\), that is, whether it is equivalent to one of the forms
\[\EqKey{en-eq-326-4}Ax^2+2B(y^2+yz+z^2-\beta xy-\beta xz), \tag{4}\]
where \(\beta=1\) or 2.

I will first call attention to the effect on this form of the following substitution of determinant 3:
\[x=3x_1,\quad y=y_1+\beta x_1,\quad z=z_1+\beta x_1.\]

The form becomes
\[(9A-6B\beta^2)x_1^2+2B(y_1^2+y_1z_1+z_1^2).\]

The determinant of form \Go{en-eq-326-4}{(4)}, moreover, is equal to
\[3AB^2-2B^3\beta^2,\]
that is, to
\[3AB^2-2B^3 \text{ or } 3AB^2-8B^3,\]
depending on whether \(\beta\) is equal to 1 or 2.

It is clear that there are only finitely many ways to find two integers \(A\) and \(B\) satisfying one of the two conditions
\[3AB^2-2B^3=\Delta \text{ or } 3AB^2-8B^3=\Delta.\]

So it will take only a limited number of trials to tell whether a given form of determinant \(\Delta\) is equivalent to one of the forms \Go{en-eq-326-4}{(4)}.

Thus, in every possible case, the number of trials is limited, and it can be reduced still further by taking orders and genera into account.

It is clear from what precedes, and there is no need to dwell on it, that not all forms will admit an elliptic similar substitution.

But on the other hand, we see at once that a quadratic form \NFolio{PO87}{455}\(F\), whatever it may be, is always commensurable with a form that admits an elliptic similar substitution. Indeed, whatever the form \(F\) may be, we can always find a substitution \(T'\) with commensurable coefficients such that
\[FT'=Ax^2+By^2+Cz^2.\]
This form \(FT'\), commensurable with \(F\), admits the elliptic substitution \(S_4\).

Let us now look for the forms that admit one of the parabolic substitutions \(S_5'\), \(S_6\), \(S_6'\) \(S_6''\) and \(S_6'''\).

First, the only forms reproduced by one of the four substitutions \(S_6\), \(S_6'\), \(S_6''\), and \(S_6'''\) have discriminant zero. We must therefore set them aside and consider only the forms reproduced by
\[S_5'=\begin{vmatrix} 1 & 0 & 0 \\ a & 1 & 0 \\ b & c & 1 \end{vmatrix}.\]
These forms can be written as
\[\EqKey{en-eq-336-5}Ax^2+A'y^2+2B'xz+2B''xy \tag{5}\]
with the conditions
\[A'a^2+2B'b+2B''a=A'a+B'c=0.\]

For a quadratic form to admit a parabolic substitution, it is necessary and sufficient that it be equivalent to form \Go{en-eq-336-5}{(5)} or, in other words, that it be able to represent 0, in accordance with the conditions in § CCXCIX of the \emph{Disquisitiones arithmeticæ}.

This agrees with a result already obtained by Mr. Selling.

\Head{\HeadMark{1-h339}{VIII. — Summary}VIII. --- Summary.}
We can now sum up the results we have reached, still very incomplete, as follows.

\NFolio{PO87}{456}The group of substitutions with integer coefficients that leave a given quadratic form \(F\) unchanged always has a corresponding Fuchsian group that determines it completely.

The forms \(F\) can first be divided into four categories:

1° Those that admit neither elliptic nor parabolic substitutions;

2° Those that admit elliptic substitutions but no parabolic substitutions;

3° Those that admit parabolic substitutions but no elliptic substitutions;

4° Those that admit both elliptic and parabolic substitutions.

We saw in the preceding section how a limited number of trials is enough to tell which of these four categories a given form belongs to.

If the form \(F\) is in the first or second category, its principal Fuchsian group will be of the first family; if \(F\) is in the third category, its Fuchsian group is of the second family; if \(F\) is in the fourth category, its Fuchsian group is of the sixth family.

If the form \(F\) is in the first category, the generating polygon of its Fuchsian group has \(4p\) sides, with opposite sides conjugate. The \(4p\) vertices form a single cycle, and the sum of the angles is equal to \(2\pi\).

If \(F\) is in the second category, the vertices of the generating polygon may form several cycles. (I should add that most often they form only one, and that there will be several cycles only in exceptional cases.) To find how many cycles these vertices form, we construct the forms
\[Ax^2+A'y^2+A''z^2+2Byz\]
(with the binary form \(A'y^2+A''z^2+2Byz\) reduced), or else the forms \Go{en-eq-314-1}{(1)} and \Go{en-eq-326-4}{(4)} of the preceding section. If the form \(F\) is equivalent to \(n\) of the forms constructed in this way, the vertices of the generating polygon will form \(n\) cycles.

\NFolio{PO87}{457}The sum of the angles in any one of these cycles will be equal to \(\pi\), \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), or \(\frac{2\pi}{3}\). If \(F\) is equivalent to a form left unchanged by \(S_4\) or \(S_4'\), the sum of the angles in the corresponding cycle will be \(\pi\); if \(F\) is equivalent to a form left unchanged by \(S_1\) or \(S_1'\), the sum of the angles in the corresponding cycle will be \(\frac{\pi}{2}\); if \(F\) is equivalent to a form left unchanged by \(S_2\), the sum of the angles in the corresponding cycle will be \(\frac{\pi}{3}\); if, finally, \(F\) is equivalent to a form left unchanged by \(S_3'\) or \(S_3''\), the sum of the angles in the corresponding cycle will be \(\frac{2\pi}{3}\).

If \(F\) is in the third category, the vertices of the generating polygon all lie on the fundamental circle and form one or more cycles (in general only one) whose angle sums are zero.

If \(F\) is in the fourth category, some vertices of the generating polygon lie on the fundamental circle and others inside it, and they form several cycles whose angle sums can be 0, \(\pi\), \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), or \(\frac{2\pi}{3}\).

We have also met with other properties of the principal Fuchsian group of a form \(F\). First, the multipliers of the various substitutions must satisfy the conditions set out in § V. Second, this Fuchsian group must be commensurable with its transforms by infinitely many substitutions, corresponding to the fractional substitutions studied in § IV.

It remains for me to speak of left substitutions.

In the theory of Fuchsian groups, we divide the fundamental circle into infinitely many polygons that are equal from the pseudogeometric point of view; their angles are equal in the ordinary sense of the word, and their sides are equal in our special sense, that is, they have the same \(L\).

Take a circle intersecting the fundamental circle at right angles, and suppose we transform one of our polygons \(R\) by inversion (by reciprocal radius vectors) in this circle. We then say, from the pseudogeometric point of view, that the polygon \(R\) and its transform \(R'\) are symmetric about this circle. The two polygons will have the same angles and the same \NFolio{PO87}{458}sides (in our special sense), but corresponding elements will be arranged in reverse order.

If we then take a polygon \(R''\) equal to \(R'\) from the pseudogeometric point of view, the two polygons \(R\) and \(R''\) will likewise have equal corresponding elements, but arranged in reverse order. We then say that they are symmetric in size, but not in position.

If the form \(F\) admits a left substitution, we can divide the fundamental circle into infinitely many curvilinear polygons. Any two of these polygons are equal or symmetric (in size) from the pseudogeometric point of view. Two adjacent polygons are always symmetric, and the union of these two adjacent symmetric polygons makes up the generating polygon of the Fuchsian group formed by considering only right substitutions.

The substitution
\[S_4=\begin{vmatrix} 1 & 0 & 0 \\ 0 & -1 & 0 \\ 0 & 0 & -1 \end{vmatrix}\]
can be treated as right or left as we choose, since one of its multipliers is equal to \(+1\), and two to \(-1\).

We saw that to tell whether the form \(F\) is left unchanged by a substitution homologous to \(S_4\), we need only ask whether it is equivalent to a form such as
\[Ax^2+A'y^2+2Byz+A''z^2.\]
But there are two cases to distinguish: either the binary form
\[A'y^2+2Byz+A''z^2\]
is definite, in which case we will regard the substitution \(S_4\) as right and elliptic, or this binary form is indefinite, in which case we will regard \(S_4\) as a left substitution.

We can now see what I mean when I say that \(F\) is left unchanged by a left substitution of the same class as \(S_4\). If this happens, the generating polygon can be divided \NFolio{PO87}{459}into two adjacent polygons symmetric to one another not only in size but also in position, with the common side serving as the axis of symmetry.

The results I have just set out plainly need to be completed. The new properties of the groups we have studied are not enough to determine them completely; but by making judicious use of them we can considerably simplify the old methods of calculation once used to construct these groups.

\Head{\HeadMark{1-h364}{IX. — Generalization of the Addition Theorem,}IX. --- Generalization of the Addition Theorem,}
In what precedes I have tried to show that Fuchsian functions can be used in questions of arithmetic. The application in the other direction, of arithmetic to the theory of Fuchsian functions, is at least as fruitful.

The analogy between Fuchsian functions and elliptic functions is obvious: the former do not change when the argument undergoes a linear substitution belonging to a certain group, just as the latter do not change when the argument is increased by certain periods. There is, however, one property of elliptic functions that does not extend immediately to Fuchsian functions, namely the addition theorem.

If the argument of an elliptic transcendental function is increased by a quantity that is not a period, there is an algebraic relation between the old and new values of the function. So if \(F(z)\) is an elliptic function, there will be an algebraic relation between \(F(z)\) and \(F(z+h)\), where \(h\) is a constant.

Here is what the most natural generalization of this property would be. Let \(F(z)\) be a Fuchsian function and \(S\) a linear substitution not belonging to its group. There ought to be an algebraic relation between \(F(z)\) and \(F(z S)\). (As usual, I write \(zS\) for what \(z\) becomes when the substitution \(S\) is applied to it.) It is easy to see that this property cannot hold for \emph{all} Fuchsian substitutions \(S\), that is, for all linear substitutions \(S\) that leave the fundamental circle unchanged. On the other hand, \NFolio{PO87}{460}in general no Fuchsian substitution will have this property; so it is only for certain exceptional Fuchsian functions that some Fuchsian substitutions will have it.

In both these senses we can say that the addition theorem for elliptic functions does not extend, \emph{in general}, to Fuchsian functions.

I will show, however, that for certain particular Fuchsian functions \(F(z)\) there are infinitely many substitutions \(S\) such that \(F(z)\) and \(F(z, S)\) are linked by an algebraic relation. Clearly, in this case the substitutions \(S\) will form a group.

What has to happen for this to be so? Let \(G\) be the group of the function \(F(z)\). The function \(F(z, S)\) will also be a Fuchsian function, and its group will be the transform of \(G\) by the substitution \(S\), that is, \(S^{-1}GS\). If the two groups \(G\) and \(S^{-1}GS\) are commensurable, their common group \(g\) will be a subgroup of finite index in each of them. It will therefore still be a Fuchsian group. But then we can view \(F(z)\) and \(F(z, S)\) as Fuchsian functions admitting the group \(g\). These two transcendental functions will therefore be linked by an algebraic relation.

Hence the following conclusion:

\emph{For there to be an algebraic relation between a Fuchsian function \(F(z)\) with group \(G\) and its transform \(F(z, S)\) by the substitution \(S\), it is necessary and sufficient that the two groups \(G\) and \(S^{-1}GS\) be commensurable.}

I will first give an example that I will not dwell on. Let \(G\) be a Fuchsian group and \(g\) a second Fuchsian group, a subgroup of the first; let \(F(z)\) be a Fuchsian function with group \(g\). Finally, let \(S\) be a substitution belonging to \(G\) but not to \(g\). I say that there will be an algebraic relation between \(F(z)\) and \(F(z, S)\).

Indeed, let \(\Phi(z)\) be a Fuchsian function with group \(G\); we can also view it as a function with group \(g\), so it will be algebraically related to \(F(z)\). But we can likewise view \(\Phi(z)\) as a Fuchsian function with group \(S^{-1}gS\), since \NFolio{PO87}{461}\(S^{-1}gS\) is also a subgroup of \(G\). Thus \(\Phi(z)\) will also be algebraically related to \(F(z, S)\). This proves that \(F(z)\) and \(F(z, S)\) are algebraically related to one another.

In this case the substitutions \(S\) form a group \(G\) that is discontinuous. So this first example is not of much interest. We will therefore leave it aside and deal only with cases in which the substitutions \(S\) for which \(F(z)\) and \(F(z, S)\) are algebraically related form a continuous group.

We see this in a second example, namely when \(F(z)\) is just the modular function \(J\). The group of this function then consists of all the substitutions
\[\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right),\]
where \(\alpha\), \(\beta\), \(\gamma\), and \(\delta\) are four integers such that
\[\alpha\delta-\beta\gamma=1.\]

We know that there is an algebraic relation between \(F(z)\) and \(F\left(\frac{z}{n}\right)\); it is this algebraic relation that is well known as the \emph{modular equation} in the theory of the transformation of elliptic functions.

Let us check that the group \(G\) formed by the substitutions
\[\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right),\]
where \(\alpha\), \(\beta\), \(\gamma\), and \(\delta\) are integers, is indeed commensurable with its transform \(S^{-1}GS\) by the substitution
\[S=\left(z, \frac{z}{n}\right),\]
where \(n\) is an integer.

Indeed, the group \(S^{-1}GS\) consists of the substitutions
\[\left(z, \frac{\alpha z+\frac{\beta}{n}}{\gamma nz+\delta}\right),\]
where \(\alpha\), \(\beta\), \(\gamma\), and \(\delta\) are integers such that \(\alpha\delta-\beta\gamma=1\).

\NFolio{PO87}{462}The common group \(g\) of the two groups \(G\) and \(S^{-1}GS\) then consists of the substitutions
\[\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right),\]
where \(\alpha\), \(\beta\), \(\gamma\), and \(\delta\) are integers satisfying the conditions
\[\alpha\delta-\beta\gamma=1,\quad \gamma\equiv 0\quad \ModB{\mon{n}}.\]

It is therefore a congruence subgroup of \(G\), and consequently a subgroup of finite index. \Name{q. e. d.}

For the same reason, there is an algebraic relation between the modular function \(F(z)\) and \(F\left(\frac{pz}{n}\right)\), where \(p\) and \(n\) are relatively prime integers.

More generally, I say that there will be an algebraic relation between the modular function \(F(z)\) and \(F\left(\frac{az+b}{cz+d}\right)\), where \(a\), \(b\), \(c\), and \(d\) are arbitrary integers.

For the substitution
\[S=\left(z, \frac{az+b}{cz+d}\right),\]
where \(a\), \(b\), \(c\), and \(d\) are arbitrary integers, can always be written as a composition of several others of the form
\[\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right) \text{ where } \alpha\delta-\beta\gamma=1,\]
or of the form
\[(z, pz) \text{ or } \left(z, \frac{z}{n}\right).\]

Thus the set of substitutions \(S\) for which \(F(z)\) and \(F(z, S)\) are algebraically related forms a continuous group.

Until now this example stood alone, but we can now give infinitely many others.

Take an indefinite quadratic form \(F\) with integer coefficients, and return to the terminology of § II. Consider the reproductive group of \(F\), formed by all substitutions with \emph{arbitrary} \NFolio{PO87}{463}coefficients that leave the form unchanged, and the principal group of \(F\), formed by all substitutions with \emph{integer} coefficients that leave it unchanged. To each substitution of the reproductive group there will correspond a Fuchsian substitution, and to the principal group of \(F\) there will correspond a Fuchsian group \(G\), the principal Fuchsian group of \(F\).

Let \(f(z)\) be one of the Fuchsian functions generated by the group \(G\).

I will also consider the substitutions of the reproductive group with \emph{fractional} coefficients (these are the ones we studied in § IV), the corresponding Fuchsian substitutions, and the group \(\Gamma\) formed by these Fuchsian substitutions, which will be a \emph{continuous} group.

Let \(S\) be a fractional substitution of the reproductive group of \(F\), and let \(s\) be the corresponding Fuchsian substitution in \(\Gamma\). By Lemmas II and VI of § III, the principal group of \(F\) will be commensurable with its transform by \(S\).

So \(G\) will be commensurable with its transform by \(s\).

\emph{There is therefore an algebraic relation between}
\[f(z) \text{ and } f(z, s),\]
\emph{where \(s\) is any substitution of the continuous group \(\Gamma\).}

Arithmetic Fuchsian functions thus share the property we are considering with the modular function. The modular function, in fact, is only a particular case of them, and we get it by taking, for the quadratic form \(F\),
\[F=2y^2-2xz.\]

So there is a property we can view as a generalization of the addition theorem if we view Fuchsian functions as a generalization of elliptic functions, but which we can also view as a generalization of transformation if we view Fuchsian functions as a generalization of the modular function.

\NFolio{PO87}{464}This property does not belong in general to all Fuchsian functions; but it does belong to arithmetic Fuchsian functions.

This may give us hope that these arithmetic transcendental functions will do for the theory of certain classes of algebraic equations something like what the modular function has done for the study of the equation of the fifth degree.

\Right{Paris, March 18, 1887.}
\selectlanguage{english}\frenchspacing
\UnitStart{2}{No. 2}{2. The equation u=eu (1898)}
\Source{\emph{J.\ Math.\ Pures Appl.} (5) 4 (1898), pp.~137--230}
\PaperTitle{\NFolio{PO98}{137}Fuchsian Functions and the Equation \(\Delta u=e^u\);}
\Center{By M. H. POINCARÉ.}
\Head{\HeadMark{2-h400}{I. — Introduction}I. --- Introduction.}
Consider a linear differential equation of the following form
\[\EqKey{en-eq-401-1}\frac{d^2v}{dx^2}=\varphi(x, y)v, \tag{1}\]
where \(\varphi(x, y)\) is a rational function of two variables \(x\) and \(y\) linked by an algebraic relation
\[\EqKey{en-eq-401-2}f(x, y)=0. \tag{2}\]

Equation \Go{en-eq-401-1}{(1)} will have a certain number of singular points, which will be the poles of the rational function \(\varphi\); for each of these singular points we can form the indicial equation.

For \(x\) to be a Fuchsian function of the ratio of the integrals, it is necessary first of all that the difference between the roots of each indicial equation be the reciprocal of an integer. But this condition is not sufficient.

We will say that two equations of the form \Go{en-eq-401-1}{(1)} belong to the same \emph{type:}

1° If relation \Go{en-eq-401-2}{(2)} is the same for the two equations;

2° If the poles of the function \(\varphi\) are the same;

\NFolio{PO98}{138}3° If, for each of these poles, the indicial equations are the same.

The following question then arises.

In any type (provided the difference between the roots of each indicial equation is the reciprocal of an integer), is there always a Fuchsian equation, that is, one for which \(x\) is a Fuchsian function of the ratio of the integrals?

This question is of the greatest importance in the theory of Fuchsian functions, but it is extremely difficult. It is fairly easy to see that in any given type there can be at most one Fuchsian equation; it is harder to establish that there is always one.

The first proof given rests on what is called the \emph{method of continuity}. Mr. Klein and I were led to it independently. In my paper on the \emph{groupes des équations linéaires}, published in Volume III of \emph{Acta mathematica}, I stressed the similarities and differences between Mr. Klein's results and mine, and at the same time gave a full account of the method; I need not go over it again. I believe I managed to give the method a perfectly rigorous form, but it is still extremely complicated and indirect.

Not long afterward, the Royal Society of Sciences of Göttingen drew mathematicians' attention to another way of approaching the question by setting the integration of the equation
\[\Delta u=e^u.\]
as a prize problem.

Indeed, integrating this equation would lead directly to the solution of the problem before us.

The question posed by the Göttingen Society was answered by M. Picard in a paper published in the \emph{Journal de Jordan} (1890) and supplemented by a note in the \emph{Comptes rendus} (Volume CXVI).

M. Picard's solution is to integrate the equation first inside a sufficiently small contour and then extend the result to an arbitrary contour by Mr. Schwarz's alternating method.

\NFolio{PO98}{139}We can return to the question and try to do without this detour. That is what I propose to do here.

In this paper I will confine myself to Fuchsian functions of the first, second, and sixth families, that is, those that exist only inside the fundamental circle. The polygon \(R_0\) that generates the Fuchsian function then lies entirely inside this circle; it has a certain number of vertices that fall into a certain number of cycles.

But among these cycles we will distinguish:

1° Those of the first kind, in which the sum of the angles is equal to \(2\pi\);

2° Those of the second kind, in which the sum of the angles is equal to \(\frac{2\pi}{n}\), where \(n\) is an integer greater than 1;

3° Those of the third kind, in which all the angles are zero.

We will study in particular the \emph{Fuchsian functions of the first kind}, for which all the vertex cycles are of the first kind; we will then extend our results to the other Fuchsian functions.

\Head{\HeadMark{2-h423}{II. — The Function u}II. --- The Function \(u\).}
We will use the following notation:

Let \(Z\) and \(Z'\) be two complex variables linked by an algebraic relation
\[\EqKey{en-eq-425-2}f(Z, Z')=0, \tag{2}\]
corresponding to relation \Go{en-eq-425-2}{(2)} of the preceding section. Let
\[Z=X+iY,\quad Z'=X'+iY'.\]

Next consider the quantities
\[Z_0=X-iY,\quad Z_0'=X'-iY',\]
the complex conjugates of \(Z\) and \(Z'\). They will obviously be linked by \NFolio{PO98}{140}a relation
\[f_0(Z_0, Z_0')=0, \tag{2 \emph{bis}}\]
where \(f_0\) is a polynomial whose coefficients are the complex conjugates of those of \(f\).

Now suppose that \(Z\) and \(Z'\) are Fuchsian functions
\[Z=\varphi(z),\quad Z'=\varphi'(z)\]
of the complex variable
\[z=x+iy.\]

Then \(Z_0\) and \(Z_0'\) will be Fuchsian functions
\[Z_0=\varphi_0(z_0),\quad Z_0'=\varphi_0'(z_0)\]
of the conjugate variable
\[z_0=x-iy.\]

The equation of the fundamental circle will be
\[x^2+y^2=1\]
or
\[zz_0=1.\]

With this understood, suppose that the variable \(Z\) traces an infinitesimal arc \(dS\) in its plane and that the variable \(z\) traces the corresponding infinitesimal arc in its own. Let \(ds\) be the length of this arc traced by \(z\), \emph{length as measured in non-Euclidean geometry}, that is, what I called the \(L\) of the arc in my papers in Volume I of \emph{Acta mathematica}. We have
\[dS=\sqrt{dZdZ_0};\quad ds=\frac{\sqrt{dzdz_0}}{1-zz_0}.\]

Let
\[\left(z, \frac{\alpha z+\beta}{\gamma z+\delta}\right)\]
be a substitution of the Fuchsian group. As the variable \(z\) traces the \NFolio{PO98}{141}arc under consideration, whose \(L\) is \(ds\), the variable \(\frac{\alpha z+\beta}{\gamma z+\delta}\) will trace an arc whose \(L\) is still \(ds\); and the variable
\[\varphi\left(\frac{\alpha z+\beta}{\gamma z+\delta}\right),\]
which will still be equal to \(Z\), will trace an arc whose length is still \(dS\).

The ratio
\[\frac{dS}{ds}\]
is therefore unchanged by the substitutions of the Fuchsian group, and is thus a single-valued function of \(Z\), \(Z'\), \(Z_0\), \(Z_0'\).

Let us then put
\[e^u=\frac{ds^2}{dS^2}=\frac{dz}{dZ}\frac{dz_0}{dZ_0}(1-zz_0)^{-2},\]
which gives
\[u=-\log\frac{dZ}{dz}-\log\frac{dZ_0}{dz_0}-2\log(1-zz_0).\]

If we note that \(Z\) is a function of \(z\) alone and \(Z_0\) of \(z_0\) alone, we find
\[\frac{d^2u}{dZdZ_0}=-2\frac{dz}{dZ}\frac{dz_0}{dZ_0}\frac{d^2\log(1-zz_0)}{dzdz_0}=2\frac{dz}{dZ}\frac{dz_0}{dZ_0}(1-zz_0)^{-2},\]
or finally
\[\frac{d^2u}{dZdZ_0}=2e^u.\]

If we pass from the variables \(Z\) and \(Z_0\) to the variables \(X\) and \(Y\), we find
\[\Delta u=\frac{d^2u}{dX^2}+\frac{d^2u}{dY^2}=4\frac{d^2u}{dZdZ_0}\]
or
\[\Delta u=8e^u. \tag{3}\]

For the function \(u\) to cease to be finite, one of the factors
\[\frac{dz}{dZ},\quad \frac{dz_0}{dZ_0},\quad 1-zz_0\]
must be zero or infinite.

\NFolio{PO98}{142}The factor \(1-zz_0\) can never be infinite. If the Fuchsian function is of the first family, that is, if the polygon \(R_0\) has no cycle of the third kind, the factor \(1-zz_0\) cannot become zero either, because the polygon \(R_0\) has no point on the circumference of the fundamental circle.

If, on the other hand, the polygon \(R_0\) has vertex cycles of the third kind, the factor \(1-zz_0\) can become zero only at a vertex belonging to one of these cycles.

Away from the vertices belonging to cycles of the third kind, the function \(u\) can therefore cease to be finite only if one of the factors
\[\frac{dz}{dZ},\quad \frac{dz_0}{dZ_0}\]
is zero or infinite. As these two factors are complex conjugates, they become zero or infinite together.

The condition for \(u\) to cease to be finite is therefore that
\[\frac{dZ}{dz}=0 \text{ or } \frac{dZ}{dz}=\infty.\]

We will have \(\frac{dZ}{dz}=0\) in two cases:

1° At vertices of \(R_0\) that belong to a cycle of the second or third kind; we will come back to these.

2° If we have both
\[f(Z, Z')=0,\quad \frac{df}{dZ'}=0,\]
that is, if the tangent to the curve \(f(Z, Z')=0\) is parallel to the \(Z'\) axis.

If the corresponding point is not a double point of the curve \(f=0\), we will have
\[\frac{df}{dZ'}=0,\]
but we will not have
\[\frac{df}{dZ}=0,\]
\NFolio{PO98}{143}nor, consequently,
\[\frac{dZ'}{dz}=0.\]

If we then put
\[dS'=\sqrt{dZ'dZ_0'}\]
and
\[e^{u'}=\frac{ds^2}{dS'^2},\]
that is, if \(u'\) is the function that plays the same role for \(Z'\) as \(u\) does for \(Z\), this new function \(u'\) will not become infinite at the corresponding point.

Now suppose that the point under consideration is a double point of \(f=0\); we will then have both
\[\frac{dZ}{dz}=\frac{dZ'}{dz}=0.\]

But let us put
\[Z''=R(Z, Z'),\]
where \(R\) is a rational function of \(Z\) and \(Z'\). We can choose \(R\) so that \(Z''\) takes different values at the double point on the two branches of the curve that cross there.

Under these conditions we will not have
\[\frac{dZ''}{dz}=0,\]
and consequently, if \(u''\) is the function that plays the same role for \(Z''\) as \(u\) does for \(Z\), \(u''\) will not become infinite at the corresponding point.

We can always assume, moreover, that the curve \(f=0\) has no singularities other than ordinary double points. If, on the other hand, the point \(z\) were a vertex of \(R_0\) belonging to a cycle of the second or third kind, all the derivatives
\[\frac{dZ}{dz},\quad \frac{dZ'}{dz},\quad \frac{dZ''}{dz}\]
\NFolio{PO98}{144}would vanish at once and all the functions
\[u,\quad u',\quad u''\]
would become infinite at once.

3° We will have
\[\frac{dZ}{dz}=\infty\]
when
\[Z=\infty.\]

But if we put
\[Z''=\frac{1}{Z},\]
and if \(u''\) is the function that plays the same role for \(Z''\) as \(u\) does for \(Z\), we will have
\[Z''=0,\]
and consequently we will have neither
\[\frac{dZ''}{dz}=0\]
nor
\[u''=\infty.\]

In short, \emph{if the Fuchsian function is of the first kind, that is, if there are no cycles of the second or third kind, the functions}
\[u,\quad u',\quad u'',\quad \ldots\]
\emph{cannot all become infinite at once.}

In the general case, these functions can become infinite at once only at the different vertices of the various cycles of the second and third kinds.

Let us now see what happens at a vertex of a cycle of the second kind.

If the sum of the angles of the cycle is \(\frac{2\pi}{n}\), and if \(a\) is a vertex of the second kind and \(A\) the corresponding value of \(Z\), the Fuchsian \NFolio{PO98}{145}function
\[Z-A=\varphi(z)-A\]
can be expanded in powers of \(z-a\), and the expansion will begin with a term in \((z-a)^n\). The expansion of \(\frac{dZ}{dz}\) will therefore begin with a term in \((z-a)^{n-1}\); this gives
\[\begin{aligned} \log(Z-A)&=n\log(z-a)+Q, \\ \log\frac{dZ}{dz}&=(n-1)\log(z-a)+Q', \end{aligned}\]
with \(Q\) and \(Q'\) remaining finite at \(z=a\), and consequently
\[\begin{aligned} \log\frac{dZ}{dz}&=\frac{n-1}{n}\log(Z-A)+Q'', \\ \log\frac{dZ_0}{dz_0}&=\frac{n-1}{n}\log(Z_0-A_0)+Q_0'', \end{aligned}\]
and finally
\[u=-\frac{2n-2}{n}\log|Z-A|+q,\]
with \(Q''\), \(Q_0''\), and \(q\) remaining finite at \(z=a\). I will add that \(q\) can be expanded in powers of \(Z-A\), \(Z_0-A_0\), and \(\sqrt[n]{(Z-A)(Z_0-A_0)}\).

Let us go on to the vertices of a cycle of the third kind. In the neighborhood of this cycle we will then have
\[\frac{1}{z-a}=\psi(Z)+b\log(Z-A),\]
where \(b\) is a constant and \(\psi\) is a function that can be expanded in powers of \(Z-A\). From this we get
\[\frac{dz}{dZ}=-(z-a)^2\left[\psi'(Z)+\frac{b}{Z-A}\right],\]
which gives
\[\log\frac{dZ}{dz}=\log(Z-A)-2\log(z-a)+Q,\]
where \(Q\) denotes a quantity that remains finite at \(z=a\).

\NFolio{PO98}{146}Similarly, we would have
\[\log\frac{dZ_0}{dz_0}=\log(Z_0-A_0)-2\log(z_0-a_0)+Q_0,\]
with \(Q_0\) remaining finite at \(z=a\). Since the vertex \(a\) is on the fundamental circle, we have \(aa_0=1\) and consequently
\[u=-2\log|Z-A|+2\log\frac{(z-a)(z_0-a_0)}{(zz_0-aa_0)}+q,\]
with \(q\) remaining finite at \(z=a\).

Notice now that we have identically
\[\begin{aligned} \frac{zz_0-aa_0}{(z-a)(z_0-a_0)}&=\frac{a}{z-a}+\frac{a_0}{z_0-a_0}+1 \\ &=ab\log(Z-A)+a_0b_0\log(Z_0-A_0)+q', \end{aligned}\]
with \(q'\) remaining finite at \(z=a\).

But it is easy to check that the product \(ab\) must be real, so that
\[ab=a_0b_0\]
and
\[\frac{zz_0-aa_0}{(z-a)(z_0-a_0)}=2ab\log|Z-A|+q'=\log|Z-A|e^{q''},\]
with \(q''\) remaining finite at \(z=a\).

So we finally find
\[u=-2\log|Z-A|-2\log\log|Z-A|-2q''+q.\]

More precisely, we will have
\[u=-2\log|Z-A|-2\log(\log|Z-A|+\psi)+\varphi,\]
where \(\psi\) and \(\varphi\) are holomorphic in \(Z-A\) and \(Z_0-A_0\).

Thus:

1° In the neighborhood of a vertex of the second kind, the difference
\[u+\frac{2n-2}{n}\log|Z-A|\]
\NFolio{PO98}{147}remains finite; or, more precisely, the differences
\[\begin{gathered} u+\frac{2n-2}{n}\log|Z-A|,\quad u'+\frac{2n-2}{n}\log|Z'-A'|, \\ u''+\frac{2n-2}{n}\log|Z''-A''| \end{gathered}\]
cannot all become infinite at once.

2° In the neighborhood of a vertex of the third kind, the differences
\[\begin{aligned} u&+2\log|Z-A|+2\log\log|Z-A|, \\ u'&+2\log|Z'-A'|+2\log\log|Z'-A'|, \\ u''&+2\log|Z''-A''|+2\log\log|Z''-A''|,\quad \ldots \end{aligned}\]
cannot all become infinite at once.

It is important to see why vertices of the second and third kinds differ in this way.

Let \(\rho^2=x^2+y^2\), and suppose, for simplicity, that \(u\) is a function of \(\rho\) alone. The equation
\[\Delta u=8e^u\]
can then be written
\[\EqKey{en-eq-466-4}\frac{d^2u}{d\rho^2}+\frac{1}{\rho}\frac{du}{d\rho}=8e^u. \tag{4}\]

Suppose we want to integrate by successive approximations as follows; we will take
\[\begin{aligned} &\frac{d^2u_0}{d\rho^2}+\frac{1}{\rho}\frac{du_0}{d\rho}=0, \\ &\frac{d^2u_1}{d\rho^2}+\frac{1}{\rho}\frac{du_1}{d\rho}=8e^{u_0}, \\ &\frac{d^2u_2}{d\rho^2}+\frac{1}{\rho}\frac{du_2}{d\rho}=8(e^{u_0+u_1}-e^{u_0}), \\ &\frac{d^2u_3}{d\rho^2}+\frac{1}{\rho}\frac{du_3}{d\rho}=8(e^{u_0+u_1+u_2}-e^{u_0+u_1}), \\ \hdotsfor{2}, \\ &u=u_0+u_1+u_2+\ldots. \end{aligned}\]

\NFolio{PO98}{148}Let us stop at the first two approximations; we will have, for example,
\[\begin{aligned} u_0&=p\log\rho,\quad e^{u_0}=\rho^p, \\ u_1&=\frac{8\rho^{p+2}}{(p+2)^2}. \end{aligned}\]

The expression for \(u_1\) breaks down for \(p=-2\), and we can conclude that equation \Go{en-eq-466-4}{(4)} can have no integral of the form
\[u=-2\log\rho+v\]
with \(v\) remaining finite at \(\rho=0\). On the other hand, it does have one of the form
\[u=p\log\rho+v\]
if \(p\) is not equal to \(-2\).

Equation \Go{en-eq-466-4}{(4)} does, however, admit the integral
\[u=-2\log\rho-2\log\log\rho-\log 4.\]

I will leave it at this sketch, which is enough to show the difference between the case of vertices of the second kind, where \(p\) differs from \(-2\), and that of vertices of the third kind, where \(p=-2\).

The variable \(z\) is the ratio of the integrals of a certain Fuchsian equation
\[\EqKey{en-eq-472-1}\frac{d^2v}{dZ^2}=\varphi(Z, Z')v, \tag{1}\]
corresponding to equation \Go{en-eq-472-1}{(1)} of the preceding section.

If the ``type'' of this equation is given, we will know:

1° The algebraic relation
\[f(Z, Z')=0;\]

2° The values \(A\) of \(Z\) corresponding to the various vertex cycles of either the second or the third kind;

3° The integer \(n\) for each vertex of the second kind.

\NFolio{PO98}{149}\Head{\HeadMark{2-h477}{III. — Klein Surfaces}III. --- Klein Surfaces.}
Mr. Klein devised a way of representing algebraic functions that may be useful to us.

Consider an algebraic curve defined by the equation
\[\EqKey{en-eq-479-2}f(Z, Z')=0. \tag{2}\]

We can construct a closed surface in such a way that to every real or complex point of curve \Go{en-eq-479-2}{(2)} there corresponds one and only one real point of the surface. To a double point of curve \Go{en-eq-479-2}{(2)}, however, there will correspond two real points of the surface, one for each of the two branches of the curve that meet at the double point.

We will assume, moreover, that the coordinates of a point on the surface are continuous functions of the coordinates of the corresponding point on the curve, and even that these continuous functions have derivatives of every order.

Riemann surfaces are only particular cases of Klein surfaces; a Klein surface reduces to a Riemann surface when it is infinitely flattened and reduced to a certain number of sheets laid on a plane.

But we must make a distinction and separate \emph{isotropic} Klein surfaces from \emph{anisotropic} ones.

A Klein surface will be called \emph{isotropic} if the correspondence between points of the curve and points of the surface is such that the representation of the \(Z\) plane on the Klein surface is a \emph{conformal representation}. Different points of the \(Z\) plane correspond to different points of curve \Go{en-eq-479-2}{(2)} and hence to different points of the Klein surface. This correspondence defines a transformation of a region of the \(Z\) plane into a region of the Klein surface; for the Klein surface to be isotropic, this transformation must preserve angles.

We could use only isotropic surfaces; the work of Messrs. Schwarz and Klein does in fact show that \NFolio{PO98}{150}the different points of any algebraic curve can always be represented on an isotropic Klein surface.

But it is better not to impose this restriction on ourselves. This will not complicate our analysis much, and it will spare us from relying on the theorem I have just cited, whose proof is rather long.

On the other hand, it is practically obvious that, given any curve \Go{en-eq-479-2}{(2)} of genus \(p\) and any closed (\(2p+1\))-ply connected surface, we can put the points of the curve in one-to-one correspondence with those of the surface.

Thus we can put the real points of a sphere in one-to-one correspondence with the complex points of any unicursal curve, or the real points of a torus with the complex points of any curve of genus 1.

Let us make the nature of the correspondence more precise.

Without loss of generality, we can suppose that curve \Go{en-eq-479-2}{(2)} has no singularities other than ordinary double points and behaves regularly at infinity, that is, that its asymptotic directions are all distinct and none is parallel to either axis.

With this understood, let \(M\) be a point of variable coordinates on the surface, corresponding to the point \(Z\), \(Z'\) of the curve; let \(P\) be a point of the Klein surface corresponding to the point
\[Z=A,\quad Z'=A'\]
of the curve.

If the distance \(MP\) is very small and if at the point
\[Z=A,\quad Z'=A'\]
we do not have
\[\frac{df}{dZ'}=0,\]
the distance \(MP\) is of the same order of magnitude as \(|Z-A|\).

If, on the other hand, we have
\[\frac{df}{dZ}=0\]
but do not have
\[\frac{df}{dZ'}=0,\]
\NFolio{PO98}{151}the distance \(MP\) will not be of the same order of magnitude as \(|Z-A|\); it will generally be of the same order of magnitude as the square of \(|Z-A|\), and in any case of the same order of magnitude as \(|Z'-A'|\).

If we have both
\[\frac{df}{dZ}=\frac{df}{dZ'}=0,\]
that is, if the point \(Z=A\), \(Z'=A'\) is a double point of curve \Go{en-eq-479-2}{(2)}, the distance \(MP\) will no longer be of the same order of magnitude as either \(|Z-A|\) or \(|Z'-A'|\); but we can put
\[Z''=R(Z, Z'),\]
where \(R\) is a rational function of \(Z\) and \(Z'\) whose numerator and denominator vanish at the double point.

If \(A''\) is one of the two values that \(Z''\) takes at the double point, namely the one corresponding to the point \(P\), the distance \(MP\) is of the same order of magnitude as \(|Z''-A''|\).

If, finally, the point \(P\) corresponds to a point at infinity of curve \Go{en-eq-479-2}{(2)}, the distance \(MP\) is of the same order of magnitude as \(\left|\frac{1}{Z}\right|\).

Now consider a function \(u\) of the coordinates of the point \(M\). The point \(M\) corresponds to a point in the \(Z\) plane whose coordinates are \(X\) and \(Y\), the real and imaginary parts of \(Z\). So \(u\) is also a function of \(X\) and \(Y\).

Let \(dS\) be an infinitesimal arc in the \(Z\) plane and \(d\sigma\) the corresponding arc on the Klein surface; let \(d\Omega\) be an infinitesimal area element in the \(Z\) plane and \(d\omega\) the corresponding area element on the surface.

At the endpoint \(Z\) of the arc \(dS\), I draw an infinitesimal arc \(ZZ_1\) normal to \(dS\), whose length will be \(dN\).

Let \(MM_1\) be the infinitesimal arc on the Klein surface corresponding to the arc \(ZZ_1\) and thus meeting the arc \(d\sigma\) at its endpoint \(M\).

Let us first suppose that the Klein surface is isotropic. Then, if I call \(dn\) the length of the arc \(MM_1\), the arc \(MM_1\) will be normal to \(d\sigma\) and we will have
\[\frac{d\sigma}{dn}=\frac{dS}{dN},\quad \frac{d\omega}{d\Omega}=\left(\frac{d\sigma}{dS}\right)^2.\]
\NFolio{PO98}{152}Let \(u\) be the value of the function \(u\) at the point \(M\), or, what comes to the same thing, at the point \(Z\), and let
\[u+\frac{du}{dn}dn=u+\frac{du}{dN}dN\]
be its value at the point \(M_1\) or, what comes to the same thing, at the point \(Z_1\). We will have
\[\frac{du}{dn}d\sigma=\frac{du}{dN}dS.\]
Green's theorem, applied in the \(Z\) plane, gives us
\[\EqKey{en-eq-501-3}\int\Delta ud\Omega=\int\frac{du}{dN}dS, \tag{3}\]
or, if we consider two functions \(u\) and \(v\),
\[\EqKey{en-eq-501-4}\int v\Delta ud\Omega=\int v\frac{du}{dN}dS-\int\left(\frac{du}{dX}\frac{dv}{dX}+\frac{du}{dY}\frac{dv}{dY}\right)d\Omega. \tag{4}\]
The integrals are taken either over all the elements \(d\Omega\) of a certain plane region or over all the elements \(dS\) of the contour bounding that region. The functions \(u\) and \(v\) are assumed continuous, as are their first derivatives.

Now put
\[Du=\Delta u\frac{d\Omega}{d\omega}\]
and
\[E(u, v)=\left(\frac{du}{dX}\frac{dv}{dX}+\frac{du}{dY}\frac{dv}{dY}\right)\frac{d\Omega}{d\omega},\]
so that
\[\begin{gathered} E(u, v)=E(v, u), \\ E(u, u)>0. \end{gathered}\]
Equations \Go{en-eq-501-3}{(3)} and \Go{en-eq-501-4}{(4)} then become
\[\int Dud\omega=\int\frac{du}{dn}d\sigma \tag{3 \emph{bis}}\]
and
\[\int vDud\omega=\int v\frac{du}{dn}d\sigma-\int E(u, v)d\omega. \tag{4 \emph{bis}}\]
\NFolio{PO98}{153}These equations express Green's theorem extended to the Klein surface, but the first has a remarkable physical interpretation. Suppose that \(u\) represents the temperature at a point of the surface; then \(\frac{du}{dn}\) will represent the derivative of this temperature taken along the normal to the arc \(d\sigma\).

If the surface is assumed to conduct heat and to be homogeneous and isotropic as far as heat conduction is concerned, the product
\[\frac{du}{dn}d\sigma\]
will represent the flow of heat through the element \(d\sigma\) in unit time, provided we choose the units suitably.

The integral
\[\int\frac{du}{dn}d\sigma\]
then represents the quantity of heat that enters the region of area \(\int d\omega\) through its contour.

The expression \(Dud\omega\) thus represents the quantity of heat given to the surface element \(d\omega\) by neighboring elements of the surface.

Now suppose that the Klein surface is anisotropic.

First, the arc \(MM_1\) will no longer be normal to the arc \(d\sigma\).

If we take an infinitesimal circle in the \(Z\) plane centered at the point \(Z\), the corresponding figure on the Klein surface will be an infinitesimal ellipse centered at the point \(M\). The tangents to the arc \(MM_1\) and to the arc \(d\sigma\) will then be two conjugate diameters of this ellipse.

We will no longer have
\[\frac{MM_1}{dN}=\frac{d\sigma}{dS},\]
but we can put
\[dn=\frac{d\sigma dN}{dS},\]
and we will have
\[MM_1=\frac{a'dn}{b'},\]
\NFolio{PO98}{154}where \(a'\) and \(b'\) are the lengths of the conjugate diameters of our ellipse in the directions of the tangents to \(MM_1\) and \(d\sigma\), respectively.

With this change in the definition of \(dn\), we will have
\[\frac{du}{dn}d\sigma=\frac{du}{dN}dS.\]
We will keep the definitions of \(Du\) and \(E(u, v)\) and come back to equations (3 \emph{bis}) and (4 \emph{bis}).

The physical interpretation still holds. Indeed, if the surface is assumed to conduct heat but its conductivity is not isotropic, the flow of heat through the element \(d\sigma\) will still be represented by the product
\[\frac{du}{dn}d\sigma,\]
with the definition of \(dn\) changed as we have just described.

Equation (3 \emph{bis}) implies that
\[\int Dud\omega=0\]
when the integral is taken over the whole Klein surface; and indeed this surface is closed.

The physical interpretation of this equation is obvious: the conductivity of the surface allows its different parts to exchange heat but cannot change the total quantity of heat on the whole surface.

\Head{\HeadMark{2-h514}{IV. — The Function U}IV. --- The Function \(U\).}
We consider various quantities
\[Z,\quad Z',\quad Z'',\]
all rational functions of \(Z\), \(Z'\), and the corresponding functions
\[u,\quad u',\quad u'',\]
as defined in § II.

\NFolio{PO98}{155}Let us now put
\[e^U=e^u\frac{d\Omega}{d\omega}.\]
If the Klein surface were isotropic, we would conclude that
\[e^U=\frac{ds^2}{d\sigma^2}.\]
In every case we will also have
\[e^U=e^{u'}\frac{d\Omega'}{d\omega},\]
where the area element \(d\Omega'\) is the area element in the \(Z'\) plane corresponding to the area element \(d\Omega\) in the \(Z\) plane; indeed, we have
\[e^u=\frac{ds^2}{dS^2},\quad e^{u'}=\frac{ds^2}{dS'^2},\quad \frac{d\Omega}{d\Omega'}=\frac{dS^2}{dS'^2}.\]
Similarly, we would have
\[e^U=e^{u''}\frac{d\Omega''}{d\omega}.\]
\emph{The definition of the function \(U\) is therefore independent of the choice of the function \(Z\) from among the various functions}
\[Z,\quad Z',\quad Z'',\quad \ldots..\]
This gives
\[Du=\Delta u\frac{d\Omega}{d\omega}=8e^u\frac{d\Omega}{d\omega}=8e^U,\]
and finally
\[DU=8e^U+D\log\frac{d\Omega}{d\omega}.\]
Since \(D\log\frac{d\Omega}{d\omega}\) is a known function that I can set equal to \(-\Phi\), I can write
\[DU=8e^U-\Phi. \tag{1}\]
\NFolio{PO98}{156}Since the definition of \(U\) does not depend on the choice of \(Z\), we must have
\[-\Phi=D\log\frac{d\Omega}{d\omega}=D\log\frac{d\Omega'}{d\omega}=D\log\frac{d\Omega''}{d\omega}=\ldots,\]
and consequently
\[D\log\frac{d\Omega'}{d\Omega}=0,\quad \Delta\log\frac{d\Omega'}{d\Omega}=0,\]
which is easy to verify directly.

I say now that the function \(\Phi\) cannot become infinite. Indeed, it can cease to be finite only if \(\log\frac{d\Omega}{d\omega}\) is infinite, that is, if
\[Z=\infty \text{ or } \frac{df}{dZ'}=0.\]

But at the same time we would have to have
\[\log\frac{d\Omega'}{d\omega}=\infty,\]
which would imply
\[Z'=\infty \text{ or } \frac{df}{dZ}=0.\]

The only doubtful points, then, are those on the Klein surface that correspond to points at infinity or double points of the curve
\[f(Z, Z')=0. \tag{2}\]

But we would still have to have, for every function \(Z''\),
\[\log\frac{d\Omega''}{d\omega}=\infty.\]

Now this does not happen at a point at infinity if we put
\[Z''=\frac{1}{Z},\]
or at a double point if we put
\[Z''=R(Z, Z'),\]
\NFolio{PO98}{157}with the numerator and denominator of \(R\) both vanishing at the double point.

\emph{The function \(\Phi\) is therefore always finite.} \Name{q. e. d.}

What can we say now about the function \(U\)?

If we leave aside the points of the Klein surface that correspond to vertices of the second or third kind of the polygon \(R_0\), we can find a function \(Z''\) such that
\[u'' \text{ and } \log\frac{d\Omega''}{d\omega}\]
are finite. The function \(U\) is therefore finite.

\emph{If the Fuchsian function is of the first kind, then the function \(U\) will be finite on the whole Klein surface and will be defined by the equation}
\[DU = 8e^{U} - \Phi. \tag{1}\]

Now suppose that \(a\) is a vertex of the second kind of \(R_0\), let \(A\), \(A'\), and \(A''\) be the corresponding values of \(Z\), \(Z'\), and \(Z''\), and let \(P\) be the corresponding point on the Klein surface.

We can suppose that the function \(Z''\) has been chosen so that
\[\log\frac{d\Omega''}{d\omega}\]
remains finite. Then the difference
\[u'' + \frac{2n-2}{n}\log|Z''-A''|\]
and consequently the difference
\[U + \frac{2n-2}{n}\log MP\]
will remain finite.

One observation, though: as \(Z''\) tends to \(A''\), the expression
\[u'' + \frac{2n-2}{n}\log|Z''-A''|\]
\NFolio{PO98}{158}tends to a finite, definite limit; but as the point \(M\) approaches \(P\), the expression
\[U + \frac{2n-2}{n}\log MP\]
(unless the Klein surface is isotropic) remains finite without tending to a definite limit. Its limit depends on the direction of the line \(MP\). If \(\rho\) is the radius of a very small circle in the \(Z''\) plane and \(\varepsilon\) is the diameter of the corresponding ellipse on the Klein surface in the same direction as \(MP\), it is the expression
\[U + \frac{2n-2}{n}\log\frac{\rho\cdot MP}{\varepsilon}\]
that tends to a definite limit as \(MP\) tends to \(0\).

Let us put
\[v'' = u'' + \frac{2n-2}{n}\log|Z''-A''|;\]
this gives
\[\Delta v'' = \Delta u'' = 8e^{u''}\frac{d\Omega''}{d\Omega} = 8e^{v''}|Z''-A''|^{\frac{2-2n}{n}}\frac{d\Omega''}{d\Omega}.\]

We see that the function \(v''\) satisfies an equation of the form
\[\Delta v'' = \theta e^{v''}\frac{d\Omega''}{d\Omega},\]
where \(\theta\) is a given function, always positive but becoming infinite at \(Z''=A''\).

Now put
\[e^{V} = e^{v''}\frac{d\Omega''}{d\omega}.\]

If we keep the meanings of the letters \(\theta\) and \(\Phi\) as
\[\theta = 8|Z''-A''|^{\frac{2-2n}{n}}; \quad \Phi = -D\log\frac{d\Omega''}{d\omega},\]
we get
\[DV = \theta e^{V} - \Phi.\]

\NFolio{PO98}{159}At the point \(P\) (corresponding to the point \(Z''=A''\)), the function \(\theta\) will become infinite, but \(V\) and \(\Phi\) will remain finite.

Similarly, consider a vertex of the third kind. We will choose \(u''\) so that
\[u'' + 2\log|Z''-A''| + 2\log\log|Z''-A''|\]
remains finite, and put
\[\begin{aligned} v'' &= u'' + 2\log|Z''-A''| + 2\log\log|Z''-A''|, \\ \theta &= 8|Z''-A''|^{-2}\log^{-2}|Z''-A''|. \end{aligned}\]

We will then have
\[\Delta v'' = \Delta u'' + 2\Delta\log\log|Z''-A''| = \frac{d\Omega''}{d\Omega}\left(8e^{u''} - \frac{2}{|Z''-A''|^{2}\log^{2}|Z''-A''|}\right),\]
and if we again put
\[e^{V} = e^{v''}\frac{d\Omega''}{d\omega},\]
we get
\[DV = \theta e^{V} - \Phi - \frac{\theta}{4}\frac{d\Omega''}{d\omega}.\]

We are thus led to change the definition of \(U\). We will put
\[U = u + \log\frac{d\Omega}{d\omega} + h,\]
where \(h\) is a single-valued function that remains finite at every point of the Klein surface except those corresponding to vertices of the second or third kind of \(R_0\).

At a vertex of the second kind, the difference
\[h - \frac{2n-2}{n}\log|Z''-A''|\]
must remain finite; at a vertex of the third kind, the difference
\[h - 2\log|Z''-A''| - 2\log\log|Z''-A''|\]
must remain finite.

\NFolio{PO98}{160}We can always choose the function \(h\) to satisfy these conditions. We can even arrange for the function \(h\) away from vertices of the second and third kinds, and the functions
\[h - \frac{2n-2}{n}\log|Z''-A''|; \quad h - 2\log|Z''-A''| - 2\log\log|Z''-A''|\]
near these vertices---for all these functions, I say, to have finite and continuous derivatives of every order.

\emph{Under these conditions the function \(U\) will always be finite and will satisfy the equation}
\[DU = 8e^{U}e^{-h} + D\log\frac{d\Omega}{d\omega} + Dh,\]
or, on putting
\[\theta = 8e^{-h}, \quad -\Phi = D\log\frac{d\Omega}{d\omega} + Dh,\]
\emph{the equation}
\[DU = \theta e^{U} - \Phi. \tag{1 \emph{bis}}\]

The functions \(\theta\) and \(\Phi\) are \emph{given;} the first is always positive and can never vanish. It can become infinite only at vertices of the second and third kinds; the function \(\Phi\) can become infinite only at vertices of the third kind.

At vertices of the second kind, \(\theta\) becomes infinite like
\[|Z''-A''|^{\frac{2-2n}{n}}.\]

At vertices of the third kind, \(\theta\) and \(\Phi\) become infinite like
\[(|Z''-A''|\log|Z''-A''|)^{-2}.\]

\emph{The ratio}
\[\frac{\Phi}{\theta}\]
\emph{therefore remains finite.} The limit of this ratio is, moreover, equal to
\[\frac{1}{4}\frac{d\Omega''}{d\omega};\]
it is therefore positive.

\NFolio{PO98}{161}Thus, if there are vertices of the third kind, the function \(\Phi\) can become infinite, but only positively infinite. It no longer has an upper bound, then, but \emph{it always has a lower bound.}

\Head{\HeadMark{2-h545}{V. — Maxima and Minima}V. --- Maxima and Minima.}
The fundamental property of the expression \(Du\) is this: if the function \(u\) is at a maximum, \(Du\) is negative; if the function \(u\) is at a minimum, \(Du\) is positive. In physical terms, a point where the temperature is at a maximum can give heat to its neighbors but cannot receive any.

Let us look a little more closely, and to do so let us return to equation (3 \emph{bis}) of § III
\[\int Du d\omega = \int \frac{du}{dn}d\sigma. \tag{3 \emph{bis}}\]

If the function \(u\) is at a maximum at the point \(P\), then near that point the curves \(u=\text{const.}\) will be small closed curves nested inside one another and surrounding the point \(P\).

The integral \(\int \frac{du}{dn}d\sigma\), taken along one of these small curves, will always be negative, because \(\frac{du}{dn}\) will always be negative.

The integral \(\int Du d\omega\), taken over the region bounded by one of these small curves, will therefore be negative.

So inside each of these small curves \(Du\) must take negative values somewhere; and since I can take this curve as close to the point \(P\) as I please, we can find points as close to the point \(P\) as we please at which \(Du\) will be negative.

If the function \(Du\) is continuous, it cannot be positive at \(P\). It can vanish at \(P\), but only if there are points near \(P\) where it is negative. It may happen that \(Du\) becomes infinite at \(P\), but still only if there are points near \(P\) where it is negative.

\NFolio{PO98}{162}We should nevertheless make sure that, if \(Du\) becomes infinite, the integral
\[\int |Du| d\omega\]
remains finite. This is what will happen in the problem before us.

We have seen that at vertices of the second kind \(DU\) becomes infinite on the order of
\[\frac{1}{MP^{2-\frac{2}{n}}},\]
and at vertices of the third kind it becomes infinite on the order of
\[\frac{1}{MP^{2}\log^{2}MP}.\]

The integral
\[\int |DU| d\omega\]
is of the same order as
\[\int |DU| MP d(MP),\]
that is, as
\[\int \frac{dMP}{MP^{1-\frac{2}{n}}}, \quad \int \frac{dMP}{MP\log^{2}MP},\]
and it is easy to check that both integrals are finite.

Consider then the equation
\[DU = \theta e^{U} - \Phi.\]

I assume that \(\theta\) is always positive and cannot vanish; I will also assume that \(\theta\) and \(\Phi\) are always finite (as happens, we have seen, for Fuchsian functions of the first kind).

Finally, I will assume at first that \(\Phi\) is always positive and cannot vanish.

Then \(\theta\) and \(\Phi\), which can neither vanish nor become infinite, will each have a minimum, \(\theta_0\) and \(\Phi_0\), and a maximum, \(\theta_1\) and \(\Phi_1\); all these quantities are positive.

\NFolio{PO98}{163}On the other hand, \(U\), being finite, will have a maximum \(U_1\) and a minimum \(U_0\).

At the maximum we will have
\[DU<0\]
and consequently
\[\theta e^{U_1} - \Phi < 0,\]
or, \emph{a fortiori},
\[\theta_0 e^{U_1} - \Phi_1 < 0.\]

At the minimum we will have
\[DU>0,\]
hence
\[\theta e^{U_0} - \Phi > 0,\]
or, \emph{a fortiori},
\[\theta_1 e^{U_0} - \Phi_0 > 0.\]

The function \(U\) will therefore always satisfy the inequalities
\[\log\Phi_0 - \log\theta_1 < U < \log\Phi_1 - \log\theta_0. \tag{1}\]

We can get tighter bounds by considering the ratio \(\frac{\Phi}{\theta}\); the inequalities
\[\theta e^{U_1} - \Phi < 0, \quad \theta e^{U_0} - \Phi > 0\]
show that \(e^{U}\) always lies between the minimum and the maximum of \(\frac{\Phi}{\theta}\).

This result would be of no use if \(\Phi\) were not always positive.

Suppose now that \(\Phi\) is not always positive, but that we can find a function \(\eta\) such that
\[\Phi + D\eta\]
is always positive.

Let us then put
\[U = V + \eta.\]
\NFolio{PO98}{164}The equation now becomes
\[DV = \theta e^{\eta}e^{V} - \Phi - D\eta.\]

Since the functions \(\theta e^{\eta}\) and \(\Phi + D\eta\) are always finite and positive, the preceding results apply, and we see that \(e^{V}\) always lies between the maximum and the minimum of
\[\frac{\Phi + D\eta}{\theta e^{\eta}}.\]

So if \(\eta_0\) and \(\eta_1\) are the minimum and maximum of \(\eta\), and if \(\zeta_0\) and \(\zeta_1\) are the minimum and maximum of
\[\frac{\Phi + D\eta}{\theta},\]
we will have
\[\EqKey{en-eq-569-2}\zeta_0 e^{\eta_0-\eta_1} < e^{U} < \zeta_1 e^{\eta_1-\eta_0}. \tag{2}\]

If \(\theta\) and \(\Phi\) can become infinite, do the preceding results still hold? In the cases we will be dealing with, \(\theta\) can become infinite only at vertices of the second and third kinds, and \(\Phi\) at vertices of the third kind.

In every case, the expression
\[e^{U} - \frac{\Phi}{\theta}\]
will remain finite and definite. This expression must be negative at maxima (otherwise \(DU\) could not become negative near the point where the maximum occurs) and positive at minima.

So if \(\Phi\) is always positive, \(e^{U}\) will always lie between the maximum and the minimum of \(\frac{\Phi}{\theta}\).

If \(\Phi\) is not always positive, but \(\Phi + D\eta\) is always positive, inequalities \Go{en-eq-569-2}{(2)} will still hold.

Now consider the equation
\[\EqKey{en-eq-574-4}DV = \theta e^{U}V - \psi. \tag{4}\]

\NFolio{PO98}{165}Let \(V_1\) and \(V_0\) be the maximum and minimum of \(V\). We must have
\[\begin{aligned} \theta e^{U}V_1 - \psi &< 0, \\ \theta e^{U}V_0 - \psi &> 0, \end{aligned}\]
which shows that \(V\) lies between the maximum and the minimum of the ratio
\[\frac{\psi}{\theta e^{U}}.\]

Since \(\theta e^{U}\) is positive by its very nature and cannot vanish, this result holds whether \(\psi\) is always positive or can change sign.

It still holds, and still has content, when \(\theta\), and even \(\psi\), can become infinite, provided that the ratio \(\frac{\psi}{\theta}\) remains finite.

I now say that equation \Go{en-eq-574-4}{(4)} cannot admit two solutions. If it admitted two, \(V\) and \(V'\), the difference \(V-V'\) would satisfy the equation
\[D(V-V') = \theta e^{U}(V-V').\]

This equation is of the same form as \Go{en-eq-574-4}{(4)}, but \(\psi\) is zero. So the upper and lower bounds between which \(V-V'\) can vary are both zero, as we have just seen. Hence
\[V-V'=0. \quad \text{\Name{c. q. f. d.}}.\]

Likewise, the equation
\[DU = \theta e^{U} - \Phi\]
cannot admit two solutions, for if it admitted two, \(U\) and \(U+V\), we would have
\[DV = \theta e^{U}(e^{V}-1).\]

If \(V_1\) and \(V_0\) are the maximum and minimum of \(V\), we must have
\[e^{V_1} \leqq 1, \quad e^{V_0} \geqq 1,\]
hence
\[V_1 \leqq 0, \quad V_0 \geqq 0, \quad V_1 \geqq V \geqq V_0,\]
\NFolio{PO98}{166}which implies
\[V_1 = V = V_0 = 0. \quad \text{\Name{c. q. f. d.}}.\]

\Head{\HeadMark{2-h582}{VI. — The Equation Du=}VI. --- The Equation \(Du=\varphi\).}
I propose to integrate the equation
\[\EqKey{en-eq-583-1}Du = \varphi, \tag{1}\]
where \(u\) is the unknown function, which must be finite and continuous, as must its derivatives of the first two orders, and the function \(\varphi\) is given. It is as if we were asked for the final temperature at each point of the surface, assuming that the surface gives off no heat by radiation but that each element \(d\omega\) of the surface is the site of a heat source producing a quantity of heat \(-\varphi d\omega\) in unit time.

For the problem to be possible, we must first have
\[\EqKey{en-eq-584-2}\int \varphi d\omega = 0, \tag{2}\]
with the integral taken over the whole surface. Indeed, we found above that
\[\int Du d\omega = 0,\]
and in any case thermal equilibrium is obviously possible only if the \emph{total} quantity of heat supplied by the sources is zero.

Suppose this condition is met. To solve our problem, we will introduce a function that plays the same role as Green's function in potential theory.

Let us return to the algebraic curve
\[\EqKey{en-eq-586-3}f(Z,Z') = 0, \tag{3}\]
which is the same as curve \Go{en-eq-584-2}{(2)} in the preceding sections.

\NFolio{PO98}{167}Consider the Abelian integral
\[\EqKey{en-eq-587-4}J = \int R(Z,Z') dZ, \tag{4}\]
where \(R\) is a rational function of \(Z\) and \(Z'\).

Now let
\[\begin{aligned} &(Z=Z_0, Z'=Z_0'), \quad (Z=Z_1, Z'=Z_1'), \\ &(Z=U_0, Z'=U_0'), \quad (Z=U_1, Z'=U_1') \end{aligned}\]
be four analytic points on curve \Go{en-eq-586-3}{(3)}. The first two, \((Z_0,Z_0')\), \((Z_1,Z_1')\), will be the lower and upper limits of integral \Go{en-eq-587-4}{(4)}.

The integral itself will be an Abelian integral of the third kind having the two analytic points \((U_0,U_0')\), \((U_1,U_1')\) as its logarithmic singular points.

Thus, except at the analytic points \((U_0,U_0')\), \((U_1,U_1')\), the function \(J\) will be holomorphic. In the neighborhood of \((U_0,U_0')\) the difference
\[J + \log(Z_1-U_0) - \log(Z_0-U_0),\]
and in the neighborhood of \((U_1,U_1')\) the difference
\[J - \log(Z_1-U_1) + \log(Z_0-U_1),\]
will be holomorphic in \(Z_1\) and \(Z_0\).

To finish defining integral \Go{en-eq-587-4}{(4)}, we will assume that the real parts of its \(2p\) cyclic periods vanish.

The integral \(J\) does not change when we interchange the two analytic points
\[(Z_0,Z_0'), \quad (Z_1,Z_1')\]
with the two analytic points
\[(U_0,U_0'), \quad (U_1,U_1').\]

This is the result well known in the theory of Abelian functions as the \emph{Vertauschung von Parameter und Argument.}\Qm{1}\Qt{1}{``Interchange of parameter and argument.''}

\NFolio{PO98}{168}I will denote by \(M\), \(P\), \(M_1\), and \(P_1\) the points of the Klein surface that correspond to the four analytic points
\[(Z_1,Z_1'), \quad (Z_0,Z_0'), \quad (U_1,U_1'), \quad (U_0,U_0'),\]
and by
\[G(M,P;M_1,P_1)\]
the real part of the integral \(J\).

We see that
\[G, \quad G + \log\left|\frac{Z_1-U_0}{Z_0-U_0}\right|, \quad G - \log\left|\frac{Z_1-U_1}{Z_0-U_1}\right|\]
will be harmonic functions of \(X\) and \(Y\) (if we put \(Z_1=X+iY\)), the first at all analytic points except \(U_0\) and \(U_1\), the second in the neighborhood of \(U_0\), and the third in the neighborhood of \(U_1\).

Finally, we should note that the preceding definition would have to be modified if one of our four analytic points came to a point of curve \Go{en-eq-586-3}{(3)} where
\[\frac{df}{dZ'} = 0, \quad \frac{df}{dZ} \gtrless 0:\]
we would then need to replace the function \(Z\), which plays the leading role in our definition, with the function \(Z'\); or again, if one of the four analytic points came to a double point of curve \Go{en-eq-586-3}{(3)}, we would have to replace \(Z\) with
\[Z'' = \frac{P(Z,Z')}{Q(Z,Z')},\]
where \(P\) and \(Q\) are two polynomials that both vanish at the double point.

Let \(d\omega\) and \(d\omega_1\) be any two elements of the Klein surface, let \(M\) and \(M_1\) be the centers of gravity of these elements, and let \(P\) and \(P_1\) be any two \emph{fixed} points on the Klein surface. Let \(\varphi_1\) be any function of the coordinates of the point \(M_1\).

Consider the integral
\[v = \int G(M,P;M_1,P_1)\varphi_1 d\omega_1, \tag{5}\]
\NFolio{PO98}{169}taken over all the elements \(d\omega_1\) of the Klein surface. It is a function of the coordinates of the point \(M\).

I say first that this integral is finite if the function \(\varphi_1\) is itself finite. Indeed, the function \(G\) can become infinite only if the point \(M_1\) comes to \(M\) or \(P\) (it vanishes if \(M\) coincides with \(P\) and hence, by the Vertauschung, also if \(M_1\) coincides with \(P_1\)). But if \(M_1\) comes to \(M\) or \(P\), the function \(G\) becomes infinite logarithmically, so our integral remains finite and definite.

To look more closely, I divide the Klein surface into two regions: one, \(S'\), is just a small cap around the point \(M\); the other, \(S''\), contains the rest of the surface. I put
\[v = v' + v'',\]
where \(v'\) and \(v''\) are the same integral taken over \(S'\) and \(S''\), respectively.

I assume that the point \(M\) coincides with neither \(P\) nor \(P_1\).

Consider first the integral \(v''\). If \(M_1\) stays in the region \(S''\), which does not contain the point \(M\), the three distances \(MM_1\), \(MP\), and \(MP_1\) remain finite, and we can give an upper bound for the function \(G\) and for each of its derivatives.

The integral
\[\int H\varphi_1 d\omega_1,\]
where \(H\) is any derivative of \(G\), is not only finite but \emph{uniformly} convergent. We can therefore differentiate under the integral sign, and we see first that all the derivatives of \(v''\) are finite.

We then get
\[Dv'' = \int DG \varphi_1 d\omega_1 = 0,\]
since
\[DG = 0.\]

Now consider \(v'\). Since the portion \(S'\) of the surface is very \NFolio{PO98}{170}small, it can be represented in a one-to-one way on the \(Z\) plane, and we will have
\[v' = \int G\varphi_1\frac{d\omega_1}{d\Omega_1}d\Omega_1,\]
where \(d\Omega_1\) is the area of the element of the \(Z\) plane corresponding to the element \(d\omega_1\) of the Klein surface, and the integral is taken over all the elements \(d\Omega_1\) of the part of the \(Z\) plane corresponding to the region \(S'\).

But we have
\[G = \log|Z_1-U_1| + H,\]
where \(H\) is a harmonic function of \(X\) and \(Y\).

We will then have
\[\begin{aligned} v' &= v_1' + v_2', \\ v_1' &= \int \log|Z_1-U_1|\varphi_1\frac{d\omega_1}{d\Omega_1}d\Omega_1, \\ v_2' &= \int H\varphi_1\frac{d\omega_1}{d\Omega_1}d\Omega_1. \end{aligned}\]

We see first that we can differentiate the integral \(v_2'\) under the integral sign, so all the derivatives of \(v_2'\) are finite. Moreover, we have
\[\Delta v_2' = \int \Delta H\varphi_1\frac{d\omega_1}{d\Omega_1}d\Omega_1 = 0,\]
hence
\[Dv_2' = 0.\]

Next, the properties of the logarithmic potential tell us:

1° That \(v_1'\) is finite, as are its derivatives through order \(K\), if \(\varphi_1\) is finite, as are its derivatives through order \(K-1\);

2° That
\[\Delta v_1' = -2\pi\varphi\frac{d\omega}{d\Omega},\]
where \(\varphi\) and \(\frac{d\omega}{d\Omega}\) are the values taken by \(\varphi_1\) and \(\frac{d\omega_1}{d\Omega_1}\) when the \NFolio{PO98}{171}point \(M_1\) comes to \(M\). From this we conclude
\[Dv_1' = -2\pi\varphi.\]

In short, \(v\) is finite, as are its derivatives through order \(K\), if \(\varphi\) is finite, as are its derivatives through order \(K-1\), and we have
\[Dv = -2\pi\varphi.\]

I have assumed that \(M\) coincides with neither \(P\) nor \(P_1\).

If \(M\) coincides with \(P\), \(G\) and \(v\) vanish.

It remains for me to show that no singularity arises when \(M\) coincides with \(P_1\), and to do this I will show that the integral \(v\) does not depend on the position of the point \(P_1\).

If we replace \(P_1\) by another point \(P_2\), \(v\) becomes
\[\int G(M,P;M_1,P_2)\varphi_1 d\omega_1.\]

Since
\[G(M,P;M_1,P_1) = G(M,P;M_1,P_2) - G(M,P;P_1,P_2),\]
I see that \(v\) has increased by
\[\int G(M,P;P_1,P_2)\varphi_1 d\omega_1 = G(M,P;P_1,P_2)\int \varphi_1 d\omega_1.\]

Now this expression is zero by relation \Go{en-eq-584-2}{(2)}. So \(v\) has not changed. \Name{q. e. d.}

\emph{In short, the solution of equation} \Go{en-eq-583-1}{(1)} \emph{is given by the formula}
\[\EqKey{en-eq-619-6}u = -\frac{1}{2\pi}\int G(M,P;M_1,P_1)\varphi_1 d\omega_1. \tag{6}\]

The solution given by equation \Go{en-eq-619-6}{(6)} is not unique; we can obviously add an arbitrary constant to it. Apart from that, there is no other.

\NFolio{PO98}{172}What singles out the particular solution \Go{en-eq-619-6}{(6)} is that it vanishes at the point \(P\).

Solution \Go{en-eq-619-6}{(6)} satisfies an inequality that will be useful to us later.

Let \(\eta\) be any function that is always positive, and let \(\eta_1\) be the value of this function at the point \(M_1\). Let
\[\varphi = \psi\eta, \quad \varphi_1 = \psi_1\eta_1.\]

We will obviously have
\[|u| < (\text{max. of } |\psi|)\int \frac{|G|\eta_1 d\omega_1}{2\pi}.\]

The integral
\[\int \frac{|G|\eta_1 d\omega_1}{2\pi}\]
is a function of \(M\). The function under the integral sign can become infinite only in three cases: 1° if the point \(M\) comes to \(M_1\); 2° if the function \(\eta_1\) becomes infinite; 3° if the point \(M\) comes to \(P_1\).

To rule out this third case, I will draw a small closed curve around \(P_1\) and assume that the point \(M\) does not go inside it.

When the point \(M\) is near \(M_1\), the function \(G\) becomes infinite on the order of \(\log MM_1\). In addition, I will assume that the function \(\eta_1\) becomes infinite at certain points \(A\) corresponding to vertices of the second kind, and that it becomes infinite on the order of \(M_1A^{\frac{2-2n}{n}}\). I assume that there are no vertices of the third kind and that the function \(\eta_1\) is finite at all other points.

Then the integral
\[\int \frac{|G|\eta_1 d\omega_1}{2\pi}\]
is finite and even converges uniformly. Indeed, in the least favorable case, that is, if the point \(M\) coincides with a point \(A\) and if \(M_1\) is very close to \(M\), the function under the integral sign will become infinite \NFolio{PO98}{173}on the order of
\[MM_1^{\frac{2-2n}{n}}\log MM_1,\]
and the integral will not become infinite. We can therefore give this integral a bound \(\beta'\) and write
\[|u| < \beta'(\text{max. of } |\psi|). \tag{7}\]

This inequality holds provided that \(M\) does not go inside the curve around the point \(P_1\).

But we have seen that \(u\) does not depend on the position of the point \(P_1\) and does not change when \(P_1\) moves to \(P_2\); we will therefore have
\[|u| < \beta''(\text{max. of } |\psi|), \tag{7 \emph{bis}}\]
provided that \(M\) does not go inside a small curve around \(P_2\).

If \(\beta\) is then the larger of the two numbers \(\beta'\) and \(\beta''\), we will have
\[\EqKey{en-eq-631-8}|u| < \beta(\text{max. of } |\psi|), \tag{8}\]
whatever the position of the point \(M\).

This result holds provided the function \(\eta\) never becomes infinite except to order \(2-\frac{2}{n}<2\).

\emph{This is a condition that the function \(\theta e^{U}\) satisfies when there is no vertex of the third kind.}

\Head{\HeadMark{2-h634}{VII. — The Equation Du=-}VII. --- The Equation \(Du=\eta u-\varphi\).}
Let us consider the equation
\[\EqKey{en-eq-635-1}Du = \lambda\eta u - \varphi - \lambda\psi. \tag{1}\]

I will assume that the solution can be expanded in powers of \(\lambda\) and put it in the form
\[u = (u_0+c_0) + \lambda(u_1+c_1) + \lambda^{2}(u_2+c_2) + \ldots..\]

\NFolio{PO98}{174}The \(c_k\) are constants, and the \(u_k\) vanish at the point \(P\).

I then have the sequence of equations
\[\EqKey{en-eq-638-2}\left\{\begin{aligned} Du_0 &= -\varphi, \\ Du_1 &= \eta(u_0+c_0) - \psi, \\ Du_2 &= \eta(u_1+c_1), \\ Du_3 &= \eta(u_2+c_2), \\ \hdotsfor{2} \end{aligned}\right.. \tag{2}\]

For a solution to be possible, we must have
\[0 = \int \varphi d\omega = \int [\eta(u_0+c_0)-\psi] d\omega = \int \eta(u_1+c_1) d\omega = \ldots,\]
which gives us the sequence of equations
\[\EqKey{en-eq-639-3}\left\{\begin{aligned} c_0\int \eta d\omega &= \int \psi d\omega - \int \eta u_0 d\omega, \\ c_1\int \eta d\omega &= -\int \eta u_1 d\omega, \\ c_2\int \eta d\omega &= -\int \eta u_2 d\omega, \\ \hdotsfor{2} \end{aligned}\right.. \tag{3}\]

If these conditions are met, formula \Go{en-eq-619-6}{(6)} of the preceding section will allow us to calculate \(u_0\), \(u_1\), \(\ldots\).

Thus, provided that
\[\int \varphi d\omega = 0,\]
we can use equations \Go{en-eq-638-2}{(2)} and \Go{en-eq-639-3}{(3)} to calculate in succession first \(u_0\), then \(c_0\), \(u_1\), \(c_1\), \(u_2\), \(c_2\), \(\ldots\).

Let \(\gamma_1\), \(\gamma_2\), \(\ldots\) be the maxima of \(|u_1|\), \(|u_2|\), \(\ldots\).

\emph{If the function \(\eta\) is assumed always positive,} we have
\[|c_1|\int \eta d\omega < \int \eta|u_1| d\omega < \gamma_1\int \eta d\omega,\]
\NFolio{PO98}{175}whence
\[|c_1| < \gamma_1,\]
and likewise
\[|c_2| < \gamma_2, \quad |c_3| < \gamma_3, \quad \ldots..\]

Inequality \Go{en-eq-631-8}{(8)} of the preceding section then gives us
\[\gamma_2 < \beta(\text{max. of } |u_1+c_1|) < 2\beta\gamma_1,\]
and likewise
\[\gamma_3 < 2\beta\gamma_2, \quad \gamma_4 < 2\beta\gamma_3, \quad \ldots..\]

The series
\[\sum \lambda^{k}\gamma_k\]
therefore converges provided that
\[2\beta\lambda < 1;\]
under this condition, then, the series
\[\EqKey{en-eq-645-4}\sum \lambda^{k}(u_k+c_k) \tag{4}\]
converges uniformly.

If \(u\) is the sum of this series, then \(u\) is a finite and continuous function of the coordinates of \(M\).

On the other hand, we have, since the series converges uniformly,
\[\int \eta u d\omega = \int \eta(u_0+c_0) d\omega + \lambda\int \eta(u_1+c_1) d\omega + \ldots = \int \psi d\omega.\]

We can then use formula \Go{en-eq-619-6}{(6)} of the preceding section to find a function \(v\) that satisfies the equation
\[Dv = \lambda\eta u - \varphi - \lambda\psi.\]

I say that this function \(v\) is identical to \(u\).

Indeed, let us put
\[\begin{aligned} u &= (u_0+c_0) + \lambda(u_1+c_1) + \ldots + \lambda^{n}(u_n+c_n) + R_n, \\ v &= (u_0+c_0) + \lambda(u_1+c_1) + \ldots + \lambda^{n+1}(u_{n+1}+c_{n+1}) + S_n; \end{aligned}\]
\NFolio{PO98}{176}we get
\[DS_n = \lambda\eta R_n.\]

Since series \Go{en-eq-645-4}{(4)} converges uniformly, we have
\[|R_n| < K(2\lambda\beta)^{n},\]
where \(K\) is a constant we can specify; we conclude that
\[|S_n| < K(2\lambda\beta)^{n+1}.\]

As \(n\) increases without bound, \((2\lambda\beta)^{n}\) and therefore \(|R_n|\) and \(|S_n|\) tend to zero. The difference \(u-v\) is given by
\[u-v = R_n - S_n - \lambda^{n+1}(u_{n+1}+c_{n+1}) < |R_n| + |S_n| + 2\lambda^{n+1}\gamma_{n+1}.\]

It therefore tends to zero as \(n\) increases without bound, and since it does not depend on \(n\), it is zero. So \(u=v\). So \(u\) satisfies the equation
\[Du = \lambda\eta u - \varphi - \lambda\psi. \quad \text{\Name{c. q. f. d.}}.\]

This proof assumes that \(\eta\), \(\varphi\), and \(\psi\) remain finite, or can become infinite only at certain points (which would correspond to vertices of the second kind), and then \emph{only to order} \(2-\frac{2}{n}<2\).

I will end with the following remark:

If, in a certain region of the Klein surface, \(\eta\), \(\varphi\), and \(\psi\) are finite along with all their derivatives, the same is true of \(u\).

Consider the equation \(Dv=\theta\), which we can integrate by formula \Go{en-eq-619-6}{(6)} of the preceding section.

We have seen that if \(\theta\) is finite in a certain region, along with its derivatives through order \(K\), then \(v\) will be finite along with its derivatives through order \(K+1\).

Let us apply this result to the equation
\[Du = \lambda\eta u - \varphi - \lambda\psi.\]

Since \(u\) is finite, the right-hand side is finite; so \(u\) is finite, \NFolio{PO98}{177}as are its first-order derivatives; so the right-hand side is finite, as are its first-order derivatives; so \(u\) is finite along with its derivatives of the first two orders, and so on\(\ldots\) \Name{q. e. d.}

Now suppose we know how to integrate the equation
\[\EqKey{en-eq-661-5}Du = \eta u - \varphi, \tag{5}\]
and let us set out to integrate
\[\EqKey{en-eq-661-6}Du = (\eta+\lambda\eta')u - \varphi. \tag{6}\]

The two functions \(\eta\) and \(\eta'\) are assumed always positive.

Let
\[u = u_0 + \lambda u_1 + \lambda^{2}u_2 + \ldots;\]
equation \Go{en-eq-661-6}{(6)} gives us the sequence of equations
\[\EqKey{en-eq-663-7}\left\{\begin{aligned} Du_0 &= \eta u_0 - \varphi, \\ Du_1 &= \eta u_1 + \eta' u_0, \\ Du_2 &= \eta u_2 + \eta' u_1, \\ \hdotsfor{2} \end{aligned}\right.. \tag{7}\]

Since equations \Go{en-eq-663-7}{(7)} are of the form \Go{en-eq-661-5}{(5)}, we know how to integrate them, and they give us \(u_0\), \(u_1\), \(u_2\), \(\ldots\) in succession.

The principles of Section V give us the following inequalities:
\[\begin{aligned} |u_0| &< \text{max. of } \left|\frac{\varphi}{\eta}\right|, \\ |u_1| &< \text{max. of } \left|\frac{\eta' u_0}{\eta}\right|, \\ |u_2| &< \text{max. of } \left|\frac{\eta' u_1}{\eta}\right|, \\ \hdotsfor{2} \end{aligned}.\]

Now let \(\gamma_k\) be the maximum of \(|u_k|\) and \(\beta\) that of \(\left|\frac{\eta'}{\eta}\right|\); we get
\[\gamma_1 < \beta\gamma_0, \quad \gamma_2 < \beta\gamma_1, \quad \ldots..\]

\NFolio{PO98}{178}So the series
\[\EqKey{en-eq-667-8}u_0 + \lambda u_1 + \lambda^{2}u_2 + \ldots \tag{8}\]
converges uniformly provided that
\[|\lambda\beta| < 1.\]

I assumed above that we knew how to integrate equation \Go{en-eq-661-5}{(5)}; to make this assumption precise, we know how to integrate it whatever the function \(\varphi\) may be, provided that the ratio \(\left|\frac{\varphi}{\eta}\right|\) is bounded. I also assumed above that the ratio \(\left|\frac{\eta'}{\eta}\right|\) has an upper bound, and it is this upper bound that I called \(\beta\).

Let \(u\) then be the sum of series \Go{en-eq-667-8}{(8)}; this sum is finite, so we know how to integrate the equation
\[Dv = \eta v + \lambda\eta' u - \varphi,\]
since the ratio
\[\left|\frac{\lambda\eta' u - \varphi}{\eta}\right|\]
is bounded.

I say that the integral \(v\) of this equation is precisely equal to \(u\).

Indeed, let
\[\begin{aligned} u &= u_0 + \lambda u_1 + \ldots + \lambda^{n}u_n + R_n, \\ v &= u_0 + \lambda u_1 + \ldots + \lambda^{n+1}u_{n+1} + S_n; \end{aligned}\]
then we have
\[DS_n = \eta S_n + \lambda\eta' R_n.\]

Now
\[|R_n| < K(\lambda\beta)^{n}, \quad K \text{ being a constant.}\]

The principles of Section V then give
\[|S_n| < \text{max. of } \left|\frac{\lambda\eta' R_n}{\eta}\right| < K(\lambda\beta)^{n+1}.\]

\NFolio{PO98}{179}So the difference
\[u - v = R_n - S_n - \lambda^{n+1}u_{n+1}\]
tends to zero as \(n\) tends to \(\infty\); it is therefore zero, and \(u=v\).

\Right{\Name{c. q. f. d.}}
We could then prove, as above, that if \(\eta\), \(\varphi\), and \(\eta'\) are finite in a certain region along with all their derivatives, the same is true of \(u\).

Let us now consider the equation
\[\EqKey{en-eq-677-9}Du = \eta u - \varphi \tag{9}\]
and put
\[\begin{gathered} \lambda_1 + \lambda_2 + \ldots + \lambda_p = 1, \\ \varphi = \varphi_1 + \lambda_1\psi_1. \end{gathered}\]

The \(\lambda\) are positive constants; the function \(\varphi_1\) is subject to the single condition
\[\int \varphi_1 d\omega = 0,\]
but is otherwise arbitrary.

We will integrate in succession the equations
\[\EqKey{en-eq-679-10}\left\{\begin{aligned} Du &= \lambda_1\eta u - \varphi_1 - \lambda_1\psi_1, \\ Du &= \lambda_1\eta u + \lambda_2\eta u - \varphi, \\ Du &= (\lambda_1+\lambda_2)\eta u + \lambda_3\eta u - \varphi, \\ \hdotsfor{2}, \\ Du &= (\lambda_1+\lambda_2+\ldots+\lambda_{p-1})\eta u + \lambda_p\eta u - \varphi. \end{aligned}\right. \tag{10}\]

The first equation in \Go{en-eq-679-10}{(10)} is of the form \Go{en-eq-635-1}{(1)}; we can therefore integrate it provided that
\[\lambda_1 < \frac{1}{2\beta},\]
\NFolio{PO98}{180}where \(\beta\) is the quantity that appears in inequality \Go{en-eq-667-8}{(8)} of the preceding section.

The other equations in \Go{en-eq-679-10}{(10)} are of the form \Go{en-eq-661-6}{(6)}; we make them identical to equation \Go{en-eq-661-6}{(6)} by changing
\[\begin{array}{rlll} \lambda_1\eta \text{ to } \eta, & \eta \text{ to } \eta', & \lambda_2 \text{ to } \lambda, & \text{for the } 2^{\text{e}} \text{ equation (10),} \\ (\lambda_1+\lambda_2)\eta \text{ to } \eta, & \eta \text{ to } \eta', & \lambda_3 \text{ to } \lambda, & \text{for the } 3^{\text{e}} \text{ equation (10),} \\ \ldots & \ldots & \ldots & \ldots, \\ (\lambda_1+\lambda_2+\ldots+\lambda_{p-1})\eta \text{ to } \eta; & \eta \text{ to } \eta', & \lambda_p \text{ to } \lambda, & \text{for the } p^{\text{ième}} \text{ equation (10).} \end{array}\]

We can therefore integrate these equations \Go{en-eq-679-10}{(10)} \emph{in succession}, provided that
\[\lambda_2 < \frac{1}{\text{max of } \frac{\eta}{\lambda_1\eta}}, \quad \lambda_3 < \frac{1}{\text{max of } \frac{\eta}{(\lambda_1+\lambda_2)\eta}}, \quad \ldots,\]
or
\[\lambda_2 < \lambda_1, \quad \lambda_3 < \lambda_1+\lambda_2, \quad \ldots, \quad \lambda_p < \lambda_1+\lambda_2+\ldots+\lambda_{p-1}.\]

Now we can always meet these conditions and satisfy the relations
\[\lambda_1 + \lambda_2 + \ldots + \lambda_p = 1, \quad \lambda_1 < \frac{1}{2\beta}\]
by choosing the integer \(p\) large enough.

\emph{So we can integrate equation} \Go{en-eq-677-9}{(9)}, \emph{provided that:}

1° \emph{The ratio \(\left|\frac{\varphi}{\eta}\right|\) is bounded;}

2° \emph{\(\eta\) is always positive and does not vanish;}

3° \emph{\(\eta\) is finite everywhere or can become infinite only at a finite number of points} (corresponding to vertices of the second kind) \emph{and only to order} \(2-\frac{2}{n}<2\).

The integral \(u\) is finite and continuous everywhere.

If, in a certain region, the given functions \(\eta\) and \(\varphi\) are finite along with all their derivatives, the same is true of \(u\).

\NFolio{PO98}{181}\Head{\HeadMark{2-h690}{VIII. — Extension to Vertices of the Third Kind}VIII. --- Extension to Vertices of the Third Kind.}
The preceding results apply provided that the function \(\eta\) becomes infinite only at a finite number of points and only to order \(2-\frac{2}{n}<2\).

This is the condition that the function \(\theta e^{U}\) satisfies if there are no vertices of the third kind. But at vertices of the third kind, this function \(\theta e^{U}\) becomes infinite in the same way that
\[\frac{1}{x^{2}\log^{2}x}\]
becomes infinite at \(x=0\).

We are thus led to examine what happens when the function \(\eta\) becomes infinite at certain points (vertices of the third kind) in such a way that the product
\[\eta\overline{MK}^{2}\log^{2}\overline{MK}\]
tends to a definite finite limit as the point \(M\) comes arbitrarily close to the vertex \(K\) of the third kind.

In this case the integral
\[\int \frac{|G|\eta_1 d\omega_1}{2\pi},\]
considered at the end of Section VI, is not finite when the point \(M\) reaches \(K\); so we cannot assign it an upper bound \(\beta'\); so we can no longer write inequality \Go{en-eq-667-8}{(8)} of Section VI.

If we now take up equations \Go{en-eq-635-1}{(1)}, \Go{en-eq-638-2}{(2)}, and \Go{en-eq-639-3}{(3)} of Section VII again, we can still form the functions \(u_0\), \(u_1\), \(u_2\), and so on; but we can no longer write the inequalities
\[\gamma_3 < 2\beta\gamma_2, \quad \gamma_4 < 2\beta\gamma_3, \quad \ldots,\]
nor therefore claim that the series
\[S = \sum \lambda^{k}(u_k+c_k)\]
converges.

\NFolio{PO98}{182}Moreover, it is easy to see that
\[u_1, \quad u_2, \quad u_3, \quad \ldots\]
become infinite at the vertex \(K\) of the third kind, each with the same order of magnitude as the corresponding term in
\[\log\log MK, \quad \log^{2}\log MK, \quad \log^{3}\log MK, \quad \ldots..\]

Nevertheless, we will see later that the series \(S\) converges at every point of the Klein surface except at the vertices of the third kind, and that its sum tends to a definite finite limit as the point \(M\) approaches one of these vertices.

One might say, in a shorthand but not quite correct way, that at vertices of the third kind the sum of the series is finite, even though each of its terms is infinite.

A simple example will make my meaning clearer.

Let \(\lambda\) be a positive number and consider the function \(x^{\lambda}\); we can expand it in powers of \(\lambda\) and write
\[x^{\lambda} = 1 + \frac{\lambda\log x}{1} + \frac{\lambda^{2}\log^{2}x}{1\cdot 2} + \ldots + \frac{\lambda^{n}\log^{n}x}{1\cdot 2\ldots n}+ \ldots..\]

Each term becomes infinite at \(x=0\), but the sum of the series \(x^{\lambda}\) remains finite.

So we will still be able to integrate equation \Go{en-eq-635-1}{(1)} of Section VII.

But in establishing all these propositions we will run into many difficulties. The same difficulties, still not overcome, turn up in M. Picard's method and in all methods of successive approximations.

To overcome them, we will proceed in stages.

Let us first suppose there is just one vertex of the third kind, which we will call \(K\), and set out to integrate the equation
\[\EqKey{en-eq-705-1}Du = \zeta\varphi. \tag{1}\]

In this equation, \(\zeta\) and \(\varphi\) are two given functions, and the latter \NFolio{PO98}{183}is finite everywhere. As for \(\zeta\), it is positive everywhere and finite except at the point \(K\), where it is infinite like
\[\frac{1}{MK^{2}\log^{3}MK};\]
at vertices of the second kind, if there are any, where it becomes infinite like \(\eta\); and at the point \(P_1\), where it may become infinite like \(\log MP_1\).

The solution of equation \Go{en-eq-705-1}{(1)} is given by the formula
\[u = \int \zeta_1\varphi_1 G(M,K;M_1,P_1) d\omega_1,\]
analogous to formula \Go{en-eq-661-6}{(6)} of Section VI.

We could establish this by arguments altogether like those of Section VI, which there is no need to repeat here.

Notice, though, that the condition
\[\int \zeta\varphi d\omega = 0\]
is no longer necessary here, since the function \(u\) can become infinite at \(M=P_1\).

With that understood, we obviously have
\[|u| < \gamma\int \zeta_1|G(M,K;M_1,P_1)| d\omega_1.\]

Let us study the integral \(\int \zeta_1|G(M,K;M_1,P_1)| d\omega_1\).

It is a function of the coordinates of the point \(M\) and can have a singularity only when \(M\) reaches \(K\) or \(P_1\).

First, what happens when \(M\) is near \(K\)? Let us divide the Klein surface into two parts by a small closed curve surrounding the point \(K\).

First we have the region \(S\) outside the small closed curve; the corresponding part of the integral will be very small, of order \(MK\).

Now consider the region \(S'\) inside this small curve; \NFolio{PO98}{184}if both points \(M\) and \(M_1\) lie in this region, \(G\) will be of the same order of magnitude as
\[\log\frac{MM_1\cdot KP_1}{MP_1\cdot KM_1}\]
or as
\[\log\frac{MM_1}{KM_1};\]
that is, we can find a quantity \(\beta\) such that
\[\begin{gathered} |G| < \beta\left|\log\frac{MM_1}{KM_1}\right|, \\\zeta_1 < \beta'\frac{1}{KM_1^{2}|\log^{3}KM_1|}, \\ d\omega_1 < \beta'' KM_1 d(KM_1) d\varepsilon, \end{gathered}\]
where \(\varepsilon\) is the angle between \(KM_1\) and \(KM\).

If, then, for brevity we put
\[\begin{gathered} KM_1 = \rho, \quad KM = r, \\ MM_1 = \delta = \sqrt{r^{2}+\rho^{2}-2r\rho\cos\varepsilon}, \quad b = \beta\beta'\beta'', \end{gathered}\]
our integral will be less than
\[b\int \left|\log\frac{\delta}{\rho}\right|\frac{d\rho d\varepsilon}{\rho|\log^{3}\rho|}.\]

We will suppose that our small closed curve has equation
\[\rho = R,\]
that is, that it is the intersection of the Klein surface with a sphere of radius \(R\) centered at \(K\).

The integral must then be taken between the limits \(0\) and \(2\pi\) for \(\varepsilon\), and \(0\) and \(R\) for \(\rho\); if we regard \(\rho\) and \(\varepsilon\) as the polar coordinates of a point in a plane, which we will again call \(M_1\), the integral is taken inside a circle of radius \(R\), whose center can again be called \(K\).

Similarly, we will regard \(r\) and \(0\) as the polar coordinates of another point, which we will again call \(M\); and the distance \(MM_1\) between these two points in the plane will still equal \(\delta\).

\NFolio{PO98}{185}We will then divide the disk of radius \(R\) into two regions, in one of which
\[\delta > \rho, \quad MM_1 > KM_1, \quad \left|\log\frac{MM_1}{KM_1}\right| = \log\frac{MM_1}{KM_1},\]
in the other
\[\delta < \rho, \quad MM_1 < KM_1, \quad \left|\log\frac{MM_1}{KM_1}\right| = \log\frac{KM_1}{MM_1}.\]

These two regions are separated by the line \(\pi\), the perpendicular bisector of \(MK\).

The integral over the first region is greater than the integral over the second.

First, the region of integration is larger; second, if we consider two points \(M_1\) that are mirror images across \(\pi\), one in the first region and the other in the second, we see that the value of
\[\frac{1}{\rho\log^{3}\rho}\]
is greater for the first point than for the second, while the value of
\[\left|\log\frac{\delta}{\rho}\right|\]
is the same for both.

Our integral is therefore less than
\[2b\int \left|\log\frac{\delta}{\rho}\right|\frac{d\rho d\varepsilon}{\rho|\log^{3}\rho|},\]
with the integration taken over the first region alone. But in this region we have
\[\begin{aligned} \left|\log\frac{\delta}{\rho}\right| = \log\frac{\delta}{\rho} = \log\frac{MM_1}{KM_1} &< \log\frac{KM_1+MK}{KM_1} \\ &= \log\left(1+\frac{MK}{KM_1}\right) = \log\left(1+\frac{r}{\rho}\right). \end{aligned}\]

\NFolio{PO98}{186}So our integral is less than
\[2b\int \log\left(1+\frac{r}{\rho}\right)\frac{d\rho d\varepsilon}{\rho|\log^{3}\rho|},\]
or \emph{a fortiori} less than the same integral taken over the entire disk of radius \(R\), that is, less than
\[4\pi b\int_{0}^{R} \log\left(1+\frac{r}{\rho}\right)\frac{d\rho}{\rho|\log^{3}\rho|}.\]

Let us split the integral as follows:
\[\int_{0}^{R} = \int_{0}^{r} + \int_{r}^{R_0} + \int_{R_0}^{R}.\]

The letter \(R_0\) denotes a quantity we will specify more fully later, but which must be \(>r\).

First consider the third integral, taken from \(R_0\) to \(R\): between these limits we have
\[\log\left(1+\frac{r}{\rho}\right) < \frac{r}{\rho}.\]

The integral is therefore less than
\[r\int \frac{d\rho}{\rho^{2}|\log^{3}\rho|} < r\int \frac{d\rho}{\rho^{2}} < \frac{r}{R_0}.\]

Now consider the second integral, taken from \(r\) to \(R_0\): between these limits we have
\[r < \rho, \quad \log\left(1+\frac{r}{\rho}\right) < \log 2,\]
and the integral is less than
\[\log 2\int \frac{d\rho}{\rho|\log^{3}\rho|} = \frac{\log 2}{2}\left(\frac{1}{\log^{2}R_0} - \frac{1}{\log^{2}r}\right) < \frac{\log 2}{2\log^{2}R_0}.\]

Finally, we come to the first integral, taken from \(0\) to \(r\); between these limits \NFolio{PO98}{187}we have
\[\rho < r; \quad \log\left(1+\frac{r}{\rho}\right) = \log\left(1+\frac{\rho}{r}\right) + \log\frac{r}{\rho} < \log 2 + \log\frac{r}{\rho}.\]

The integral is therefore less than
\[\log 2\int \frac{d\rho}{\rho|\log^{3}\rho|} + \int \log\frac{r}{\rho}\frac{d\rho}{\rho|\log^{3}\rho|} = \frac{\log 2}{\log^{2}r} + \frac{1}{2|\log r|}.\]

So our integral is less than
\[4\pi b\frac{r}{R_0} + 2\pi b\log 2\frac{1}{\log^{2}R_0} + \frac{4\pi b\log 2}{\log^{2}r} + \frac{2\pi b}{|\log r|},\]
whatever \(R_0\) may be; taking, for instance, \(R_0=\sqrt{r}\), we see that our integral is of the order of magnitude of
\[\frac{1}{|\log r|} = \frac{1}{|\log MK|}.\]

Now suppose \(M\) is very close to \(P_1\).

We can find a positive quantity \(H\) such that we always have
\[|G| < |\log MM_1| + |\log MP_1| + |\log KM_1| + H;\]
indeed, if one of the distances \(MM_1\), \(MP_1\), \(KM_1\) is very small (say \(MM_1\)), then \(G\) is equal to \(\pm\log MM_1 +\) a finite quantity.

If two of these distances are very small, say \(MP_1\) and \(KM_1\), we can reduce this to the preceding case by introducing an auxiliary point \(K'\) and writing
\[G(M,K;M_1,P_1) = G(M,K';M_1,P_1) + G(K',K;M_1,P_1).\]

For each of the functions \(G\) on the right-hand side, only one of the distances is very small.

Now the integrals
\[\int H\zeta_1 d\omega_1 \quad \int |\log MM_1|\zeta_1 d\omega_1, \quad \int |\log KM_1|\zeta_1 d\omega_1\]
\NFolio{PO98}{188}are finite; the integral
\[\int |\log MP_1|\zeta_1 d\omega_1 = |\log MP_1|\int \zeta_1 d\omega_1\]
is of order \(|\log MP_1|\).

It follows that the integral
\[\int |G|\zeta_1 d\omega_1\]
is finite, except near the point \(K\), where it is of order \(\frac{1}{|\log MK|}\), and near the point \(P_1\), where it is of order \(|\log MP_1|\).

So there is a quantity \(b'\) such that
\[\int |G|\zeta_1 d\omega_1 < b'\left|\frac{\log MP_1}{\log MK}\right|,\]
and consequently such that
\[\EqKey{en-eq-740-3}|u| < \gamma b'\left|\frac{\log MP_1}{\log MK}\right|. \tag{3}\]

If we now put
\[\eta u = \zeta\varphi'\]
and notice that we can find a quantity \(\varepsilon\) such that
\[\frac{\eta}{\zeta} < \varepsilon\left|\frac{\log MK}{\log MP_1}\right|,\]
we get
\[|\varphi'| < \alpha\gamma \quad (\alpha = b'\varepsilon). \tag{4}\]

Let \(\gamma'\) then be the maximum of \(|\varphi'|\); we can find a quantity \(\alpha\) depending only on the points \(K\) and \(P_1\) such that we always have
\[\EqKey{en-eq-742-5}\gamma' < \alpha\gamma. \tag{5}\]

\NFolio{PO98}{189}Let us now consider the equation
\[\EqKey{en-eq-743-6}Du = \lambda\eta u + \varphi \tag{6}\]
and set out to find a solution \(u\) that vanishes at the point \(K\) and may become infinite at the point \(P_1\) like \(\log MP_1\).

Let us try to expand this solution in powers of \(\lambda\), and let
\[\EqKey{en-eq-744-7}u = u_0 + \lambda u_1 + \lambda^{2}u_2 + \ldots.. \tag{7}\]

Introducing a sequence of functions \(\varphi_0\), \(\varphi_1\), \(\ldots\), we get the following sequence of equations:
\[\begin{array}{ll} \zeta\varphi_0 = \varphi; & Du_0 = \zeta\varphi_0; \\ \zeta\varphi_1 = \eta u_0; & Du_1 = \zeta\varphi_1; \\ \zeta\varphi_2 = \eta u_1; & Du_2 = \zeta\varphi_2; \\ \hdotsfor{2} \end{array},\]
which we will treat as we did equation \Go{en-eq-705-1}{(1)}.

If, then, \(|\varphi_0|\) is bounded and \(\gamma_0\) is its maximum, and if \(\gamma_k\) is the maximum of \(|\varphi_k|\), then by inequalities \Go{en-eq-742-5}{(5)} and \Go{en-eq-740-3}{(3)} we have
\[\gamma_k < \alpha\gamma_{k-1} < \alpha^{k}\gamma_0; \quad |u_k| < b'\gamma_k\left|\frac{\log MP_1}{\log MK}\right|.\]

Series \Go{en-eq-744-7}{(7)} therefore converges provided that
\[\lambda\alpha < 1,\]
and gives us the solution of equation \Go{en-eq-743-6}{(6)}.

If we had had
\[\int \zeta\varphi_0 d\omega = \int \zeta\varphi_1 d\omega = \ldots = \int \zeta\varphi_k d\omega = \ldots = 0,\]
the functions \(u_0\), \(u_1\), \(\ldots\) would have been independent of the position of the point \(P_1\), as I explained in § VI; we could therefore have \NFolio{PO98}{190}asserted that these functions, and consequently the function \(u\), remain finite, even at the point \(P_1\). That is the argument at the end of § VI.

Now take the equation
\[\EqKey{en-eq-749-8}Du = \lambda\eta u + \varphi + \mu\psi; \tag{8}\]
\(\varphi\) and \(\psi\) are two given functions; \(\mu\) is an undetermined constant that I will assume can be expanded in powers of \(\lambda\),
\[\mu = \mu_0 + \lambda\mu_1 + \lambda^{2}\mu_2 + \ldots,\]
and the problem is to determine \(u\) and \(\mu\) so that \(u\) is finite everywhere and vanishes at \(K\).

I assume that \(\int \psi d\omega\) is not zero.

We have the sequence of equations
\[\begin{array}{lll} \int \varphi d\omega + \mu_0\int \psi d\omega = 0; & \zeta\varphi_0 = \varphi + \mu_0\psi; & Du_0 = \zeta\varphi_0; \\ \int \eta u_0 d\omega + \mu_1\int \psi d\omega = 0; & \zeta\varphi_1 = \eta u_0 + \mu_1\psi; & Du_1 = \zeta\varphi_1; \\ \int \eta u_1 d\omega + \mu_2\int \psi d\omega = 0; & \zeta\varphi_2 = \eta u_1 + \mu_2\psi; & Du_2 = \zeta\varphi_2; \\ \hdotsfor{3} \end{array},\]
which we will treat as we did equation \Go{en-eq-705-1}{(1)}; the properties of equation \Go{en-eq-705-1}{(1)} will still hold, but there is more. Because of the relation
\[\int \zeta\varphi_k d\omega = 0,\]
the function \(u_k\) will not depend on the position of the point \(P_1\), so that, by choosing the constant \(b'\) suitably, we can replace inequality \Go{en-eq-740-3}{(3)} by
\[|u_k| < \frac{b'\gamma_k}{|\log MK|},\]
which allows us to write
\[\left|\int \eta u_k d\omega\right| < \varepsilon'\gamma_k,\]
\NFolio{PO98}{191}where \(\varepsilon'\) is a new constant, and finally
\[|\mu_{k+1}| < \varepsilon''\gamma_k,\]
where \(\frac{\varepsilon'}{\varepsilon''}\) denotes the value of \(\left|\int \psi d\omega\right|\).

Let \(\alpha'\) be a quantity greater than the maximum of \(\left|\frac{\psi}{\zeta}\right|\); we have
\[\zeta\varphi_k = \eta u_{k-1} + \mu_k\psi,\]
and we can find a quantity \(\alpha\) depending only on the point \(K\) such that
\[\frac{\eta}{\zeta} < \frac{\alpha}{b'}|\log MK|.\]

We then get
\[\gamma_k < (\alpha+\alpha'\varepsilon'')\gamma_{k-1}.\]

Series \Go{en-eq-744-7}{(7)} therefore converges provided that
\[\lambda(\alpha+\alpha'\varepsilon'') < 1. \quad \text{\Name{c. q. f. d.}}.\]

Let us state the result we have reached.

\emph{We can satisfy equation} \Go{en-eq-749-8}{(8)} \emph{in such a way that \(u\) vanishes at \(K\) and is always finite, provided that the ratios}
\[\frac{\varphi}{\zeta}, \frac{\psi}{\zeta}\]
\emph{are bounded.}

Now let \(v\) be a function defined as follows:

Draw a small closed curve around \(K\), and let \(A\) be the value of \(Z\) corresponding to the vertex \(K\) of the third kind.

Inside the small curve, \(v\) will equal \(\log\left|\frac{1}{Z-A}\right|\).

Outside it, \(v\) can neither vanish nor become infinite.

Finally, everywhere except at the point \(K\), \(v\) is finite along with its derivatives of the first three orders.

Let \(h\) be any constant exponent.

Inside the small curve, we have
\[Dv^{h} = \Delta v^{h}\frac{d\Omega}{d\omega}; \quad \Delta v^{h} = \frac{h(h-1)}{|Z-A|^{2}}\log^{h-2}\left|\frac{1}{Z-A}\right|.\]

\NFolio{PO98}{192}Let us first make a special assumption about \(\eta\) and suppose that inside the small curve \(\eta\) reduces to
\[\frac{1}{|Z-A|^{2}\log^{2}\left|\frac{1}{Z-A}\right|}\frac{d\Omega}{d\omega}.\]

I will call this particular function \(\eta\) that satisfies the condition \(\eta_0\).

It is clear, then, that inside the small curve we have
\[Dv^{h} = \lambda\eta_0 v^{h}\]
if we assume
\[\lambda = h(h-1).\]

So I can put
\[Dv^{h} = \lambda\eta_0 v^{h} + \psi,\]
where \(\psi\) is zero inside the small curve and remains finite outside it, except at vertices of the second kind, where the ratio \(\frac{\psi}{\eta_0}\) and consequently the ratio \(\left|\frac{\psi}{\zeta}\right|\) remain finite.

Suppose, then, that we have the equation
\[Du = \lambda'\eta_0 u + \varphi + \mu\psi, \tag{8 \emph{bis}}\]
where \(\left|\frac{\varphi}{\zeta}\right|\) is bounded and \(\psi\) is the function we have just defined.

In this equation, \(\mu\) is an undetermined constant, so the equation has the same form as equation \Go{en-eq-749-8}{(8)}. But we have several things to note:

1° The integral \(\int \psi d\omega\) cannot be zero; indeed, we have
\[\int \psi d\omega = -\lambda\int \eta_0 v^{h} d\omega,\]
and \(\eta_0\) and \(v\) are necessarily positive.

2° The function \(\psi\) depends on \(\lambda\); it can even be expanded in powers of \(\lambda\); indeed, we easily find
\[Dv^{h} = hv^{h-1}Dv + h(h-1)v^{h-2}E(v,v).\]

\NFolio{PO98}{193}We see that \(h\) can be expanded in powers of \(\lambda\), and that the same is true of \(v^{h}\) \emph{outside the small curve}, since in that region \(v\) neither vanishes nor becomes infinite; so the same is true of \(Dv^{h}\).

Inside the small curve \(\psi\) is zero, and outside it
\[\psi=Dv^{h}-\lambda\eta_{0}v^{h}\]
can be expanded in powers of \(\lambda\).

We can then solve equation (8 \emph{bis}) in such a way that \(u\) vanishes at the point \(K\), provided that
\[\lambda'(\alpha+\alpha'\varepsilon'')<1.\]

In this inequality, \(\alpha\) depends only on the position of the point \(K\), so it does not depend on \(\lambda\); the same is true of the quantity \(\varepsilon'\) defined above, but not of \(\alpha'\) and \(\frac{\varepsilon'}{\varepsilon''}\).

Indeed, \(\alpha'\) must be greater than the maximum of \(\left|\frac{\psi}{\zeta}\right|\), and \(\frac{\varepsilon'}{\varepsilon''}\) is equal to \(\left|\int\psi d\omega\right|\).

Now we have
\[\psi=hv^{h-1}Dv+h(h-1)v^{h-2}E(v,v)-\lambda\eta_{0}v^{h}.\]

Inside the small curve \(\psi\) is zero; outside it \(\frac{\eta_{0}}{\zeta}\) is bounded.

We have
\[\lambda=h(h-1);\]
as an equation for \(h\), this has two roots, one negative and one positive (since we assume \(\lambda\) is positive). We will take the negative root; its absolute value is less than \(\lambda\).

If, then, \(v_{0}\) is the smallest value of \(v\) outside the small curve, we can find a constant \(A\) such that
\[\left|\frac{\psi}{\zeta}\right|<A\lambda v_{0}^{h}.\]

\NFolio{PO98}{194}If we now consider
\[\int\psi d\omega=-\lambda\int\eta_{0}v^{h}d\omega,\]
we see that this expression is greater in absolute value than
\[\lambda\int\eta_{0}v^{h}d\omega,\]
where the integral is taken not over the entire Klein surface but over the region outside the small curve; indeed, the elements omitted from the integral are necessarily positive.

If \(v_{1}\) is the greatest value of \(v\) outside the small curve, then since \(h\) is negative we have
\[v^{h}>v_{1}^{h},\]
and consequently
\[\lambda\int\eta_{0}v^{h}d\omega>\lambda v_{1}^{h}\int\eta_{0}d\omega,\]
or
\[\left|\int\psi d\omega\right|>B\lambda v_{1}^{h},\]
where \(B\) is a constant.

The condition that \(\frac{\alpha'\varepsilon''}{\varepsilon'}\) must satisfy is
\[\frac{\alpha'\varepsilon''}{\varepsilon'}>\frac{A}{B}\left(\frac{v_{0}}{v_{1}}\right)^{h}.\]

Indeed, if this condition is met, we certainly have
\[\alpha'>\text{max. of }\left|\frac{\psi}{\zeta}\right|.\]

We will assume
\[\lambda<\lambda_{0},\]
where \(\lambda_{0}\) is a constant, and put
\[\frac{\alpha'\varepsilon''}{\varepsilon'}=\frac{A}{B}\left(\frac{v_{0}}{v_{1}}\right)^{h_{0}},\]
where \(h_{0}\) is the value of \(h\) corresponding to \(\lambda_{0}\), so that
\[\lambda_{0}=h_{0}(h_{0}-1).\]

\NFolio{PO98}{195}Then the condition imposed on \(\frac{\alpha'\varepsilon''}{\varepsilon'}\) will be met, \emph{and this quantity is now independent of \(\lambda\).}

We can then satisfy equation (8 \emph{bis}) provided that
\[\lambda'(\alpha+\alpha'\varepsilon'')<1.\]

Suppose, then, that we have all three conditions
\[\lambda<\lambda_{0},\quad \lambda(\alpha+\alpha'\varepsilon'')<1,\quad \lambda=\lambda',\]
and let \(u'\) be the solution of equation (8 \emph{bis}); since we assume \(\lambda=\lambda'\), we have
\[Du'=\lambda\eta_{0}u'+\varphi+\mu\psi,\]
and the value of \(\mu\) will not be infinite.

We also have
\[Dv^{h}=\lambda\eta_{0}v^{h}+\psi.\]

So if we put
\[u=u'-\mu v^{h},\]
we get
\[\EqKey{en-eq-790-9}Du=\lambda\eta_{0}u+\varphi.\tag{9}\]

Moreover, \(u\) does not become infinite at the point \(K\); on the contrary, it vanishes there, since \(u'\) and \(v^{h}\) (the exponent \(h\) being negative) both vanish there.

So we can solve equation \Go{en-eq-790-9}{(9)} provided that \(\left|\frac{\varphi}{\zeta}\right|\) is bounded.

It is true that we have made a very special assumption about the function \(\eta\), taking it to be \(\eta_{0}\); let us therefore write down the more general equation
\[\EqKey{en-eq-793-10}Du=\eta u+\varphi.\tag{10}\]
I say that we can integrate it as well.

Indeed, let us put
\[\eta=\lambda\eta_{0}+\eta',\]
giving \(\lambda\) a value small enough that
\[\lambda<\lambda_{0},\quad \lambda(\alpha+\alpha'\varepsilon'')<1\]
\NFolio{PO98}{196}and that, consequently, we can integrate equation \Go{en-eq-790-9}{(9)}. Let us consider the equation
\[\EqKey{en-eq-794-11}Du=(\lambda\eta_{0}+\mu\eta')u+\varphi.\tag{11}\]

We can treat this equation as equation \Go{en-eq-743-6}{(6)} of the preceding section, with equation \Go{en-eq-790-9}{(9)} itself taking the place of equation \Go{en-eq-742-5}{(5)} of that section.

Moreover, the ratio \(\frac{\eta'}{\lambda\eta_{0}}\) is bounded.

We see, then, by the argument of the preceding section, that we can integrate \Go{en-eq-794-11}{(11)} provided that \(\mu\) is small enough; and then, by repeating the argument applied to equation \Go{en-eq-790-9}{(9)} at the end of that section, we see that we can still integrate \Go{en-eq-794-11}{(11)} whatever value we give to \(\mu\), and in particular for \(\mu=1\).

So we can integrate equation \Go{en-eq-793-10}{(10)}.

Once the theorem has been established for the case of just one vertex of the third kind, M. Picard's method would make it easy to generalize it to any number of such vertices.

But I prefer to go straight to the result; I will take a path much like the one that served me in the special case I treated first, and that I could take again if I were not afraid of repeating myself too much.

I will assume there are two vertices of the third kind, \(K\) and \(K_{1}\).

The function \(\eta\) will be positive everywhere; it will become infinite only at vertices of the second and third kinds. At vertices of the second kind it will be infinite to order \(2-\frac{2}{n}\); at \(K\) it will be infinite to the order of
\[\frac{1}{MK^{2}\log^{2}MK},\]
and, moreover, it can be expanded in powers of \(MK\) and \(\left|\frac{1}{\log MK}\right|\), and likewise at \(K_{1}\).

The function \(\zeta\) will be positive everywhere, and the ratio
\[\frac{\zeta|\log MK\log MK_{1}|}{\eta}\]
\NFolio{PO98}{197}will be bounded, so that at the point \(K\), for example, \(\zeta\) will be of order
\[\frac{1}{MK^{2}\log^{3}MK}.\]

We could then see, as above, that we can find a constant \(b'\) such that
\[\begin{aligned}&\int\zeta_{1}d\omega_{1}|G(M,K;M_{1},P_{1})|<b'\left|\frac{\log MP_{1}}{\log MK}\right|,\\&\int\zeta_{1}d\omega_{1}|G(M,K_{1};M_{1},P_{1})|<b'\left|\frac{\log MP_{1}}{\log MK_{1}}\right|.\end{aligned}\]

Next let \(\varphi\) be a function satisfying the conditions
\[\EqKey{en-eq-805-12}\int\zeta\varphi d\omega=0;\quad \int\varphi_{1}\zeta_{1}G(K_{1},K;M_{1},P_{1})d\omega_{1}=0\quad |\varphi|<\gamma,\tag{12}\]
and let
\[u=\int\varphi_{1}\zeta_{1}G(M,K;M_{1},P_{1})d\omega_{1}.\]

Because of relations \Go{en-eq-805-12}{(12)}, we also have
\[\begin{aligned}u&=\int\varphi_{1}\zeta_{1}G(M,K_{1};M_{1},P_{1})d\omega_{1}\\&=\int\varphi_{1}\zeta_{1}G(M,K;M_{1},P_{2})d\omega_{1}=\int\varphi_{1}\zeta_{1}G(M,K_{1};M_{1},P_{2})d\omega_{1},\end{aligned}\]
where \(P_{2}\) is another arbitrary point on the Klein surface. We can therefore find a constant \(b'\) such that all the following inequalities hold:
\[\begin{aligned}&|u|<b'\gamma\left|\frac{\log MP_{1}}{\log MK}\right|;\quad |u|<b'\gamma\left|\frac{\log MP_{1}}{\log MK_{1}}\right|;\\&|u|<b'\gamma\left|\frac{\log MP_{2}}{\log MK}\right|;\quad |u|<b'\gamma\left|\frac{\log MP_{2}}{\log MK_{1}}\right|.\end{aligned}\]

In other words, \(u\) is finite even near \(P_{1}\) and \(P_{2}\), and is very small near \(K\) and \(K_{1}\), of orders \(\frac{1}{|\log MK|}\) and \(\frac{1}{|\log MK_{1}|}\), respectively.

\NFolio{PO98}{198}So by choosing the constant \(b''\) suitably we have
\[|u|<\frac{b''\gamma}{|\log MK\cdot \log MK_{1}|}.\]
Put
\[\eta u=\zeta\varphi';\]
let \(\gamma'\) be the maximum of \(|\varphi'|\) and \(\frac{\alpha}{b''}\) that of \(\frac{\eta}{\zeta|\log MK\log MK_{1}|}\). We then have
\[\gamma'<\alpha\gamma,\tag{13}\]
an inequality analogous to \Go{en-eq-742-5}{(5)}.

With that in place, let us consider the equation
\[\EqKey{en-eq-809-14}Du=\lambda\eta u+\varphi+\mu\psi+\mu'\psi',\tag{14}\]
where \(\varphi\), \(\psi\), and \(\psi'\) are given functions, and \(\mu\) and \(\mu'\) are undetermined constants.

Can we integrate it in such a way that \(u\) is always finite?

We will assume:

1° That the ratios \(\frac{\varphi}{\zeta}\), \(\frac{\psi}{\zeta}\), and \(\frac{\psi'}{\zeta}\) are bounded;

2° That the integrals
\[\int\psi'd\omega,\quad \int\psi_{1}G(K,K_{1},M_{1},P_{1})d\omega_{1}\]
are nonzero;

\emph{For brevity, I will write \(g\) in place of} \(G(K,\penalty300 K_{1},\penalty300 M_{1},\penalty300 P_{1})\);

3° That
\[\int\psi d\omega=\int\varphi d\omega=0.\]

We will assume that \(u\), \(\mu\), and \(\mu'\) are expanded in powers of \(\lambda\):
\[u=u_{0}+\lambda u_{1}+\ldots,\quad \mu=\mu_{0}+\lambda\mu_{1}+\ldots,\quad \mu'=\mu_{0}'+\lambda\mu_{1}'+\ldots..\]

\NFolio{PO98}{199}We get the sequence of equations
\[\begin{gathered}\mu_{0}'=0,\quad \int\varphi_{1}gd\omega_{1}+\mu_{0}\int\psi_{1}gd\omega_{1}=0,\\ \varphi+\mu_{0}\psi=\zeta\varphi_{0},\quad Du_{0}=\zeta\varphi_{0},\\ \int\eta u_{0}d\omega+\mu_{1}'\int\psi'd\omega=0,\quad \eta u_{0}+\mu_{1}'\psi'=\varphi',\\ \int\varphi_{1}'gd\omega_{1}+\mu_{1}\int\psi_{1}gd\omega_{1}=0,\\ \eta u_{0}+\mu_{1}\psi+\mu_{1}'\psi'=\zeta\varphi_{0}',\quad Du_{1}=\zeta\varphi_{0}',\\ \int\eta u_{1}d\omega+\mu_{2}'\int\psi'd\omega=0,\quad \eta u_{1}+\mu_{2}'\psi'=\varphi'',\\ \int\varphi_{1}''gd\omega_{1}+\mu_{2}\int\psi_{1}gd\omega_{1}=0,\\ \eta u_{1}+\mu_{2}\psi+\mu_{2}'\psi'=\zeta\varphi_{0}'',\quad Du_{2}=\zeta\varphi_{0}''.\\ \hdotsfor{1}\end{gathered}.\]

Of course, \(\psi_{1}\), \(\varphi_{1}'\), \(\varphi_{1}''\), \(\ldots\) denote the values the functions \(\psi\), \(\varphi'\), \(\varphi''\), \(\ldots\) take when the point \(M\) reaches \(M_{1}\).

We see that \(\varphi_{0}\), \(\varphi_{0}'\), \(\varphi_{0}''\), \(\ldots\) have nothing to do with \(\varphi_{1}\), \(\varphi_{1}'\), \(\varphi_{1}''\), \(\ldots\) or with \(\varphi\), \(\varphi'\), \(\varphi''\), \(\ldots\)

Let \(\gamma_{0}\), \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\) be the maxima of \(\varphi_{0}\), \(\varphi_{0}'\), \(\varphi_{0}''\), \(\ldots\)

I first have
\[|u_{0}|<\frac{b''\gamma_{0}}{|\log MK\cdot \log MK_{1}|},\]
from which I conclude that I can find a constant \(c\) such that
\[\left|\int\eta u_{0}d\omega\right|<c\gamma_{0};\]
and since \(\int\psi'd\omega\) is a nonzero constant, I can find a constant \(c'\) such that
\[|\mu_{1}'|<c'\gamma_{0}.\]

If, then, \(\beta\) and \(\beta'\) are the maxima of
\[\frac{\eta b''}{\zeta|\log MK\log MK_{1}|}\text{ and }\left|\frac{\psi'}{\zeta}\right|,\]
\NFolio{PO98}{200}we have
\[\left|\frac{\varphi'}{\zeta}\right|<(\beta+c'\beta')\gamma_{0}.\]
Now the integral \(h=\int\zeta_{1}|g|d\omega_{1}\) is a finite constant, and the integral \(h'=\left|\int\psi_{1}gd\omega_{1}\right|\) is a nonzero constant. So we have
\[\left|\int\varphi_{1}'gd\omega_{1}\right|<(\beta+c'\beta')h\gamma_{0}\]
and
\[|\mu_{1}|<(\beta+c'\beta')\frac{h}{h'}\gamma_{0}.\]
Now
\[\varphi_{0}'=\frac{\eta u_{0}}{\zeta}+\mu_{1}\frac{\psi}{\zeta}+\mu_{1}'\frac{\psi'}{\zeta}.\]

If \(\beta''\) is the maximum of \(\left|\frac{\psi}{\zeta}\right|\), we get
\[|\varphi_{0}'|<\left[\beta+(\beta+c'\beta')\frac{h\beta''}{h'}+c'\beta'\right]\gamma_{0},\]
or, putting
\[\begin{gathered}\alpha=(\beta+c'\beta')\left(1+\frac{h\beta''}{h'}\right),\\ \gamma_{1}<\alpha\gamma_{0},\end{gathered}\]
we would similarly find
\[\gamma_{2}<\alpha\gamma_{1},\]
or, more generally,
\[\gamma_{k}<\alpha\gamma_{k-1}.\]
We see that the series
\[\sum\lambda^{k}\gamma_{k}\]
converges for
\[\lambda\alpha<1,\]
and since
\[|u_{k}|<\frac{b''\gamma_{k}}{|\log MK\cdot \log MK_{1}|},\]
so does the series
\[\sum\lambda^{k}u_{k}.\]

\NFolio{PO98}{201}Now draw two small closed curves, one around \(K\) and one around \(K_{1}\). Let \(v\) be a function defined as follows.

I denote by \(A\) and \(A_{1}\) the values of \(Z\) corresponding to the two points \(K\) and \(K_{1}\).

Inside the small curve surrounding \(K\), we have
\[v=\log\left|\frac{1}{Z-A}\right|.\]

Inside the second small curve, \(v\) is zero everywhere.

Outside both curves, \(v\) can neither vanish nor become infinite. Finally, \(v\) is finite everywhere except at the point \(K\), along with its derivatives of the first three orders.

We then put
\[C\lambda=h(h-1),\]
where \(C\) is the value that \(\eta|Z-A|^{2}\log^{2}|Z-A|\) takes at the point \(K\), and \(h\) is the negative root of this quadratic equation; let
\[Dv^{h}=\lambda\eta v^{h}+\theta.\]
I say that the function \(\frac{\theta}{\zeta}\) is bounded.

Indeed, it is only at the point \(K\) that the ratio \(\frac{\theta}{\zeta}\) could become infinite.

Now near the point \(K\), the function \(\eta\), by hypothesis, can be expanded in increasing integer powers (positive or negative) of
\[(Z-A),\quad (Z_{0}-A_{0})\text{ and }\frac{1}{\log\left|\frac{1}{Z-A}\right|};\]
the same is true of
\[v^{h}\log^{-h}\left|\frac{1}{Z-A}\right|,\quad Dv^{h}\log^{-h}\left|\frac{1}{Z-A}\right|\]
and consequently of
\[\theta\log^{-h}\left|\frac{1}{Z-A}\right|.\]
In the expansion of \(\theta\), the terms of the \NFolio{PO98}{202}highest order, that is, those of order
\[|Z-A|^{-2}\log^{-2+h}\left|\frac{1}{Z-A}\right|,\]
cancel each other out, and the terms of the next lower order, that is, those of order
\[|Z-A|^{-2}\log^{-3+h}\left|\frac{1}{Z-A}\right|,\]
will be very small compared with \(\zeta\) (since \(h\) is negative); so \(\frac{\theta}{\zeta}\) remains finite.

\Right{C. Q. F. D.}
Now let \(v'\) be a function constructed like \(v\), but with the point \(K_{1}\) playing the role of \(K\) and vice versa; that is, inside the first small curve we have
\[v'=0,\]
and inside the second
\[v'=\log\frac{1}{|Z-A_{1}|}.\]

Let \(C'\) be the quantity that plays the same role for \(K_{1}\) as \(C\) does for \(K\); finally, let \(h'\) be the negative root of the equation
\[C'\lambda=h'(h'-1),\]
and put
\[Dv'^{h'}=\lambda\eta v'^{h'}+\theta'.\]
We see once again that \(\frac{\theta'}{\zeta}\) is bounded.

Now let \(\psi\) and \(\psi'\) be two linear combinations of \(\theta\) and \(\theta'\):
\[\begin{aligned}\psi&=a\theta+c\theta',\\ \psi'&=b\theta+d\theta'.\end{aligned}\]
I say that we can choose the constant coefficients \(a\), \(b\), \(c\), \(d\) in such a way that
\[\int\psi d\omega=0,\quad \int\psi'd\omega\gtrless 0,\quad \int\psi_{1}gd\omega_{1}\gtrless 0.\]
\NFolio{PO98}{203}Indeed, for this to be impossible, we would have to have either
\[\int\theta d\omega=\int\theta'd\omega=0\]
or
\[\int\theta d\omega\int\theta_{1}'gd\omega_{1}-\int\theta'd\omega\int\theta_{1}gd\omega_{1}=0.\]
Since \(v\) and \(v'\) are arbitrary on part of the Klein surface, we can always arrange for this not to happen.

But it is important to notice that \(\psi\) and \(\psi'\) depend on \(\lambda\); the ratio of the maximum of \(\left|\frac{\psi}{\zeta}\right|\) to \(\left|\int\psi_{1}gd\omega_{1}\right|\), and the ratio of the maximum of \(\left|\frac{\psi'}{\zeta}\right|\) to \(\left|\int\psi'd\omega\right|\), also depend on \(\lambda\).

We need to see whether these ratios become infinite when \(\lambda\) goes to zero.

Let us then find the limits of \(\frac{\theta}{\lambda}\) and \(\frac{\theta'}{\lambda}\) at \(\lambda=0\).

For this we will use the formula
\[Dv^{h}=hv^{h-1}Dv+h(h-1)v^{h-2}E(v,v).\]

If we now take into account that
\[Dv^{h}=\lambda\eta v^{h}+\theta;\quad C\lambda=h(h-1),\]
then on dividing by \(\lambda\) and letting \(\lambda\) tend to \(0\) we get
\[-C\frac{Dv}{v}+C\frac{E(v,v)}{v^{2}}=\eta+\lim\frac{\theta}{\lambda}.\]

If we call \(\theta_{0}\) and \(\theta_{0}'\) the limits of \(\frac{\theta}{\lambda}\) and \(\frac{\theta'}{\lambda}\), we see that the functions \(\frac{\theta_{0}}{\zeta}\) and \(\frac{\theta_{0}'}{\zeta}\) are bounded; indeed, near the points \(K\) and \(K_{1}\), \(Dv\) vanishes, and the difference
\[C\frac{E(v,v)}{v^{2}}-\eta\]
\NFolio{PO98}{204}is at most of order
\[\frac{1}{|Z-A|^{2}\log^{3}\left|\frac{1}{Z-A}\right|},\]
that is, of the order of \(\zeta\).

On the other hand, since \(v\) and \(v'\) are arbitrary on part of the Klein surface, we can arrange that we do not have
\[\begin{gathered}\int\theta_{0}d\omega=\int\theta_{0}'d\omega=0,\\ \int\theta_{0}d\omega\int\theta_{0,1}'gd\omega_{1}-\int\theta_{0}'d\omega\int\theta_{0,1}gd\omega_{1}=0;\end{gathered}\]
that is, we can arrange that the ratios mentioned above do not become infinite when \(\lambda\) goes to zero.

Let us then form the equation
\[\EqKey{en-eq-843-15}Du=\lambda'\eta u+\varphi+\mu\psi+\mu'\psi'.\tag{15}\]

This is equation \Go{en-eq-809-14}{(14)}, except that we have changed \(\lambda\) to \(\lambda'\); it is therefore integrable provided that
\[\lambda'\alpha<1.\]

The quantity \(\alpha\) was defined above; it is subject only to a lower bound. But this lower bound depends on \(\lambda\), since \(\psi\) and \(\psi'\) depend on \(\lambda\).

It will not, however, become infinite at \(\lambda=0\), since neither of the two ratios mentioned above does.

So if we let \(\lambda\) vary from \(0\) to \(\lambda_{0}\), this lower bound will remain below some quantity \(\beta\), and we need only take \(\alpha\) independent of \(\lambda\) and greater than \(\beta\) to be able to say that our equation \Go{en-eq-843-15}{(15)} is integrable whenever
\[\alpha\lambda'<1.\]

Let \(u_{0}\) be the solution of this equation \Go{en-eq-843-15}{(15)}, and now consider the equation
\[\EqKey{en-eq-848-16}Du=\lambda\eta u+\varphi,\quad \int\varphi d\omega=0.\tag{16}\]

\NFolio{PO98}{205}We solve this equation by putting
\[u=u_{0}-\mu(av^{h}+cv'^{h'})-\mu'(bv^{h}+dv'^{h'}),\]
taking care to make
\[\lambda'=\lambda,\]
which we can do provided that
\[\lambda'=\lambda<\lambda_{0},\quad \lambda'=\lambda<\frac{1}{\alpha}.\]

We will notice some differences between the proof I gave for one vertex of the third kind and the one I gave for two vertices.

In the first, I took a detour by using the auxiliary function \(\eta_{0}\); in the second, I avoided this detour, but I had to assume that \(\eta\) had a special form, that is, that it could be expanded in increasing powers of \(Z-A\), \(Z_{0}-A_{0}\), \(\frac{1}{\log|Z-A|}\). In fact this condition is met in the applications to come.

I could just as well have done the opposite, but I wanted to give an example of two different methods of proof.

If equation \Go{en-eq-848-16}{(16)} is integrable for \(\int\varphi d\omega=0\), it will also be integrable when this condition is not met, for we can find a function \(v\) such that
\[\int\eta vd\omega\gtrless 0.\]

We can then choose the constant \(\mu\) in such a way that
\[\mu\int(Dv-\lambda\eta v)d\omega=-\lambda\mu\int\eta vd\omega=\int\varphi d\omega.\]

Then we can integrate the equation
\[\EqKey{en-eq-855-17}Du=\lambda\eta u+[\varphi-\mu(Dv-\lambda\eta v)],\tag{17}\]
\NFolio{PO98}{206}which satisfies the condition
\[\int[\varphi-\mu(Dv-\lambda\eta v)]d\omega=0.\]

The integral of \Go{en-eq-848-16}{(16)} is then the integral of \Go{en-eq-855-17}{(17)} plus \(\mu v\).

To sum up, what we said in the preceding section about equation \Go{en-eq-705-1}{(1)} still holds when there are vertices of the third kind; what we said in that same section about equations \Go{en-eq-742-5}{(5)}, \Go{en-eq-743-6}{(6)}, and \Go{en-eq-790-9}{(9)} therefore still holds as well.

We can sum up by saying that the equation
\[\EqKey{en-eq-858-17}Du=\eta u-\varphi\tag{17}\]
can be integrated. So far this result has been established only on the assumption that the ratio \(\frac{\varphi}{\zeta}\) is bounded.

I say now that it will still hold provided that the ratio \(\frac{\varphi}{\eta}\) is bounded and well defined everywhere.

Indeed, we have
\[\frac{\varphi}{\zeta}=\frac{\varphi}{\eta}\frac{\eta}{\zeta}.\]

The ratio \(\frac{\eta}{\zeta}\) is finite except at vertices of the third kind; so we need only examine what happens near one of these vertices.

We assumed above that, in this neighborhood, \(\eta\) can be expanded in increasing powers of
\[Z-A,\quad Z_{0}-A_{0},\quad \frac{1}{\log|Z-A|}.\]

We will assume that the same is true of \(\varphi\).

If, then, we call \(a\) the value of the ratio \(\frac{\varphi}{\eta}\) at the vertex \(K\) of the third kind and put
\[\varphi=a\eta+\varphi_{1},\]
the ratio \(\frac{\varphi_{1}}{\zeta}\) will remain finite at the point \(K\).

\NFolio{PO98}{207}To fix ideas, let us suppose there are two vertices of the third kind, \(K\) and \(K_{1}\); let \(a\) and \(a_{1}\) be the values of \(\frac{\varphi}{\eta}\) at the points \(K\) and \(K_{1}\).

Let \(v\) be any function that is finite and continuous, as are its derivatives of the first three orders, and takes the values \(a\) and \(a_{1}\) at the points \(K\) and \(K_{1}\); we have
\[\EqKey{en-eq-866-18}D(u-v)=\eta(u-v)-(\varphi-\eta v+Dv).\tag{18}\]

Since the ratio
\[\frac{\varphi-\eta v+Dv}{\zeta}\]
remains finite at the points \(K\) and \(K_{1}\), we can integrate equation \Go{en-eq-866-18}{(18)} and consequently equation \Go{en-eq-858-17}{(17)}.

\Head{\HeadMark{2-h868}{IX. — Application of the Calculus of Variations}IX. --- Application of the Calculus of Variations.}
I come now to the study of the equation
\[\EqKey{en-eq-869-1}DU=\theta e^{U}-\Phi,\tag{1}\]
on which, as we have seen, the problem of constructing Fuchsian functions depends.

But before I prove by rigorous methods that this equation is integrable, I first want to give a hint of why it should be, by one of those arguments based on the calculus of variations that are sometimes used in mathematical physics.

For this I first suppose that \(\Phi\) is always positive, and I give the function \(U\) an infinitesimal increment \(\delta U\).

I consider the integral
\[\EqKey{en-eq-872-2}\int\delta Ud\omega(\theta e^{U}-\Phi-DU),\tag{2}\]
taken over the entire Klein surface.

Integration by parts gives
\[\int\delta U DU d\omega=-\int E(U,\delta U)d\omega,\]
\NFolio{PO98}{208}so that integral \Go{en-eq-872-2}{(2)} becomes
\[\int d\omega[(\theta e^{U}-\Phi)\delta U+E(U,\delta U)].\]

Now
\[(\theta e^{U}-\Phi)\delta U=\delta(\theta e^{U}-\Phi U);\quad E(U,\delta U)=\frac{1}{2}\delta E(U,U).\]

Our integral \Go{en-eq-872-2}{(2)} is therefore nothing other than the variation \(\delta J\), if we put
\[J=\int d\omega\left[\frac{1}{2}E(U,U)+\theta e^{U}-\Phi U\right].\]

So the variation \(\delta J\) cannot vanish unless equation \Go{en-eq-869-1}{(1)} is satisfied.

Does the integral \(J\) have a minimum? \(E(U,U)\) is positive by its very nature; as for the expression
\[\theta e^{U}-\Phi U,\]
it reaches its minimum when
\[\theta e^{U}=\Phi,\]
an equation we can satisfy, since \(\Phi\) and \(\theta\) are always positive.

The minimum it reaches is
\[\Phi\left(1-\log\frac{\Phi}{\theta}\right).\]

So we always have
\[J>\int d\omega\Phi\left(1-\log\frac{\Phi}{\theta}\right).\]

So \(J\) has a minimum.

So we can satisfy equation \Go{en-eq-869-1}{(1)}.

Now suppose \(\Phi\) is no longer always positive, and let \(\Phi_{0}\) be the mean value of \(\Phi\), so that
\[\Phi_{0}\int d\omega=\int\Phi d\omega.\]

\NFolio{PO98}{209}We can then put
\[\Phi=\Phi_{0}+\Phi_{1},\]
and we have
\[\int\Phi_{1}d\omega=0.\]

I say that we can satisfy equation \Go{en-eq-869-1}{(1)} provided that \(\Phi_{0}\) is positive.

Indeed, since
\[\int\Phi_{1}d\omega=0,\]
we can find a function \(v\) such that
\[Dv=-\Phi_{1}.\]

Now put
\[U=V+v;\]
equation \Go{en-eq-869-1}{(1)} becomes
\[DV=\theta e^{v}e^{V}-\Phi_{0}.\tag{1 \emph{bis}}\]

We can solve equation (1 \emph{bis}), which has the same form as \Go{en-eq-869-1}{(1)}, since \(\theta e^{v}\) is always positive and \(\Phi_{0}\) is a positive constant.

Can we now solve equation \Go{en-eq-869-1}{(1)} when
\[\int\Phi d\omega<0?\]
?

No; indeed, we have
\[\int DU d\omega=0\]
and consequently
\[\int\Phi d\omega=\int\theta e^{U}d\omega>0.\]

So the necessary and sufficient condition for us to be able to solve equation \Go{en-eq-869-1}{(1)} is that
\[\int\Phi d\omega>0.\]

\NFolio{PO98}{210}\Head{\HeadMark{2-h891}{X. — The Equation DU=-}X. --- The Equation \(DU=\theta e^{U}-\Phi\).}
We will now give a rigorous proof of this result.

First consider the equation
\[Du=\theta e^{u}-\varphi;\tag{1}\]
suppose we know how to integrate it and that it has the integral
\[u=u_{0}.\]

Next consider the equation
\[\EqKey{en-eq-894-2}Du=\theta e^{u}-\varphi-\lambda\psi.\tag{2}\]

I propose to find the conditions under which this new equation is integrable.

For this I assume \(u\) is expanded in powers of \(\lambda\) and write
\[u=u_{0}+\lambda u_{1}+\lambda^{2}u_{2}+\ldots..\]

Then \(e^{u-u_{0}}\) can also be expanded in powers of \(\lambda\), and I can write
\[\begin{aligned}e^{u-u_{0}}=1+\lambda u_{1}&+\lambda^{2}u_{2}+\lambda^{3}u_{3}+\ldots.\\&+\lambda^{2}w_{2}+\lambda^{3}w_{3}+\ldots.\end{aligned}\]

I will obviously have
\[\begin{gathered}w_{2}=\frac{u_{1}^{2}}{2},\quad w_{3}=\frac{u_{1}^{3}}{6}+u_{1}u_{2},\\ w_{4}=\frac{u_{1}^{4}}{24}+u_{1}u_{3}+\frac{u_{2}^{2}}{2}+\frac{u_{1}^{2}u_{2}}{2},\quad \ldots.\end{gathered}\]

In general, \emph{the \(w\) will be polynomials in the \(u_{k}\), and all the coefficients of these polynomials will be positive.}

Then \(u_{0}\), \(u_{1}\), \(\ldots\) will be given in succession by the equations \NFolio{PO98}{211}\[\EqKey{en-eq-900-1}Du_{0}=\theta e^{u_{0}}-\varphi\tag{1}\]
\[\EqKey{en-eq-900-3}\left\{\begin{aligned}Du_{1}&=\theta e^{u_{0}}u_{1}-\psi,\\ Du_{2}&=\theta e^{u_{0}}(u_{2}+w_{2}),\\ Du_{3}&=\theta e^{u_{0}}(u_{3}+w_{3}),\\ \hdotsfor{2}\end{aligned}\right..\tag{3}\]

We have assumed that we know how to integrate equation \Go{en-eq-900-1}{(1)}. On the other hand, by Sections VII and VIII, we know how to integrate equations \Go{en-eq-900-3}{(3)}.

In the first equation of \Go{en-eq-900-3}{(3)}, \(\theta\), \(u_{0}\), and \(\psi\) are known, and \(u_{1}\) is the unknown function; in the second, \(\theta\), \(u_{0}\), and \(w_{2}\) are known, and \(u_{2}\) is the unknown function, and so on.

Let us now see what inequalities the functions \(u_{k}\) constructed in this way satisfy.

When \(u_{2}\) reaches its maximum, \(Du_{2}\) must be negative; so
\[u_{2}<-w_{2}.\]

Conversely, when \(u_{2}\) reaches its minimum, we must have
\[u_{2}>-w_{2}.\]

So the maximum of \(u_{2}\) is less than that of \((-w_{2})\), and the minimum of \(u_{2}\) is greater than that of \((-w_{2})\).

So the maximum of \(|u_{2}|\) is less than that of \(|w_{2}|\).

We could see in the same way that the maximum of \(|u_{3}|\) is less than that of \(|w_{3}|\), and in general that the maximum of \(|u_{k}|\) is less than that of \(|w_{k}|\).

For the same reason, the maximum of \(|u_{1}|\) is less than that of
\[\frac{|\psi|}{\theta e^{u_{0}}}.\]
(Recall that \(\theta\) and \(e^{u_{0}}\) are necessarily positive.)

\NFolio{PO98}{212}So
\[\max\text{ of }|u_{1}|<\frac{\max\left|\frac{\psi}{\theta}\right|}{\min e^{u_{0}}}.\]

But \(u_{0}\) satisfies the equation
\[Du_{0}=\theta e^{u_{0}}-\varphi.\]

When \(u_{0}\) reaches its minimum, we must therefore have
\[\theta e^{u_{0}}-\varphi>0,\]
and consequently, if \(\varphi\) is always positive,
\[\min\text{ of }e^{u_{0}}>\min\left|\frac{\varphi}{\theta}\right|;\]
whence, finally,
\[\max|u_{1}|<\frac{\max\left|\frac{\psi}{\theta}\right|}{\min\left|\frac{\varphi}{\theta}\right|}.\]

Let \(u_{1}'\), \(u_{2}'\), \(\ldots\), \(u_{k}'\), \(\ldots\) be a sequence of positive constants, and let \(w_{k}'\) be a polynomial formed from the \(u_{j}'\) as \(w_{k}\) is from the \(u_{j}\).

Since the polynomials \(w_{k}\) all have positive coefficients, if we assume
\[u_{1}'>\max|u_{1}|,\quad u_{2}'>\max|u_{2}|,\quad \ldots,\quad u_{k-1}'>\max|u_{k-1}|,\]
we have
\[w_{k}'>\max|w_{k}|,\]
and if we assume
\[u_{k}'=w_{k}',\]
we have
\[u_{k}'>\max|w_{k}|>\max|u_{k}|,\]
so that, step by step, we get
\[\EqKey{en-eq-914-4}u_{k}'=w_{k}',\quad w_{k}'>\max|w_{k}|,\quad u_{k}'>\max|u_{k}|.\tag{4}\]

\NFolio{PO98}{213}Now put
\[\EqKey{en-eq-915-5}v=\lambda u_{1}'+\lambda^{2}u_{2}'+\ldots;\tag{5}\]
by the definition of the polynomials \(w\) and \(w'\), we get
\[\begin{aligned}e^{v}=1+\lambda u_{1}'&+\lambda^{2}u_{2}'+\lambda^{3}u_{3}'+\ldots\\&+\lambda^{2}w_{2}'+\lambda^{3}w_{3}'+\ldots\end{aligned},\]
or, by the equality \(u_{k}'=w_{k}'\),
\[\EqKey{en-eq-915-6}e^{v}=2v+1-\lambda u_{1}'.\tag{6}\]

Since \(u_{1}'\) need only be greater than the maximum of \(u_{1}\), I will take
\[u_{1}'=\frac{\max\left|\frac{\psi}{\theta}\right|}{\min\left|\frac{\varphi}{\theta}\right|}.\]

From equation \Go{en-eq-915-6}{(6)} I will find \(v\) as a series in powers of \(\lambda\), and the limit of convergence of this series will correspond to the value of \(\lambda\) for which equation \Go{en-eq-915-6}{(6)} has a double root.

Now, differentiating equation \Go{en-eq-915-6}{(6)}, I find
\[\begin{gathered}e^{v}=2,\quad v=\log 2.\\ \lambda u_{1}'=\log 4-1.\end{gathered}\]

So \emph{series} \Go{en-eq-915-5}{(5)} \emph{converges provided that}
\[|\lambda u_{1}'|<\log 4-1.\]

So by inequalities \Go{en-eq-914-4}{(4)},
\[u=u_{0}+\lambda u_{1}+\lambda^{2}u_{2}+\ldots\]
converges absolutely and uniformly.

The same is true of the series
\[e^{u}=e^{u_{0}}(1+\lambda u_{1}+\lambda^{2}u_{2}+\ldots+\lambda^{2}w_{2}+\ldots).\]

\NFolio{PO98}{214}Indeed, the terms of this series are smaller, term by term, than those of the convergent series (whose terms are positive and constant)
\[e^{v+u_{0}}=e^{u_{0}}(1+\lambda u_{1}'+\lambda^{2}u_{2}'+\ldots+\lambda^{2}w_{2}'+\ldots).\]

Let us therefore form the two series
\[\theta e^{u}-\varphi-\lambda\psi=V_{0}+\lambda V_{1}+\lambda^{2}V_{2}+\ldots\]
and
\[\int V_{0}^{1}Gd\omega_{1}+\lambda\int V_{1}^{1}Gd\omega_{1}+\lambda^{2}\int V_{2}^{1}Gd\omega_{1}+\ldots,\]
where, for brevity, I have written \(G\) in place of
\[G(M,P;M_{1},P_{1}),\]
and where \(V_{k}^{1}\) is the value of the function \(V_{k}\) at the point \(M_{1}\).

The first of these series will converge uniformly, so the second will represent the integral
\[J=\int(\theta e^{u}-\varphi-\lambda\psi)_{1}Gd\omega_{1},\]
where
\[(\theta e^{u}-\varphi-\lambda\psi)_{1}\]
represents the value at the point \(M_{1}\) of the function
\[\theta e^{u}-\varphi-\lambda\psi.\]

So we have
\[DJ=\theta e^{u}-\varphi-\lambda\psi.\]

On the other hand, we have
\[\begin{aligned}&D\int V_{0}^{1}Gd\omega_{1}=V_{0}=\theta e^{u_{0}}-\varphi,\\&D\int V_{1}^{1}Gd\omega_{1}=V_{1}=\theta e^{u_{0}}u_{1}-\psi,\\&D\int V_{2}^{1}Gd\omega_{1}=V_{2}=\theta e^{u_{0}}(u_{2}+w_{2}).\end{aligned}\]

\NFolio{PO98}{215}To sum up, if for brevity we put
\[\int V_{k}^{1}Gd\omega_{1}=v_{k},\]
we get
\[Du_{k}=Dv_{k}\]
and consequently
\[u_{k}=v_{k}+C_{k},\]
where \(C_{k}\) is a constant. The two series
\[u=\sum\lambda^{k}u_{k}\text{ and }\sum\lambda^{k}v_{k}=J\]
converge, and the convergence is uniform provided that \(M\) stays outside a small curve surrounding the point \(P_{1}\).

Let \(u\), then, be the sum of the first series and \(J\) that of the second; let \(c\) be the sum of the series \(\sum\lambda^{k}C_{k}\). We have
\[u=J+c\]
and consequently
\[Du=DJ=\theta e^{u}-\varphi-\lambda\psi.\]

So our equation is satisfied.

This assumes that \(\varphi\) is always positive and that the ratios \(\frac{\varphi}{\theta}\) and \(\frac{\psi}{\theta}\) are bounded and well defined everywhere.

Does the equation
\[\EqKey{en-eq-931-7}Du=\theta e^{u}-\alpha\theta\tag{7}\]
have a solution for every positive constant \(\alpha\)?

Yes, for it has the integral
\[u=\log\alpha.\]

Now consider the equation
\[\EqKey{en-eq-933-8}Du=\theta e^{u}-\alpha\theta-\mu\psi,\tag{8}\]
where \(\psi\) is a function that is always positive and for which \(\frac{\psi}{\theta}\) is bounded.

\NFolio{PO98}{216}Is it always integrable, whatever the positive constants \(\alpha\) and \(\mu\) may be?

Let us change \(\mu\) to \(\mu+\lambda\); the equation becomes
\[Du=\theta e^{u}-\alpha\theta-\mu\psi-\lambda\psi,\tag{8 \emph{bis}}\]
which reduces to the form \Go{en-eq-894-2}{(2)} if we put
\[\varphi=\alpha\theta+\mu\psi.\]
Since \(\mu\psi\) is necessarily positive, we have
\[\min\text{ of }\left|\frac{\varphi}{\theta}\right|>\alpha.\]

So if equation \Go{en-eq-933-8}{(8)} is integrable, the same is true of (8 \emph{bis}) provided that
\[\left|\frac{\lambda}{\alpha}\max\left|\frac{\psi}{\theta}\right|\right|<\log 4-1.\]

Thus, if equation \Go{en-eq-933-8}{(8)} is integrable for
\[\mu=\mu_{0},\]
it is still integrable for
\[\mu_{0}<\mu<\mu_{0}+(\log 4-1)\frac{\alpha}{\max\left|\frac{\psi}{\theta}\right|},\]
and consequently for
\[\mu_{0}<\mu<\mu_{0}+\frac{n\alpha}{\max\left|\frac{\psi}{\theta}\right|}(\log 4-1);\]
and since the number \(n\) can be taken as large as we like, it is integrable for all values of \(\mu\) greater than \(\mu_{0}\).

Now equation \Go{en-eq-933-8}{(8)} is integrable for \(\mu=0\), since it then reduces to equation \Go{en-eq-931-7}{(7)}; so it is integrable for all positive values of \(\mu\).

\Right{C. Q. F. D.}
\NFolio{PO98}{217}We can conclude from this that the equation
\[\EqKey{en-eq-940-1}Du=\theta e^{u}-\varphi\tag{1}\]
is always integrable provided that:

1° The function \(\varphi\) is always positive and cannot vanish;

2° This function remains finite except at vertices of the second and third kinds, where \(\theta\) becomes infinite;

3° Finally, the ratio \(\frac{\varphi}{\theta}\) tends to a definite limit as we approach one of these vertices, and this limit is neither zero nor infinite.

Indeed, under these conditions the ratio \(\frac{\varphi}{\theta}\) always stays between two positive bounds, so that
\[\beta>\frac{\varphi}{\theta}>\alpha.\]
We can put
\[\varphi=\alpha\theta+\psi.\]
Then \(\psi\) will always be positive and the ratio \(\frac{\psi}{\theta}\) will be bounded.

The equation
\[Du=\theta e^{u}-\alpha\theta-\mu\psi\]
is therefore integrable for all positive values of \(\mu\), and in particular for the value \(1\).

\Right{C. Q. F. D.}
In the particular case of Fuchsian functions of the first kind, there are no vertices of the second or third kind, the function \(\theta\) is always finite, and equation \Go{en-eq-940-1}{(1)} is integrable if the function \(\varphi\) is always positive and always finite. In particular, it is integrable if \(\varphi\) is a positive constant.

Now suppose that \(\varphi\) is always finite but not always positive. Let \(\varphi_{0}\) be the mean value of \(\varphi\), so that
\[\varphi_{0}\int d\omega=\int\varphi d\omega.\]
\NFolio{PO98}{218}There will then be a function \(v\) that satisfies
\[Dv=\varphi_{0}-\varphi,\]
since \(\int(\varphi_{0}-\varphi)d\omega=0\). (See § VI.)

There will be a function \(w\) satisfying
\[Dw=\theta e^{v}e^{w}-\varphi_{0},\]
provided that the constant \(\varphi_{0}\) is positive.

The function
\[u=v+w\]
then satisfies
\[Du=\theta e^{u}-\varphi.\]

So \emph{in the case of Fuchsian functions of the first kind, that is, when \(\theta\) is always finite, if the function \(\varphi\) is also always finite, the necessary and sufficient condition for equation} \Go{en-eq-940-1}{(1)} \emph{to be integrable is that the mean value of \(\varphi\) be positive.}

We can generalize this result to the case where there are vertices of the second and third kinds.

Suppose, indeed, that the function \(\varphi\) is always finite except at vertices of the second and third kinds, where the ratio \(\frac{\varphi}{\theta}\) tends to a definite positive limit that is neither zero nor infinite.

Suppose further that
\[\int\varphi d\omega>0.\]
Clearly we can put
\[\varphi=\varphi_{1}+\varphi_{2}\]
in such a way that:

1° \(\varphi_{1}\) is always positive;

2° \(\varphi_{2}\) is always finite;

3°
\[\int\varphi_{2}d\omega=0.\]

\NFolio{PO98}{219}Then the ratio \(\frac{\varphi_{1}}{\theta}\) will tend to a finite limit different from \(0\) near the vertices, and we will have
\[\int\varphi_{1}d\omega>0.\]
So we can find functions \(v\) and \(w\) that satisfy
\[\begin{aligned}Dv&=-\varphi_{2},\\ Dw&=\theta e^{v}e^{w}-\varphi_{1}.\end{aligned}\]
The function
\[u=v+w\]
then satisfies equation \Go{en-eq-940-1}{(1)}.

\emph{So the equation is integrable under the following conditions:}

1° \emph{If the mean value of \(\varphi\) is positive;}

2° \emph{If the ratio \(\frac{\varphi}{\theta}\) tends to a finite positive limit different from \(0\) as we approach a vertex of the second or third kind.}

There is still one restriction I would like to get rid of.

The ratio \(\frac{\varphi}{\theta}\) must be finite at vertices of the second and third kinds, and, moreover, \emph{it must not vanish at these vertices}. This restriction is essential for vertices of the third kind, but it must be dropped for those of the second kind.

Indeed, let \(\psi\) be any function subject to the following conditions:

1° Its mean value will be zero; 2° it is finite everywhere except at vertices of the second kind; 3° at vertices of the second kind, the ratio \(\frac{\psi}{\theta}\) will be positive and nonzero; then, by the principles of § VI, we can integrate the equation
\[Dv=\psi.\]
We could not do so if we had assumed that the ratio \(\frac{\psi}{\theta}\) was \NFolio{PO98}{220}different from \(0\) at vertices of the third kind. The integral
\[\int\psi_{1}G(M,P;M_{1},P_{1})d\omega_{1}\]
would then not have remained finite when \(M\) reached one of these vertices.

On the other hand, consider the equation
\[\EqKey{en-eq-966-1}Du=\theta e^{u}-\varphi,\tag{1}\]
and suppose that \(\varphi\) satisfies the following conditions:

1° We have
\[\int\varphi d\omega>0;\]

2° The ratio \(\frac{\varphi}{\theta}\) has a finite and definite value everywhere;

3° At vertices of the second kind, this value can be positive, negative, or zero;

4° At vertices of the third kind, it will be positive and nonzero.

If we put
\[u-\lambda v=w,\]
we get
\[\EqKey{en-eq-971-9}Dw=\theta e^{\lambda v}e^{w}-\varphi-\lambda\psi.\tag{9}\]
We can take the positive constant \(\lambda\) large enough that at vertices of the second kind the ratios
\[\frac{\varphi+\lambda\psi}{\theta},\quad \frac{\varphi+\lambda\psi}{\theta e^{\lambda v}}\]
are positive; indeed, \(\frac{\psi}{\theta}\) is positive and \(\left|\frac{\varphi}{\theta}\right|\) is bounded.

At vertices of the third kind, these ratios are equal to
\[\frac{\varphi}{\theta},\quad \frac{\varphi}{\theta e^{\lambda v}}\]
and are therefore positive by hypothesis.

\NFolio{PO98}{221}So we can integrate equation \Go{en-eq-971-9}{(9)} and consequently equation \Go{en-eq-966-1}{(1)}.

To sum up, \emph{here are the conditions for equation} \Go{en-eq-966-1}{(1)} \emph{to be integrable:}

1° We must have
\[\int\varphi d\omega>0;\]

2° The ratio \(\frac{\varphi}{\theta}\) must have a finite and definite value everywhere;

3° This value, which can be arbitrary at vertices of the second kind, must be positive and nonzero at vertices of the third kind.

\Head{\HeadMark{2-h978}{XI. — Application to Fuchsian Functions}XI. --- Application to Fuchsian Functions.}
We have just seen under what conditions equation \Go{en-eq-979-1}{(1)} of the preceding section can be integrated. Now, at the beginning of this work, we showed that constructing Fuchsian functions depends on integrating an equation of the same form,
\[\EqKey{en-eq-979-1}DU=\theta e^{U}-\Phi.\tag{1}\]
Let us see whether it meets the stated conditions.

The function \(\Phi\) is finite except at vertices of the third kind, and at these vertices the value of the ratio \(\frac{\Phi}{\theta}\) is finite, definite, positive, and nonzero; this is what we showed at the end of § IV.

It remains, then, to check that
\[\int\Phi d\omega>0.\]
Let me recall that
\[-\Phi=D\log\frac{d\Omega}{d\omega}+Dh,\]
where \(h\) is a function that is finite everywhere except at vertices of the second and \NFolio{PO98}{222}third kinds, and such that the difference
\[\EqKey{en-eq-981-2}h-\left(2-\frac{2}{n}\right)\log|Z-A|\tag{2}\]
remains finite at vertices of the second kind and the difference
\[\EqKey{en-eq-981-3}h-2\log|Z-A|-2\log\log|Z-A|\tag{3}\]
remains finite at vertices of the third kind.

We will suppose that \(Z\) is linked to \(Z'\) by an algebraic relation
\[F(Z,Z')=0.\]
This relation represents an algebraic curve of order \(m\); without restricting generality, I may suppose that its \(m\) asymptotic directions are distinct and that it has no singularities other than ordinary double points.

I may also suppose that the vertices of the second or third kind correspond neither to a double point of the curve, nor to a point at infinity, nor to a point where the tangent is parallel to the \(Z'\)-axis [this is what allowed me just now to write \(Z-A\) rather than \(Z''-A''\) in formulas \Go{en-eq-981-2}{(2)} and \Go{en-eq-981-3}{(3)}].

With that understood, when does \(\log\frac{d\Omega}{d\omega}\) become infinite?

1° When \(\frac{d\Omega}{d\omega}\) becomes infinite, that is, when the point \(Z\), \(Z'\) recedes to infinity along one of the asymptotic branches of the curve;

2° At points where the tangent is parallel to the \(Z'\)-axis, we have
\[\frac{dZ}{dZ'}=0\]
and consequently
\[\frac{d\Omega}{d\Omega'}=0;\]
and since \(\frac{d\Omega'}{d\omega}\) is finite, \(\frac{d\Omega}{d\omega}\) is zero;

\NFolio{PO98}{223}3° At double points, we have both
\[\frac{dF}{dZ}=\frac{dF}{dZ'}=0;\]
but \(Z'\) is a holomorphic function of \(Z\), and \(\frac{d\Omega}{d\omega}\) remains finite.

So we have
\[\begin{aligned}\Phi&=D\psi,\\ \psi&=-\log\frac{d\Omega}{d\omega}-h\end{aligned},\]
and \(\psi\) becomes logarithmically infinite at a certain number of singular points that fall into four sorts:

\emph{First sort.} --- These are the \(m\) points at infinity of the curve \(F=0\).

\emph{Second sort.} --- These are the points where \(\frac{dF}{dZ'}=0\); their number is
\[m(m-1)-2d,\]
where \(d\) is the number of double points, or, equivalently,
\[2m+2p-2,\]
where \(p\) is the genus of the curve.

\emph{Third sort.} --- These are the vertices of the second kind.

\emph{Fourth sort.} --- These are the vertices of the third kind.

Let us surround each of these singular points with an infinitesimal curve. The Klein surface is now divided into two regions: the region inside these small curves, which is infinitesimal, and the region outside, which is finite.

The integral \(\int\Phi d\omega\) over the interior region is infinitesimal. The integral over the exterior region is
\[\int\Phi d\omega=\int D\psi d\omega=\int\frac{d\psi}{dn}d\sigma,\]
by equation (3 \emph{bis}) of § III; \(dn\) and \(d\sigma\) are defined as in § III, whether the Klein surface is isotropic or anisotropic.

\NFolio{PO98}{224}The integral in the third member is taken over the perimeters of all the small curves; but notice that positive \(dn\) must be taken toward the outside of the region over which we take the double integral, that is, toward the \emph{inside} of the small curve.

Let us first consider a small curve surrounding one of the \(m\) singular points of the first sort, the ones where \(Z\) becomes infinite.

We will take
\[Z''=\frac{1}{Z},\]
so that
\[\frac{d\Omega}{d\Omega''}=\left|\frac{dZ}{dZ''}\right|^{2}=\frac{1}{|Z''|^{4}}.\]
Inside our small curve we therefore have
\[\psi=4\log|Z''|-\log\frac{d\Omega''}{d\omega}-h.\]
Now \(\log\frac{d\Omega''}{d\omega}+h\) remains finite; so, neglecting infinitesimals, our integral is equal to
\[4\int\frac{d\log|Z''|}{dn}d\sigma,\]
or, still using the notation of § III, to
\[4\int\frac{d\log|Z''|}{dN''}dS'',\]
where \(dS''\) and \(dN''\) are the infinitesimal arcs in the \(Z''\)-plane corresponding to the arcs \(d\sigma\) and \(dn\) on the Klein surface.

If we put
\[Z''=\rho e^{i\omega}\]
and suppose that the small curve has equation \(\rho=\text{const.}\) and corresponds to a circle in the \(Z''\)-plane, we can write this integral as
\[-4\int\frac{d\log\rho}{d\rho}\rho d\omega=-4\int d\omega=-8\pi.\]
\NFolio{PO98}{225}I have put in the minus sign \(-\) because positive \(dN''\) must be taken toward the inside of the small circle \(\rho=\text{const.}\)

Now consider a small curve surrounding one of the
\[2m+2p-2\]
singular points of the second sort.

Let \(Z=A\), \(Z'=A'\) be this singular point. We will have
\[\psi=-\log\frac{d\Omega}{d\Omega'}-\log\frac{d\Omega'}{d\omega}-h.\]
On the other hand, we have
\[Z-A=(Z'-A')^{2}H,\]
where \(H\) is a series arranged in powers of \(Z'-A'\) that does not vanish at \(Z'=A'\).

From this we get
\[\frac{dZ}{dZ'}=(Z'-A')H',\]
where \(H'\) does not vanish at \(Z'=A'\).

This gives
\[\log\frac{d\Omega}{d\Omega'}=2\log\left|\frac{dZ}{dZ'}\right|=2\log|Z'-A'|+2\log H',\]
and hence
\[\psi=-2\log|Z'-A'|-2\log H'-\log\frac{d\Omega'}{d\omega}-h.\]
The expression
\[2\log H'+\log\frac{d\Omega'}{d\omega}+h\]
remains finite; so the integral reduces to
\[-2\int\frac{d\log|Z'-A'|}{dn}d\sigma.\]
The same calculation would show that this integral equals \(4\pi\).

Consider a curve surrounding a singular point of the third \NFolio{PO98}{226}sort; we get
\[h=\left(2-\frac{2}{n}\right)\log|Z-A|+h_{1},\]
where \(h_{1}\) is finite, and consequently
\[\psi=\left(\frac{2}{n}-2\right)\log|Z-A|-h_{1}-\log\frac{d\Omega}{d\omega},\]
where \(h_{1}+\log\frac{d\Omega}{d\omega}\) is finite.

Our integral is therefore equal to
\[\left(\frac{2}{n}-2\right)\int\frac{d\log|Z-A|}{dn}d\sigma\]
(in this formula, the letter \(n\) appears twice in two different senses; \(n\) is an integer and \(dn\) an infinitesimal length; but there is no danger of confusion), that is, by the same argument as before, to
\[4\pi\left(1-\frac{1}{n}\right).\]
Finally, let us turn to the vertices of the fourth sort; we have
\[h=2\log|Z-A|+2\log\log|Z-A|+h_{1},\]
where \(h_{1}\) remains finite; our integral therefore reduces to
\[-2\int\frac{d\log|Z-A|}{dn}d\sigma-2\int\frac{d\log\log|Z-A|}{dn}d\sigma.\]
The first integral reduces to \(4\pi\). As for the second, if we put
\[Z-A=\rho e^{i\omega}\]
and suppose that the small curve has equation \(\rho=\text{const.}\), it reduces to
\[+2\int\frac{d\log\log\rho}{d\rho}\rho d\omega=2\int\frac{d\omega}{\log\rho}\]
and tends to zero as \(\rho\) tends to zero.

So the integral reduces in the end to \(4\pi\).

\NFolio{PO98}{227}To sum up, we find:

1° For the \(m\) points of the first sort:
\[-8m\pi;\]

2° For the \(2m+2p-2\) points of the second sort:
\[8m\pi+8p\pi-8\pi;\]

3° For the \(q\) points of the third sort (vertices of the second kind):
\[4\pi\left(q-\sum\frac{1}{n}\right);\]

4° For the \(q'\) points of the fourth sort (vertices of the third kind):
\[4q'\pi.\]

So we have, finally,
\[\int\Phi d\omega=4\pi\left(2p-2+q+q'-\sum\frac{1}{n}\right).\]

Let us consider the Fuchsian polygon \(R_{0}\), and let \(2k\) be the number of its sides, \(h\) the number of cycles of vertices of the first kind, and \(q\) and \(q'\) the numbers of cycles of vertices of the second and third kinds.

The sum of the angles is equal to
\[2\pi\left(h+\sum\frac{1}{n}\right).\]
The angular defect (proportional to the non-Euclidean area) is
\[2\pi\left(k-1-h-\sum\frac{1}{n}\right).\]
On the other hand, we have
\[p=\frac{k+1-h-q-q'}{2},\]
whence
\[k=2p-1+h+q+q',\]
\NFolio{PO98}{228}which shows that the angular defect is equal to
\[2\pi\left(2p-2+q+q'-\sum\frac{1}{n}\right).\]
The integral \(\int\Phi d\omega\) is therefore twice the angular defect.

\emph{It is therefore positive.}

\Right{C. Q. F. D.}
\noindent So the equation
\[DU=\theta e^{U}-\Phi\]
can be integrated; so in every Fuchsian type there is a Fuchsian equation.

The fundamental theorem is proved for all Fuchsian functions that exist only inside the fundamental circle; I intend to come back to it for the other Fuchsian functions, and in particular for those of the third family.

\Head{\HeadMark{2-h1018}{XII. — Construction of Fuchsian Equations}XII. --- Construction of Fuchsian Equations.}
Let
\[\EqKey{en-eq-1019-1}\frac{d^{2}v}{dZ^{2}}=v\varphi(Z,Z')\tag{1}\]
be our Fuchsian equation, where \(\varphi\) is a rational function of the two variables \(Z\) and \(Z'\) linked by the algebraic relation
\[f(Z,Z')=0.\tag{2}\]
The two fundamental integrals of this equation will be
\[v_{1}=\sqrt{\frac{dZ}{dz}},\quad v_{2}=z\sqrt{\frac{dZ}{dz}},\]
and \(Z\) will be a Fuchsian function of \(z\).

If we denote the complex conjugates of \(v_{1}\) and \(v_{2}\) by \(v_{1}^{0}\) and \(v_{2}^{0}\), we have
\[v_{1}^{0}=\sqrt{\frac{dZ_{0}}{dz_{0}}},\quad v_{2}^{0}=z_{0}\sqrt{\frac{dZ_{0}}{dz_{0}}}.\]
\NFolio{PO98}{229}On the other hand, we put
\[e^{u}=\frac{dz}{dZ}\frac{dz_{0}}{dZ_{0}}(1-zz_{0})^{-2},\]
whence
\[e^{-\frac{u}{2}}=\sqrt{\frac{dZ}{dz}}\sqrt{\frac{dZ_{0}}{dz_{0}}}(1-zz_{0}),\]
or
\[e^{-\frac{u}{2}}=v_{1}v_{1}^{0}-v_{2}v_{2}^{0}.\]
The exponential \(e^{-\frac{u}{2}}\) is a function of \(Z\) and \(Z_{0}\), and in this paper we have learned how to construct this function for pairs of values \(Z\) and \(Z_{0}\) that are complex conjugates.

This gives
\[\frac{d^{2}e^{-\frac{u}{2}}}{dZ^{2}}=\frac{d^{2}v_{1}}{dZ^{2}}v_{1}^{0}-\frac{d^{2}v_{2}}{dZ^{2}}v_{2}^{0};\]
or, by equation \Go{en-eq-1019-1}{(1)},
\[\frac{d^{2}e^{-\frac{u}{2}}}{dZ^{2}}=e^{-\frac{u}{2}}\varphi(Z,Z');\]
or finally,
\[-\frac{1}{2}\frac{d^{2}u}{dZ^{2}}+\frac{1}{4}\left(\frac{du}{dZ}\right)^{2}=\varphi.\]
The function \(u\) is known for all conjugate pairs of values of \(Z\) and \(Z_{0}\), that is, for all real values of \(X\) and \(Y\) (if we put \(Z=X+iY\)).

Thus we also know, for all real values of \(X\) and \(Y\), the derivatives \(\frac{du}{dX}\) and \(\frac{du}{dY}\), and consequently
\[\begin{aligned}\frac{du}{dZ}&=\frac{1}{2}\left(\frac{du}{dX}+\frac{du}{idY}\right),\\ \frac{d^{2}u}{dZ^{2}}&=\frac{1}{4}\left(\frac{d^{2}u}{dX^{2}}+\frac{2d^{2}u}{idXdY}-\frac{d^{2}u}{dY^{2}}\right).\end{aligned}\]
So we know \(\varphi\), and therefore the Fuchsian equation is \NFolio{PO98}{230}constructed. It is easy to check that \(\varphi\) is a function of \(Z\) alone; indeed,
\[\frac{d\varphi}{dZ_{0}}=-\frac{1}{2}\frac{d^{3}u}{dZ^{2}dZ_{0}}+\frac{1}{2}\frac{du}{dZ}\frac{d^{2}u}{dZdZ_{0}}.\]
Now
\[\frac{d^{2}u}{dZdZ_{0}}=2e^{u},\quad \frac{d^{3}u}{dZ^{2}dZ_{0}}=2e^{u}\frac{du}{dZ}.\]
So
\[\frac{d\varphi}{dZ_{0}}=0.\]

\Right{C. Q. F. D.}
\noindent It would be easy to check the other properties of the function \(\varphi\).

These considerations may give us a glimpse of another proof of the existence of the Fuchsian equation.

Suppose we consider equations of the same Fuchsian type; the function \(\varphi\) that appears in them will not be entirely arbitrary; it will depend only on a finite number \(N\) of parameters.

The integrals \(v_{1}\) and \(v_{2}\) will depend on these \(N\) parameters and on four constants of integration besides.

If we form the expression
\[e^{-\frac{u}{2}}=v_{1}v_{1}^{0}-v_{2}v_{2}^{0}\]
in this way, it will be a function of \(X\) and \(Y\) depending on \(N+4\) parameters. But the function so defined might not be single-valued on the Klein surface; we would make it single-valued by cuts.

We would then form the integral of § IX and repeat the argument of that section based on the calculus of variations. But this time \emph{the argument would be rigorous}, because the integral would no longer depend on an arbitrary function, but on a certain number of arbitrary constants.

So we would be certain that it has a minimum.

\selectlanguage{english}\frenchspacing
\UnitStart{3}{No. 3}{3. Arithmetic of algebraic curves (1901)}
\Source{\emph{J.\ Math.\ Pures Appl.} (5) 7 (1901), pp.~161--233}
\PaperTitle{\NFolio{PO01}{161}On the Arithmetic Properties of Algebraic Curves;}
\Center{By M. H. POINCARÉ.}
\Head{\HeadMark{3-h1032}{I. — Introduction}I. --- Introduction.}
The arithmetic properties of certain expressions, and in particular those of binary quadratic forms, are very closely bound up with the transformation of these forms by linear substitutions with integer coefficients. I need not dwell here on what has been made of the study of these substitutions; it is familiar enough to everyone interested in arithmetic.

We might expect the study of analogous groups of transformations to be of great service to arithmetic. That is what leads me to publish the following considerations, although they amount more to a program of study than to a genuine theory.

I asked myself whether many problems of indeterminate analysis might not be systematically linked to one another by a new classification of homogeneous polynomials of higher order in three variables, analogous in some respects to the classification of quadratic forms.

This classification would be based on the group of birational transformations \emph{with rational coefficients} that an algebraic curve can undergo.

\NFolio{PO01}{162}\Head{\HeadMark{3-h1037}{II. — Unicursal Curves}II. --- Unicursal Curves.}
Let \(f(x,y,z)\) be a homogeneous polynomial in \(x\), \(y\), \(z\) with integer coefficients. We can regard the equation
\[f(x,y,z)=0\]
as representing a plane algebraic curve in homogeneous coordinates. Two curves \(f=0\) and \(f_1=0\) will then be regarded as \emph{equivalent}, or as belonging to the same \emph{class}, if we can pass from one to the other by a birational transformation \emph{with integer or rational coefficients.}

I first observe that two lines
\[ax+by+cz=0,\quad a_1x+b_1y+c_1z=0\]
(where the coefficients on the left-hand sides are, of course, integers or rationals) are always equivalent. In fact, we need only match each point \(M\) on the first line with the point \(M_1\) on the second in such a way that the line \(MM_1\) passes through a given fixed point \(F\) \emph{with rational coordinates.} So there is only one class of lines.

Now consider conics.

Let \(f=0\), then, be the equation of a conic. If this conic passes through a point \(C\) with rational coordinates (which for short I will call a \emph{rational point}), it is equivalent to a line. In fact, we need only take any line \(D\) with rational coefficients (which I will call a \emph{rational line}) and match a point \(M\) on the conic with a point \(M_1\) on the line \(D\) so that the three points \(MM_1C\) lie on a straight line.

It follows at once that if a conic has one rational point, it has infinitely many. We can also see this as follows. Let \(C\) be a rational point of the conic, and let \(P\) be \emph{any} rational point of the plane. Join \(PC\); this line will meet the conic at a second point \(M\), which will obviously be rational.

\NFolio{PO01}{163}The conics with a rational point thus form a single class, and this class also includes all lines. Deciding whether a conic has a rational point is a problem that Gauss taught us to solve in the chapter of his \emph{Disquisitiones} entitled \emph{Representatio ciffræ.}\Qm{2}\Qt{2}{``Representation of zero.''}

The conics with no rational point fall into several classes, and the conditions that govern this division follow at once from the principles of that same chapter of Gauss.

Now consider a unicursal cubic (with rational coefficients). This cubic has a double point, which, since it is unique, must be rational. Let \(C\) be this double point. I say that our cubic is equivalent to a line. In fact, let \(D\) be any rational line. We can match a point \(M\) on the cubic with a point \(M_1\) on the line \(D\) in such a way that the line \(MM_1\) passes through \(C\).

The same principles apply to any unicursal curve. Let \(f=0\) be a rational unicursal curve of degree \(m\); it will have \(\frac{(m-1)(m-2)}{2}\) double points. Through these
\[\frac{(m-1)(m-2)}{2}\]
double points I can draw \(\infty^{m-2}\) curves of degree \(m-2\). Since our \(\frac{(m-1)(m-2)}{2}\) double points are the only double points of a curve with rational coefficients, every symmetric function of their coordinates will be rational.

It follows that through these double points and \(m-2\) rational points chosen at will in the plane I can draw one and only one curve of degree \(m-2\), and that \emph{this curve will be rational} (I mean that it will have rational coefficients).

The general equation of the curves of degree \(m-2\) through the double points will therefore have the following form:
\[\alpha_1\varphi_1+\alpha_2\varphi_2+\ldots+\alpha_{m-1}\varphi_{m-1}=0,\]
where the \(\alpha\) are arbitrary coefficients and the \(\varphi\) are \NFolio{PO01}{164}homogeneous polynomials of order \(m-2\) in \(x\), \(y\), \(z\) with rational coefficients.

Set
\[\EqKey{en-eq-1049-1}\frac{\xi_1}{\varphi_1}=\frac{\xi_2}{\varphi_2}=\ldots=\frac{\xi_{m-1}}{\varphi_{m-1}}. \tag{1}\]

If we regard the \(\xi\) as the homogeneous coordinates of a point in a space of \(m-2\) dimensions, equations \Go{en-eq-1049-1}{(1)} define a transformation that takes the unicursal plane curve \(f=0\) to a certain curve in that space of \(m-2\) dimensions. I call this curve \(K\).

I first observe that this curve has degree \(m-2\). In fact, let
\[\alpha_1\xi_1+\alpha_2\xi_2+\ldots+\alpha_{m-1}\xi_{m-1}=0\]
be the equation of any hyperplane in the space of \(m-2\) dimensions. To find the points where this hyperplane meets \(K\), I need only look for the intersections of \(f=0\) with the curve
\[\alpha_1\varphi_1+\alpha_2\varphi_2+\ldots+\alpha_{m-1}\varphi_{m-1}=0.\]

Since this curve has degree \(m-2\), there are \(m(m-2)\) intersections in all, of which \((m-1)(m-2)\) coincide with the double points and only \(m-2\) are moving.

So the hyperplane and \(K\) meet in \(m-2\) points.

\Right{C. Q. F. D.}
I next note that transformation \Go{en-eq-1049-1}{(1)} is birational. To begin with, it gives the ratios of the \(\xi\) directly as rational functions of \(x\), \(y\), \(z\) with rational coefficients. I now look for expressions, in the other direction, for the ratios of the three coordinates \(x\), \(y\), \(z\) as functions of the \(\xi\).

To find \(\frac{x}{z}\), for example, I take any two of equations \Go{en-eq-1049-1}{(1)}, say
\[\frac{\xi_1}{\varphi_1}=\frac{\xi_2}{\varphi_2}=\frac{\xi_3}{\varphi_3},\]
\NFolio{PO01}{165}and eliminate \(\frac{y}{z}\) between the equation \(f=0\) and these two equations. This leaves two equations
\[\EqKey{en-eq-1056-2}F=0,\quad F_1=0, \tag{2}\]
whose left-hand sides will be homogeneous in \(x\), \(z\) on the one hand and in \(\xi_1\), \(\xi_2\), \(\xi_3\) on the other. Now let us eliminate \(\frac{x}{z}\) between these two equations by the greatest common divisor method. Our successive divisions will lead to a series of equations:
\[F_2=0,\quad F_3=0,\quad \ldots,\quad F_p=0,\]
whose left-hand sides will be polynomials, homogeneous in \(x\), \(z\) on the one hand and in \(\xi_1\), \(\xi_2\), \(\xi_3\) on the other, and \emph{with rational coefficients.} But in this series the degrees of the successive polynomials in \(x\) and \(z\) will decrease. The last equation \(F_p=0\) will no longer contain \(x\) and \(z\); it will express the condition for the two equations \Go{en-eq-1056-2}{(2)} to have a common root.

So this is the equation of the projection of the curve \(K\) onto the two-dimensional plane
\[\xi_4=\xi_5=\ldots=\xi_{m-1}=0.\]

The preceding equation \(F_{p-1}=0\) is homogeneous of degree one in \(x\) and \(z\). So from it we can find the ratio \(\frac{x}{z}\) as a rational function of \(\xi_1\), \(\xi_2\), \(\xi_3\) with rational coefficients, unless \(F_{p-1}=0\) reduces to an identity, either on its own or by virtue of \(F_p=0\). But if the latter situation arose, it would mean that the equations
\[f=0,\quad \frac{\xi_1}{\varphi_1}=\frac{\xi_2}{\varphi_2}=\frac{\xi_3}{\varphi_3}\]
have two solutions in common whenever they have one. Now the \emph{algebraic} theory of unicursal curves, which I need not go over again, tells us that this is not the case. So we need not concern ourselves with this exception, which will not occur.

\NFolio{PO01}{166}The conclusion is that transformation \Go{en-eq-1049-1}{(1)} is a birational transformation with rational coefficients (for short I will call it a \emph{purely rational transformation}), and that the same is even true of the transformation
\[\frac{\xi_1}{\varphi_1}=\frac{\xi_2}{\varphi_2}=\frac{\xi_3}{\varphi_3},\]
which takes the plane curve \(f=0\) to the plane curve \(F_p=0\).

The unicursal plane curve \(F_p=0\), being the projection of \(K\), has degree \(m-2\), hence the following consequence:

A rational unicursal curve is always equivalent to another unicursal curve whose degree is two less.

Repeating this step, we reach the following result:

\emph{A rational unicursal curve is always equivalent to a line or a conic.}

On a rational line or conic there are infinitely many pairs of points such that all symmetric functions of their coordinates are rational (these are what I will call \emph{rational pairs}); on a conic we find these rational pairs by cutting the conic with any rational line.

So \emph{on any rational unicursal curve there are always infinitely many rational pairs.}

On a rational line there are always infinitely many rational points.

So \emph{on any rational unicursal curve of odd degree there are infinitely many rational points.}

We can also reach these results another way.

I will call a group of points a \emph{rational group} if every symmetric function of their coordinates is rational.

I say first that on the curve \(f=0\) there are infinitely many rational groups of \(m-2\) points. Here is how to find them:

Consider the curve of degree \(m-2\)
\[\alpha_1\varphi_1+\alpha_2\varphi_2+\ldots+\alpha_{m-1}\varphi_{m-1}=0\]
and give the arbitrary coefficients \(\alpha\) rational values.

\NFolio{PO01}{167}This curve will meet \(f=0\) in \(m-2\) points besides the double points, and these \(m-2\) points will obviously form a rational group.

I now say that there are infinitely many rational pairs.

In fact, through the double points I can draw \(\infty^{2(m-1)}\) curves of degree \(m-1\). Next take two rational groups of \(m-2\) points. Through the double points and these two groups I can draw \(\infty^{2}\) curves of degree \(m-1\), whose general equation can be written
\[\EqKey{en-eq-1074-3}\alpha_1\psi_1+\alpha_2\psi_2+\alpha_3\psi_3=0, \tag{3}\]
where the \(\alpha\) are arbitrary coefficients and the \(\psi\) are homogeneous polynomials of degree \(m-1\) in \(x\), \(y\), \(z\), \emph{with rational coefficients.}

Give the arbitrary coefficients \(\alpha\) any rational values; curve \Go{en-eq-1074-3}{(3)} will meet the curve \(f=0\):

1° At the double points, which count for \((m-1)(m-2)\) intersections;

2° At the points of the two rational groups, which makes \(2(m-2)\) intersections;

3° At two other moving points.

These two moving points will obviously form a rational pair.

\Right{C. Q. F. D.}
Consider the transformation
\[\frac{\xi_1}{\psi_1}=\frac{\xi_2}{\psi_2}=\frac{\xi_3}{\psi_3}.\]
We could show, as for transformation \Go{en-eq-1049-1}{(1)}, that it is purely rational. And it takes \(f=0\) to a conic, since curves \Go{en-eq-1074-3}{(3)} meet \(f=0\) in two moving points.

So every unicursal curve is equivalent to a conic.

Finally, suppose \(m\) is odd. I say that there will be infinitely many rational points.

In fact, take any \(\frac{m-3}{2}\) rational pairs. Through these pairs and the double points I can draw a pencil \NFolio{PO01}{168}of curves of degree \(m-2\) with the general equation
\[\EqKey{en-eq-1084-4}\alpha_1\theta_1+\alpha_2\theta_2=0, \tag{4}\]
where the \(\alpha\) are arbitrary and the \(\theta\) have rational coefficients.

Give the \(\alpha\) any rational values. Curve \Go{en-eq-1084-4}{(4)} will meet \(f=0\) not only at the double points and at the \(m-3\) points of our rational pairs, but also at one other point, which, since it is unique, must be rational.

\Right{C. Q. F. D.}
\Head{\HeadMark{3-h1087}{III. — Rational Points on Cubics}III. --- Rational Points on Cubics.}
We see how easily the case of unicursal curves can be handled. Let us now pass to curves of genus 1, beginning with the simplest of them, I mean cubics.

Let us first study how the rational points are distributed on these curves.

I observe that knowing two rational points on a rational cubic is enough to find a third. In fact, the line joining two given rational points will meet the cubic in a third point, which, since it is unique, will again be rational.

Likewise, if we know one rational point, we can deduce a second. To do this, take the tangent to the cubic at a rational point. It will be a rational line, and it will meet the cubic at another point, which will be rational.

Let us see which rational points we can deduce in this way from knowing one, two, three, and so on, given rational points.

To each point on a curve of genus 1 we attach an \emph{elliptic argument}, in such a way that, on a cubic, the sum of the elliptic arguments of three collinear points is constant up to a period. We will define the argument so that this constant is zero. We should note that this defines the argument only up to \(\frac{1}{3}\) of a period. For if we add \(\frac{1}{3}\) of a period to all the arguments, the sum of the arguments of three collinear points will still be equal to a period.

\NFolio{PO01}{169}With that settled, let \(M_0\) be a rational point with elliptic argument \(\alpha\).

The tangent at \(M_0\) will meet the cubic at a rational point \(M_{-1}\) whose elliptic argument will be \(-2\alpha\). The tangent at \(M_{-1}\) will meet the cubic at a rational point \(M_1\) whose elliptic argument will be \(4\alpha\).

The line \(M_1M_0\) will meet the cubic at a rational point \(M_{-2}\), whose argument will be \(-5\alpha\); the line \(M_{-2}M_{-1}\) will meet it at a rational point \(M_2\) with argument \(7\alpha\).

The line \(M_2M_0\) will meet the cubic at a point \(M_{-3}\) with argument \(-8\alpha\), and the line \(M_{-3}M_{-1}\) will meet it at a point \(M_3\) with argument \(10\alpha\).

The pattern is plain, and there will be on the cubic a sequence of rational points \(M_n\) (\(n\) being an integer index running from \(-\infty\) to \(+\infty\)), with elliptic argument \((3n+1)\alpha\) for \(M_n\).

These points are all distinct unless \(\alpha\) is commensurable with a period.

The line joining two of these points \(M_n\) and \(M_p\) passes through a third rational point whose elliptic argument is
\[[3(-n-p-1)+1]\alpha\]
and which therefore also belongs to the sequence of points \(M_n\).

Now let \(M_0\) and \(N_0\) be two rational points with arguments \(\alpha\) and \(\beta\). The points \(M_n\) and \(N_p\) with arguments
\[(3n+1)\alpha\text{ and }(3p+1)\beta\]
will again be rational. The third point of intersection of the cubic with the line \(M_nN_p\) will have argument
\[-(3n+1)\alpha-(3p+1)\beta\]
and will be rational. Since the two points
\[\beta\text{ and }-(3n+1)\alpha-(3p+1)\beta\]
are rational, so is
\[(3n+1)\alpha+3p\beta.\]

\NFolio{PO01}{170}Likewise, the point
\[3n\alpha+(3p+1)\beta\]
must be rational.

In short, all points with argument
\[a\alpha+b\beta\]
will be rational, where \(a\) and \(b\) are integers satisfying one of the three systems of congruences:
\[\left.\begin{aligned} a&\equiv 1,\quad & b&\equiv 0 \\ a&\equiv 0,\quad & b&\equiv 1 \\ a&\equiv -1,\quad & b&\equiv -1 \end{aligned}\right\}\quad \ModB{\mon{3}};\]
in other words, all points with argument
\[\alpha+3n\alpha+p(\beta-\alpha),\]
with \(n\) and \(p\) integers.

Notice that if we join two of these points, the rational line we get will meet the cubic at a third point whose argument will again have the same form.

This shows that \emph{all} the rational points we can deduce from \(M_0\) and \(N_0\) are covered by this same formula.

More generally, if the points with elliptic arguments
\[\alpha,\quad \alpha_1,\quad \alpha_2,\quad \ldots,\quad \alpha_q\]
are rational, so are all the points whose elliptic arguments are given by the formula
\[\EqKey{en-eq-1106-1}\alpha+3n\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha), \tag{1}\]
where \(n\) and the \(p\) are integers.

Are all the points given by formula \Go{en-eq-1106-1}{(1)} distinct? They will be unless there is a linear relation with integer coefficients between the arguments
\[\alpha,\quad \alpha_1,\quad \alpha_2,\quad \ldots,\quad \alpha_q\]
and a period.

\NFolio{PO01}{171}We can set ourselves the task of choosing the arguments
\[\EqKey{en-eq-1108-2}\alpha,\quad \alpha_1,\quad \alpha_2,\quad \ldots,\quad \alpha_q \tag{2}\]
so that formula \Go{en-eq-1106-1}{(1)} covers all the rational points of the cubic. The \(q+1\) rational points with arguments \Go{en-eq-1108-2}{(2)} will then form what we will call a \emph{system of fundamental rational points.}

It is clear that there are infinitely many ways to choose the system of fundamental rational points. In making this choice we must first see to it that the number \(q+1\) of fundamental points is as small as possible. This minimum value of the number \(q+1\) is what I will call the \emph{rank} of the cubic; it is obviously a very important element in the classification of rational cubics.

There are others.

We know that real cubics fall into two categories. Some have just one branch, on which all elliptic arguments are real. The others have two branches: the points of the first branch (the odd branch) all have real arguments; the points of the second branch (the even branch) all have arguments equal to a real quantity plus an imaginary half-period, which I will call \(\frac{\omega'}{2}\).

In the first case, every rational point has a real argument, so the quantities \(\alpha\), \(\alpha_1\), \(\ldots\), \(\alpha_q\) are all real.

In the second case, it can still happen that all these quantities are real, and then all the rational points are on the odd branch and none on the even branch.

But it can also happen that one of the quantities \(\alpha\) is equal to a real quantity plus \(\frac{\omega'}{2}\), so that one of the fundamental rational points is on the even branch. We can always suppose there is only one. In fact, if there were two fundamental points on this even branch with arguments \(\beta\) and \(\gamma\), we could replace them by the points with arguments \(\beta\) and \NFolio{PO01}{172}\(-\beta-\gamma\), and the second of these new fundamental points would be on the odd branch.

Suppose, then, that \(\alpha\), \(\alpha_1\), \(\ldots\), \(\alpha_{q-1}\) are real, and let
\[\alpha_q=\beta+\frac{\omega'}{2},\]
with \(\beta\) real. Then the rational points of the odd branch will be given by the formula
\[\begin{aligned} \alpha+3n\alpha&+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots \\ &+p_{q-1}(\alpha_{q-1}-\alpha)+2p_q(\beta-\alpha). \end{aligned}\]

To each rational point of the odd branch there will correspond one on the even branch, and the difference between the arguments of two corresponding points will be \(\beta-\alpha+\frac{\omega'}{2}\).

From this point of view we must distinguish three categories of rational cubics (besides those of rank zero, which have no rational point): 1° those with just one branch; 2° those with two branches but with rational points only on the odd branch; 3° those with two branches and with rational points on both.

We must make one more distinction. Some of the quantities
\[\EqKey{en-eq-1118-3}3n\alpha+p_1(\alpha_1-\alpha)+\ldots+p_q(\alpha_q-\alpha) \tag{3}\]
(which represent the various values the differences between the arguments of rational points can take) may be aliquot parts of a real period. Let us take all the quantities \Go{en-eq-1118-3}{(3)} that are thus commensurable with the real period, which I will call \(\omega\). Their greatest common divisor will again belong to the quantities \Go{en-eq-1118-3}{(3)}, and since all these quantities are defined only up to a multiple of \(\omega\), the greatest common divisor of \(\omega\) and of those quantities \Go{en-eq-1118-3}{(3)} commensurable with \(\omega\) can also be regarded as belonging to the quantities \Go{en-eq-1118-3}{(3)}.

\NFolio{PO01}{173}Let \(\frac{\omega}{m}\) be this greatest common divisor; all multiples of \(\frac{\omega}{m}\) will belong to the quantities \Go{en-eq-1118-3}{(3)}, and they will be the only quantities \Go{en-eq-1118-3}{(3)} that are commensurable with \(\omega\).

We can then suppose either that \(\alpha=\frac{\omega}{3m}\) or that \(\alpha_1=\alpha+\frac{\omega}{m}\).

Knowing the number \(m\), if there are quantities \Go{en-eq-1118-3}{(3)} commensurable with \(\omega\), is obviously also one of the most important elements in the classification of rational cubics.

It will sometimes happen that the only fundamental rational point is \(\frac{\omega}{3m}\). More generally, it may happen that the rational points are all given by one of the formulas:
\[\EqKey{en-eq-1122-4}\frac{K\omega}{m},\quad \frac{K\omega}{m}+\frac{\omega}{3m},\quad \frac{K\omega}{m}+\frac{2\omega}{3m}; \tag{4}\]
or, with the rational points of the odd branch given by one of formulas \Go{en-eq-1122-4}{(4)}, those of the even branch may be found from them by adding to the elliptic arguments either \(\frac{\omega'}{2}\) or \(\frac{\omega}{2m}+\frac{\omega'}{2}\).

In these various cases there will be only finitely many rational points; in all other cases there will be infinitely many. I will add that there will be infinitely many on every arc of the cubic if it has only one branch, on every arc of its odd branch if it has two branches, and finally on every arc of either branch if there are two branches with rational points on each.

This naturally raises the following problem:

\emph{What values can we assign to the integer that we have called the} rank \emph{of a rational cubic? Which of the categories we have just listed, all so far logically possible, actually occur?}

\NFolio{PO01}{174}\Head{\HeadMark{3-h1126}{IV. — Other Curves of Genus 1}IV. --- Other Curves of Genus 1.}
The preceding principles apply to any curves of genus 1.

Consider, for example, a space quartic. Each point of this curve has an elliptic argument, and the sum of the arguments at the four intersections of the curve with a plane is zero.

So if the points \(\alpha\), \(\beta\), \(\gamma\) are rational, so is the point
\[-\alpha-\beta-\gamma.\]

If the point \(\alpha\) is rational, then so is the point \(-3\alpha\), and then so are the points
\[\begin{aligned} 5\alpha&=-[\alpha+2(-3\alpha)], \\ -7\alpha&=-[5\alpha+\alpha+\alpha], \\ 9\alpha&=-[(-7\alpha)+\alpha+(-3\alpha)], \\ -11\alpha&=-[9\alpha+\alpha+\alpha], \end{aligned}\]
and, in general, all the points \((4n+1)\alpha\).

If \(\gamma\), \(\beta\), and \(\alpha\) are rational, so are
\[-\alpha-\beta-\gamma\]
and
\[-(2\alpha+\gamma),\]
and consequently
\[\gamma+\beta-\alpha=-[2\alpha+(-\alpha-\beta-\gamma)].\]

So if
\[\alpha,\quad \alpha_1,\quad \alpha_2,\quad \ldots,\quad \alpha_q\]
are rational, so are
\[\EqKey{en-eq-1132-1}(4n+1)\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha), \tag{1}\]
whatever the integers \(n\), \(p_1\), \(p_2\), \(\ldots\), \(p_q\) may be.

\NFolio{PO01}{175}This is a formula like formula \Go{en-eq-1132-1}{(1)} of the previous section, and it can be discussed in the same way.

More generally, consider a curve of genus 1 and degree \(m\) in a space of \(m-1\) dimensions. A \emph{hyperplane} will meet this curve in \(m\) points, and the sum of their elliptic arguments will be zero.

So the same reasoning will apply.

If \(\alpha\), \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_q\) are rational, so are
\[-(\alpha_1+\alpha_2+\ldots+\alpha_{m-1})\]
and the various points
\[\begin{gathered} -(m-1)\alpha,\quad -\alpha_2-(m-2)\alpha,\quad -\alpha_2-\alpha_1-(m-3)\alpha, \\ \alpha_2+(\alpha_1-\alpha)=-\{(m-2)\alpha+[-\alpha_2-\alpha_1-(m-3)\alpha]\}, \end{gathered}\]
and, more generally,
\[(nm+1)\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha),\]
a formula like formula \Go{en-eq-1132-1}{(1)}.

We could easily reach the same results by reasoning directly on plane curves. Let \(C\) be a plane curve of degree \(m\) and genus 1; it will have
\[\frac{(m-1)(m-2)}{2}-1\]
double points. Through these double points I can draw \(\infty^{m-1}\) curves of order \(m-2\) that will meet the curve in \(m\) moving points; I call these curves \(K\). If we have \(m-1\) rational points with elliptic arguments
\[\alpha_1,\quad \alpha_2,\quad \ldots,\quad \alpha_{m-1},\]
I can draw a curve \(K\) through them. It will meet \(C\) in an \(m\)th point whose argument will be
\[-(\alpha_1+\alpha_2+\ldots+\alpha_{m-1})\]
and which will obviously be rational.

\NFolio{PO01}{176}The rest of the reasoning goes as before.

Let us now look for the cases in which a quartic or a curve of higher degree can be equivalent to a cubic.

First take any rational plane quartic of genus 1. Suppose it has a rational point \(P\). Through this point \(P\) and the two double points I can draw \(\infty^{2}\) conics, which will meet the quartic in three moving points. The general equation of these conics could be written
\[\alpha_1\varphi_1+\alpha_2\varphi_2+\alpha_3\varphi_3=0,\]
with the \(\alpha\) arbitrary and the \(\varphi\) polynomials of degree two with rational coefficients.

Now consider the transformation
\[\frac{\xi_1}{\varphi_1}=\frac{\xi_2}{\varphi_2}=\frac{\xi_3}{\varphi_3},\]
where the \(\xi\) are taken as the homogeneous coordinates of a point in a plane. It takes our quartic to a cubic, and we could show, as for transformation \Go{en-eq-1132-1}{(1)} of § II, that it is a purely rational transformation.

So the quartic is equivalent to a cubic.

Conversely, take a quartic and suppose it is equivalent to a cubic. I say that it will have a rational point.

In fact, let \(u\) be the elliptic argument of a point on the quartic. The elliptic argument of the corresponding point on the cubic will be \(u+k\), where \(k\) is a constant. If three points of the cubic lie on a rational line, the three corresponding points of the quartic, whose elliptic arguments will be \(\alpha\), \(\beta\), \(\gamma\), will form a rational group, and we will have
\[\alpha+\beta+\gamma=-3k.\]

Through these three points and the two double points I can draw a conic, which will be rational and will meet the quartic in one \NFolio{PO01}{177}other point, which, since it is unique, must be rational. This rational point will have argument \(-\alpha-\beta-\gamma\), that is, \(3k\).

The cubic must have a rational point as well. In fact, I draw a rational conic through the double points of the quartic, meeting the quartic in four simple points. The four corresponding points on the cubic will form a rational group. Through the four points of this group I can draw infinitely many rational conics, which will meet the cubic in two other points. These two points will form a rational pair. Joining the two points of one of these rational pairs gives a rational line that will meet the cubic in a third point, which will be rational.

\Right{C. Q. F. D.}
Conversely, if a cubic has a rational point \(P\), it is equivalent to a quartic. In fact, I take any rational point \(S\) in space and regard it as the vertex of a cone \(C\) of degree three with the cubic as its directrix. Through the point \(P\) I can draw any rational line, meeting the cubic in two points \(M\) and \(M_1\) that form a rational pair. Through the lines \(SM\) and \(SM_1\) I can draw a rational surface of degree two. The complete intersection of this surface with the cone, being of degree six, splits into the two lines \(SM\) and \(SM_1\) and a rational space quartic. The projection of this space quartic onto any rational plane is a rational plane quartic.

In short:

The necessary and sufficient condition for a rational quartic to be equivalent to a cubic is that it have a rational point.

The necessary and sufficient condition for a rational cubic to be equivalent to a quartic is that it have a rational point.

Let \(f=0\) be a plane curve of genus 1 and degree \(m\). What is the condition for it to be equivalent to a curve of degree \(p\), whose equation will be \(f_1=0\)?

First there must be a rational group of \(p\) points on \(f=0\).

In fact, if we cut the transformed curve \(f_1=0\) by a rational line \NFolio{PO01}{178}chosen at will, that line will meet it in \(p\) points forming a rational group. The corresponding points on \(f=0\) will also form a rational group.

I say now that this condition is sufficient. In fact, if there is a rational group of \(p\) points, through this group and the double points I can draw infinitely many curves of degree \(m-3+k\), whose general equation will be
\[\alpha_1\varphi_1+\alpha_2\varphi_2+\ldots+\alpha_q\varphi_q+\theta f=0,\]
where \(q=km-p\), the \(\alpha\) are arbitrary, the \(\varphi\) are polynomials of order \(m-3+k\) with rational coefficients, and \(\theta\) is an arbitrary polynomial of degree \(k-3\) (the term \(\theta f\) disappears if \(k<3\)).

These curves will meet \(f=0\) in \(km-p\) moving points. If we give the \(\alpha\) rational values, these \(km-p\) points will form a rational group.

Now take one of these rational groups of \(km-p\) points. Through this group and the double points we can draw infinitely many curves of degree \(m-3+k\), whose general equation will be
\[\EqKey{en-eq-1157-2}\alpha_1\psi_1+\alpha_2\psi_2+\ldots+\alpha_p\psi_p+\eta f=0, \tag{2}\]
where the \(\alpha\) are arbitrary, the \(\psi\) are polynomials of order \(m-3+k\) with rational coefficients, and \(\eta\) is an arbitrary polynomial of order \(k-3\).

These curves will meet \(f=0\) in \(p\) moving points. If we now consider the transformation
\[\frac{\xi_1}{\psi_1}=\frac{\xi_2}{\psi_2}=\frac{\xi_3}{\psi_3}\]
(where the \(\xi\) are the homogeneous coordinates of a point in a plane), it will be purely rational, again by the same reasoning, and will take \(f=0\) to a curve of degree \(p\) [because curves \Go{en-eq-1157-2}{(2)} meet \(f=0\) in \(p\) moving points].

This proof assumes:

1° That \(km>p\); we can always take \(k\) large enough for this;

\NFolio{PO01}{179}2° That \(p\geqq 3\). If \(p=1\) or 2, the theorem clearly fails, since there is no curve of genus 1 and degree 1 or 2.

If \(p=1\), that is, if there is a rational point, there is also a rational group of three points (namely, the group made up of three points coinciding with one another and with that rational point). So the curve is equivalent to a cubic. And we could prove in the same way that it is equivalent to a curve of any degree.

If \(p=2\), that is, if there is a rational pair, there is also a rational group of four points (namely, the group made up of four points coinciding in pairs with the two points of the rational pair). So the curve is equivalent to a quartic. And we could prove in the same way that it is equivalent to a curve of any \emph{even} degree.

If \(m\) is odd and there is a rational pair, there is also a rational point. For through the double points and a rational group of \(m-1\) points made up of \(m-1\) points coinciding \(\frac{m-1}{2}\) at a time with the two points of the rational pair, we can draw one and only one curve of degree \(m-2\). This curve is rational and meets \(f=0\) in one other point, which is unique and rational.

In short:

For a rational curve of genus 1 and degree \(m\) to be equivalent to a curve of degree \(p\geqq 3\), it is necessary and sufficient that it have a rational group of \(p\) points.

To go further, suppose our curve, of degree \(m\), has a certain number of rational groups. Let us say three for definiteness.

Let \(G_1\), \(G_2\), \(G_3\) be these groups, with \(p_1\), \(p_2\), and \(p_3\) points, respectively. Let \(\delta\) be the greatest common divisor of the four numbers
\[m,\quad p_1,\quad p_2,\quad p_3.\]

I say that there is a rational group of \(\delta\) points.

In fact, we can find four positive integers
\[K,\quad h_1,\quad h_2,\quad h_3\]
\NFolio{PO01}{180}such that
\[Km-h_1p_1-h_2p_2-h_3p_3=\delta.\]

We can then draw infinitely many curves of degree
\[m-3+K\]
through the double points, with contact of order \(h_1-1\) with \(f=0\) at the points of the group \(G_1\), of order \(h_2-1\) at the points of the group \(G_2\), and of order \(h_3-1\) at the points of the group \(G_3\). Among these curves there will be infinitely many that are rational.

They will meet \(f=0\) at the double points, at \(h_1p_1\) points coinciding with the group \(G_1\), at \(h_2p_2\) points coinciding with the group \(G_2\), at \(h_3p_3\) points coinciding with the group \(G_3\), and at
\[Km-h_1p_1-h_2p_2-h_3p_3=\delta\]
other points. These \(\delta\) points will form a rational group.

\Right{C. Q. F. D.}
Now let \(\delta\) be the smallest number for which there is a rational group of \(\delta\) points on \(f=0\). From what precedes:

1° The degree \(m\) is a multiple of this characteristic number \(\delta\);

2° So is the degree of every curve equivalent to \(f=0\);

3° So too is the number of points in any rational group on \(f=0\).

This characteristic number \(\delta\) is thus one of the most important elements in the classification of rational curves of genus 1.

I still have one detail to discuss.

Consider a space quartic equivalent to a plane cubic. For example, the cubic may be the perspective projection of the quartic, with a point \(S\) of the quartic as the viewpoint.

From what precedes, this point \(S\) must be rational. Let \(\alpha\) be its elliptic argument on the quartic, and
\[\alpha'=\alpha+k\]
\NFolio{PO01}{181}its argument on the cubic. Further, let
\[\alpha_1,\quad \alpha_2,\quad \ldots,\quad \alpha_q\]
be the arguments of the other fundamental rational points on the quartic, and
\[\alpha_i'=\alpha_i+k\quad (i=1,2,\ldots,q)\]
their arguments on the cubic.

We have seen that the arguments of the rational points on the quartic are given by the formula:
\[\beta=\alpha+4n\alpha+\sum p_i(\alpha_i-\alpha),\]
and on the cubic by the formula
\[\beta'=\alpha'+3n\alpha'+\sum p_i(\alpha_i'-\alpha').\]

We have to prove that these two formulas agree, that is, that
\[\beta'=\beta+k.\]

Now this is obvious once we observe that
\[3k=\alpha,\quad \alpha_i-\alpha=\alpha_i'-\alpha',\quad 3\alpha'=4\alpha.\]

\Head{\HeadMark{3-h1185}{V. — A Study of Some Transformations}V. --- A Study of Some Transformations.}
Let \(\alpha\) be the argument of any rational point on a cubic. The transformation taking the point with argument \(u\) to the point with argument \(-\alpha-u\) will obviously be (since the three points \(\alpha\), \(u\), \(-\alpha-u\) lie on a straight line) a \emph{purely rational} transformation taking the cubic to itself.

If \(\alpha\) and \(\beta\) are the arguments of two rational points, the transformations
\[\begin{gathered} (u,-\alpha-u), \\ (u,-\beta-u) \end{gathered}\]
\NFolio{PO01}{182}will be purely rational, and so will their composition
\[(u,\beta-\alpha+u).\]

Besides, if \(\alpha\) is rational, so is \(-2\alpha\), so the transformation \((u,3\alpha+u)\) is purely rational.

Let us look more closely at these transformations \((u,\beta-\alpha+u)\).

If \(x\), \(y\), \(z\) are the coordinates of the point with argument \(u\), and \(\xi\), \(\eta\), \(\zeta\) those of its image, with argument \(\beta-\alpha+u\), the equations of the transformation must have the form
\[\EqKey{en-eq-1190-1}\frac{\xi}{X}=\frac{\eta}{Y}=\frac{\zeta}{Z}, \tag{1}\]
where \(X\), \(Y\), \(Z\) are polynomials in \(x\), \(y\), \(z\) with rational coefficients.

How are we to form these polynomials?

The line \(x=0\) will meet the cubic in three points \(M_1\), \(M_2\), \(M_3\) with arguments \(\gamma_1\), \(\gamma_2\), \(\gamma_3\). Take the images of these three points under the inverse of transformation \Go{en-eq-1190-1}{(1)}; they will have arguments
\[\alpha-\beta+\gamma_1,\quad \alpha-\beta+\gamma_2,\quad \alpha-\beta+\gamma_3,\]
and I will call them \(M_1'\), \(M_2'\), \(M_3'\).

We will have
\[\EqKey{en-eq-1193-2}\gamma_1+\gamma_2+\gamma_3=0. \tag{2}\]

First take three points \(P_1\), \(P_2\), \(P_3\) with arguments \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\), subject to the single condition
\[\EqKey{en-eq-1194-3}\varepsilon_1+\varepsilon_2+\varepsilon_3=3\beta-3\alpha. \tag{3}\]

We can choose these three points so that they form a rational group.

Because of relations \Go{en-eq-1193-2}{(2)} and \Go{en-eq-1194-3}{(3)}, the six points \(M_1'\), \(M_2'\), \(M_3'\), \(P_1\), \(P_2\), \(P_3\) will lie on the same conic, and that conic will be rational. \NFolio{PO01}{183}Let
\[X_1=0\]
be the equation of this conic. I can suppose it is written so that the coefficients of \(X_1\) are relatively prime integers.

On the other hand, the line \(y=0\) meets the cubic in three points \(N_1\), \(N_2\), \(N_3\) with images \(N_1'\), \(N_2'\), \(N_3'\). The six points \(N_1'\), \(N_2'\), \(N_3'\), \(P_1\), \(P_2\), \(P_3\) lie on one rational conic whose equation can be written
\[Y_1=0,\]
with the coefficients of \(Y_1\) relatively prime integers.

Likewise, the line \(z=0\) meets the cubic in three points \(Q_1\), \(Q_2\), \(Q_3\) with images \(Q_1'\), \(Q_2'\), \(Q_3'\). The six points \(Q_1'\), \(Q_2'\), \(Q_3'\), \(P_1\), \(P_2\), \(P_3\) lie on one rational conic whose equation can be written
\[Z_1=0,\]
with the coefficients of \(Z_1\) relatively prime integers.

Now consider the function
\[\frac{XY_1}{YX_1}.\]
It will be a doubly periodic function of the elliptic argument of the point \(x\), \(y\), \(z\). This function cannot become infinite, since the denominator cannot vanish without the numerator vanishing. So it reduces to a constant. For the same reason
\[\frac{XZ_1}{ZX_1}\]
is a constant. We can therefore set
\[X=aX_1,\quad Y=bY_1,\quad Z=cZ_1,\]
where \(a\), \(b\), \(c\) are three relatively prime integers.

Thus transformation \Go{en-eq-1190-1}{(1)} can be written in such a way that \(X\), \(Y\), \(Z\) \NFolio{PO01}{184}are polynomials of the second order. In fact, this can be done in infinitely many ways, since the three points \(P_1\), \(P_2\), \(P_3\) are subject to just one equation.

Let \(X'\), \(Y'\), \(Z'\) be three polynomials of degree two formed as \(X\), \(Y\), \(Z\) were, but with the three points \(P_1\), \(P_2\), \(P_3\) replaced by three other points \(P_1'\), \(P_2'\), \(P_3'\) satisfying the same condition \Go{en-eq-1194-3}{(3)}. The transformation
\[\frac{\xi}{X'}=\frac{\eta}{Y'}=\frac{\zeta}{Z'} \tag{1 \emph{bis}}\]
must be the same as transformation \Go{en-eq-1190-1}{(1)}. By this I mean that a point of the cubic \(f=0\) has the same image whichever of the two transformations we apply to it. Transformations \Go{en-eq-1190-1}{(1)} and (1 \emph{bis}) could both be applied to any point of the plane; but then the two images would not be the same.

It follows that the three polynomials of degree four
\[YZ'-ZY',\quad ZX'-XZ',\quad XY'-YX'\]
are divisible by \(f\).

It is important to note that transformation \Go{en-eq-1190-1}{(1)} is a \emph{Cremona transformation;} that is, we can solve for the ratios \(\frac{x}{z}\), \(\frac{y}{z}\) as rational functions of \(\xi\), \(\eta\), \(\zeta\), even when the point \(x\), \(y\), \(z\) is not required to stay on the cubic. Indeed, two of the conics
\[\alpha X+\beta Y+\gamma Z=0,\quad \alpha'X+\beta'Y+\gamma'Z=0\]
meet in only one moving point besides the three fixed points \(P_1\), \(P_2\), \(P_3\).

These three fixed points are the \emph{base points} of the transformation.

If we solve equations \Go{en-eq-1190-1}{(1)}, we find
\[\EqKey{en-eq-1205-4}\frac{x}{X_0(\xi,\eta,\zeta)}=\frac{y}{Y_0(\xi,\eta,\zeta)}=\frac{z}{Z_0(\xi,\eta,\zeta)}, \tag{4}\]
where \(X_0\), \(Y_0\), \(Z_0\) are polynomials of degree two. Transformation \NFolio{PO01}{185}\Go{en-eq-1205-4}{(4)} is thus the inverse of \Go{en-eq-1190-1}{(1)}. What are the base points of this inverse transformation?

Recall that in a quadratic Cremona transformation, every line through a base point is taken to a line through a base point of the inverse transformation.

Let \(D\), then, be a line through \(P_1\). It will meet the cubic in two other points \(H_1\) and \(H_2\); the sum of the arguments of these two points will be constant and equal to \(-\varepsilon_1\). Let \(H_1'\) and \(H_2'\) be the images of \(H_1\) and \(H_2\). The sum of their arguments will be constant and equal to
\[2(\beta-\alpha)-\varepsilon_1.\]

The line \(H_1'\), \(H_2'\), the image of \(D\), will meet the cubic at a third point \(R_1\) whose argument will be
\[\varepsilon_1-2(\beta-\alpha).\]

Since this quantity is constant, the point \(R_1\) will stay fixed as the line \(D\) turns around \(P_1\). So \(R_1\) is one of the base points of \Go{en-eq-1205-4}{(4)}. The other two, \(R_2\) and \(R_3\), will have arguments
\[\begin{gathered} \varepsilon_2-2(\beta-\alpha), \\ \varepsilon_3-2(\beta-\alpha). \end{gathered}\]

Thus the three base points of \Go{en-eq-1205-4}{(4)} are again on the cubic, and the sum of their arguments is
\[3\alpha-3\beta.\]

So if we take the three points \(R_1\), \(R_2\), \(R_3\), their images, which I will call \(Q_1\), \(Q_2\), \(Q_3\), will lie on one line, and the images of their images are the three points \(P_1\), \(P_2\), and \(P_3\).

Now consider the expression
\[f(X,Y,Z).\]
This is a polynomial of degree six in \(x\), \(y\), \(z\). Since the transformation \NFolio{PO01}{186}leaves the cubic \(f=0\) unchanged, we will have the identity
\[\EqKey{en-eq-1212-5}f(X,Y,Z)=f(x,y,z)\eta(x,y,z), \tag{5}\]
where \(\eta\) is a polynomial of degree three.

Since the three base points \(P_1\), \(P_2\), \(P_3\) must be triple points of the sextic
\[f(X,Y,Z)=0\]
and are simple points of the cubic
\[f(x,y,z)=0,\]
they will be double points of the cubic \(\eta=0\). So this cubic \(\eta=0\) splits into three lines, the sides of the triangle \(P_1P_2P_3\).

On the other hand, since transformations \Go{en-eq-1190-1}{(1)} and \Go{en-eq-1205-4}{(4)} are inverses of one another, we will have
\[\frac{X_0(X,Y,Z)}{x}=\frac{Y_0(X,Y,Z)}{y}=\frac{Z_0(X,Y,Z)}{z}=\eta',\]
or
\[\left\{\begin{aligned} X_0(X,Y,Z)&=x\eta', \\ Y_0(X,Y,Z)&=y\eta', \\ Z_0(X,Y,Z)&=z\eta'. \end{aligned}\right. \tag{6}\]
Since the left-hand sides are polynomials of degree four, \(\eta'\) will be a polynomial of degree three. Since the three base points are double points of the quartics
\[X_0(X,Y,Z)=0,\quad Y_0=0,\quad Z_0=0,\]
they will also be double points of the cubic \(\eta'=0\). So this cubic again splits into three lines, the three sides of the triangle \(P_1P_2P_3\).

Thus the two polynomials \(\eta\) and \(\eta'\) can differ only by a constant factor.

\NFolio{PO01}{187}The polynomial \(\eta\) can be factored \emph{algebraically} into three linear factors, but it will not always be possible to factor it arithmetically. It will be possible if the three points \(P_1\), \(P_2\), and \(P_3\) are rational. Clearly, we can always choose these three points (subject only to condition 3) so that they are rational, and we can do so in infinitely many ways by taking
\[\varepsilon_i=q_i(\beta-\alpha)+\alpha+3p_i\alpha\quad (i=1,2,3),\]
with the condition
\[q_1+q_2+q_3=3,\quad p_1+p_2+p_3=-1.\]
This is what we will assume from now on, unless otherwise stated.

Suppose \(x\), \(y\), \(z\) are three relatively prime integers. Then \(X\), \(Y\), \(Z\) are three integers as well. It is important to know their greatest common divisor \(S\).

Observe that
\[X_0(X,Y,Z),\quad Y_0(X,Y,Z),\quad Z_0(X,Y,Z)\]
are divisible by \(S^{2}\). It follows that \(\eta'\) is divisible by \(S^{2}\). This already gives us something to help determine \(S\).

Consider again the nine points
\[P_i,\quad Q_i,\quad R_i\quad (i=1,2,3).\]
We have seen that their arguments are
\[\varepsilon_i,\quad \varepsilon_i-(\beta-\alpha),\quad \varepsilon_i-2(\beta-\alpha),\]
with the condition
\[\varepsilon_1+\varepsilon_2+\varepsilon_3=3(\beta-\alpha).\]
It follows at once that these nine points lie three at a time \NFolio{PO01}{188}on seven lines, namely the lines
\[\begin{gathered} Q_1Q_2Q_3,\quad P_1Q_2R_3,\quad P_3Q_2R_1,\quad Q_1R_2P_3, \\ P_1R_2Q_3\quad Q_1P_2R_3,\quad R_1P_2Q_3. \end{gathered}\]
Moreover, since the sum of the arguments of the nine points is zero (as is that of the six points \(P_i\) and \(R_i\)), we conclude that the six points \(P_i\) and \(R_i\) lie on one conic \(C\), and that the nine points lie on infinitely many cubics.

We see then that the six points \(P_i\) and \(R_i\) are the vertices of a Pascal hexagon inscribed in a conic \(C\), and that the collinear points \(Q_1\), \(Q_2\), \(Q_3\) are the intersections of the three pairs of opposite sides of this hexagon.

Consider the cubics through the nine points; they form a pencil. One of them is the given cubic \(f=0\). One splits into a conic, the conic \(C\) circumscribed about the Pascal hexagon, and a line, the line \(Q_1Q_2Q_3\). Two of the cubics split into three lines: for one they are
\[\EqKey{en-eq-1221-7}R_1Q_2P_3,\quad R_3Q_1P_2,\quad R_2Q_3P_1, \tag{7}\]
and for the other
\[\EqKey{en-eq-1221-8}R_1Q_3P_2,\quad R_2Q_1P_3,\quad R_3Q_2P_1. \tag{8}\]
The transformation takes the cubic \(f\) to itself; it takes the conic \(C\) to the line \(Q_1Q_2Q_3\) and vice versa; it takes the three lines \Go{en-eq-1221-7}{(7)} into one another, as it does the three lines \Go{en-eq-1221-8}{(8)}. So there are four cubics in the pencil that we can see at once are left unchanged by the transformation. It would be enough to know this about two of them to conclude that it is true of all the cubics in the pencil.

So all the cubics in the pencil are left unchanged by transformation \Go{en-eq-1190-1}{(1)}. If
\[f(x,y,z)=0,\quad \varphi(x,y,z)=0\]
\NFolio{PO01}{189}are the equations of two of these cubics, we will obviously have
\[\begin{aligned} f(X,Y,Z)&=f(x,y,z)\eta, \\ \varphi(X,Y,Z)&=\varphi(x,y,z)a\eta, \end{aligned}\]
where \(a\) is a constant, and likewise
\[f(X,Y,Z)+\lambda\varphi(X,Y,Z)=[f(x,y,z)+\lambda\varphi(x,y,z)]b\eta,\]
where \(b\) is another constant. Now this is possible only if \(a=b=1\). It follows that the coefficient \(\eta\) in equation \Go{en-eq-1212-5}{(5)} is the same for all the cubics in the pencil.

Now let
\[D=\alpha x+\beta y+\gamma z=0\]
be the equation of the line \(Q_1Q_2Q_3\), and
\[S(x,y,z)=0\]
that of the conic \(C\). I will suppose that the coefficients of the polynomial \(D\), like those of the polynomial \(S\), are relatively prime. The equation of \(C\) can also be written in either of the two forms
\[\alpha X+\beta Y+\gamma Z=0,\quad \alpha X_0+\beta Y_0+\gamma Z_0=0,\]
so we will have the identities
\[\begin{aligned} \alpha X+\beta Y+\gamma Z&=\theta S, \\ \alpha X_0+\beta Y_0+\gamma Z_0&=\theta_0S, \end{aligned}\]
where \(\theta\) and \(\theta_0\) are integers.

We then find
\[\theta_0S(X,Y,Z)=\alpha X_0(X,Y,Z)+\beta Y_0(X,Y,Z)+\gamma Z_0(X,Y,Z)=D\eta'\]
and, on the other hand,
\[S(X,Y,Z)(\alpha X+\beta Y+\gamma Z)=\eta S(x,y,z)D.\]
\NFolio{PO01}{190}Hence
\[\theta_0\eta SD=\theta\eta'SD,\]
and finally
\[\theta_0\eta=\theta\eta'.\]

\Head{\HeadMark{3-h1225}{VI. — Subdivision of Classes into Subclasses}VI. --- Subdivision of Classes into Subclasses.}
Let \(C\) and \(C'\) be two equivalent cubics. We can pass from \(C\) to \(C'\) by a purely rational transformation \(T\) which, as we are about to see, will generally be quadratic. Let
\[\EqKey{en-eq-1226-1}\frac{\xi}{X}=\frac{\eta}{Y}=\frac{\zeta}{Z} \tag{1}\]
be this transformation, with \(X\), \(Y\), \(Z\) polynomials with rational coefficients. The line \(x=0\) will meet the cubic \(C'\) in three points \(M_1\), \(M_2\), \(M_3\) with arguments \(\gamma_1\), \(\gamma_2\), \(\gamma_3\). Let \(M_1'\), \(M_2'\), \(M_3'\) be the images of these three points under the inverse transformation \(T^{-1}\) of \(T\). These three points will be on the cubic \(C\) and will have arguments
\[\gamma_1-k,\quad \gamma_2-k,\quad \gamma_3-k\quad (\gamma_1+\gamma_2+\gamma_3=0).\]

Through these three points, which will form a rational group on \(C\), and through any two rational points of the plane, I can draw a rational conic that will meet \(C\) in three other points. I will call them \(P_1\), \(P_2\), \(P_3\). They will form a rational group, and their arguments \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\) will be linked by the relation
\[\varepsilon_1+\varepsilon_2+\varepsilon_3=3k.\]

Let \(X_1=0\) be the equation of this conic.

On the other hand, the line \(y=0\) will meet \(C'\) in three points \(N_1\), \(N_2\), \(N_3\). Their images under \(T^{-1}\), which I call \(N_1'\), \(N_2'\), \(N_3'\), will have arguments whose sum is \(-3k\) (for the same reason as for the sum of the arguments of the three points \(M_1'\), \(M_2'\), \(M_3'\)).

It follows that the six points \(N_1'\), \(N_2'\), \(N_3'\), \(P_1\), \(P_2\), \(P_3\) lie on a \NFolio{PO01}{191}single conic, which is rational since these six points form two rational groups. Let \(Y_1=0\) be the equation of this conic.

Finally, the line \(z=0\) will meet \(C'\) in three points whose images under \(T^{-1}\) will lie, together with \(P_1\), \(P_2\), and \(P_3\), on one rational conic, whose equation will be \(Z_1=0\).

The polynomials \(X_1\), \(Y_1\), \(Z_1\) are of degree two and have rational coefficients.

We could show, as in the preceding section, that the doubly periodic functions
\[\frac{XY_1}{YX_1},\quad \frac{XZ_1}{ZX_1}\]
reduce to rational constants that we can take to be 1 without loss of generality. So we can take
\[X=X_1,\quad Y=Y_1,\quad Z=Z_1.\]

So we can always suppose the polynomials \(X\), \(Y\), and \(Z\) are of degree two and are the left-hand sides of the equations of three conics with three common points. It follows that the transformation \(T\) is a quadratic Cremona transformation with base points \(P_1\), \(P_2\), \(P_3\). If we solve equations \Go{en-eq-1226-1}{(1)}, we find
\[\EqKey{en-eq-1234-2}\frac{x}{X_0(\xi,\eta,\zeta)}=\frac{y}{Y_0(\xi,\eta,\zeta)}=\frac{z}{Z_0(\xi,\eta,\zeta)}, \tag{2}\]
where \(X_0\), \(Y_0\), \(Z_0\) are three polynomials of degree two with rational coefficients.

Equations \Go{en-eq-1234-2}{(2)} will define the inverse transformation \(T^{-1}\) of \(T\).

What are the base points of this transformation?

Let \(D\) be any line through \(P_1\). It will meet \(C\) in two other points \(H_1\) and \(H_2\), whose arguments \(u\) and \(v\) must satisfy the relation
\[u+v+\varepsilon_1=0.\]

The images \(H_1'\) and \(H_2'\) of these two points will lie on \(C'\) and will have arguments \(u+k\) and \(v+k\). The image of \(D\) is a conic \NFolio{PO01}{192}that must split into two lines, one the line \(R_2R_3\) and the other the line \(H_1'H_2'\), which must pass through \(R_1\).

Now the line \(H_1'H_2'\) meets \(C'\) in a third point whose argument must be \(\varepsilon_1-2k\). So it stays fixed as the line \(D\) turns around the point \(P_1\). That point can therefore only be \(R_1\).

In short, the three base points of \Go{en-eq-1234-2}{(2)} lie on \(C'\) and have arguments
\[\varepsilon_1-2k,\quad \varepsilon_2-2k,\quad \varepsilon_3-2k.\]

Notice that our Cremona transformation \Go{en-eq-1226-1}{(1)} takes every cubic through the three points \(P_1\), \(P_2\), \(P_3\) to a cubic through the three points \(R_1\), \(R_2\), \(R_3\).

What is the condition for there to be cubics among them that, while of genus 1, are their own images? From what we saw in the preceding section, the six base points must first lie on the same conic. If this condition is met, that conic will be taken to a line, so the images of the three points \(R_1\), \(R_2\), \(R_3\) will be three collinear points \(Q_1\), \(Q_2\), \(Q_3\).

The three points \(Q\) must also be the intersections of opposite sides of the hexagon of points \(P\) and \(R\). If this condition is met, we have seen that the cubics through the nine points \(P\), \(Q\), \(R\) are left unchanged by the transformation.

It follows first that if the cubic \(C\) is equivalent to the cubic \(C'\) in such a way that the arguments of corresponding points differ by \(k\), then on \(C\) there will be infinitely many rational groups of three points whose arguments sum to \(-3k\). These are the points whose images lie on a rational line. There will also be on \(C\) infinitely many rational groups of three points (I will say rational \emph{triplets}, or simply triplets) whose arguments sum to \(3k\), for instance the triplet \(P_1\), \(P_2\), \(P_3\).

Conversely, if there is a triplet \(P_1\), \(P_2\), \(P_3\) whose arguments sum to \(3k\), the cubic \(C\) will be equivalent to a cubic \(C'\) in such a way that the arguments of corresponding points differ by \(k\) up to a third of a period. For since these three points form a rational group, we can draw three \NFolio{PO01}{193}rational conics through them:
\[X=0,\quad Y=0,\quad Z=0.\]

The Cremona transformation
\[\frac{\xi}{X}=\frac{\eta}{Y}=\frac{\zeta}{Z}\]
will then take \(C\) to another cubic \(C'\) satisfying the stated condition.

Now if there is a triplet whose sum is \(3k\), there will be infinitely many whose sum is \(-3k\). For through that triplet we can draw infinitely many rational conics; each will meet the cubic in three other points forming a rational group of sum \(-3k\). We conclude at once that if there is one triplet of sum \(3k\), there are infinitely many.

I now say that if there is a triplet of sum \(3k\) on \(C\), there are infinitely many of sum \(3nk\), where \(n\) is any positive or negative integer. For this, by what precedes, it will be enough to show that if there is a triplet of sum \(3n'k\) and a triplet of sum \(3n''k\), there will also be one of sum \(-3k(n'+n'')\) and therefore one of sum \(3k(n'+n'')\). In fact, consider six points forming two triplets of sums \(3n'k\) and \(3n''k\).

Through these six points and any three rational points of the plane I can draw a cubic that will be rational. This cubic will meet \(C\) in three other points forming a rational group, and the sum of their arguments will be \(-3k(n'+n'')\).

\Right{C. Q. F. D.}
This has the following consequence:

If \(C\) is equivalent to a cubic \(C_1\) in such a way that the arguments of corresponding points on \(C\) and \(C_1\) differ by \(k\), it will also be equivalent to infinitely many other cubics \(C_2\), \(C_3\), \(\ldots\), \(C_n\), \(\ldots\), \(C_{-1}\), \(C_{-2}\), \(C_{-3}\), \(\ldots\); and in such a way that the arguments of corresponding points on \(C\) and \(C_n\) differ by \(nk\).

Another question now arises. By our definitions, two cubics are equivalent or belong to the same \emph{class} if we can pass \NFolio{PO01}{194}from one to the other by a \emph{birational} transformation with rational coefficients. I will say that they belong to the same \emph{subclass} if we can pass from one to the other by a \emph{linear} transformation with rational coefficients (I do not say integer coefficients).

We can then ask whether all the cubics \(C_n\) I have just defined belong to different subclasses. Although we can pass from \(C\) to \(C_n\) by a quadratic transformation so that the arguments of corresponding points differ by \(nk\), that is no reason why we could not also pass from \(C\) to \(C_n\) by a \emph{linear} transformation, and, for example, in such a way that the arguments of corresponding points are equal.

For that to be so it is necessary and sufficient that \(C\) can be taken to itself by a quadratic transformation with difference \(nk\) between the arguments of corresponding points.

Now I say that \(C\) is left unchanged by a rational quadratic transformation taking the point with argument \(u\) to the point with argument \(u+3k\). In other words, I say that the coordinates of the point \(u+3k\) are rational functions of the coordinates of the point \(u\), or, if you prefer, that the coordinates of \(u+3k\) will be rational \emph{after adjoining the coordinates of the point \(u\) to the domain of rationality.}

In fact, let \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\) be the arguments of the points of \(C\) forming a triplet whose sum is \(-3k\). Through the point \(u\) and any rational point of the plane I draw a line that meets \(C\) in two other points with arguments \(v\) and \(w\); we will have
\[u+v+w=0.\]

The two points \(v\) and \(w\) will form a rational pair \emph{after adjoining the coordinates of the point \(u\).}

Through the five points \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\), \(v\), and \(w\) I can draw a conic that will be rational \emph{after adjoining the coordinates of \(u\)}; this conic will meet \(C\) in a sixth point that will be rational after adjoining the coordinates of \(u\).

This will be none other than the point \(u+3k\).

That is what we had to prove.

\NFolio{PO01}{195}So the cubics \(C\) and \(C_3\), or more generally the cubics \(C_n\) and \(C_{n+3}\), belong to the same subclass. Thus \emph{the cubics \(C_n\) fall into at most three subclasses.}

To go further, we must distinguish two cases. The first is when the cubic \(C\) has a rational point. If \(\alpha\) is then the argument of this rational point, and if the cubic \(C\) is left unchanged by a purely rational transformation under which the arguments of corresponding points differ by \(3k\), the point with argument \(\alpha+3k\) will also be rational.

I say that \(C\) will have a triplet whose arguments sum to \(-3k\), so that it will be equivalent to a cubic \(C_1\) with difference \(k\) between the arguments of corresponding points. In fact, through the point \(\alpha\) I draw any rational line. It will meet \(C\) in two points with arguments \(\beta\) and \(\gamma\) forming a rational pair. We will have
\[\alpha+\beta+\gamma=0.\]

Through the two points \(\beta\) and \(\gamma\), the rational point \(\alpha+3k\), and any two rational points of the plane I draw a conic, which is rational. It meets \(C\) in three other points forming a rational triplet whose arguments sum to
\[-\beta-\gamma-(\alpha+3k)=-3k. \quad \text{\Name{c. q. f. d.}}.\]

Now if the cubic \(C\) has a rational point, all its rational points will be given by the formula
\[\alpha+3n\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha),\]
where the cubic is assumed to have rank \(q+1\).

I suppose in addition that none of the quantities
\[3n\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_h(\alpha_h-\alpha)\]
is an aliquot part of a period, but that
\[\alpha_{h+1}-\alpha,\quad \alpha_{h+2}-\alpha,\quad \ldots,\quad \alpha_q-\alpha\]
\NFolio{PO01}{196}are aliquot parts of a period, so that for \(s>h\) the quantity
\[m_s(\alpha_s-\alpha)\]
is a period (\(m_s\) being an integer).

How many subclasses will there be in the class to which \(C\) belongs?

What is the condition for there to be a cubic \(C_k\) equivalent to \(C\) in such a way that the difference of arguments is \(k\)?

The necessary and sufficient condition is that there be a transformation of \(C\) into itself with difference \(3k\) between the arguments; that is, that
\[\EqKey{en-eq-1270-3}3k=3n\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha). \tag{3}\]

Now two values \(k'\) and \(k''\) of \(k\) will give two cubics \(C_{k'}\) and \(C_{k''}\) belonging to the same subclass if
\[\EqKey{en-eq-1271-4}k'-k''=3n\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha)\FnM{en2}. \tag{4}\]\FnT{en2}{This is, in fact, the only case in which we can pass from \(C_{k'}\) to \(C_{k''}\) by a linear transformation \emph{in such a way that the difference between the arguments of corresponding points is constant;} but it may also be possible to pass from one cubic to the other by linear transformations of a different kind, which we will call \emph{improper.} We will return to them later.}

Equation \Go{en-eq-1270-3}{(3)} will give us the values of \(k\). We see that to each value of the right-hand side there correspond nine distinct values of \(k\), differing from one another by \(\frac{1}{3}\) of a period. But it is important to note that these nine values will not give us cubics \(C_k\) in different subclasses. In fact, the argument of a point of \(C_k\) is defined by the condition that the sum of the arguments of three collinear points be zero (or rather a period). But this condition obviously defines the argument only up to \(\frac{1}{3}\) of a period.

Thus to each set of values of the integers
\[n, p_1, p_2, \ldots, p_q\]
there corresponds a cubic \(C_k\). But if two such sets of integers \NFolio{PO01}{197}differ only by multiples of 3, the corresponding cubics belong to the same subclass. If the right-hand side of \Go{en-eq-1270-3}{(3)} or \Go{en-eq-1271-4}{(4)} could never equal an aliquot part of a period, the number of subclasses would then be at most \(3^{q+1}\).

But if, for example, \(m_q(\alpha_q-\alpha)\) were a period and the integer \(m_q\) were not divisible by 3, we could take two sets of integers
\[\begin{aligned} & n', p_1', p_2', \ldots, p_q', \\ & n'', p_1'', p_2'', \ldots, p_q'', \end{aligned}\]
so that each number in the first set is equal to the corresponding number in the second, except for \(p_q'\) and \(p_q''\).

If \(k'\) and \(k''\) are the corresponding values of \(k\), we would then have
\[k'-k''=\frac{p_q'-p_q''}{3}(\alpha_q-\alpha).\]

We can then take
\[\alpha_q-\alpha=\frac{\omega}{m_q},\]
and set
\[p_q'-p_q''=3\mu+m_q\nu\]
(\(\mu\) and \(\nu\) being integers), which gives
\[k'-k''=\frac{\mu\omega}{m_q}+\frac{\nu\omega}{3}=\mu(\alpha_q-\alpha)+\frac{1}{3}\text{ of a period.}\]

So the two cubics \(C_{k'}\) and \(C_{k''}\) will still belong to the same subclass.

Thus, for two cubics to belong to the same subclass, it is enough that the two corresponding systems of integers differ only by multiples of 3, except for those entries in the two systems that correspond to differences \(\alpha_s-\alpha\) that are \(m_s\)th parts of a period, where the integer \(m_s\) is not divisible by 3.

\emph{So if there are \(q'\) numbers \(m_s\) not divisible by \(3\), our class will consist of at most \(3^{q+1-q'}\) subclasses.}

\NFolio{PO01}{198}Consider, for example, the cubic
\[x^3+y^3+z^3=0.\]

By Fermat's theorem, it has only three rational points, namely the three collinear inflection points
\[\begin{aligned} x&=y+z=0, & &\arg 0, \\ y&=x+z=0, & &\arg \frac{\omega}{3}, \\ z&=x+y=0, & &\arg \frac{2\omega}{3}. \end{aligned}\]

There will therefore be at most three distinct subclasses, corresponding to the values of \(k\),
\[k=0,\quad k=\frac{\omega}{9},\quad k=\frac{2\omega}{9}.\]

If we make the transformation
\[\frac{\xi}{x^2-zx+z^2-y^2}=\frac{\eta}{xy}=\frac{\zeta}{y(y+z)},\]
whose base points are the three noncollinear inflection points
\[x=y+z=0,\quad y=x^2-zx+z^2=0,\]
and whose inverse transformation is
\[\frac{x}{\eta(2\zeta-\eta+\xi)}=\frac{y}{\eta^2-\eta\zeta+\zeta^2}=\frac{z}{\zeta^2+\xi\zeta-\eta^2},\]
our cubic is transformed into the following one:
\[\eta^3+\zeta^3+\xi(\zeta^2-2\eta^2+2\eta\zeta)+\xi^2(\eta+\zeta)=0,\]
which belongs to the second subclass. It has three rational points
\[\eta=\zeta=0,\quad \zeta=\xi-\eta=0,\quad \xi=\eta+\zeta=0\]
\NFolio{PO01}{199}corresponding to those of the given cubic. It is easy to check that each of them lies on the tangent to the curve at one of the other two; their arguments, in order, are
\[\frac{\omega}{9},\quad \frac{4\omega}{9},\quad \frac{7\omega}{9}.\]

If we now wanted to construct a cubic equivalent to the given cubic in such a way that the point with argument \(u\) corresponded to the point with argument \(u+\frac{2\omega}{9}\), we would only have to interchange the roles of the letters \(y\) and \(z\) in our transformations. Clearly, we would get the same transformed cubic again.

We therefore have only two subclasses in all, and the number of subclasses falls short of the maximum predicted by the preceding analysis, which would be 3. The reason is that \(C\) can be transformed into itself by one of those improper linear transformations that I mentioned briefly above and will now return to.

Suppose that a cubic \(C\) can be transformed into another cubic \(C'\) by a birational transformation whose coefficients I do not assume to be rational.

Let \(u\) be the argument of a point \(M\) of \(C\), and \(u'\) that of the corresponding point \(M'\) of \(C'\). We can always suppose that these arguments have been defined so that the periods are the same for both cubics.

This being so, it is clear that \(u\) and \(u'\) must be linked by a linear relation
\[u'=su+k,\]
and that this relation must be such that \(u'\) increases by a period when \(u\) increases by a period, and conversely.

This can happen in three ways:

1° If \(s=1\), with no other restriction on the periods. I will then call the transformation \emph{proper.}

2° If \(s=-1\), again with no other restriction on the periods. I will then call it a \emph{general improper transformation.}

\NFolio{PO01}{200}3° If \(s\) and the periods have suitable values. I will then call it a \emph{special improper transformation.}

There are three kinds:

1° \(s=\pm i\), the ratio of the periods \(=i\) (quaternary transf.);

2° \(s=e^{\pm\frac{2i\pi}{3}}\), the ratio of the periods \(=s\) (ternary transf.);

3° \(s=e^{\pm\frac{i\pi}{3}}\), the ratio of the periods \(=s\) (senary transf.).

\noindent For the transformation to be linear, it is necessary and sufficient that three points on a straight line before the transformation still be on a straight line afterward; that is, if
\[u_1+u_2+u_3=0,\]
we must have
\[\begin{gathered} u_1'+u_2'+u_3'=0, \\ u_1'=su_1+k,\quad u_2'=su_2+k,\quad u_3'=su_3+k, \end{gathered}\]
which means that \(k\) must be a third of a period.

The most interesting of these transformations are those that send \(C\) into itself. What conditions must these transformations satisfy to be purely rational, that is, to have rational coefficients?

I will not return to proper transformations. Let us begin with general improper transformations. The necessary and sufficient condition for the transformation \((u, -u+k)\) to be rational, that is, for the coordinates of the point \(-u+k\) to be rational functions of those of the point \(u\), is obviously that the point with argument \(-k\) be rational, since the three points \(u\), \(-u+k\), and \(-k\) are collinear.

Now let \(s=i\), and suppose first that the transformation is linear; we can suppose that \(k=0\). What is the condition for the transformation \((u, iu)\) to be rational?

The double points of this transformation will be given by the equation
\[u=iu+m\omega+n\omega',\]
where \(\omega\) and \(\omega'\) are the periods; but since the ratio of these periods is \NFolio{PO01}{201}equal to \(i\), we can write
\[u=iu+\omega(m+ni) \quad (m\text{ and }n\text{ integers}),\]
which has two distinct solutions
\[u=0,\quad u=\frac{\omega}{2}(1+i).\]
These two points must therefore form a rational pair if the transformation is rational. But since the first is an inflection point and the second is not, both points must be rational. Moreover, if the second of these points is rational, the first necessarily is too, since the tangent at the second passes through the first.

Let \(A\) then be the point \(u=0\), \(B\) the point \(\frac{\omega}{2}(1+i)\), and \(C\) and \(D\) the points \(\frac{\omega}{2}\) and \(i\frac{\omega}{2}\) (so that the three points \(B\), \(C\), \(D\) are collinear). Let \(M\) be any point \(u\) and \(M'\) its image \(iu\). The cross ratio of the four lines \(BA\), \(BC\), \(BM\), \(BM'\), which is constant, would have to be rational if the transformation were rational. Now it is equal to \(i\); so the transformation cannot be rational.

Thus there is no rational linear quaternary transformation of a cubic into itself. Let us turn to ternary transformations.

Let \((u, su)\) be a linear ternary transformation. Since the periods are \(\omega\) and \(s\omega\), the double points of the transformation will be given by the equation
\[u=su+\omega(m+ns),\]
which has three distinct solutions
\[u=0,\quad u=\frac{\omega}{3}(2+s),\quad u=\frac{\omega}{3}(1+2s).\]
These three double points are collinear and are inflection points. They must form a rational group if the transformation is rational, so the line joining them is rational. Let \(D\) be that line.

\NFolio{PO01}{202}Let \(M\) be any point \(u\), and \(M'\) and \(M''\) its two successive images \(su\) and \(s^2u\). These three points are collinear, and all the lines \(MM'M''\) meet at the same point \(A\) (the pole of the line \(D\) with respect to the cubic), which must be rational if the transformation is rational.

This being so, the cross ratio of the point \(A\), the points \(M\), \(M'\), and the intersection of \(MM'\) with \(D\), which is constant, would have to be rational if the transformation were rational. Now it is equal to \(s\).

So there can be no rational linear ternary transformations of a cubic into itself (and consequently no senary transformations either).

In short, \emph{a cubic cannot admit a transformation into itself that is at once special improper, linear, and rational.}

Strictly speaking, the preceding proof is still incomplete, since it applies only when \(k=0\), whereas for a transformation to be linear it is enough that \(k\) be a third of a period. But we will extend the result to arbitrary \(k\), that is, not only to linear transformations in which \(k\) is a third of a period without being zero, but also to arbitrary birational transformations.

Let \((u, iu+k)\) be a quaternary transformation of \(C\) into itself. Its double points will be
\[\frac{k}{2}(1+i),\quad \frac{k+\omega}{2}(1+i),\]
and will form a rational pair. It follows that the point
\[-\left(k+\frac{\omega}{2}\right)(1+i),\]
which is collinear with the first two, will itself be rational. I call these three points \(A\), \(A'\), and \(B\).

The proposed transformation, \emph{applied twice}, is the \NFolio{PO01}{203}general improper transformation \((u, -u+k+ki)\), and if it is rational, the point
\[-k(1+i),\]
which I call \(C\), will itself be rational.

Let \(M\) be any point \(u\) and \(M'\) its image \(iu+k\). The line \(MB\) will meet the cubic at a third point \(M_1\), and the line \(M'B\) will meet the cubic at a third point \(M_1'\), which will be the image of \(M_1\).

The lines \(MB\) and \(M'B\) will therefore form a homographic pencil whose double lines are the line \(AA'B\), which is rational, and the line \(BD\), which joins \(B\) to the two points
\[\frac{k}{2}(1+i)+\frac{\omega}{2},\quad \frac{k}{2}(1+i)+\frac{\omega i}{2},\]
which are images of one another and form a rational pair. This line would also have to be rational.

The constant cross ratio of the four lines \(BA\), \(BD\), \(BM\), \(BM'\) would have to be rational if the transformation were rational. Now it is equal to \(i\); so our transformation cannot be rational.

Consider now a ternary transformation \((u, su+k)\); the three double points of this transformation will have arguments
\[\frac{k}{1-s},\quad \frac{k}{1-s}+\frac{\omega}{3}(2+s),\quad \frac{k}{1-s}+\frac{\omega}{3}(2s+1).\]
The sum of their arguments will be \(k(2+s)\) up to a period, and they will form a rational triplet. Let \(A\), \(A'\), \(A''\) be these three points.

Through this rational triplet I can draw a rational conic, which I call \(K\), and which will meet the cubic in another rational triplet, which I call \(T\). The sum of the arguments of this triplet will be \(-k(2+s)\).

Next let \(M\) be the point \(u\), and \(M'\) and \(M''\) its two successive images, whose arguments are
\[su+k,\quad s^2u+k(1+s).\]
\NFolio{PO01}{204}Since the sum of these three arguments is \(k(2+s)\), the three points \(M\), \(M'\), \(M''\) and the triplet \(T\) will lie on one conic, which I call \(H\).

Let \(D\) be the intersection of \(H\) and \(K\).

We see at once that only one of the conics \(H\) passes through any given point of the cubic. We conclude that these conics pass through four fixed points. Three of these points form the triplet \(T\); the fourth, which I call \(E\), is outside the cubic. Since it is unique, it is rational.

The cross ratio of the four points \(E\), \(D\), \(M\), \(M'\) on the conic \(H\) is constant. If the transformation were rational, it would have to be rational. Now it is equal to \(s\).

So there can be no rational ternary transformations, and consequently no rational senary transformations either.

In short, \emph{a transformation of a cubic into itself cannot be both special improper and rational.}

If a birational transformation \(T\) transforms a cubic \(C\) into another cubic \(C'\), we will write \(u\) for the elliptic argument of a point \(M\) of \(C\) and \(u'\) for that of its image \(M'\) on \(C'\). We can always suppose that
\[du'=du,\]
since if \(du\) is an Abelian differential of the first kind for \(C\), it will also be one for \(C'\). So \(u'\) and \(u\) will differ only by a constant \(k\), and we will have
\[u'=u+k.\]

We will always suppose that \(u'\) is defined so that the sum of the arguments of three collinear points is zero, which defines \(k\) up to \(\frac{1}{3}\) of a period.

Suppose that \(T\) has rational coefficients, and that a second transformation \(T_1\) with rational coefficients sends \(C\) into another cubic \(C_1'\). Let \(M_1'\) be the image of \(M\) on \(C_1'\) and \(u_1'\) its elliptic argument on \(C_1'\). Let
\[u_1'=u+k_1.\]

The two cubics \(C'\) and \(C_1'\) belong to the same class. In what cases will they belong to the same subclass, that is, in \NFolio{PO01}{205}what cases can we pass from \(C_1'\) to \(C'\) by a linear transformation \(L\) with rational coefficients?

Let \(N\) be the image of \(M_1'\) under \(L\). Then \(N\) will lie on \(C'\); let \(v\) be the argument of \(N\) on \(C'\). This time I can no longer say that \(dv=du_1'=du\), because the elliptic arguments of the points of \(C'\) have already been defined, and I have therefore already made the arbitrary choices involved in defining them.

The transformation
\[T^{-1}T_1L\]
is purely rational. It sends \(C'\) into itself and \(M'\) to \(N\): \emph{from what we have just seen, it cannot be special improper.} It will therefore be proper or general improper, that is, we will have
\[v=u'+\varepsilon \quad \text{ or } \quad v=-u'+\varepsilon,\]
where \(\varepsilon\) is a constant.

What values can \(\varepsilon\) take?

1° For proper transformations, these values are
\[\varepsilon=3n\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha).\]

2° For general improper transformations, they are
\[\varepsilon=-(3n+1)\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha)-k\]
(since the point \(-\varepsilon\) must be rational on \(C'\) and, consequently, the point \(-\varepsilon-k\) on \(C\)).

Consider three points on \(C\), and let \(\sum u\) be the sum of their arguments. Consider their images under \(T\) on \(C'\), whose arguments will sum to \(\sum u'\); their images under \(T_1\) on \(C_1'\), whose arguments will sum to \(\sum u_1'\); and finally the images of this last triplet under \(L\). These images will form a triplet on \(C'\), and the sum of their arguments will be \(\sum v\).

Since the transformation \(L\) is linear, if one of the last two triplets is collinear, so must the other be; that is, the two sums \(\sum u_1'\) and \(\sum v\) must vanish at the same time.

\NFolio{PO01}{206}Now we have
\[\sum u_1'=\sum u'+3k_1-3k,\]
and in addition
\[\sum v=\sum u'+3\varepsilon\]
if \(L\) is proper, and
\[\sum v=-\sum u'+3\varepsilon\]
if \(L\) is improper.

So in the first case we will have
\[\sum v-\sum u_1'=3\varepsilon-3k_1+3k,\]
and in the second case
\[\sum v+\sum u_1'=+3\varepsilon+3k_1-3k.\]

Thus in the first case we must have
\[\EqKey{en-eq-1336-4}k_1-k=3n\alpha+p_1(\alpha_1-\alpha)+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha), \tag{4}\]
and in the second
\[\left\{\begin{aligned} k_1-2k=&+(3n+1)\alpha+p_1(\alpha_1-\alpha) \\ &+p_2(\alpha_2-\alpha)+\ldots+p_q(\alpha_q-\alpha), \end{aligned}\right. \tag{4 \emph{bis}}\]
\emph{all up to \(\frac{1}{3}\) of a period.}

The first of these relations is just relation \Go{en-eq-1336-4}{(4)}, which we have already discussed.

Equation \Go{en-eq-1270-3}{(3)} tells us that \(k\) and \(k_1\) must both be of the form
\[\begin{aligned} k&=3n'\alpha+p_1'(\alpha_1-\alpha)+p_2'(\alpha_2-\alpha)+\ldots+p_q'(\alpha_q-\alpha), \\ k_1&=3n''\alpha+p_1''(\alpha_1-\alpha)+p_2''(\alpha_2-\alpha)+\ldots+p_q''(\alpha_q-\alpha), \end{aligned}\]
each of the numbers \(n'\), \(n''\), \(p'\), \(p''\) being \(\frac{1}{3}\) of an integer. We have already seen that relation \Go{en-eq-1336-4}{(4)} holds if the differences
\[n'-n'',\quad p_1'-p_1'',\quad \ldots,\quad p_q'-p_q''\]
\NFolio{PO01}{207}are integers, except for the differences \(p_s'-p_s''\) that correspond to an integer \(m_s\) not divisible by 3.

Now in what case will relation (4 \emph{bis}) hold? The differences
\[n''-2n'-\frac{1}{3},\quad p_1''-2p_1',\quad p_2''-2p_2',\quad \ldots,\quad p_q''-2p_q'\]
must be integers.

Notice that we can always suppose that \(\alpha=0\). For if we take
\[k=-\alpha \quad \left(n'=\frac{-1}{3}, p_s'=0\right),\]
then to the point \(\alpha\) of \(C\) there will correspond the point \(\alpha+k=0\) of \(C'\). In other words, if a cubic has a rational point, there will be an equivalent cubic with a rational inflection point.

Let us therefore suppose that \(\alpha=0\), so that we need not consider the values of \(n'\) and \(n''\). The number \(p_h\) can then take two distinct values, 0 and \(\frac{1}{3}\); the values 1 and 0, for example, are not distinct, because their difference is an integer. The values \(\frac{1}{3}\) and \(\frac{2}{3}\) are not distinct either, because the difference
\[p''-2p'=\frac{2}{3}-2\left(\frac{1}{3}\right)\]
is an integer.

\emph{It follows that if \(\alpha\) is zero and there are \(q'\) integers \(m_s\) not divisible by \(3\), the class will contain \(2^{q-q'}\) subclasses.}

It remains to examine the case in which the cubic \(C\) has no rational point.

The cubic \(C\) will then have no rational improper transformation into itself, but it may admit rational proper transformations into itself.

These transformations \((u, u+k)\) will be covered by a formula
\[\EqKey{en-eq-1345-5}k=p_1\beta_1+p_2\beta_2+\ldots+p_q\beta_q, \tag{5}\]
where the \(\beta\) are given constants and the \(p\) are arbitrary integers.

If \(C\) is equivalent to another cubic \(C'\) in such a way that the \NFolio{PO01}{208}point \(u\) has as its image on \(C'\) the point \(u+k'\), this means that there are infinitely many rational triplets on \(C\) whose arguments sum to \(-3k'\). Let \(T\) be one of these triplets.

Next let us cut \(C\) by any rational line. The three points of intersection \(u_1\), \(u_2\), \(u_3\) will form a rational triplet.

Through \(T\), through \(u_1\), and through any rational point \(A\) of the plane, I draw a conic \(K_1\). Similarly, let \(K_2\) be the conic \(Tu_2A\) and \(K_3\) the conic \(Tu_3A\). None of the conics \(K_1\), \(K_2\), \(K_3\) will be rational by itself, but \emph{taken together} they will be rational, so that the product of the left-hand sides of their equations will be a polynomial with rational coefficients.

\(K_1\) will meet \(C\) at two other points \(v_1\) and \(v_1'\); \(K_2\) and \(K_3\) will meet \(C\) in two other pairs of points, \(v_2\) and \(v_2'\), \(v_3\) and \(v_3'\). These six points \(v\) and \(v'\) will form a rational group, and the three lines \(v_1v_1'\), \(v_2v_2'\), \(v_3v_3'\) together will form a rational cubic, even though none of the three lines is rational by itself.

The line \(v_1v_1'\) meets \(C\) at a third point \(u_1-3k'\). The line \(v_2v_2'\) meets \(C\) at the point \(u_2-3k'\); the line \(v_3v_3'\) meets \(C\) at the point \(u_3-3k'\). These three points form a rational triplet.

If we join the three points of one rational triplet to the three points of another, we get nine lines that meet \(C\) in nine points forming a rational group. If we do this with the two rational triplets
\[(u_1, u_2, u_3),\quad (u_1-3k', u_2-3k', u_3-3k'),\]
six of these nine points coincide in pairs, so that our group of nine points splits into a simple rational triplet and a double rational triplet \((u_1+3k', u_2+3k', u_3+3k')\). (For a polynomial of degree nine with rational coefficients and three double roots and three simple roots is the product of a polynomial of degree three with rational coefficients and the square of another polynomial of degree three with rational coefficients.)

This being so, we can, as in § V, construct a rational Cremona transformation whose base points will be \(u_1+3k'\), \(u_2+3k'\), \(u_3+3k'\), with \(u_1-3k'\), \(u_2-3k'\), \(u_3-3k'\) as the base points of the inverse transformation, and which sends \(C\) into itself.

\NFolio{PO01}{209}By formula \Go{en-eq-1345-5}{(5)} we must therefore have
\[3k'=p_1\beta_1+\ldots+p_q\beta_q.\]

Can the integers \(p_1\), \(\ldots\), \(p_q\) take arbitrary values? That is not certain. All I can say is that if these numbers can take the values \(p_h'\) and the values \(p_h''\), they can also take the values \(p_h'+p_h''\), since the existence of two triplets whose arguments sum to \(-3k'\) and \(-3k''\) implies the existence of another triplet whose arguments sum to \(-3k'-3k''\).

We can therefore give the numbers \(p\) all values compatible with a certain number of linear relations with integer coefficients.

Clearly, we can replace the \(\beta\) by linear combinations of the \(\beta\) with integer coefficients whose determinant is 1. We can then choose these linear combinations so that some of the numbers \(p\) can take arbitrary values, while the others must be zero. If one of the quantities \(\beta_s\) is equal to a period divided by \(m_s\), where the integer \(m_s\) is not divisible by 3, we can give \(p_s\) an arbitrary value while keeping the other \(p\) zero. The necessary and sufficient condition for two equivalent cubics (corresponding to two systems \(p_h'\) and \(p_h''\) of integers \(p\)) to belong to the same subclass is that
\[p_h'\equiv p_h'' \quad \ModB{\mon{3}},\]
except for the integers \(p_s\) corresponding to quantities \(\beta_s\) equal to a period divided by \(m_s\), where the integer \(m_s\) is not divisible by 3.

\emph{The number of subclasses is then a power of \(3\).}

If a cubic has rational points given by the formula
\[\EqKey{en-eq-1358-6}\alpha+3n\alpha+\sum p_s(\alpha-\alpha_s), \tag{6}\]
we have just seen that for rational triplets the sum of the \NFolio{PO01}{210}arguments is given by the formula
\[\EqKey{en-eq-1358-7}3n\alpha+\sum p_s(\alpha-\alpha_s). \tag{7}\]
I would add that for rational pairs the sum of the arguments will be given by the formula
\[\EqKey{en-eq-1358-8}2\alpha+3n\alpha+\sum p_s(\alpha-\alpha_s), \tag{8}\]
for the line joining the two points of a rational pair must meet the cubic at a third point that is rational, and conversely, every rational line through a rational point will pass through a rational pair.

More generally, I say that the sum of the arguments of a rational group of \(K\) points is given by formula \Go{en-eq-1358-6}{(6)}, \Go{en-eq-1358-7}{(7)}, or \Go{en-eq-1358-8}{(8)} according as \(K\) is congruent to 1, 0, or 2 for the modulus 3.

For if, for example, \(K=3j+2\), I can find, in infinitely many ways, \(j\) rational triplets satisfying formula \Go{en-eq-1358-7}{(7)} and a rational pair satisfying formula \Go{en-eq-1358-8}{(8)}; taken together, these points will form a rational group of \(K\) points satisfying formula \Go{en-eq-1358-8}{(8)}.

Conversely, if we have a rational group of
\[K=3j+\varepsilon \quad (\varepsilon=1, 2\text{ or }0)\]
points, I say that the sum of the arguments will be given by the formula
\[\varepsilon\alpha+3n\alpha+\sum p_s(\alpha-\alpha_s).\]

For through these \(K\) points I can draw a rational curve of order \(j+1\). It will also meet the cubic at \(3-\varepsilon\) points, which will form a rational group whose arguments must sum to an expression of the form
\[-\varepsilon\alpha-3n\alpha+\sum p_s(\alpha-\alpha_s).\]

Now the sum of the arguments of the \(3j+3=K+(3-\varepsilon)\) points of intersection must be zero.

\NFolio{PO01}{211}\Head{\HeadMark{3-h1364}{VII. — Extension of the Domain of Rationality}VII. --- Extension of the Domain of Rationality.}
We can obviously repeat the same reasoning, counting as rational not only rational quantities in the strict sense but also all quantities rational in a given algebraic field; in other words, by \emph{adjoining} to the domain of rationality the algebraic numbers that form the basis of this field.

Nothing in our results will change except what depends on the \emph{reality} of the rational numbers. For instance, we will no longer be able to apply what I said in Section III about the two branches a cubic can have, about the distribution of rational points on the two branches, and about what this implies for the classification of cubics.

On the other hand, we will no longer always be able to say that a cubic cannot admit a rational special improper transformation into itself. But these are only points of detail, and the essential results will still hold.

These results become more important. For example, in their original form our theorems did not apply to the cubic
\[x^3+y^3+z^3=0,\]
since it has only three rational points, which we can see at once. Once a certain algebraic field has been adjoined to the domain of rationality, this will no longer be so, since the cubic may have infinitely many rational points belonging to that field.

Notice that two cubics that are not equivalent before one or more algebraic numbers are adjoined may become equivalent afterward. On the other hand, if they are equivalent before the adjunction, they will be equivalent \emph{a fortiori} afterward.

It may also happen that two equivalent cubics do not belong to the same subclass before the adjunction and do belong to the same subclass afterward.

In any case, these considerations may serve as the basis for new criteria for classifying cubics.

\NFolio{PO01}{212}Let \(k\), for example, be an arbitrary constant, and consider the transformation \((u, u+k)\) of the cubic into itself. This transformation will not generally be rational, but it will become rational after we adjoin a suitably chosen algebraic field. This field will depend on the cubic chosen and on the quantity \(k\). But for a given quantity \(k\) it will be the same for all cubics in the same class.

This then gives us another element in the classification of cubics.

\Head{\HeadMark{3-h1374}{VIII. — Derived Cubics}VIII. --- Derived Cubics.}
Suppose first that a cubic has three collinear rational inflection points.

Its equation can be put in the form
\[A^3=XYZ, \tag{1}\]
where \(A\), \(X\), \(Y\), and \(Z\) are polynomials of the first degree in \(x\), \(y\), and \(z\) with integer coefficients. Suppose that the cubic has a rational point besides its three inflection points, and let \(A_0\), \(X_0\), \(Y_0\), \(Z_0\) be the results of substituting in \(X\), \(Y\), and \(Z\) the coordinates \(x_0\), \(y_0\), \(z_0\) of this point. We can always suppose that these coordinates are relatively prime integers, so that \(A_0\), \(X_0\), \(Y_0\), and \(Z_0\) will also be integers.

Let \(p\) be a number that divides both \(X_0\) and \(Y_0\); it must also divide \(A_0\). Since the numbers \(x_0\), \(y_0\), \(z_0\) are relatively prime, \(p\) must divide the determinant \(\Delta''\) of the three linear functions \(A\), \(X\), \(Y\), for it obviously divides \(\Delta''x_0\), \(\Delta''y_0\), and \(\Delta''z_0\).

So \(X_0\) and \(Y_0\) can have no common factors except those dividing \(\Delta''\). Similarly, \(Y_0\) and \(Z_0\) can have no common factors except those dividing \(\Delta\), the determinant of \(A\), \(Y\), \(Z\); while \(X_0\) and \(Z_0\) can have no common factors except those dividing \(\Delta'\), the determinant of \(A\), \(X\), \(Z\).

Let \(\delta\) be the greatest common divisor of \(X_0\), \(Y_0\), \(Z_0\); let \(\alpha\) be that of \(\frac{Y_0}{\delta}\) \NFolio{PO01}{213}and \(\frac{Z_0}{\delta}\); \(\beta\) that of \(\frac{X_0}{\delta}\) and \(\frac{Z_0}{\delta}\); and \(\gamma\) that of \(\frac{X_0}{\delta}\) and \(\frac{Y_0}{\delta}\). Then \(\alpha\), \(\beta\), and \(\gamma\) will be pairwise relatively prime. \(X_0\) will be divisible by \(\beta\gamma\delta\), \(Y_0\) by \(\alpha\gamma\delta\), and \(Z_0\) by \(\alpha\beta\delta\). Let
\[X_0=a\beta\gamma\delta,\quad Y_0=b\alpha\gamma\delta,\quad Z_0=c\alpha\beta\delta.\]

We see that \(b\alpha\) is relatively prime to \(a\beta\), \(c\beta\) to \(b\gamma\), and \(a\gamma\) to \(c\alpha\). Consequently, the numbers \(a\), \(b\), \(c\) are pairwise relatively prime; \(a\) is relatively prime to \(\alpha\), \(b\) to \(\beta\), and \(c\) to \(\gamma\).

We then have
\[A_0^3=abc(\alpha\beta\gamma)^2\delta^3.\]

Let \(\mu_1\) be the greatest common divisor of \(a\) and \(\alpha\beta\gamma\); let \(\mu_2\) be that of \(b\) and \(\alpha\beta\gamma\), and \(\mu_3\) that of \(c\) and \(\alpha\beta\gamma\). Since \(a\), \(b\), \(c\) are pairwise relatively prime, so are \(\mu_1\), \(\mu_2\), \(\mu_3\) on the one hand, and \(\frac{a}{\mu_1}\), \(\frac{b}{\mu_2}\), \(\frac{c}{\mu_3}\) on the other. It follows first that \(\alpha\beta\gamma\) is divisible by \(\mu_1\mu_2\mu_3\), so that we can write
\[A_0^3=\delta^3(\mu_1\mu_2\mu_3)^3\left(\frac{\alpha\beta\gamma}{\mu_1\mu_2\mu_3}\right)^2\frac{a}{\mu_1}\frac{b}{\mu_2}\frac{c}{\mu_3}.\]

The product
\[\left(\frac{\alpha\beta\gamma}{\mu_1\mu_2\mu_3}\right)^2\frac{a}{\mu_1}\frac{b}{\mu_2}\frac{c}{\mu_3}\]
is therefore a perfect cube, and since its factors are pairwise relatively prime, each of the factors
\[\frac{\alpha\beta\gamma}{\mu_1\mu_2\mu_3},\quad \frac{a}{\mu_1},\quad \frac{b}{\mu_2},\quad \frac{c}{\mu_3}\]
must be a perfect cube.

Let
\[\omega^3,\quad \xi_0^3,\quad \eta_0^3,\quad \zeta_0^3\]
be these four cubes. We then have
\[\begin{gathered} X_0=\xi_0^3\mu_1\beta\gamma\delta,\quad Y_0=\eta_0^3\mu_2\alpha\gamma\delta,\quad Z_0=\zeta_0^3\mu_3\alpha\beta\delta, \\ A_0=\delta\mu_1\mu_2\mu_3\omega^2\xi_0\eta_0\zeta_0, \end{gathered}\]
\NFolio{PO01}{214}which I can write as
\[X_0=h_1\xi_0^3,\quad Y_0=h_2\eta_0^3,\quad Z_0=h_3\zeta_0^3,\quad A_0=k\xi_0\eta_0\zeta_0,\]
where the coefficients \(h\) and \(k\) are integers. Notice that these integers are bounded.

Indeed, \(\alpha\), \(\beta\), \(\gamma\) must divide the given integers \(\Delta\), \(\Delta'\), \(\Delta''\), in that order. The integer \(\delta\) must divide all three determinants, and \(\mu_1\), \(\mu_2\), \(\mu_3\) must divide \(\alpha\beta\gamma\).

So all these integers are bounded, as are the integers
\[\omega,\quad h_1,\quad h_2,\quad h_3,\quad k. \quad \text{\Name{c. q. f. d.}}.\]

Thus there are only finitely many possibilities to consider for these coefficients.

Let us then set
\[X=h_1\xi^3,\quad Y=h_2\eta^3,\quad Z=h_3\zeta^3,\quad A=k\xi\eta\zeta\]
and eliminate \(x\), \(y\), \(z\) from these four equations. We will have a homogeneous linear relation with integer coefficients among \(\xi^3\), \(\eta^3\), \(\zeta^3\), and \(\xi\eta\zeta\). This is the equation of a rational cubic \(C'\) on which the point \(\xi\), \(\eta\), \(\zeta\) must lie. I will say that \(C'\) is a cubic \emph{derived} from \(C\).

By what precedes, \(C\) will have only finitely many derived cubics, since there are only finitely many possibilities for the integers \(h\) and \(k\).

The point \(\xi_0\), \(\eta_0\), \(\zeta_0\) will be a rational point of \(C'\).

We see that to each rational point of \(C\) there corresponds a rational point of one of its derived cubics. So if \(C\) has infinitely many rational points, the same will be true of at least one of its derived cubics.

Let us see how the two cubics \(C\) and \(C'\) are related.

To each point of \(C'\) there corresponds just one point of \(C\); to each point of \(C\) there will correspond three values of the ratios \(\frac{\zeta}{\xi}\), \(\frac{\eta}{\xi}\) and consequently three points of \(C'\). These three points will have coordinates
\[\xi, \eta, \zeta;\quad \alpha\xi, \alpha^2\eta, \zeta;\quad \alpha^2\xi, \alpha\eta, \zeta,\]
\NFolio{PO01}{215}where \(\alpha\) is a cube root of unity. Let \(M_1\), \(M_2\), \(M_3\) be these three points, and \(u_1\), \(u_2\), \(u_3\) their arguments.

Consider in particular the three inflection points of \(C\) given by the equations
\[X=A=0,\quad Y=A=0,\quad Z=A=0,\]
which have arguments 0, \(\frac{\omega}{3}\), \(\frac{2\omega}{3}\), and which I call \(J_1\), \(J_2\), \(J_3\).

To these three points there will correspond on \(C'\) the nine inflection points lying on the three lines \(\xi=0\), \(\eta=0\), \(\zeta=0\), whose arguments will be
\[\frac{m\omega_1+n\omega_1'}{3},\]
where \(\omega_1\) and \(\omega_1'\) are the periods for \(C'\), and \(m\) and \(n\) are integers.

The curve \(C'\) is unchanged when we replace \(\xi\), \(\eta\), \(\zeta\) by \(\alpha\xi\), \(\alpha^2\eta\), \(\zeta\). This cannot be an improper transformation, for an improper transformation has double points on the cubic itself, whereas the three double points of this transformation are \(\xi=\eta=0\), \(\xi=\zeta=0\), \(\eta=\zeta=0\) and do not lie on the cubic. It is therefore a transformation of the form \((u, u+k)\), and since we return to the original point after three transformations, \(k\) must be \(\frac{1}{3}\) of a period.

If \(u\) is the argument of a point of \(C'\) and \(v\) the argument of the corresponding point of \(C\), then \(v\) will be a single-valued function of \(u\), for if \(u\) traces a small contour in its plane, \(v\) returns to its original value. Similarly, if \(v\) traces a small contour in its plane, the three values of \(\xi\), \(\eta\), \(\zeta\), and consequently the three values of \(u\), cannot be interchanged, since the double points \(\xi=\eta=0\), \(\xi=\zeta=0\), \(\eta=\zeta=0\) (at which two of the three systems of values of \(\xi\), \(\eta\), \(\zeta\) would coincide) do not belong to the cubic \(C'\). Thus \(u\) is a single-valued function of \(v\), and since \(v\) is finite when \(u\) is finite, and conversely, there must be a linear relation between \(u\) and \(v\).

When \(u\) increases by \(k\) or by a period, \(v\) must increase by a period, and conversely, when \(v\) increases by a period, \(u\) must increase by \(k\) or by a period.

\NFolio{PO01}{216}Let 0, \(\frac{\omega_1'}{3}\), \(\frac{2\omega_1'}{3}\) be the arguments of the three inflection points \(\xi=0\); \(\frac{\omega_1}{3}\), \(\frac{\omega_1+\omega_1'}{3}\), \(\frac{\omega_1+2\omega_1'}{3}\) those of the three inflection points \(\eta=0\); and \(\frac{2\omega_1}{3}\), \(\frac{2\omega_1+\omega_1'}{3}\), \(\frac{2\omega_1+2\omega_1'}{3}\) those of the three inflection points \(\zeta=0\). I see at once that
\[k=\frac{\omega_1'}{3},\]
since the transformation \((u, u+k)\) takes the three points \(\xi=0\) into one another. Let
\[v=au+b.\]

From what we have just seen, \(a\omega_1\) and \(\frac{a\omega_1'}{3}\) must be linear combinations of \(\omega\) and \(\omega'\) with integer coefficients, and conversely, so that we will have
\[\begin{aligned} a\omega_1&=m\omega+n\omega', \\ a\frac{\omega_1'}{3}&=m_1\omega+n_1\omega', \end{aligned}\]
where \(m\), \(n\), \(m_1\), \(n_1\) are integers such that \(mn_1-nm_1=1\).

We can always suppose that \(a=1\), for the periods of \(C\) (or of \(C'\)) are defined only up to a constant factor.

For \(u=0\), \(\frac{\omega_1'}{3}\), \(\frac{2\omega_1'}{3}\), we must have
\[v=0, \quad \text{up to a period.}\]

For \(u=\frac{\omega_1}{3}\), \(\frac{\omega_1+\omega_1'}{3}\), \(\frac{\omega_1+2\omega_1'}{3}\), we must have
\[v=\frac{\omega}{3}, \quad \text{up to a period.}\]

For \(u=\frac{2\omega_1}{3}\), \(\frac{2\omega_1+\omega_1'}{3}\), \(\frac{2\omega_1+2\omega_1'}{3}\), we must have
\[v=\frac{2\omega}{3}, \quad \text{up to a period.}\]

\NFolio{PO01}{217}We conclude first that \(b\) must be equal to a period and that we can therefore suppose this constant to be zero without loss of generality. Next, \(\frac{\omega}{3}\) is equal to \(\frac{\omega_1}{3}\) up to a period of \(C\), or, what amounts to the same thing, \(\frac{\omega}{3}\) is a third of a period of \(C'\). We can always call this period \(\omega_1\), so that we will have \(\omega=\omega_1\).

Finally, \(k=\frac{\omega_1'}{3}\) must be a period of \(C\) forming a primitive system with \(\omega\). I call it \(\omega'\); so in the end we have
\[v=u,\quad \omega=\omega_1,\quad \omega'=\frac{\omega_1'}{3}.\]

Thus the elliptic functions for \(C'\) are derived from those for \(C\) by a transformation of the third order.

All these results apply only when three inflection points of \(C\) are rational. Let us try to generalize them.

To do so, we need only adjoin to the domain of rationality the coordinates of three collinear inflection points. The equation of the cubic will take the form
\[XYZ=A^3, \tag{1 \emph{bis}}\]
where \(X\), \(Y\), \(Z\), \(A\) are polynomials of the first degree whose coefficients are integers of the algebraic field formed by this adjunction.

Consider a rational point of our cubic (either rational in the strict sense or made rational by the adjunction). Let \(x_0\), \(y_0\), \(z_0\) be the coordinates of this point. We can suppose that they are integers of the algebraic field.

But here we meet a first difficulty: are we entitled to suppose that these algebraic integers are relatively prime? It goes without saying that all these terms, \emph{relatively prime algebraic integers,} \emph{divisibility,} and so on, must be understood in the sense of ideal theory.

\NFolio{PO01}{218}If the numbers \(x_0\), \(y_0\), \(z_0\) have a common divisor that is an actual algebraic number, that is, a principal ideal, we can cancel this common factor without changing the ratios of the three quantities. But if \(x_0\), \(y_0\), \(z_0\) have a nonprincipal ideal as a common divisor, we cannot divide by it, because the quotients would no longer be actual algebraic numbers.

Let \(J\) then be the greatest common divisor of \(x_0\), \(y_0\), \(z_0\), and let \(J'\) be an ideal in the same class. There are always two actual algebraic integers \(E\) and \(E'\) such that
\[EJ=E'J'.\]

Then \(x_0E\), \(y_0E\), \(z_0E\) will have greatest common divisor \(EJ=E'J'\), and
\[\frac{x_0E}{E'},\quad \frac{y_0E}{E'},\quad \frac{z_0E}{E'}\]
will be three actual algebraic integers whose greatest common divisor is \(J'\).

So we can always replace the three algebraic integers whose greatest common divisor was \(J\) by three others whose greatest common divisor will be \(J'\).

Since there are only finitely many classes of ideals, we can choose finitely many ideals \(J'\), which I will call \emph{representative ideals,} so that there is one and only one in each class.

We cannot always suppose that \(x_0\), \(y_0\), \(z_0\) are relatively prime, but we can suppose that their greatest common divisor is a representative ideal.

I would add that if \(x_0\), \(y_0\), \(z_0\) are \emph{ordinary rational integers,} we can suppose that they are relatively prime, since the greatest common divisor of two or more ordinary rational integers is an ordinary rational integer.

Let \(A_0\), \(X_0\), \(Y_0\), \(Z_0\) be the result of substituting \(x_0\), \(y_0\), \(z_0\) in \(A\), \(X\), \(Y\), \(Z\).

If I again write \(\Delta\), \(\Delta'\), \(\Delta''\) for the three determinants of the four linear functions \(A\), \(X\), \(Y\), \(Z\), the greatest common divisor of \(X_0\) and \(Y_0\) will divide \(\Delta''J\), where \(J\) is the greatest common divisor of \(x_0\), \(y_0\), \(z_0\). So once again there are only finitely many possibilities for this greatest \NFolio{PO01}{219}common divisor; the same will be true of the greatest common divisor of \(X_0\) and \(Z_0\) or of \(Y_0\) and \(Z_0\).

Thus there will be only finitely many possibilities for the greatest common divisors of \(X_0\), \(Y_0\), \(Z_0\) (which I call \(\delta\)), of \(\frac{Y_0}{\delta}\) and \(\frac{Z_0}{\delta}\), of \(\frac{X_0}{\delta}\) and \(\frac{Z_0}{\delta}\), and of \(\frac{X_0}{\delta}\) and \(\frac{Y_0}{\delta}\) (which I call \(\alpha\), \(\beta\), \(\gamma\)). These divisors \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are ideals of the algebraic field in question.

I will again have
\[X_0=a\beta\gamma\delta,\quad Y_0=b\alpha\gamma\delta,\quad Z_0=c\alpha\beta\delta,\]
where \(a\), \(b\), \(c\) are ideals of the field. The ideals \(a\), \(b\), \(c\) are pairwise relatively prime; \(a\) is relatively prime to \(\alpha\), \(b\) to \(\beta\), and \(c\) to \(\gamma\), and we have
\[A_0^3=abc(\alpha\beta\gamma)^2\delta^3.\]

It follows from this equality that if we define \(\mu_1\), \(\mu_2\), \(\mu_3\) as above, the expressions
\[\frac{\alpha\beta\gamma}{\mu_1\mu_2\mu_3},\quad \frac{a}{\mu_1},\quad \frac{b}{\mu_2},\quad \frac{c}{\mu_3}\]
will be perfect cubes. By this I do not mean that they are cubes of actual algebraic integers, but that they are cubes of ideals of the field.

Let \(\lambda_1\), \(\lambda_2\), \(\lambda_3\) then be the representative ideals in the same classes as
\[\sqrt[3]{\frac{a}{\mu_1}},\quad \sqrt[3]{\frac{b}{\mu_2}},\quad \sqrt[3]{\frac{c}{\mu_3}}.\]
Since the number of classes is finite, there are only finitely many possibilities for the ideals \(\lambda\).

We can then set
\[\sqrt[3]{\frac{a}{\mu_1}}=\lambda_1\xi_0,\quad \sqrt[3]{\frac{b}{\mu_2}}=\lambda_2\eta_0,\quad \sqrt[3]{\frac{c}{\mu_3}}=\lambda_3\zeta_0,\]
and \(\xi_0\), \(\eta_0\), \(\zeta_0\) will be \emph{rational} numbers (which may not be integers) of the algebraic field in question.

\NFolio{PO01}{220}We then have
\[X_0=h_1\xi_0^3,\quad Y_0=h_2\eta_0^3,\quad Z_0=h_3\zeta_0^3,\quad A_0=k\xi_0\eta_0\zeta_0,\]
where
\[\begin{gathered} h_1=\lambda_1^3\mu_1\beta\gamma\delta,\quad h_2=\lambda_2^3\mu_2\alpha\gamma\delta,\quad h_3=\lambda_3^3\mu_3\alpha\beta\delta, \\ k=\delta\mu_1\mu_2\mu_3\lambda_1\lambda_2\lambda_3\sqrt[3]{\left(\frac{\alpha\beta\gamma}{\mu_1\mu_2\mu_3}\right)^2}, \end{gathered}\]
and where the \(h\) and \(k\) will be integers of the field for which there are only finitely many possibilities, since there are only finitely many possibilities for the ideals \(\delta\), \(\alpha\), \(\beta\), \(\gamma\), \(\mu\), \(\lambda\).

If the point \(x_0\), \(y_0\), \(z_0\) lies on the cubic \(C\), the point \(\xi_0\), \(\eta_0\), \(\zeta_0\) will lie on a cubic \(C'\) that I will again call \emph{derived from} \(C\).

Our theorems obviously still hold.

A cubic \(C\) has only finitely many derived cubics, since there are only finitely many possibilities for the coefficients \(h\) and \(k\).

To every rational point of \(C\) there corresponds a rational point on one of its derived cubics, so that if \(C\) has infinitely many rational points, the same must be true of at least one of its derived cubics.

The elliptic functions for the derived cubic are derived from those for the cubic \(C\) by a transformation of the third order.

Sometimes we can draw conclusions from this whose statements involve only ordinary integers. This happens, for example, if one of the three inflection points is rational in the ordinary sense.

If the point \(X=A=0\), which I call \(M\), is rational in the ordinary sense, four lines will pass through \(M\), each containing two other inflection points. Let these four lines be
\[A_1=0,\quad A_2=0,\quad A_3=0,\quad A_4=0.\]
If we adjoin the coefficients of \(A_1\) to the domain of rationality, we will define a certain algebraic field \(K_1\).

Now let \(Y_1=0\), \(Z_1=0\) be the two inflectional tangents at the points where the cubic meets \(A_1=0\).

Let us adjoin to the domain of rationality the coordinates of the two corresponding inflection points. We will define a new \NFolio{PO01}{221}algebraic field \(K_1'\) that contains \(K_1\), and we can suppose that the equation of the cubic is written
\[XY_1Z_1=A_1^3,\]
with the coefficients of \(X\) ordinary integers, those of \(Y_1\) and \(Z_1\) integers of the field \(K_1'\), and those of \(A_1\) integers of the field \(K_1\).

If \(x_0\), \(y_0\), \(z_0\) is a point of the cubic \(C\) that is rational in the ordinary sense, and \(x_0\), \(y_0\), \(z_0\) are relatively prime integers; if \(X_0\), \(Y_1^0\), \(Z_1^0\), \(A_1^0\) are the results of substituting \(x_0\), \(y_0\), \(z_0\); then by what precedes we will have
\[X_0=h_1\xi_0^3,\quad Y_1^0=h_2\eta_0^3,\quad Z_1^0=h_3\zeta_0^3,\quad A_1^0=k\xi_0\eta_0\zeta_0.\]
The quantities on the right-hand sides of these equations are rational in the field \(K_1'\). But we must observe that if we exchange the two inflection points \(Y_1=0\), \(Z_1=0\), every quantity rational in the field \(K_1'\) will be sent to another quantity rational in the same field, which we will call its \emph{conjugate;} every symmetric rational function of two conjugate quantities will be a quantity rational in the field \(K_1\).

We conclude that \(h_1\), \(\xi_0\), and \(k\) are quantities rational in the field \(K_1\), while \(h_2\) and \(h_3\), and \(\eta_0\) and \(\zeta_0\), are conjugate pairs.

This being so, if we permute the four lines \(A_1\), \(A_2\), \(A_3\), \(A_4\), the field \(K_1\) will be sent to one of the three conjugate fields \(K_2\), \(K_3\), \(K_4\).

Let \(h_{1\cdot 2}\), \(h_{1\cdot 3}\), \(h_{1\cdot 4}\) be the quantities derived from \(h_1\) when we replace the field \(K_1\) by one of the conjugate fields \(K_2\), \(K_3\), \(K_4\). They will be algebraic integers of these three fields, just as \(h_1\) was an algebraic integer of \(K_1\).

Similarly, let \(\xi_{0\cdot 2}\), \(\xi_{0\cdot 3}\), \(\xi_{0\cdot 4}\) be the quantities derived from \(\xi_0\) in the same way. They will be quantities rational in the three fields \(K_2\), \(K_3\), \(K_4\), just as \(\xi_0\) was a quantity rational in the field \(K_1\).

There will be only finitely many possibilities for the algebraic integers \(h_{1\cdot 2}\), \(h_{1\cdot 3}\), \(h_{1\cdot 4}\).

Since \(X_0\) is an ordinary integer, we will have
\[X_0=h_1\xi_0^3,\quad X_0=h_{1\cdot 2}\xi_{0\cdot 2}^3,\quad X_0=h_{1\cdot 3}\xi_{0\cdot 3}^3,\quad X_0=h_{1\cdot 4}\xi_{0\cdot 4}^3,\]
\NFolio{PO01}{222}the last three equalities following from the first when we pass from the field \(K_1\) to one of the conjugate fields. So if we set
\[h_1h_{1\cdot 2}h_{1\cdot 3}h_{1\cdot 4}=H,\quad \xi_0\xi_{0\cdot 2}\xi_{0\cdot 3}\xi_{0\cdot 4}=U,\]
we will have
\[X_0^4=HU^3,\]
or
\[X_0=H\left(\frac{U}{X_0}\right)^3.\]
\(H\) is an ordinary integer, since \(h_1\), \(h_{1\cdot 2}\), \(h_{1\cdot 3}\), \(h_{1\cdot 4}\) are conjugate. Likewise, \(U\) is an ordinary rational quantity.

Since there are only finitely many possibilities for the integer \(H\), we must conclude that \(X_0\) is equal to a perfect cube multiplied by a bounded integer.

This statement assumes that the integers \(x_0\), \(y_0\), \(z_0\) are relatively prime. If we drop this restriction, we will have to say that \(X_0\) is equal to a perfect cube multiplied by the greatest common divisor of \(x_0\), \(y_0\), and \(z_0\) and by a bounded integer. We will better appreciate how general this statement is if we remember that a cubic with a rational point is always equivalent to a cubic with a rational inflection point.

To generalize our results, we can also try to put the equation of the cubic in the form
\[X_1X_2\ldots X_p=Y^n, \tag{1 \emph{ter}}\]
where \(X_1\), \(X_2\), \(\ldots\), \(X_p\), \(Y\) are polynomials with integer coefficients. I first impose the condition that no two of the curves
\[X_i=0,\quad X_k=0\]
have a common point on the cubic.

Let
\[u_i^{(1)},\quad u_i^{(2)},\quad \ldots,\quad u_i^{(q)}\]
then be the arguments of the points where the cubic meets \(X_i=0\), and
\[v_1,\quad v_2,\quad \ldots,\quad v_m\]
\NFolio{PO01}{223}the arguments of the points where the cubic meets \(Y=0\).

Up to periods, we will have
\[\sum u_i=0,\quad \sum v=0.\]
The set of points \(u\) must reproduce \(n\) copies of the set of points \(v\). Each of the points \(v\) must occur \(n\) times in the set of points \(u\), and since the set of points \(u_i\) must have no point in common with the set of points \(u_k\), each point \(v\) must occur \(n\) times in one of the sets \(u_i\). It follows that the points \(u_i\) must coincide in groups of \(n\), and that the multiplicity of any one of them must be a multiple of \(n\).

Consider then a set of arguments
\[w_i^{(1)},\quad w_i^{(2)},\quad \ldots,\quad w_i^{(s)} \quad \left(s=\frac{q}{n}\right),\]
which will be the same as the arguments \(u_i\) except that their multiplicities will be divided by \(n\). Then \(\sum w_i\) is an \(n\)th part of a period. Moreover, the set of all the points \(w\) is identical to the set of points \(v\).

The problem therefore comes down to finding \(p\) rational groups, with the sum of the arguments of each group an \(n\)th part of a period, and the sum of the arguments of all the groups a period. I would add that the number of points in all the groups together must be divisible by 3, and so must the number of points in each group, unless \(n\) is divisible by 3.

Conversely, if these conditions are met, we can put the equation in the form (1 \emph{ter}). For we can find a polynomial \(X_i\) with a zero of order \(n\) at each of the points \(w_i\), and a polynomial \(Y\) with a simple zero at each of the points \(v_i\). Now consider the ratio
\[\frac{Y^n}{X_1X_2\ldots X_p}.\]
This will be a doubly periodic function of the elliptic argument of a point of the cubic, and it will never become infinite. So it will be a constant, which we can suppose equal to 1.

\NFolio{PO01}{224}Let \(x_0\), \(y_0\), \(z_0\) be a rational point of \(C\). For simplicity, I will again take the word \emph{rational} in its ordinary sense; it would, in any case, be easy to generalize to an arbitrary algebraic field. I can therefore suppose that \(x_0\), \(y_0\), \(z_0\) are relatively prime integers, and I will write \(X_i^0\) and \(Y_0\) for the results of substituting these integers in \(X_i\) and \(Y\). We will then have
\[X_1^0X_2^0\ldots X_p^0=Y_0^n.\]
The greatest common divisor of \(X_1^0\) and \(X_2^0\) (which are integers) must divide \(Y_0\), and by hypothesis the three curves \(X_1=0\), \(X_2=0\), \(Y=0\) have no common point.

It follows at once that if we write \(\Delta\) for the resultant of \(X_1\), \(X_2\), \(Y\), there are nine polynomials \(P\) with integer coefficients such that the identities
\[\begin{aligned} P_1X_1+P_2X_2+P_3Y&=\Delta x^q, \\ P_1'X_1+P_2'X_2+P_3'Y&=\Delta y^q, \\ P_1''X_1+P_2''X_2+P_3''Y&=\Delta z^q, \end{aligned}\]
hold, where \(q\) is a suitable integer exponent. It follows that the greatest common divisor of \(X_1^0\), \(X_2^0\), \(Y_0\) must divide all three of \(\Delta x_0^q\), \(\Delta y_0^q\), \(\Delta z_0^q\) and therefore divide \(\Delta\).

There are therefore only finitely many possibilities for the common divisors of the \(X_i^0\) and of \(Y_0\).

By exactly the same reasoning as before, we could deduce
\[\begin{array}{ll} X_1^0=h_1(\xi_1^0)^n, & X_2^0=h_2(\xi_2^0)^n, \\ \ldots, & \ldots, \\ X_p^0=h_p(\xi_p^0)^n, & Y_0=k\xi_1^0\xi_2^0\ldots\xi_p^0, \end{array}\]
where the \(h\) and \(k\) are integers for which there are only finitely many possibilities, and the \(\xi_i^0\) are integers.

This leads us to ask the following question:

If we set
\[X_i=h_i\xi_i^n,\quad Y=k\xi_1\xi_2\ldots\xi_p, \tag{2}\]
\NFolio{PO01}{225}what will be the locus of the point \(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_p\) in \(p\)-dimensional space as the point \(x\), \(y\), \(z\) traces out the cubic \(C\)?

The rational points of this locus will correspond to the rational points of \(C\), so this locus will play a role like that of the derived cubic \(C'\).

Let \(u\) be the elliptic argument on \(C\), let \(\omega\) and \(\omega'\) be the periods, and let \(\theta(u)\) be a \(\theta\) function defined so that
\[\begin{gathered} \theta(0)=0,\quad \theta(u+\omega)=\theta(u), \\ \theta(u+\omega')=e^{au+b}\theta(u),\quad a=\frac{2i\pi}{\omega}. \end{gathered}\]
Let \(\lambda_i\) be the degree of \(X_i\) and let
\[\Theta_i(u)=\theta(u-w_i^{(1)})\theta(u-w_i^{(2)})\ldots\theta(u-w_i^{(s)}) \quad \left(s=\frac{3\lambda_i}{n}\right).\]
Let \(\alpha_1\), \(\alpha_2\), \(\alpha_3\) be the arguments of the points where the cubic meets \(x=0\). Let
\[\eta=\theta(u-\alpha_1)\theta(u-\alpha_2)\theta(u-\alpha_3).\]
The expressions
\[\frac{X_i}{\Theta_i^n}\left(\frac{x}{\eta}\right)^{-\lambda_i},\quad \frac{Y}{\Theta_1\Theta_2\ldots\Theta_p}\left(\frac{x}{\eta}\right)^{-q}\]
\Big(where \(q=\frac{\sum\lambda_i}{n}\) is the degree of \(\lambda\)\Big) are doubly periodic functions of the second kind (they reproduce themselves up to a constant factor when a period is added) that never become infinite. They therefore reduce to exponentials, so that we can write the equation of the cubic as
\[X_i=\mu_i\Theta_i^n\left(\frac{x}{\eta}\right)^{\lambda_i}e^{n\rho_iu},\quad Y=\mu_{p+1}\Theta_1\Theta_2\ldots\Theta_p\left(\frac{x}{\eta}\right)^qe^{\rho u},\]
where the \(\mu\) and the \(\rho\) are constants, or again as
\[\xi_i=\nu_i\Theta_i\left(\frac{x}{\eta}\right)^{\frac{\lambda_i}{n}}e^{\rho_iu},\]
where the \(\nu\) are constants.

\NFolio{PO01}{226}If the \(\lambda_i\) are all equal, this is the equation in homogeneous coordinates of a curve of genus 1 in space of dimension \(p-1\). What is the degree of this curve, and what are the corresponding periods?

We have
\[\begin{gathered} \Theta_i(u+\omega)=\Theta_i(u);\quad \Theta_i(u+\omega')=e^{a'u+b'-a\sum w_i}\Theta_i(u), \\ \Theta_i(u+h\omega')=e^{a''u+b''-ah\sum w_i}\Theta_i(u), \\ a'=\frac{3\lambda_i}{n}a,\quad b'=\frac{3\lambda_i}{n}b;\quad a''=ha',\quad b''=hb'+a'\omega'\frac{h(h-1)}{2}. \end{gathered}\]

When \(u\) increases by \(\omega\), the quantities \(X_i\), \(\eta\), \(\Theta_i\), and \(x\) do not change. So \(e^{n\rho_iu}\) does not change. When \(u\) increases by \(\omega'\), the quantities \(X_i\), \(x\) do not change; \(\Theta_i\) and \(\eta\) are multiplied by the respective factors
\[e^{a'u+b'-a\sum w_i},\quad e^{3au+3b}.\]

So \(e^{n\rho_iu}\) is multiplied by
\[e^{na\sum w_i}.\]

Thus \(n\rho_i\omega\) is a multiple of \(2i\pi\), and \(n\rho_i\omega'\) is equal to \(na\sum w_i\) up to a multiple of \(2i\pi\). We said that \(\sum w_i\) is an \(n\)th part of a period. So we have
\[n\sum w_i=\beta_i\omega+\beta_i'\omega',\]
where \(\beta_i\) and \(\beta_i'\) are integers. We then get
\[\rho_i=\frac{2i\pi\beta_i'}{n\omega}.\]

We also have
\[\rho=\sum\rho_i.\]

When \(u\) increases by \(\omega\) or by \(\omega'\), the logarithm of \(\Theta_ie^{\rho_iu}\) increases by
\[\frac{2i\pi\beta_i'}{n}\quad\text{ou}\quad a'u+b'-a\sum w_i+\frac{2i\pi\beta_i'\omega'}{n\omega}=a'u+b'-\frac{2i\pi\beta_i}{n}.\]

It follows that the ratios of the \(\xi_i\) are doubly \NFolio{PO01}{227}periodic functions of \(u\), whose periods depend on the integers \(\beta_i\) and \(\beta_i'\), or rather on their remainders modulo \(n\). These functions will admit the period
\[\gamma\omega+\gamma'\omega',\]
provided that all the \(\gamma\beta_i'-\gamma'\beta_i\) have the same remainder modulo \(n\).

It is easy to determine these periods in this way, and from them we can readily deduce the degree of our curve of genus 1, which we may again call a \emph{curve derived from} \(C\).

We see that there are still only finitely many derived curves, that to every rational point of \(C\) there corresponds a rational point of one of the derived curves, and that the elliptic functions for a derived curve are derived from those for \(C\) by a transformation.

Since every derived curve with a rational point is equivalent to a cubic, as we saw in Section IV, if the cubic \(C\) has infinitely many rational points, we will have a way to define a number of other cubics (whose elliptic functions are derived from those for \(C\) by a transformation), at least one of which will have infinitely many rational points.

Let us no longer suppose that all the \(\lambda_i\) are equal.

We can find \(p^2\) integers \(\beta_{ik}\) and \(\gamma_i\) whose determinant is 1 and such that
\[\sum\beta_{ik}\lambda_i=0,\quad \sum\gamma_i\lambda_i=\delta,\]
where \(\delta\) is the greatest common divisor of the \(\lambda_i\).

Then the products
\[Z_k=\prod\xi_i^{\beta_{ik}}=\prod(\nu_i\Theta_ie^{\rho_iu})^{\beta_{ik}}\]
will be doubly periodic functions of \(u\) whose periods we would determine just as we have done. The \(p-1\) quantities \(Z_k\) will then be the inhomogeneous coordinates of a point tracing out a curve of genus 1 in space of dimension \(p-1\). This curve may again be called a \emph{curve derived from} \(C\), and these curves derived from \(C\) will still have the same properties as in the cases we have examined so far.

\NFolio{PO01}{228}We can set, for example,
\[Z_k'=\xi_k(\prod\xi_i^{\gamma_i})^{-\frac{\lambda_k}{\delta}},\]
and \(Z_k'\) will again be doubly periodic. (There is no need to add that these results become illusory for \(p=2\).)

There would be nothing to change in what precedes if, instead of equation (1 \emph{ter}), we started from a similar equation
\[X_1^{q_1}X_2^{q_2}\ldots X_p^{q_p}=Y^n, \tag{1 \emph{d}}\]
where the \(q\) would be arbitrary integers. Here again there are only finitely many possibilities for the common divisors of \(X_1^0\) and \(X_2^0\) when \(x_0\), \(y_0\), \(z_0\) are relatively prime. It follows that \(X_k^0\) (if \(q_k\) is relatively prime to \(n\)) will be a perfect \(n\)th power up to a constant factor for which there are only finitely many possibilities.

Let us now see in what cases we can have an equation of the form (1 \emph{ter}).

Suppose that \(\frac{3\lambda_i}{n}\) is a multiple of 3 plus \(\varepsilon_i\) (\(\varepsilon_i=0, 1, 2\)). Then since the group of points \(w_i\) is rational, we must have, from what we saw at the end of Section VI,
\[\sum w_i=\varepsilon_i\alpha+3n_i\alpha+\sum p_s(\alpha-\alpha_s). \tag{3}\]

This expression must be an \(n\)th part of a period. That is, the argument of one of the rational points (namely the point \(\sum w_i\) if \(\varepsilon_i=1\), and the point \(2\sum w_i\) if \(\varepsilon_i=2\)), or the difference between the arguments of two rational points (namely \(\sum w_i\) if \(\varepsilon_i=0\)), must be an \(n\)th part of a period. This condition is also obviously sufficient.

For if, for example,
\[\alpha=\frac{\omega}{n},\]
we can find three rational groups \(\sum w_1\), \(\sum w_2\), \(\sum w_3\), such \NFolio{PO01}{229}that
\[\sum w_1=q_1\alpha,\quad \sum w_2=q_2\alpha,\quad \sum w_3=q_3\alpha,\]
with \(q_1+q_2+q_3\equiv 0 \ModB{\mon{n}}\) and \(\frac{3\lambda_i}{n}\equiv q_i \ModB{\mon{3}}\).

If \(n\) is not divisible by 3, \(q_i\) must be divisible by 3; we can then suppose that \(\lambda_1=\lambda_2=\lambda_3\). If \(n\) is divisible by 3, we can again take
\[q_1\equiv q_2\equiv q_3 \quad \ModB{\mon{3}},\]
since we will have
\[q_1+q_2+q_3\equiv0 \quad \ModB{\mon{3}}.\]

If we had
\[3\alpha=\frac{\omega}{n},\]
we would again take
\[\begin{gathered} \sum w_1=q_1\alpha,\quad \sum w_2=q_2\alpha,\quad \sum w_3=q_3\alpha: \\ q_1+q_2+q_3\equiv 0 \quad \ModB{\mon{3n}},\quad q_1\equiv q_2\equiv q_3\equiv 0 \quad \ModB{\mon{3}}. \\ \lambda_1=\lambda_2=\lambda_3,\quad \frac{3\lambda_i}{n}\equiv 0 \quad \ModB{\mon{3}}. \end{gathered}\]

I will distinguish two cases:

1° Either the difference between the arguments of two rational points is an \(n\)th part of a period. In this case, \emph{looking at derived curves really does tell us something new.}

If this condition is met by a cubic, it will be met by all equivalent cubics. But in general it will not be met by \(C\), nor, consequently, by any of the equivalent cubics, \emph{unless we extend the domain of rationality by adjunction.}

2° Or the difference between the arguments of two rational points will never be an \(n\)th part of a period (unless it is a period).

If that is so, then from what we have just seen, the argument of one of the rational points must be an \(n\)th part of a period. Let
\[\alpha=\frac{\omega}{n}.\]

\NFolio{PO01}{230}Then
\[3\alpha=\frac{3\omega}{n}\]
will be both the difference between the arguments of two rational points and an \(n\)th part of a period. It would therefore have to be a period, and that can happen in only two ways: if \(\omega=0\), or if \(n\) is divisible by 3.

The second case is easily reduced to the first, for if \(n\) is divisible by 3 and \(\frac{3\omega}{n}\) is a period, \(\alpha\) will be a third of a period. But since arguments are defined only up to \(\frac{1}{3}\) of a period, we can suppose \(\alpha=0\), and hence \(\omega=0\).

If \(\alpha\) is zero, we will have
\[\sum w_i=-\sum p_s\alpha_s,\]
and the right-hand side can be an \(n\)th part of a period only if all the \(p_s\) are zero; for the expression \(\sum p_s\alpha_s\), being the difference between the arguments of two rational points, cannot be an \(n\)th part of a period.

So we have
\[\sum w_i=0.\]

What does the preceding analysis tell us in this case? That \(\frac{X_1^{\lambda_2}}{X_2^{\lambda_1}}\) is the \(n\)th power of a rational number. Now let
\[\frac{3\lambda_1\lambda_2}{n}\equiv-\varepsilon \quad \ModB{\mon{3}}.\]

We can then find two rational curves \(Z_1=0\) and \(Z_2=0\), of degree \(\frac{\lambda_1\lambda_2}{n}+\frac{\varepsilon}{3}\), both passing \(\varepsilon\) times through the rational point whose argument is \(\alpha=0\); the first, \(Z_1=0\), passing \(\lambda_2\) times through each of the \(\frac{3\lambda_1}{n}\) points \(w_1\), and the second, \(Z_2=0\), passing \(\lambda_1\) times through each of the \(\frac{3\lambda_2}{n}\) points \(w_2\).

\NFolio{PO01}{231}We will then have
\[\frac{X_1^{\lambda_2}}{X_2^{\lambda_1}}=\left(\frac{Z_1}{Z_2}\right)^n,\]
which by itself is enough to prove that the left-hand side is a perfect \(n\)th power.

The result in question is therefore illusory, since we could have reached it by purely algebraic means, without bringing in the arithmetical reasoning based on the impossibility of factoring an integer into primes in more than one way.

So there would be nothing to gain from looking at derived cubics in this case.

We see, however, that \(X_1\) must be a perfect \(n\)th power multiplied by an integer for which there are only finitely many possibilities, \emph{if we know the greatest common divisor of \(x_0\), \(y_0\), \(z_0\).} This restriction somewhat narrows the scope of the result, which in any event is independent of the derived cubics.

So the case in which it can be useful to look at derived cubics is the one in which their elliptic functions are derived from those for \(C\) by a transformation \emph{that is not of the first order.}

\Head{\HeadMark{3-h1497}{IX. — Curves of Higher Genus}IX. --- Curves of Higher Genus.}
I will say only a few words about curves of higher genus. It is no longer true that from knowing one rational point we can find infinitely many other rational points. But from knowing one rational \emph{group} (and consequently from knowing one rational point), we can find infinitely many other rational groups.

For let \(C\) be a rational curve of genus \(p\) and degree \(m\), and let there be a rational group of \(p\) points on this curve. The number of double points will be
\[d=\frac{(m-1)(m-2)}{2}-p.\]

\NFolio{PO01}{232}If we cut the curve by an adjoint curve \(C'\) of degree \(q\geqq m-2\), the number of points of intersection other than the double points will be
\[mq-2d,\]
and of these, \(mq-2d-p\) can be chosen arbitrarily.

Let \(u_1\), \(u_2\), \(\ldots\), \(u_p\) be the \(p\) Abelian integrals of the first kind. A group of \(p\) points will be determined once we give the \(p\) sums
\[\sum u_1=\alpha_1,\quad \sum u_2=\alpha_2,\quad \ldots,\quad \sum u_p=\alpha_p\]
for its \(p\) points, sums which I will call its \emph{arguments.} I will then call the group so defined the \emph{group} \((\alpha_1,\penalty300  \alpha_2,\penalty300  \ldots,\penalty300  \alpha_p)\) or simply the \emph{group \(\alpha\).} We can choose the constants of integration so that the sum of the arguments is zero for the points of intersection with any adjoint curve, leaving the double points aside.

If the groups of \(p\) points, \(\alpha\), \(\beta\), and \(\gamma\), are rational, I say the same is true of the group \(\beta+\gamma-\alpha\). For through the groups \(\beta\) and \(\gamma\) I can draw a rational adjoint curve of degree \(q>\frac{2d+3p}{m}\). It will meet \(C\) in \(mq-2d-2p\) other points forming a rational group \(G\) whose arguments sum to \(-(\beta+\gamma)\). Through \(G\) and the group \(\alpha\) I can draw a rational adjoint curve of degree \(q\) that meets \(C\) in \(p\) other points forming a rational group with arguments \(\beta+\gamma-\alpha\).

Suppose now that the group \(\alpha\) of \(p\) points is rational. I first draw an arbitrary rational adjoint curve of degree \(q\geqq m-2\); it will meet \(C\) in a rational group \(G\) of \(mq-2d\) points. The sum of the arguments will be zero.

Let \(\delta\) be the greatest common divisor of \(m\) and \(2d\). We can find two positive integers \(q'\geqq m-2\) and \(\beta\) such that
\[m(q'-q)-\beta(mq-2d)=\delta h,\]
where \(h\) is any positive integer. I now want
\[\delta h=(K+1)p.\]

\NFolio{PO01}{233}Let \(\delta'\) then be the greatest common divisor of \(m\), \(2d\), and \(p\). Let \(p=\xi\delta'\), \(\delta=\varepsilon\delta'\). We need only take \(h=\xi\), \(K+1=\varepsilon\).

This being so, I draw a rational adjoint curve of degree \(q'\) passing \(\beta+1\) times through the group \(G\) and \(K\) times through the group \(\alpha\). This entirely determines the curve, and it meets \(C\) in \(p\) other points, for we have
\[mq'=(K+1)p+(\beta+1)(mq-2d)+2d.\]

These \(p\) other points will form a rational group, and the sum of the arguments will be \(-K\alpha\), or \(\alpha-\varepsilon\alpha\).

It follows from all this that the rational groups of \(p\) points lying on \(C\) are given by a formula
\[\alpha+\varepsilon n\alpha+\sum p_s(\alpha-\alpha_s),\]
of exactly the same form as the corresponding formulas for cubics.

The number \(\varepsilon\) (which for cubics is equal to 3) is the greatest common divisor of \(m\) and \(2d\) divided by the greatest common divisor of \(m\), \(2d\), and \(p\).

We can see that it would be possible to build, along these lines, a theory analogous to that of cubics.

\selectlanguage{english}\frenchspacing
\UnitStart{4}{No. 4}{4. Uniformization (1907)}
\Source{\emph{Acta Math.} 31 (1907), pp.~1--63}
\PaperTitle{\NFolio{PO07a}{1}On the Uniformization of Analytic Functions}
\Center{By}
\Center{H. Poincaré}
\Center{in Paris.}
\Head{\SecKey{4-s1}\HeadMark{4-h1514}{§ 1. Introduction}§ 1. Introduction.}
In a paper entitled ``Sur un théorème de la théorie générale des fonctions''\Qm{3}\Qt{3}{``On a Theorem in the General Theory of Functions''} (Bulletin de la Société Mathématique de France, vol. 11, 1883), I proved that several analytic functions of the same independent variable can always be expressed as \emph{single-valued} functions of one and the same variable.

The question was taken up again by Mr. \Name{Osgood}, then by Mr. \Name{Johansson}: Ueber die Uniformisirung\Qm{4}\Qt{4}{``On the Uniformization of Riemann Surfaces with a Finite Number of Branch Points''} \Name{Riemann}'scher Flächen mit endlicher Anzahl Windungspunkte (Acta Societatis Scientiarum Fennicæ, vol. 33, \Go{en-4-s7}{No. 7}), and finally in an interesting paper by Mr. \Name{Brodén}, Bemerkungen über die Uniformisirung\Qm{5}\Qt{5}{``Remarks on the Uniformization of Analytic Functions''} analytischer Funktionen (Lund, Berlingsche Buchdruckerei 1905), which we will have occasion to cite later.

My first paper left several questions unanswered. 1° At every point of the \Name{Riemann} surface at which the given functions exist, the uniformizing functions behave regularly. There is an exception for three of these points, which are what Mr. \Name{Hilbert} calls Ausnahmsstellen\Qm{6}\Qt{6}{``exceptional points''}. Mr. \Name{Hilbert} called attention to this difficulty again in his address to the Congress of Mathematicians in Paris in 1900.

It arises because we introduce an auxiliary function that is the inverse of a Fuchsian function, and at these three points this auxiliary function does not exist. The difficulty can be removed in two ways: first, by replacing the auxiliary function with another, likewise the inverse of a Fuchsian function, that does not have the same drawback; this is what I do below in \Go{en-4-s4}{§ 4}. The other way is to do without an auxiliary function altogether; this is what I do in \Go{en-4-s13}{§§ 13} and \Go{en-4-s14}{14}.

2°. My methods did let me prove that we could make a conformal representation of my \Name{Riemann} surface on a region inside a circle; but it was not clear that we could do so on a whole disk. Mr. \Name{Osgood} removed this difficulty; we will nevertheless have to come back to it in \Go{en-4-s8}{§ 8}.

\NFolio{PO07a}{2}3°. We were not sure that this way of uniformizing the functions was the simplest of all; the example of Fuchsian functions even made us sure that it was not. Introducing the auxiliary function, which was arbitrary to a large extent, gave the solution an artificial character that it was best to get rid of. For this we had to prove that every simply connected \Name{Riemann} surface can be represented either on a disk or on a punctured sphere (or, what comes to the same thing, on the whole plane).

The problem is nothing other than the Dirichlet problem applied to a \Name{Riemann} surface with infinitely many sheets. Unfortunately, the usual methods are not always applicable, for two reasons: 1° because the domain to which we wish to apply them is not a plane region with a single sheet but is made up of several sheets laid one over another; 2° because the boundaries of this domain are not sharply defined, and often we cannot even reach them, but can only approach them, so to speak, by an endless sequence of approximations. Hence the need to pay close attention to the details of the proof, which makes for a rather long-winded account.

In \Go{en-4-s2}{§ 2}, I make precise what I mean by the \Name{Riemann} surface we are going to ``uniformize.'' I take it to be a domain made up of a sequence of elements overlapping one another and corresponding to the various elements of an analytic function in the \Name{Weierstrass}ian sense of the word. I show how to generalize this notion and make it more flexible, chiefly by introducing \emph{algebraic elements}, which allow us to treat the algebraic branch points of the \Name{Riemann} surface as part of the surface. I study the relations among the various \Name{Riemann} surfaces corresponding to the various systems of analytic functions.

In \Go{en-4-s3}{§ 3}, I construct \Name{Green}'s function for my \Name{Riemann} surface and represent it by a series that converges when this function exists. I revise the proof given in my first paper by linking it to the \emph{method of sweeping out}, and I simplify it by using \Name{Harnack}'s theorem.

In \Go{en-4-s4}{§ 4}, I introduce the auxiliary majorizing function needed to ensure that the series converges. I show that this function can be chosen so as to avoid the \emph{Ausnahmsstellen}.

In \Go{en-4-s5}{§ 5}, I derive from \Name{Green}'s function the analytic function \(z\) that is to give the conformal representation of the \Name{Riemann} surface on a disk.

In \Go{en-4-s6}{§ 6}, I generalize the method of sweeping out so as to include the method I used in my first paper.

In \Go{en-4-s7}{§ 7}, I compare the various functions \(z\) that can be derived from \NFolio{PO07a}{3}the same \Name{Riemann} surface, and I show that linear relations connect them. I then show that none of them can take the same value more than once.

We must then show that the \Name{Riemann} surface can be represented on a disk. This is what \Name{Osgood} did. I reproduce his proof in \Go{en-4-s8}{§ 8}, but present it in such a way as to show that it is indeed the function \(z\) that gives the representation. I then give a second proof of the same theorem.

In \Go{en-4-s9}{§§ 9}, \Go{en-4-s10}{10}, and \Go{en-4-s11}{11}, I study the properties of the uniformizing functions. I show their analogy with Fuchsian functions, their relations with a group analogous to the Fuchsian groups, and how they can be represented by series analogous to thetafuchsian series.

At the end of the paper, I try to do without the auxiliary majorizing function of \Go{en-4-s4}{§ 4}. I consider a simply connected but otherwise arbitrary domain \(D\) (or \Name{Riemann} surface). I remove a simply connected region from it and am left with a doubly connected domain \(D_1\). In \Go{en-4-s12}{§ 12}, I construct \Name{Green}'s function for this domain and show that it always exists. I am then led to distinguish two cases.

The first case is examined in \Go{en-4-s13}{§§ 13} and \Go{en-4-s14}{14}. I show that in this case the domain \(D_1\) can be represented on a circular annulus and the domain \(D\) on a disk.

In the second case, which I study in \Go{en-4-s15}{§ 15}, the domain \(D_1\) can be represented on a disk, and the domain \(D\) on a sphere.

The criteria for telling the two cases apart can take very different forms. Compare those I gave in \Go{en-4-s11}{§ 11}, at the end of \Go{en-4-s12}{§ 12}, in \Go{en-4-s13}{§ 13}, and in \Go{en-4-s15}{§ 15}, and set them beside the criteria proposed by Mr. \Name{Brodén}.

The final theorem (\Go{en-4-s14}{§§ 14} and \Go{en-4-s15}{15}) would make it possible to prove the existence of Fuchsian functions of a given type without using either the so-called method of continuity or the equation \(\Delta u=e^{u}\).

\Head{\SecKey{4-s2}\HeadMark{4-h1535}{§ 2. Definition of the Domains D}§ 2. Definition of the Domains \(D\).}
Let us picture an analytic function as \Name{Weierstrass} did. A \emph{function element} is a power series \(R\) that converges inside a circle \(C\). Two elements are \emph{contiguous} when their circles of convergence \(C\) and \(C'\) have a part in common, and when at every point of this common part the two series \(R\) and \(R'\) corresponding to the two elements have the same sum. \NFolio{PO07a}{4}An \emph{analytic function} will then consist of a \emph{countable} set of function elements, such that we can pass from any one of these elements \(E\) to any other \(E'\) by a \emph{chain} made up of finitely many elements, the first element of the chain being \(E\) and the last \(E'\), and each element of the chain being contiguous to the next and to the preceding one. Why this set must be \emph{countable} is what I explained in vol. 2 of the Rendiconti del Circolo Matematico di Palermo.

That said, let us see what we are to mean by the domain \(\mathbf{D}\) of any analytic function \(\mathbf{F}\). It is the set of circles of convergence \(\mathbf{C}\) for the various elements of \(\mathbf{F}\), but with the following convention: \emph{for two points of the domain to count as identical, it is not enough that they have the same coordinates.} Let \(E\) and \(E'\) be two elements of the function, \(C\) and \(C'\) the corresponding circles of convergence, and \(R\) and \(R'\) the two corresponding series. Let \(M\) and \(M'\) be two points, the \(1\)st taken as belonging to \(C\), the \(2\)nd to \(C'\), and both having the same coordinates. The two points thus coincide geometrically, but it does not follow that they are identical from our new point of view. With one of these two points as center, I draw a circle \(K\) small enough to lie entirely within both \(C\) and \(C'\); if the two series \(R\) and \(R'\) have the same sum inside \(K\), the two points \(M\) and \(M'\) will count as identical; otherwise they will not. Our domain will thus be a plane with several sheets, and in general with infinitely many; it will be a \emph{Riemann surface} like the surface \(\mathbf{S}\) considered in the cited paper.

We could adopt a different convention. We could agree that equality of the series \(R\) and \(R'\) remains a \emph{necessary} condition for the two points \(M\) and \(M'\) to be identical, but is no longer sufficient. We could even agree to treat two elements of the function \(F\) as not identical although the corresponding circles \(C\) and \(C'\) are the same, as are the two series \(R\) and \(R'\). If, for example, we have \(F=\sqrt{z}\) and start from any element of this function, the element we come back to after going twice around the point \(z=0\) will generally count as identical to the initial element. But we can equally well agree to treat it as different.

This defines another domain \(D'\). We may call \(D\) the \emph{principal domain} of the function \(F\); the various domains \(D'\) will be the \emph{secondary domains} of this same function. Then each point of a secondary domain \(D'\) will have one and only one corresponding point in the principal domain \(D\), but a point of \(D\) may have several corresponding points in \(D'\). Indeed, for two points of \(D'\) to be identical, it is necessary but not sufficient that the two corresponding points of \(D\) be identical.

\NFolio{PO07a}{5}To define a secondary domain \(D'\), we must, as we have just seen, state the necessary and sufficient conditions for two of its points \(M\) and \(M'\) to count as identical. There is a great deal of freedom in choosing these conditions, but the choice is subject to the following restrictions. Take two points \(M\) and \(M'\) with the same coordinates, belonging one to each of two function elements. Let \(C\) and \(C'\) be the two circles and \(R\) and \(R'\) the two series corresponding to these two elements. The question is under what conditions the two points \(M\) and \(M'\) will be identical.

1°. The condition that \(R=R'\) in the neighborhood of the points \(M\) and \(M'\) is no longer sufficient, but remains necessary.

2°. If the points \(M\) and \(M'\) have the same coordinates, there will be infinitely many pairs of points \(N\) and \(N'\), one from each of \(C\) and \(C'\), that have the same coordinates. If \(M\) and \(M'\) are identical, the same must hold for all pairs of points such as \(N\) and \(N'\).

3°. Two points identical to the same third point are identical to one another.

4°. If we consider \emph{any} two elements of the function \(F\), and the corresponding circles are \(C\) and \(C'\), it must be possible to pass from one to the other by a \emph{chain} of finitely many elements whose circles are \(C\), \(C_1\), \(C_2\), \(\ldots\), \(C_n\), \(C'\), in that order, and in such a way that, for any two consecutive circles in the chain, there is a point inside one that is identical to a point inside the other.

We can also see how to define a domain independently of any function \(F\). We need only picture a countable set of circles \(C_1\), \(C_2\), \(\ldots\) and agree that two points belonging to two of these circles may fail to be identical even though they have the same coordinates, or even that two of these circles may coincide without counting as identical. To finish defining the domain, we must then state the necessary and sufficient conditions for two points \(M\) and \(M'\) to be identical; these conditions must still be subject to the restrictions stated above. The \(1\)st no longer has any meaning here, but the other 3 must still hold.

The circles \(C_1\), \(C_2\), \(\ldots\) are the elements of the domain, and two of these elements are called \emph{contiguous} when the two circles have a part in common and in this common part the corresponding points are identical. Now if \(D\) is the principal domain or a secondary domain of a function \(F\), and if two elements of \(D\) are contiguous, so are the two corresponding elements of \(F\); but the converse, though true for the principal domain, is not true for a secondary domain.

Let us now observe that, given an analytic function, we can \NFolio{PO07a}{6}construct several principal domains for it. Indeed, there are infinitely many ways of breaking this function up into a countable set of function elements. Take, for example, the function \(\sqrt{z}\). We can take infinitely many elements whose circles of convergence all pass through the origin; but the centers of these circles, which must form a countable set, can be chosen arbitrarily up to a point. We need only arrange for every point of the plane to lie inside at least one of these circles.

Since we can choose these circles of convergence in infinitely many ways, there are, if we keep the preceding definition, infinitely many domains that can count as the principal domain of the same analytic function. All these domains, however, must count as \emph{equivalent.} This notion of equivalence of two domains can also be defined without bringing in the function \(F\). Two domains will be \emph{equivalent} when we can set up a one-to-one correspondence between the points of one and those of the other, so that to every point of one there corresponds one and only one point of the other, to two identical points of one two identical points of the other, to two nonidentical points of one two nonidentical points of the other, and to two infinitely close points of one two infinitely close points of the other.

A domain \(D\) is \emph{contained} in a domain \(D_1\) when to each point of \(D\) there corresponds one and only one point of \(D_1\); when to a point of \(D_1\) there can correspond either just one point of \(D\) or no point of \(D\); and, finally, when two points of one are identical, nonidentical, or infinitely close if the two corresponding points of the other are identical, nonidentical, or infinitely close.

A domain \(D\) will be a \emph{multiple} of a domain \(D_1\) when to each point of \(D\) there corresponds one and only one point of \(D_1\), while to each point of \(D_1\) there correspond several points of \(D\), or even infinitely many; thus to two identical points of \(D\) there correspond two identical points of \(D_1\), while the converse need not hold; and, finally, to two infinitely close points of \(D\) there correspond two infinitely close points of \(D_1\). \emph{Let us complete all these definitions} (equivalent, contained, or multiple domains) \emph{by saying that two corresponding points must have the same coordinates.} It is then clear that if \(\mathbf{D}\) is the principal domain and \(\mathbf{D}'\) a secondary domain of an analytic function \(\mathbf{F}\), \(\mathbf{D}'\) is a multiple of \(\mathbf{D}\).

A few more remarks. We gave above the definition of an analytic function \(F\) and its principal domain \(D\); but if we keep to that definition, it is possible that the function can still be continued analytically \NFolio{PO07a}{7}beyond its domain \(D\), and that the boundary of this domain is not a natural boundary but an artificial one. Thus a single function element, a single series with its circle of convergence, would meet our definition. In this case we will call the function \(F\) \emph{incomplete}. It will, on the contrary, be \emph{complete} if it cannot be continued analytically outside its domain. If we have an incomplete function, the function we get by continuing it analytically in every possible way will be the \emph{completed} function. It follows that the domain of an incomplete function is contained in the domain of its \emph{completed} function.

We can extend the notion of an element and, for example, admit \emph{infinite elements} of a function, formed by the part of the plane \emph{outside} a circle \(C\) with center \(a\), and by a series in \emph{negative} powers of \(x-a\) that converges outside the circle \(C\).

That is not all. In general, we do not count the circle bounding one of our disks as part of the corresponding element. If, then, the function \(\mathbf{F}\) has poles, by the preceding definition these poles would not be part of its domain, since they would lie not inside any of our circles of convergence but only on the bounding circles. But in addition to the function elements considered so far, which we will call \emph{holomorphic elements} and which consist of a power series and its circle of convergence, we can, I say, consider what we will call \emph{polar elements}, which will consist of a circle of convergence and the \emph{quotient} of two power series. If we introduce these elements, we can extend the domain \(D\) of the function \(F\) so as to include its poles.

We can even consider a \(3\)rd kind of element, \emph{algebraic elements}, made up of a circle of convergence and a series in \emph{fractional powers}. This could let us extend the domain of a function to include its algebraic branch points. They would simply be \emph{singular} points of the domain, and the corresponding elements would be singular even from the geometric point of view (that is, if we leave aside the function \(\mathbf{F}\) that gave rise to them), for such an element would not be a simple circle but a multiple circle, \(n\)-fold if \(n\) is the denominator of the fractional exponents in our series. Thus inside this circle there would be \(n\) points with the same coordinates that would nevertheless have to count as distinct, and that would be interchanged when we went around the center of the circle. We can take now one, now another of these points of view.

We can now consider the domain of a set of \NFolio{PO07a}{8}analytic functions. Let \(F_1\), \(F_2\), \(\ldots\), \(F_p\) be such a set. An element will consist of a circle of convergence \(C\) and \(p\) power series \(R_1\), \(R_2\), \(\ldots\), \(R_p\), which converge inside this circle and represent, in order, one determination of each of the \(p\) functions \(F_1\), \(F_2\), \(\ldots\), \(F_p\). Two elements \(C\), \(R_1\), \(R_2\), \(\ldots\), \(R_p\) and \(C'\), \(R'_1\), \(\ldots\), \(R'_p\) are contiguous when \(C\) and \(C'\) have a part in common and when in this common part we have \(R_1=R'_1\), \(R_2=R'_2\), \(\ldots\), \(R_p=R'_p\). Apart from that, there is nothing to change in the definition of the principal domain.

How is the principal domain \(D\) of the set related to the principal domains \(D_1\), \(D_2\), \(\ldots\), \(D_p\) of the \(p\) functions taken individually? Consider an element of \(D_1\) and a point of this element. It may happen that at this point one of the functions \(F_2\), \(F_3\), \(\ldots\), \(F_p\) does not exist; in that case this point will not belong to \(D\). It may also happen that one of these \(p-1\) functions has several values, say \(n\); then there will be \(n\) points of \(D\) corresponding to this point of \(D_1\), and they must count as distinct. On the other hand, to every point of \(D\) there will always correspond one and only one point of \(D_1\). We can then construct an intermediate domain, \(D'_1\), by removing from \(D_1\) all the points of that domain to which no point of \(D\) corresponds, so that \(D'_1\) is contained in \(D_1\) and \(D\) is a multiple of \(D'_1\).

Two points of any domain will be infinitely close if their coordinates differ infinitely little and they belong to the same element of that domain. This is enough to make clear what we are to mean by a continuous line drawn in a domain, by a closed line, by a continuous region all of whose points are part of a domain, and by the boundary of this region. The domain will then be \emph{simply connected} if every closed curve drawn on this domain is the entire boundary of a continuous region all of whose points are part of the domain.

\Head{\SecKey{4-s3}\HeadMark{4-h1558}{§ 3. Construction of Green’s Function}§ 3. Construction of Green's Function.}
Consider any domain \(D\). Let \(C_0\) be a circle representing one of the elements of this domain, and let \(\mathbf{O}\) be a point inside \(C_0\). We will first define the initial function \(u_0\).

1°. Inside the element \(C_0\).

Let \(O'\) be a point outside the circle \(C_0\) such that the line \(OO'\) passes through the center of this circle and the product of the distances from that center to the two points \(O\) and \(O'\) equals the square of the radius of the circle. Then if \(P\) is any point on the circle \(C_0\), the ratio \(\frac{PO}{PO'}\) will equal a \NFolio{PO07a}{9}constant \(K\). We will express this by saying that the points \(O\) and \(O'\) are \emph{inverses of one another with respect to the circle \(C_0\).}

Then if \(M\) is a point of the domain inside \(C_0\), we will take as the value of the function \(u_0\) at the point \(M\):
\[u_0=\log\frac{MO'\cdot K}{MO}.\]

We see that \(u_0\) becomes logarithmically infinite at the point \(O\), is always positive inside \(C_0\), and is zero on the circle bounding it; \(u_0\) can be viewed as the logarithmic potential due to a mass \(+1\) placed at the point \(O\) and to negative masses distributed on the circle \(\mathbf{C}_0\).

2°. In the elements contiguous to \(C_0\).

If \(C_1\) is an element contiguous to \(C_0\), then in the part common to \(C_1\) and \(C_0\) we have
\[u_0=\log\frac{MO'\cdot K}{MO}\]
and outside that common part
\[u_0=0.\]

3°. In the elements not contiguous to \(C_0\), we have \(u_0=0\) everywhere.

We see from this that the function \(u_0\) is everywhere positive or zero, that it is continuous, but that its derivatives are not.

We will now define an infinite sequence of functions:
\[\EqKey{en-eq-1568-1}u_0,u_1,u_2,\ldots,u_n,\ldots.\tag{1}\]

These functions, as we will see, will all be positive or zero. They will be finite except at the point \(O\), where they will become logarithmically infinite in such a way that the difference \(u_n-u_0\) remains finite. Moreover, they will be continuous but their derivatives will not. And this brings us to define what we call the \emph{generating masses}. These masses are distributed along the lines where these derivatives are discontinuous. Let \(\mathbf{L}\) be one of these lines of discontinuity in an element of the domain. The function \(u\), as we have just said, is continuous, but its derivatives are not, and in particular the ``normal derivative'' \(\frac{du}{dn}\) relative to the line \(L\) makes a sudden jump when we cross this line. This jump divided by \(2\pi\) gives the density of the generating mass along the line \(L\). As we will see, the masses distributed in this way along the lines of discontinuity are all negative, and to them we must add a positive mass equal to \(+1\) and situated at the point \(O\).

\NFolio{PO07a}{10}We will see how we pass from one function in the sequence \Go{en-eq-1568-1}{(1)} to the next. Since we know \(u_0\), all the other functions in the sequence \Go{en-eq-1568-1}{(1)} will then be defined. \emph{We will pass from the function \(u_n\) to the function \(u_{n+1}\) by the method of sweeping out}, which I set out in the \emph{American Journal of Mathematics}, vol. 12.

Consider the function \(u_n\), and let \(C_K\) be the element of the domain \(D\) that we propose to sweep out. Consider the negative generating masses for the function \(u_n\) that lie inside \(C_K\); they are distributed along certain lines of discontinuity \(\mathbf{L}\). Let \(ds\) be an element of one of these lines, and \(-\mu ds\) the negative generating mass on that element. Then the value of the function \(u_{n+1}-u_n\) at the point \(M\) will be as follows:

1°. Inside \(C_K\):
\[u_{n+1}-u_n=\int\mu ds\log\frac{MQ'\cdot PQ}{MQ\cdot PQ'}.\]

\(Q\) is the center of gravity of the element \(ds\), \(Q'\) is the inverse of \(Q\) with respect to the circle \(C_K\), and the point \(P\) is any point on the circle \(C_K\). Whatever this point may be, the ratio \(\frac{PQ}{PQ'}\) will have the same value, since \(Q\) and \(Q'\) are inverses with respect to \(C_K\). The integral is to extend over all the elements of all the lines \(ds\) of discontinuity \(L\) inside \(C_K\).

2°. In an element \(C_h\) contiguous to \(C_k\).

We again have
\[u_{n+1}-u_n=\int\mu ds\log\frac{MQ'\cdot PQ}{MQ\cdot PQ'}\]
in the part common to \(C_h\) and \(C_k\), and
\[u_{n+1}-u_n=0\]
outside that common part.

3°. In an element not contiguous to \(C_k\), we have \(u_{n+1}-u_n=0\) everywhere.

It follows that the function \(u_{n+1}-u_n\) is everywhere positive or zero; that it is continuous; and that it is a logarithmic potential generated by positive generating masses \(\mu ds\) placed on the various elements \(ds\) of the lines of discontinuity \(L\) inside \(C_k\), and by negative masses distributed on the circle \(C_k\). The density of this negative generating matter at a point \(P\) of this circle is
\[\int\frac{\mu ds}{2\pi}\left(\frac{\cos\varphi'}{PQ'}-\frac{\cos\varphi}{PQ}\right),\]
\NFolio{PO07a}{11}where \(\varphi\) and \(\varphi'\) are the angles that the radius drawn from \(P\) to the center of \(C_k\) makes with the lines \(PQ\) and \(PQ'\). We see that this density is always finite, whatever the position of the point \(P\) on the circle \(C_k\).

We now see that for the function \(u_{n+1}\) the negative masses that lay on the lines \(L\) inside \(C_k\) have disappeared: the negative masses that generated \(u_n\) are equal and opposite to the positive masses that generate \(u_{n+1}-u_n\). The negative masses inside \(C_k\) have been \emph{swept out.} If the point \(O\) is inside \(C_k\), there was a positive mass \(+1\) there, one of the generating masses of \(u_n\). The sweeping out does not affect this positive mass, which stays where it is and remains one of the generating masses of \(u_{n+1}\). Thus none of the generating masses of \(u_{n+1}\) is inside \(C_k\), except for the positive mass \(+1\) that might be at the point \(O\). So at no point of \(C_k\) (except at \(O\), if that point is inside \(C_k\)) is there a generating mass of \(u_{n+1}\). Hence at every point of \(C_k\) except at \(O\), the function \(u_{n+1}\) is a \emph{harmonic} function, finite and continuous along with its derivatives, and satisfies \Name{Laplace}'s equation \(\Delta u_{n+1}=0\).

We see, moreover, that the lines of discontinuity \(L\) are nothing other than the bounding circles of the various disks that represent the elements of the domain.

I explained in the cited paper (American Journal, page 225) how to choose the order in which to sweep out the elements so that each element of the domain is swept out infinitely many times.

We thus have a sequence of functions
\[u_1,u_2,\ldots,u_n,,\ldots\]
that are always nonnegative and always nondecreasing; that is, we have a series
\[\EqKey{en-eq-1581-1}\sum(u_{n+1}-u_n)\tag{1}\]
all of whose terms are positive or zero. There are two possibilities: the series converges or it diverges. Here is what we learn about this from \emph{Harnack's theorem.}

According to this theorem, suppose we have a series
\[f_1+f_2+\cdots+f_n+\cdots\]
whose general term \(f_n\) is a \emph{harmonic} and \emph{nonnegative} function inside a certain circle. If the series converges at one point inside the circle, it will converge at every other point inside the circle. Moreover, the convergence will be uniform, and the series we get by differentiating it term by term once or several times will also converge uniformly.

That said, consider an element \(C_k\). This element is swept out infinitely many times. Let \NFolio{PO07a}{12}\[u_{\alpha_1},u_{\alpha_2},\ldots,u_{\alpha_n},\ldots\]
be the functions obtained immediately after these various sweepings out. If the point \(O\) is not inside \(C_k\), all these functions are harmonic inside \(C_k\); in any case, whether \(O\) is inside \(C_k\) or not, the differences of these functions will be harmonic inside \(C_k\). Thus all the terms of the series
\[\EqKey{en-eq-1583-2}\sum(u_{\alpha_{n+1}}-u_{\alpha_n})\tag{2}\]
are harmonic and nonnegative, and we can apply \Name{Harnack}'s theorem to it. If, then, it converges at one point of \(C_k\), it will converge throughout this circle. If series \Go{en-eq-1583-2}{(2)} converges, \(u_{\alpha_n}\) tends to a finite limit as \(n\) increases indefinitely, which shows that \(u_n\) does not increase indefinitely with \(n\), that is, that series \Go{en-eq-1581-1}{(1)} converges. The necessary and sufficient condition for \Go{en-eq-1583-2}{(2)} to converge is that \Go{en-eq-1581-1}{(1)} converge. If, then, \Go{en-eq-1581-1}{(1)} converges at one point of \(C_k\), it will converge throughout \(C_k\), and we easily infer that if it converges at one point of the domain \(D\), it will converge throughout that domain.

Moreover, by \Name{Harnack}'s theorem, if the series converges, it will converge uniformly, and we can differentiate it term by term once or several times, with the convergence remaining uniform; the sum of the series will thus be a harmonic function.

We are thus left with just two possibilities.

1°. Either \(u_n\) increases indefinitely with \(n\), and this at every point of the domain \(D\).

2°. Or, for every point of \(D\), \(u_n\) tends to a limit \(u\), and this limit, which we will call \emph{Green's function}, is a harmonic function except at the point \(O\); in the neighborhood of \(O\), the difference \(u-u_0\) is harmonic. This \Name{Green}'s function is everywhere positive or zero.

Let us see what effect the order of the sweeping out has. I say that the function \(u\) does not depend on the order of the sweeping out, provided that each element is swept out infinitely many times. Let
\[\begin{gathered}u_0,u_1,u_2,\ldots,u_n,\ldots\\u_0',u_1',u_2',\ldots,u_n',\ldots\end{gathered}\]
be two sequences of functions formed by successive sweepings out and having limits \(u\) and \(u'\), in that order. Notice that the initial function is the same for the two sequences:
\[u_0=u_0'.\]

\NFolio{PO07a}{13}Thus we have \(u'>u_0\), since \(u'>u_0'\); I say that if \(u'>u_n\), we also have \(u'>u_{n+1}\). If we pass from \(u_n\) to \(u_{n+1}\) by sweeping out the element \(C_k\), then outside \(C_k\) we have \(u_n=u_{n+1}\) and consequently \(u'>u_{n+1}\). Inside \(C_k\), we see that \(u'\) is a harmonic function, and so is \(u_{n+1}\), since \(C_k\) has just been swept out. Hence \(u'-u_{n+1}\) is harmonic, even if \(O\) is inside \(C_k\). Now on the circle \(C_k\) we have \(u_{n+1}=u_n\), and consequently \(u'>u_{n+1}\). So inside \(C_k\) we will again have
\[u'>u_{n+1}.\]

We conclude by induction that
\[u'>u_n\]
and in the limit
\[u'\geqq u.\]

Similarly, we would find
\[u>u_n'\quad u\geqq u'.\]

Thus
\[u=u'.\]

If, in forming the sequence of the \(u_n'\), not every element were swept out infinitely many times, this argument would no longer apply, because the function \(u'\) would not be harmonic everywhere: generating masses could remain in elements that eventually ceased to be swept out. But the function \(u\) would still be harmonic, and we would still have
\[u>u_n',\quad u\geqq u'.\]

Can we apply the same methods when the domain includes what we called an \emph{algebraic element} (that is, a multiple circle, vide supra \Go{en-4-s2}{§ 2} in fine\Qm{7}\Qt{7}{``see above, at the end of \Go{en-4-s2}{§ 2}''})? Yes, but we must explain how to sweep out such an element. Let \(C_k\) be the circle in question, with center \(A\), and suppose that this circle is \(n\)-fold, that is, that each point inside \(C_k\) represents \(n\) points of the domain that count as distinct and are interchanged when we go around \(A\). We will construct another circle \(C'\) with an arbitrary point \(B\) as center, so that to each point \(M\) of the circle \(C_k\) with polar coordinates \(\rho\) and \(\omega\) there corresponds a point \(M'\) of the circle \(C'\) with polar coordinates \(\sqrt[n]{\rho}\) and \(\frac{\omega}{n}\). Before the sweeping out, the function \(u_p\) is a harmonic function of the coordinates of \(M\), except along certain lines of discontinuity \(L\) where there will be negative generating masses. It will therefore also be a harmonic function of the coordinates \NFolio{PO07a}{14}of \(M'\), except along the lines \(L'\) made up of the points corresponding to those of \(L\). Along these lines \(L'\) there are negative generating masses too. Indeed, the function \(u_p\), viewed as a function of the coordinates of the point \(M'\), is continuous along these lines, but its first derivatives are not. We can use the usual method to sweep out those of these negative masses that lie inside \(C'\) (since \(C'\) is a simple circle, no longer a multiple circle like \(C_k\)). This defines the function \(u_{p+1}\). We see that outside \(C_k\) we will have \(u_p=u_{p+1}\), and likewise on the circle bounding \(C'\) and hence on the one bounding \(C_k\). Inside \(C_k\), we will have \(u_{p+1}>u_p\), and \(u_{p+1}\) will be harmonic. Thus we can make a conformal representation of the multiple circle \(C_k\) on the simple circle \(C'\) and apply the method of sweeping out to the circle \(C'\). Likewise, if we had \emph{infinite elements}, we would make a conformal representation of the part of the plane outside the circle \(C_k\) on the interior of a circle \(C'\) and apply the method of sweeping out to this circle \(C'\).

Let us now compare \Name{Green}'s functions \(u\) and \(u'\) for two domains \(D\) and \(D'\): 1° when \(D\) is contained in \(D'\). Let
\[\begin{gathered}u_0,u_1,\ldots,u_n,\ldots\\u_0',u_1',\ldots,u_n',\ldots\end{gathered}\]
be our two sequences of functions, formed by successive sweepings out, the \(1\)st for \(D\) and the \(2\)nd for \(D'\). We may suppose that
\[u_0=u_0';\]
indeed, since \(D\) is contained in \(D'\), we may suppose that the circle \(C_0\), an element of \(D\), is also an element of \(D'\). We will then have inside \(C_0\)
\[u_0=u_0'>0\]
and outside \(C_0\)
\[u_0=u_0'=0.\]

If the \(1\)st sequence converges, we will call its limit \(u\), and likewise, if the \(2\)nd sequence converges, we will call its limit \(u'\). The function \(u'\) is harmonic in \(D'\) and hence in \(D\) (except at the point \(O\), where it is \(u'-u_0\) that is harmonic); it is also positive. We could prove, as above, that \(u'>u_0\), that \(u'>u_{n+1}\) if \(u'>u_n\), and that consequently, whatever \(n\) may be, \(u'>u_n\), and in the limit:
\[u'\geqq u.\]

Hence the following consequence: \emph{if the sequence of the \(u_n'\) converges for the domain \(D'\), the sequence of the \(u_n\) for a domain \(D\) contained in \(D'\) will converge a fortiori.}

\NFolio{PO07a}{15}2°. When the domain \(D\) is a multiple of \(D'\).

This time several points of \(D\) correspond to every point of \(D'\). If we take up our two sequences again, we must suppose that at the various points of \(D\) corresponding to the same point of \(D'\) the function \(u_n'\) takes the same value, whereas the function \(u_n\) does not in general take the same value. Let \(C_0\) be the element of \(D\) that contains the point \(O\). There will then be other points \(O_1\), \(O_2\), \(\ldots\), \(O_p\), \(\ldots\) that correspond to the same point of \(D'\) as the point \(O\); we can take them to belong to as many circles \(C_0^{1}\), \(C_0^{2}\), \(\ldots\), \(C_0^{p}\), \(\ldots\), which will be distinct elements of \(D\) but will correspond to the same element of \(D'\). Then the function \(u_n'\) will become logarithmically infinite not only at \(O\) but at \(O_1\), \(O_2\), \(\ldots\), whereas the function \(u_n\) will become infinite only at \(O\).

Then we will have, in the circle \(C_0\),
\[u_0=u_0'>0;\]
in the other circles \(C_0^{1}\), \(C_0^{2}\), etc.,
\[u_0'>0,\quad u_0=0;\]
and outside these circles,
\[u_0=u_0'=0.\]

So if the sequence of the \(u_n'\) converges, we will have
\[u'>u_0'\geqq u_0,\]
and by reasoning as above we will find
\[u'>u_n.\]

One point, however. We relied above on the fact that the difference \(u'-u_{n+1}\) is harmonic inside the circle \(C_k\) just swept out. Knowing also that this difference is positive on the circle bounding it, we concluded that it stays positive inside the circle. Here it may happen that \(u'-u_{n+1}\) becomes infinite, since \(u'\) becomes infinite at the points \(O_p\) other than \(O\), while \(u_{n+1}\) remains finite. But then this difference tends to \(+\infty\) and not to \(-\infty\), so the conclusion still holds.

In the limit, then, we will have
\[u'\geqq u.\]
\emph{So if the series converges for a domain \(D'\), it will converge a fortiori for a domain \(D\) that is a multiple of \(D'\).}

3° Finally, when to every point of \(D\) there corresponds one and only one point of \(D'\), while to a point of \(D'\) there may correspond zero, one, or several points of \(D\).

\NFolio{PO07a}{16}In this case there is an intermediate domain \(D''\) such that \(D\) is a multiple of \(D''\) and \(D''\) is contained in \(D'\).

Then if the series converges for \(D'\), it will converge for \(D''\) and consequently for \(D\).

We see that the proof in the cited paper (Bull. Soc. Math.) has been simplified by using the method of sweeping out and above all \Name{Harnack}'s theorem, which lets us dispense with all the discussion about uniformity of convergence.

\Head{\SecKey{4-s4}\HeadMark{4-h1608}{§ 4. Introduction of the Auxiliary Majorizing Function}§ 4. Introduction of the Auxiliary Majorizing Function.}
Consider a system of functions
\[\EqKey{en-eq-1609-1}y_1,y_2,\ldots,y_p\tag{1}\]
and let \(D\) be the principal domain of this system; let \(D_1\) be the principal domain of one of the functions, \(y_1\). As we saw above, to every point of \(D\) there always corresponds one and only one point of \(D_1\), but to a point of \(D_1\) there may correspond zero, one, or several points of \(D\). There is therefore an intermediate domain \(D_1'\), contained in \(D_1\) and of which \(D\) is a multiple. As we have just seen, it follows that if the series converges for \(D_1\), it will also converge for \(D\), and \Name{Green}'s function will exist for \(D\).

Now let \(D'\) be a secondary domain of our system of functions. It will be a multiple of \(D\), so \Name{Green}'s function will exist for \(D'\) as well.

That said, there are functions \(y_1\) for whose principal domain \Name{Green}'s function certainly exists. Indeed, consider any Fuchsian function
\[x=f(z)\]
that exists only inside the fundamental circle, with center \(O\) and radius 1. Solve the equation \(x=f(z)\) for \(z\) and write
\[z=\varphi(x).\]
The function \(\varphi(x)\) will be a many-valued function whose principal domain \(D_1\) we can form. Consider on this domain \(D_1\) the function
\[t=\log\frac{1}{|z|}.\]
This will be the \Name{Green}'s function we are looking for. Indeed, it is always positive and always harmonic except at a single point of the domain \(D_1\), the point where \(z=0\), and at this point it becomes logarithmically infinite.

\NFolio{PO07a}{17}Our functions \(u_n\) from the preceding section are always smaller than \(t\), and this holds for the functions \(u_n\) for the domain \(D_1\) itself, for any domain contained in \(D_1\), or for any multiple of a domain contained in \(D_1\). So if our system \Go{en-eq-1609-1}{(1)} includes the function
\[y_1=z=\varphi(x),\]
the sequence of the \(u_n\) converges, and \Name{Green}'s function exists both for the principal domain \(D\) and for any secondary domain \(D'\) of this system \Go{en-eq-1609-1}{(1)}. The function \(t\) plays the same part as the one we denoted by the same letter in the cited paper (Bull. Soc. Math.). It lets us prove, by the inequality
\[u_n<t,\]
that the series converges at every point other than those where \(t\) is infinite. These points are the points of \(D\) corresponding to the point \(z=0\) of \(D_1\); in general, there are several of them. One is the point \(O\), and the others we may call \(O_1\), \(O_2\), \(\ldots\)

\Name{Green}'s function, by its definition, must become infinite at the point \(O\), but remain finite at \(O_1\), \(O_2\), etc. But \Name{Harnack}'s theorem tells us that if the series converges at one point of the domain \(D\), it will converge at every other point of that same domain, except at the point \(O\). Now it converges at all the points where \(t\) is finite; so it will converge at \(O_1\), \(O_2\), \(\ldots\) as well. This spares us from considering the functions \(t_i\) that were introduced in the cited paper precisely to prove convergence at points such as \(O_1\), \(O_2\), \(\ldots\)

Suppose now that our system \Go{en-eq-1609-1}{(1)} does not contain a function of this form, that is, one that is the inverse of a Fuchsian function. We will then form a system (1 bis) by adjoining to system \Go{en-eq-1609-1}{(1)} a \(p+1\)st function
\[y_{p+1}=z=\varphi(x)\]
that is the inverse of a Fuchsian function.

Let \(\Delta\) be the principal domain of system (1 bis), and \(\Delta'\) a secondary domain of this same system. Then \(\Delta'\) and \(\Delta\) are multiples of a domain \(\delta\) contained in the principal domain \(D\) of system \Go{en-eq-1609-1}{(1)}.

We are now sure that \Name{Green}'s function exists for \(\Delta\) and \(\Delta'\), since system (1 bis) contains a function that is the inverse of a Fuchsian function. We will see that the existence of this \Name{Green}'s function lets us \emph{uniformize} the functions
\[y_1,y_2,\ldots,y_p,y_{p+1},\]
\NFolio{PO07a}{18}that is, express these \(p+1\) quantities as single-valued functions of one and the same auxiliary variable \(\zeta\). But a difficulty may arise: the scope of this uniformization will include all the points for which the \(p+1\) functions exist, that is, all the points with a corresponding point in \(\Delta\), that is, all the points of \(\delta\). It will not extend to all the points for which the first \(p\) \emph{given} functions exist (leaving aside the \(p+1\)st function arbitrarily adjoined), that is, to all the points of \(D\), if \(\delta\) is smaller than \(D\). The solution might therefore seem imperfect, and this brings me to the following discussion.

We can make several assumptions about the Fuchsian function whose inverse is \(y_{p+1}\).

1°. We may suppose that the generating polygon of this Fuchsian function has vertices on the fundamental circle, that is, that it belongs to the \(2\)nd or the \(6\)th family. This happens, for example, if we choose the modular function for this Fuchsian function, as I did in the cited paper. We know that this function cannot take any of the values \(0\), \(1\), \(\infty\), so the inverse function
\[y_{p+1}=\varphi(x)\]
does not exist for \(x=0\), \(x=1\), \(x=\infty\); so if there are points in the domain \(D\) at which \(x\) takes one of these 3 values, these points must be excluded from the domain \(\delta\); they are Ausnahmsstellen.

2°. We may suppose that the generating polygon lies entirely inside the fundamental circle, that is, that the Fuchsian function is of the \(1\)st family. In this case this function can take every possible value; the inverse function
\[y_{p+1}=\varphi(x)\]
exists for every value of \(x\). This function will, however, have algebraic branch points. If we kept to the point of view we first adopted, that is, if we insisted on making up our domains of holomorphic or polar elements only, these branch points would lie outside the principal domain of this function \(y_{p+1}\). That will no longer be so if, on the contrary, we admit algebraic elements; to every point of \(D\) there will correspond a point of the domain of \(y_{p+1}\) and consequently a point of \(\Delta\). The domains \(\delta\) and \(D\) will be identical; \(\Delta\) and \(\Delta'\) will be multiples of \(D\), and there will be no more Ausnahmsstellen.

But there is more. Let \(\Delta\) and \(D\) be any two domains, and suppose that \(\Delta\) is a multiple of \(D\). We will say that \(\Delta\) is a \emph{regular} \NFolio{PO07a}{19}\emph{multiple} of \(D\) if it meets the following condition. Let \(M\) be a point of \(D\), and let
\[M_1, M_2, \ldots\]
be the corresponding points of \(\Delta\). Let \(M'\) be another point of \(D\), infinitely close to \(M\). We will suppose that among the points of \(\Delta\) corresponding to \(M'\) there is one infinitely close to \(M_1\), one infinitely close to \(M_2\), \(\ldots\)

If this condition holds, that is, if \(\Delta\) is a regular multiple of \(D\), it is clear that if to a certain point \(M\) of \(D\) there corresponds a \emph{finite number \(n\)} of points of \(\Delta\), then to every other point of \(D\) there will correspond the \emph{same} finite number \(n\) of points of \(\Delta\).

Let us now return to the principal domains \(\Delta\) and \(D\) of systems (1 bis) and \Go{en-eq-1609-1}{(1)}. I say that \(\Delta\) is a \emph{regular multiple} of \(D\) (if we admit algebraic elements and if the auxiliary Fuchsian function is of the \(1\)st family). Indeed, let \(M\) be a point of the domain \(D\), and let \(x\) be the corresponding value of this variable. For this value \(x\), the function \(y_{p+1}\) exists and can take infinitely many values
\[\alpha_1, \alpha_2, \ldots, \alpha_q, \ldots\]
that can be derived from one of them, say \(\alpha_1\), by applying to this quantity \(\alpha_1\) the various linear substitutions of the Fuchsian group that generates the auxiliary Fuchsian function.

To the point \(M\) of \(D\) there will correspond infinitely many points of \(\Delta\), which I will call
\[(M, \alpha_1), (M, \alpha_2), \ldots, (M, \alpha_q), \ldots\]
and which will correspond to the various values of the function \(y_{p+1}\).

Now let \(M'\) be another point of \(D\), infinitely close to \(M\). Let \(x+\varepsilon\) be the corresponding value of \(x\), and let
\[\beta_1, \beta_2, \ldots, \beta_q, \ldots\]
be the corresponding determinations of \(y_{p+1}\). To the point \(M'\) of \(D\) there will correspond infinitely many points of \(\Delta\), namely:
\[(M', \beta_1), (M', \beta_2), \ldots, (M', \beta_q), \ldots.\]
What we have to prove is that among these points there is one that differs infinitely little from \((M, \alpha_q)\), and since by hypothesis \(M'\) differs very little from \(M\), it is enough to establish that among the determinations of \(\varphi(x+\varepsilon)\) there is one, say \(\beta_q\), that differs infinitely little from the determination \(\alpha_q\) of \(\varphi(x)\). Now this will seem obvious with a little thought about the properties of Fuchsian functions of the \(1\)st family.

\NFolio{PO07a}{20}Now let \(D\) be any domain. I say that we can find a domain \(\Delta\) that is a regular multiple of \(D\) and is simply connected. Indeed, let \(C_0\) be the initial element of \(D\), let \(C\) be any element, let \(M\) be a point inside \(C\), and let \(M_0\) be a point inside \(C_0\). On the domain \(D\), we can go from \(M_0\) to \(M\) along several paths. Take two of these paths: they may be \emph{equivalent}, that is, they may bound a continuous region lying on \(D\); but they may also fail to be equivalent, unless \(D\) is simply connected.

That said, let us define the domain \(\Delta\). A point of this domain will be specified by the point \(M\) of \(D\) corresponding to it and by the path by which we came from \(M_0\) to \(M\). For two points of \(\Delta\) so specified to be identical, it will be necessary and sufficient that they correspond to the same point \(M\) of \(D\) and that we came from \(M_0\) to \(M\) along two equivalent paths. It is clear that \(\Delta\) is simply connected; I say that it is a regular multiple of \(D\). Indeed, let \(M\) be a point of \(D\) belonging to an element \(C\), and let \(M_0NM\), \(M_0N'M\) be two paths from \(M_0\) to \(M\) that I will suppose to be \emph{equivalent}. This defines a point of \(\Delta\) that I will call \((M, M_0NM)\). What we have to prove is that if \(M'\) is a point of \(D\) very close to \(M\), there will be a point on \(\Delta\) very close to \((M, M_0NM)\) that corresponds to \(M'\). And indeed, since \(M'\) is very close to \(M\), we can join it to \(M\) by a very small arc \(MM'\). By adjoining this arc to the path \(M_0NM\), we get a path \(M_0NMM'\) that differs very little from it; and then the point \((M', M_0NMM')\) is a point of \(\Delta\) that corresponds to \(M'\) and is very close to \((M, M_0NM)\), \(\ldots\) Q. E. D. What justifies this result is that if two paths \(M_0NM\) and \(M_0N'M\) are equivalent, so are the two paths \(M_0NMM'\) and \(M_0N'MM'\).

\emph{To sum up, given any system \Go{en-eq-1609-1}{(1)} of many-valued functions, with \(D\) the principal domain of this system, we can always form a simply connected domain that is a regular multiple of \(D\) and for which Green's function exists.}

And indeed, let us form a function \(y_{p+1}=\varphi(x)\) that is the inverse of a Fuchsian function of the \(1\)st family, and adjoin it to system \Go{en-eq-1609-1}{(1)} to form system (1 bis). The principal domain \(\Delta\) of this system will be a regular multiple of \(D\), provided that we admit algebraic elements. Moreover, \(\Delta\) will be a multiple of a domain contained in the principal domain of \(y_{p+1}\), and since \Name{Green}'s function exists for the latter domain, it will exist a fortiori for \(\Delta\). We have seen, indeed, that the presence of algebraic elements does not prevent us from applying the method of sweeping out.

We can then construct a domain \(\Delta'\) that is a regular multiple of \(\Delta\) and is simply connected. Since it is a regular multiple of \(\Delta\), it will be a regular multiple of \(D\) as well. Moreover, since \Name{Green}'s function exists for \(\Delta\), it will exist a fortiori for \(\Delta'\).

\NFolio{PO07a}{21}\Head{\SecKey{4-s5}\HeadMark{4-h1630}{§ 5. The Functions v and z}§ 5. The Functions \(v\) and \(z\).}
Let \(D\) be any domain for which a \Name{Green}'s function exists.

We will now define the functions \(v\) and \(v_n\), as in the paper cited. We have already defined the functions \(u\) and \(u_n\); if \(x=\xi+i\eta\) is the complex variable under consideration, we have:
\[\begin{aligned}\Delta u&=\frac{d^{2}u}{d\xi^{2}}+\frac{d^{2}u}{d\eta^{2}}=0\\ \Delta u_n&=\frac{d^{2}u_n}{d\xi^{2}}+\frac{d^{2}u_n}{d\eta^{2}}=0.\end{aligned}\]
The equations
\[\EqKey{en-eq-1632-1}\left\{\begin{aligned}\frac{dv}{d\xi}&=-\frac{du}{d\eta},\quad \frac{du}{d\xi}=\frac{dv}{d\eta}\\ \frac{dv_n}{d\xi}&=-\frac{du_n}{d\eta},\quad \frac{du_n}{d\xi}=\frac{dv_n}{d\eta}\end{aligned}\right.\tag{1}\]
are therefore compatible and can be used to define \(v\) and \(v_n\). We finish defining these functions by requiring them to vanish at a point \(A\) distinct from \(O\); we then have:
\[\EqKey{en-eq-1632-2}v=\int\limits_{A}\left(\frac{du}{d\xi}d\eta-\frac{du}{d\eta}d\xi\right),\quad v_n=\int\limits_{A}\left(\frac{du_n}{d\xi}d\eta-\frac{du_n}{d\eta}d\xi\right).\tag{2}\]

We see at once that, since the sequences \(\frac{du_n}{d\xi}\) and \(\frac{du_n}{d\eta}\) converge uniformly (by \Name{Harnack}'s theorem) and have limits \(\frac{du}{d\xi}\) and \(\frac{du}{d\eta}\), the sequence \(v_n\) will converge uniformly and have limit \(v\); we will come back to this result later to make it more precise. Next, still following the paper cited, let us set:
\[z=e^{-(u+iv)},\quad z_n=e^{-(u_n+iv_n)}.\]
Clearly the sequence \(z_n\) has limit \(z\). The essential point is that the function \(z\) is single-valued on the domain \(D\) when that domain is simply connected.

Indeed, let us go back to the integrals \Go{en-eq-1632-2}{(2)} that define \(v\). They can have two kinds of periods: 1° a polar period, associated with the point \(O\), where the functions under the \(\int\) sign become infinite. This period equals \(2\pi\). And 2°, if \(D\) is not simply connected, there are cyclic periods associated with paths of integration that are closed without being equivalent to zero. If \(D\) is \NFolio{PO07a}{22}simply connected, these latter periods do not exist, so that \(v\) has only the period \(2\pi\); but when \(v\) increases by \(2\pi\), \(z\) does not change. This function is therefore single-valued.

\Right{C. Q. F. D.}
But we should look more closely at how these functions \(v_n\) and \(z_n\) are formed. First let \(C_0\) be the initial element, the one that contains the point \(O\). Outside \(C_0\) we have \(z_0=1\), and inside \(C_0\) we have
\[z_0=\frac{x-a}{x-a'}\frac{X-a'}{X-a},\]
an expression whose meaning I will explain: \(x\) is the independent variable, the affix of the point \(M\) with variable coordinates \(\xi\) and \(\eta\); \(a\) is the affix of the point \(O\), and \(a'\) is that of the point \(O'\) inverse to \(O\) with respect to the circle \(C_0\), so that the equation of the circle bounding \(C_0\) is:
\[\left|\frac{x-a}{x-a'}\right|=\text{const.}\]

\(X\) will be the affix of any point on this circle. It follows that the function \(z_0\) is not completely defined, since we can choose \(X\) arbitrarily on the circle; \(z_0\) is defined only up to a constant factor of absolute value one.

Having defined \(z_0\) in this way, let us see how successive sweepings out will take us from \(z_n\) to \(z_{n+1}\). We should note that the functions \(z_n\) can have discontinuities along the lines \(L\), that is, along the circles bounding the various elements; let us see what kind of discontinuities these are. First, \(u_n\) is continuous; so when we cross one of the lines of discontinuity, the absolute value of \(z_n\) does not change, but the same is not true of its argument \(-v_n\). The derivatives of \(u_n\), on the other hand, are discontinuous. Let \(ds\) be an arc element of one of the lines \(L\), and \(d\nu\) a line element normal to that line; let
\[\frac{du_n^0}{ds}, \frac{du_n^0}{d\nu}, \frac{du_n^1}{ds}, \frac{du_n^1}{d\nu}\]
be the derivatives of \(u_n\) taken along \(L\) or along the normal to \(L\), the superscript \(0\) corresponding to one side of the line \(L\) and the superscript \(1\) to the other. Likewise for the derivatives of \(v_n\). We have:
\[\frac{du_n^0}{ds}=\frac{du_n^1}{ds},\quad \frac{du_n^0}{d\nu}=\frac{du_n^1}{d\nu}+2\pi m',\]
\NFolio{PO07a}{23}where \(dm\) denotes what we have called the generating mass situated on \(ds\), and we set \(m'=\frac{dm}{ds}\) so that \(m'\) represents the density of this generating matter. On the other hand, equations \Go{en-eq-1632-1}{(1)} give us:
\[\frac{du_n}{ds}=-\frac{dv_n}{d\nu};\quad \frac{du_n}{d\nu}=\frac{dv_n}{ds},\]
and from this we conclude:
\[\EqKey{en-eq-1638-3}\frac{dv_n^0}{d\nu}=\frac{dv_n^1}{d\nu},\quad \frac{dv_n^0}{ds}=\frac{dv_n^1}{ds}+2\pi m'.\tag{3}\]

Now suppose that, to go from \(z_n\) to \(z_{n+1}\), we want to sweep out a certain element \(C_k\). I will first suppose that it is a holomorphic or polar element. Outside \(C_k\) we have:
\[z_{n+1}=z_n,\]
and inside \(C_k\):
\[\log\frac{z_{n+1}}{z_n}=-\int\log\frac{(x-\alpha)(A-\alpha')}{(x-\alpha')(A-\alpha)}dm.\tag{4}\]

In this expression, \(x\) is the independent variable; \(\alpha\) is the affix of a point lying on a line of discontinuity \(L\) and inside \(C_k\); \(\alpha'\) is the affix of the point inverse to \(\alpha\) with respect to \(C_k\), so that the circle bounding \(C_k\) has equation
\[\left|\frac{x-\alpha}{x-\alpha'}\right|=\text{const.}\]

\(A\) is the affix of any point on the circle bounding \(C_k\), chosen arbitrarily but once and for all; \(dm\) is the generating mass situated on the infinitesimal arc \(ds\) of the line \(L\), whose center of gravity is \(\alpha\). Finally, the integration must extend over all the lines of discontinuity inside \(C_k\). By equations \Go{en-eq-1638-3}{(3)} we can also write:
\[\log\frac{z_{n+1}}{z_n}=\int\log\frac{(x-\alpha)(A-\alpha')}{(x-\alpha')(A-\alpha)}d\left(\frac{v_n^0-v_n^1}{2\pi}\right),\tag{4 bis}\]
where \(v_n^0\) and \(v_n^1\) are the values of the function \(v_n\) on either side of the line of discontinuity near the point \(\alpha\) on that line.

If \(C_k\) is an \emph{infinite} element, that is, one that includes the part of the plane \emph{outside} the circle bounding \(C_k\), we have \(z_{n+1}=z_n\) outside the element \(C_k\); and in the element \(C_k\), which lies entirely outside the circle bounding \(C_k\): \NFolio{PO07a}{24}\[\log\frac{z_{n+1}}{z_n}=\int\log\frac{(x-\alpha)(A-\alpha')}{(x-\alpha')(A-\alpha)}d\left(\frac{v_n^1-v_n^0}{2\pi}\right).\tag{4 ter}\]

Finally, if \(C_k\) is an algebraic element and if \(C_k\) is a \(p\)-fold disk, we have \(z_{n+1}=z_n\) outside \(C_k\), and inside \(C_k\):
\[\log\frac{z_{n+1}}{z_n}=\int\log\frac{\left(\sqrt[p]{x}-\sqrt[p]{\alpha}\right)\left(\sqrt[p]{A}-\sqrt[p]{\alpha'}\right)}{\left(\sqrt[p]{x}-\sqrt[p]{\alpha'}\right)\left(\sqrt[p]{A}-\sqrt[p]{\alpha}\right)}d\left(\frac{v_n^0-v_n^1}{2\pi}\right).\tag{4 quater}\]

We see that, because the points \(A\) can be chosen arbitrarily on the circle bounding the element \(C_k\), the successive functions \(z_n\) are defined only up to a constant factor of absolute value \(1\); and even then this factor is constant only so long as we do not cross one of the lines of discontinuity, for it can change abruptly when we cross these lines.

Take a path that neither crosses nor touches any of these lines of discontinuity, that is, any of the circles bounding the various elements, and consider the integral:
\[\int dv_n=\int\left(\frac{du_n}{d\xi}d\eta-\frac{du_n}{d\eta}d\xi\right),\]
taken along such a path. Since the path has no point in common with any of the lines of discontinuity, we can construct a region that contains our path and in which there are no lines of discontinuity. In this region all the functions \(u_n\) are harmonic, and we can apply \Name{Harnack}'s theorem to them. So the sequences of \(\frac{du_n}{d\xi}\) and \(\frac{du_n}{d\eta}\) converge uniformly, and \(\int dv_n\) tends to \(\int dv\).

If we now suppose that our path, lying entirely inside an element \(C_k\), crosses a line of discontinuity \(L\), the same reasoning no longer applies directly. Indeed, the functions \(u_n\) are all positive and increase with \(n\); moreover, they are harmonic in the region under consideration for infinitely many values of \(n\), namely those corresponding to the successive sweepings out of the element \(C_k\), because after each such sweeping out no generating masses remain in \(C_k\). So by \Name{Harnack}'s theorem the sequence of the \(u_n\) and that of the \(\frac{du_n}{d\xi}\) converge uniformly, provided we give \(n\) only these particular values. But since \(u_n\) increases with \(n\), we can conclude that the sequence of the \(u_n\) will still converge uniformly for all integer values of \(n\); but the same conclusion \NFolio{PO07a}{25}does not necessarily follow for the derivatives \(\frac{du_n}{d\xi}\), which do not necessarily increase with \(n\). Let us divide our path into two parts separated by the point of intersection \(P\) of the path and the line \(L\). It would be enough to prove the theorem for these two parts. Let \(PM\) be one of them; if we could give an upper bound \(\lambda\) for the derivatives of \(u_n\), even at \(P\), the theorem would be proved. Indeed, what we want to prove is that we can take \(n\) large enough that
\[\int\limits_{PM}(dv-dv_n)<\varepsilon,\]
whatever \(\varepsilon\) may be.

To do this we divide \(PM\) into two parts \(PN+NM\); if \(s\) is the length of the arc \(PN\), and \(\lambda\) the upper bound we have just been speaking of, we have
\[\int\limits_{PN}(dv-dv_n)<s\lambda,\]
and we can take \(N\) close enough to \(P\) that \(s\lambda<\frac{\varepsilon}{2}\). Once the point \(N\) is chosen, since \(NM\) no longer reaches the line \(L\), we could take \(n\) large enough that
\[\int\limits_{NM}(dv-dv_n)<\frac{\varepsilon}{2}.\]

We are thus led to look for this upper bound \(\lambda\), and to do so we must study how the masses are distributed on the lines \(L\). Let a mass \(m\) be situated inside a disk \(C_k\), at \(A\); let \(B\) be a point on the circle bounding \(C_k\), \(R\) the radius of this circle, and \(O\) its center. Let us sweep out the disk \(C_k\). The mass \(m\) will spread over the entire circle bounding \(C_k\); let \(\delta\) be the density of the matter spread in this way near \(B\). We see that \(\frac{\delta}{m}\) is a function of the three distances \(OA\), \(OB\), \(AB\), and that this function becomes infinite only for \(AB=0\). If the point \(A\) traces out a line of discontinuity \(L\) inside \(C_k\), and \(B\) is a fixed point on the circle bounding \(C_k\) but not on \(L\), we can therefore give an upper bound for \(\frac{\delta}{m}\).

Suppose, then, that \(B\) is a point on a circle bounding \(C_k\), but is not at an intersection of \(C_k\) with another line of discontinuity; I want to find an upper bound for the density of the attracting matter at this \NFolio{PO07a}{26}point. This density can change in only two cases: 1° when we sweep out \(C_k\); 2° when we sweep out one of the elements to which \(B\) belongs. In the \(2\)nd case the density becomes zero. In the \(1\)st case a negative mass of absolute value at most \(1\) is distributed at various points \(A\) of \(C_k\); we sweep it out to the circle bounding \(C_k\). The points \(A\) are on the lines of discontinuity inside \(C_k\), and since the point \(B\) is not on one of these lines, we can give a lower bound for the distance \(AB\), and hence, by what precedes, for the ratio \(\frac{\delta}{m}\) of the increase \(\delta\) in density at \(B\), due to sweeping out a mass \(m\) situated at \(A\), to the mass \(m\) itself. We thus have an upper bound for \(\frac{\Sigma\delta}{\Sigma m}\), and since \(\Sigma m\) is at most \(1\), we have a bound \(H\) for \(\Sigma\delta\), that is, for the total increase in density at \(B\) due to sweeping out \(C_k\). \emph{If we suppose that between two consecutive sweepings out of \(C_k\) we always sweep out one of the elements to which \(B\) belongs}, we see that before each sweeping out of \(C_k\) the density at \(B\) is zero. After this sweeping out it takes a value less than \(H\), the bound for \(\Sigma\delta\), and keeps that value until we sweep out one of the elements to which \(B\) belongs, when it becomes zero again. \emph{So the density at \(B\) is bounded.}

I now say that the derivatives \(\frac{du_n}{d\xi}\) and \(\frac{du_n}{d\eta}\) are bounded at \(B\). To see this, draw a small circle \(K\) around \(B\). Let \(\varphi_n\) be the logarithmic potential due to the attraction of the masses inside \(K\), all of which lie on the circle bounding \(C_k\); since the densities are bounded, \(\varphi_n\) and its derivatives will be bounded. The function \(u_n\), which is less than \(u\), is bounded. So the difference \(u_n-\varphi_n\) is bounded inside \(K\) and on its bounding circle; moreover, this difference \(u_n-\varphi_n\) is harmonic inside \(K\). By \Name{Harnack}'s theorem we can therefore find an upper bound for the derivatives of \(u_n-\varphi_n\), and consequently for those of \(u_n\), since the derivatives of \(\varphi_n\) are bounded.

\Right{C. Q. F. D.}
What precedes would not apply to a point \(B\) at the intersection of two lines of discontinuity. We would see, in fact, that at such a point the density could become logarithmically infinite (I mean that the density at a point \(B'\) of \(C_k\) very close to \(B\) is of the order of the logarithm of the distance \(BB'\)). The same is true of the derivatives of \(u_n\). The function \(u_n\) itself, on the other hand, is always less than \(u\) and remains finite.

But we can always keep our paths of integration from passing through these intersections of the lines of discontinuity. The result would be the \NFolio{PO07a}{27}same, though, if we did take them through these points, for although \(\frac{du_n}{d\xi}\) becomes logarithmically infinite, the integral \(\int\frac{du_n}{d\xi}d\eta\) would remain finite. It follows that the integral
\[\int(dv-dv_n),\]
taken along any path, tends to zero as \(n\) increases indefinitely.

We have seen that the functions \(z_n\) are defined only up to a constant factor of absolute value \(1\) that can change abruptly when we cross one of the lines \(L\), or, what amounts to the same thing, that the functions \(v_n\) are defined only up to a constant that changes abruptly when we cross one of the lines \(L\). So besides the continuous changes
\[\frac{du_n}{d\xi}d\eta-\frac{du_n}{d\eta}d\xi\]
that the functions \(v_n\) undergo as we trace out any path, they undergo jumps when we cross a line \(L\).

To finish defining the \(v_n\), we can stipulate that these jumps must be zero at certain points of certain lines \(L\). But they cannot be zero everywhere. Indeed, consider the integrals
\[\int dv,\quad \int dv_n,\]
taken along any closed path. They are equal to \(2\pi\) times the sum of the masses inside the contour of integration. For \(v\), there can be only the mass \(+1\) at the point \(O\); for \(v_n\), there can also be negative masses on the lines \(L\). So if the contour encloses the point \(O\), the \(1\)st integral will equal \(2\pi\) and the \(2\)nd will generally be less than \(2\pi\); if the contour does not enclose the point \(O\), the \(1\)st integral will equal \(0\) and the \(2\)nd will generally be negative.

\Head{\SecKey{4-s6}\HeadMark{4-h1656}{§ 6. The Functions up}§ 6. The Functions \(u_{p\cdot n}\).}
We said that the resulting function \(u\) was independent of the order of the sweepings out; but so far we have supposed these were arranged so that we could find a function \(u_n\) \emph{whose index \(n\) is a finite integer} and for which any given element had been swept out as many times as we like. We were then treating the series \NFolio{PO07a}{28}\[u=u_0+(u_1-u_0)+\cdots+(u_{n+1}-u_n)+\cdots\]
as an ordinary series; we can also treat it as a double series.

Suppose we have a sequence of functions \emph{with two indices, \(u_{np}\)}. The \(1\)st, \(u_{00}\), will be the one we have so far called \(u_0\); \(u_{0\cdot n+1}\) will be derived from \(u_{0\cdot n}\) by sweeping out a certain element \(C_k\); \(u_{10}\) will be the limit of \(u_{0\cdot n}\) for \(n=\infty\); \(u_{1\cdot n+1}\) will be derived from \(u_{1\cdot n}\) by a sweeping out; \(u_{20}\) will be the limit of \(u_{1\cdot n}\) for \(n=\infty\); and so on. We will derive \(u_{p\cdot n+1}\) from \(u_{p\cdot n}\) by a sweeping out, and \(u_{p+1\cdot 0}\) will be the limit of \(u_{p\cdot n}\) for \(n=\infty\). Clearly we will have:
\[u_{p+1\cdot m}>u_{p+1\cdot 0}>u_{p\cdot n+1}>u_{p\cdot n}>u_{p\cdot 0}>\cdots>u_{00}>0.\]

As above, we would see that
\[u>u_{p\cdot n},\]
which would show that the sequence of the \(u_{p\cdot n}\), as \(n\) and then \(p\) tend to \(\infty\), has a limit \(\leqq u\); and since by \Name{Harnack}'s theorem this limit is a harmonic function, it is greater than the \(u_n\) we considered in the preceding sections. It is therefore \(\geqq u\), and so it equals \(u\). It is still the argument at the end of \Go{en-4-s3}{§ 3} that applies unchanged.

We can, for example, consider a series of domains
\[d_0, d_1, d_2, \ldots\]
contained in our domain \(D\) and such that each is contained in the next. Moreover, each of them will be made up of a finite number of elements of \(D\). We then suppose that the sweepings out that take us from \(u_{0n}\) to \(u_{0n+1}\) are carried out only on the elements of \(d_0\), and in such a way that each is swept out infinitely many times; that the sweepings out that take us from \(u_{1\cdot n}\) to \(u_{1\cdot n+1}\) are carried out only on the elements of \(d_1\), again in such a way that each is swept out infinitely many times; and so on.

Under these conditions it is clear that \(u_{1\cdot 0}\) is harmonic throughout the domain \(d_0\) and zero (like all the functions \(u_{0\cdot n}\)) outside that domain and on its boundaries; that \(u_{2\cdot 0}\) is harmonic throughout the domain \(d_1\) and zero (like all the functions \(u_{1\cdot n}\)) outside that domain and on its boundaries; and so on.

All the conclusions of the preceding sections apply unchanged; we can define the functions \(v_{np}\) and \(z_{np}\) from the \(u_{np}\), just as we defined the \(v_n\) and the \(z_n\) from the \(u_n\). We might only ask whether we can still, as in the preceding section, bound the density of the generating masses at a point \(B\), and whether the conclusions drawn from this bound still hold. To do this, \NFolio{PO07a}{29}as we said, we must (if \(B\) is on the circle bounding \(C_k\)) always sweep out one of the elements to which \(B\) belongs between two consecutive sweepings out of \(C_k\). Clearly we can meet this condition for the functions \(u_{0n}\) if \(B\) is inside the domain \(d_0\) and \emph{not on its boundary;} for the functions \(u_{1\cdot n}\) if \(B\) is inside the domain \(d_1\) and not on its boundary; and so on. So wherever \(B\) is, we can take \(p\) large enough that the condition will remain satisfied once we have formed the function \(u_{p\cdot 1}\). We can therefore reason as in the preceding section and conclude that
\[\int(dv-dv_{pn}),\]
taken along any path, tends to zero as we let \(n\) and then \(p\) tend to infinity.

In the paper cited (Bull. Soc. Math.) we considered only the functions
\[u_{1\cdot 0}, u_{2\cdot 0}, \ldots, u_{p\cdot 0} \ldots,\]
which are the \Name{Green}'s functions for the successive domains
\[d_0, d_1, \ldots, d_{p-1} \ldots.\]

The advantage there was that the function \(u_{p\cdot 0}\) is harmonic inside the domain \(d_{p-1}\), so that the function \(z_{p\cdot 0}\) is single-valued and continuous in the domain \(d_{p-1}\) (which is not the case for the functions \(z_n\), which, as we have seen, can have jumps). We thus avoided part of the discussion in the preceding section. I thought, though, that this discussion was instructive in itself, and for that reason I did not want to use the same device here.

\Head{\SecKey{4-s7}\HeadMark{4-h1665}{§ 7. Properties of the Function z}§ 7. Properties of the Function \(z\).}
Let us now vary the position of the point \(O\) and move it to \(O'\) (so the notation \(O'\) no longer has the same meaning as in \Go{en-4-s3}{§ 3}; \(O\) and \(O'\) simply denote any two points of the domain \(D\)). We can form two \Name{Green}'s functions \(u\) and \(u'\) that become logarithmically infinite, one at \(O\), the other at \(O'\), and these are the two functions I want to compare.

We can arrange the sweepings out either as in \Go{en-4-s3}{§ 3} or as in \Go{en-4-s6}{§ 6}. In the first case we will have a sequence of functions \(u_n\), in the second a sequence of functions \(u_{pn}\) with two indices; but the two sequences have the same limit. We will denote by \(u'_n\), \(u'_{pn}\), \(v'_n\), \(v'_{pn}\), \(z'_n\), \(z'_{pn}\) the functions that are to \(u'\) what \(u_n\), \(u_{pn}\), \(v_n\), \(v_{pn}\), \(z_n\), \(z_{pn}\) are to \(u\).

\NFolio{PO07a}{30}Consider in particular the functions \(z_{p\cdot 0}\) and \(z'_{p\cdot 0}\); let \(a_p\) be the value of \(z_{p\cdot 0}\) at \(O'\) and \(a'_p\) that of \(z'_{p\cdot 0}\) at \(O\). I say that \(z_{p\cdot 0}\) can take the value \(a_p\) only once. Indeed, take the integral:
\[\EqKey{en-eq-1668-1}\int\frac{dz_{p\cdot 0}}{z_{p\cdot 0}-a_p},\tag{1}\]
along the boundary of the domain \(d_{p-1}\); it equals \(2i\pi\). For when we go around this boundary, the point \(z_{p\cdot 0}\) will trace out a circle of radius \(1\), since \(u_{p\cdot 0}\) is zero on the entire boundary, and it will trace out this circle once and only once. Indeed, \(\int dv_{p\cdot 0}\) equals \(2\pi\), since for this function \(u_{p\cdot 0}\) there is no generating mass inside the domain \(d_{p-1}\) other than a mass \(+1\) at the point \(O\). The point \(a_p\), moreover, is inside the circle of radius \(1\) traced out by the point \(z_{p\cdot 0}\); the integral \Go{en-eq-1668-1}{(1)} equals \(2i\pi\). Now this integral equals \(2i\pi\) times the number of times the function \(z_{p\cdot 0}\) takes the value \(a_p\) inside \(d_{p-1}\). So the function takes this value only once.

\Right{C. Q. F. D.}
There can be no objection to this proof here, for the domain \(d_{p-1}\) consists of a finite number of elements, so its boundary consists of a finite number of circular arcs. The function \(u_{p\cdot 0}\) can thus be defined, as Mr. \Name{Schwarz} has shown, by means of a linear differential equation with rational coefficients, in the same way as Fuchsian functions. We could also use any of the methods for giving a complete proof of \Name{Derichlet}'s principle when the boundary of the domain under consideration is formed of analytic curves, or, more generally, when it has a well-defined radius of curvature. (Cf. loco cit.\Qm{8}\Qt{8}{``in the place cited''} American Journal, pages 227, 228, 229.) There would be nothing to change.

We are therefore sure that \(u_{p\cdot 0}\) does tend to \(0\) as we get closer and closer to the boundary of \(d_{p-1}\), and we can apply the results above not only inside \(d_{p-1}\) but also on its boundary. We would prove in the same way that \(z'_{p\cdot 0}\) can take the value \(a'_p\) only once.

Now let \(\rho_p\) and \(\varphi_p\) be the absolute value and argument of \(a_p\), and consider the ratio:
\[R=z'_{p\cdot 0}\frac{\rho_pz_{p\cdot 0}-e^{i\varphi_p}}{z_{p\cdot 0}-\rho_pe^{i\varphi_p}}.\]

I say that inside \(d_{p-1}\) this ratio can become neither zero nor infinite. Indeed, since \(z'_{p\cdot 0}\) and \(z_{p\cdot 0}\) are finite inside this domain, \(R\) could become zero or infinite only in the following cases:

\NFolio{PO07a}{31}1° Either \(z'_{p\cdot 0}=0\), which can happen only at the point \(O'\).

2° Or \(\rho_pz_{p\cdot 0}-e^{i\varphi_p}=0\), which is impossible since \(\rho_p<1\), \(|z_{p\cdot 0}|<1\), \(|e^{i\varphi_p}|=1\).

3° Or \(z_{p\cdot 0}-\rho_pe^{i\varphi_p}=0\), that is, \(z_{p\cdot 0}=a_p\); this holds at \(O'\) by hypothesis, and cannot hold at any other point by the theorem we have just proved.

So this could happen only at the point \(O'\), and at that point the numerator and denominator vanish and the fraction remains finite.

So \(\log|R|\) is a harmonic function inside \(d_{p-1}\).

Moreover, as we trace out the boundary of \(d_{p-1}\), we have
\[|z_{p\cdot 0}|=|z'_{p\cdot 0}|=|R|=1,\]
hence \(\log|R|=0\). Since this function vanishes on the boundary of the domain and is harmonic throughout the domain, it must vanish throughout the domain. So \(R\) is a constant whose absolute value is \(1\).

To determine this constant I will give the functions their values at the point \(O\), that is:
\[z'_{p\cdot 0}=a'_p,\quad z_{p\cdot 0}=0,\quad R=\frac{a'_p}{\rho_p}.\]

\emph{So we have the following linear relation between \(z'_{p\cdot 0}\) and \(z_{p\cdot 0}\):}
\[\EqKey{en-eq-1681-2}z'_{p\cdot 0}=\frac{a'_p}{\rho_p}\frac{z_{p\cdot 0}-\rho_pe^{i\varphi_p}}{\rho_pz_{p\cdot 0}-e^{i\varphi_p}}.\tag{2}\]

Now let
\[a=\rho e^{i\varphi}\]
be the value of \(z\) at the point \(O'\), and \(a'\) the value of \(z'\) at the point \(O\). Let \(p\) increase indefinitely. Then \(z_{p\cdot 0}\), \(z'_{p\cdot 0}\), \(a_p\), \(\rho_p\), \(\varphi_p\), \(a'_p\) will tend to \(z\), \(z'\), \(a\), \(\rho\), \(\varphi\), \(a'\), and in the limit relation \Go{en-eq-1681-2}{(2)} becomes
\[z'=\frac{a'}{\rho}\frac{z-\rho e^{i\varphi}}{\rho z-e^{i\varphi}}.\tag{3}\]

Thus \emph{the two functions \(z\) and \(z'\) are linked by a linear relation}. That is not all; \(z'\) can vanish only once, namely at the point \(O'\). So \(z\) can take the value \(a\) only once, that is, the value it takes at the point \(O'\); \emph{and since \(O'\)} is arbitrary, \emph{the function \(z\) cannot take the same value more than once.}

\NFolio{PO07a}{32}\Head{\SecKey{4-s8}\HeadMark{4-h1684}{§ 8. Conformal Representation of the Domain D on a Disk}§ 8. Conformal Representation of the Domain \(D\) on a Disk.}
Let us sum up the results. We have seen that there is an analytic function \(z\) on the domain \(D\) that can take only values of absolute value less than \(1\), and can take each of these values only once; but we do not yet know whether it can take all of them. In other words, draw in the \(z\)-plane the disk \(K\) with center \(O\) and radius \(1\). We will have a conformal representation of the disk \(K\) on the domain \(D\), such that to every point of \(D\) there corresponds one and only one point of \(K\), and to every point of \(K\) there can correspond at most one point of \(D\). But we do not yet know whether every point of \(K\) has a corresponding point in \(D\). This is what remains to be established.

We are thus led to distinguish two sets of points in \(K\): 1° the set \(E\) of points of \(K\) to which a point of \(D\) corresponds; 2° the set \(E_1\) of points of \(K\) to which no point of \(D\) corresponds. I intend to prove that the set \(E\) covers the whole interior of \(K\) and that the set \(E_1\) reduces to the circle bounding \(K\).

Observe first that around every point of \(E\) we can draw a circle with a radius small enough that all points inside the circle also belong to \(E\). Indeed, since the function \(z\) is analytic, every region of \(D\) will correspond to a region of \(K\). So the set \(E\) contains no isolated points and is contained in its own derived set \(E'\). On the other hand, \(E'\) will contain points outside \(E\) that make up the \emph{boundary} of \(E\).

The various elements \(C_k\) of \(D\) will correspond to regions \(\gamma_k\) in the disk \(K\); all these regions will be part of \(E\). Two of these regions can have points in common only if they correspond to two \emph{contiguous} elements of \(D\), that is, two elements such that some points of one are identical to some points of the other, since to a point of \(K\) there can correspond only one point of \(D\) (cf. \Go{en-4-s2}{§ 2}). I note, on the other hand, that the set \(E\) is \emph{simply connected}; I mean that if a closed curve is part of \(E\), all points inside that curve will also be part of \(E\). This follows from the fact that the domain \(D\) is itself simply connected.

So if all the points of a closed curve \(C\) belong to \(E\), that is, have their images in \(D\), these images together will also form a closed curve. Since \(D\) is simply connected, this curve will enclose a region belonging to \(D\). The images in \(K\) of the various points of this region will in turn form a region that can be none other than the region bounded by \(C\).

\NFolio{PO07a}{33}If \(C\) is a circle with center \(O\), there will be no point of \(E_1\) inside this circle. So if there are no points of \(E_1\) at distance \(a\) from \(O\), there will be none at a distance less than \(a\) either.

With this in place, we will give a first proof of our proposition, based on \Name{Osgood}'s method.

Let \(q\) be any point on the boundary of \(E\), and let \(q_1\) and \(q_2\) be two other points of \(E_1\), otherwise arbitrary. Let us construct a Fuchsian function:
\[\varphi(w),\]
defined as follows: 1° it must not take any of the three values
\[q, q_1, q_2.\]

2° The generating polygon will have all its vertices on the fundamental circle (that is, it will belong to the \(2^{\text{e}}\)rd family); it will be a quadrilateral whose sides are paired so that paired sides are adjacent (that is, it will be of genus \(0\)). As \(w\) approaches one of the four vertices, \(\varphi(w)\) will tend to \(q\), \(q_1\), \(q_2\), or \(q_1\), in that order (so that our function \(\varphi(w)\) will be linked to the modular function by a simple linear relation).

3° In addition, we will have
\[\varphi(0)=0.\]

Now set:
\[z=\varphi(w).\]
We see that \(w\) is a many-valued function of \(z\) and that it can take only values of absolute value less than \(1\). As \(z\) tends to \(q\), the absolute value of every determination of \(w\) tends to one. To be precise: if among all the determinations of \(w\) the one with the smallest absolute value is \(w_0\), then \(|w_0|\) is greater than a function \(\theta(|z-q|)\) that tends to one as \(|z-q|\) tends to zero.

I note further that \emph{inside \(\mathbf{E}\)} the function \(w\) can be regarded as single-valued. Indeed, since this set \(\mathbf{E}\) is simply connected, a closed curve drawn in \(E\) can enclose only points of \(E\); it can therefore enclose none of the three singular points \(q\), \(q_1\), \(q_2\). We will choose the determination of \(w\) that vanishes for \(z=0\).

Now set
\[t=\log\left|\frac{1}{w}\right|.\]
This function \(t\) will be harmonic in \(E\) except at \(O\), where it becomes logarithmically infinite; moreover, it is always positive.

\NFolio{PO07a}{34}Let us compare it with one of the functions \(u_n\); these functions, harmonic in \(D\), will also be harmonic on \(K\), since the representation of \(D\) on \(K\) is conformal. The only exceptions will be the point \(O\), where these functions become logarithmically infinite, and the lines corresponding to the lines of discontinuity \(L\) of the preceding sections, of which they are the images in \(K\). Near these lines, which we will call \(l\), the functions \(u_n\) behave like logarithmic potentials generated by \emph{negative} masses spread over the lines.

The difference \(t-u_n\) will therefore be a harmonic function (even at the point \(O\)) except on the lines \(l\), where it will behave like a logarithmic potential generated by \emph{positive} masses spread over these lines. It can therefore have \emph{maxima}, but no minima.

Now let \(e_n\) be the set of points belonging to the various elements that had to be swept out in succession to get \(u_n\). On the boundary of \(e_n\) and outside \(e_n\), we have:
\[t>0,\quad u_n=0,\quad t-u_n>0.\]
So inside \(e_n\) too (where there can be no minima) we have:
\[t-u_n>0\quad t>u_n.\]
And since this holds whatever \(n\) may be, in the limit we have in \(E\):
\[t\geqq u.\]

But we can find a sequence of points
\[m_1, m_2, \ldots, m_h, \ldots\]
that belong to \(E\) and get closer and closer to \(q\), since \(q\) is part of \(E'\). We then have
\[\lim m_h=q,\quad \lim\theta(|m_h-q|)=1.\]

Let \(t_h\) and \(w_h\) be the values of \(t\) and \(w\) corresponding to \(m_h\). We will have
\[|w_h|>\theta(|m_h-q|),\quad \lim|w_h|=1,\quad \lim t_h=0.\]

Now \(u=\log\left|\frac{1}{z}\right|\) and reduces to \(\log\left|\frac{1}{m_h}\right|\) for \(z=m_h\). The inequality \(t>u\) therefore gives us
\[t_h>\log\left|\frac{1}{m_h}\right|>0.\]

So we have
\[\lim\log\left|\frac{1}{m_h}\right|=0,\]
\NFolio{PO07a}{35}and in the limit
\[\log\left|\frac{1}{q}\right|=0,\quad |q|=1.\]

The point \(q\) is therefore on the circle bounding the disk \(K\), and since \(q\) is arbitrary, all points of the boundary lie on this circle. In other words, \(\mathbf{E}\) includes every point inside \(\mathbf{K}\).

\Right{C. Q. F. D.}
We will give a second proof of the same proposition.

Note first that the \(u_n\), considered as functions of \(z\), will behave like logarithmic potentials; and \emph{the generating masses will be the same as the corresponding masses when we regarded the \(u_n\) as functions of \(x=\xi+i\eta\)}. I do not mean that the \emph{densities} remain the same, because areas and lengths in \(K\) are not equal to areas and lengths in \(D\); but in two corresponding regions, or on two corresponding arcs, the total amounts of attracting matter are the same. I make this remark in passing, though it will play no essential part in the proof that follows, because it follows directly from the properties of conformal representation.

We will use one of \Name{Green}'s theorems, which is as follows. Let \(V\) and \(V'\) be two potentials, logarithmic for example. We have the identity:
\[\EqKey{en-eq-1709-1}\sum mV'=\sum m'V.\tag{1}\]
The masses \(m\) are those that generate the potential \(V\), and each must be multiplied by the value of \(V'\) at the point occupied by that mass. Likewise, the masses \(m'\) are those that generate \(V'\), and each must be multiplied by the corresponding value of \(V\).

We will apply this theorem:

1°. To the function \(u\) regarded as a function of \(z\); it is a logarithmic potential generated by a mass \(+1\) at the point \(O\) and by negative masses \(-m\) distributed on the circle bounding \(K\).

2°. To the function \(u_n\) regarded as a function of \(z\); it is a logarithmic potential generated by a mass \(+1\) at the point \(O\) and by negative masses \(-m_n\) distributed on the lines of discontinuity \(l\).

\(3^{\circ}\). To an auxiliary potential \(w\) that we will now define.

Let
\[|z|=r=e^{-u}.\]

Let \(W\) be a logarithmic potential due to masses \(\mu\), all positive and all situated inside \(K\), about which I make the following assumptions:

\NFolio{PO07a}{36}1° That the sum of the masses \(\mu\) between two circles concentric with \(K\) and of radii \(r'\) and \(r'+dr'\)---that this sum, I say, equals \(h'dr'\), where \(h'\) is any positive, finite function of \(r'\).

2° That if there are points of \(E_1\) on the circle of radius \(r'\), all the masses \(\mu\) on that circle are at points of \(E_1\).

If, then, \(r'\) and \(\theta'\) are the polar coordinates of the attracting mass \(\mu\), and \(r=e^{-u}\) and \(\theta=-v\) are those of the point attracted, we have:
\[W=\sum\mu\log\frac{1}{\sqrt{r^2+r'^2-2rr'\cos(\theta-\theta')}}.\]

Let \(W'\) be the potential we derive from \(W\) by \emph{sweeping out} the disk \(K\); it is due to positive masses \(\mu'\) on the circle bounding \(K\), and it equals \(W\) outside \(K\) and on that circle. Finally, set
\[w=W-W'.\]

The potential \(w\) is then due to the masses \(\mu\) and \(-\mu'\); it is zero outside \(K\) and on the circle bounding \(K\). Inside \(K\) we have:
\[w=\sum\mu\log\sqrt{\frac{r^2r'^2+1-2rr'\cos(\theta-\theta')}{r^2+r'^2-2rr'\cos(\theta-\theta')}}>0.\]

As we vary \(\theta-\theta'\), the radical on the right-hand side reaches its maximum for \(\theta-\theta'=0\), whatever \(r\) and \(r'\) may be (and they are \(<1\)). We therefore have:
\[w<\sum\mu\log\frac{1-rr'}{|r-r'|}=\int\limits_{0}^{1}h'dr'\log\frac{1-rr'}{|r-r'|}.\]

It is easy to see that the last expression is always finite and positive, that it vanishes for \(r=1\), and \emph{that if \(h'\) vanishes for \(r'=1\)}, if for example \(h'=1-r'\), it vanishes at the same rate as \(u\), so that the ratio of \(w\) to \(u\) remains finite. We can therefore find a positive quantity \(\lambda\) such that
\[\EqKey{en-eq-1722-2}w<\lambda u.\tag{2}\]

Applying formula \Go{en-eq-1709-1}{(1)} to \(u\) and \(u_n\) gives us:
\[(u-u_n)_0=\sum m_nu-\sum mu_n.\]

The left-hand side represents the value of \(u-u_n\) at the point \(O\), where the two masses \(+1\) are situated. On the right-hand side we must give \(u\) the values corresponding to the various masses \(m_n\), and \(u_n\) the values corresponding to the various masses \(m\). \NFolio{PO07a}{37}But these last masses are all on \(K\), and on this circle \(u_n\) is zero. We can therefore write:
\[\EqKey{en-eq-1724-3}(u-u_n)_0=\sum m_nu.\tag{3}\]

Now let us apply \Name{Green}'s theorem to \(u\) and \(w\); this gives:
\[w_0-\sum mw=\sum\mu u-\sum\mu'u,\tag{4}\]
where \(w_0\) is the value of \(w\) at \(O\). Likewise, applying it to \(u_n\) and \(w\) gives:
\[w_0-\sum m_nw=\sum\mu u_n-\sum\mu'u_n.\tag{5}\]

All the masses \(\mu'\) are on the circle \(K\), as are all the masses \(m\). Now on \(K\) we have:
\[w=u=u_n=0.\]

So we can write our equations as:
\[w_0=\sum\mu u\tag{4 bis}\]
and
\[w_0-\sum m_nw=\sum\mu u_n,\tag{5 bis}\]
or, subtracting and using \Go{en-eq-1722-2}{(2)},
\[\sum\mu(u-u_n)=\sum m_nw<\lambda\sum m_nu,\]
or, by \Go{en-eq-1724-3}{(3)},
\[\sum\mu(u-u_n)<\lambda(u-u_n)_0.\tag{6}\]
The difference \(u-u_n\) is always positive; but at the points of \(E_1\) we have \(u_n=0\). So if there are points of \(E_1\) on the circle of radius \(r'\), then, since all the masses \(\mu\) on that circle will be at those points, the corresponding value of \(u-u_n\) will be:
\[u=\log\frac{1}{r'}.\]

We therefore have
\[\sum\mu(u-u_n)>\int\limits_{\alpha}^{1}h'dr'\log\frac{1}{r'},\tag{7}\]
where \(\alpha\) is the shortest distance from the point \(O\) to the set \(E_1\); for if there are points of \(E_1\) for \(r'=\alpha\), there will also be some, as we showed above, for \(r'>\alpha\). So we have
\[\int\limits_{\alpha}^{1}h'dr'\log\frac{1}{r'}<\lambda(u-u_n)_0.\]

\NFolio{PO07a}{38}As \(n\) increases indefinitely, the difference \((u-u_n)_0\) tends to zero; so the same is true of the left-hand side, which means that \(\alpha\) tends to \(1\). We therefore have
\[\alpha=1,\]
which means that the set \(E_1\) reduces to the circle \(K\).

\Right{C. Q. F. D.}
\Head{\SecKey{4-s9}\HeadMark{4-h1731}{§ 9. Properties of the Uniformizing Functions}§ 9. Properties of the Uniformizing Functions.}
Consider any system
\[y_1, y_2, \ldots\tag{1}\]
of many-valued functions of \(x\). We saw in \Go{en-4-s4}{§ 4} that if \(D\) is the principal domain of this system, we can always find a simply connected domain \(D'\) that is a regular multiple of \(D\) and for which a \Name{Green}'s function \(u\) exists.

Since this domain \(D'\) is simply connected, \Go{en-4-s5}{§§ 5} and \Go{en-4-s8}{8} tell us that we can derive a function \(z\) from \(u\); and that if we draw in the \(z\)-plane the disk \(K\) with center \(O\) and radius \(1\), to every point of \(K\) there corresponds one and only one point of \(D'\), and conversely. Hence
\[y_1, y_2, \ldots, x\]
\emph{are single-valued functions of \(z\), \(x=\psi(z)\), \(y_i=\theta_i(z)\).}

I add that to every point at which the functions \(y_1\), \(y_2\), \(\ldots\), all exist, there will correspond a point inside \(K\), not a point on the circle bounding \(K\). To get this result we need only choose the auxiliary Fuchsian function of \Go{en-4-s4}{§ 4} suitably and allow algebraic elements. \emph{There are no Ausnahmsstellen\Qm{9}\Qt{9}{``exceptional points''}.}

Let us now look for the properties of these single-valued functions of \(z\),
\[x=\psi(z),\quad y_i=\theta_i(z).\]

We said that \(D'\) was a regular multiple of \(D\); this means that to every point \(M\) of \(D\) there correspond various points
\[M_1, M_2, \ldots\]
of \(D'\). If, moreover, the point \(M\) moves continuously in \(D\), the points \(M_1\), \(M_2\), \(\ldots\), will do the same in \(D'\). If \(M\) traces out an infinitesimal closed curve, so will \(M_1\), \(M_2\), \(\ldots\), but in general this will no longer be true if the closed curve traced out by \(M\) is not infinitesimal.

Now I say that if \(M_1\) traces out a finite closed curve, so will \(M_2\). This is because the domain \(D'\) is simply connected. Indeed, let \(C\) be the closed curve traced out by \(M_1\); it will bound a certain region \NFolio{PO07a}{39}in \(D'\). Let us divide this region into infinitely many infinitesimal regions. When \(M_1\) goes around the contour of one of these smaller regions, \(M_2\) will return to its initial value and trace out a closed curve. The same must therefore be true when \(M_1\) goes around the contour of the entire region.

So \(M_2\) is a \emph{single-valued} function of \(M_1\), and conversely. Let
\[M_2=\Omega(M_1)\]
be the function thus defined. If \(A\) is a curve or a region traced out by the point \(M_1\), then \(\Omega(A)\) will be the corresponding curve or region traced out by \(M_2\). For example, this region \(A\) may be one of the elements of the domain \(D'\), in which case \(\Omega(A)\) will be another element of \(D'\).

Now consider the functions
\[u_0, u_1, u_2, \ldots, u_n, \ldots\]
formed by starting at the point \(O\) and sweeping out in succession the elements
\[C_1, C_2, \ldots, C_n, \ldots\]
of the domain \(D'\).

Next form the functions
\[u'_0, u'_1, u'_2, \ldots, u'_n, \ldots\]
by starting at the point \(\Omega(O)\) and sweeping out in succession the elements
\[\Omega(C_1), \Omega(C_2), \ldots, \Omega(C_n), \ldots\]
of the domain \(D'\).

The corresponding elements \(C_n\) and \(\Omega(C_n)\) coincide geometrically, as do the points \(O\) and \(\Omega(O)\); so the operations will give the same results, and for any point \(M_1\) of the domain \(D'\) we have
\[u'_n[\Omega(M_1)]=u_n[M_1],\]
and in the limit:
\[u'[\Omega(M_1)]=u[M_1],\]
where we call \(u'\) and \(u\) the limits of the two sequences \(u'_n\) and \(u_n\).

Now \(u'\) and \(u\) are the \Name{Green}'s functions formed by starting at the two points \(\Omega(O)\) and \(O\), respectively. From these two functions we can form the two functions \(z\) and \(z'\) by the procedures of \Go{en-4-s5}{§ 5}. We saw in \Go{en-4-s7}{§ 7} that these two functions are linked by a linear relation. So the values of \(z\) corresponding to the two points
\[M_1, \Omega(M_1)\]
are linked by a linear relation. But these two points correspond to the \NFolio{PO07a}{40}same point \(M\) of the domain \(D\), and consequently to the same values of the functions:
\[y_i=\theta_i(z)\quad x=\psi(z).\]

So these functions \(\psi(z)\) and \(\theta_i(z)\) are left unchanged by certain linear relations. There are generally infinitely many of these linear relations, because there are generally infinitely many points of \(D'\) corresponding to the same point of \(D\). They naturally form a group; finally, like the substitutions of Fuchsian groups, they leave the circle \(K\) unchanged. This group, entirely analogous to Fuchsian groups, may be called \emph{Fuchsoid; thus our functions \(\psi(z)\), \(\theta_i(z)\) are left unchanged by the linear substitutions of a Fuchsoid group.}

\Head{\SecKey{4-s10}\HeadMark{4-h1744}{§ 10. Relations between Green’s Functions}§ 10. Relations between Green's Functions.}
Let us now compare the functions \(u_n\) for the domain \(D\) with those for the domain \(D'\), a regular multiple of \(D\).

Let \(M\) be a point of \(D\) and
\[\Omega_1(M), \Omega_2(M), \ldots\]
the corresponding points of \(D'\). The functions \(\Omega_1\), \(\Omega_2\), \(\ldots\) are continuous, but they may interchange when \(M\) traces out a closed curve in \(D\).

Consider the sequence of functions
\[u_0^{(1)}, u_1^{(1)}, \ldots, u_n^{(1)}, \ldots\]
for the domain \(D'\), formed by starting at the point \(\Omega_1(O)\) and sweeping out in succession the elements
\[\Omega_1(C_1), \Omega_1(C_2), \ldots, \Omega_1(C_n), \ldots.\]

Likewise, consider the sequence of functions
\[u_0^{(k)}, u_1^{(k)}, \ldots, u_n^{(k)}, \ldots\]
for the domain \(D'\), formed by starting at \(\Omega_k(O)\) and sweeping out in succession
\[\Omega_k(C_1), \Omega_k(C_2), \ldots, \Omega_k(C_n), \ldots.\]

By the preceding section we have, for any point \(M\):
\[u_n^{(k)}[\Omega_k(M)]=u_n^{(1)}[\Omega_1(M)].\]

Finally, consider the functions:
\[U_0, U_1, \ldots, U_n, \ldots,\]
\NFolio{PO07a}{41}for the domain \(D\), formed by starting at the point \(O\) and sweeping out in succession the following elements of \(D\):
\[C_1, C_2, \ldots, C_n, \ldots.\]

I will denote by \(C_0\) the element of \(D\) to which the point \(O\) belongs. Then the point \(\Omega_k(O)\) will belong to the corresponding element \(\Omega_k(C_0)\). The different elements \(\Omega_k(C_0)\) have no point in common.

Indeed, suppose two elements \(\Omega_i(C_0)\) and \(\Omega_k(C_0)\) have a point in common. Then all their points with the same coordinates must be identical, by one of the conditions stated in \Go{en-4-s2}{§ 2}. Now these two elements coincide geometrically, so all the corresponding points of the two elements would have to be identical. If, next, \(\Omega_i(C_1)\) is contiguous to \(\Omega_i(C_0)\), then \(\Omega_k(C_1)\) is contiguous to \(\Omega_k(C_0)\); so the two elements \(\Omega_i(C_1)\) and \(\Omega_k(C_1)\) would have identical points, and it would follow, as for \(\Omega_i(C_0)\) and \(\Omega_k(C_0)\), that these two elements must be identical. We would then see, step by step, that whatever point \(M\) we take, \(\Omega_i(M)\) would be identical to \(\Omega_k(M)\).

We must therefore accept that the two elements \(\Omega_i(C_0)\) and \(\Omega_k(C_0)\) cannot have any point in common, and the same would obviously hold for the two elements \(\Omega_i(C_n)\) and \(\Omega_k(C_n)\).

With this settled, I intend to prove that at any point of the domain \(D'\) we have
\[U_n=\sum\nolimits_{k}u_n^{(k)},\tag{1}\]
and first that
\[U_0=\sum\nolimits_{k}u_0^{(k)}.\]

Consider any point \(M\) of \(D'\); if it belongs to none of the \(\Omega_k(C_0)\), we have:
\[U_0=u_0^{(k)}=0.\]

If it belongs to one of the \(\Omega_k(C_0)\), it cannot belong to any of the other \(\Omega_i(C_0)\), so we have:
\[u_0^{(i)}=0\quad (\text{if }i\gtreqless k).\]
Besides, by the way the functions \(u_0\) are formed:
\[U_0=u_0^{(k)}.\]

So in every case we have
\[U_0=\sum\nolimits_{k}u_0^{(k)}.\]

Now I say that if
\[\EqKey{en-eq-1758-2}U_{n-1}=\sum\nolimits_{k}u_{n-1}^{(k)},\tag{2}\]
\NFolio{PO07a}{42}we also have
\[U_n=\sum\nolimits_{k}u_n^{(k)}.\]

Indeed, if the point \(M\) belongs to none of the \(\Omega_k(C_n)\), that is, to none of the elements we sweep out to go from the functions of index \(n-1\) to the functions of index \(n\), we have:
\[U_n=U_{n-1}\quad u_n^{(k)}=u_{n-1}^{(k)}.\]

If \(M\) belongs to one of the \(\Omega_k(C_n)\), it will belong to none of the other \(\Omega_i(C_n)\). We get the generating masses of the function \(U_{n-1}\) by adding together all the generating masses of the functions \(u_{n-1}^{(k)}\), by equation \Go{en-eq-1758-2}{(2)} and the definition of these generating masses. So by sweeping out all these masses we get:
\[U_n-U_{n-1}=\sum(u_n^{(k)}-u_{n-1}^{(k)}).\]

\Right{C. Q. F. D.}
What happens now as \(n\) increases indefinitely? \(u_n^{(k)}\) tends to a limit \(u^{(k)}\) that we suppose finite, and \(U_n\) tends to a limit \(U\) that may be infinite. So we have:
\[U=U_0+\sum\nolimits_{n}(U_n-U_{n-1})=\sum\nolimits_{k}u_0^{(k)}+\sum\nolimits_{n}\sum\nolimits_{k}(u_n^{(k)}-u_{n-1}^{(k)}).\]

Here we must sum first over \(k\), then over \(n\); but since the terms of these series are essentially positive, we can reverse the order and write:
\[U=\sum\nolimits_{k}u_0^{(k)}+\sum\nolimits_{k}\sum\nolimits_{n}(u_n^{(k)}-u_{n-1}^{(k)})=\sum\nolimits_{k}u^{(k)}.\]

Thus the necessary and sufficient condition for a \Name{Green}'s function to exist for the domain \(D\), that is, for the sequence of the \(U_n\) to have a finite limit, is that the series \(\sum\nolimits_{k}u^{(k)}\) converge.

If this condition is met, we see that since the functions \(U\) and \(u^{(k)}\) are harmonic and positive, by \Name{Harnack}'s theorem we also have
\[\frac{dU}{d\xi}=\sum\frac{du^{(k)}}{d\xi},\quad \frac{dU}{d\eta}=\sum\frac{du^{(k)}}{d\eta},\]
and consequently:
\[V=\sum v^{(k)};\quad Z=\prod z^{(k)},\]
where \(v^{(k)}\), \(z^{(k)}\), \(V\), \(Z\) are formed from \(u^{(k)}\), \(U\) as \(v\) and \(z\) were formed from \(u\) in \Go{en-4-s5}{§ 5} (the letter \(\Pi\) represents an infinite product).

But the variables \(z^{(k)}\) are linked by the linear relations that form the Fuchsoid group of the preceding section. \emph{We therefore take the various transforms \NFolio{PO07a}{43}of \(z\) under the linear substitutions of this Fuchsoid group and form their product. If this product converges, then a Green's function exists for the domain \(D\), and this product is precisely the function \(Z\) derived from this Green's function \(U\) by the procedures of \Go{en-4-s5}{§ 5}.}

\Head{\SecKey{4-s11}\HeadMark{4-h1767}{§ 11. Properties of the Fuchsoid Group}§ 11. Properties of the Fuchsoid Group.}
Let
\[\left(z,\frac{\alpha_iz+\beta_i}{\gamma_iz+\delta_i}\right)\]
be the most general substitution of our Fuchsoid group. Let \(u(D, O)\) denote the \Name{Green}'s function for the domain \(D\) that becomes infinite at the point \(O\). In this notation, the functions
\[u^{(k)}, U\]
of the preceding section will be denoted by
\[u[D', \Omega_k(O)],\quad u(D, O).\]

We will write \(z(D, O)\) for the function derived from \(u(D, O)\) as \(z\) was derived from \(u\) in \Go{en-4-s5}{§ 5}.

We will denote the function \(z[D', \Omega_1(O)]\) simply by \(z\), and this will be our new independent variable. We then have:
\[z[D', \Omega_k(O)]=\frac{\alpha_kz+\beta_k}{\gamma_kz+\delta_k},\]
the right-hand side corresponding to one of the substitutions of the Fuchsoid group. Accordingly, we must have \(\alpha_1=\delta_1=1\), \(\beta_1=\gamma_1=0\), so that the index \(1\) will correspond to the identity substitution.

We then have, by the preceding section:
\[z(D, O)=\prod\frac{\alpha_kz+\beta_k}{\gamma_kz+\delta_k}.\tag{1}\]

Now let \(\Omega_1(O')\) be any other point of \(D'\). By \Go{en-4-s7}{§ 7} we have
\[z[D', \Omega_1(O')]=\frac{az+b}{cz+d},\]
where \(a\), \(b\), \(c\), \(d\) are constants. We conclude that
\[z[D', \Omega_k(O')]=\frac{a(\alpha_kz+\beta_k)+b(\gamma_kz+\delta_k)}{c(\alpha_kz+\beta_k)+d(\gamma_kz+\delta_k)},\]
and we again find: \NFolio{PO07a}{44}\[z(D, O')=\prod z[D', \Omega_k(O')]=\prod\frac{a(\alpha_kz+\beta_k)+b(\gamma_kz+\delta_k)}{c(\alpha_kz+\beta_k)+d(\gamma_kz+\delta_k)}.\tag{2}\]

So the question is whether the sum
\[u(D, O)=-\sum\log\left|\frac{\alpha_kz+\beta_k}{\gamma_kz+\delta_k}\right|\]
converges, that is, whether a \Name{Green}'s function exists for the domain \(D\).

Now by a well-known theorem the necessary and sufficient condition for the series
\[\sum\log\left|\frac{\alpha z+\beta}{\gamma z+\delta}\right|\]
to converge is that the series
\[\sum\left(1-\left|\frac{\alpha z+\beta}{\gamma z+\delta}\right|\right)\]
converge absolutely, or that the series
\[\sum\left(1-\left|\frac{\alpha z+\beta}{\gamma z+\delta}\right|^2\right)\]
converge, or again that the same hold for the series:
\[\sum\left[1-\frac{(\alpha z+\beta)(\gamma z'+\delta)}{(\gamma z+\delta)(\alpha z'+\beta)}\right],\]
where \(z'\) denotes a quantity with the same argument as \(z\) and the same absolute value as \(\frac{1}{z}\); for indeed
\[\frac{\alpha z+\beta}{\gamma z+\delta},\quad \frac{\gamma z'+\delta}{\alpha z'+\beta}\]
are complex conjugates. Now this can be written (taking into account \(\alpha\delta-\beta\gamma=1\)):
\[\sum\frac{z'-z}{(\gamma z+\delta)(\alpha z'+\beta)}.\]

It is easy to see that for terms far out in the series, for which \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) have very large values, \(|\alpha z'+\beta|\) is approximately equal to \(|\gamma z'+\delta|\) and to \(|\gamma z+\delta|\).

\emph{Thus the necessary and sufficient condition for a Green's function to exist is that the series:}
\[\sum\frac{1}{|\gamma z+\delta|^2}\]
\emph{converge.}

\NFolio{PO07a}{45}Let us go back to the first chapter of my paper on Fuchsian functions and recall one of the arguments we used there. Let \(S\) be a small region surrounding the point \(z\), and let \(S_k\) (loco citato\Qm{10}\Qt{10}{``in the place cited''}) be what becomes of this region when we replace \(z\) by \(\frac{\alpha_kz+\beta_k}{\gamma_kz+\delta_k}\). We saw that the areas of these regions are in the same ratios as the quantities
\[\frac{1}{|\gamma_kz+\delta_k|^4},\]
and since the series \(\sum S_k\) certainly converges, the sum of all these areas always being less than the area of the fundamental circle, we concluded that the series
\[\sum\frac{1}{|\gamma z+\delta|^4}\]
always converges, which is the foundation of the theory of thetafuchsian functions.

In the case before us, we can draw the following conclusion: \emph{The necessary and sufficient condition for a Green's function to exist for the domain \(D\) is that the series}
\[\sum\sqrt{S_k}\]
\emph{converge.}

If this condition is met, and if \(D\) is simply connected, there is a function \(Z\) that takes at the different points of the domain \(D\) all the values inside the circle of radius \(1\), and takes each of them only once. It gives a conformal representation of the domain \(D\) on a disk. It is left unchanged by the substitutions of the Fuchsoid group.

If this condition is met, and if \(D\) is not simply connected, there is a function \(Z\) that satisfies the following condition under the substitutions of the Fuchsoid group:
\[Z\left(\frac{\alpha_kz+\beta_k}{\gamma_kz+\delta_k}\right)=M_kZ(z),\]
where \(M_k\) is a constant of absolute value \(1\).

What happens, finally, if the condition is not met? We could form thetafuchsian series, lambdafuchsian series, and so on, just as with ordinary Fuchsian functions; we would thus arrive at a complete study of the domain \(D\). But we will take another route.

\NFolio{PO07a}{46}\Head{\SecKey{4-s12}\HeadMark{4-h1782}{§ 12. The Domain D1 and Its Green’s Function}§ 12. The Domain \(D_1\) and Its Green's Function.}
I am going to use the results of Mr. \Name{Schwarz}'s alternating method. Let us return to our domain \(D\), about which we make no assumptions. Let \(C_0\) be an element of this domain in which the point \(O\) lies, and let \(C'_0\) be another element with the point \(O'\) as its center. We can always suppose that the point \(O\), which belongs to \(C_0\), belongs to no other element of \(D\) contiguous to \(C_0\), and likewise that the point \(O'\), which belongs to \(C'_0\), belongs to no other element of \(D\) contiguous to \(C'_0\).

Next let us construct a domain \(D_1\) contained in \(D\), which we get from \(D\) simply by removing the element \(C'_0\). The points of \(D\) that are part of \(C'_0\) without belonging to any other element of \(D\) contiguous to \(C'_0\) will not be part of \(D_1\); on the other hand, the points of the elements contiguous to \(C'_0\) will belong to \(D_1\) even when they are part of \(C'_0\).

First I say that a \Name{Green}'s function will exist for this domain \(D_1\). Indeed, let us form, as in \Go{en-4-s3}{§ 3}, the series of functions \(u_n\), starting at the point \(O\) and carrying out a series of successive sweepings out on the various elements of \(D_1\) (that is, on the various elements of \(D\) except \(C'_0\)). These functions \(u_n\) are logarithmic potentials generated by a positive mass \(+1\) at \(O\) and by various negative masses whose sum is \(-1\).

Let us look for the mean value of \(u_n\) on the circle bounding \(C'_0\). For a moment take polar coordinates \(r\) and \(\omega\), with the center of \(C'_0\), that is, the point \(O'\), as pole, and consider the integral:
\[J=\int u_nd\omega,\]
taken along a circle centered at \(O'\); we have:
\[r\frac{dJ}{dr}=\int\frac{du_n}{dr}rd\omega.\]

By \Name{Green}'s theorems this integral equals \(-2\pi\) times the sum of the generating masses inside the circle. This sum is less than \(1\) in absolute value; so we have:
\[2\pi>r\frac{dJ}{dr}>0.\]

If, then, \(r_0\) is the radius of the circle bounding \(C'_0\) and \(r_1\) is the shortest distance from \(O'\) to the boundary of \(D_1\), we have: \NFolio{PO07a}{47}\[J_0<J_1+2\pi\log\frac{r_0}{r_1}.\]

But \(J_1\) is zero since \(u_n\) is zero at every point of \(C'_0\) that is not part of \(D_1\); \(r_1\) is not zero, since we supposed that the point \(O'\) and the neighboring points were outside \(D_1\). So we have:
\[J_0=\int u_nd\omega<2\pi\log\frac{r_0}{r_1},\]
which means that the mean value of \(u_n\) on the circle bounding \(C'_0\) is less than \(\log\frac{r_0}{r_1}\); a fortiori, the minimum value of \(u_n\) on this circle is less than \(\log\frac{r_0}{r_1}\).

Let \(E_n\) be the set of arcs of this circle on which
\[u_n<\log\frac{r_0}{r_1}.\]

We see that \(E_n\) cannot be empty, whatever \(n\) may be. Moreover, \(E_{n+1}\) is contained in \(E_n\), since
\[u_{n+1}>u_n.\]

So there is at least one point \(M\) on the circle bounding \(C'_0\) such that, for all values of \(n\), we have
\[u_n<\log\frac{r_0}{r_1}.\]

At this point \(M\) the sequence of the \(u_n\) will converge; and since it cannot converge at one point without converging everywhere (see \Go{en-4-s3}{§ 3}), it will converge throughout the domain \(D_1\). The \Name{Green}'s function, which we will call \(u(D_1, O)\), therefore exists for this domain \(D_1\).

Let \(\delta\) be the part common to \(C'_0\) and \(D_1\); this will be a domain bounded on the outside by the circle bounding \(C'_0\) and on the inside by a closed curve \(L_0\), made up of a finite number of circular arcs belonging to the circles bounding the various elements contiguous to \(C'_0\). This closed curve \(L_0\) will form part of the boundary of \(D_1\).

We can check that the \Name{Green}'s function \(u(D_1, O)\) tends to zero as we approach \(L_0\). Indeed, this function is harmonic and consequently analytic on the circle bounding \(C'_0\), which lies entirely inside \(D_1\). We can therefore construct a function \(T\) that is harmonic in the domain \(\delta\), equals \(0\) on \(L_0\), and equals \(u(D_1, O)\) on the circle bounding \(C'_0\). We then have \NFolio{PO07a}{48}\[u_n=T=0\]
on \(L_0\) and
\[u_n<T\]
on the circle bounding \(C'_0\). Since \(u_n-T\) can have only minima, we will have:
\[u_n<T\]
throughout the domain \(\delta\); and consequently
\[0<u(D_1, O)\leqq T.\]

But as we approach \(L_0\), \(T\) tends to zero, and the same is therefore true of \(u(D_1, O)\). So \(T\) and \(u(D_1, O)\) are two harmonic functions in the domain \(\delta\) that take the same values on the boundary of that domain. They are therefore equal, and we have:
\[u(D_1, O)=T.\]

This proves at the same time that at every point of \(L_0\) the derivative \(\frac{du(D_1, O)}{dn}\) behaves regularly, since the same is true of \(\frac{dT}{dn}\); and this is true of \(\frac{dT}{dn}\) because the domain in which \(T\) is defined is bounded by a finite number of circular arcs and all the usual arguments for the \Name{Dirichlet} problem apply to it without difficulty.

With this settled, suppose that the domain \(D\) is simply connected. The domain \(D_1\) generally will not be, for the circle bounding \(C'_0\), for example, encloses a region that belongs to \(D\), namely the disk \(C'_0\), but this region does not belong to \(D_1\). To make the domain \(D_1\) simply connected, we will make a cut \(Q\) in it. The cut \(Q\) will be a line that starts at any point of \(L_0\) and that we extend indefinitely in the domain \(D_1\).

To be precise, imagine a series of successive domains that I will call
\[d_1, d_2, d_3, \ldots,\]
defined as follows. Each will be made up of a finite number of elements of \(D_1\); \(d_1\) will include, among others, all those elements contiguous to \(C'_0\); \(d_{n+1}\) will include all the elements of \(d_n\) and others besides. Finally, we will arrange for the domain made up of \(C'_0\) and all the elements of \(d_n\), which I will call \(e_n\), to be simply connected, and for every element of \(D_1\) to belong to one of the domains \(d_n\) (and consequently to all the subsequent domains \(d_{n+1}\), \(\ldots\)).

Since the domain \(e_n\) is simply connected, it will be bounded by a certain closed curve \(L_n\); the domain \(d_n\) will then be doubly connected and lie between the two \NFolio{PO07a}{49}curves \(L_n\) and \(L_0\); the domain \(d_{n+1}-d_n\) will be doubly connected and lie between the two curves \(L_{n+1}\) and \(L_n\).

Then our cut \(Q\) will consist of a series of arcs \(Q_1\), \(Q_2\), \(\ldots\), \(Q_n\), etc., with the arc \(Q_n\) running from \(L_{n-1}\) to \(L_n\) through the domain \(d_n-d_{n-1}\). Under these conditions the cut \(Q\) makes the domain \(D_1\) simply connected. Indeed, if any closed curve drawn in \(D_1\) does not enclose a region belonging to \(D_1\), that curve will lie in one of the domains \(d_n\) and will enclose the line \(L_0\); it will therefore cross the cut \(Q_1+Q_2+\cdots+Q_n\), and consequently the cut \(Q\).

Let \(D_2\) be the domain we get by starting with \(D_1\) and making it simply connected by introducing the cut \(Q\). It goes without saying that, since certain elements of \(D_1\) are crossed by the cut \(Q\), they will have to be replaced in the domain \(D_2\) by finitely or infinitely many other elements arranged so that none of these new elements is crossed by \(Q\) and every point of the old element, except those on the cut \(Q\), belongs to at least one of the new elements.

Now I say that the \Name{Green}'s function \(u(D_2, O)\) exists for the domain \(D_2\). Indeed, let
\[u_n(D_2, O)\]
be one of the functions formed by successive sweepings out. We have:
\[u_n(D_2, O)<u(D_1, O),\]
since the latter function is harmonic and positive throughout the domain \(D_1\) and consequently throughout the domain \(D_2\), and since \(u_n\) (apart from the mass \(+1\) at the point \(O\)) is generated only by negative masses, so that the difference
\[u_n(D_2, O)-u(D_1, O)\]
can have only minima and no maxima, and is in any case negative in all the elements where \(u_n(D_2, O)\) is zero, that is, in all but a finite number of elements of \(D_2\).

So the sequence of the \(u_n(D_2, O)\) converges.

\Right{C. Q. F. D.}
Since the domain \(D_2\) is simply connected, the existence of the function \(u(D_2, O)\) implies that of the function \(z(D_2, O)\), that is, by \Go{en-4-s5}{§§ 5}, \Go{en-4-s6}{6}, \Go{en-4-s7}{7}, \Go{en-4-s8}{8}, the possibility of a conformal representation of the domain \(D_2\) on a disk \(K\). We can then see that the circle bounding \(K\) will be divided into four arcs. One of them, the arc \(AB\), will correspond to the line \(L_0\), the two endpoints \(A\) and \(B\) corresponding to the point where the cut \(Q\) meets \(L_0\); two other arcs \(A'A\) and \(BB'\) will correspond to the two lips of the cut \(Q\). The fourth arc \(B'A'\) would correspond to the \NFolio{PO07a}{50}boundary of the domain \(D\) originally given. But \emph{this last arc \(B'A'\) may reduce to a point.}

We are thus led to distinguish two cases:

1°. The arc \(B'A'\) does not reduce to a point. In this case I say that the domain \(D_1\) admits a conformal representation on a circular annulus, and the domain \(D\) on a disk; the \Name{Green}'s function \(u(D, O)\) exists.

2°. The arc \(B'A'\) reduces to a point. In this case I say that the domain \(D_1\) admits a conformal representation on a disk, and the domain \(D\) on a closed sphere.

\Head{\SecKey{4-s13}\HeadMark{4-h1810}{§ 13. The Function V}§ 13. The Function \(V\).}
Let us first try to construct a function \(V\) that is harmonic in the domain \(D_1\), equals \(1\) on \(L_0\), and tends to zero as we approach the boundary of the original domain \(D\). Let us start with a function \(V_0\) defined as follows:

1°. Inside \(L_0\) (that is, in the part of \(D\) that is not part of \(D_1\)), we have \(V_0=1\).

2°. On \(L_0\) we have \(V_0=1\).

3°. Outside \(C'_0\) and on the circle bounding \(C'_0\), we have \(V_0=0\).

4°. In the domain \(\delta\), that is, between the circle \(C'_0\) and \(L_0\), the function \(V_0\) is harmonic. It tends to zero as we approach the circle \(C'_0\) and to \(1\) as we approach \(L_0\); it therefore always lies between \(0\) and \(1\).

Starting from this function \(V_0\), we will now sweep out the various elements of \(D_1\) in succession.

This function \(V_0\) behaves like a logarithmic potential generated by various masses on \(L_0\) and inside \(L_0\) (and thus outside the elements of \(D_1\)), which will therefore not be swept out, and by \emph{negative} masses on the circle bounding \(C'_0\).

Since the masses swept out are all negative, the functions \(V_n\) will keep increasing and will always lie between \(0\) and \(1\). The sequence of the \(V_n\) will therefore converge to some limit \(V\) that will be harmonic in the domain \(D_1\).

I say that \(V\) tends to \(1\) as we approach \(L_0\). Indeed, let \(\lambda\) be one of the arcs of \(L_0\), and let \(c\) be the circle to which this arc belongs, which will bound a disk \(c\) corresponding to an element of \(D\) adjoining \(C'_0\). Suppose first that we approach the arc \(\lambda\). I construct a function \(T\), harmonic \NFolio{PO07a}{51}inside \(c\), equal to \(1\) on \(\lambda\) and to \(0\) on the rest of the circle \(c\). As soon as we have swept out \(c\), the function \(V_n\) is harmonic in \(c\), and we have:
\[\begin{aligned}V_n&=T=1\quad \text{on }\lambda\\ V_n&>0=T\quad \text{on the rest of the circle }c.\end{aligned}\]

So inside \(c\) we have
\[1>V_n>T\]
and consequently, in the limit:
\[1>V>T.\]

As we approach \(\lambda\), \(T\) tends to \(1\), and so does \(V\). It remains to see what happens as we approach the endpoint of one of the arcs \(\lambda\), that is, a point where two circles such as \(c\) intersect. There is no need to go through the argument again. Let \(c\) and \(c'\) be these two circles, \(A\) their point of intersection, and \(\lambda\) and \(\lambda'\) the two arcs of \(L_0\) that are parts of \(c\) and \(c'\). With \(A\) as center, draw a disk \(\gamma\) of very small radius, and consider the domain \(\varepsilon\) common to \(\gamma\) and \(D_1\), which will be bounded by part of the circle bounding \(\gamma\) and by parts of the arcs \(\lambda\) and \(\lambda'\). In this domain the function \(V\) is harmonic. It tends to \(1\) as we approach any point of \(\lambda\) or \(\lambda'\) except the point \(A\). By the well-known properties of harmonic functions, that is enough to ensure that it also tends to \(1\) as we approach \(A\).

\emph{The only question one might ask is whether the function \(V\) reduces to a constant and equals \(1\) everywhere.}

\emph{Let us first suppose that it does not.} I say that at every point inside the domain \(D_1\) it is less than \(1\). Indeed, consider the conformal representation of the domain \(D_2\) defined above on the disk \(K\). We see that the function \(V\) (regarded now not as a function of a point \(N\) of the domain \(D_1\) (or \(D_2\)), but as a function of the corresponding point \(M\) of the disk \(K\)) is still harmonic. It also always lies between \(0\) and \(1\). Moreover, at least at one point \(M\) inside \(K\), the function \(V\) is \(<1\), since by hypothesis it is not identically \(1\). Now let \(M'\) be another point inside \(K\), and let \(V(M)\) and \(V(M')\) be the values of \(V\) at these two points. Since the harmonic function \(1-V\) is always positive, we can apply \Name{Harnack}'s theorem and give a lower bound for the ratio
\[\frac{1-V(M')}{1-V(M)}.\]

Since \(1-V(M)\) is not zero, neither is \(1-V(M')\). Thus the function \(V\) is not equal to \(1\), except perhaps at the points of \(D_1\) (or of \(D_2\)) that \NFolio{PO07a}{52}correspond to a point on the circle bounding \(K\). But the only points inside \(D_1\) that correspond to a point on the circle bounding \(K\) are those on the boundary of \(D_2\), that is, the points of the cut \(Q\). But since the cut \(Q\) was drawn arbitrarily and can be changed, the theorem holds for every point inside \(D_1\).

\emph{In particular, we can give a nonzero lower bound for the difference \(1-V\) on the circle bounding \(C'_0\).}

Instead of applying the preceding procedures to the domain \(D_1\), we could have applied them to the domain \(d_n\) that we defined above, bounded by the curves \(L_n\) and \(L_0\) (cf. page 49). We would then have obtained a function \(V(d_n)\) that stood in the same relation to \(d_n\) as \(V\) does to \(D_1\).

These functions \(V(d_n)\) are very much like the functions \(u_{p0}\) of \Go{en-4-s6}{§ 6}. In fact, we could obtain them by starting from \(V_0\) and sweeping out all the elements of \(d_n\) infinitely many times before going on to sweep out the other elements of \(D_1\).

The essential point is that
\[V(d_n)\]
increases with \(n\). \Name{Harnack}'s theorem then tells us that the sequence of the \(V(d_n)\) converges uniformly to \(V\), and that, [if \(V'\) is any derivative of \(V\) and \(V'(d_n)\) the corresponding derivative of \(V(d_n)\)], the sequence of the \(V'(d_n)\) converges uniformly to \(V'\).

Now put:
\[K_n=-\int\frac{dV(d_n)}{dr}ds,\quad K=-\int\frac{dV}{dr}ds.\]

The integrals are taken along the circle bounding \(C'_0\); \(ds\) is the element of arc of this circle. The derivatives \(\frac{dV}{dr}\) and \(\frac{dV(d_n)}{dr}\) are taken in the direction normal to this circle. It follows from what precedes that the sequence of the \(K_n\) converges to \(K\); we will then put:
\[W=\frac{2\pi V}{K}\quad W_n=\frac{2\pi V(d_n)}{K_n}.\]

We see that the sequence of the \(W_n\) converges \emph{uniformly} to \(W\), and that the sequence of the \(W'_n\) converges \emph{uniformly} to \(W'\) (writing \(W'\) and \(W'_n\) for any derivative of \(W\) and the corresponding derivative of \(W_n\)).

We will now define functions that stand in the same relation to \(W\) and \(W_n\) as \(v\) and \(z\) stood to \(u\) in \Go{en-4-s5}{§ 5}. To do this, as in \Go{en-4-s5}{§ 5}, put: \NFolio{PO07a}{53}\[\begin{gathered}\frac{dW'}{d\xi}=-\frac{dW}{d\eta},\quad \frac{dW}{d\xi}=\frac{dW'}{d\eta}\\ \frac{dW'_n}{d\xi}=-\frac{dW_n}{d\eta},\quad \frac{dW_n}{d\xi}=\frac{dW'_n}{d\eta}\\ Z=e^{-(W+iW')},\quad Z_n=e^{-(W_n+iW'_n)}.\end{gathered}\]

We see that \(Z_n\) and its derivatives converge uniformly to \(Z\) and its derivatives. The functions \(Z\) and \(Z_n\) are single-valued: indeed, when we go around \(L_0\), \(W'\) and \(W'_n\) increase by \(2\pi\), while \(Z\) and \(Z_n\) do not change.

The variable \(Z_n\) gives us the conformal representation of the domain \(d_n\) on a circular annulus. Indeed, the boundary of \(d_n\) consists of \(L_0\) and \(L_n\). On \(L_0\) we have \(V_n=1\), \(W_n=\frac{2\pi}{K_n}\), and on \(L_n\) we have \(W_n=0\). There is no difficulty in establishing this last point, since the curves \(L_0\) and \(L_n\) that bound the domain \(d_n\) consist of finitely many circular arcs. It follows that \(Z_n\) cannot take the value \(A\) more than once, and hence that the integral
\[J_n=\int\frac{dZ_n}{Z_n-A}\]
taken along any closed contour can equal only zero or \(2i\pi\). But we saw that \(Z_n\) and its derivatives converge uniformly to \(Z\) and its derivatives, so \(J_n\) tends to
\[J=\int\frac{dZ}{Z-A},\]
which shows that this integral can equal only zero or \(2i\pi\), and that \(Z\) cannot take the value \(A\) more than once.

So the variable \(Z\) gives us the conformal representation of the domain \(D_1\) on a plane domain with a single sheet, that is, one whose various parts do not overlap. Its inner boundary is the circle of radius \(e^{-\frac{2\pi}{K}}\), and its outer boundary is a closed curve that cannot extend beyond the circle of radius \(1\) (this last point comes from the fact that \(W\) is necessarily positive).

We must now show that this closed curve forming the outer boundary of the plane domain is nothing other than the circle of radius \(1\). This is a problem like the one in \Go{en-4-s8}{§ 8}. We need only repeat the argument of that section, which we will not reproduce. The set \(E\) of points in the plane to which a point of \(D_1\) corresponds is no longer simply connected, since \(D_1\) is not \NFolio{PO07a}{54}simply connected. But it is doubly connected, with the circle of radius \(e^{-\frac{2\pi}{K}}\) as its inner boundary. This circle and a closed curve drawn in \(E\) then always enclose a region that is part of \(E\). So if every point of a circle with the same center lies in \(E\), there cannot be any point inside that circle belonging to the set \(E_1\) of points in the plane outside the circle of radius \(e^{-\frac{2\pi}{K}}\) and not belonging to \(E\).

On that basis we will define \Name{Osgood}'s auxiliary function \(\varphi(w)\) as in \Go{en-4-s8}{§ 8}.

We will then take
\[t=A\log\left|\frac{1}{w}\right|,\]
with the coefficient \(A\) large enough that \(t\) is greater than \(\frac{2\pi}{K}\), that is, than \(W\), along the circle of radius \(e^{-\frac{2\pi}{K}}\) that forms the inner boundary of \(E\). The rest of the proof goes as in \Go{en-4-s8}{§ 8}, and we reach the same conclusion: every point \(q\) of the boundary of \(E\) lies on the circle of radius \(1\).

\emph{So the function \(Z\) gives us the conformal representation of \(D_1\) on a circular annulus.}

We thus have:

1°. The domain \(D_1\), which can be mapped onto a circular annulus.

2°. The element \(C'_0\), which is a disk.

These two domains have a part \(\delta\) in common, and together they form the domain
\[D=D_1+C'_0-\delta.\]

We can then apply a familiar theorem of Mr. \Name{Schwarz}'s and conclude that \emph{\(D\) can be mapped onto a disk}. \Name{Green}'s function \(u(D, O)\) exists.

Where in the preceding argument did we have to suppose that the function \(V\) does not reduce to a constant equal to \(1\)? The point is that if \(V\) reduced to \(1\), the quantity \(K\) would be zero, which would make the proof illusory. Suppose, then, that \(V\) does not reduce to \(1\). I say that \(K\) will not be zero. Indeed, as we saw above, we have an upper bound for \(V\), smaller than \(1\), on the circle \(C'_0\); this is what we explained above. Let \(A\) be this bound, and let \(T\) be a harmonic function in the domain \(\delta\), reducing to \(1\) on \(L_0\) and to \(A\) on the circle bounding \(C'_0\). We will have
\[K>-\int\frac{dT}{dr}ds,\]
and the integral on the right-hand side is not zero.

\NFolio{PO07a}{55}\Head{\SecKey{4-s14}\HeadMark{4-h1846}{§ 14. Second Proof}§ 14. Second Proof.}
We can reach the same result more simply by another route. Observe first that we may suppose that the curve \(L_0\) bounding \(D_1\) is just a circle concentric with \(C'_0\). Indeed, nothing requires us to take the boundaries of various elements of \(D\) as the boundary of \(D_1\), since these elements were drawn on \(D\) quite arbitrarily and we could have replaced \(D\) by an equivalent domain in the sense of \Go{en-4-s2}{§ 2}. If we had supposed above that \(L_0\) is a circle, several of the preceding arguments could have been simplified.

Let \(O'\) be the common center of \(C'_0\) and \(L_0\), \(r_0\) the radius of \(L_0\), \(r_1\) that of \(C'_0\), and \(r\) the distance of any point from \(O'\). Consider the function \(V\). It is equal to \(1\) on \(L_0\), and on \(C'_0\) it is \(<A<1\). I say that we can give a lower bound for the derivative
\[-\frac{dV}{dr}\]
at any point of \(L_0\). This expression is necessarily positive, and in fact the lower bound is
\[\frac{1-A}{r_0\log\frac{r_1}{r_0}}.\]
I will call it \(q\).

Next, inside \(L_0\), let:
\[T=\log\frac{r_0}{r}.\]

On \(L_0\) we will have
\[T=0,\quad -\frac{dT}{dr}=\frac{1}{r_0}.\]

Now let us construct a function \(U\) satisfying the following conditions:

1°. In \(D_1\) we have
\[U=\frac{V}{qr_0}.\]

2°. Inside \(L_0\) we have:
\[U=T+\frac{1}{qr_0}.\]

3°. On \(L_0\) we have
\[U=\frac{1}{qr_0}=\frac{V}{qr_0}=T+\frac{1}{qr_0}.\]

\NFolio{PO07a}{56}Consider two points very close to \(L_0\), one outside, the other inside. At the \(1\)st we will have:
\[-\left(\frac{dU}{dr}\right)_0=\frac{-1}{qr_0}\frac{dV}{dr}>\frac{1}{r_0};\]
at the second we will have
\[-\left(\frac{dU}{dr}\right)_1=-\frac{dT}{dr}=\frac{1}{r_0};\]
and consequently
\[-\left(\frac{dU}{dr}\right)_0>-\left(\frac{dU}{dr}\right)_1,\]
which means that the function \(U\), harmonic in \(D_1\) and inside \(L_0\), has a discontinuity on \(L_0\) corresponding to \emph{positive} ``generating masses.''

With that in place, I say that \Name{Green}'s function
\[u(D, O')\]
exists. Indeed, let us form the functions
\[u_n(D, O')\]
by successive sweepings out. They have a mass \(+1\) at \(O'\), and in addition generating masses that are all negative. The difference
\[U-u_n(D, O')\]
is no longer discontinuous at \(O'\), and since, away from \(O'\), the potential \(U\) has only positive masses and \(u_n\) only negative ones, the difference \(U-u_n\) can have only maxima, not minima. It is also positive at all points that do not belong to the elements we have \emph{already swept out}; for before obtaining \(u_n\), at these points we have
\[U>0,\quad u_n=0.\]

So throughout the domain \(D\) we have
\[U>u_n(D, O'),\]
which means that the sequence of the \(u_n\), always increasing, tends to a finite limit.

Obviously, with a few changes, we could have argued in the same way without supposing that \(L_0\) is a circle, but there is no point in doing that.

It follows from this, by the arguments of \Go{en-4-s5}{§§ 5}, \Go{en-4-s6}{6}, \Go{en-4-s7}{7}, and \Go{en-4-s8}{8}, that the domain \(D\) can be represented on a disk.

\NFolio{PO07a}{57}\Head{\SecKey{4-s15}\HeadMark{4-h1860}{§ 15. The Case in Which Green’s Function Does Not Exist for D}§ 15. The Case in Which Green's Function Does Not Exist for \(D\).}
We will now see what happens when the function \(V\) is always equal to \(1\). Let us go back to \Name{Green}'s function \(u(D_1, O)\) and again suppose that \(L_0\) is a circle concentric with \(C'_0\). Consider the derivative
\[\frac{du(D_1, 0)}{dr}\]
at the various points of \(L_0\). We saw in \Go{en-4-s12}{§ 12} that it behaves regularly there. Put:
\[H=\int\frac{du(D_1, 0)}{dr}ds.\]

Apart from the factor \(-2\pi\), it represents the negative masses that the sweepings out have brought onto \(L_0\). Since the total negative mass is \(-1\), we have:
\[H\leqq 2\pi.\]

Suppose first that
\[H<2\pi.\]
I say that in this case \(V\) is not always equal to \(1\).

Indeed, consider the domain \(d_n\) bounded by \(L_n\) and \(L_0\), and suppose that \(O\) belongs to this domain, as it will if \(n\) is large enough. Let us write simply \(u\) for \(u(D_1, 0)\) and \(V_n\) for \(V(d_n)\). We will have \Name{Green}'s formula:
\[\int\left(u\frac{dV_n}{d\nu}-V_n\frac{du}{d\nu}\right)ds=2\pi V_n^0.\]

In this formula \(V_n^0\) is the value of \(V_n\) at \(O\). The integration extends over all the elements \(ds\) of the boundary of a domain containing \(O\). The derivatives \(\frac{d}{d\nu}\) are taken along the normal to this boundary, with the normal directed outward.

We can apply this formula to the domain \(d_n\), whose boundary consists of finitely many circular arcs, so that all our functions behave regularly there.

On \(L_0\) we have:
\[\begin{gathered}u=0,\quad V_n=1,\quad \frac{du}{d\nu}=-\frac{du}{dr}\\ \int\limits_{L_0}\left(u\frac{dV_n}{d\nu}-V_n\frac{du}{d\nu}\right)ds=H.\end{gathered}\]

\NFolio{PO07a}{58}On \(L_n\) we have:
\[\begin{gathered} V_n=0,\quad u>0,\quad \frac{dV_n}{d\nu}<0, \\ \int\limits_{L_n}\left(u\frac{dV_n}{d\nu}-V_n\frac{du}{d\nu}\right)ds<0. \end{gathered}\]

We thus have
\[\int\limits_{L_n}+\int\limits_{L_0}=2\pi V_n^0;\quad \int\limits_{L_n}<0,\quad \int\limits_{L_0}=H,\]
whence:
\[2\pi V_n^0<H.\]
So in the limit we have
\[2\pi V^0\leqq H,\]
with \(V^0\) the value of \(V\) at the point \(O\), and if \(H<2\pi\),
\[V^0<1.\]

So the function \(V\) is not always equal to \(1\), and we can apply the proofs of the preceding two sections and conclude that \(D\) can be represented on a disk.

Now suppose that \(H=2\pi\).

In this case, I say that the domain \(D_1\) can be represented on a disk.

Indeed, let us keep writing \(u\) for \(u(D_1,0)\) and derive from it the functions \(v\) and \(z\) as in \Go{en-4-s5}{§ 5}. Though the domain \(D_1\) is not simply connected, the function \(z\) will be single-valued. Indeed, when we go around \(L_0\), \(v\) increases by \(H\), that is, by \(2\pi\); \(z\) is multiplied by \(e^{2i\pi}\) and does not change.

So to each point of \(D_1\) there corresponds a point in the \(z\)-plane, and this point lies inside the disk \(\Gamma\) with center \(O\) and radius \(1\). We must now see whether the function \(z\) can take the same value more than once.

Let us return to the notation of \Go{en-4-s13}{§ 13} and put:
\[\begin{gathered} K_n=-\int\frac{dV(d_n)}{dr}ds,\quad K=-\int\frac{dV}{dr}ds, \\ W=\frac{2\pi V}{K},\quad W_n=\frac{2\pi V(d_n)}{K_n}, \\ Z=e^{-(W+iW')},\quad Z_n=e^{-(W_n+iW'_n)}, \end{gathered}\]
with \(W'\) and \(W'_n\) having the same meaning as in that \Go{en-4-s13}{§ 13}.

The preceding conclusions will still hold, that is, the variable \(Z_n\) will give the conformal representation of the domain \(d_n\) on a circular annulus, \NFolio{PO07a}{59}lying between the two concentric circles of radii \(1\) and \(e^{-\frac{2\pi}{K_n}}\). Only, in the case at hand, \(K_n\) keeps decreasing, tends to zero, and we have \(K=0\), \(V=1\), \(W=\infty\). I say that \(K_n\) keeps decreasing as \(n\) increases. Indeed, \(V(d_n)\) keeps increasing, except on \(L_0\), where it stays equal to \(1\). It follows that on \(L_0\)
\[-\frac{dV(d_n)}{dr}\]
and consequently \(K_n\) decrease.

With that settled, consider \(u(d_n,0)\) as a function of \(Z_n\). It is harmonic in the circular annulus \(\left(1,e^{-\frac{2\pi}{K_n}}\right)\), except at the point corresponding to \(0\), where it becomes logarithmically infinite, and it vanishes on the two circles bounding the annulus. It is therefore the logarithm of the absolute value of a doubly periodic function of the \(3\)rd kind in the logarithm of \(Z_n\).

Let me be precise. Consider a system of doubly periodic functions with periods \(2i\pi\) and \(\frac{4\pi}{K_n}\), so that if \(F(\log Z_n)\) is one of these functions we have
\[F(\log Z_n)=F(\log Z_n+2i\pi)=F\left(\log Z_n+\frac{4\pi}{K_n}\right).\]

We could regard them as functions of \(Z_n\), but it will be better to put
\[Y_nZ_n=e^{-\frac{2\pi}{K_n}},\]
so that \(|Y_n|=1\) along \(L_0\) and \(|Y_n|=e^{-\frac{2\pi}{K_n}}\) along \(L_n\).

If we then put:
\[F(\log Z_n)=\Phi(Y_n),\]
we see that \(\Phi\) is a single-valued function of \(Y_n\) such that
\[\Phi(Y_n)=\Phi\left(Y_ne^{\frac{4\pi}{K_n}}\right).\]

But if we put
\[u(d_n,0)=\log|\Omega(Y_n)Y_n^{\lambda}|,\]
\(\Omega\) will be a function of the \(3\)rd kind, that is, a single-valued function of \(Y_n\) satisfying the condition
\[\Omega\left(Y_ne^{\frac{4\pi}{K_n}}\right)=\alpha\Omega(Y_n),\quad \alpha e^{\frac{4\lambda\pi}{K_n}}=1.\]
\NFolio{PO07a}{60}The quantities \(\alpha\) and \(\lambda\) are constants. If \(Y_n^0\) is the value of \(Y_n\) corresponding to the point \(O\), a value we can always suppose real since the argument of \(Y_n\) is determined only up to an additive constant, then the function \(\Omega\) becomes infinite for
\[Y_n=Y_n^0,\quad Y_n=Y_n^0e^{\frac{4m\pi}{K_n}}\quad (m\text{ a positive or negative integer})\]
and vanishes for
\[Y_n=\frac{1}{Y_n^0},\quad Y_n=\frac{1}{Y_n^0}e^{\frac{4m\pi}{K_n}}.\]

It reduces to \(1\) at \(Y_n=1\) and is thus completely determined by the quotient of two \(\Theta\) functions.

It is easy to see that if we put:
\[H_n=\int\limits_{L_0}\frac{du(d_n,0)}{dr}ds,\]
we will have \(H_n<2\pi\), \(2\pi\lambda=H-H_n=2\pi-H_n\).

We will also have:
\[\log|Y_n|=-2\pi\frac{1-V(d_n)}{K_n}.\]

As \(n\) increases indefinitely, \(1-V(d_n)\) and \(K_n\) tend to zero, but their ratio stays bounded. I do not yet know whether it tends to a finite limit.

Indeed, the harmonic function
\[V(d_{n+1})-V(d_n)\]
is always positive and vanishes on \(L_0\). We can therefore apply \Name{Harnack}'s theorem to it, which will give us upper and lower bounds for the ratio
\[\frac{V(d_{n+1})-V(d_n)}{K_n-K_{n+1}}.\]

These bounds will apply to the ratio
\[\frac{V(d_{n+p})-V(d_n)}{K_n-K_{n+p}},\]
or, if we let \(p\) increase indefinitely, to the ratio
\[\frac{1-V(d_n)}{K_n}.\]

So at each point of the domain \(D_1\) we can give an upper bound for
\[\log\left|\frac{1}{Y_n}\right|.\]

\NFolio{PO07a}{61}We could likewise give an upper bound for its derivatives. For if \(V'\) denotes one of the derivatives of \(V\), \Name{Harnack}'s theorem will again give us an upper bound for the ratio
\[\frac{V'(d_{n+p})-V'(d_n)}{V(d_{n+p})-V(d_n)}.\]

With that settled, we have:
\[\log|\Omega|=u(d_n,0)+\lambda\log\left|\frac{1}{Y_n}\right|.\]

I say that as \(n\) increases indefinitely, \(\log|\Omega|\) tends uniformly to \(u(D_1,0)\). Indeed, since \(u(d_n,0)\) tends uniformly to \(u(D_1,0)\), we can take \(n\) large enough that
\[u(D_1,0)-u(d_n,0)<\frac{\varepsilon}{2}.\]

Moreover, since \(\lambda\) tends to \(0\) and \(\log\left|\frac{1}{Y_n}\right|\) stays bounded, we can take \(n\) large enough that
\[\lambda\log\left|\frac{1}{Y_n}\right|<\frac{\varepsilon}{2},\]
whence
\[u(D_1,0)-\log|\Omega|<\varepsilon.\]

We could prove in the same way that the derivatives of \(\log|\Omega|\) tend uniformly to those of \(u(D_1,0)\), since those of \(u(d_n,0)\) tend to \(u(D_1,0)\) and those of \(\log\left|\frac{1}{Y_n}\right|\) are bounded.

We will conclude that \(\Omega\) tends uniformly to \(z\), and the derivatives of \(\Omega\) to those of \(z\), as \(n\) increases indefinitely.

One could show that in the domain \(d_n\) the function \(\Omega\) can take the same value at most \emph{twice}. Now take two points \(O\) and \(M\) of the domain \(D_1\), and let \(Y_n^0\) and \(Y_n\) be the corresponding values of \(Y_n\). We have seen that \(\log\left|\frac{1}{Y_n^0}\right|\) and \(\log\left|\frac{1}{Y_n}\right|\) are bounded, so we can give a lower bound for \(|Y_n^0|\) and for \(|Y_n|\). Now let \(M'\) be a point of the domain \(d_n\) at which \(\Omega\) takes the same value again as at \(M\), and let \(Y'_n\) be the corresponding value of \(Y_n\). Using the expression for \(\Omega\) in terms of \(\Theta\) series, one could prove that as \(n\) tends to infinity, and consequently \(K_n\) to zero, with \(Y_n\) and \(Y_n^0\) staying above a certain bound, \(Y'_n\) tends to zero. So the point \(M'\) will move away indefinitely on the domain \(D_1\); it cannot, for example, stay in the domain \(d_p\), where \(p\) is a \emph{fixed} number smaller than \(n\). We can therefore take \(n\) large enough \NFolio{PO07a}{62}to be sure that \(\Omega(Y_n)\) will not take the same value more than once in the domain \(d_p\). But we have seen that \(\Omega(Y_n)\) tends uniformly to \(z\) as \(n\) increases indefinitely (and the same is true of the derivatives), so, repeating the argument of \Go{en-4-s13}{§ 13}, \emph{we could show that \(z\) can take the same value only once in the domain \(d_p\), and hence in the domain \(D_1\).}

So let \(C\) be the disk with center \(O\) and radius \(1\). The function \(z\) will give us the conformal representation of the domain \(D_1\) on this disk, in such a way that to every point of the domain there corresponds one and only one point of the disk, and to every point of the disk there can correspond no more than one point of the domain. To a point of \(L_0\) there will correspond a point of the circle bounding the disk, and conversely.

We will thus be led to divide the points of the disk \(C\) into two sets: the set \(E\) of points to which a point of the domain corresponds (a set in which we will include the circle, whose points correspond to those of \(L_0\)), and the set \(E_1\) of points to which no point of the domain corresponds.

All the points of \(E_1\) lie inside a circle that is itself inside the circle of radius \(1\). The boundary points of \(E\), except those on the circle of radius \(1\), are part of \(E_1\). The domain \(E\) is doubly connected, like \(D_1\), of which it is the image. So if we consider a closed curve drawn in \(E\), the points of \(E_1\) will either all be inside this curve or all be outside it.

There are thus two possibilities:

1°. Either \(E_1\) consists of a single point.

2°. Or \(E_1\) contains infinitely many points; for if \(E_1\) contains more than one point, it cannot have any isolated points.

In this \(2\)nd case, let \(q\), \(q_1\), and \(q_2\) be three points of \(E_1\), the first on the boundary of \(E\). Using these three points, let us construct \Name{Osgood}'s auxiliary functions:
\[\varphi(w),\quad t=\log\left|\frac{1}{w}\right|.\]

This function \(t\) is harmonic in \(E\) except at \(O\), where it becomes logarithmically infinite. It is positive everywhere and tends to \(0\) as we approach \(q\). The function \(w\) is single-valued in \(E\), because any closed curve drawn in \(E\) either encloses none of the singular points \(q\), \(q_1\), \(q_2\), or encloses all three.

So we have \(t>u(d_n,0)\) and consequently
\[t>u(D_1,0),\]
\NFolio{PO07a}{63}which shows that \(u(D_1,0)\) tends to zero as we approach the point \(q\). As in \Go{en-4-s8}{§ 8}, we would conclude that the point \(q\) must lie on the circle of radius \(1\). But this is not so, since all the points of \(E_1\) lie inside this circle.

So we are brought back to the \(1\)st case, in which \(E_1\) reduces to a single point.

To sum up, the function \(z\) gives the conformal representation of \(D_1\) on a punctured disk.

We have, then, the two domains \(D_1\) and \(C'_0\), with a part \(\delta\) in common and representable, the \(1\)st on a punctured disk, the second on a disk. By applying the methods of Mr. \Name{Schwartz} (Monatsberichte of the Berlin Academy, October 1870, page 792), we can then conclude that the whole domain
\[D=D_1+C'_0-\delta\]
can be represented on a punctured sphere.

\emph{In short, any simply connected domain \(D\) admits a conformal representation either on a disk} (\Go{en-4-s13}{§§ 13} and \Go{en-4-s14}{14}) \emph{or on a punctured sphere} (\Go{en-4-s15}{§ 15}).

If we now go back to the end of \Go{en-4-s12}{§ 12}, we will see that the \(1\)st case can only be the one in which the arc \(B'A'\) does not reduce to a point, and the \(2\)nd case the one in which this arc reduces to a point. So we can give the criterion for distinguishing the two cases several forms, entirely different from one another and also different from the one Mr. \Name{Brodén} adopted.

Let us end by returning to our function \(Y_n\). We saw that we could give it an upper bound and a lower bound, but it might still oscillate between these bounds as \(n\) increases indefinitely, instead of tending to a definite limit. The preceding considerations would show that it does in fact tend to a definite limit, namely:
\[\frac{z-z_0}{z-z'_0}\frac{1-z'_0}{1-z_0},\]
where \(z_0\) is the affix of the single point to which the set \(E_1\) reduces, while \(z'_0\) is the inverse point of \(z_0\) with respect to the circle \(C\).

\selectlanguage{english}\frenchspacing
\UnitStart{5}{No. 5}{5. Two variables, conformal representation (1907)}
\Source{\emph{Rend.\ Circ.\ Mat.\ Palermo} 23 (1907), pp.~185--220}
\PaperTitle{\NFolio{PO07b}{185}Analytic Functions of Two Variables and Conformal Representation.}
\Center{Memoir by M. Henri Poincaré (Paris).}
\Center{Adunanza del 27 gennajo 1907.\Qm{11}\Qt{11}{``Meeting of January 27, 1907.''}}
\Head{\SecKey{5-s1}\HeadMark{5-h1913}{§ 1. Statement of the Problem}§ 1. Statement of the Problem.}
We know how closely the theory of analytic functions of a single variable is tied to that of conformal representation, and how much light the study of conformal representation has shed on the fundamental properties of functions. With this in mind, I was tempted to ask whether there might be something analogous for functions of two variables. Of course, I have obtained only partial and fragmentary results, but before setting them out I would like to recall in a few words the familiar fundamental propositions about functions of one variable.

We can pose two distinct problems:

Let \(Z=X+iY\) be an analytic function of \(z=x+iy\). In the \(z\)-plane take an \emph{arc \(l\) of a curve} and a point \(m\) on this arc; in the \(Z\)-plane take another arc \(L\) of a curve and a point \(M\) on this arc. Can we determine the analytic function \(Z\) so that it is regular in the neighborhood of the point \(m\), so that \(Z\) is at the point \(M\) when \(z\) is at the point \(m\), and so that \(Z\) traces the curve \(L\) as \(z\) traces the curve \(l\)? That is \emph{the local problem,} and we know that it has infinitely many solutions.

Now take in the \(z\)-plane a \emph{closed curve \(l\)} bounding a domain \(d\), and in the \(Z\)-plane a closed curve \(L\) bounding a domain \(D\). Can we determine the analytic function \(Z\) so that it is regular in the domain \(d\) and so that \(Z\) runs through the curve \(L\) (or the domain \(D\)) as \(z\) runs through the curve \(l\) (or the domain \(d\))? That is \emph{the extended problem;} and \Name{Dirichlet}'s principle tells us that it has one and only one solution.

We can pose two analogous problems for functions of two variables. Let \(Z=X+iY\) and \(Z'=X'+iY'\) be two analytic functions of the two complex variables \(z=x+iy\) and \(z'=x'+iy'\). We can consider the 4-dimensional \(zz'\)-space and the \(ZZ'\)-space.

\NFolio{PO07b}{186}Now take in \(zz'\)-space a portion \(s\) of a 3-dimensional surface, and on this surface a point \(m\). In \(ZZ'\)-space take a portion \(S\) of a 3-dimensional surface, and on this surface a point \(M\). Can we determine the functions \(Z\) and \(Z'\) so that they are regular in the neighborhood of the point \(m\), so that the point \(ZZ'\) is at \(M\) when the point \(zz'\) is at \(m\), and so that it traces \(S\) as the point \(zz'\) traces \(s\)? This is the \emph{local problem.}

Now take in \(zz'\)-space a \emph{closed} 3-dimensional surface \(s\) bounding a 4-dimensional domain \(d\). In \(ZZ'\)-space take a closed 3-dimensional surface \(S\) bounding a domain \(D\). Can we determine the functions \(Z\) and \(Z'\) so that they are regular in the domain \(d\) and so that the point \(ZZ'\) runs through \(S\) or \(D\) as the point \(zz'\) runs through \(s\) or \(d\)? This is the \emph{extended problem.}

When this extended problem admits a solution, we cannot say, without abusing the term, that the solution gives us the \emph{conformal representation} of \(d\) on \(D\). After all, the term conformal representation implies that angles are preserved. We will therefore say simply that we get the \emph{regular} representation of \(d\) on \(D\).

A first, almost obvious observation is that the local problem does not always have a solution. Indeed, the functions \(X\), \(Y\), \(X'\), \(Y'\) must satisfy the differential equations
\[\EqKey{en-eq-1922-1}\frac{dX}{dx}=\frac{dY}{dy},\quad \frac{dX}{dy}=-\frac{dY}{dx}\tag{1}\]
and three other analogous systems, which we get from \Go{en-eq-1922-1}{(1)} by priming either the letters \(X\) and \(Y\), or the letters \(x\) and \(y\), or all four letters at once. The four systems together form a system \((1^{\text{bis}})\). Let
\[x=\varphi(y,x',y'),\quad X=\Phi(Y,X',Y')\]
then be the equations of the surfaces \(s\) and \(S\). Now suppose that the point \(zz'\) stays on the surface \(s\), and let us express everything as a function of \(y\), \(x'\), \(y'\).

Let us use curly \(\partial\)'s for the partial derivatives taken with respect to these three variables, with \(x\) linked to them by the equation \(x=\varphi\) of the surface. Let us keep ordinary \(d\)'s for the derivatives with respect to the 4 variables when they are taken to be independent. We then have:
\[\EqKey{en-eq-1923-2}\frac{\partial X}{\partial y}=\frac{dX}{dy}+\frac{dX}{dx}\frac{d\varphi}{dy},\tag{2}\]
together with eleven other equations that we get from \Go{en-eq-1923-2}{(2)} by changing \(y\) to \(x'\) or \(y'\), or else \(X\) to \(Y\), \(X'\), or \(Y'\). These 12 equations together will form the system \((2^{\text{bis}})\).

If we now use the 8 equations \((1^{\text{bis}})\) and the 12 equations \((2^{\text{bis}})\) to eliminate the 16 partial derivatives \(\frac{dX}{dx}\), \(\frac{dX}{dy}\), etc., we will be left with 4 linear equations in the 12 partial derivatives \(\frac{\partial X}{\partial y}\), etc. This is what we will call system \Go{en-eq-1951-3}{(3)}.

\NFolio{PO07b}{187}On the other hand, if the point \(ZZ'\) stays on the surface \(S\) whose equation is \(X=\Phi\), we have:
\[\EqKey{en-eq-1925-4}\frac{\partial X}{\partial y}=\frac{d\Phi}{dY}\frac{\partial Y}{\partial y}+\frac{d\Phi}{dX'}\frac{\partial X'}{\partial y}+\frac{d\Phi}{dY'}\frac{\partial Y'}{\partial y},\tag{4}\]
along with two other equations obtained from \Go{en-eq-1925-4}{(4)} by changing \(y\) to \(x'\) or \(y'\), which with \Go{en-eq-1925-4}{(4)} will form the system \((4^{\text{bis}})\). In system \Go{en-eq-1951-3}{(3)} we replace the three derivatives
\[\frac{\partial X}{\partial y},\quad \frac{\partial X}{\partial x'},\quad \frac{\partial X}{\partial y'}\]
by the values given by the system \((4^{\text{bis}})\), and we are left with 4 equations involving the three unknown functions \(Y\), \(X'\), \(Y'\) and their partial derivatives with respect to the independent variables \(y\), \(x'\), \(y'\). We would thus have to find \emph{three} unknown functions satisfying \emph{four} differential equations, which in general is impossible.

\Head{\SecKey{5-s2}\HeadMark{5-h1926}{§ 2. Principles of the Classification of Surfaces}§ 2. Principles of the Classification of Surfaces.}
From this point of view, the surfaces \(s\) can be divided into several classes.

It may happen that no transformation takes \(s\) to itself. Let me explain: the transformations I will consider are those that take the point \(x\), \(y\), \(x'\), \(y'\) to the point \(X\), \(Y\), \(X'\), \(Y'\) in such a way that \(X+iY\) and \(X'+iY'\) are analytic functions of \(x+iy\) and \(x'+iy'\).

These are the transformations I considered in the preceding section, and unless I say otherwise they are the only ones I will consider from now on.

What happens, then, if no transformation of this form takes \(s\) to itself? Clearly, if the \emph{local problem} has a solution, it certainly has only one. For if two transformations \(T\) and \(T_1\) took \(s\) to \(S\), the inverse transformation \(T_1^{-1}\) would take \(S\) to \(s\), so the combination \(TT_1^{-1}\) would take the surface \(s\) to itself.

We will see later how, in this case, we can tell whether the local problem has a solution by calculations that may be long but are still elementary.

If, on the other hand, there are transformations that take \(s\) to itself, the local problem cannot have a solution without having several. We are thus led to study the transformations of the surfaces \(s\) into themselves and to base a classification of these surfaces on those transformations and the groups they form.

We will concentrate on continuous groups formed by such transformations. Let \(s\) be any surface, and let \(G\) be the group of \(s\), that is, the group of transformations that leave \(s\) unchanged. Let \(s'\) be another surface, and let \(G'\) be the group of \(s'\).

Let
\[T_1,\quad T_2,\ldots\]
\NFolio{PO07b}{188}be the various substitutions of \(G\). If the group \(G'\) is the transform of \(G\) by some transformation \(U\), that is, if the various transformations of \(G'\) are
\[U^{-1}T_1U,\quad U^{-1}T_2U,\ldots,\]
we will say that \(G\) and \(G'\), or again that \(s\) and \(s'\), belong to the same class.

For the local problem to be solvable, it is clearly necessary that \(s\) and \(S\) belong to the same class and hence that their groups be isomorphic.

\Head{\SecKey{5-s3}\HeadMark{5-h1936}{§ 3. Classification of Groups}§ 3. Classification of Groups.}
For the moment, in classifying the surfaces \(s\) I will take into account only the infinitesimal transformations of these surfaces into themselves. So we have to look for the \emph{continuous} groups \(G\) that leave these surfaces unchanged, and among these continuous groups we are led first to distinguish \emph{finite} continuous groups from \emph{infinite} continuous groups.

Let us look first at finite continuous groups. As we said, their substitutions must be of the following form:
\[[z,z',z_0,z'_0;f(z,z'),f'(z,z'),f_0(z_0,z'_0),f'_0(z_0,z'_0)],\]
where \(z\) and \(z'\) are the complex variables \(x+iy\) and \(x'+iy'\), where \(z_0\) and \(z'_0\) are their complex conjugates \(x-iy\) and \(x'-iy'\), where \(f(z,z')\), \(f'(z,z')\) are analytic functions of \(z\) and of \(z'\), and where \(f_0(z_0,z'_0)\), \(f'_0(z_0,z'_0)\) are the complex conjugates of \(f(z,z')\), \(f'(z,z')\). If we consider the group formed by the substitutions
\[[z,z';f(z,z'),f'(z,z')],\]
leaving \(z_0\) and \(z'_0\) out of account for the moment, this group is a finite continuous group in 2 variables.

Now we know how to form all finite continuous groups in 2 variables: \Name{Lie}'s methods allow us to do it. I will simply refer to \Name{Lie} himself \Fn{\Name{Sophus Lie}, \emph{Theorie der Transformationsgruppen,} III. Abschnitt, Abtheilung 1 and 2 (Leipzig, Teubner, 1893).} or to \Name{Campbell} \Fn{\Name{Campbell}, \emph{Introductory Treatise on} \Name{Lie}\emph{'s Theory of Finite Continuous Transformation Groups} (Oxford, Clarendon Press, 1903).}.

One will see that these groups reduce to 27 types, the principal ones being the general linear group in two variables and its subgroups, the group of linear substitutions in one variable acting separately on \(z\) and on \(z'\), the group
\[(q,xq,\ldots,x^{r}q,yq,p,xp,x^{2}p+rxyq),\]
and their subgroups.

But this does not yet put the groups in the form we need. For in the general theory of groups, a group of order \NFolio{PO07b}{189}\(r\) is taken to be generated by \(r\) infinitesimal substitutions
\[\tau_1,\quad \tau_2,\ldots,\tau_r,\]
and then all the infinitesimal transformations of the group have the form
\[\alpha_1\tau_1+\alpha_2\tau_2+\cdots+\alpha_r\tau_r,\]
where the coefficients \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_r\) are \emph{real} or \emph{complex.}

Here, on the contrary, in work like this, it is better to define the group generated by \(r\) infinitesimal substitutions
\[\tau_1,\quad \tau_2,\ldots,\tau_r\]
as the one whose infinitesimal transformations all have the form
\[\alpha_1\tau_1+\alpha_2\tau_2+\cdots+\alpha_r\tau_r,\]
\emph{with all the coefficients \(\alpha\) real.}

To take a simple example, consider the group whose infinitesimal transformations are all of the form
\[(\alpha+i\beta)\frac{df}{dz}+(\alpha'+i\beta')\frac{df}{dz'},\]
with \(\alpha\), \(\beta\), \(\alpha'\), and \(\beta'\) 4 real constants.

From the usual point of view, this group is of order 2 and is generated by the 2 fundamental substitutions
\[\frac{df}{dz},\quad \frac{df}{dz'}.\]

From the new point of view, it is of order 4 and is generated by the 4 fundamental substitutions
\[\frac{df}{dz},\quad i\frac{df}{dz},\quad \frac{df}{dz'},\quad i\frac{df}{dz'}.\]

To make clear what we have to do, I will work with the general linear group. This group is generated by the following 8 fundamental substitutions \(\Big(\)I write \(p\) and \(p'\) throughout for \(\frac{df}{dz}\), \(\frac{df}{dz'}\Big)\):
\[\begin{gathered} A=p,\quad A'=p';\quad B=zp,\quad B'=z'p';\quad C=z'p,\quad C'=zp' \\ D=z(zp+z'p'),\quad D'=z'(zp+z'p'), \end{gathered}\]
with the structure equations:
\[\begin{gathered} (A,B)=A,\quad (A',B')=A',\quad (A,C')=A',\quad (A',C)=A \\ (A,D)=2B+B',\quad (A',D')=2B'+B,\quad (A,D')=C,\quad (A',D)=C' \\ (B,C)=-C,\quad (B,C')=C',\text{ etc.} \end{gathered}.\]

From the new point of view, we must regard the group as of order 16 and as generated by the 16 substitutions
\[\begin{gathered} A,\quad A',\quad B,\quad B',\quad C,\quad C',\quad D,\quad D' \\ iA,\quad iA',\quad iB,\quad iB',\quad iC,\quad iC',\quad iD,\quad iD'. \end{gathered}\]

\NFolio{PO07b}{190}As for the new structure equations, they follow easily from the old ones. Thus the equation
\[(A,B)=A\]
will give us:
\[(A,B)=A,\quad (iA,B)=iA,\quad (A,iB)=iA,\quad (iA,iB)=-A.\]

Once we have taken the linear group to be of order 16 and formed its structure equations, we will have to find all its subgroups. We know that there are general methods for forming them.

I will give only a few examples. We can take the group generated by the eight substitutions
\[\EqKey{en-eq-1950-1}e^{i\theta}A,\quad e^{i\theta'}A',\quad B,\quad B',\quad e^{i(\theta-\theta')}C,\quad e^{i(\theta'-\theta)}C',\quad e^{-i\theta}D,\quad e^{-i\theta'}D',\tag{1}\]
where \(\theta\) and \(\theta'\) are arbitrary real angles, or by the following:
\[\EqKey{en-eq-1950-2}\alpha'C-\alpha C',\quad i(\alpha'C+\alpha C'),\quad iB,\quad iB',\quad A+\alpha D,\quad i(A-\alpha D),\quad A'+\alpha'D',\quad i(A'-\alpha'D'),\tag{2}\]
where \(\alpha\) and \(\alpha'\) are arbitrary constants, real or complex.

If in particular we suppose that \(\theta=\theta'=0\), group \Go{en-eq-1950-1}{(1)} reduces to the \emph{real} group
\[\EqKey{en-eq-1951-3}A,\quad A',\quad B,\quad B',\quad C,\quad C',\quad D,\quad D'.\tag{3}\]
If we suppose that \(\alpha=\alpha'=-1\), group \Go{en-eq-1950-2}{(2)} reduces to the group
\[\EqKey{en-eq-1951-4}C-C',\quad i(C+C'),\quad iB,\quad iB',\quad A-D,\quad i(A+D),\quad A'-D',\quad i(A'+D'),\tag{4}\]
which consists of the transformations that leave the hypersphere
\[zz_0+z'z'_0=1.\]
unchanged.

We may ask whether these groups can always be reduced to the \emph{real groups} studied by \Name{Lie} (l. c., III. Abschnitt, pages 360 and following). We note first that all the groups \Go{en-eq-1950-1}{(1)} are isomorphic and reduce to the real group \Go{en-eq-1951-3}{(3)} by a change of variables, putting:
\[z=z_1e^{i\theta},\quad z'=z'_1e^{i\theta'}.\]

Likewise, all the groups \Go{en-eq-1950-2}{(2)} are isomorphic and reduce to group \Go{en-eq-1951-4}{(4)} by a change of variables, putting:
\[z=-\alpha z_1,\quad z'=-\alpha'z'_1\cdot .\]

But there is no way to reduce group \Go{en-eq-1951-4}{(4)} to group \Go{en-eq-1951-3}{(3)} by a similar change of variables. The problem we are setting ourselves here is therefore more general than the one \Name{Lie} solved in the chapter cited. It is closely related to it, however, and can be solved by similar methods, which we will not go into here.

Suppose, then, that by these means we have formed a group \(g\) of order \(r\), all of whose transformations have the form:
\[[z,z';f(z,z'),f'(z,z')],\]
with \(f\) and \(f'\) analytic, and in which, on the other hand, every finite transformation is a \emph{real} power of an infinitesimal transformation, while every \NFolio{PO07b}{191}infinitesimal transformation is a linear combination, with \emph{real} coefficients, of \(r\) fundamental transformations.

The preceding considerations let us form all the groups \(g\) satisfying these conditions. Once we know one such group \(g\), we can immediately form the corresponding group \(G\), whose transformations are:
\[[z,z',z_0,z'_0;f(z,z'),f'(z,z'),f_0(z_0,z'_0),f'_0(z_0,z'_0)].\]

But it is still not certain that a class of surfaces \(s\) corresponds to this group \(G\), and that is what we still have to examine.

If the group \(G\) is of order 1, there is a system of one-dimensional curves that the group leaves unchanged and that are defined by differential equations. Any 3-dimensional surface generated by these curves is left unchanged by the group. So to this group \(G\) there correspond infinitely many surfaces \(s\) depending on an arbitrary function of two variables.

If the group \(G\) is of order 2, there is a system of 2-dimensional surfaces that the group leaves unchanged and that are defined by differential equations. Any 3-dimensional surface generated by these 2-dimensional surfaces is left unchanged by the group. So to this group \(G\) there correspond infinitely many surfaces \(s\) depending on an arbitrary function of just one variable.

If the group \(G\) is of order 3, there is a system of 3-dimensional surfaces that the group leaves unchanged and that are defined by differential equations. So to this group \(G\) there correspond infinitely many surfaces \(s\) depending on an arbitrary constant.

So if the group is of order at most 3, there is always a corresponding class of surfaces \(s\). What happens now if the group is of higher order? Let
\[A_1,A_2,\ldots,A_r\]
be the infinitesimal transformations of the group. We will have:
\[A_k=X_k\frac{df}{dz}+X'_k\frac{df}{dz'}+X_{0k}\frac{df}{dz_0}+X'_{0k}\frac{df}{dz'_0},\]
where \(X_k\) and \(X'_k\) are functions of \(z\) and \(z'\), while \(X_{0k}\) and \(X'_{0k}\) are their complex conjugate functions in \(z_0\) and \(z'_0\).

If \(f\) is the left-hand side of the equation of the surface \(s\), the function \(f\) must satisfy the partial differential equation
\[A_k=0,\]
if not identically, at least where \(f=0\).

So let us form a determinant with 4 rows
\[|X_k\ X'_k\ X_{0k}\ X'_{0k}|,\]
with \(k\) taking 4 of the \(r\) values \(1\), \(2\), \(\ldots\), \(r\). Several cases can arise:

1° Either all the determinants formed in this way vanish identically. Then the group \(G\) is not transitive, and there are infinitely many surfaces \(s\), defined by \NFolio{PO07b}{192}differential equations and depending on an arbitrary constant, that the group leaves unchanged.

This happens, for example, for the group generated by
\[\begin{aligned} iB&=zp-z_0p_0, \\ iB'&=z'p'-z'_0p'_0, \\ C-C'&=z'p-zp'+z'_0p_0-z_0p'_0, \\ i(C+C')&=z'p+zp'-z'_0p_0-z_0p'_0. \end{aligned}\]
I have written \(p\), \(p_0\), etc., for \(\frac{df}{dz}\), \(\frac{df}{dz_0}\), etc. Since the group is of order 4, there is only one determinant,
\[\begin{vmatrix} z & 0 & -z_0 & 0 \\ 0 & z' & 0 & -z'_0 \\ z' & -z & z'_0 & -z_0 \\ z' & z & -z'_0 & -z_0 \end{vmatrix},\]
which is identically zero, and we see that the surfaces
\[zz_0+z'z'_0=K,\]
where \(K\) is an arbitrary constant, are indeed left unchanged by the group.

2° Or not all the determinants vanish identically, but they all vanish at once when
\[\EqKey{en-eq-1966-5}F(z,z',z_0,z'_0)=0.\tag{5}\]

Equation \Go{en-eq-1966-5}{(5)} then defines a 3-dimensional surface. This calls for some explanation. The left-hand side of equation \Go{en-eq-1966-5}{(5)} is complex, so we might think that it amounts to two \emph{real} equations in \(x\), \(y\), \(x'\), \(y'\) defining a \emph{two}-dimensional surface. The equations of this two-dimensional surface would then have to be written:
\[\left\{\begin{aligned} F(z,z',z_0,z'_0)&=0, \\ F_0(z_0,z'_0,z,z')&=0, \end{aligned}\right.\tag{$5^{\text{bis}}$},\]
with \(F_0\) what \(F\) becomes when \(i\) is changed to \(-i\) in its coefficients.

But observe that \(X_{0k}\) and \(X'_{0k}\) are the complex conjugates of \(X_k\) and \(X'_k\). So when we change \(i\), \(z\), \(z'\), \(z_0\), \(z'_0\) into \(-i\), \(z_0\), \(z'_0\), \(z\), \(z'\), it will turn out that \(X_k\) and \(X_{0k}\) exchange places, as do \(X'_k\) and \(X'_{0k}\), and the determinants do not change. We will therefore have:
\[F(z,z',z_0,z'_0)=F_0(z_0,z'_0,z,z'),\]
so the two equations \((5^{\text{bis}})\) are not distinct and consequently define a 3-dimensional surface.

If there is a surface \(s\) that the group leaves unchanged, it can only be the surface \Go{en-eq-1966-5}{(5)}. I say now that the group does in fact leave this surface \Go{en-eq-1966-5}{(5)} unchanged. Indeed, let \(T\) be any transformation of the group. Then the infinitesimal substitutions \NFolio{PO07b}{193}\[T^{-1}A_kT\]
will be the transforms by \(T\) of the fundamental substitutions \(A_k\) of the group.

If we form a determinant \(\Delta\) from 4 substitutions \(A_k\) as just explained, and then form a determinant \(\Delta'\) in the same way from the 4 substitutions \(T^{-1}A_kT\), the determinant \(\Delta'\) will be the transform of \(\Delta\) by the transformation \(T\).

\(F\) is by definition the greatest common divisor of the determinants \(\Delta\). In the same way, the greatest common divisor of the determinants \(\Delta'\) will be the transform of \(F\) by \(T\).

But since \(T\) is in the group, the substitutions \(T^{-1}A_kT\) are linear combinations of the \(A_k\) with constant coefficients. So the determinants \(\Delta'\) will also be linear combinations of the \(\Delta\), and the greatest common divisor of the \(\Delta'\) will therefore equal that of the \(\Delta\) up to a constant factor. So \(F\) reproduces itself up to a constant factor when we apply the transformation \(T\) to it. Hence this transformation leaves the surface \Go{en-eq-1966-5}{(5)} unchanged. \Name{q. e. d.}

This is what happens, for example, for group \Go{en-eq-1951-4}{(4)}, where the functions that play the role of \(X_k\), etc., are:
\[\begin{array}{ccccc} iB & z & 0 & -z_0 & 0 \\ iB' & 0 & z' & 0 & -z'_0 \\ C-C' & z' & -z & z'_0 & -z_0 \\ i(C+C') & z' & z & -z'_0 & -z_0 \\ A-D & 1-z^{2} & -zz' & 1-z_0^{2} & -z_0z'_0 \\ i(A+D) & 1+z^{2} & zz' & -1-z_0^{2} & -z_0z'_0 \\ A'-D' & -zz' & 1-z'^{2} & -z_0z'_0 & 1-z_0'^{2} \\ i(A'+D') & zz' & 1+z'^{2} & -z_0z'_0 & -1-z_0'^{2}. \end{array}\]

Forming the determinants \(\Delta\), we see that their greatest common divisor is
\[zz_0+z'z'_0-1.\]

The group therefore leaves the hypersphere
\[zz_0+z'z'_0=1.\]
unchanged.

3° Or the determinants \(\Delta\) are relatively prime. In that case there is no surface \(s\) left unchanged by the group \(G\).

This happens for group \Go{en-eq-1951-3}{(3)}. Indeed, two of our determinants \(\Delta\) (the first obtained from the substitutions \(A\), \(A'\), \(B\), \(C'\), the second from \(A\), \(A'\), \(B'\), \(C\)) are written:
\[\begin{vmatrix} 1 & 0 & 1 & 0 \\ 0 & 1 & 0 & 1 \\ z & 0 & z_0 & 0 \\ 0 & z & 0 & z_0 \end{vmatrix}=(z-z_0)^{2},\quad \begin{vmatrix} 1 & 0 & 1 & 0 \\ 0 & 1 & 0 & 1 \\ z' & 0 & z'_0 & 0 \\ 0 & z' & 0 & z'_0 \end{vmatrix}=(z'-z'_0)^{2}\]
\NFolio{PO07b}{194}and have no common divisor. The determinants can all vanish at once only if
\[z=z_0,\quad z'=z'_0,\]
which defines a 2-dimensional surface, not a 3-dimensional one.

I will end by giving an example of a class of surfaces \(s\) for which the group \(G\) is continuous and \emph{of infinite order.} For this, take the surface
\[z=z_0.\]

This surface is clearly left unchanged by the group
\[[z,z',z_0,z'_0;\varphi(z),f(z,z'),\varphi(z_0),f_0(z_0,z'_0)],\]
where \(\varphi\) is an arbitrary real function and \(f\) and \(f_0\) are two arbitrary complex functions, each the complex conjugate of the other.

\Head{\SecKey{5-s4}\HeadMark{5-h1980}{§ 4. Definition of the Invariants}§ 4. Definition of the Invariants.}
Let us pose the following problem, analogous to the local problem. Let \(s\) be any surface and \(m\) a point on it; let \(S\) be another surface and \(M\) a point on it. Can we find a transformation that takes \(s\) to \(S'\), with \(S'\) having contact of the \(n\)th order with \(S\) at the point \(M\)?

Without loss of generality we can suppose that \(m\) and \(M\) are at the origin of coordinates. We will then put the equation of the surface \(S\) in the form:
\[\EqKey{en-eq-1982-1}F(X,Y,X',Y')=0,\tag{1}\]
and suppose that \(F\) is expanded in powers of \(X\), \(Y\), \(X'\), \(Y'\). For our purposes we need to know this expansion through the terms of the \(n\)th order inclusive, which means there are
\[N=\frac{(n+1)(n+2)(n+3)(n+4)}{24}-1\]
arbitrary coefficients, which we will call the coefficients \(A\). But we can also suppose, without loss of generality, that \(F\) is of the form
\[F=X-\Phi(Y,X',Y'),\]
and then there are only
\[N'=\frac{(n+1)(n+2)(n+3)}{6}-1\]
arbitrary real coefficients left, which we will call the coefficients \(A'\).

The equation of the surface \(s\) can be put in the form
\[\EqKey{en-eq-1983-2}x=\varphi_1(u,v,w),\quad y=\varphi_2(u,v,w),\quad x'=\varphi_3(u,v,w),\quad y'=\varphi_4(u,v,w),\tag{2}\]
with \(\varphi_1\), \(\varphi_2\), \(\varphi_3\), \(\varphi_4\) 4 real functions that can be expanded in powers of the 3 parameters \(u\), \(v\), \(w\). We need this expansion through the terms of the \(n\)th order inclusive, which means there are \(4N'\) arbitrary real coefficients, which we will call the coefficients \(B\).

\NFolio{PO07b}{195}Here again we can reduce this number. For without loss of generality we can suppose that
\[y=u,\quad x'=v,\quad y'=w,\]
and then there are only \(N'\) arbitrary real coefficients left, which I will call the coefficients \(B'\).

Finally, the equations of the transformation can be written:
\[\EqKey{en-eq-1985-3}Z=\psi(z,z'),\quad Z'=\psi_1(z,z'),\tag{3}\]
where \(\psi\) and \(\psi_1\) are two complex analytic functions that can be expanded in powers of \(z\) and \(z'\). We need the terms through the \(n\)th order, which makes
\[2\left[\frac{(n+1)(n+2)}{2}-1\right]\]
arbitrary complex coefficients, or, what amounts to the same thing,
\[N''=2n^{2}+6n\]
arbitrary real coefficients, which we will call the coefficients \(C\).

With this in place, we can separate the real and imaginary parts in equations \Go{en-eq-1985-3}{(3)}, which gives us:
\[\EqKey{en-eq-1986-4}X=\varphi_1,\quad Y=\varphi_2,\quad X'=\varphi_3,\quad Y'=\varphi_4,\tag{4}\]
with the \(\varphi\)'s functions expanded in powers of \(x\), \(y\), \(x'\), \(y'\).

If in equations \Go{en-eq-1986-4}{(4)} we put in the values \Go{en-eq-1983-2}{(2)} for \(x\), \(y\), \(x'\), \(y'\), we get \(X\), \(Y\), \(X'\), \(Y'\) as functions of \(u\), \(v\), \(w\), in the form:
\[\EqKey{en-eq-1987-5}X=\theta_1(u,v,w),\quad Y=\theta_2(u,v,w),\quad X'=\theta_3(u,v,w),\quad Y'=\theta_4(u,v,w),\tag{5}\]
and these will be the equations of the surface \(S'\).

To express that \(S\) and \(S'\) have contact of the \(n\)th order, substitute their values \Go{en-eq-1987-5}{(5)} for \(X\), \(Y\), \(X'\), \(Y'\) in \(F\). We will have \(F\) expanded in powers of \(u\), \(v\), \(w\), and we will call this expansion \Go{en-eq-2065-6}{(6)}. The condition we have to express is that all terms of this expansion through the \(n\)th order inclusive vanish. Since the terms of degree zero vanish on their own, this leaves \(N'\) coefficients that have to vanish. And these coefficients are given by polynomials in the \(A\)'s, the \(B\)'s, and the \(C\)'s, and are linear and homogeneous in the \(A\)'s.

So we have \(N'\) equations to satisfy. If we take the \(A\)'s and the \(B\)'s (that is, the two surfaces \(s\) and \(S\)) as given and the \(C\)'s (that is, the transformation) as unknown, we have \(N''\) unknowns. For \(n<9\), we have:
\[N''>N',\]
that is, more unknowns than equations. For \(n\geqq 9\), we have
\[N''<N',\]
that is, more equations than unknowns.

The problem would thus always be solvable for \(n<9\) and generally impossible \NFolio{PO07b}{196}for \(n\geqq 9\); but we should look more closely. Suppose we eliminate the \(C\)'s from the \(N'\) relations. How many distinct relations between the \(A\)'s and the \(B\)'s will be left? To find out, we will proceed by differentiation. Suppose we have written equations \Go{en-eq-1982-1}{(1)} and \Go{en-eq-1983-2}{(2)} in the special form in which the \(A\)'s and the \(B\)'s reduce to the \(A'\)'s and the \(B'\)'s. As we saw, this is no restriction on generality. Our relations will be satisfied when the two surfaces \(s\) and \(S\) are identical and the transformation reduces to the identity transformation. That is, they will be satisfied when each \(A'\) equals the corresponding \(B'\), and each \(C\) takes the value \(C_0\) (\(C_0\) being equal, as the case may be, to \(0\) or to \(1\)) that corresponds to the identity substitution. Now give the \(A'\)'s and the \(C\)'s infinitesimal increments, so that we have:
\[A'_i=B'_i+\delta A'_i,\quad C=C_0+\delta C.\]

Differentiating our \(N'\) equations will give \(N'\) linear relations among the \(N'\) differentials \(\delta A'\) and the \(N''\) differentials \(\delta C\). These relations are all distinct, because each will contain only one of the differentials \(\delta A'\), and it will have coefficient \(1\). For example, in the relation we get by setting the coefficient of \(u^{2}vw\) in expansion \Go{en-eq-2065-6}{(6)} equal to \(0\), the only \(\delta A'\) that occurs is the one for the coefficient of \(Y^{2}X'Y'\) in expansion \Go{en-eq-1982-1}{(1)}.

Now eliminate one of the \(\delta C\)'s, which we will call \(\delta C_1\). This differential will occur in at least one of our relations, for otherwise we could satisfy the relations by setting all the \(\delta A'\)'s to zero without setting all the \(\delta C\)'s to zero. Suppose, then, that \(\delta C_1\) occurs in the relation containing \(\delta A'_1\). By subtracting a suitable multiple of this relation from each of the others, we will eliminate \(\delta C_1\), and \(N'-1\) linear equations will remain. They will all be distinct, since each of the \(\delta A'\)'s other than \(\delta A'_1\) will occur in one of these equations and in only one.

By setting \(\delta A'_1=0\) in them, we get equations of the same form, on which we can operate as before, eliminating \(\delta C_2\) and reducing the number of relations by one, unless we can satisfy them by setting all the \(\delta A'\)'s to zero without setting all the \(\delta C\)'s to zero, and so on.

We thus see that the number of distinct relations we are looking for is
\[N'-N''+P,\]
where \(P\) is the number of ways to satisfy the given equations by setting all the \(\delta A'\)'s to zero without setting all the \(\delta C\)'s to zero.

Now every solution of these equations with \(\delta A'=0\), and hence with no change in the surface \(S\), corresponds to an infinitesimal transformation that takes \(S\) to itself, or at least to a surface having contact of order \(n\) with \(S\) at the point \(M\).

So \(P\) is nothing other than the order of this group. We should not think that \(P\) is the order of the group \(G\) defined above. Indeed, among the substitutions of the group we must take only those that preserve the point \(M\), which already reduces \NFolio{PO07b}{197}the order by 3. On the other hand, suppose for example that the point \(M\) is the origin, and consider a polynomial of the \(n\)th order in \(x\), \(y\), \(x'\), \(y'\), vanishing at the origin (that is, at \(M\)). This polynomial will be transformed into a series arranged in powers of \(x\), \(y\), \(x'\), \(y'\), vanishing at the origin. \emph{If in this series the terms of order \(n\) and lower are identical to the original polynomial,} the corresponding transformation will be one of those that \Name{Lie} calls in his Chapter 28 a \emph{transformation of order \(n+1\).} From our point of view, it will correspond to \(\delta C\)'s that are all zero and will have to be regarded as the identity transformation. This too reduces the order. Thus \(P\) is not equal to the order \(r\) of \(G\); it is the order of the group formed by those transformations of \(G\) that preserve the origin \(M\) and are of order at most \(n\) in \Name{Lie}'s sense. We see that for very large \(n\), \(P\) reduces to \(r-3\).

In any case, the number of distinct relations between the \(A'\)'s and the \(B'\)'s is
\[N'-N''+P.\]

These relations express that the two surfaces \(S\) and \(s\) can be transformed so as to bring them into contact of order \(n\). If \(s\) is given, the coefficients of \(S\) must satisfy \(N'-N''+P\) conditions; that is, \(N'-N''+P\) functions of these coefficients, \emph{which we will call the \(n\)th-order invariants of our surface \(S\),} must have the appropriate values. I will not go into the details of the proof, which would proceed as in all similar cases.

We thus arrive at the following rule, which shows us the importance of these invariants: \emph{for two surfaces \(s\) and \(S\) to be transformable into one another, all the invariants of all orders of the two surfaces must have the same value at corresponding points.}

\Head{\SecKey{5-s5}\HeadMark{5-h2000}{§ 5. Study of Some Simple Cases}§ 5. Study of Some Simple Cases.}
Suppose first that the group \(G\) reduces to the identity substitution, that is, that no transformation leaves \(s\) and \(S\) unchanged; we know that if the local problem has a solution, it has only one. Consider any system of invariants, at least 3 of them, and let \(m_1\) be a point of \(s\). To find out which point \(M_1\) of \(S\) can correspond to \(m_1\), we must look for the point of \(S\) that has the same invariants as \(m_1\). This condition determines the point \(M_1\), so that we know which point of \(S\) \emph{can} correspond to each point of \(s\); it remains to check whether the correspondence thus defined between the points of the two surfaces defines a transformation of the required form.

Suppose now that the group \(G\) is of order 1. There are then infinitely many points of \(S\) that have the same invariants as \(m_1\), and they form a curve on \(S\); if, moreover, \(s\) can be transformed into \(S\), it can be done in infinitely many ways, so that any point \(M_1\) on the curve \(L\) can correspond to \(m_1\). Taking \NFolio{PO07b}{198}any point \(m_1\) of \(s\), then, and the corresponding curve \(L\) of \(S\), we will choose \emph{arbitrarily} on this curve the point \(M_1\) that is to correspond to \(m_1\). The transformation, if it exists, will then be completely determined; how shall we find the point \(M_2\) that is to correspond to another point \(m_2\) of \(s\)? Suppose first that the points \(m_1\) and \(m_2\) are infinitesimally close; the same must be true of \(M_1\) and \(M_2\). If the points \(m_1\) and \(M_1\) are given, the transformation, if it exists, is completely determined. We can expand \(Z-Z_1\) and \(Z'-Z'_1\) in powers of \(z-z_1\) and \(z'-z'_1\) (assuming that \(Z=Z_1\), \(Z'=Z'_1\) at the point \(M_1\) and \(z=z_1\), \(z'=z'_1\) at the point \(m_1\)), and it is easy to calculate the first coefficients of the expansion as functions of the coordinates of the points \(m_1\) and \(M_1\). Once we know these first coefficients, we will know how the magnitude and direction of the infinitesimal vector \(M_1M_2\) depend on those of the vector \(m_1m_2\); given the point \(m_2\), we can therefore deduce the point \(M_2\).

If now \(m_1\) and \(m_2\) are not infinitesimally close, let us join \(m_1\) to \(m_2\) by any curve lying on \(s\); we have to determine the corresponding curve on \(S\). To do so, consider a segment \(mm'\) of the curve \(m_1m_2\) and the corresponding segment \(MM'\) of the curve \(M_1M_2\). Let \(x\), \(y\), \(x'\), \(y'\) be the coordinates of \(m\), and \(X\), \(Y\), \(X'\), \(Y'\) those of \(M\); let \(x+dx\), \(y+dy\), \(x'+dx'\), \(y'+dy'\) be those of \(m'\), and \(X+dX\), \(Y+dY\), \(X'+dX'\), \(Y'+dY'\) those of \(M'\). From what precedes, we have a relation between
\[\begin{gathered} x,\quad y,\quad x',\quad y',\quad X,\quad Y,\quad X',\quad Y' \\ dx,\quad dy,\quad dx',\quad dy',\quad dX,\quad dY,\quad dX',\quad dY' \end{gathered}\]
and, if the curve \(m_1m_2\) is given in such a way that \(x\), \(y\), \(x'\), \(y'\), \(dx\), \(dy\), \(dx'\), \(dy'\) can be treated as known functions of a single parameter \(t\) and its differential \(dt\), this relation will give us a differential equation between
\[t,\quad X,\quad Y,\quad X',\quad Y',\quad \frac{dX}{dt},\quad \frac{dY}{dt},\quad \frac{dX'}{dt},\quad \frac{dY'}{dt}\]
which will determine the unknown functions \(X\), \(Y\), \(X'\), \(Y'\) as functions of \(t\), and consequently the curve \(M_1M_2\).

We would proceed on the same principles if the group \(G\) were of order greater than 1. We will examine the case of group \Go{en-eq-1951-4}{(4)} of \Go{en-5-s3}{§ 3} in more detail later.

A few more words about the example cited above, in which the group \(G\) is of infinite order. Suppose that the surface \(S\) reduces to the plane
\[X=0.\]

What conditions must the surface \(s\) satisfy for the local problem to be solvable? At every point of \(s\), we have \(X=0\).

Let \(F(x,\penalty300 y,\penalty300 x',\penalty300 y')=0\) be the equation of the surface \(s\); by differentiation we get the equation
\[\EqKey{en-eq-2007-1}\frac{dF}{dx}dx+\frac{dF}{dy}dy+\frac{dF}{dx'}dx'+\frac{dF}{dy'}dy'=0.\tag{1}\]

But since this equation of the surface \(s\) can also be written \(X=0\), we \NFolio{PO07b}{199}have:
\[\frac{dX}{dx}dx+\frac{dX}{dy}dy+\frac{dX}{dx'}dx'+\frac{dX}{dy'}dy'=0.\]

The four derivatives of \(X\) are therefore proportional to the four derivatives of \(F\), not at every point of space, but at every point of \(s\).

With that understood, consider the equations
\[X=0,\quad Y=Y_0\quad Y_0\text{ being a constant.}\]

They define a two-dimensional surface that I will call \(\sigma(Y_0)\) and that lies entirely on \(s\); I propose to form the differential equation of these surfaces \(\sigma(Y_0)\). We have:
\[\frac{dY}{dx}dx+\frac{dY}{dy}dy+\frac{dY}{dx'}dx'+\frac{dY}{dy'}dy'=0\]
or:
\[\frac{dX}{dy}dx-\frac{dX}{dx}dy+\frac{dX}{dy'}dx'-\frac{dX}{dx'}dy'=0\]
or, on \(s\):
\[\EqKey{en-eq-2011-2}\frac{dF}{dy}dx-\frac{dF}{dx}dy+\frac{dF}{dy'}dx'-\frac{dF}{dx'}dy'=0.\tag{2}\]

We thus have three equations relating \(x\), \(y\), \(x'\), \(y'\) and their differentials. They are the two differential equations \Go{en-eq-2007-1}{(1)} and \Go{en-eq-2011-2}{(2)} and the equation \(F=0\). Let us eliminate \(y'\) and \(dy'\) from these three equations. There will remain a differential equation:
\[\EqKey{en-eq-2012-3}\xi dx+\eta dy+\xi'dx'=0\tag{3}\]
where \(\xi\), \(\eta\), \(\xi'\) are known functions of \(x\), \(y\), \(x'\).

Equation \Go{en-eq-2012-3}{(3)} must satisfy a condition of integrability, which is easy to form. If this condition is not satisfied, the local problem cannot be solved. If, on the other hand, it is satisfied, I say that we will have a solution of the problem. Indeed, as soon as equation \Go{en-eq-2012-3}{(3)} has been integrated, we will have the values of \(X\) and \(Y\) at every point of the surface \(s\). Let us give \(x'\) and \(y'\) any values \(x'_0\) and \(y'_0\); we will then have the value of the function
\[Z=X+iY\]
at every point of the curve \(l\), the intersection of the surface \(s\) with the 2-dimensional plane
\[x'=x'_0,\quad y'=y'_0.\]

Now when we know an \emph{analytic} function of one variable along a curve, we know it in the whole plane. We will therefore know the function \(Z\) for every value of \(z\) when \(z'=x'_0+iy'_0\); but since \(x'_0\) and \(y'_0\) can have any values, we will know \(Z\) for all values of \(z\) and \(z'\). We know that \(Z\) is an analytic function of \(z\), that is, that
\[\frac{dZ}{dz_0}=0\]
if \(Z\) is expressed as a function of \(z=x+iy\), of \(z_0=x-iy\), of \(z'\) and of \(z'_0\). \NFolio{PO07b}{200}This equation holds at every point of space, and from it we deduce:
\[\frac{d^{2}Z}{dz_0dz'_0}=0\]
which tells us that \(\frac{dZ}{dz'_0}\) is an analytic function of \(z\). It remains to show that \(Z\) is an analytic function of \(z'\), which would be expressed by the relation
\[\frac{dZ}{dz'_0}=0.\]

Since the function \(X+iY\) is defined by equation \Go{en-eq-2012-3}{(3)}, we have, \emph{not throughout space, but at every point of \(s\):}
\[\begin{gathered} \frac{dX}{dx}=A\frac{dF}{dx};\quad \frac{dY}{dx}=B\frac{dF}{dx}+C\frac{dF}{dy}, \\ \frac{dX}{dy}=A\frac{dF}{dy};\quad \frac{dY}{dy}=B\frac{dF}{dy}-C\frac{dF}{dx}, \\ \frac{dX}{dx'}=A\frac{dF}{dx'};\quad \frac{dY}{dx'}=B\frac{dF}{dx'}+C\frac{dF}{dy'}, \\ \frac{dX}{dy'}=A\frac{dF}{dy'};\quad \frac{dY}{dy'}=B\frac{dF}{dy'}-C\frac{dF}{dx'}, \end{gathered}\]
where \(A\), \(B\), \(C\) are undetermined functions.

But the equation \(\frac{dZ}{dz_0}=0\) is equivalent to
\[\frac{dX}{dx}=\frac{dY}{dy},\quad \frac{dX}{dy}=-\frac{dY}{dx}\]
or
\[\begin{gathered} (A+C)\frac{dF}{dx}-B\frac{dF}{dy}=0, \\ B\frac{dF}{dx}+(A+C)\frac{dF}{dy}=0; \end{gathered}\]
hence
\[(A+C)^{2}+B^{2}=0\]
or, since \(A\), \(B\), and \(C\) are necessarily real:
\[A+C=B=0\]
hence
\[\frac{dX}{dx'}=\frac{dY}{dy'},\quad \frac{dX}{dy'}=-\frac{dY}{dx'}\]
which is equivalent to
\[\frac{dZ}{dz'_0}=0\]
an equation that is thus satisfied at every point of \(s\). Now we have seen that \(\frac{dZ}{dz'_0}\) is an analytic function of \(z\), and since this function vanishes at every point of \(s\), \NFolio{PO07b}{201}it must vanish identically. So the equation \(\frac{dZ}{dz'_0}=0\) must be satisfied throughout space. \Name{q. e. d.}

We may note that equation \Go{en-eq-2012-3}{(3)} admits infinitely many solutions and that \(Y\) can be replaced by any \emph{real} function of \(Y\). In that case \(Z\) is replaced by any real function of \(Z\) we choose. As for the second function \(Z'=X'+iY'\), it can obviously be quite arbitrary in the case before us.

\Head{\SecKey{5-s6}\HeadMark{5-h2018}{§ 6. The Mixed Problem}§ 6. The Mixed Problem.}
We are going to introduce a new problem, which we will call the \emph{mixed problem} because it lies, so to speak, halfway between the local problem and the extended problem.

Suppose that the surfaces \(s\) and \(S\) have no singular points.

Suppose that the local problem can be solved in the neighborhood of each point \(m\) of the surface \(s\). If then
\[\varphi(z,z',z_0,z'_0)=0\]
is the equation of the surface \(s\) and
\[\Phi(Z,Z',Z_0,Z'_0)=0\]
that of the surface \(S\), we can find functions
\[\EqKey{en-eq-2021-1}Z=f(z,z'),\quad Z'=f'(z,z')\tag{1}\]
that are analytic in the neighborhood of the point \(m\) and such that we have identically in the neighborhood of this point \(m\):
\[\EqKey{en-eq-2021-2}\Phi[f(z,z'),f'(z,z'),f_0(z_0,z'_0),f'_0(z_0,z'_0)]=\varphi(z,z',z_0,z'_0)\psi(z,z',z_0,z'_0)\tag{2}\]
where \(\psi\) is an analytic function of \(z\), \(z'\), \(z_0\), \(z'_0\) in the neighborhood of the point \(m\).

We must further suppose that the Jacobian determinant
\[\frac{dZ}{dz}\frac{dZ'}{dz'}-\frac{dZ'}{dz}\frac{dZ}{dz'}\]
does not vanish at the point \(m\); otherwise, on solving equations \Go{en-eq-2021-1}{(1)}, we would not find analytic functions of \(Z\) and \(Z'\) for \(z\) and \(z'\). It follows that the function \(\psi\), which is finite and analytic at the point \(m\), does not vanish there.

Since the functions \(f\), \(f'\), \(\psi\) depend on the point \(m\), we will show this explicitly by setting:
\[f(z,z')=Z(m);\quad f'(z,z')=Z'(m);\quad f_0(z_0,z'_0)=Z_0(m);\quad f'_0(z_0,z'_0)=Z'_0(m)\]
and writing \(\psi(m;z,\penalty300 z',\penalty300 z_0,\penalty300 z'_0)\), or simply \(\psi(m)\), instead of \(\psi(z,\penalty300 z',\penalty300 z_0,\penalty300 z'_0)\). What we retain, then, is that the function \(\psi(m)\) is finite, analytic, and nonzero in the neighborhood of \(m\).

On the other hand, the local problem may admit several solutions or \NFolio{PO07b}{202}infinitely many. It is only in this case, indeed, that the question we are about to take up can be of interest. If this is so, we will denote by \(Z(m)\), \(Z'(m)\) one of the solutions of the local problem at the point \(m\), and we will choose this solution arbitrarily, but once and for all.

We must now ask whether there are functions
\[f(z,z'),\quad f'(z,z')\]
that remain analytic at every point of \(s\) and such that we have an identity of form \Go{en-eq-2021-2}{(2)} in which the function \(\psi\) remains analytic, finite, and nonzero at every point of \(s\). That is what we will call the \emph{mixed problem.}

We will suppose that the two surfaces \(s\) and \(S\) are continuous from the analytic point of view, so that the functions \(\varphi\) and \(\Phi\) are analytic for all the values of the variables we have to consider.

If the local problem admitted only one solution, that is, if the surface \(s\) admitted no transformation into itself, the mixed problem would obviously have to be answered in the affirmative. Indeed, let \(Z(m)\) and \(Z'(m)\) be the functions for a point \(m\) of \(s\), and let \(Z(m')\), \(Z'(m')\) be those for another point \(m'\) of \(s\), which exist by our hypotheses. These functions, substituted for \(f(z,z')\), \(f'(z,z')\), satisfy condition \Go{en-eq-2021-2}{(2)}; by analytic continuity, the same must hold for the functions that are the analytic continuation of \(Z(m)\), \(Z'(m)\). Now if the local problem admits only one solution, these two solutions must be identical, from which it follows that \(Z(m')\), \(Z'(m')\) can be nothing other than the analytic continuation of \(Z(m)\), \(Z'(m)\).

Since we suppose that the local problem admits a solution at every point of \(s\), we know that the functions \(Z(m')\), \(Z'(m')\) are analytic and have no singularity in the neighborhood of the point \(m'\). We can therefore carry on the analytic continuation of \(Z(m)\), \(Z'(m)\) over the whole surface \(s\) without meeting any singularity. These functions, together with their analytic continuation, thus give us the solution of the mixed problem.

But the same is no longer true if the surface \(s\) admits transformations into itself, since the solution of the problem is no longer unique. We know that \(Z(m')\), \(Z'(m')\) have no singularity near \(m'\), and we know that we can continue the functions \(Z(m)\), \(Z'(m)\) analytically; but we no longer know whether \(Z(m')\), \(Z'(m')\) are the analytic continuations of \(Z(m)\), \(Z'(m)\). The question, then, is whether these analytic continuations of \(Z(m)\), \(Z'(m)\) (from now on we will simply say whether ``the functions \(Z(m)\) and \(Z'(m)\)'') can have singularities on the surface \(s\).

We have to find out what these singularities can be. To do so, we note that if we set:
\[Z(m)=F[Z(m'),Z'(m')],\quad Z'(m)=F'[Z(m'),Z'(m')]\]
the substitution
\[\left[Z,Z',Z_0,Z'_0;F[Z,Z'],F'[Z,Z'],F_0[Z_0,Z'_0],F'_0[Z_0,Z'_0]\right]\]
\NFolio{PO07b}{203}will be a substitution of the fundamental group \(G\) for the surface \(S\). Moreover, suppose that \(Z(m)\), \(Z'(m)\), considered as functions of \(z\) and \(z'\), have a singularity in the neighborhood of the point \(m'\). Since, on the other hand, in the neighborhood of this point \(Z(m')\), \(Z'(m')\) are regular analytic functions of \(z\) and \(z'\) and conversely \(z\) and \(z'\) are regular analytic functions of \(Z(m')\), \(Z'(m')\), the functions
\[F(Z,Z'),\quad F'(Z,Z')\]
[that is, \(Z(m)\), \(Z'(m)\) considered as functions of \(Z(m')\), \(Z'(m')\)] must have a singularity. So we are brought back once again to the study of the fundamental group \(G\) of the surface \(S\).

We can already draw the following conclusion. Suppose that for every substitution of the group \(G\) the functions
\[F(Z,Z'),\quad F'(Z,Z')\]
have no singularity at any point of the surface \(S\). This is what happens in a great many cases, and precisely in the most important ones. In particular, we will see that it happens if the surface \(S\) is a hypersphere. This is what we will call condition \(A\).

The functions \(Z(m)\), \(Z'(m)\) can then be continued analytically over the whole surface \(s\) without having a singularity at any point of that surface. It remains to show that these functions are single-valued. This is what happens \emph{if we further suppose that the surface \(s\) is simply connected;} for in that case, if the function \(Z(m)\) were not single-valued, two of its branches could be interchanged only by going around a singular point, and we have seen that there are none.

Thus for simply connected surfaces satisfying condition \(A\), whenever the local problem can be solved at each point of the surface, the mixed problem will admit a solution.

I do not intend to carry the discussion of condition \(A\) all the way through. I will confine myself to a few remarks:

1° I suppose that the functions \(Z(m)\), \(Z'(m)\) can be defined so as to be continuous functions of the point \(m\). In other words, we know that the local problem admits a solution around each point of \(s\); and I further suppose that the two solutions of this problem that correspond to two infinitesimally close points differ infinitesimally little from one another. Let us again set:
\[Z(m)=F[Z(m'),Z'(m')],\quad Z'(m)=F'[Z(m'),Z'(m')].\]

We have seen that the substitution defined by the two functions \(F\) and \(F'\) belongs to the group \(G\) of \(S\); but in this group we must distinguish the infinitesimal transformations and their combinations, which form a \emph{continuous} group \(G_0\) contained in \(G\).

I say that under our new hypothesis the substitution \(F\), \(F'\) belongs not only \NFolio{PO07b}{204}to \(G\), but also to \(G_0\). Indeed, this substitution can be denoted by \((m,m')\), since by its definition it depends on the two points \(m\) and \(m'\).

Let us join \(m\) and \(m'\) by any arc of a curve lying on \(s\) and divide this arc into infinitely many infinitesimal arcs
\[mm_1,m_1m_2,\ldots,m_{n-1}m_n,m_nm'.\]

Then the substitution \((m,m')\) can be viewed as the composition of the substitutions
\[(m,m_1),(m_1,m_2),\ldots,(m_{n-1},m_n),(m_n,m')\]
which are infinitesimal. It therefore belongs to \(G_0\). In this case, then, it is enough that condition \(A\) holds for all the transformations of \(G_0\).

2° Suppose that condition \(A\) holds for all the \emph{infinitesimal} transformations of \(G\). I say that it will also hold for all the \emph{finite} transformations of \(G_0\). Indeed, if it holds for two transformations, it will hold for their products as well. \Name{Cauchy}'s theorem on the integrability of differential equations makes it easy to complete the proof.

3° It is easy to see that the substitutions of \(G\) can never have certain kinds of singularity; for example, they will never have a pole if the whole surface \(S\) lies at a finite distance, for since the point
\[Z(m),\quad Z'(m),\quad Z_0(m),\quad Z'_0(m)\]
must lie on the surface \(S\), its coordinates cannot become infinite.

4° Nor can they, at least in a very wide range of cases, have algebraic branch points; but this takes a closer look. To make it easier to explain, I will change notation for a moment and write \(x_1\) and \(y_1\) in place of \(Z(m')\), \(Z'(m')\), and \(x\) and \(y\) in place of \(Z(m)\), \(Z'(m)\). We will then have:
\[x=F(x_1,y_1),\quad y=F'(x_1,y_1)\]
from which we get
\[x_1=\theta(x,y),\quad y_1=\theta'(x,y)\]
and, for the equation of the surface \(S\):
\[\Phi(x,y,x_0,y_0)=0.\]

I will then set:
\[\begin{gathered} x_2=\theta(x_1,y_1),\quad y_2=\theta'(x_1,y_1) \\ x_3=\theta(x_2,y_2),\quad y_3=\theta'(x_2,y_2) \\ \ldots \\ \Phi_n=\Phi(x_n,y_n,x_n^0,y_n^0), \end{gathered}\]
where \(x_n^0\) and \(y_n^0\) are the complex conjugates of \(x_n\) and \(y_n\). We will then have the identity
\[\Phi_1=\Phi\psi(x,y,x_0,y_0)\]
where \(\psi\) is a regular function that does not vanish at the point under consideration.

Let \(a\), \(b\) be the values of \(Z(m)\), \(Z'(m)\) that correspond to the point \(m'\) of the surface \(s\), and let \(a_1\), \(b_1\) be the values of \(Z(m')\), \(Z'(m')\) that correspond to this same point \(m'\). \NFolio{PO07b}{205}What we call the ``point under consideration'' is the point \(x=a\), \(y=b\), \(x_1=a_1\), \(y_1=b_1\).

In a very wide range of cases, the group \(G\) for the surface \(S\) will contain a substitution
\[T=(Z,Z',Z_0,Z'_0;Z_1,Z'_1,Z_1^0,Z_1'^0)\]
that takes the surface \(S\) into itself and takes the point \(Z=a\), \(Z'=b\) to \(Z_1=a_1\), \(Z'_1=b_1\), in such a way that in the neighborhood of \(Z=a\), \(Z'=b\) the functions \(Z_1\), \(Z'_1\) are analytic in \(Z\) and \(Z'\) and, conversely, in the neighborhood of \(Z_1=a_1\), \(Z'_1=b_1\) the functions \(Z\), \(Z'\) are analytic in \(Z_1\) and \(Z'_1\). If this condition holds, we can always suppose that
\[a=a_1,\quad b=b_1.\]

Indeed, if this were not so, we could apply the inverse substitution of \(T\) to \(Z(m')\), \(Z'(m')\), and we would get new functions \(Y(m')\), \(Y'(m')\) such that we have:
\[Y(m')=a,\quad Y'(m')=b\]
for
\[Z(m')=a_1,\quad Z'(m')=b_1\]
that is, for
\[Z(m)=a,\quad Z'(m)=b\]
while \(Z(m)\), \(Z'(m)\), considered as functions of \(Y(m')\), \(Y'(m')\), would have a branch point.

We can then suppose, without loss of generality:
\[a=b=a_1=b_1=0.\]

If this is so, the functions \(F(x_1,y_1)\), \(F'(x_1,y_1)\) vanish and have a branch point at \(x_1=y_1=0\). If we consider the inverse functions
\[x_1=\theta(x,y),\quad y_1=\theta'(x,y)\]
these functions can be expanded in powers of \(x\) and \(y\). At \(x=y=0\) they vanish, \emph{as does the Jacobian determinant:}
\[\Delta=\frac{dx_1}{dx}\frac{dy_1}{dy}-\frac{dx_1}{dy}\frac{dy_1}{dx}=\frac{\partial(x_1,y_1)}{\partial(x,y)}.\]
With this understood, we have in succession:
\[\Phi_1=\Phi\psi,\quad \Phi_2=\Phi_1\psi_1,\ldots,\Phi_{n+1}=\Phi_n\psi_n\]
where for brevity we have set:
\[\psi_n=\psi(x_n,y_n,x_n^0,y_n^0).\]
This lets us write:
\[\Phi_n=\Phi H_n\]
where
\[H_1=\psi,\quad H_2=\psi\psi_1,\ldots,H_n=\psi\psi_1\ldots\psi_{n-1}.\]
Since by hypothesis \(\psi\) does not vanish at the origin, neither does \(\psi_n\), and consequently neither does \(H_n\).

\NFolio{PO07b}{206}Let:
\[\Delta_n=\frac{\partial(x_n,y_n)}{\partial(x,y)}=\frac{\partial(x_n,y_n)}{\partial(x_{n-1},y_{n-1})}\cdots\frac{\partial(x_2,y_2)}{\partial(x_1,y_1)}\frac{\partial(x_1,y_1)}{\partial(x,y)}.\]
It is clear that \(\Delta_n\) has a zero of order \(n\) at \(x=y=0\).

We can always suppose
\[x_1=\alpha x+\eta_2,\quad y_1=\eta'_2\]
where \(\eta_2\) and \(\eta'_2\) are series expanded in powers of \(x\) and \(y\) and starting with terms of the \(2\)nd degree. For we can always bring the functions \(\theta\) and \(\theta'\) to this form by a linear change of variables. But we will first make one more hypothesis: we will suppose that \(x_1\), and consequently \(x_n\), is a function of \(x\) alone. We then have:
\[\Delta_n=\frac{dx_n}{dx}\frac{dy_n}{dy}\]
and since at \(x=y=0\) we have \(\frac{dx_n}{dx}=\alpha^{n}\), we see that \(\frac{dy_n}{dy}\) must have a zero of order \(n\). Then, on differentiating \(\Phi_n=\Phi H_n\), we get:
\[\frac{d\Phi_n}{dy_n}\frac{dy_n}{dy}=H_n\frac{d\Phi}{dy}+\Phi\frac{dH_n}{dy}.\]

The left-hand side has a zero of order \(n\), and \(H_n\) does not vanish. The equation \(\Phi=0\) must therefore imply \(\frac{d\Phi}{dy}=0\) up to quantities of order \(n\) in \(x\), \(y\), \(x_0\), \(y_0\); that is, the two surfaces
\[\Phi=0,\quad \frac{d\Phi}{dy}=0\]
have contact of order \(n\). Since we can take the integer \(n\) as large as we please, we must conclude that the equation \(\Phi=0\) implies \(\frac{d\Phi}{dy}=0\). For the same reason it must imply \(\frac{d\Phi}{dy_0}=0\).

But this is possible only if we have:
\[\Phi=f(x,x_0)f_1(x,y,x_0,y_0)\]
where \(f_1\) does not vanish at \(x=y=x_0=y_0=0\); that is, if the equation of the surface \(S\) reduces to
\[f(x,x_0)=0.\]
This is a very special form of equation, and it admits a continuous group \(G\) of infinite order.

But we made a very special hypothesis at the outset, namely that \(x_1\) is a function of \(x\) alone, and it remains to show that a suitable change of variables can always bring us to the case in which this hypothesis holds.

I want to show that there is a function \(\xi(x,y)\) that can be expanded in powers of \(x\) and \(y\) and such that we have identically
\[\xi(x_1,y_1)=F[\xi(x,y)]\]
\NFolio{PO07b}{207}where \(F\) can be expanded in powers of \(\xi\). Let us set:
\[\begin{aligned} \xi(x,y)&=\xi_1+\xi_2+\xi_3+\cdots, \\ F&=\beta_1\xi+\beta_2\xi^{2}+\beta_3\xi^{3}+\cdots, \end{aligned}\]
where \(\xi_n\) is homogeneous of degree \(n\) in \(x\) and \(y\). We will first have:
\[\xi_1=x,\quad \beta_1=\alpha.\]
Then, by successive approximations, we will determine \(\xi_2\) and \(\beta_2\), then \(\xi_3\) and \(\beta_3\), and so on. To determine \(\xi_n\) and \(\beta_n\) we will have an identity of the form
\[\xi_n(\alpha x,0)=\alpha\xi_n(x,y)+\beta_nx^{n}+\text{ known terms}\]
and we can determine \(\xi_n\) and \(\beta_n\) without difficulty. We could even suppose \(\beta_n=0\) unless we have:
\[\alpha^{n-1}=1.\]

As for the convergence of the series, it could be established by the method of majorant functions.

We could then take \(\xi\) and \(y\) as the new variables in place of \(x\) and \(y\) and repeat the preceding argument. We would thus see that the equation of \(S\) must have the form:
\[f[\xi(x,y),\xi_0(x_0,y_0)]=0.\]

5° Since the two surfaces \(s\) and \(S\) play identical roles, it is clear that instead of considering the group \(G\) of the surface \(S\), we could just as well have considered the group \(g\) of the surface \(s\).

\Head{\SecKey{5-s7}\HeadMark{5-h2058}{§ 7. Transformations of the Hypersphere}§ 7. Transformations of the Hypersphere.}
I suppose that the surface \(s\) is the ``hypersphere'':
\[\EqKey{en-eq-2059-1}zz_0+z'z'_0=1\tag{1}\]
and I propose to determine the corresponding group \(G\). I first note that this hypersphere is taken into itself by the linear substitutions
\[\EqKey{en-eq-2059-2}\left(z,z';\frac{az+bz'+c}{a''z+b''z'+c''},\frac{a'z+b'z'+c'}{a''z+b''z'+c''}\right)\tag{2}\]
provided that the coefficients \(a\), \(b\), \(\ldots\) satisfy the conditions:
\[\EqKey{en-eq-2059-3}\left\{\begin{aligned} &aa_0+a'a'_0-a''a''_0=bb_0+b'b'_0-b''b''_0=-cc_0-c'c'_0+c''c''_0, \\ &ab_0+a'b'_0-a''b''_0=bc_0+b'c'_0-b''c''_0=ca_0+c'a'_0-c''a''_0=0, \\ &a_0b+a'_0b'-a''_0b''=b_0c+b'_0c'-b''_0c''=c_0a+c'_0a'-c''_0a''=0. \end{aligned}\right.\tag{3}\]

Substitutions \Go{en-eq-2059-2}{(2)} obviously form a group, which I will call \(\Gamma\). It is a continuous group of order 8, precisely group \Go{en-eq-1951-4}{(4)} of \Go{en-5-s3}{§ 3}. The discontinuous groups contained in this group \(\Gamma\) are precisely the hyperfuchsian groups discovered by M. \Name{Picard}.

It remains to find out whether \(\Gamma\) is identical to \(G\) or whether \(\Gamma\) is a subgroup of \(G\). I will first establish that \emph{\(G\) contains no infinitesimal substitutions other than those of \(\Gamma\)}.

\NFolio{PO07b}{208}For this purpose it will be useful to transform the equation of the hypersphere by setting:
\[z=\frac{1+x}{1-x},\quad z_0=\frac{1+x_0}{1-x_0},\quad z'=\frac{y\sqrt{2}}{1-x},\quad z'_0=\frac{y_0\sqrt{2}}{1-x_0}\]
hence:
\[zz_0+z'z'_0-1=\frac{2(x+x_0+yy_0)}{(1-x)(1-x_0)}.\]

The equation of the hypersphere thus becomes:
\[x+x_0+yy_0=0.\tag{4}\]
Let us apply an infinitesimal transformation to our variables by changing \(x\) and \(y\) to \(x+\xi\) and \(y+\eta\). For this transformation to leave the hypersphere unchanged, we must have the identity:
\[\EqKey{en-eq-2063-5}\xi+\xi_0+\eta y_0+\eta_0y=(x+x_0+yy_0)\psi\tag{5}\]
where \(\psi\) is an analytic function of \(x\), \(x_0\), \(y\), \(y_0\).

Let us expand \(\xi\), \(\eta\), \(\xi_0\), \(\eta_0\), \(\psi\) in powers of \(y\) and \(y_0\) and write:
\[\xi=\sum\xi_{\mu\nu},\quad \eta=\sum\eta_{\mu\nu},\quad \xi_0=\sum\xi_{\mu\nu}^0,\quad \eta_0=\sum\eta_{\mu\nu}^0,\quad \psi=\sum\psi_{\mu\nu}\]
where \(\xi_{\mu\nu}\), \(\ldots\), \(\psi_{\mu\nu}\) represent all the terms in \(y^{\mu}y_0^{\nu}\).

On equating terms in \(y^{\mu}y_0^{\nu}\), identity \Go{en-eq-2063-5}{(5)} gives us:
\[\EqKey{en-eq-2065-6}\xi_{\mu\nu}+\xi_{\mu\nu}^0+\eta_{\mu\cdot \nu-1}y_0+\eta_{\mu-1\cdot \nu}^0y=(x+x_0)\psi_{\mu\nu}+yy_0\psi_{\mu-1\cdot \nu-1}.\tag{6}\]

We see that we can have a series of identities of form \Go{en-eq-2065-6}{(6)} involving only functions
\[\EqKey{en-eq-2066-7}\xi_{\mu\nu},\quad \xi_{\mu\nu}^0,\quad \eta_{\mu\cdot \nu-1},\quad \eta_{\mu-1\cdot \nu}^0,\quad \psi_{\mu\cdot \nu}\tag{7}\]
\emph{for which the difference \(\mu-\nu\) is constant.} We can therefore consider separately the functions of form \Go{en-eq-2066-7}{(7)} corresponding to a given difference \(\mu-\nu\).

We must further observe that in \(\xi_{\mu\cdot \nu}\) the index \(\nu\) must be zero, since the function \(\xi\) depends only on \(x\) and \(y\). Conversely, in \(\xi_{\mu\nu}^0\) the index \(\mu\) must be zero. Likewise, in \(\eta_{\mu\cdot \nu-1}\) we must have \(\nu=1\), and in \(\eta_{\mu-1\cdot \nu}^0\) we must have \(\mu=1\). So we have \(\xi_{\mu\nu}=0\), for example, if \(\nu\) is not zero.

Let us first set \(\mu-\nu=0\); we will have the series of identities:
\[\begin{gathered} \xi_{00}+\xi_{00}^0=(x+x_0)\psi_{00},\quad \eta_{10}y_0+\eta_{01}^0y=(x+x_0)\psi_{11}+yy_0\psi_{00}, \\ 0=(x+x_0)\psi_{22}+yy_0\psi_{11}=(x+x_0)\psi_{33}+yy_0\psi_{22}=\ldots=(x+x_0)\psi_{\mu\mu}+yy_0\psi_{\mu-1\cdot \mu-1}. \end{gathered}\]

We see that the ratios \(\frac{\psi_{11}}{\psi_{22}}\), \(\frac{\psi_{22}}{\psi_{33}}\), \(\ldots\), \(\frac{\psi_{\mu-1\cdot \mu-1}}{\psi_{\mu\cdot \mu}}\) are divisible by \(x+x_0\).

Thus \(\psi_{11}\) is divisible by \((x+x_0)^{\mu-1}\), however large \(\mu\) may be; that is, we must have
\[\psi_{11}=0\]
hence:
\[\xi_{00}+\xi_{00}^0=(x+x_0)\psi_{00},\quad \eta_{10}y_0+\eta_{01}^0y=yy_0\psi_{00}\]
or, setting \(\eta_{10}=\zeta y\), \(\eta_{01}^0=\zeta_0y_0\):
\[\zeta+\zeta_0=\psi_{00}.\]

\NFolio{PO07b}{209}We will also have
\[\xi=\xi_{00},\quad \xi_0=\xi_{00}^0\]
since \(\xi\) contains no other term, and there remains:
\[\xi+\xi_0=(x+x_0)(\zeta+\zeta_0)\tag{8}\]
where \(\xi\) and \(\zeta\) depend only on \(x\), and \(\xi_0\) and \(\zeta_0\) only on \(x_0\).

This is possible only if
\[\frac{d\zeta}{dx}=-\frac{d\zeta_0}{dx_0}=\text{const.}\]

This gives us the following 4 solutions:
\[\EqKey{en-eq-2073-9}\left\{\begin{aligned} &1°\quad \zeta=ix,\quad \zeta_0=-ix_0,\quad \xi=ix^{2},\quad \xi_0=-ix_0^{2},\quad \eta=ixy,\quad \eta_0=-ix_0y_0 \\ &2°\quad \zeta=\zeta_0=1,\quad \xi=2x,\quad \xi_0=2x_0,\quad \eta=y,\quad \eta_0=y_0 \\ &3°\quad \zeta=i,\quad \zeta_0=-i,\quad \xi=\xi_0=0,\quad \eta=iy,\quad \eta_0=-iy_0 \\ &4°\quad \zeta=\zeta_0=0,\quad \xi=i,\quad \xi_0=-i,\quad \eta=\eta_0=0. \end{aligned}\right.\tag{9}\]

Suppose now that
\[\mu=\nu+1.\]
We will have the sequence of identities:
\[\begin{gathered} \xi_{10}+\eta_{00}^0y=(x+x_0)\psi_{10},\quad \eta_{20}y_0=(x+x_0)\psi_{21}+yy_0\psi_{10} \\ 0=(x+x_0)\psi_{32}+yy_0\psi_{21}=(x+x_0)\psi_{43}+yy_0\psi_{32}=\cdots \end{gathered}.\]

We would see, as above, that \(\psi_{21}=0\), and we would deduce from it
\[\xi_{10}=\alpha y,\quad \eta_{00}^0=\beta_0,\quad \eta_{20}=y^{2}\gamma,\quad \psi_{10}=y\gamma\]
where \(\alpha\) and \(\gamma\) depend only on \(x\), and \(\beta_0\) on \(x_0\). Then there remains:
\[\alpha+\beta_0=(x+x_0)\gamma\]
which admits the following 4 solutions:
\[\EqKey{en-eq-2075-10}\left\{\begin{array}{lllllll} \gamma=1, & \alpha=x, & \beta_0=x_0, & \xi=xy, & \xi_0=0, & \eta=y^{2}, & \eta_0=x_0 \\ \gamma=0, & \alpha=i, & \beta_0=-i, & \xi=iy, & \xi_0=0, & \eta=0, & \eta_0=-i \\ \gamma=0, & \alpha=1, & \beta_0=-1, & \xi=y, & \xi_0=0, & \eta=0, & \eta_0=-1 \\ \gamma=i, & \alpha=ix, & \beta_0=ix_0, & \xi=ixy, & \xi_0=0, & \eta=iy^{2}, & \eta_0=ix_0. \end{array}\right.\tag{10}\]

These solutions will not do, because they do not give complex conjugate functions for \(\xi\) and \(\xi_0\) on the one hand and for \(\eta\) and \(\eta_0\) on the other. But by setting \(\mu=\nu-1\), we find 4 new solutions:
\[\left\{\begin{array}{llll} \xi=0, & \xi_0=x_0y_0, & \eta=x, & \eta_0=y_0^{2} \\ \xi=0, & \xi_0=-iy_0, & \eta=i, & \eta_0=0 \\ \xi=0, & \xi_0=y_0, & \eta=-1, & \eta_0=0 \\ \xi=0, & \xi_0=-ix_0y_0, & \eta=-ix, & \eta_0=-iy_0^{2} \end{array}\right.\tag{$10^{\text{bis}}$}\]
which are the complex conjugates of the preceding ones. Adding solutions \Go{en-eq-2075-10}{(10)} and \NFolio{PO07b}{210}\((10^{\text{bis}})\), we find 4 new solutions:
\[\EqKey{en-eq-2076-11}\left\{\begin{array}{lllll} 5° & \xi=xy, & \xi_0=x_0y_0, & \eta=y^{2}+x, & \eta_0=y_0^{2}+x_0 \\ 6° & \xi=iy, & \xi_0=-iy_0, & \eta=i, & \eta_0=-i \\ 7° & \xi=y, & \xi_0=y_0, & \eta=-1, & \eta_0=-1 \\ 8° & \xi=ixy, & \xi_0=-ix_0y_0, & \eta=-ix+iy^{2}, & \eta_0=ix_0-iy_0^{2} \end{array}\right.\tag{11}\]
which fit the problem.

If we now set \(\mu=\nu+h\), we get, assuming \(h>0\),
\[\xi_{h0}=(x+x_0)\psi_{h0},\quad \eta_{h+1\cdot 0}y_0=(x+x_0)\psi_{h+1\cdot 1}+yy_0\psi_{h0}.\]

We would see, as above, that \(\psi_{h+1\cdot 1}\) is zero and would deduce from it:
\[y\xi_{h0}=(x+x_0)\eta_{h+1\cdot 0}.\]

Since the left-hand side does not depend on \(x_0\), the same must be true of the right-hand side; this implies
\[\eta_{h+1\cdot 0}=\xi_{h0}=0\]
there is no solution. If we supposed \(h<0\), we would arrive at the same result, for we would get relations that were the complex conjugates of the preceding ones. The problem thus admits no solutions other than solutions \Go{en-eq-2073-9}{(9)} and \Go{en-eq-2076-11}{(11)}. There are eight of these solutions, so they can only be the eight infinitesimal transformations of the group \(\Gamma\), which is of order 8. \Name{q. e. d.}

I now put the equation of the hypersphere in form \Go{en-eq-2059-1}{(1)} again, and I propose to prove that the group \(G\) contains no \emph{finite} transformations other than those of \(\Gamma\). Let
\[T=(z,z';Z,Z')\]
be such a transformation. I will not lose any generality by supposing that for \(z=z'=0\) we have \(Z=Z'=0\).

Indeed, suppose that this transformation \(T\) takes the point \(z=\alpha\), \(z'=\alpha'\) to the point \(Z=\beta\), \(Z'=\beta'\); I will further suppose that neither of these points lies on the hypersphere. I will also suppose that the Jacobian determinant of the transformation \(T\), that is, the Jacobian determinant of \(Z\) and \(Z'\) with respect to \(z\) and \(z'\), does not vanish at \(z=\alpha\), \(z'=\alpha'\). This is permissible since this determinant is not identically zero and the point \(\alpha\), \(\alpha'\) is arbitrary.

Among the substitutions of the group \(\Gamma\), there is one that takes the origin to any point \(z=c\), \(z'=c'\), provided that this point is not on the hypersphere. In other words, we can choose the coefficients \(a\), \(b\), \(\ldots\) of substitution \Go{en-eq-2059-2}{(2)} so that relations \Go{en-eq-2059-3}{(3)} hold, \(c''=1\), and \(c\) and \(c'\) have any values, provided that these values do not satisfy the equality
\[cc_0+c'c'_0=1.\]

Let \(A\) and \(B\) then be the substitutions of the group \(\Gamma\) that take the origin to the point \(\alpha\), \(\alpha'\) in the case of \(A\), or to the point \(\beta\), \(\beta'\) in the case of \(B\). Then the substitution
\[ATB^{-1}\]
\NFolio{PO07b}{211}will take the point \(z=z'=0\) into itself. It will also belong to the group \(G\), since \(A\), \(T\), and \(B\) belong to it; it can therefore replace \(T\). Moreover, its Jacobian determinant does not vanish at the origin. \Name{q. e. d.}

Let \(G_1\) and \(\Gamma_1\) be the subgroups formed by the substitutions of \(G\) and \(\Gamma\) that take the origin into itself. Clearly \(\Gamma_1\) is a subgroup of \(G_1\) and, by the hypothesis we have just justified, \(T\) belongs to \(G_1\). As for the group \(\Gamma_1\), it consists of all substitutions \Go{en-eq-2059-2}{(2)} for which
\[c=c'=0\]
hence
\[a''=b''=0,\quad c''=1.\]

Nor will we lose any generality by supposing that \(T\) is such that we have (for \(z=z'=0\), that is, at the origin)
\[\frac{dZ}{dz'}=0.\]

Indeed, suppose that at the origin we have:
\[\frac{dZ}{dz}=A,\quad \frac{dZ}{dz'}=B,\quad \frac{dZ'}{dz}=A',\quad \frac{dZ'}{dz'}=B'.\]
We can combine substitution \(T\) with a substitution of the group \(\Gamma_1\), and we will get a substitution \(T_1\) that belongs, like \(T\), to the group \(G_1\) and takes \(z\) and \(z'\) to
\[\begin{aligned} Z_1&=aZ+bZ', \\ Z'_1&=a'Z+b'Z'. \end{aligned}\]

The coefficients \(a\), \(b\), \(a'\), \(b'\) are subject to the conditions
\[\EqKey{en-eq-2087-12}\left\{\begin{aligned} &aa_0+a'a'_0=bb_0+b'b'_0=1, \\ &ab_0+a'b'_0=a_0b+a'_0b'=0, \end{aligned}\right.\tag{12}\]
which are nothing other than conditions \Go{en-eq-2059-3}{(3)}; we must choose \(a\), \(b\) so that these conditions \Go{en-eq-2059-3}{(3)} hold and we have:
\[aB+bB'=0.\]

This is always possible. The substitution \(T_1\) then also satisfies the required condition \(\frac{dZ_1}{dz'}=0\). \Name{q. e. d.}

Let us add that the Jacobian determinant of \(Z_1\) and \(Z'_1\) with respect to \(z\) and \(z'\) does not vanish at the origin, since that of \(T\) does not vanish.

Let \(G_2\) and \(\Gamma_2\) be the subgroups formed by the substitutions of \(G_1\) and \(\Gamma_1\) that satisfy the condition
\[\frac{dZ}{dz'}=0.\]
at the origin.

Clearly \(\Gamma_2\) is a subgroup of \(G_2\) and, by the hypothesis we have just justified, \(T\) belongs to \(G_2\). As for \(\Gamma_2\), it consists of all the substitutions \NFolio{PO07b}{212}of \(\Gamma_1\) for which we have:
\[b=b_0=0\]
hence, by conditions \Go{en-eq-2087-12}{(12)},
\[a'=a'_0=0.\]

It therefore consists of the substitutions that take \(z\) and \(z'\) to
\[az,\quad b'z'\]
where
\[aa_0=b'b'_0=1.\]

Thus \(T\) belongs to \(G\), to \(G_1\), and to \(G_2\). Moreover, \(\Gamma\) is the largest continuous group contained in \(G\); \(\Gamma_1\) is the largest continuous group contained in \(G_1\); \(\Gamma_2\) is the largest continuous group contained in \(G_2\). Since \(T\) belongs to \(G\), it takes every continuous group contained in \(G\) to a continuous group contained in \(G\); hence it takes every subgroup of \(\Gamma\) to a subgroup of \(\Gamma\), and hence \(\Gamma\) into itself. In the same way, \(T\) takes \(\Gamma_1\) into itself and \(\Gamma_2\) into itself.

If, then, we have
\[Z=f(z,z'),\quad Z'=f'(z,z')\]
we must have identically
\[f(az,b'z')=Af(z,z'),\quad f'(az,b'z')=B'f'(z,z')\]
where \(A\) and \(B'\) are constants of absolute value \(1\) if \(a\) and \(b'\) are arbitrary constants of absolute value \(1\). This is possible only if we have:
\[Z=\lambda z^{n},\quad Z'=\lambda'z'^{p}.\]

It is easy to check that the equation of the hypersphere can remain unchanged only if the constants \(n\) and \(p\) reduce to one, that is, if \(T\) belongs to \(\Gamma_2\).

Thus there are no substitutions that leave the hypersphere unchanged other than those of the group \(\Gamma\). \emph{The two groups \(G\)} and \(\Gamma\) \emph{are identical.} \Name{q. e. d.}

We will now check that the functions
\[Z=\frac{az+bz'+c}{a''z+b''z'+c''},\quad Z'=\frac{a'z+b'z'+c'}{a''z+b''z'+c''}\]
have no singularity on the hypersphere.

The only possible singularity would occur when
\[\EqKey{en-eq-2098-14}a''z+b''z'+c''=0.\tag{14}\]
But by relations \Go{en-eq-2059-3}{(3)}, the equation of the hypersphere can be written:
\[\EqKey{en-eq-2098-15}\left\{\begin{aligned} (az+bz'+c)(a_0z_0+b_0z'_0+c_0)&+(a'z+b'z'+c')(a'_0z_0+b'_0z'_0+c'_0) \\ &=(a''z+b''z'+c'')(a''_0z_0+b''_0z'_0+c''_0). \end{aligned}\right.\tag{15}\]
If equation \Go{en-eq-2098-14}{(14)} were satisfied, the right-hand side of \Go{en-eq-2098-15}{(15)} would have to vanish, which is impossible, for the left-hand side is necessarily positive.

Since, moreover, the hypersphere is simply connected, the conditions of the preceding section are fulfilled; that is, if one of the two surfaces \(s\) and \(S\) is a hypersphere and the local problem can be solved in the neighborhood of every point, the mixed problem will admit a solution.

\NFolio{PO07b}{213}\Head{\SecKey{5-s8}\HeadMark{5-h2100}{§ 8. The Extended Problem}§ 8. The Extended Problem.}
Let us return to our surface \(s\) bounding a domain \(d\) and our surface \(S\) bounding a domain \(D\). We suppose that the mixed problem has been solved; we therefore know functions \(Z\) and \(Z'\) that are analytic at every point \(z\), \(z'\) of the surface \(s\) and transform \(s\) into \(S\). Can we deduce from this the solution of the extended problem? That is, can we find functions that are analytic not only at every point of the surface \(s\), but at every point of the domain \(d\) bounded by this surface, and that transform \(s\) into \(S\) and \(d\) into \(D\)? Do the functions \(Z\) and \(Z'\), which give us the solution of the mixed problem and are regular on the surface \(s\), have singularities inside \(d\)?

The answer is given by a theorem of Mr. \Name{Hartogs} \Fn{\Name{Hartogs}, \emph{Einige Folgerungen aus der} \Name{Cauchy}\emph{schen Integralformel bei Funktionen mehrerer Veränderlichen} [Sitzungsb. der math.-physik. Klasse der K. B. Akademie der Wissenschaften zu München, vol. XXXVI (1906), pp. 223-242].}.

According to this theorem, a function of two variables \(z\) and \(z'\) will be analytic inside a 4-dimensional domain \(d\), provided it is analytic on the 3-dimensional surface \(s\) that bounds the domain.

The proof could be linked to considerations I developed in connection with an entirely different question in the Bulletin Astronomique, vol. XVI. See also my \emph{Leçons de Mécanique céleste,} vol. II. Let \(F(z,z')\) be the function in question. By hypothesis it is regular in a domain \(\delta\) containing every point of \(s\) and all sufficiently nearby points; I say that it is regular throughout the domain \(d\).

Consider a contour \(\gamma\) in the plane of \(z\) and the region \(\beta\) bounded by that contour. I will say that a point \(z=a\) satisfies condition \(A\) if there is a value \(a'\) of \(z'\) such that the point \(a\), \(a'\) belongs to \(d\); I will say that the region \(\beta\) satisfies condition \(A\) if all its points satisfy condition \(A\). I will say that a point \(z=a\) satisfies condition \(B\) if there are values \(a'\) of \(z'\) such that the point \(a\), \(a'\) belongs to \(\delta\). I will say that the region \(\beta\) satisfies condition \(B\) if there are values of \(z'\) that, paired with every point of \(\beta\), give a point belonging to the domain \(\delta\).

The set of these values of \(z'\) then forms a region \(\beta'\) in the plane of \(z'\), and by pairing any point of \(\beta\) with any point of \(\beta'\) we get a 4-dimensional domain \(\beta\beta'\) contained in \(\delta\). Clearly any point \(z=a\) satisfies condition \(B\) if it satisfies condition \(A\). Indeed, let
\[\Phi(z,z_0,z',z'_0)=0\]
be the equation of \(s\); the domain \(d\) can be defined by the inequality
\[\Phi>0\]
and the domain \(\delta\) by the inequalities
\[\Phi>-\varepsilon,\quad \Phi<\varepsilon.\]

\NFolio{PO07b}{214}Let \(z=a\); by hypothesis there are values of \(z'\) for which \(\Phi>0\). On the other hand, for very large \(z'\) we will have \(\Phi<0\), since the surface \(s\) is closed, and so the domain \(d\) does not extend to infinity. By continuity, then, \(\Phi\) can take values between \(-\varepsilon\) and \(\varepsilon\). \Name{q. e. d.}

It follows that in the neighborhood of every point \(z=a\) satisfying condition \(A\) there is a region \(\beta\) satisfying condition \(B\), and consequently that every region \(\beta\) satisfying condition \(A\) can be divided into smaller regions satisfying condition \(B\).

I now say that the function \(F\) is single-valued in \(d\). Indeed, consider a closed contour \(\gamma\) in the plane of \(z\). Let \(F_0\) be the initial value of \(F\) when we start from a point on this contour, and \(F_1\) the final value after we have gone all the way around it. We have to prove that
\[F_1=F_0.\]

First, the difference \(F_1-F_0\) is a function of \(z'\) that can be continued analytically. Suppose first that the region \(\beta\) bounded by the contour \(\gamma\) satisfies condition \(B\). Then for values of \(z'\) belonging to the region \(\beta'\) we will have:
\[F_1-F_0=0\]
since the function \(F\) is single-valued in the domain \(\delta\) and consequently in the domain \(\beta\beta'\).

This difference will therefore also be zero for all values of \(z'\).

If the region \(\beta\) does not satisfy condition \(B\), we will divide it into smaller regions that satisfy this condition.

The function \(F\) is therefore single-valued. It remains to show that it has no singularity, that is, that the integral
\[\int(z-a)^{p}Fdz\]
where \(a\) is any point satisfying condition \(A\) and \(p\) is zero or any positive integer, taken along any closed contour enclosing the point \(a\)---that this integral, I say, is always zero. Now we would see this by reasoning about this integral just as we reasoned about the difference \(F_1-F_0\).

It will not be useless to give a separate proof for the case in which the surface \(s\) is a hypersphere. Let
\[Z=F(z,z')=X+iY.\]

Its real part \(X\) will satisfy the equations:
\[\EqKey{en-eq-2115-1}\frac{d^{2}X}{dzdz_0}=\frac{d^{2}X}{dz'dz_0}=\frac{d^{2}X}{dzdz'_0}=\frac{d^{2}X}{dz'dz'_0}=0\tag{1}\]
and consequently the equation
\[\EqKey{en-eq-2115-2}\frac{d^{2}X}{dzdz_0}+\frac{d^{2}X}{dz'dz'_0}=0.\tag{2}\]
\NFolio{PO07b}{215}If we then set
\[\begin{gathered} z=x+iy,\quad z_0=x-iy, \\ z'=x'+iy',\quad z_0'=x'-iy', \end{gathered}\]
equation \Go{en-eq-2115-2}{(2)} can be written:
\[\EqKey{en-eq-2115-3}\Delta X=\frac{d^{2}X}{dx^{2}}+\frac{d^{2}X}{dy^{2}}+\frac{d^{2}X}{dx'^{2}}+\frac{d^{2}X}{dy'^{2}}=0. \tag{3}\]
This is \Name{Laplace}'s equation. Since by hypothesis the function \(X\) is regular in the domain \(\delta\), that is, at points near the hypersphere
\[zz_0+z'z_0'=1\]
it can be expressed in terms of spherical harmonics, or rather their generalization to 4 dimensions. We can therefore write:
\[\EqKey{en-eq-2115-4}X=\sum P_n+\sum Q_n(zz_0+z'z_0')^{-1-n} \tag{4}\]
where \(P_n\) and \(Q_n\) are homogeneous polynomials of order \(n\) in \(x\), \(y\), \(x'\), \(y'\) satisfying equation \Go{en-eq-2115-3}{(3)}; or, what comes to the same thing, in \(z\), \(z_0\), \(z'\), \(z_0'\) satisfying equation \Go{en-eq-2115-2}{(2)}. Moreover, the function \(X\) can be expanded in this form in only one way.

Let \(D_1X\), \(D_2X\), \(D_3X\), \(D_4X\) now be the 4 partial derivatives of \(X\) that vanish by equations \Go{en-eq-2115-1}{(1)}. We get:
\[\sum DP_n+\sum D[Q_n(zz_0+z'z_0')^{-1-n}]=0.\]

We note that \(DP_n\) and \(DQ_n\) are spherical polynomials of order \(n-2\); that is, we have:
\[\Delta(DP_n)=\Delta(DQ_n)=0.\]

For brevity, let us set
\[-1-n=k,\quad R=zz_0+z'z_0'\]
and drop the index \(n\) of \(Q\) when it is not indispensable. We get:
\[\begin{aligned} D_1(QR^{k})&=R^{k}DQ+kR^{k-1}\left(z\frac{dQ}{dz}+z_0\frac{dQ}{dz_0}\right)+kQR^{k-1}+k(k-1)zz_0QR^{k-2}, \\ D_2(QR^{k})&=R^{k}DQ+kR^{k-1}\left(z\frac{dQ}{dz'}+z_0'\frac{dQ}{dz_0}\right)+k(k-1)zz_0'QR^{k-2}, \\ D_3(QR^{k})&=R^{k}DQ+kR^{k-1}\left(z'\frac{dQ}{dz}+z_0\frac{dQ}{dz_0'}\right)+k(k-1)z'z_0QR^{k-2}, \\ D_4(QR^{k})&=R^{k}DQ+kR^{k-1}\left(z'\frac{dQ}{dz'}+z_0'\frac{dQ}{dz_0'}\right)+kQR^{k-1}+k(k-1)z'z_0'QR^{k-2}. \end{aligned}\]

By combining the \(1\)st and \(4\)th of these relations and applying the theorem on homogeneous functions to \(Q\), we find:
\[\Delta(QR^{k})=R^{k}\Delta Q+kR^{k-1}(nQ)+2kQR^{k-1}+k(k-1)(zz_0+z'z_0')QR^{k-2}\]
or, noting that \(\Delta Q=0\), \(zz_0+z'z_0'=R\):
\[\Delta(QR^{k})=nkR^{k-1}Q+k(k+1)QR^{k-1}\]
\NFolio{PO07b}{216}hence
\[\Delta(QR^{k})=0\quad\text{ since }\quad k+1=-n.\]

It is clear that we have:
\[\Delta[D(QR^{k})]=0\]
and that \(D(QR^{k})\) is homogeneous of order \(-n-4\); so we have:
\[D_i(Q_nR^{k})=H_n^{i}R^{k-2}\]
where \(H_n^{i}\) is a spherical polynomial of order \(n+2\) whose expression is given by the preceding formulas. Under these conditions, equations \Go{en-eq-2115-1}{(1)} can be written:
\[0=\sum D_iP_n+\sum H_n^{i}R^{k-2}\]
and since a function can be expanded in a series of form \Go{en-eq-2115-4}{(4)} in only one way, we must have separately:
\[D_iP_n=0,\quad H_n^{i}=0,\quad D_i(Q_nR^{k})=0.\]

We will therefore have:
\[\EqKey{en-eq-2121-5}Q_nR^{k}=Y+Y_0 \tag{5}\]
where \(Y\) is a function of \(z\) and \(z'\) alone and \(Y_0\) a function of \(z_0\) and \(z_0'\) alone. From this we get:
\[Q_n=(Y+Y_0)(zz_0+z'z_0')^{n+1}.\]
Now \(Q_nR^{k}\) is a rational function. So is \(Y\); to see this, we need only give \(z_0\) and \(z_0'\) constant values in identity \Go{en-eq-2121-5}{(5)}. The same holds for \(Y_0\). Let us therefore set:
\[Y=\frac{U}{V},\quad Y_0=\frac{U_0}{V_0}\]
where \(U\), \(V\), \(U_0\), \(V_0\) are relatively prime polynomials. We get:
\[\EqKey{en-eq-2121-6}Q_nVV_0=(UV_0+U_0V)(zz_0+z'z_0')^{n+1}. \tag{6}\]
Now \(V\) divides the left-hand side and is relatively prime to \(U\) and to \(V_0\), hence to \(UV_0\) and to \(UV_0+U_0V\); so it will divide the factor \((zz_0+z'z_0')^{n+1}\). Now this factor has no divisor depending only on \(z\) and \(z'\); we must therefore have
\[V=V_0=1\]
which is impossible, since \(Q_n\) has degree \(n\) and the right-hand side contains a factor of degree \(2n+2\). We therefore have:
\[Q_n=0\]
and consequently
\[X=\sum P_n\]
which shows that \(X\) remains regular throughout the domain \(d\) inside the hypersphere.

\Right{C. Q. F. D.}
We can see how this differs from the case of functions of a single variable. In that case equation \Go{en-eq-2115-4}{(4)} would become:
\[X=\sum P_n+\sum Q_n(zz_0)^{-n}\]
and equation \Go{en-eq-2121-6}{(6)}:
\[Q_nVV_0=(UV_0+U_0V)(zz_0)^{n};\]
\NFolio{PO07b}{217}\(V\) would be a divisor of \(z^{n}\) and \(V_0\) a divisor of \(z_0^{n}\), and there would be no reason for \(Q_n\) to be zero. On the contrary, we would find:
\[V=z^{n},\quad V_0=z_0^{n},\quad U=U_0=1,\quad Q_n=z^{n}+z_0^{n}\]
or else
\[V=z^{n},\quad V_0=z_0^{n},\quad U=i,\quad U_0=-i,\quad Q_n=i(z^{n}-z_0^{n}).\]

\Head{\SecKey{5-s9}\HeadMark{5-h2124}{§ 9. The Problem on the Hypersphere}§ 9. The Problem on the Hypersphere.}
Suppose that the surface \(s\) is a hypersphere and the surface \(S\) is a surface infinitesimally close to the hypersphere. Let
\[zz_0+z'z_0'=1\]
be the equation of \(s\), and let
\[ZZ_0+Z'Z_0'=1+\psi\]
be that of \(S\), where \(\psi\) is very small. We will set
\[\begin{aligned} Z&=z+\zeta,\quad & Z'&=z'+\zeta', \\ Z_0&=z_0+\zeta_0,\quad & Z_0'&=z_0'+\zeta_0', \end{aligned}\]
with \(\zeta\) and so on very small. We have to find out whether we can find functions
\[\theta,\quad \zeta,\quad \zeta',\quad \zeta_0,\quad \zeta_0'\]
satisfying the identity
\[z\zeta_0+z_0\zeta+z'\zeta_0'+z_0'\zeta'=\psi+(zz_0+z'z_0'-1)\theta=\varphi. \tag{1}\]

In writing this identity, we have neglected the squares of \(\zeta\). I add that \(\zeta\) and \(\zeta'\) must be functions of \(z\) and \(z'\) alone, and \(\zeta_0\) and \(\zeta_0'\) of \(z_0\) and \(z_0'\) alone.

By differentiating this identity we find:
\[\left\{\begin{aligned} \zeta_0+z_0\frac{d\zeta}{dz}+z_0'\frac{d\zeta'}{dz}&=\frac{d\psi}{dz}+z_0\theta=\frac{d\varphi}{dz}, \\ \zeta_0'+z_0\frac{d\zeta}{dz'}+z_0'\frac{d\zeta'}{dz'}&=\frac{d\psi}{dz'}+z_0'\theta=\frac{d\varphi}{dz'}, \\ \zeta+z\frac{d\zeta_0}{dz_0}+z'\frac{d\zeta_0'}{dz_0}&=\frac{d\psi}{dz_0}+z\theta=\frac{d\varphi}{dz_0}, \\ \zeta'+z\frac{d\zeta_0}{dz_0'}+z'\frac{d\zeta_0'}{dz_0'}&=\frac{d\psi}{dz_0'}+z'\theta=\frac{d\varphi}{dz_0'}. \end{aligned}\right. \tag{2}\]

Differentiating once more, we find:
\[\EqKey{en-eq-2128-3}\left\{\begin{aligned} D_1\varphi&=\frac{d\zeta}{dz}+\frac{d\zeta_0}{dz_0}, \\ D_2\varphi&=\frac{d\zeta}{dz'}+\frac{d\zeta_0'}{dz_0}, \\ D_3\varphi&=\frac{d\zeta'}{dz}+\frac{d\zeta_0}{dz_0'}, \\ D_4\varphi&=\frac{d\zeta'}{dz'}+\frac{d\zeta_0'}{dz_0'}, \end{aligned}\right. \tag{3}\]
where \(D_1\), \(D_2\), \(D_3\), \(D_4\) (as well as \(\Delta\)) have the same meaning as in the preceding section.

\NFolio{PO07b}{218}We conclude that for any indices \(i\) and \(k\) we have:
\[D_iD_k\varphi=0\]
and consequently
\[\EqKey{en-eq-2129-4}\Delta\Delta\varphi=0 \tag{4}\]
or again
\[D_i\Delta\varphi=\Delta D_i\varphi=0. \tag{\(4^{\text{bis}}\)}.\]

The general solution of equation \Go{en-eq-2129-4}{(4)} is
\[\varphi=\sum X_n+\sum Y_nR+\sum U_nR^{-n}+\sum V_nR^{-1-n}\]
where \(X_n\), \(Y_n\), \(U_n\), \(V_n\) denote spherical polynomials of order \(n\), and where, moreover,
\[R=zz_0+z'z_0'.\]
Since the function \(\varphi\) must remain regular at \(R=0\), there remains:
\[\varphi=\sum X_n+\sum Y_nR\]
or
\[\EqKey{en-eq-2130-5}\varphi=X+YR \tag{5}\]
with
\[X=\sum X_n,\quad Y=\sum Y_n,\quad \Delta X=0,\quad \Delta Y=0.\]

Equations (\(4^{\text{bis}}\)) give us:
\[D_i\Delta(YR)=0.\]

We also have:
\[\Delta\varphi=\sum\Delta(Y_nR)=\sum(2+n)Y_n\]
so that equations (\(4^{\text{bis}}\)) become
\[\sum(2+n)D_i(Y_n)=0\]
which requires that we have separately
\[D_i(Y_n)=0,\quad D_i(Y)=0.\]

Let us now calculate \(D_iD_k(YR)\). Referring to the formulas that give \(D_i(QR^{k})\) and setting \(k=1\), \(Q=Y\), \(D_iY=0\) in them, we find:
\[\EqKey{en-eq-2133-6}\left\{\begin{aligned} D_1(YR)&=z\frac{dY}{dz}+z_0\frac{dY}{dz_0}+Y, \\ D_2(YR)&=z\frac{dY}{dz'}+z_0'\frac{dY}{dz_0}, \\ D_3(YR)&=z'\frac{dY}{dz}+z_0\frac{dY}{dz_0'}, \\ D_4(YR)&=z'\frac{dY}{dz'}+z_0'\frac{dY}{dz_0'}+Y. \end{aligned}\right. \tag{6}\]

The equations \(D_i(Y)=0\) tell us that \(Y\) is the sum of a function of \(z\) and \(z'\) and a function of \(z_0\) and \(z_0'\). It follows at once that the same is true of the right-hand sides of equations \Go{en-eq-2133-6}{(6)} and consequently that we have
\[D_iD_k(YR)=0.\]

\NFolio{PO07b}{219}Since \(D_iD_k\varphi=0\), we likewise have:
\[\EqKey{en-eq-2135-7}D_iD_kX=D_iD_kY=0. \tag{7}\]

At \(R=1\), \(\varphi\) reduces to \(\psi\), \emph{which is a known function,} and we also have
\[\varphi=X+Y.\]

If, then, we put:
\[Q=X+Y\]
the function \(Q\), regular inside the hypersphere and satisfying \(\Delta Q=0\), reduces to \(\psi\) on the surface of the hypersphere. \emph{The function \(Q\) is therefore completely determined and can be taken as one of the data of the problem.}

By equations \Go{en-eq-2135-7}{(7)} we must have:
\[D_iD_kQ=0. \tag{8}\]

\emph{This is a first condition for the extended problem to admit a solution.}

Our equations show that \(Y\), \(D_1X\), \(D_2X\), \(D_3X\), \(D_4X\) are each equal to a function of \(z\) and \(z'\) plus a function of \(z_0\) and \(z_0'\); let us therefore write:
\[Y=U+U_0,\quad D_i(X)=V_i+V_i^{0}\]
where \(U\) and \(V_i\) are functions of \(z\) and \(z'\), and \(U_0\) and \(V_i^{0}\) are functions of \(z_0\) and \(z_0'\).

We can write:
\[D_i\varphi=W_i+W_i^{0}\]
where \(W_i\) depends on \(z\) and \(z'\), and \(W_i^{0}\) on \(z_0\) and \(z_0'\). We then have:
\[\EqKey{en-eq-2141-9}\left\{\begin{aligned} W_1&=V_1+U+z\frac{dU}{dz},\quad & W_2&=V_2+z\frac{dU}{dz'}, \\ W_3&=V_3+z'\frac{dU}{dz},\quad & W_4&=V_4+U+z'\frac{dU}{dz'}. \end{aligned}\right. \tag{9}\]

As for \(W_1^{0}\), \(W_2^{0}\), \(W_3^{0}\), \(W_4^{0}\), they are of course the complex conjugates of \(W_1\), \(W_2\), \(W_3\), \(W_4\), and we will not write them out explicitly.

We have
\[D_iX=D_iQ=V_i+V_i^{0}\]
and since \(Q\) is a known function, the functions \(V_i\) must be treated as known.

Comparing equations \Go{en-eq-2128-3}{(3)} and \Go{en-eq-2141-9}{(9)} then gives us:
\[\begin{aligned} \frac{d\zeta}{dz}&=V_1+U+z\frac{dU}{dz}+C_1,\quad & \frac{d\zeta}{dz'}&=V_2+z\frac{dU}{dz'}+C_2, \\ \frac{d\zeta'}{dz}&=V_3+z'\frac{dU}{dz}+C_3,\quad & \frac{d\zeta'}{dz'}&=V_4+U+z'\frac{dU}{dz'}+C_4, \end{aligned}\]
where the \(C\) are constants. From this we get by integration:
\[\EqKey{en-eq-2144-10}\left\{\begin{aligned} \zeta&=Uz+C_1z+C_2z'+\int(V_1dz+V_2dz'), \\ \zeta'&=Uz'+C_3z+C_4z'+\int(V_3dz+V_4dz'). \end{aligned}\right. \tag{10}\]

\NFolio{PO07b}{220}Thus
\[V_1dz+V_2dz',\quad V_3dz+V_4dz'\]
must be exact differentials, and \emph{this is the second condition for the problem to be solvable.}

Let us then set:
\[\begin{gathered} C_1z+C_2z'+\int(V_1dz+V_2dz')=\eta, \\ C_3z+C_4z'+\int(V_3dz+V_4dz')=\eta'. \end{gathered}\]

The functions \(\eta\) and \(\eta'\) depend only on \(z\) and \(z'\) and are completely determined \emph{up to three constants for each of them} (for \(\eta\), namely, \(C_1\), \(C_2\), and the constant of integration).

With this understood, equations \Go{en-eq-2144-10}{(10)} give us:
\[\varphi=(U+U_0)R+\eta z_0+\eta_0z+\eta'z_0'+\eta_0'z'\]
and since \(Y=U+U_0\), we have, by \Go{en-eq-2130-5}{(5)}:
\[\EqKey{en-eq-2148-11}\left\{\begin{aligned} X&=\eta z_0+\eta_0z+\eta'z_0'+\eta_0'z', \\ Y&=Q-\eta z_0-\eta_0z-\eta'z_0'-\eta_0'z'. \end{aligned}\right. \tag{11}\]

The functions \(X\) and \(Y\) will therefore be determined up to a certain number of constants. For the problem to be solved, it is necessary and sufficient that the value of \(Y\) deduced from equations \Go{en-eq-2148-11}{(11)} satisfy the conditions
\[D_iY=0.\]
For then we can set \(Y=U+U_0\), and equations \Go{en-eq-2144-10}{(10)} will give us the solution of the problem. But it is easy to see that we find:
\[D_1Y=D_1Q-\frac{d\eta}{dz}-\frac{d\eta_0}{dz_0}=V_1+V_1^{0}-V_1-V_1^{0}-C_1-C_1^{0}\]
with three other analogous equations, and consequently that we can choose the constants so that
\[D_iY=0.\]
\emph{The two conditions stated above are therefore sufficient.}

Incomplete as they are, the preceding results will suffice, I think, to show how different the problem before us looks for functions of one variable and for functions of two variables. I hope, though, that once the matter has been worked out, considerations of this kind will serve much the same purpose for functions of two variables as they have already served for functions of one variable.

\Right{Paris, January 1907.}
\Right{H. \Name{Poincaré}.}
\selectlanguage{english}\frenchspacing
\UnitStart{6}{No. 6}{6. Modular and Fuchsian functions (1911)}
\Source{\emph{Ann.\ Fac.\ Sci.\ Toulouse} (3) 3 (1911), pp.~125--149}
\PaperTitle{\NFolio{PO11}{125}Modular Functions and Fuchsian Functions}
\Center{\Name{By} H. POINCARÉ\Fn{H. \Name{Poincaré} was unable to correct the proofs of this paper, whose manuscript he had sent to press on July 7, 1912.}.}
\Head{\HeadMark{6-h2154}{No. 1. — Series with Negative Index}No. 1. --- \(\psi\) Series with Negative Index.}
Modular functions are only a special case of Fuchsian functions; the corresponding Fuchsian group consists of the substitutions \(\left(z,\frac{\alpha z+\beta}{\gamma z+\delta}\right)\) where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are \emph{integers} such that \(\alpha\delta-\beta\gamma=1\). The fundamental circle reduces to a straight line, the real axis, so that the functions exist only above this axis. It is clear that the general properties of Fuchsian functions apply to modular functions. I have already dealt with this application in a paper entitled \emph{Sur les invariants arithmétiques}, published in vol. CXXIX of the \emph{Journal de Crelle}, but I left a number of points in the dark that I would like to return to. In the references that follow, the letter A will refer to the paper \emph{Sur les fonctions fuchsiennes} (\emph{Acta Mathematica}, vol. I) and the letter C to the paper \emph{Sur les invariants arithmétiques} that I have just cited.

Let us first recall the fundamental principles in a few words:

1° A Fuchsian function is a function of \(z\), meromorphic throughout the interior of the fundamental circle (here, at every point above the real axis, the axis itself being excluded) and satisfying the condition
\[f(z)=f\left(\frac{\alpha z+\beta}{\gamma z+\delta}\right).\tag{1}\]

\NFolio{PO11}{126}2° A thetafuchsian function is a function of \(z\), meromorphic inside the fundamental circle and satisfying the condition
\[\EqKey{en-eq-2158-2}\Theta\left(\frac{\alpha z+\beta}{\gamma z+\delta}\right)=\Theta(z)(\gamma z+\delta)^{2m}\tag{2}\]
(the function is then of order \(m\)).

It can be useful to put a thetafuchsian function into \emph{homogeneous form}. Let us set \(z=\frac{\xi}{\eta}\) and
\[\Theta(\xi,\eta)=\eta^{-2m}\Theta\left(\frac{\xi}{\eta}\right);\]
then \(\Theta(\xi,\eta)\) will be a homogeneous function of order \(-2m\) in \(\xi\) and \(\eta\), and relation \Go{en-eq-2158-2}{(2)} will become
\[\Theta(\alpha\xi+\beta\eta,\gamma\xi+\delta\eta)=\Theta(\xi,\eta).\tag{2 \emph{bis}}\]

To go back from the homogeneous form to the ordinary form, we need only set \(\xi=z\), \(\eta=1\).

3° A thetafuchsian function can easily be expressed in terms of Fuchsian functions; let us give this expression in particular for the case of modular functions. In this case, the Fuchsian polygon is a quadrilateral formed from two equal triangles (in the non-Euclidean sense) whose angles are \(0\), \(\frac{\pi}{2}\), and \(\frac{\pi}{3}\). Let \(A\), \(B\), \(C\) be the three vertices of this triangle. The vertex \(A\) lies on the fundamental circle (I can choose my Fuchsian polygon so that this vertex is the point \(z=\infty\)). There will be a Fuchsian function
\[x=f(z)\]
in terms of which all the others can be expressed rationally and for which we have
\[x=\infty\text{ at }A,\quad x=0\text{ at }B,\quad x=1\text{ at }C\]
for any thetafuchsian function of order \(m\) we will then have:
\[\EqKey{en-eq-2161-3}\Theta(z)=\left(\frac{dx}{dz}\right)^{m}R(x)\tag{3}\]
where \(R\) is a rational function of \(x\); but we should distinguish four kinds of thetafuchsian functions:

1° Those of the first or the fourth kind are those that become infinite inside the fundamental circle. The condition for a function \(\Theta\) not to become infinite inside this circle is, first, that \(R\) can \NFolio{PO11}{127}become infinite only when \(\frac{dx}{dz}\) vanishes, that is, at \(x=0\) or \(x=1\), and that the order of the pole of \(R\) be less than the order of vanishing of the other factor \(\left(\frac{dx}{dz}\right)^{m}\). We must therefore have
\[\EqKey{en-eq-2162-4}R=\frac{P}{x^{\lambda_1}(x-1)^{\lambda_2}}\tag{4}\]
where \(P\) is a polynomial and \(\lambda_1\) and \(\lambda_2\) are integers such that
\[\lambda_1\leqq\frac{m}{2},\quad \lambda_2\leqq\frac{2m}{3}.\tag{4 \emph{bis}}\]

2° If conditions \Go{en-eq-2162-4}{(4)} and (4 \emph{bis}) are satisfied, the function \(\Theta\) is of the second or third kind; but a further distinction is necessary. It has been proved (A, p. 275; A, p. 215) that for a thetafuchsian function of form \Go{en-eq-2161-3}{(3)} to be representable by a thetafuchsian series, the expression \(x^{m}R\) must tend to zero as \(x\) increases without bound, if \(x=\infty\) corresponds to a vertex lying on the fundamental circle, as it does here. This leads us to the condition
\[\EqKey{en-eq-2163-5}p\leqq\lambda_1+\lambda_2-m-1.\tag{5}\]

If more generally we have:
\[R=\frac{P}{Qx^{\lambda_1}(x-1)^{\lambda_2}}\]
where \(P\) and \(Q\) are polynomials of degrees \(p\) and \(q\) that vanish at neither \(x=0\) nor \(x=1\), we must have
\[p-q\leqq\lambda_1+\lambda_2-m-1.\tag{5 \emph{bis}}\]

If conditions \Go{en-eq-2163-5}{(5)} or (5 \emph{bis}) are satisfied, the function is of the first or second kind; otherwise it is of the third or fourth kind.

4° A thetafuchsian series is a series of the following form. Let \(H(\xi,\eta)\) be a rational function homogeneous of degree \(-2m\) in \(\xi\) and \(\eta\); the series in question is
\[\sum H(\alpha\xi+\beta\eta,\gamma\xi+\delta\eta)\]
where the sum is taken over all the substitutions of the Fuchsian group. For this series to converge, \(m\) must be at least 2 and the function \(H(\xi,\eta)\) must not become infinite at any value of \(\frac{\xi}{\eta}\) lying on the fundamental circle. In the particular case before us, where the fundamental circle reduces to the real axis, this second condition must be stated as follows: the rational function \(H(\xi,\eta)\) must not become infinite for any pair of \emph{real} values of \(\xi\) and \(\eta\), the pair \(\xi=0\), \(\eta=0\) being excepted.

\NFolio{PO11}{128}I have to insist on this point because of an oversight in the paper cited (C., p. 92). I said that \(H(\xi,\eta)\) had to have a zero of order at least \(2k\) at \(\eta=0\). That conclusion was not at all justified by the preceding argument, which led quite simply to the statement I have just given. Fortunately, I made no use of it, and the rest of the paper was written without taking it into account at all.

In any case, we must distinguish two kinds of thetafuchsian series: those for which \(H\) becomes infinite inside the fundamental circle, and those for which \(H\) never becomes infinite there. Only the former can become infinite inside the fundamental circle. Thetafuchsian series of the first kind represent functions of the first kind, and series of the second kind represent functions of the second kind; functions of the third and fourth kinds cannot be represented by thetafuchsian series.

5° But besides thetafuchsian series, we have other series that can represent thetafuchsian functions. First we have the series
\[\sum\frac{1}{(\alpha\xi+\beta\eta)^{2m}}\]
which converge if \(m\) is at least 2. Here \(\alpha\) and \(\beta\) must range over all integer pairs that are \emph{relatively prime.} These series differ only by a simple constant factor from those we would get by giving \(\alpha\) and \(\beta\) all integer values without exception, apart, of course, from the pair \(\alpha=\beta=0\).

To each substitution of the group there corresponds a pair of relatively prime integer values of \(\alpha\) and \(\beta\); conversely, to each such pair there correspond infinitely many substitutions of the group, covered by the formula
\[\left(z,-\frac{\gamma z+\delta}{\alpha z+\beta}+\mu\right)\]
where \(\gamma\) and \(\delta\) are two integers such that \(\alpha\delta-\beta\gamma=1\), and \(\mu\) is another, arbitrary integer. Next we have the series
\[\psi(\xi,\eta;q,m)=\sum\frac{1}{(\alpha\xi+\beta\eta)^{2m}}e^{2qi\pi\frac{\gamma\xi+\delta\eta}{\alpha\xi+\beta\eta}}.\tag{6}\]

Here again \(m\) and \(q\) are integers, the first at least 2, the second positive or negative; we give \(\alpha\) and \(\beta\) all pairs of relatively prime integer values; finally, \(\gamma\) and \(\delta\) are integers such that \(\alpha\delta-\beta\gamma=1\). It does not matter how we choose \(\gamma\) and \(\delta\), for if we change \(\gamma\) and \(\delta\) to \(\gamma+\mu\alpha\) and \(\delta+\mu\beta\), with \(\mu\) an integer, the exponential
\[e^{2qi\pi\frac{\gamma\xi+\delta\eta}{\alpha\xi+\beta\eta}}\]
\NFolio{PO11}{129}does not change. Clearly the series \(\sum\frac{1}{(\alpha\xi+\beta\eta)^{2m}}\) are of the same type and can be written
\[\psi(\xi,\eta;0,m).\]

With that understood, consider the rational function \(H(\xi,\eta)\) used to form the thetafuchsian series and let us decompose it into partial fractions with respect to \(\xi\); if all the poles are simple, we have
\[\EqKey{en-eq-2172-7}H(\xi,\eta)=\sum\frac{B_k}{\eta^{2m-1}(\xi-a_k\eta)}.\tag{7}\]

If there are multiple poles, we will have terms of the form
\[\EqKey{en-eq-2173-8}\frac{C}{\eta^{2m-q}(\xi-a_k\eta)^{q}}\tag{8}\]
where \(q\) may, moreover, be greater than \(2m\). We need not concern ourselves with the polynomial part (with respect to \(\xi\)) of the partial fraction decomposition of \(H\). There is no such part, for \(H\) must not become infinite at \(\eta=0\).

We cannot use one of the partial fractions on the right-hand side of \Go{en-eq-2172-7}{(7)} to construct a thetafuchsian series, because these partial fractions become infinite at \(\eta=0\). The same would not be true of the partial fraction \Go{en-eq-2173-8}{(8)} if \(q\) were at least \(2m\).

Moreover, for \(H\) not to become infinite at \(\eta=0\), certain relations must hold between the residues \(B_k\), namely:
\[\sum B_k a_k^{q}=0.\quad (q=0,1,2,\ldots,2m-2).\tag{9}\]

Consider then the thetafuchsian series
\[\sum H(\alpha\xi+\beta\eta,\gamma\xi+\delta\eta).\]
By grouping the terms suitably, we can break it up into partial series. To do so, we will group together all the substitutions that correspond to the same values of \(\gamma\) and \(\delta\); the set of corresponding terms can be written
\[\sum H(\alpha\xi+\beta\eta+p(\gamma\xi+\delta\eta),\gamma\xi+\delta\eta)\]
where the integers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) have fixed values, while the integer \(p\) is arbitrary. Let us consider separately the various partial fractions of \(H\). One of these fractions gives us
\[\frac{B_k}{(\gamma\xi+\delta\eta)^{2m-1}}\sum\frac{1}{(\alpha\xi+\beta\eta)+(p-a_k)(\gamma\xi+\delta\eta)}\]
\NFolio{PO11}{130}and we have to sum over the integer \(p\). The sum is easy to find; we get
\[\EqKey{en-eq-2176-10}\frac{\pi B_k}{(\gamma\xi+\delta\eta)^{2m}}\operatorname{cotg}\pi\left(\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}-a_k\right).\tag{10}\]

Now the cotangent of \(x\) can be expanded in either increasing or decreasing powers of \(e^{2ix}\), according to whether the absolute value of this exponential is very small or very large. In the first case we will have:
\[\pi\operatorname{cotg}\pi x=\sum\lambda_p e^{2ip\pi x}\quad \begin{aligned}&\text{(with }\lambda_p=-i\pi\text{ for }p=0\\&\text{and }-2i\pi\text{ for }p>0)\end{aligned}\]
and in the second:
\[\pi\operatorname{cotg}\pi x=-\sum\lambda_p e^{-2ip\pi x}.\]

Thus, if the imaginary part of \(a_k\) is large and negative, expression \Go{en-eq-2176-10}{(10)} can be written:
\[B_k\sum\lambda_p e^{-2ip\pi a_k}(\gamma\xi+\delta\eta)^{-2m}e^{2ip\pi\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}}\]
and if it is large and positive:
\[-B_k\sum\lambda_p e^{2ip\pi a_k}(\gamma\xi+\delta\eta)^{-2m}e^{-2ip\pi\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}}.\]

We have to sum over \(p\) and over \(k\), as well as over the pairs of integers \(\gamma\) and \(\delta\). As for this second summation, we note that
\[\sum(\gamma\xi+\delta\eta)^{-2m}e^{2ip\pi\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}}=\psi(\xi,\eta;-p,m)\]
because the integers \(\alpha\), \(\beta\) exchange roles with the integers \(\gamma\), \(\delta\).

We will therefore have, supposing that all the \(a_k\) have large imaginary parts:
\[\EqKey{en-eq-2180-11}\Theta=\sum B_k\lambda_p e^{-2ip\pi a_k}\psi(\xi,\eta;-p,m)-\sum B_k\lambda_p e^{2ip\pi a_k}\psi(\xi,\eta;p,m)\tag{11}\]
the first term on the right-hand side referring to the \(a_k\) whose imaginary parts are negative, and the second to the \(a_k\) whose imaginary parts are positive.

If we had multiple poles, we would need only note that \Go{en-eq-2173-8}{(8)}, apart from a constant factor, is just the \((q-1)\)th derivative of the general term on the right-hand side of \Go{en-eq-2172-7}{(7)}, taken with respect to \(a_k\). Thus we would introduce, for example, on the right-hand side of \Go{en-eq-2180-11}{(11)}, terms of the form
\[M\sum Cp^{q-1}\lambda_p e^{-2ip\pi a_k}\psi(\xi,\eta;-p,m)\tag{11 \emph{bis}}\]
where \(M\) is a simple numerical factor depending on \(q\).

\NFolio{PO11}{131}We need to be clear about what we mean by \emph{large} when speaking of the imaginary part of \(a_k\). The two expansions of \(\operatorname{cotg}\pi x\) are always valid, the first whenever the imaginary part of \(x\) is positive, the second whenever it is negative. On the other hand, consider the different values the expression
\[\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}\]
can take for the different substitutions of the group; they are the different images of the point \(z=\frac{\xi}{\eta}\). They all lie above the real axis. Their imaginary part is always positive and can range from 0 up to a certain upper bound \(L\) corresponding to the images of \(z\) that lie in those transforms of the fundamental Fuchsian polygon that extend to infinity. All the expressions
\[\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}-a_k\]
must therefore have imaginary parts of the same sign, that is, \(a_k\) must have an imaginary part that is negative or greater than \(L\).

Suppose first that all the \(a_k\) have negative imaginary parts. In this case, the thetafuchsian series will be of the second kind and can represent only a function of the second kind; but we know that the number of linearly independent thetafuchsian functions of the second kind is limited. This number is equal to
\[n,\quad n,\quad n,\quad n,\quad n+1,\quad n\]
for
\[m=6n+2,\quad 6n+3,\quad 6n+4,\quad 6n+5,\quad 6n+6,\quad 6n+7.\]
(C., p. 100; A., pp. 236, 275.)

\noindent Thus for \(m=2\), 3, 4, 5, and 7, there is no function of the second kind, and every series of the second kind is identically zero. We will consider in particular the series formed with a rational function \(H\) having just one pole \(a\), of order \(2m\):
\[H=\frac{1}{(\xi-a\eta)^{2m}}.\]
Applying formula \Go{en-eq-2180-11}{(11)}, suitably modified, we get
\[\EqKey{en-eq-2184-12}\Theta=M\sum p^{2m-1}\lambda_p e^{-2ip\pi a}\psi(\xi,\eta;-p,m).\tag{12}\]
This expression, expanded in powers of \(e^{-2ia\pi}\), must be identically \NFolio{PO11}{132}zero, whatever \(a\) may be; so all the coefficients of the series must be identically zero. The series starts with the term for which \(p=1\), the term for which \(p=0\) being zero because of the factor \(p^{2m-1}\). Thus \emph{the expression}
\[\psi(\xi,\eta,p,m)\]
\emph{is identically zero whenever \(p\) is negative and \(m=2\), 3, 4, 5, or 7.}

For other values of \(m\), there are functions of the second kind, but there are only finitely many. Expression \Go{en-eq-2184-12}{(12)} must therefore be written
\[\Theta=K_1\Theta_1+K_2\Theta_2+\ldots+K_q\Theta_q\tag{12 \emph{bis}}\]
where \(q\) is the number of linearly independent functions of the second kind, the \(\Theta_i\) are those functions themselves, and the \(K_i\) are coefficients that depend only on \(a\). Equating expressions \Go{en-eq-2184-12}{(12)} and (12 \emph{bis}), we see that, since the identity must hold whatever \(\xi\) and \(\eta\) may be on the one hand and whatever \(a\) may be on the other, the coefficients \(K_i\) can be expanded in powers of \(e^{-2ia\pi}\), and that by equating the coefficients of the powers of this variable we find
\[\psi(\xi,\eta;-p,m)=k_1\Theta_1+k_2\Theta_2+\ldots+k_q\Theta_q\]
where the \(k\) are constant coefficients. Thus:

1° \emph{Whatever \(m\) may be, the expression \(\psi(\xi,\eta;p,m)\), with \(p\) negative, represents a thetafuchsian function of the second kind.}

2° \emph{There is always a linear relation among \(q+1\) of these expressions if \(p\) is negative.}

It would remain to work out these linear relations explicitly.

\Head{\HeadMark{6-h2189}{No. 2. — Series with Positive Index}No. 2. --- \(\psi\) Series with Positive Index.}
Before we can study the expressions \(\psi\) when \(p\) is positive, we must take a different point of view for a moment. Consider the function
\[x=f(z)\]
at \(z=\infty\), that is, at the vertex \(A\) of the Fuchsian polygon; we will have \(x=\infty\). I can even write
\[\EqKey{en-eq-2190-1}\frac{1}{x}=\sum\mu_q e^{2iqz\pi}\tag{1}\]
by expanding \(\frac{1}{x}\) in powers of \(e^{2iz\pi}\); the expansion starts with a \NFolio{PO11}{133}term of the first degree, by which I mean that \(\mu_0=0\), \(\mu_1\gtrless 0\) (A., p. 274). For the special case of modular functions, I can also refer to the known relations between the modulus and the periods. This gives us another expansion:
\[\EqKey{en-eq-2190-2}\frac{dx}{dz}=e^{-2iz\pi}\sum\nu_q e^{2iqz\pi};\quad (\nu_0\gtrless 0).\tag{2}\]
So the expansion of \(\frac{dx}{dz}\) starts with a term of degree \(-1\) in \(e^{2iz\pi}\).

Now let \(R\) be any function, and let
\[\Theta=\left(\frac{dx}{dz}\right)^{m}R.\]

We will take, for example,
\[R=\frac{P(x)}{x^{\lambda_1}(x-1)^{\lambda_2}(x-c)}\]
with the integers \(\lambda_1\) and \(\lambda_2\) and the degree \(p\) of the polynomial \(P\) satisfying the conditions
\[\lambda_1\leqq\frac{m}{2},\quad \lambda_2\leqq\frac{2m}{3},\quad p=\lambda_1+\lambda_2-m.\tag{3}\]
This function \(\Theta\) can become infinite inside the fundamental circle only at the value \(z=a\) corresponding to \(x=c\). If we want to form the corresponding thetafuchsian series, we must therefore take (giving up homogeneity and thus setting \(\xi=z\), \(\eta=1\))
\[H=\sum\frac{B_k'}{z-a_k'}+\frac{B}{z-a}.\]
The \(a_k'\) are the poles of \(H\) outside the fundamental circle, and the \(B_k'\) are the corresponding residues; \(a\) is the only pole inside the fundamental circle, and \(B\) is the corresponding residue.

Let us apply formula \Go{en-eq-2180-11}{(11)} of the preceding section to this thetafuchsian series; we get
\[\EqKey{en-eq-2193-4}\Theta=\sum B_k'\lambda_p e^{-2ip\pi a_k'}\psi(-p)-B\sum\lambda_p e^{2ip\pi a}\psi(p).\tag{4}\]
For short, we write \(\psi(p)\) instead of \(\psi(\xi,\eta;p,m)\).

The first term on the right-hand side of \Go{en-eq-2193-4}{(4)} represents a thetafuchsian function of the second kind, which we can write as
\[K_1\Theta_1+K_2\Theta_2+\ldots+K_q\Theta_q,\]
where \(q\) is the number of functions of the second kind, the \(\Theta_i\) are the functions themselves, and the \(K\) are coefficients that depend on \(a\).

We know from expansions \Go{en-eq-2190-1}{(1)} and \Go{en-eq-2190-2}{(2)} that \(\frac{1}{c}\) and \(\frac{dc}{da}\) can be expanded \NFolio{PO11}{134}in powers of \(e^{2i\pi a}\), the first expansion starting with a term of degree 1 and the second with a term of degree \(-1\). We will therefore have
\[\Theta=-\sum\left(\frac{dx}{dz}\right)^{m}\frac{P(x)}{x^{\lambda_1}(x-1)^{\lambda_2}}\frac{x^{h}}{c^{h+1}}.\]

We can expand \(\frac{1}{c^{h+1}}\) in powers of \(e^{2i\pi a}\); the expansion starts with a term of degree \(h+1\). From this we get
\[\Theta=-\sum\left(\frac{dx}{dz}\right)^{m}\frac{P_k}{x^{\lambda_1}(x-1)^{\lambda_2}}e^{2ik\pi a},\]
where the polynomial \(P_k\) is of degree \(p+k-1\).

On the other hand, we have
\[B=\left(\frac{dc}{da}\right)^{m-1}\frac{P(c)}{c^{\lambda_1}(c-1)^{\lambda_2}}.\]

Let us expand again in powers of \(e^{2i\pi a}\); we see that the expansion of the first factor \(\left(\frac{dc}{da}\right)^{m-1}\) starts with a term of degree \(1-m\), and that of the second factor with a term of degree \(\lambda_1+\lambda_2-p\). So the expansion of \(B\) will start with a term of degree
\[(1-m)+(\lambda_1+\lambda_2-p)=1,\]
and we can write
\[B=\sum b_j e^{2i\pi ja}.\quad (b_0=0,\quad b_1\gtrless 0.).\]

In addition, the coefficients \(K_i\) can also be expanded in the form
\[K_i=-\sum k_{i\cdot q}e^{2i\pi qa},\]
so that equation \Go{en-eq-2193-4}{(4)} becomes
\[\sum\left(\frac{dx}{dz}\right)^{m}\frac{P_q}{x^{\lambda_1}(x-1)^{\lambda_2}}e^{2i\pi qa}=\sum k_{iq}\Theta_i e^{2i\pi qa}+\sum b_j\lambda_{q-j}\psi(q-j)e^{2i\pi qa},\]
hence
\[\sum b_j\lambda_{q-j}\psi(q-j)=\left(\frac{dx}{dz}\right)^{m}\frac{P_q}{x^{\lambda_1}(x-1)^{\lambda_2}}-\sum k_{iq}\Theta_i\]
(the number \(j\) can take the values 1, 2, \(\ldots\), \(q\)). From this we easily deduce
\[\EqKey{en-eq-2199-5}\psi(q)=\left(\frac{dx}{dz}\right)^{m}\frac{Q_q}{x^{\lambda_1}(x-1)^{\lambda_2}}+\sum g_i\Theta_i,\tag{5}\]
where \(Q_q\) is a completely determined polynomial in \(x\) of degree \(p+q-1\), and the \(g_i\) are undetermined coefficients.

Formula \Go{en-eq-2199-5}{(5)} thus gives the value of the function \(\psi(q)\) for \(q\) zero or positive \emph{up to a thetafuchsian function of the second kind.}

\NFolio{PO11}{135}\Head{\HeadMark{6-h2201}{No. 3. — Convergence of Thetafuchsian Series}No. 3. --- Convergence of Thetafuchsian Series.}
Up to now, in forming thetafuchsian series, we have kept to the assumption that \(H\) cannot become infinite on the fundamental circle; we know, in fact, that this assumption suffices for the series to converge (A., 208). But it is not necessary, and we can broaden it. In looking for the conditions for convergence, what we show, in fact, is that
\[\sum|\gamma z+\delta|^{-2m}\]
converges (A., 196), and from this we concluded that the thetafuchsian series
\[\sum H\left(\frac{\alpha z+\beta}{\gamma z+\delta}\right)(\gamma z+\delta)^{-2m}\]
converges as well, provided we can assign an upper bound to the absolute value of \(H\), as we can when \(H\) does not become infinite on the fundamental circle.

Now suppose that \(H\) becomes infinite at the point \(z=a\) on the fundamental circle. Then it may happen that infinitely many of the expressions
\[\frac{\alpha z+\beta}{\gamma z+\delta}\]
are infinitely close to \(a\), in which case the corresponding values of \(H\) may become infinitely large. But if the fundamental circle is centered at the origin and has radius one, we have
\[|\gamma z+\delta|^{-2}=\frac{1-\left|\frac{\alpha z+\beta}{\gamma z+\delta}\right|^{2}}{1-|z|^{2}}\]
(A., 204, Lemma V); moreover, it is clear that
\[\left|\frac{\alpha z+\beta}{\gamma z+\delta}-a\right|>|a|-\left|\frac{\alpha z+\beta}{\gamma z+\delta}\right|=1-\left|\frac{\alpha z+\beta}{\gamma z+\delta}\right|>\frac{1}{2}-\frac{1}{2}\left|\frac{\alpha z+\beta}{\gamma z+\delta}\right|^{2}.\]
Thus
\[\left|\frac{\alpha z+\beta}{\gamma z+\delta}-a\right|>\frac{1}{2}(1-|z|^{2})|\gamma z+\delta|^{-2}.\]

So if \(H\) has a first-order pole at \(z=a\), the expression \(H\left(\frac{\alpha z+\beta}{\gamma z+\delta}\right)\) \NFolio{PO11}{136}will be of the order of \(|\gamma z+\delta|^{2}\), and the general term of the thetafuchsian series will be of the order of
\[|\gamma z+\delta|^{2-2m}.\]
So \emph{the series will still converge, provided that \(m\) is at least 3.}

For convergence, the number \(m\) would have to be at least 4 or 5 if \(H\) had double or triple poles on the fundamental circle.

If we apply this principle, in particular, to the assumption
\[H=\frac{C}{\eta^{2m-q}(\xi-a_k\eta)^{q}}\]
(formula 8 of No. 1), we see that \(H\) has a pole of order \(2m-q\) on the fundamental circle; the condition for convergence would be
\[m\geqq 2+2m-q\]
or
\[q\geqq m+2.\]
This would give us only an inaccurate idea of the true limit of convergence. In fact, if \(a\) is a double point of a parabolic substitution belonging to the Fuchsian group, the difference
\[\frac{\alpha z+\beta}{\gamma z+\delta}-a\]
is not of the order of \((\gamma z+\delta)^{-2}\) as in the general case, but only of the order of \((\gamma z+\delta)^{-1}\). We can see this as follows: I can first suppose that \(a=0\); then let
\[z_1,z_2,\ldots,z_i,\ldots\]
be infinitely many images of \(z\), chosen so that every image of \(z\) under the Fuchsian group can be viewed in one and only one way as the image of one of the \(z_i\) under one of the powers of the parabolic substitution. All these images of \(z\) will therefore be of the form
\[\frac{\alpha z+\beta}{\gamma z+\delta}=\frac{z_i}{mhz_i+1},\]
where \(m\) is an integer (the exponent of the power to which the parabolic substitution is raised) and \(h\) is a constant; we will also have
\[\frac{1}{(\gamma z+\delta)^{2}}=\frac{dz_i}{dz}\frac{1}{(mhz_i+1)^{2}}.\]
We can choose the \(z_i\) so that they are all at a finite distance from the fundamental circle. Under these conditions, \(z_i\) and \(\frac{dz_i}{dz}\) are finite; we see that \(\frac{\alpha z+\beta}{\gamma z+\delta}\) is of the order of \((mhz_i+1)^{-1}\) and that \((\gamma z+\delta)^{-2}\) is of the order of \((mhz_i+1)^{-2}\), that is, \(\frac{\alpha z+\beta}{\gamma z+\delta}\) is of the order of \((\gamma z+\delta)^{-1}\). Q.E.D.

\NFolio{PO11}{137}We will see this better, moreover, by going back to the assumption
\[H=\frac{C}{\eta^{2m-q}(\xi-a\eta)^{q}}\]
in the special case of the modular group.

The general term of the series is
\[\frac{C}{(\gamma\xi+\delta\eta)^{2m-q}[(\alpha\xi+\beta\eta)-a(\gamma\xi+\delta\eta)]^{q}}.\]

In the case of the modular group, \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are integers such that \(\alpha\delta-\beta\gamma=1\). We can group the terms corresponding to the same pair of values of \(\gamma\) and \(\delta\); they all come from one of them by changing \(\alpha\) and \(\beta\) to \(\alpha+p\gamma\) and \(\beta+p\delta\), where \(p\) is an integer. The general term is then
\[\EqKey{en-eq-2209-1}\frac{C}{(\gamma\xi+\delta\eta)^{2m}}\frac{1}{\left[\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}+p-a\right]^{q}}.\tag{1}\]

The expression
\[\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}+p-a\]
can neither vanish nor become infinite. Indeed, we can always choose \(\alpha\) and \(\beta\) so that the real part of \(\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}\) lies between 0 and 1; moreover, this expression is complex, but only finitely many of its values have imaginary part above a given bound. Moreover, \(a\) is complex. We can therefore assign an upper and a lower bound to the absolute value of the ratio
\[\frac{1}{p}\frac{\alpha\xi+\beta\eta}{\gamma\xi+\delta\eta}+1-\frac{a}{p},\]
from which we conclude that the second factor of \Go{en-eq-2209-1}{(1)} is of the order of \(p^{-q}\). Thus the series will converge or diverge along with the series whose general term is
\[\frac{C}{(\gamma\xi+\delta\eta)^{2m}}\frac{1}{p^{q}}.\tag{2}\]

This series takes the form of a product of two series, the first convergent if \(m\geqq 2\) and the second if \(q\geqq 2\).

Our series will therefore converge provided that \(q\) is at least 2. For \(q=1\) it would no longer converge absolutely, but we could group its terms to get a conditionally convergent series.

We can thus define thetafuchsian series that we will call of the third and fourth kinds. In those of the third kind, \(H\) will have \NFolio{PO11}{138}poles on the fundamental circle and outside it, but not inside. In those of the fourth kind, \(H\) will have poles on the circle and inside it, and may have poles outside as well. It is clear that we can always view a series of the fourth kind as the sum of a series of the first kind and a series of the third kind.

To find out what a series of the third kind represents, we must distinguish two cases. Let \(a\) be the value of \(z\) on the fundamental circle at which \(H\) becomes infinite. There are two possibilities: either \(a\) is not a vertex of the fundamental Fuchsian polygon, or it is a vertex of that polygon.

In the first case, the series \(\Theta\) does not become infinite at any point of the Fuchsian polygon, and therefore not for any value of the Fuchsian function \(x\); so it represents a thetafuchsian function of the second kind.

In the second case, it will still represent a thetafuchsian function, which cannot become infinite inside the fundamental circle, and therefore not for any finite value of \(x\); so it will satisfy conditions \Go{en-eq-2193-4}{(4)} and (4 \emph{bis}) of No. 1. But it will no longer satisfy condition \Go{en-eq-2199-5}{(5)}. It is no longer true, in fact, that \(x^{m}R\) tends to 0 as \(x\) grows indefinitely, since the proof of this (A., p. 215) expressly assumes that \(H\) does not become infinite on the fundamental circle. So the series represents a function of the third kind.

\Head{\HeadMark{6-h2217}{No. 4. — Introduction of the Functions }No. 4. --- Introduction of the Functions \(\Lambda\).}
The method of No. 2 gives us the sum of the series \(\psi(p)\) \emph{up to a function of the second kind}, which remains undetermined. We can go further by using the functions \(\Lambda\) (A., p. 238); these functions let us calculate the exact sum of certain thetafuchsian series. So let
\[\Lambda=\left(\frac{dz}{dx}\right)^{m-1}\frac{x^{\lambda_1}(x-1)^{\lambda_2}}{(x-c_1)(x-c_2)\ldots(x-c_q)},\]
where \(\lambda_1\) and \(\lambda_2\) are the greatest integers not exceeding \(\frac{m}{2}\) and \(\frac{2m}{3}\), respectively, and the number \(q\) of poles of the denominator is equal to
\[q=\lambda_1+\lambda_2-m+1\]
(C., p. 99). We will also set
\[\frac{1}{(x-c_1)(x-c_2)\ldots(x-c_q)}=\sum\frac{B_k}{x-c_k}.\]

\NFolio{PO11}{139}The residues \(B_k\) are then linked by the relations
\[\EqKey{en-eq-2219-1}\sum B_k c_k^{h}=0.\quad (h=0,1,2,\ldots,q-2).\tag{1}\]

We also know (A., pp. 239 sqq.) that the function \(\Lambda\) can be decomposed into partial fractions as follows:
\[\EqKey{en-eq-2220-2}\Lambda=\sum\frac{A_k}{z-a_k}.\tag{2}\]

We can group together all the terms on the right-hand side of \Go{en-eq-2220-2}{(2)} that correspond to the same value of \(c_k\); we thus find
\[\EqKey{en-eq-2221-3}\Lambda=\sum A_k\Phi(z,a_k),\tag{3}\]
where
\[\Phi(z,a_k)=\sum\frac{1}{(\gamma a_k+\delta)^{2m}}\frac{1}{z-\frac{\alpha a_k+\beta}{\gamma a_k+\delta}}\]
is a thetafuchsian function of \(a_k\).

Let us differentiate equation \Go{en-eq-2221-3}{(3)} \(2m-1\) times with respect to \(z\); we have
\[D\Lambda=\sum A_k D\Phi(z,a_k),\tag{4}\]
where \(D=\frac{d^{2m-1}}{dz^{2m-1}}\) stands for \(2m-1\) differentiations with respect to \(z\), and where
\[D\Phi(z,a_k)=M\sum\frac{1}{[z(\gamma a_k+\delta)-(\alpha a_k+\beta)]^{2m}}\]
is a thetafuchsian function of both \(z\) and \(a_k\). Also,
\[M=(-1)(2m-1)!\]
is a purely numerical constant.

We will apply formulas \Go{en-eq-2180-11}{(11)} and (11 \emph{bis}) of No. 1 to \(D\Phi(z,a_k)\) and find
\[D\Phi=+\sum\lambda_p\mu_p e^{2ip\pi a_k}\psi(p),\tag{5}\]
where \(\lambda_p\) has the same meaning as in the section cited and where \(\mu_p=+p^{2m-1}(2i\pi)^{2m-1}\). We thus find
\[\EqKey{en-eq-2223-6}D\Lambda=\sum\lambda_p\mu_p\psi(p)\left[\sum A_k e^{2ip\pi a_k}\right].\tag{6}\]

On the other hand, equating the residues gives
\[A_k=B_k\left(\frac{da_k}{dc_k}\right)^{m}c_k^{\lambda_1}(c_k-1)^{\lambda_2}.\]

\NFolio{PO11}{140}But by formulas \Go{en-eq-2219-1}{(1)} and \Go{en-eq-2220-2}{(2)} of No. 2, \(\frac{1}{c_k}\) can be expanded in powers of \(e^{2i\pi a_k}\), with the expansion starting with a term of the first degree. Conversely, \(e^{2i\pi a_k}\) can be expanded in powers of \(\frac{1}{c_k}\), and the expansion starts with a term of the first degree; so we have
\[\EqKey{en-eq-2225-7}e^{2i\pi pa_k}=\sum\gamma_{ph}\frac{1}{c_k^{h}},\tag{7}\]
where the \(\gamma\) are known coefficients such that \(\gamma_{ph}=0\) if \(h<p\). On the other hand, the expansions of
\[\left(\frac{da_k}{dc_k}\right)^{m},\quad c_k^{\lambda_1},\quad (c_k-1)^{\lambda_2},\quad \frac{A_k}{B_k}\]
in powers of \(e^{2i\pi a_k}\) start, respectively, with terms of degree
\[m,\quad -\lambda_1,\quad -\lambda_2,\quad m-\lambda_1-\lambda_2=1-q.\]

So we will have
\[\EqKey{en-eq-2226-8}\frac{A_k}{B_k}=\sum\delta_j c_k^{-j}\quad \text{ where }\quad j\geqq 1-q.\tag{8}\]

If we substitute expansions \Go{en-eq-2225-7}{(7)} and \Go{en-eq-2226-8}{(8)} into the right-hand side of \Go{en-eq-2223-6}{(6)}, we get
\[D\Lambda=\sum\lambda_p\mu_p\psi(p)\gamma_{ph}\delta_j\left[\sum B_k c_k^{-h-j}\right],\tag{9}\]
where
\[p\geqq 1,\quad h\geqq p,\quad j\geqq 1-q.\]

This lets us write
\[\EqKey{en-eq-2228-10}D\Lambda=\sum\Omega(n)\left[\sum B_k c_k^{-n}\right]\tag{10}\]
with
\[\Omega(n)=\sum\lambda_p\mu_p\psi(p)\gamma_{ph}\delta_j,\]
where
\[p\geqq 1,\quad h\geqq p,\quad j\geqq 1-q,\quad h+j=n;\]
hence
\[n\geqq p+1-q,\quad n\geqq 2-q,\]
which proves that \(\Omega(n)\) is a linear combination of
\[\psi(1),\psi(2),\ldots,\psi(n+q-1)\]
whose coefficients can be taken as known.

\NFolio{PO11}{141}On the other hand, we have
\[\Lambda=\left(\frac{dz}{dx}\right)^{m-1}x^{\lambda_1}(x-1)^{\lambda_2}\sum\frac{B_k}{x-c_k}=\sum P_n\left[\sum B_k c_k^{-n}\right],\]
where
\[P_n=-\left(\frac{dz}{dx}\right)^{m-1}x^{n-1+\lambda_1}(x-1)^{\lambda_2}\quad (n\geqq 1).\]

Comparing with \Go{en-eq-2228-10}{(10)}, we find
\[\EqKey{en-eq-2230-11}\sum DP_n\left[\sum B_k c_k^{-n}\right]=\sum\Omega(n)\left[\sum B_k c_k^{-n}\right].\tag{11}\]

On the left-hand side, \(n\) takes all values from 1 on, and on the right-hand side, from \(2-q\) on. That does not matter, because the terms on the right-hand side corresponding to
\[n=0,-1,-2,\ldots,2-q\]
vanish by relations \Go{en-eq-2219-1}{(1)}. I say that for \(n\geqq 1\) we will have
\[\Omega(n)=DP_n.\]

Indeed, let
\[F(c)=\sum_{n=1}^{\infty}[\Omega(n)-DP_n]c^{-n}.\]

Relation \Go{en-eq-2230-11}{(11)} can be written
\[\sum B_k F(c_k)=0,\]
and it must hold not for arbitrary \(B_k\) and \(c_k\), but whenever the \(B_k\) and the \(c_k\) satisfy relations \Go{en-eq-2219-1}{(1)}. The determinant of the
\[1,c_k,c_k^{2},\ldots,c_k^{q-2},F(c_k)\]
must therefore vanish identically, whatever the \(c_k\) may be. Setting this determinant equal to zero and giving \(c_2\), \(c_3\), \(\ldots\), \(c_q\) any fixed values, we get a linear relation among
\[1,c_1,c_1^{2},\ldots,c_1^{q-2},F(c_1).\]
That is, \(F(c)\) must equal a polynomial of degree \(q-2\) in \(c\). But \(F(c)\) can be expanded in \emph{positive} powers of \(\frac{1}{c}\); so equality is possible only if the polynomial is identically zero, which gives
\[F(c)=0.\]
Since all the coefficients of \(F(c)\) must be zero, we have
\[\EqKey{en-eq-2233-12}\Omega(n)=DP_n.\tag{12}\]
\NFolio{PO11}{142}This lets us sum exactly not, to be sure, the series \(\psi(p)\) themselves, but certain linear combinations of those series. Let us see how far we have come: in No. 2 we found the sum of the series \(\psi(p)\) \emph{up to a function of the second kind.} To finish the job, we would therefore have had to know a certain number of arbitrary constants for \emph{each} of the series \(\psi(p)\), so that for \emph{all} the series \(\psi(p)\) there would have been infinitely many constants still unknown.

But now that formula \Go{en-eq-2233-12}{(12)} has been proved, suppose we have determined these constants for
\[\EqKey{en-eq-2234-13}\psi(0),\psi(1),\psi(2),\ldots,\psi(q-1).\tag{13}\]
Formula \Go{en-eq-2233-12}{(12)} will give us \(\Omega(1)\) exactly, which is a combination of the functions \Go{en-eq-2234-13}{(13)} and \(\psi(q)\); so we can take the constants for \(\psi(q)\) as determined. Formula \Go{en-eq-2233-12}{(12)} will then give us \(\Omega(2)\), which is a linear combination of the functions \Go{en-eq-2234-13}{(13)}, \(\psi(q)\), and \(\psi(q+1)\); so we can take the constants for \(\psi(q+1)\) as determined, and so on.

So if we know the constants for the functions \Go{en-eq-2234-13}{(13)}, we will know them for \emph{all} the series \(\psi(p)\). To determine all these series, then, it would suffice to determine a \emph{finite} number of constants that are still unknown. These constants, moreover, appear to be transcendental.

If we consider any thetafuchsian series of the first kind and, on the other hand, a thetafuchsian function of the first kind with the same poles inside the fundamental circle and the same residues, the series will equal the function \emph{up to a function of the second kind}; that is, its sum would be completely determined if we knew the values of a certain number of transcendental constants still unknown.

But the thetafuchsian series can be expanded in the \(\psi(p)\) by formula \Go{en-eq-2230-11}{(11)} of No. 1. So we will know the transcendental constants on which the sum of the thetafuchsian series depends once we know those on which the series \(\psi(p)\) depend, and consequently once we know those on which the functions \Go{en-eq-2234-13}{(13)} depend.

To finish determining \emph{all} the thetafuchsian series (for a given value of \(m\), of course), it would therefore suffice to know a \emph{finite} number of transcendental constants. These constants are clearly related to what I have called the \emph{periods} of certain expressions that I have taken to be the generalization of Abelian integrals of the first and second kinds (C., pp. 104--108).

\NFolio{PO11}{143}\Head{\HeadMark{6-h2239}{No. 5. — Extension to Series with Negative Index}No. 5. --- Extension to \(\psi\) Series with Negative Index.}
Let us now try to get analogous results for the functions \(\psi(p)\) where \(p\) is negative. Let us go back to formula \Go{en-eq-2221-3}{(3)} of the preceding section:
\[\Lambda=\sum A_k\Phi(z,a_k),\]
where
\[\Phi(z,a_k)=\sum\frac{1}{(\gamma a_k+\delta)^{2m}}\frac{1}{z-\frac{\alpha a_k+\beta}{\gamma a_k+\delta}}\]
is a thetafuchsian series in \(a_k\) generated by the rational function
\[H(a_k)=\frac{1}{z-a_k},\]
so that
\[\Phi(z,a_k)=\sum(\gamma a_k+\delta)^{-2m}H\left(\frac{\alpha a_k+\beta}{\gamma a_k+\delta}\right).\]
I will express this more briefly by writing, with square brackets,
\[\Phi(z,a_k)=\Theta[H(a_k)]=\Theta\left[\frac{1}{z-a_k}\right].\]
With this notation we therefore have
\[\Lambda=\sum A_k\Theta\left[\frac{1}{z-a_k}\right].\]

But that is not all. Let \(\varphi(z)\) be any rational function with no pole inside the fundamental circle; we have (A., p. 239 sqq.)
\[\varphi(z)\Lambda(z)=\sum A_k\Theta\left[\frac{\varphi(a_k)}{z-a_k}\right].\]
From this we deduce
\[\EqKey{en-eq-2241-1}\sum A_k\Theta\left[\frac{\varphi(z)-\varphi(a_k)}{z-a_k}\right]=0.\tag{1}\]

Now let \(H(a_k)\) be any rational function of \(a_k\) that has all its poles outside the fundamental circle and vanishes at \(a_k=\infty\), and so generates a thetafuchsian series of the second kind; let \(z_0\) be any value of \(z\) inside the fundamental circle; let
\[\varphi(a_k)=(a_k-z_0)H(a_k).\]
\NFolio{PO11}{144}Then \(\varphi(a_k)\) is a rational function of \(a_k\) with no pole inside the fundamental circle, and we have
\[\varphi(z_0)=0,\]
and consequently
\[H(a_k)=\frac{\varphi(z_0)-\varphi(a_k)}{z_0-a_k}\]
and
\[\EqKey{en-eq-2242-2}\sum A_k\Theta[H(a_k)]=0.\tag{2}\]

Now let \(H(\xi,\eta)\) be any rational function homogeneous of degree \(-2m\) in \(\xi\) and \(\eta\), with all its poles outside the fundamental circle (which means, in the case at hand, that all its poles have negative imaginary part), so that it generates a series of the second kind. We have
\[\eta^{2m}H(\xi,\eta)=H\left(\frac{\xi}{\eta},1\right).\]
We see that as \(\eta\) tends to zero, \(\frac{\xi}{\eta}\) becomes infinite, the factor \(\eta^{2m}\) on the left-hand side vanishes, and the second factor \(H\) stays finite, since \(H\) is not to have a pole on the fundamental circle, which in this special case is just the real axis, nor in particular at \(\eta=0\); so the right-hand side vanishes. Therefore
\[H(\infty,1)=0.\]

Thus any rational function \(H(a_k)\) that can generate a series of the second kind does satisfy the condition of vanishing at \(a_k=\infty\), and consequently condition \Go{en-eq-2242-2}{(2)}; so we can write
\[\sum A_k\Theta(a_k)=0,\tag{3}\]
where \(\Theta\) stands for \emph{any} thetafuchsian function of the second kind.

Let us return to formula \Go{en-eq-2245-4}{(4)} of the preceding section:
\[D\Lambda=\sum A_k D\Phi(z,a_k),\]
and see what becomes of the right-hand side when the imaginary part of \(z\) is negative. The expression \(D\Phi(z,a_k)\) is a thetafuchsian series in \(a_k\); it can become infinite only at \(a_k=z\) and at its images, that is, at
\[a_k=\frac{-\delta z+\beta}{\gamma z-\alpha}.\]
\NFolio{PO11}{145}So if the imaginary part of \(z\) is negative, all these poles will be outside the fundamental circle and the series will be of the second kind; we will therefore have
\[\EqKey{en-eq-2245-4}\sum A_k D\Phi(z,a_k)=0.\tag{4}\]
But \(D\Phi(z,a_k)\) is a thetafuchsian series not only in \(a_k\) but also in \(z\). We can apply formulas \Go{en-eq-2230-11}{(11)} and (11 \emph{bis}) of No. 1 to it and recover formula \Go{en-eq-2245-5}{(5)} of the preceding section:
\[\EqKey{en-eq-2245-5}D\Phi=\sum\lambda_p\mu_p e^{2ip\pi a_k}\psi(p).\tag{5}\]

The analysis of the preceding section gave us the following formula, equivalent to formula \Go{en-eq-2228-10}{(10)} of the preceding section:
\[\EqKey{en-eq-2246-6}\sum\Omega(n)\left[\sum B_k c_k^{-n}\right]=0,\tag{6}\]
where \(\Omega(n)\) is a linear combination with known coefficients of
\[\psi(1),\psi(2),\ldots,\psi(n+q-1).\]

In formula \Go{en-eq-2246-6}{(6)}, \(n\) takes all values from \(2-q\) on, but for
\[n=0,-1,\ldots,2-q\]
the coefficient \(\sum B_k c_k^{-n}\) vanishes. Since relation \Go{en-eq-2246-6}{(6)} must hold for all values of the \(c_k\) and the \(B_k\) satisfying conditions \Go{en-eq-2241-1}{(1)} of the preceding section, the same argument as in that section would show that
\[\Omega(n)=0.\quad (\text{for }n\geqq 1).\tag{7}\]
This holds for all values of \(z\) whose imaginary part is negative. Now if \(z\) and \(z_0\) are complex conjugates, \(\psi(z,1;p,m)\) and \(\psi(z_0,1;-p,m)\) will be complex conjugates.

So let
\[\Omega(n)=\sum\varepsilon_{n\cdot p}\psi(p),\]
where the \(\varepsilon\) are numerical coefficients.

On the other hand, let
\[\Omega'(n)=\sum\varepsilon'_{n\cdot p}\psi(-p),\]
with \(\varepsilon'_{n\cdot p}\) the complex conjugate of \(\varepsilon_{n\cdot p}\); then \(\Omega'(z_0,n)\) will be the complex conjugate of \(\Omega(z,n)\). So if \(\Omega(n)\) vanishes when the imaginary part of \(z\) is negative, \(\Omega'(n)\) will vanish when it is positive. We therefore have
\[\EqKey{en-eq-2249-8}\Omega'(n)=0,\tag{8}\]
\NFolio{PO11}{146}this time for all values of \(z\) inside the fundamental circle. This is a linear relation among
\[\psi(-1),\psi(-2),\ldots,\psi(1-n-q).\]

We saw in No. 1 that all the \(\psi(p)\) with negative index are functions of the second kind; they are therefore determined up to a certain number of transcendental constants. But if these constants are determined for
\[\psi(-1),\psi(-2),\ldots,\psi(1-q),\]
relations \Go{en-eq-2249-8}{(8)} will let us determine them for all the other functions \(\psi\) with negative index. Thus the sum of \emph{all} the \(\psi\) series with negative index, and consequently that of \emph{all} thetafuchsian series of the second kind (for a given value of \(m\), of course), depends only on a finite number of transcendental constants still unknown.

\Head{\HeadMark{6-h2251}{No. 6. — Expansion in Powers of q}No. 6. --- Expansion in Powers of \(q\).}
To go further, I will try to expand the functions
\[\psi(z,1;p,m)\]
in powers of \(e^{2i\pi z}\), which is none other than Jacobi's \(q\). So let
\[\psi=\sum\frac{1}{(\gamma z+\delta)^{2m}}e^{-2pi\pi\frac{\alpha z+\beta}{\gamma z+\delta}}.\]
Each term corresponds to a pair of relatively prime numbers, \(\gamma\) and \(\delta\), and conversely. We will group together the terms corresponding to the same value of \(\gamma\) and to values of \(\delta\) congruent to one another for the modulus \(\gamma\). I will denote the collection of these terms by
\[\omega(\gamma,\delta),\]
and since
\[\frac{\alpha z+\beta}{\gamma z+\delta}=\frac{\alpha}{\gamma}-\frac{1}{\gamma(\gamma z+\delta)},\]
we get
\[\omega(\gamma,\delta)=e^{-2i\pi p\frac{\alpha}{\gamma}}\sum\frac{1}{(\gamma z+\delta)^{2m}}e^{\frac{2pi\pi}{\gamma(\gamma z+\delta)}},\]
or, expanding the exponential,
\[\omega(\gamma,\delta)=e^{-2i\pi p\frac{\alpha}{\gamma}}\sum\sum\left(\frac{2pi\pi}{\gamma}\right)^{h}\frac{1}{(\gamma z+\delta)^{2m+h}}\frac{1}{h!}.\]
\NFolio{PO11}{147}One of the two summation signs refers to \(h\), which runs through all the integer values from 0 to \(\infty\), and the other to \(\delta\), which runs through all values congruent to one another for the modulus \(\gamma\). If for short we put
\[e^{-2i\pi p\frac{\alpha}{\gamma}}=A,\quad \frac{2pi\pi}{\gamma^{2}}=B,\]
we can write
\[\omega(\gamma,\delta)=A\sum B^{h}\frac{1}{(z+\frac{\delta}{\gamma}+n)^{2m+h}}\frac{1}{h!}.\]

Under the summation sign we must let the integer \(h\) run from 0 to \(\infty\) and the integer \(n\) from \(-\infty\) to \(+\infty\), and give \(\delta\) a fixed value.

Recall that
\[\sum\frac{1}{z+n}=\pi\operatorname{cotg}z\pi=\sum\lambda_j e^{2ij\pi z},\]
and hence, differentiating \(2m+h-1\) times with respect to \(z\), we have
\[\sum\frac{1}{(z+n)^{2m+h}}=\frac{(-1)^{h-1}}{(2m+h-1)!}\sum\lambda_j(2ij\pi)^{2m+h-1}e^{2ij\pi z}.\]
We have only to substitute, replacing \(z\) by \(z+\frac{\delta}{\gamma}\), which amounts to replacing \(e^{2ij\pi z}\) by \((qC)^{j}\) if we put
\[C=e^{2i\pi\frac{\delta}{\gamma}}.\]
We thus find
\[\omega=-A\sum\lambda_j(2ij\pi)^{2m-1}(-2ij\pi B)^{h}\frac{q^{j}C^{j}}{h!(2m+h-1)!}.\]
So the coefficient of \(q^{j}\) in \(\omega(\gamma,\delta)\) will be written
\[-E\lambda_j(2ij\pi)^{2m-1}\sum\frac{G^{h}}{h!(2m+h-1)!},\]
where
\[E=AC^{j}=e^{\frac{2i\pi}{\gamma}(j\delta-p\alpha)};\quad G=-2ij\pi B=\frac{4pj\pi^{2}}{\gamma^{2}}.\]

The coefficient \(-\lambda_j(2ij\pi)^{2m-1}\) is a constant that I can call \(\mu_j\); as for the expression
\[\sum\frac{G^{h}}{h!(2m+h-1)!},\]
\NFolio{PO11}{148}it is a function that follows at once from the Bessel functions, and I will write it \(J(m,G)\). We therefore have
\[\omega(\gamma,\delta)=\sum\mu_j Eq^{j}J(m,G).\]
We will now group together the terms corresponding to the different values of \(\delta\) that are incongruent for the modulus \(\gamma\). If we call the sum of these terms \(\omega(\gamma)\), the coefficient of \(q^{j}\) in \(\omega(\gamma)\) will be
\[\mu_j J(m,G)\sum E.\]
So we must calculate \(\sum E\), that is,
\[\sum e^{\frac{2i\pi}{\gamma}(j\delta-p\alpha)}.\]
The integers \(j\), \(p\), and \(\gamma\) are given; but we give \(\alpha\) all integer values relatively prime to \(\gamma\) and incongruent to one another for the modulus \(\gamma\), and give \(\delta\) the corresponding values, so that
\[\alpha\delta\equiv 1\quad \ModB{\mon{\gamma}}.\]

I will simply point out that \(\sum E\) is not zero in general. It remains to sum over \(\gamma\), and our coefficient takes the form
\[\sum\nolimits_{\gamma}\mu_j\left[\sum E\right]J\left(m,\frac{4pj\pi^{2}}{\gamma^{2}}\right).\]

There is no reason for there to be linear relations among the values of the Bessel functions \(J\left(m,\frac{4pj\pi^{2}}{\gamma^{2}}\right)\) for different values of \(\gamma\). So there is no reason for this coefficient to vanish.

Things are quite different when \(p=0\); our functions \(J\) reduce to a single constant that I can take outside the summation sign, so our coefficient takes the form
\[\mu_j J(m,0)\sum\nolimits_{\gamma}\left[\sum E\right].\]
Here
\[\sum E=\sum e^{\frac{2i\pi j}{\gamma}\delta},\]
where \(\delta\) runs through all the integer values relatively prime to \(\gamma\). Let \(\gamma'\) be any divisor of \(\gamma\), so that \(\gamma=\gamma'\varepsilon\); the corresponding value of \(\sum E\) will be
\[\sum E=\sum e^{\frac{2i\pi j\delta'}{\gamma'}}=\sum e^{\frac{2i\pi j\delta'\varepsilon}{\gamma}},\]
\NFolio{PO11}{149}where \(\delta'\) is relatively prime to \(\gamma'\), and where, consequently, the greatest common divisor of \(\delta'\varepsilon\) and \(\gamma\) is \(\varepsilon\). If in particular we take \(\gamma'=1\), we will have \(\delta'=0\) and
\[\sum E=1.\]
If we now put together all the \(\sum E\) for the number \(\gamma\) and for \emph{all} its divisors, including one, we get
\[\sum\sum E=\sum e^{\frac{2i\pi j}{\gamma}\delta},\]
where this time \(\delta\) runs through all the integer values that are incongruent for the modulus \(\gamma\), whether or not they are relatively prime to \(\gamma\).

This expression is zero unless \(j\) is divisible by \(\gamma\). So when we calculate the coefficient
\[\mu_j J(m,0)\sum\nolimits_{\gamma}\left[\sum E\right],\]
we need only give \(\gamma\) the values that divide \(j\) \emph{and are finite in number.} This coefficient will therefore be a constant \emph{that is not transcendental.}

This explains the difference between \(\psi(0)\) and the other \(\psi(p)\). For the first, the still undetermined constants we have been discussing in the preceding sections are not transcendental, and we can finish determining them, as is easy to do by the theory of elliptic functions. For the other \(\psi(p)\), these constants really are transcendental, and we can go no further.

That is what can be said about summing the series
\[\psi(p)=\sum\frac{1}{(\gamma z+\delta)^{2m}}e^{-2pi\pi\frac{\alpha z+\beta}{\gamma z+\delta}}\]
and about their relations to thetafuchsian series of the various kinds. I have confined myself to modular functions, but it is easy to see to which classes of Fuchsian functions each of the results can be extended.

\selectlanguage{english}\frenchspacing
\UnitStart{7}{No. 7}{7. A theorem of geometry (1912)}
\Source{\emph{Rend.\ Circ.\ Mat.\ Palermo} 33 (1912), pp.~375--407}
\PaperTitle{\NFolio{PO12}{499}On a Theorem of Geometry}
\Center{\emph{Rendiconti del Circolo matematico di Palermo}, vol. 33, pp. 375--407 (1912).}
\Head{\SecKey{7-s1}\HeadMark{7-h2263}{§ 1. Introduction}§ 1. Introduction.}
I have never presented to the public a piece of work so unfinished; so I think I should explain in a few words what led me to publish it, and first what led me to undertake it. I proved long ago that the problem of three bodies has periodic solutions. The result still left something to be desired, however; for although the existence of each kind of solution was established for small values of the masses, it was not clear what would happen for larger values, which of these solutions would survive, and in what order they would disappear. Thinking about this question, I satisfied myself that the answer must depend on whether a certain theorem of geometry was true or false. Its statement is very simple, at least in the case of the restricted problem and of problems in dynamics with only two degrees of freedom.

So I was led to ask whether this theorem was true or false, but I ran into difficulties I had not expected. I had to consider a great many special cases separately; but there are too many possible cases for me to have been able to study them all. I found the theorem to be true in every case I dealt with. For two years I tried in vain either to find a general proof or to discover an example where the theorem failed.

My conviction that it is always true grew stronger from day to day, but I was still unable to put it on a firm footing.

\NFolio{PO12}{500}It might seem that under these circumstances I ought to publish nothing until I have settled the question; but after many months of fruitless effort, it seemed to me that the wisest thing was to let the problem ripen while I gave it a rest for a few years. That would be all very well if I were sure I could take it up again one day; but at my age I cannot answer for that. On the other hand, the subject is too important (and I will try to make its importance clear later on), and the results I have already reached are too substantial, for me to resign myself to letting them come to nothing for good. I may hope that mathematicians who take an interest in this problem, and who will no doubt be more fortunate than I, can make something of these results and use them to find the path they should take.

I think these considerations are enough to justify my decision.

\Head{\SecKey{7-s2}\HeadMark{7-h2269}{§ 2. Statement of the Theorem}§ 2. Statement of the Theorem.}
I denote the polar coordinates of a point by \(x\) and \(y\), and I consider a circular annulus between two bounding circles, the outer one \(x=a\) and the inner one \(x=b\). I consider a one-to-one point transformation \(T\) of this annulus onto itself. I denote the coordinates of the point \(M\) by \(x\) and \(y\), and those of its image by \(X\) and \(Y\), and I make the following two assumptions:

\emph{First condition.} --- Since \(T\) maps the annulus onto itself, it will map each of the two bounding circles \(x=a\) and \(x=b\) onto itself, so that \(X=x\) when \(x=a\) or \(x=b\); but we will have \(Y<y\) on \(x=a\) and \(Y>y\) on \(x=b\), or the other way around. That is, the transformation turns each of the bounding circles on itself, all the points of \emph{each} circle moving \emph{in the same direction}, though in general by unequal amounts, but in such a way that the \emph{two} circles turn \emph{in opposite directions}. It might seem that this statement makes no sense, since \(y\) and \(Y\) are defined only up to a multiple of \(2\pi\); but if, by an arbitrary convention, we fix the exact value of \(Y-y\) at any one point of the annulus, the value of \(Y-y\) will be completely determined \emph{by continuity} at every point of the annulus.

\emph{Second condition.} --- The transformation preserves areas, or, more generally, \NFolio{PO12}{501}it admits a positive integral invariant; that is, there is a positive function \(f(x, y)\) such that
\[\iint f(x, y) dx dy=\iint f(X, Y) dX dY,\]
the two integrals being taken over an arbitrary region and its image.

\emph{If these two conditions are met, I say that there will always be two points inside the annulus that are left unchanged by the transformation.}

As a rule I will assume, for simplicity, that the transformation is analytic; but there is nothing essential about this.

One might be tempted to try a proof along the following lines. It will be enough to explain it in the simple case where \(f(x, y)=1\). Then \(X\) and \(Y\), viewed as functions of \(x\) and \(y\), must satisfy the partial differential equation
\[\frac{\partial X}{\partial x}\frac{\partial Y}{\partial y}-\frac{\partial X}{\partial y}\frac{\partial Y}{\partial x}=1,\]
which means that
\[dZ=(X-x) dy-dX(Y-y)\]
is an exact differential.

It is easy to see that \(Z\) is a single-valued function of \(x\) and \(y\), periodic in \(y\); it must have a maximum and a minimum, neither of which can be attained on the bounding circles. So if \(x\) and \(y\) were single-valued functions of \(X\) and \(y\), the maximum could be attained only for
\[X=x,\quad Y=y,\]
and we could conclude that there are two points inside the annulus such that \(X=x\), \(Y=y\); that is, two invariant points. But this is not always the case, and the maximum could also occur at points such that
\[\frac{\partial X}{\partial x}=\left[(X-x)-(Y-y)\frac{\partial X}{\partial y}\right]=0.\]
That is why the proof applies only to infinitesimal transformations.

The theorem can be stated in another form, entirely equivalent to the first, but in a sense its reverse. Suppose the transformation \NFolio{PO12}{502}\(T\) still meets the first condition stated above, \emph{but not the second}; instead, it will meet a

\emph{Third condition. --- There is no invariant point anywhere in the annulus.}

\emph{I say that if this is so, the transformation} \(T\) \emph{cannot} meet the \Name{second condition}, that is, \emph{admit a positive integral invariant.}

It is clear that the two statements are equivalent. If no transformation satisfying conditions \textbf{1} and \textbf{3} can satisfy condition \textbf{2}, then no transformation satisfying conditions \textbf{1} and \textbf{2} can satisfy condition \textbf{3}. It will therefore have at least one invariant point, and consequently at least two, since \emph{Analysis situs} (and Kronecker's theorem in particular) shows us at once that it must have an even number of them.

To show now that the second condition cannot hold when the first and third do, I will try to show that we can construct a closed contour \(C\) with the following properties: 1° It surrounds the inner bounding circle \(x=b\), so that as we go around it, \(y\) varies from \(0\) to \(2\pi\); 2° It does not intersect its image \(C'\), so it lies either wholly inside or wholly outside it. If this is so, the annular region between \(C\) and \(x=b\) maps to the region between \(C'\) and \(x=b\).

Now one of these regions is part of the other. If, for example, \(C'\) lies wholly outside \(C\), the region between \(C'\) and \(x=b\) consists of the region between \(C'\) and \(C\), plus the region between \(C\) and \(x=b\). The transformation cannot, then, preserve areas; nor can it admit a positive integral invariant.

In the attempts at proof that follow I will usually take the theorem in its second form. So I will consider transformations satisfying conditions \textbf{1} and \textbf{3}, classify them, and try to construct for each class the contour \(C\) defined above. In the applications, on the other hand, it will be more convenient to use the first form of the theorem.

\Head{\SecKey{7-s3}\HeadMark{7-h2284}{§ 3. Applications of the Theorem}§ 3. Applications of the Theorem.}
If the theorem could be established, several generalizations would follow at once.

\NFolio{PO12}{503}First suppose, then, that the inner bounding circle \(x=b\) shrinks to a point; our circular annulus will reduce to a disk. If we then always have \(Y>y\) on the outer circle \(x=a\) and \(Y<y\) near the center, or the other way around, and if the transformation also admits an integral invariant, there will be at least two points inside the disk left unchanged by the transformation. In the second place, we can apply the same principles to any power \(T^{n}\) of the transformation \(T\).

Let us now see how this can be applied to problems in dynamics with two degrees of freedom. To keep the exposition simple, I will look in particular at the simplest of these problems, that of geodesics on a convex surface. I have written a paper on this subject\Fn{\emph{Sur les lignes géométriques des surfaces convexes} (\emph{Trans. Amer. Math. Soc.}, vol. 6, 1905, pp. 237--274).}. We must first find a suitable geometric representation for what we are studying. Let us define what we will call an \emph{element}, and try to assign a point of space to each of these elements. An element will consist of a geodesic and a point on it; the same geodesic curve must count as two distinct geodesics according as it is traversed in one direction or the other. To each element there corresponds a trihedron defined as follows: first we take the normal to the surface at the point in question, drawn toward the outside; next the tangent to the geodesic, in the direction in which it is to be traversed; and finally a perpendicular to both of these lines, also drawn in a definite direction. Then we translate this right-angled trihedron so that its vertex comes to the origin. To every right-angled trihedron with its vertex at the origin there corresponds one and only one \emph{element}. To begin with, since the surface is convex, there are only two points where the tangent plane is perpendicular to the first edge of the trihedron; at only one of these points is the \emph{outward} normal parallel to this edge and \emph{pointing in the same direction}.

Next, through this point there passes one and only one geodesic whose tangent is parallel to the second edge of the trihedron; the direction in which this geodesic is traversed is also determined.

With this in place, each trihedron will be given by the quaternion
\[\lambda, \mu, \nu, \rho (\lambda^{2}+\mu^{2}+\nu^{2}+\rho^{2}=1),\]
which specifies the rotation needed to bring the trihedron from an initial position, \NFolio{PO12}{504}fixed once and for all, to its present position. Then the cosine of half the angle of this rotation is \(\lambda\), and the sine is \(\sqrt{\mu^{2}+\nu^{2}+\rho^{2}}\); the direction cosines of the axis of rotation are proportional to \(\mu\), \(\nu\), \(\rho\).

We should note, however, that the two quaternions \(\lambda\), \(\mu\), \(\nu\), \(\rho\) and \(-\lambda\), \(-\mu\), \(-\nu\), \(-\rho\) represent the same rotation, and consequently the same trihedron and the same \emph{element}.

We then set
\[\begin{aligned}\lambda&=\frac{1-\xi^{2}-\eta^{2}-\zeta^{2}}{1+\xi^{2}+\eta^{2}+\zeta^{2}},&\quad \mu&=\frac{2\xi}{1+\xi^{2}+\eta^{2}+\zeta^{2}},\\ \nu&=\frac{2\eta}{1+\xi^{2}+\eta^{2}+\zeta^{2}},&\quad \rho&=\frac{2\zeta}{1+\xi^{2}+\eta^{2}+\zeta^{2}}\end{aligned}\]
and represent our element by the point of space whose rectangular coordinates are \(\xi\), \(\eta\), \(\zeta\). To each point of space corresponds one and only one element; to each element correspond \emph{two} points of space, either of which can be obtained from the other by an inversion with pole at the origin and power \(-1\).

A geodesic, made up of infinitely many such elements, will be represented in this space by a curve. Through every point of this space there passes one and only one of these curves, and the direction in which the curve is to be traversed is also determined. I will call them the curves \(C\).

For the sphere, the geodesics are great circles, and the curves \(C\) form a family of circles whose planes pass through the origin and with respect to which the origin has power \(-1\). No two of these circles \(C\) can meet, and they are always \emph{linked}. In the general case, to every periodic solution of the problem, that is, to every closed geodesic, there will correspond a closed curve \(C\).

For my second example I will take the special case of the problem of three bodies known as the \emph{restricted problem}. We will refer the system of three bodies to rotating axes, as one usually does, and write Jacobi's integral (or the vis viva integral for the relative motion) in the form
\[J=c,\]
where \(c\) is a constant and \(J\) a function of our four variables, namely \(x\) and \(y\), the coordinates of the perturbed body, and \(x'\) and \(y'\), the components of its velocity. If we take \(c\) as a given constant, only three of these variables are independent.

\NFolio{PO12}{505}We can write
\[J=\frac{x'^{2}+y'^{2}}{2}+H,\]
where \(H\) depends only on \(x\) and \(y\). Under these conditions we have
\[H<c.\]

This inequality defines a region in the plane, and in certain cases, to which we will restrict ourselves, this region \(\beta\) is bounded by a closed curve \(\alpha\). At each point of the region \(\beta\), Jacobi's equation determines the magnitude of the velocity, but its direction remains arbitrary; at each point of the curve \(\alpha\), the velocity is zero, so its direction does not matter. Thus to each point of \(\beta\) there correspond infinitely many \emph{elements}, and to each point of \(\alpha\) just one element; this is what led us to the following geometric representation:

We can put the region \(\beta\) in point-for-point correspondence with the interior of a circle \(\beta'\), and the curve \(\alpha\) with its circumference \(\alpha'\). Now imagine a circle \(\gamma\) whose plane is perpendicular to that of the circle \(\beta'\) and with respect to which the center of \(\beta'\) has power equal to the square of the radius of \(\beta'\). It will cut the plane of \(\beta'\) in two points, one inside and the other outside the circle \(\alpha'\); let \(M\) be the first of these points and let \(x\), \(y\) be the corresponding point of the region \(\beta\). We will then represent the various \emph{elements} by a point of space as follows: as the representative point traces the circle \(\gamma\), \(x\) and \(y\) will keep their constant values, those corresponding to the point \(M\); and the angle \(\operatorname{arc\,tg}\frac{y'}{x'}\) that defines the direction of the velocity will vary from \(0\) to \(2\pi\). So to each point of \(\beta\) there correspond infinitely many elements, represented by the various points of a circle \(\gamma\). When the point \(M\) is on \(\alpha'\) and consequently the corresponding point on \(\alpha\), the circle \(\gamma\) shrinks to a point, which is indeed as it should be, since to each point of \(\alpha\) there corresponds just one element.

So each element corresponds to one and only one point of space, and conversely.

A trajectory will be represented by a space curve \(C\), and through every point of space there passes one and only one such curve. The direction in which this curve is to be traversed is also determined. The closed curves \(C\) represent the periodic solutions.

Now imagine, in either of the preceding examples, a \NFolio{PO12}{506}closed curve \(C_{0}\) representing a periodic solution, and a region \(A\) bounded by this curve.

We will suppose that this region \(A\) is simply connected and does not intersect itself, and further that it is \emph{without contact}, that is, that at no point of this region does a curve \(C\) touch the curved surface of which the region is a part.

Now let \(P\) be any point of \(A\); through it there passes one and only one curve \(C\). Let us follow the curve until it meets \(A\) again at \(P'\); the point \(P'\) may be called \emph{the consequent of} \(P\). The transformation \(T\) that takes a point to its consequent is a point transformation of the region \(A\) into itself. It is important to note that the point \(P'\) varies continuously when \(P\) varies continuously. Indeed, one might imagine that the variation is discontinuous in one of the following circumstances:

1° If, looking at the successive points \(P\), \(P'\), \(P''\), \(P'''\), \(\ldots\) where \(C\) intersects \(A\), we saw \(P'\) and \(P''\) at some instant come together and then become complex, so that from then on the first point where \(C\) intersects \(A\) would be \(P'''\) and no longer \(P'\);

2° If, on the other hand, two new intersection points \(P_{1}\) and \(P_{2}\) were to appear at some instant, so that from then on the first intersection of \(C\) with \(A\) would be \(P_{1}\) and no longer \(P'\);

3° If at some instant \(P'\) were to leave the region \(A\), so that the first intersection would now be \(P''\) and no longer \(P'\); or if, conversely, a new intersection point \(P_{1}\) were to enter the region \(A\) and come between \(P\) and \(P'\).

Here none of these circumstances can occur, the first two because the curve \(C\) cannot become tangent to \(A\), which is \emph{without contact}; the third because no curve \(C\) other than \(C_{0}\) can ever pass through a point of \(C_{0}\), the curve that bounds \(A\).

If the point \(P\) coincides with its first consequent \(P'\) or with any one of its successive consequents, the curve \(C\) is closed and the solution is periodic. Note, moreover, that the transformation \(T\) admits a positive integral invariant, by principles I have set out elsewhere\Fn{\emph{Les méthodes nouvelles de la Mécanique céleste}: Volume I (1892), \emph{Solutions périodiques Non-existence des intégrales uniformes. Solutions asymptotiques}; Volume II (1893), \emph{Méthodes} \emph{de Newcomb, Gyldén, Lindstedt et Bohlin}; Volume III and last (1899), \emph{Invariants intégraux. Solutions périodiques du deuxième genre. Solutions doublement asymptotiques}, Paris, Gauthier-Villars.}.

\NFolio{PO12}{507}We must now bring in characteristic exponents and the stability of periodic solutions. We know that every periodic solution has two equal and opposite characteristic exponents [\emph{loc. cit.} (\({}^{2}\)), vol. I, Chap. IV; \emph{loc. cit.} (\({}^{1}\)), p. 61]. If the periodic solution is stable, these two exponents are complex conjugates.

In that case we can introduce the notion of the reduced argument [\emph{loc. cit.} (\({}^{1}\)), p. 62; \emph{loc. cit.} (\({}^{2}\)), vol. III, No. \textbf{347}] and that of kinetic foci, which will tell us how the point \(P'\) varies when the point \(P\) is very close to the bounding curve \(C_{0}\). What, then, is a kinetic focus? Consider a curve \(C_{1}\) differing very little from \(C_{0}\), representing a trajectory or a geodesic that differs very little from the one represented by \(C_{0}\). Let \(G_{0}\) and \(G_{1}\) be the two geodesics in one case and the two trajectories in the other, represented by \(C_{0}\) and \(C_{1}\) respectively.

To write the equation of the curve \(C_{1}\), we will choose a particular system of coordinates \(u\), \(v\), \(w\) so that: 1° the coordinates of a point on the trajectory or geodesic in question depend only on \(u\) and \(v\), whereas the direction of the tangent depends on \(u\), \(v\), and \(w\) together; 2° the equations of the curve \(C_{0}\) are \(v=w=0\) and \(u\) ranges from \(0\) to \(2\pi\) as we go around the closed curve \(C_{0}\). With this choice, we will see [\emph{loc. cit.} (\({}^{1}\)), (\({}^{2}\))] that if the curve \(C_{0}\) corresponds to a \emph{stable} trajectory, the equations of the curve \(C_{1}\), which differs very little from \(C_{0}\), can be written
\[\frac{v}{a}=\rho\sin(\theta+h),\quad \frac{w}{a}=\rho_{1}\sin(\theta+h)+\rho_{2}\cos(\theta+h),\]
where \(a\) and \(h\) are constants of integration, the first very small; \(\rho\), \(\rho_{1}\), \(\rho_{2}\) are periodic functions of \(u\); and \(\theta\) is a function of \(u\) that is \emph{always increasing} and whose derivative is periodic. We can write
\[\theta=\alpha u+\varphi(u),\]
where \(\varphi(u)\) is periodic; and then \(i\alpha\) will represent what is called the characteristic exponent.

We find the intersections of \(G_{1}\) with \(G_{0}\) by setting \(v\) equal to zero, which gives
\[\theta+h=K\pi,\]
\NFolio{PO12}{508}where \(K\) is an integer. If \(M\) is a point of intersection of \(G_{0}\) with \(G_{1}\), and \(M'\) the next point of intersection, \(M'\) is called the first kinetic focus of \(M\), and then, if \(\theta\) and \(\theta'\) are the corresponding values of \(\theta\), we have
\[\theta'-\theta=\pi.\]

Let us now write the equation of our region \(A\) in the form
\[F(u, v, w)=0.\]
If we expand the left-hand side in powers of \(v\) and \(w\), the term of degree zero will vanish, since the region \(A\) passes through the curve \(C_{0}\). We can neglect the terms above first order, since we need only give \(v\) and \(w\) very small values, and what remains is
\[gv+g_{1}w=0,\]
where \(g\) and \(g_{1}\) are periodic functions of \(u\). If we replace \(v\) and \(w\) by their values, we get
\[p\sin(\theta+h)+p_{1}\cos(\theta+h)=0,\]
where \(p\) and \(p_{1}\) are new periodic functions of \(u\). If we put
\[\frac{p_{1}}{p}=\operatorname{tg}\lambda,\]
then \(\lambda\) will be a function of \(u\) whose derivative is periodic and which can differ from a periodic function of \(u\) only by a multiple of \(u\), which I call \(mu\). Our equation then becomes
\[\sin(\theta+\lambda+h)=0.\]

So we find the successive intersections of \(C_{1}\) with \(A\) by setting this sine equal to zero; the argument of the sine must be a multiple of \(\pi\). But we must remember that the region \(A\) is \emph{bounded} by \(C_{0}\) and does not extend beyond the curve. So only the even multiples will do, and we must write
\[\theta+\lambda+h=2k\pi.\]

Now if \(P\) and \(P'\) are two consecutive intersections, and if \(\theta\), \(\lambda\) and \(\theta'\), \(\lambda'\) are the corresponding pairs of values of \(\theta\) and \(\lambda\), we have
\[(\theta'+\lambda')-(\theta+\lambda)=2\pi.\]

It is important to note that \(\theta+\lambda\) is a steadily increasing function of \(u\). Indeed, for very small \(v\) and \(w\) we can write
\[F(u, v, w)=R\sin(\theta+\lambda+h),\]
\NFolio{PO12}{509}where \(R=\sqrt{p^{2}+p_{1}^{2}}\) is a periodic function of \(u\). We then find the intersections of \(C_{1}\) with \(A\) by setting \(F\) equal to zero, and the \emph{contacts} of \(C_{1}\) with \(A\) by setting
\[F=F'=0,\]
with \(F'\) the derivative of \(F\) with respect to \(u\); this gives
\[\begin{aligned}F&=R\sin(\theta+\lambda+h)=0,\\ F'&=R'\sin(\theta+\lambda+h)+R(\theta'+\lambda')\cos(\theta+\lambda+h)=0.\end{aligned}\]

If we had \(\theta'+\lambda'=0\), we could take \(h=-\theta-\lambda\) and the conditions would be met. Now this is impossible, because the region \(A\) is assumed to be \emph{without contact}. So the derivative of \(\theta+\lambda\) cannot vanish, and \(\theta+\lambda\) always varies in the same direction: we can always arrange that it increases.

The function \(\frac{\theta+\lambda}{\alpha+m}\) can be called \emph{the reduced argument}, if we generalize the notion a little. The quantity \(\alpha+m\) differs from \(\alpha\) only by the integer
\[m=\frac{\lambda(u+2\pi)-\lambda(u)}{2\pi},\]
which happens to be zero in the two examples we have chosen. The reduced argument increases by \(2\pi\) as we go around \(C_{0}\), and because it is an increasing function of \(u\), we can use it to specify the position of a point on \(C_{0}\); when \(P\) is very close to \(C_{0}\), the reduced argument of \(P\) and that of its image \(P'\) differ by \(\frac{2\pi}{\alpha+m}\).

This being so, we can identify the region \(A\) with a disk from the point of view of \emph{Analysis situs}. We can therefore specify the position of a point in this region by a system of coordinates \(x\) and \(y\) analogous to polar coordinates, so that the equation of the curve \(C_{0}\) is
\[x=a\]
and on this curve \(y\) equals the reduced argument. Our transformation \(T\) therefore preserves the curve \(x=a\), and is such that
\[Y-y=\frac{2\pi}{\alpha+m}=\text{const.}\]

Kronecker's theorem then tells us that inside \(A\) there is an \emph{odd} number of points left unchanged by the transformation; to each of these points there corresponds a periodic trajectory, and at least one of these trajectories is stable.

\NFolio{PO12}{510}Let \(P_{0}\) be the corresponding point; we can choose our coordinate system so that this point is the pole
\[x=0.\]

The transformation \(T\) then preserves not only the circle \(x=a\) but also the inner bounding circle \(x=0\), which has shrunk to a point.

Let \(C_{0}'\) be the closed curve \(C\) that passes through \(P_{0}\); let us introduce a coordinate system \(u'\), \(v'\), \(w'\) that is to \(C_{0}'\) what the system \(u\), \(v\), \(w\) is to \(C_{0}\). We will suppose, in addition, that in this system the equation of \(A\) is \(u'=0\). We can do this, but only if we give up the first assumption we made about \(u\), \(v\), \(w\) (namely that varying \(w\) while keeping \(u\) and \(v\) constant leaves the point on the geodesic or trajectory unchanged and changes only the direction of the tangent). In fact, this assumption plays no essential role; we made it only to make it easier to state the definition of kinetic foci. With this choice, the equations of a curve \(C\) near \(C_{0}'\) will be
\[\frac{v'}{a'}=\rho'\sin(\theta'+h'),\quad \frac{w'}{a'}=\rho_{1}'\sin(\theta'+h')+\rho_{2}'\cos(\theta'+h'),\]
and we will have
\[\theta'=\beta u'+\varphi'(u'),\]
where \(\varphi'\) is periodic; \(i\beta\) is the characteristic exponent, so when \(u'\) increases by \(2\pi\), \(\theta'\) increases by \(2\beta\pi\). We can choose our coordinates \(x\), \(y\) so that, to a close approximation in the neighborhood of \(P_{0}\), that is, for very small \(x\), we have
\[\frac{v'}{x}=\rho'\sin y,\quad \frac{w'}{x}=\rho_{1}'\sin y+\rho_{2}'\cos y,\]
giving the functions \(\rho'\), \(\rho_{1}'\), \(\rho_{2}'\) their values at \(u'=0\).

Then, when \(u'\) increases by \(2\pi\), that is, when we go from the point \(P\) to the point \(P'\), \(y=\theta'+h'\) will increase by \(2\beta\pi\), or rather (since \(y\) is determined only up to a multiple of \(2\pi\)) will change to \(y+2\pi(\beta+n)\), where \(n\) is an integer; we will therefore have
\[Y-y=2\pi(\beta+n).\]

At first the integer \(n\) seems arbitrary, whereas \(m\) was not; but if we go over the whole region \(A\), the difference \(Y-y\) will have to vary continuously, and that determines \(n\).

\NFolio{PO12}{511}Now consider the transformation \(T^{p}\), the \(p\)th power of \(T\). This transformation will preserve \(x=a\) and \(x=0\), and \emph{it will admit}, like \(T\), \emph{a positive integral invariant}, by the principles I set out in my book [\emph{loc. cit.} (\({}^{2}\))]; on the other hand it will give us, on \(x=a\),
\[Y-y=2\pi\frac{p}{\alpha+m}\]
and on \(x=0\),
\[Y-y=2\pi p(\beta+n).\]

It will not differ essentially from the one we get by changing \(Y\) to \(Y+2q\pi\), where \(q\) is an integer, since \(Y\) is determined only up to a multiple of \(2\pi\). For this new transformation we will have, on \(x=a\),
\[Y-y=2\pi\left(\frac{p}{\alpha+m}+q\right)\]
and on \(x=0\),
\[Y-y=2\pi[p(\beta+n)+q].\]

Unless
\[(\beta+n)(\alpha+m)=1,\]
we can find infinitely many pairs of integers \(p\) and \(q\) such that
\[\left(\frac{p}{\alpha+m}+q\right)[p(\beta+n)+q]<0,\]
that is,
\[\frac{1}{\alpha+m}>-\frac{q}{p}>\beta+n\]
or
\[\frac{1}{\alpha+m}<-\frac{q}{p}<\beta+n.\]

The theorem will therefore apply, and there will be at least two points left unchanged by our transformation. These two points will give us as many periodic solutions.

Since \(p\) and \(q\) can take infinitely many values, this gives us \emph{infinitely many periodic solutions} (which until now had been proved only for small values of the masses).

Suppose that for certain values of the data of the problem we have constructed the curves \(C_{0}\) and \(C_{0}'\) and the region \(A\). Now let the data of the problem vary. \(C_{0}\) will vary continuously; we will also be able to vary \(A\) continuously while keeping its essential properties, in particular that of being without contact. In this respect we will \NFolio{PO12}{512}never be held up as long as \(C_{0}\) exists. So as long as \(C_{0}\) and \(C_{0}'\) exist, everything we have said will still hold. The periodic solutions corresponding to the pair of integers \(p\), \(q\) can all disappear only by merging with \(C_{0}\) or \(C_{0}'\), which happens for
\[-\frac{q}{p}=\frac{1}{\alpha+m}\text{ or }\beta+n.\]

This tells us something about how these periodic solutions are related to one another, and it would apply just as well to the study of periodic solutions of the second kind.

I also catch a glimpse, though much more dimly, of how we might use this to show that the periodic solutions are everywhere dense.

Let us see what happens in the two special examples we mentioned at the outset, starting with the geodesics. Suppose the surface differs very little from a sphere; we have seen that the closed geodesics without double points [\emph{loc. cit.} (\({}^{1}\)), p. 53] correspond to the maxima, minima, and minimaxes of a certain quantity, which is nothing other than the length of an ``astronomical great circle.''

These maxima and so on are \(4n+2\) in number, where \(n\) is an integer; but if we did not count as distinct two geodesics that are otherwise identical but are traversed in opposite directions, this would give us only an odd number \(2n+1\) of geodesics. That is what I did in the paper cited (\({}^{1}\)). Here, on the other hand, two geodesics that differ only in the direction of traversal give us two different curves \(C\). So the number of closed curves \(C\) in this class is even; they all cut \(A\) at one point except for \(C_{0}\), which bounds \(A\). Hence the number of curves \(C\) that cut \(A\) is odd, as it should be. If we wish, we can choose \(C_{0}'\) so that \(C_{0}\) and \(C_{0}'\) correspond to two geodesics differing only in the direction in which they are traversed.

If the surface \(S\) is just a sphere, the curve \(C_{0}\) is a circle, and we can take \(A\) to be the plane region bounded by this circle.

For the restricted problem, let us start with the case where the perturbing mass is zero. There will then be two circular orbits for the perturbed body compatible with Jacobi's equation (\emph{see} above). These are the two orbits that will correspond to \(C_{0}\) and \(C_{0}'\).

\NFolio{PO12}{513}\Head{\SecKey{7-s4}\HeadMark{7-h2337}{§ 4. Definitions and Notation}§ 4. Definitions and Notation.}
After explaining what use we could make of the theorem if it were true, I must give the reasons that lead me to believe it is true. I will take the theorem in its second form, then; that is, I will suppose that the transformation \(T\) leaves no point fixed and set out to establish that it can have no integral invariant.

For convenience I will use two ways of representing things. Sometimes I will use the circular annulus itself, so that \(x\) and \(y\) will be polar coordinates; this is what I will call the \emph{circular image}. At other times I will treat \(x\) and \(y\) as \emph{rectangular} coordinates, taking, contrary to custom, the \(x\)-axis to be vertical and the \(y\)-axis horizontal; this is what I will call the \emph{rectified image}. It is easy to pass from one image to the other: the curves \(x=\text{const.}\) are circles in one and horizontal lines in the other; the curves \(y=\text{const.}\) are rays from the center in one and vertical lines in the other.

It is important to note, however, that to one point in the circular image there correspond infinitely many points in the rectified image (\(x\), \(y\); \(x\), \(y+2\pi\); \(x\), \(y+4\pi\); \(\ldots\)).

We are thus led to distinguish curves closed \emph{in the broad sense} and \emph{in the narrow sense}. The former are closed in the circular image but not in the rectified image; the latter are closed in both images.

The transformation \(T\) will always be assumed to be a one-to-one correspondence. The point \(M\) will have coordinates \(x\) and \(y\), and its image \(M'\) will have coordinates \(X\) and \(Y\); its image under the inverse transformation \(T^{-1}\) will have coordinates \((X)\) and \((Y)\).

The two circles bounding our circular annulus are
\[x=X=a,\quad x=X=b,\]
the first outer and the second inner; both are preserved by the transformation.

The curves of particular interest that we will consider are the following:

1. The circles (or horizontal lines) \(x=c\);

2. The curves \(X=c\), whose images are the curves \(x=c\) and which, like them, must be closed curves in the broad sense;

3. The curves \(X=x\), with two such curves counted as distinct, \NFolio{PO12}{514}although they have the same equation, if we cannot pass from one to the other along a continuous path satisfying that same equation;

4. Their images \((X)=x\).

If we consider the three curves \(X=x\), \(X=c\), \(x=c\), every point belonging to two of them belongs to the third, and if two of them are tangent there, the third is tangent to them as well.

There can be no point on a curve \(X=x\) where \(Y=y\); for this point, where we would have \(X=x\), \(Y=y\), would be a fixed point of \(T\), and we have assumed that there are none. So \(Y-y\) keeps the same sign all along any one curve \(X=x\), which leads me to distinguish two kinds of curves \(X=x\): \emph{positive} and \emph{negative} curves, according as \(Y-y\) itself is positive or negative. By hypothesis \(Y-y\) is always positive on one of the boundary circles and negative on the other. All the curves \(X=x\) that end on one of these circles are therefore positive, all those that end on the other are negative, and no curve \(X=x\) can go from one circle to the other.

The curves \(X=x\) thus fall into three categories:

1. Open curves with both endpoints on the same boundary circle;

2. Curves closed in the broad sense;

3. Curves closed in the narrow sense.

We make no essential restriction on generality by assuming that none of these curves has a double point.

Consider the rectified image, and on it the points where the tangent to a curve \(X=x\) is horizontal. These points will be called \emph{bottoms} or \emph{summits} according as the altitude (measured by the coordinate \(x\)) is a minimum or a maximum there. The part of a curve \(X=x\) between a consecutive bottom and summit, and on which there is consequently neither another bottom nor another summit, will be called a \emph{branch} of the curve \(X=x\), and I will always use the word branch in this special sense.

With \(M\) a point of \(X=x\), its image \(M'\) will be at the same altitude (that is precisely what the equation \(X=x\) expresses) and will lie on the image curve \((X)=x\). This has the following consequences: 1. every bottom or summit of \(X=x\) will map to a bottom or summit of \((X)=x\) at \NFolio{PO12}{515}the same altitude; 2. any branch of \(X=x\) traversed upward, for example, will map to a branch of \((X)=x\) traversed upward.

If a branch of \(X=x\) is positive, its image \((X)=x\) cannot cross it and will lie entirely to its right (still in the rectified image); it too may be called positive. It would instead lie entirely to the left if the curve \(X=x\) were negative.

\Head{\SecKey{7-s5}\HeadMark{7-h2359}{§ 5. Intersection of Two Closed Curves}§ 5. Intersection of Two Closed Curves.}
Consider the circle \(x=c\) and its inverse image \(X=c\), which is also a curve closed in the broad sense. These two curves will have an even number \(m\) of points of intersection in the circular image, but these points will be represented by infinitely many points in the rectified image. Let us begin by numbering these points of intersection as we follow the curve \(X=c\) in the direction of increasing \(Y\). If we then follow \(x=c\) in the direction of increasing \(y\), we will meet all these points of intersection, but generally in a different order. When they come in precisely the order in which we numbered them, we will say that the distribution is \emph{normal}.

We said that the number \(m\) of genuinely distinct points of intersection is always even. As we follow \(x=c\) from \(y=y_{0}\) to \(y=y_{0}+2\pi\), we will meet in succession the points numbered
\[\EqKey{en-eq-2361-1}\alpha_{1},\quad \alpha_{2},\quad \ldots,\quad \alpha_{m}.\tag{1}\]
Sequence \Go{en-eq-2361-1}{(1)} specifies how the points of intersection are distributed; it can obviously be replaced by the following sequence:
\[\alpha_{1}+m,\quad \alpha_{2}+m,\quad \ldots,\quad \alpha_{m}+m,\]
whose entries are the numbers of the points we would meet if we followed \(x=c\) from \(y=y_{0}+2\pi\) to \(y=y_{0}+4\pi\). If the distribution is normal, the numbers in sequence \Go{en-eq-2361-1}{(1)} are \(m\) consecutive integers. In every case, these numbers will be alternately even and odd.

An arc of \(X=c\) between two of these points of intersection will be called \emph{elementary} if, with both its endpoints on \(x=c\), it does not cross \(x=c\). The elementary arcs will be \emph{exterior} or \emph{interior} according as they lie outside or inside the circle \(x=c\) in the circular image. We can assume that \emph{the two endpoints of an exterior elementary arc} \NFolio{PO12}{516}\emph{are always numbered \(2n-1\) and \(2n\)}, and that the endpoints of an interior elementary arc are always numbered \(2n\) and \(2n+1\).

An elementary arc is \emph{direct} if its higher-numbered endpoint is to the right of its other endpoint in the rectified image, and \emph{inverse} otherwise. In other words, if the arc is direct, \(Y\) and \(y\) change in the same direction from one endpoint to the other.

The curve \(X=c\), being the inverse image of a curve \(x=c\) with no double point, has no double point either. It follows that two of its elementary arcs cannot cross, which we can put as follows: if \(A\), \(B\) and \(C\), \(D\) are the endpoints of two exterior elementary arcs (or of two interior elementary arcs), the two segments \(AB\) and \(CD\) (taken on the horizontal line \(x=c\) in the rectified image) cannot \emph{interlace}; that is, \(C\) and \(D\) are either both inside or both outside the interval \(AB\).

This condition can also be stated another way. Consider sequence \Go{en-eq-2361-1}{(1)} and complete it by appending the number \(\alpha_{1}+m\) to form a sort of closed cycle (recall that the points numbered \(\alpha_{1}\) and \(\alpha_{1}+m\) are identical, if not in the rectified image, then at least in the circular image). In the sequence completed in this way I can pick out \(\frac{m}{2}\) pairs of consecutive numbers, the first odd and the second even. Then, if we take any two of these pairs, the two numbers in one pair must \emph{both} lie between the two numbers in the other, or \emph{neither} may do so. (One of these pairs cannot, for example, be 14 and the other 52.) Our sequence also contains \(\frac{m}{2}\) pairs of consecutive numbers, the first even and the second odd. The same condition must also hold for any two of these pairs.

There, then, are two statements of the necessary and sufficient condition for sequence \Go{en-eq-2361-1}{(1)} to be \emph{possible}. The two statements are equivalent; they also apply to the intersection of any two closed curves with no double points. In the first statement we consider the two closed curves (in the broad sense) \(X=c\) and \(x=c\) and suppose that \(X=c\) is broken up into elementary arcs; in the second, we exchange the roles of the two curves, and it is \(x=c\) that we break up into elementary arcs.

Consider two exterior elementary arcs \(AB\) and \(CD\). If both \NFolio{PO12}{517}endpoints \(C\) and \(D\) lie on the segment \(AB\) of the horizontal line \(x=c\) in the rectified image, so that the arc \(CD\) lies entirely in the region bounded by the arc \(AB\) and its chord, we will say that \(CD\) is \emph{covered} by \(AB\). The same definition naturally applies to interior arcs.

An elementary arc will be called \emph{primary} if it is not covered by any other and \emph{ultimate} if it covers none. The arc \(CD\) will be \emph{immediately} covered by \(AB\) if no elementary arc covers \(CD\) and is covered by \(AB\).

\Figs{\OneFig{PO12_517.1}{1}}
It is easy to deduce the following propositions from these definitions:

1. If one of two arcs immediately covers the other, one is direct and the other inverse.

2. Every primary arc is direct.

3. If the distribution is normal, all the arcs are both primary and ultimate.

4. Extend sequence \Go{en-eq-2361-1}{(1)} indefinitely by adjoining the sequences we get from it by changing \(\alpha_{i}\) to \(\alpha_{i}+km\), where \(k\) is a positive or negative integer; or, what amounts to the same thing, form this extended sequence \Go{en-eq-2361-1}{(1)} by writing down the numbers of all the points we meet in succession as we follow the horizontal line \(x=c\) from \(y=-\infty\) to \(y=+\infty\).

If, in this extended sequence, we look at the numbers that correspond \NFolio{PO12}{518}to the endpoints of the exterior primary arcs, they will occur in increasing numerical order.

5. The difference between the ranks of the two endpoints of a primary arc (and a fortiori of any arc) is at most \(m-1\).

The \emph{rank} of a point of intersection will be, by definition, the position its number occupies in sequence \Go{en-eq-2361-1}{(1)}. What characterizes an ultimate arc is that the ranks of its two endpoints are consecutive, as are their numbers. What characterizes the normal distribution is that the ranks follow the same order as the numbers, and that we can always arrange for the rank of a point to equal its number.

The preceding points will be clearer if we refer to Fig. 1. The figure uses the circular image. The two boundary circles \(x=a\) and \(x=b\) are drawn with solid lines; so is the curve \(X=c\); the circle \(x=c\), on the other hand, is dotted. We see that the exterior elementary arcs are 12, 34, 56, and 78, and the interior elementary arcs are 23, 45, 67, and 81; the arcs 12, 78, 67, and 23 are primary, and the arcs 34, 78, 45, and 81 are ultimate. 34 is covered by 56, and 56 by 12.

\Head{\SecKey{7-s6}\HeadMark{7-h2379}{§ 6. Numbering the Branches}§ 6. Numbering the Branches.}
Consider the various \emph{branches} of \(X=x\) in the rectified image; assign to each branch \((A)\) a number \(n(A)\), subject to the following condition:

If a horizontal line \(x=c\) cuts two branches \((A)\) and \((B)\), and its intersection with \((A)\) is to the left of its intersection with \((B)\), we must have
\[n(A)<n(B).\]

It is easy to check that this assumption entails no contradiction and that we can choose the numbers \(n(A)\) to satisfy all these inequalities at once. The number \(n(A)\) will be called the \emph{rank} of the branch \((A)\). We can choose these numbers so that they make up the entire sequence of integers from \(-\infty\) to \(+\infty\), \emph{with no gaps}; for if there were any gaps, we would only have to ``close ranks'' to fill them.

In the rectified image there are infinitely many branches, with ranks running from \(-\infty\) to \(+\infty\); but these branches correspond to only finitely many branches in the circular image, since each point in \NFolio{PO12}{519}the circular image corresponds to infinitely many points in the rectified image. So it will be enough to show the portion of the rectified image between \(y=y_{0}\) and \(y=y_{0}+2\pi\), which contains only finitely many branches, since the rectified image repeats periodically when \(y\) increases by \(2\pi\).

We would define the \emph{ranks} of the branches of \((X)=x\) in the same way. The \emph{number} of a branch of \(X=x\) will be the rank of the branch of \((X)=x\) that is its image; the \emph{number} of a branch of \((X)=x\) will be the rank of the branch of \(X=x\) that is its inverse image.

It is easy to see how this numbering of the branches of \(X=x\) is related to the numbering of the intersections of \(X=c\) and \(x=c\) that we studied in the preceding section.

Consider the circle \(x=c\), represented by a horizontal line in our rectified image; each of its intersections with \(X=c\) will lie on a branch of \(X=x\).

The horizontal line \(x=c\) will not meet every branch of \(X=x\), but all its intersections with any one of these branches will lie on \(X=c\). The numbers and ranks of its points of intersection with \(X=c\) will follow the same order as the numbers and ranks of the corresponding branches of \(X=x\). But whereas the sequence of numbers (or of ranks) of the points of intersection of \(X=c\) and \(x=c\) has no gaps, the sequence of numbers (or of ranks) of the corresponding branches of \(X=x\) may have gaps, since \(x=c\) does not cut all the branches. To go from the second sequence to the first, then, we need only ``close ranks.'' It is important to note that in ``closing ranks'' we will not change the parity of the numbers (any more than that of the ranks).

We will agree to call the numbers (or ranks) of two branches \emph{consecutive at the level of a given horizontal line \(x=c\)} if that horizontal line cuts no branch whose number (or rank) lies between those of the two branches.

By all these conventions, the number of a branch of \(X=x\), its rank, and the number of the corresponding point of intersection of \(X=c\) and \(x=c\) will always have the same parity.

The curves \(X=x\) divide the circular annulus (or its rectified image) into regions; in some we have \(X>x\), and in others \(X<x\). It follows from the conventions of this section and of the preceding one that \emph{the regions \(X>x\) are bounded on the left by branches with even numbers and} \NFolio{PO12}{520}\emph{on the right by branches with odd numbers.} The reverse holds for the regions \(X<x\).

Consider a bottom (or a summit) where two branches join. Let \(\alpha_{0}\) and \(\beta_{0}\) be the number and rank of the one on the left, and \(\alpha_{1}\) and \(\beta_{1}\) the number and rank of the one on the right. The two numbers \(\alpha_{0}\) and \(\alpha_{1}\), like the two ranks \(\beta_{0}\) and \(\beta_{1}\), must be \emph{consecutive at the level of this bottom} (or summit). We will call this bottom (or summit) \emph{odd} if \(\alpha_{0}\) is odd and \emph{even} if \(\alpha_{0}\) is even.

We will call the bottom (or summit) \emph{direct} if \(\alpha_{0}<\alpha_{1}\) and \emph{inverse} if \(\alpha_{0}>\alpha_{1}\).

\Head{\SecKey{7-s7}\HeadMark{7-h2393}{§ 7. Forbidden Regions}§ 7. Forbidden Regions.}
Consider the two curves \(x=c\) and \(X=c\) in the rectified image and the various regions they determine. We will distinguish between \emph{permitted regions}, where the sign of \(X-c\) is the same as the sign of \(x-c\), and forbidden regions, where these two signs differ and which the curves \(X=x\) therefore cannot enter. The region between an elementary arc \(HK\) of \(X=c\) and the arcs it immediately covers (in the sense of \Go{en-7-s5}{section \textbf{5}}) is permitted if \(HK\) is inverse and forbidden if \(HK\) is direct.

With that in mind, let \(S\) be any summit of any curve \(X=x\), and let \(x=c\) be a horizontal line below this summit and cutting \(X=x\) at two points \(A\) and \(B\) very close to it. Let \(AMB\) be the elementary arc of the curve \(X=c\) from \(A\) to \(B\), and \(R\) the region between this arc and the horizontal segment \(AB\). If this arc is inverse (that is, if the summit \(S\) is inverse), the region \(R\) is permitted and the neighboring regions are forbidden, so that the arc \(ASB\) of the curve \(X=x\) must pass through this region, which is thus split into two subregions \(AMBS\) and \(ASBA\).

In the first we will have \(x>X>c\) and in the second \(X>x>c\); so the branch \(AS\), which bounds a region \(X>x\) on the left, has an even number, that is, the summit \(S\) is even. \emph{So there can be no odd inverse summit}, and we would see in the same way that \emph{there can be no even inverse bottom.}

It is easy to see, on the other hand, that \emph{the highest summit of any curve} \(X=x\) \emph{is always direct}; the same holds for the lowest bottom.

Indeed, let \(R\) be the region enclosed by the curve \(X=x\) in question if that curve is closed in the narrow sense, or the region between that curve and the horizontal line \NFolio{PO12}{521}\(x=b\) (which corresponds in the circular image to the inner boundary circle). Let \(R'\) be the image of \(R\), and let \(S\) be the highest summit of our curve; its image \(S'\) will be the highest summit of the curve \((X)=x\) that bounds \(R'\). Let \(M\) be a point tracing the contour of \(R\) with the region on its right; its image \(M'\) will trace the contour of \(R'\) with that region on its right. When \(M\) reaches \(S\), it will be moving from left to right, since \(S\) is the highest point of the contour of \(R\); at that moment, \(M'\) will reach

\Figs{\OneFig{PO12_521.2}{2}}
\noindent \(S'\) and will move from left to right for the same reason. To say that the two moving points travel in the same direction is to say that the summit is direct.

\Right{C. Q. F. D.}
\Head{\SecKey{7-s8}\HeadMark{7-h2402}{§ 8. Conditions for Possibility}§ 8. Conditions for Possibility.}
A transformation \(T\) will then be characterized by the following data, which are easy to identify in the rectified image:

1. The \emph{shape} of the curves \(X=x\), the number and arrangement of the branches of each, and the relative altitudes of the various summits or bottoms. Once we have specified the shape of these curves in this way, the \emph{rank} of each branch is determined, since it depends only on the relative geometric position of the branches.

2. The \emph{number} of each branch.

3. The \emph{sign} of each of the curves \(X=x\), which may be positive or negative in the sense of \Go{en-7-s4}{section \textbf{4}}.

These data, however, cannot be chosen arbitrarily. They must satisfy a number of conditions that I will list:

1. Suppose we cut our curves \(X=x\) by any horizontal line \(x=c\). This horizontal line will not cut every branch of these \NFolio{PO12}{522}curves, but if we write down the numbers of the branches it cuts in the order in which it meets them, or, what amounts to the same thing, in order of rank, we will get an infinite sequence.

To each branch cut in this way there corresponds one of the points of intersection of \(X=c\) and \(x=c\). The number of the branch is not in general equal to the number of that point of intersection, since the sequence of branch numbers has gaps corresponding to the branches not cut by \(x=c\), while the sequence of numbers of points of intersection has none; but the numbers in these two sequences follow the same order (so that we can go from one to the other by ``closing ranks''). The first of these sequences must therefore satisfy the condition of \Go{en-7-s5}{section \textbf{5}}, just as the second does. The condition can be stated as follows:

Consider this sequence of numbers, which are alternately even and odd. Pick out two pairs of consecutive numbers in it, the first even and the second odd in each pair. These two pairs must not \emph{interlace} in the sense of \Go{en-7-s5}{section \textbf{5}}; the same must hold for two pairs of consecutive numbers with the first odd and the second even.

2. The numbers and ranks of the two branches that join at a summit or a bottom must be \emph{consecutive} at the level of this summit or bottom, in the sense of \Go{en-7-s6}{section \textbf{6}}.

3. There must be neither an \emph{even inverse bottom} nor an \emph{odd inverse summit}.

4. Near the horizontal boundary lines \(x=a\) and \(x=b\), the numbers of the various branches must follow the same order as their ranks. For \(X=a\), for example, coincides with \(x=a\); so if \(c\) is close to \(a\), \(X=c\) will depart only slightly from \(x=c\), in such a way that any tangent to \(X=c\) will always make a very small angle with the horizontal line \(x=c\); and when two closed curves depart only slightly from one another, the distribution of their points of intersection is normal in the sense of \Go{en-7-s5}{section \textbf{5}}.

5. Two branches that belong to the same curve, and in particular two branches that end at the same summit or bottom, must \emph{have the same sign}.

6. We have seen that if a branch of \(X=x\) is positive, its image \((X)=x\) must lie to its right. Let \(A\) and \(B\), then, be two branches of \(X=x\). Suppose they are ``in reverse order,'' that is, the number of \(A\) is \emph{greater} than that of \(B\) and the rank of \(A\) is \emph{less} than that of \(B\); and suppose, in addition, \NFolio{PO12}{523}that they have \emph{opposite signs}. Then \(A\) must be positive and \(B\) negative. It could not be that \(A\) was negative and \(B\) positive: for then \(A\) would be to the right of its image \(A'\), and \(B\) to the left of its image \(B'\). This is impossible, since \(A\) is to the left of \(B\) because its rank is lower, and \(A'\) to the right of \(B'\) because the number of \(A\) is higher.

\Head{\SecKey{7-s9}\HeadMark{7-h2416}{§ 9. Positive and Negative Arcs}§ 9. Positive and Negative Arcs.}
To go further, I will introduce a new notion. Consider a closed contour \(C\) traversed in a specified direction by a moving point \(P\), and a point \(M\); the \emph{coefficient} of the contour \(C\) will be the number \(m\) if the angle that the vector \(MP\) makes with a fixed direction increases by \(2m\pi\) as the point \(P\) traces the contour \(C\)

\Figs{\OneFig{PO12_523.3}{3}}
\noindent in its entirety. Angles will be counted in the direction opposite to the one used in trigonometry. A contour will be \emph{positive} if its coefficient with respect to any point of the plane is always positive or zero; it will be called \emph{negative} if this coefficient is always negative or zero; it will be \emph{definite} if it is positive or negative.

Let \(ABCDA\) and \(ECBFE\) be two closed contours; we can combine them to get a resulting contour \(ABFECDA\) by deleting the common parts \(BC\) and \(CB\), which were traversed in opposite directions in the two component contours. We will then write
\[ABCDA+ECBFE=ABFECDA\]
or
\[ABCDA=ABFECDA-ECBFE.\]

This defines the \emph{sum} or \emph{difference} of two contours, and we would define it the same way for several contours. It is clear that if a contour is the sum of several others, its coefficient with respect to any point \(M\) will be the sum of the coefficients of the component contours.

\NFolio{PO12}{524}Let us now define the sign of an arc of \(X=x\), or of an arc of \(X=c\). An arc of \(X=x\) will be \emph{positive} if it belongs to a positive branch \emph{traversed upward} or to a negative branch traversed downward; it will be \emph{negative} if it belongs to a negative branch traversed upward or to a positive branch traversed downward. The word positive thus does not have the same meaning for a branch as for an arc, since for a branch (\emph{cf.} \Go{en-7-s4}{§ \textbf{4}}) the sign does not depend on the direction of motion.

Let \(AB\) be a positive arc belonging to a positive branch of \(X=x\) traversed upward, as the arrow in Fig. 3 shows. Its image \(A'B'\) will therefore lie to its right; let us close the contour \(ABB'A'A\) by drawing the horizontals \(BB'\) and \(A'A\) (these are horizontals in the rectified image with equations \(x=\text{const.}\)). We can see that the contour thus defined is \emph{positive}, which justifies the name positive arc.

We can generalize and introduce arcs of \(X=x\) that are positive or negative \emph{by compensation}.

\Figs{\OneFig{PO12_524.4}{4}}
Let \(DCBA\) be an arc belonging to a \emph{positive} curve \(X=x\) with an \emph{inverse} summit \(C\) and an \emph{inverse} bottom \(B\), such that \(A\) is above \(D\), while \(C\) and \(B\) are at intermediate altitudes. This arc is traversed in the direction of the arrow. We can then construct its image \(D'C'B'A'\), arranged as in the figure, and close the contour with the horizontals \(AA'\) and \(D'D\). It is then clear that the contour \(DCBAA'B'C'D'D\) is positive, and the arc \(DCBA\) is called \emph{positive by compensation}. In what follows, however, we will make no use of arcs that are positive by compensation.

Let us turn to arcs of \(X=c\). Let \(AMB\) be one of these arcs, traversed in the direction \(AMB\).

\NFolio{PO12}{525}Consider the chord \(BA\) of this arc in the rectified image; it will lie on the horizontal line \(x=c\) if, as we will suppose, the two endpoints \(A\) and \(B\) are points of intersection of \(X=c\) and \(x=c\). Consider the contour \(AMBA\) formed by this arc and its chord. The arc will be called \emph{definite}, \emph{positive}, or \emph{negative} if the contour itself is definite, positive, or negative.

Elementary arcs are always \emph{definite}; the sign of the arc \(AMB\) will be the sign of the product \(\alpha\beta\gamma\), where:

\(\alpha=+1\) if the number and rank of \(A\) are odd, and \(-1\) if they are even;

\(\beta=+1\) if the rank of \(A\) is less than that of \(B\), and \(-1\) otherwise;

\(\gamma=+1\) if the number of \(A\) is less than that of \(B\), and \(-1\) otherwise; for the arc \(AMB\) is traversed from left to right if \(\beta=+1\), and it is above its chord if \(\alpha\gamma=+1\).

As a second example, we will take an arc \(AMB\) for which the ranks of \(A\) and \(B\) are consecutive at the level in question. Such an arc is always \emph{definite}; its sign will again be the sign of the product \(\alpha\beta\gamma\).

\Head{\SecKey{7-s10}\HeadMark{7-h2434}{§ 10. The Contour C}§ 10. The Contour C.}
Imagine a contour \(C\), closed in the broad sense and made up exclusively of arcs of \(X=x\) and arcs of \(X=c\), either \emph{all positive} or \emph{all negative}; the direction in which \(C\) is traversed is given. Let \(C'\) be the image of \(C\); it will be made up of arcs of \((X)=x\) and arcs of \(x=c\).

\emph{I claim that to prove the theorem that is the subject of this paper, it would be enough to establish the existence of this contour} \(C\).

For this I will determine the coefficients of the contour \(C-C'\) with respect to a point in the plane, but I will use the circular image so that the contours \(C\) and \(C'\) are closed.

Let
\[A_{1}B_{1}M_{1}A_{2}B_{2}M_{2}\ldots A_{n}B_{n}M_{n}A_{1}\]
then be the contour \(C\), and
\[A_{1}'B_{1}'M_{1}'\ldots M_{n}'A_{1}'\]
its image \(C'\); the arcs \(A_{i}B_{i}\) will be arcs of \(X=x\), all \emph{positive}, let us say, and the arcs \(B_{i}M_{i}A_{i+1}\) will be arcs of \(X=\text{const.}\), all positive as well. The arcs \(A_{i}'B_{i}'\) will be arcs of \((X)=x\), and the arcs \(B_{i}'M_{i}'A_{i+1}'\) will be arcs of \(x=c\). The \NFolio{PO12}{526}points \(A_{i}\) and \(A_{i}'\) (or \(B_{i}\) and \(B_{i}'\)) will be at the same altitude in the rectified image, so we can draw arcs \(A_{i}A_{i}'\) and \(B_{i}B_{i}'\) that will be arcs of \(x=c\), that is, along horizontal lines in the rectified image and along circles in the circular image. We will then have
\[\begin{aligned}C-C'={}&A_{1}B_{1}B_{1}'A_{1}'A_{1}+B_{1}M_{1}A_{2}A_{2}'M_{1}'B_{1}'B_{1}+A_{2}B_{2}B_{2}'A_{2}'A_{2}\\ &+B_{2}M_{2}A_{3}A_{3}'M_{2}'B_{2}'B_{2}+\ldots+B_{n}M_{n}A_{1}A_{1}'M_{n}'B_{n}'B_{n}.\end{aligned}\]

Indeed, if we look at the various terms on the right-hand side, we see that the arc \(B_{1}B_{1}'\) in the first is canceled by the arc \(B_{1}'B_{1}\) in the second, the arc \(A_{2}A_{2}'\) in the second by the arc \(A_{2}'A_{2}\) in the third, and so on, and finally the arc \(A_{1}A_{1}'\) in the last by the arc \(A_{1}'A_{1}\) in the first.

The contour \(A_{1}B_{1}B_{1}'A_{1}'A_{1}\) is analogous (if we return to the rectified image) to the contour in Fig. 3; the contour \(B_{1}M_{1}A_{2}A_{2}'M_{1}'B_{1}'B_{1}\) is made up of the arc \(B_{1}M_{1}A_{2}\) and its chord (again in the rectified image), and so on. \emph{All these contours are positive}, since the arcs \(A_{1}B_{1}\), \(B_{1}M_{1}A_{2}\), \(\ldots\), are positive.

So the contour \(C-C'\) is positive. I claim this proves that \emph{there can be no positive integral invariant.} Indeed, let \(I\) be such an invariant. Let \(I(R)\) be the value this invariant gives when we integrate over the region \(R\).

The contours \(C\) and \(C'\) will divide the plane (in the circular image) into a number of regions \(R_{k}\); we will put
\[I(C)=\sum N_{k}I(R_{k}),\quad I(C')=\sum N_{k}'I(R_{k}),\]
where \(N_{k}\) is the coefficient of the contour \(C\) and \(N_{k}'\) that of the contour \(C'\) with respect to any point of the region \(R_{k}\) (these coefficients are clearly the same for any two points belonging to the same region \(R_{k}\)). Since \(I\) is an invariant, we must have
\[I(C)=I(C').\]

On the other hand, since the contour \(C-C'\) is positive, we will have
\[N_{k}\geqq N_{k}',\]
and equality cannot hold in every region, since the two contours do not coincide; moreover, since the invariant is positive, we will have
\[I(R_{k})>0,\]
and consequently
\[I(C)>I(C'),\]
which is a contradiction.

\NFolio{PO12}{527}If, in particular, the contour \(C\) has no double point (in the circular image), it cannot cross its image \(C'\), so that one of these contours will lie entirely inside the other. That is what will happen in most of the examples we will consider in what follows.

Besides the contours \(C\) and \(C'\) we will consider two other contours, \(C''\) and \(C'''\), defined as follows. We get the contour \(C''\) from the contour \(C\) by replacing each of its arcs of \(X=c\) with its chord (in the rectified image); the contour \(C'''\) will be its image, so that
\[\begin{array}{lcccc}C&\text{will be made up of arcs}&X=x&\text{and of arcs}&X=c.\\ C'&\text{»}&(X)=x&\text{»}&x=c,\\ C''&\text{»}&X=x&\text{»}&x=c,\\ C'''&\text{»}&(X)=x&\text{»}&(X)=c.\end{array}\]

So the contours \(C'''\) and \(C''\) are to the inverse transformation \(T^{-1}\) what \(C\) and \(C'\) are to \(T\). Indeed, we pass from one case to the other by letting \((X)\) play the role of \(X\), and vice versa.

I claim now that if the arcs making up \(C\) all have the same sign, all positive, for example, then those that will make up \(C'''\) will also all have the same sign: all negative, I mean.

If \(A\) is an arc of \(C\) belonging, for example, to a positive curve \(X=x\) and traversed upward, its image \(A'\) will be part of \(C'''\), and it too will be traversed upward; but with respect to \(T^{-1}\) it will belong to a negative curve \((X)=x\). For if \(A'\), the image of \(A\) under \(T\), is to the right of \(A\), then \(A\), the image of \(A'\) under \(T^{-1}\), is to the left of \(A'\).

Now let \(AMB\) be an arc of \(X=c\) that is part of \(C\), and \(AB\) its chord, which is part of \(C''\); let \(A'M'B'\) and \(A'B'\) be their images, which belong, in that order, to \(C'\) and \(C'''\). Then \(AB\) and \(A'M'B'\) will be parts of \(x=c\) and \(A'B'\) part of \((X)=c\), so that in the rectified image \(AB\) will be the chord of \(AMB\), while \(A'M'B'\) will be the chord of \(A'B'\). Now if the contour \(AMBA\), formed by \(AMB\) and its chord, is positive, its image \(A'M'B'A'\) will be positive, and the reversed contour \(A'B'M'A'\), formed by the arc \(A'B'\) and its chord, will be negative.

\Right{C. Q. F. D.}
So we see that if \(C-C'\) is positive, so is \(C''-C'''\); it makes no difference, then, whether we consider \(C\), \(C'\), and \(T\), or \(C'''\), \(C''\), and \(T^{-1}\).

\NFolio{PO12}{528}\Head{\SecKey{7-s11}\HeadMark{7-h2452}{§ 11. The Network}§ 11. The Network.}
Imagine a network built as follows. Take the circular image; besides the boundary circles, draw the circles \(x=c\) that are tangent (at a summit or a bottom) to a curve \(X=x\). Each of these circles will cut the various curves \(X=x\) and touch one of them. To each point of intersection or tangency there will correspond a \emph{station} of the network. We will join these stations by tracks corresponding to the definite arcs we discussed in \Go{en-7-s9}{section \textbf{9}}. Take, for example, one of the circles \(x=c\) we have just drawn; we will draw tracks corresponding to all the positive and negative arcs of the corresponding curve \(X=c\). (There will thus be tracks corresponding to all the elementary arcs of this curve, which, as we said, are all definite; there will be tracks corresponding to all the arcs of this curve whose endpoints have consecutive ranks at the level in question; but there will be others as well, since in general there are other definite arcs.) These are the \emph{horizontal tracks} of the network. We will also join the stations on \(x=c\) to those on the circle immediately outside or immediately inside it by \emph{inclined tracks}, corresponding to the definite arcs of the curves \(X=x\) that have one endpoint at one of these stations.

We will agree that each of these tracks may be followed in only one direction: either \emph{all} of them in the direction in which they correspond to a positive arc, or \emph{all} in the opposite direction. Here is how we will choose between these two conventions: the branches of \(X=x\) that end on the outer boundary circle \(x=a\) all have the same sign (\emph{cf.} \Go{en-7-s4}{§ \textbf{4}}), while those that end on \(x=b\) all have the opposite sign. If the former are all positive, we will agree that all the tracks must be followed in the direction of the positive arcs; in the opposite case, we will do the reverse.

Thus every inclined track that ends on \(x=b\) (which corresponds to the lowest level in the rectified image and to the inner boundary circle in the circular image) must be followed upward; every inclined track that ends on \(x=a\) must be followed downward.

For our theorem to be true, that is, for the contour \(C\) to exist, \emph{it is enough to be able to return to the starting point by following tracks of the network in the prescribed direction.}

\NFolio{PO12}{529}Hence the following rule. By a \emph{convergent dead end} we will mean any station of the network that some tracks lead into but \emph{from which no track leads out}. Remove all the convergent dead ends from our network, along with all the tracks that lead to them. The network thus modified may have convergent dead ends that were not in the original network. We will do to these \emph{induced} dead ends what we did to the \emph{original} ones and keep going until we have to stop, which can happen in two ways:

1. We may stop because we reach a modified network with no more convergent dead ends, induced or original. In that case our theorem will hold for the transformation \(T\) under consideration. Indeed, start from any station; we can do so since it is not a dead end. We will arrive at a second station from which we can also leave; we will go on until we return to a station we have already visited, as we must since there are finitely many stations. We will thus have traced a closed contour by following tracks in the prescribed direction, and this contour will be the contour \(C\).

2. Or we may stop because we have removed all the stations. One could then prove that transformations \(T\) can be constructed for which our theorem is not true.

Here, then, is how we will proceed: we will construct the curves \(X=x\) in every possible way, \emph{subject to the conditions of \Go{en-7-s8}{section} \textbf{8}}; then we will build the network we have just defined and proceed with it as we have just described. If in every case we stop in the first way, our theorem is true; a single exception would be enough to make it false.

\Head{\SecKey{7-s12}\HeadMark{7-h2461}{§ 12. Special Cases}§ 12. Special Cases.}
\emph{First special case.} --- The first special case we will examine is the one in which the \emph{distribution is normal}, that is, in which the points of intersection of each curve \(x=c\) with the corresponding curve \(X=c\) are distributed normally in the sense of \Go{en-7-s5}{section \textbf{5}}; or, what amounts to the same thing, the one in which the number of each branch is equal to its rank (so there is neither an inverse bottom nor an inverse summit).

\NFolio{PO12}{530}In this case, I claim that our network has no convergent dead end and that we can therefore form the contour \(C\). Indeed, if we consider a curve \(X=c\), it will have no definite arcs other than the elementary arcs, which will be both primary and ultimate and will be alternately positive and negative (if we agree to traverse \(X=c\) in the direction of increasing \(Y\)). There will be an exception when the curve \(x=c\) \emph{touches} the curve \(X=c\) and therefore the curve \(X=x\) at a bottom or a summit. For in this case two of the points of intersection merge and the elementary arc from one to the other disappears, so that we have two consecutive arcs of the same sign; that is, of the two horizontal tracks that meet at a bottom or a summit, one leads out of it and the other leads into it.

So there can be no convergent dead end at a station that is neither a bottom nor a summit, because one of the two inclined tracks meeting there leads away; nor can there be one at a bottom or a summit, because one of the two horizontal tracks meeting there leads away.

\emph{Second special case.} --- Suppose there are only two kinds of curves \(X=x\): the curves \(L\) that end on the outer circle \(x=a\), and the curves \(K\) that end on \(x=b\).

Suppose that as we follow the curves \(L\) from one end to the other, we meet branches of continually increasing rank, and that the same is true when we follow the curves \(K\). (This will happen, in particular, if we assume that the tangent is nowhere vertical on the curves \(L\) and \(K\) in the rectified image.)

With this in mind, here is how we can construct the contour \(C'\): let \(L'\) and \(K'\) be the images of the curves \(L\) and \(K\). As we follow a curve \(L\) from left to right (in the rectified image), all the branches we traverse downward will, let us say, be even (that is, their number or rank will be even), and all those we traverse upward will be odd; the reverse will hold for the curves \(K\).

The curves \(L\) can have only even bottoms and odd summits; so they will have neither an inverse bottom nor an inverse summit, which means that their numbers will follow the same order as their ranks. If, on the contrary, the descending branches on the curves \(L\) are odd and those on the curves \(K\) are even, it is on the curves \(K\) that the \NFolio{PO12}{531}numbers will follow the same order as the ranks; but we will take the first case.

I now suppose (still in the rectified image) that the curves \(L'\) are luminous and the curves \(K'\) opaque. The curves \(L'\) are luminous, but none of their points can send out light in all directions; each can send it out only horizontally (to the right if the curves \(L\) are negative and the curves \(K\) positive, to the left in the opposite case). It is as if there were a little parabolic reflector at each of these points, emitting a beam of parallel rays. Under these conditions, part of the plane will be lit and part in shadow. \emph{The boundary of the shadow will be nothing other than the contour} \(C'\). I will not give the proof, which is long.

\emph{Third special case.} --- There are only two kinds of curves \(X=x\): the curves \(L\) ending on \(x=a\), and the curves \(K\) ending on \(x=b\); on each of these curves, taken from left to right, we meet branches of continually increasing \emph{number}.

This third case is to \(T^{-1}\) what the second was to \(T\). We will therefore construct the contour \(C''\) (from which we can find \(C\) and \(C'\)) by treating, for example, the curves \(K\) as opaque while the curves \(L\) emit horizontal light rays \emph{in a suitable direction}. The boundary of the shadow will be the contour \(C''\).

\Head{\SecKey{7-s13}\HeadMark{7-h2472}{§ 13. Explanation of the Figures}§ 13. Explanation of the Figures.}
Besides the three cases examined in the preceding section, which have a certain degree of generality, I have studied a large number of special cases and have always managed to form the contours \(C\), \(C'\), \(C''\), \(C'''\). I cannot hope to reproduce them all here; I give a few examples in the accompanying figures, which call for a few explanations.

I have used the rectified image in these figures. We know that in this image the curves repeat periodically, since we get the same figures when \(y\) is replaced by \(y+2\pi\); \emph{I have shown only one period}, and it is easy to fill in the others.

The contour shown in each figure is the contour \(C''\), made up of arcs of \(X=x\) and of arcs of \(x=c\) shown as horizontal segments. The horizontal boundary lines \(x=a\) and \(x=b\) are drawn with solid lines, \emph{as is the contour} \(C''\); by \NFolio{PO12}{532}contrast, the part of the curves \(X=x\) that does not belong to \(C''\) is drawn with dotted lines. The numeral beside each branch of \(X=x\) is its

\Figs{\OneFig{PO12_532.5}{5}}
\Figs{\OneFig{PO12_532.6}{6}}
\Figs{\OneFig{PO12_532.7}{7}}
\Figs{\OneFig{PO12_532.8}{8}}
\noindent number. Next to each curve \(X=x\) is the sign \(+\) or the sign \(-\) according as the curve is positive or negative.

It is easy to check in each figure that the six conditions of \Go{en-7-s8}{section \textbf{8}} \NFolio{PO12}{533}are satisfied; for the first, we cut with any horizontal line, and in doing so get a sequence of numbers in a certain

\Figs{\OneFig{PO12_533.9}{9}}
\Figs{\OneFig{PO12_533.10}{10}}
\Figs{\OneFig{PO12_533.11}{11}}
\Figs{\OneFig{PO12_533.12}{12}}
\noindent order, taking into account only the branches cut by that horizontal line. We will then see that if we draw a curve that cuts the horizontal line at the points of intersection in the numerical order of their numbers, the curve does not cross itself.

\NFolio{PO12}{534}As for the second condition, we can see, for example, in Fig. 14, that branches 6 and 3 join at summit 63, but that since summit 45

\Figs{\OneFig{PO12_534.13}{13}}
\Figs{\OneFig{PO12_534.14}{14}}
\Figs{\OneFig{PO12_534.15}{15}}
\Figs{\OneFig{PO12_534.16}{16}}
\noindent is lower, the horizontal line at summit 63 does not meet branches 4 and 5, so that at this level the numbers 6 and 3 are consecutive.

\NFolio{PO12}{535}For the third condition, we will see in Fig. 8, for example, that bottom 98, which is inverse, is odd, while summit 87, which is inverse, is even.

\Figs{\OneFig{PO12_535.17}{17}}
\Figs{\OneFig{PO12_535.18}{18}}
\Figs{\OneFig{PO12_535.19}{19}}
\Figs{\OneFig{PO12_535.20}{20}}
I will not dwell on the fourth or the fifth condition, which are easy to check. For the sixth, we will take Fig. 21 as our example. We see that branches 8 and 7 are positive and branches 3, 6, 5, and 4 negative. The \NFolio{PO12}{536}ranks of the first two are lower; but since the branches with the higher numbers (and the lower ranks) are the positive ones, the condition is satisfied.

We will suppose that our contour is traversed from left to right; under these conditions, the arcs of \(X=x\) that are part of \(C''\), and the arcs of \(x=c\) in that same contour, or rather the corresponding arcs of \(X=c\), are all definite and have the same sign, namely:

positive in Figs. 5--7, 10--11, 18, 20, 23;

negative in Figs. 8--9, 12--17, 19, 21--22, 24.

Indeed, we can see in Fig. 5, for example, that the positive branches of \(X=x\) are traversed upward and the negative branches downward.

On the other hand, the arcs of \(x=c\), or rather the corresponding arcs of \(X=c\), are all definite. Take Fig. 5, for example. We see three horizontal segments there: the first, which I will call 12, runs from branch 1 to branch 2, the second from 3 to 4, and the third starts from branch 5 and, if we extended it, would run to a branch numbered 6 (not shown in the figure), one period away from the branch numbered 0, which we can see in the figure. This horizontal segment stops at \(A\) in the figure, but we would have to complete it with a horizontal segment one period away from the one shown in the figure that runs from point \(B\) to branch 0. All these horizontal segments correspond to elementary, and therefore definite, arcs, since the numbers of their endpoints are consecutive. The same would hold in Fig. 8, for example, for the horizontal segment 25, since the numbers 2 and 5 are consecutive at the level of this horizontal segment, which does not cut branches 3 and 4,

Now consider the horizontal segment 69 in Fig. 9. If we extend it, it cuts certain branches of \(X=x\), but no point of intersection lies between 6 and 9; the \emph{ranks} of the endpoints are therefore consecutive at the level in question, so the corresponding arc is again definite. In Fig. 19, the horizontal segment 12.13, which runs from branch 12 to a branch 13 one period away from branch 1, again corresponds to a definite arc. Indeed, the points of intersection 5 and 4 lie between endpoints 12 and 13, but their numbers do not lie between 12 and 13; it follows that the corresponding arc of \(X=c\) does not cross its chord (in the rectified image).

It remains to determine the sign of these various arcs. I will take \NFolio{PO12}{537}Fig. 8 as an example; arc 25 is negative because it is traversed from left to right, and because 2 is even and \(<5\); 67 is negative because it is traversed to the right, and

\Figs{\OneFig{PO12_537.21}{21}}
\Figs{\OneFig{PO12_537.22}{22}}
\Figs{\OneFig{PO12_537.23}{23}}
\Figs{\OneFig{PO12_537.24}{24}}
\noindent because 6 is even and \(<7\); 78 is negative because it is traversed to the \emph{left} and because 7 is \emph{odd} and \(<8\); finally, 10.11 is negative for the same reasons as 25 and 67.

\NFolio{PO12}{538}Figs. 5--7 correspond to the first special case of \Go{en-7-s12}{section \textbf{12}} (normal distribution); Figs. 8 and 9 to the third case of \Go{en-7-s12}{section \textbf{12}}; the shadow contours defined in that section are easy to recognize there. Figs. 10, 11, and 20 correspond to the second case of \Go{en-7-s12}{section \textbf{12}}. Figs. 10 and 11 follow from 8 and 9 by passing from \(T\) to the inverse transformation \(T^{-1}\). Finally, Figs. 12 and 13 show how the shadow contours of \Go{en-7-s12}{section \textbf{12}} must be modified when \emph{islands} come into play, that is, curves \(X=x\) closed in the narrow sense.

%% file: appendix.tex
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Poincar\'e wrote these papers in French. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Numbers, forms and groups}
\TermRow{1}{nombre entier; nombres entiers; entier}{integer}{PO87-428}{1, p.~428. \Go{ref-10}{[10] Reid}, p.~13; \Go{ref-8}{[8] Mathews}, p.~13}
\TermRow{2}{nombre premier; nombres premiers}{prime number, prime}{PO87-414}{1, p.~414. \Go{ref-10}{[10] Reid}, p.~13; \Go{ref-8}{[8] Mathews}, p.~18}
\TermRow{3}{premiers entre eux; premier avec; premier à}{relatively prime}{PO87-427}{1, p.~427. \Go{ref-8}{[8] Mathews}, p.~59; \Go{ref-14}{[14] Smith}, p.~242}
\TermRow{4}{plus grand commun diviseur; diviseur commun}{greatest common divisor, common divisor}{PO87-448}{1, p.~448. \Go{ref-10}{[10] Reid}, p.~36; \Go{ref-8}{[8] Mathews}, p.~13}
\TermRow{5}{module; suivant le module}{modulus; absolute value}{PO87-422}{1, p.~422. \Go{ref-10}{[10] Reid}, p.~30; \Go{ref-8}{[8] Mathews}, p.~13}
\TermRow{6}{congruence; congru}{congruence, congruent}{PO87-422}{1, p.~422. \Go{ref-10}{[10] Reid}, p.~30; \Go{ref-8}{[8] Mathews}, p.~13}
\TermRow{7}{forme quadratique; formes quadratiques}{quadratic form}{PO87-406}{1, p.~406. \Go{ref-8}{[8] Mathews}, p.~58; \Go{ref-14}{[14] Smith}, p.~212}
\TermRow{8}{forme ternaire; formes ternaires; ternaire; binaire}{ternary form, binary form}{PO87-412}{1, p.~412. \Go{ref-14}{[14] Smith}, p.~254}
\TermRow{9}{forme réduite; réduite}{reduced form, reduced}{PO87-413}{1, p.~413. \Go{ref-8}{[8] Mathews}, p.~66}
\TermRow{10}{classe; ordre; genre}{class, order, genus}{PO87-410}{1, p.~410. \Go{ref-8}{[8] Mathews}, p.~135; \Go{ref-14}{[14] Smith}, p.~218. Of a curve or surface English said \emph{deficiency} at the time.}
\TermRow{11}{nombres complexes existants; existants; nombre idéal; nombres idéaux}{actual complex number, ideal number}{PO87-427}{1, p.~427. \emph{Existant} is Kummer's word for the complex numbers that are not ideal.}
\TermRow{12}{substitution semblable; substitutions semblables}{similar substitution}{PO87-407}{1, p.~407. Hermite's word: a substitution that leaves the form unchanged; today an automorph.}
\TermRow{13}{transformation droite; transformations droites; substitutions semblables droites; gauches}{right transformation, left transformation}{PO87-407}{1, p.~407. Poincaré's words for the determinants \(+1\) and \(-1\); today proper and improper.}
\TermRow{14}{substitution linéaire; substitutions linéaires}{linear substitution}{PO87-405}{1, p.~405. \Go{ref-4}{[4] Forsyth}, p.~512; \Go{ref-6}{[6] Goursat~II}, p.~59}
\TermRow{15}{groupe arithmétique}{arithmetic group}{PO87-413}{1, p.~413. Poincaré's word of 1887.}
\TermRow{16}{groupes commensurables; commensurables; commensurable}{commensurable}{PO87-409}{1, p.~409. Two groups are commensurable when their common part has a finite index in both. The word is still used.}
\TermRow{17}{sous-groupe}{subgroup}{PO87-409}{1, p.~409. \Go{ref-9}{[9] Netto, tr. Cole}, p.~41; \Go{ref-3}{[3] Dickson, \emph{Equations}}, p.~20}
\TermRow{18}{indice; indice fini}{index, finite index}{PO87-409}{1, p.~409. \Go{ref-9}{[9] Netto, tr. Cole}, p.~24}
\TermRow{19}{groupe principal}{principal group}{PO87-409}{1, p.~409}
\TermRow{20}{proprement discontinu; improprement discontinu; discontinu}{properly discontinuous, improperly discontinuous, discontinuous}{PO87-412}{1, p.~412. \Go{ref-4}{[4] Forsyth}, p.~139}
\TermRow{21}{sous-groupes à congruences; groupe à congruences}{congruence subgroup}{PO87-422}{1, p.~422}
\TermRow{22}{déterminant}{determinant, minor}{PO87-407}{1, p.~407. \Go{ref-9}{[9] Netto, tr. Cole}, p.~153; \Go{ref-2}{[2] Chrystal}, p.~489}
\TermRow{23}{quantité}{quantity}{PO87-407}{1, p.~407}
\Subhead{Fuchsian functions}
\TermRow{24}{fonction fuchsienne; fonctions fuchsiennes}{Fuchsian function}{PO87-405}{1, p.~405. \Go{ref-4}{[4] Forsyth}, p.~642}
\TermRow{25}{groupe fuchsien; groupes fuchsiens}{Fuchsian group}{PO87-408}{1, p.~408. \Go{ref-4}{[4] Forsyth}, p.~606}
\TermRow{26}{fonction thétafuchsienne; fonctions thétafuchsiennes; séries thétafuchsiennes; thétafuchsienne}{thetafuchsian function, thetafuchsian series}{PO07a-45}{4, p.~45. \Go{ref-4}{[4] Forsyth}, p.~642}
\TermRow{27}{cercle fondamental}{fundamental circle}{PO87-457}{1, p.~457. \Go{ref-4}{[4] Forsyth}, p.~129}
\TermRow{28}{polygone générateur}{generating polygon}{PO87-456}{1, p.~456}
\TermRow{29}{sommet; côté}{vertex, side}{PO87-425}{1, p.~425}
\TermRow{30}{cycle}{cycle}{PO87-456}{1, p.~456}
\TermRow{31}{substitution elliptique; elliptiques; parabolique; hyperbolique}{elliptic, parabolic, hyperbolic}{PO87-427}{1, p.~427. \Go{ref-4}{[4] Forsyth}, p.~519 (\emph{elliptic substitution})}
\TermRow{32}{multiplicateur}{multiplier}{PO87-431}{1, p.~431. \Go{ref-15}{[15] Whittaker and Watson}, p.~463; \Go{ref-7}{[7] Harkness and Morley}, p.~422}
\TermRow{33}{fonction modulaire; fonctions modulaires}{modular function}{PO87-461}{1, p.~461. \Go{ref-4}{[4] Forsyth}, p.~129}
\TermRow{34}{intégrale abélienne; intégrales abéliennes; fonctions abéliennes}{Abelian integral, Abelian function}{PO98-167}{2, p.~167. \Go{ref-1}{[1] Baker}, p.~32; \Go{ref-7}{[7] Harkness and Morley}, p.~249}
\TermRow{35}{de première espèce; de seconde espèce; de troisième espèce; première espèce}{of the first, second, third kind}{PO98-139}{2, p.~139. \Go{ref-1}{[1] Baker}, p.~16 (\emph{integral of the first kind}); \Go{ref-4}{[4] Forsyth}, p.~189 (\emph{of the second kind})}
\Subhead{Functions of complex variables}
\TermRow{36}{fonction uniforme; fonctions uniformes; uniforme}{single-valued function, single-valued}{PO98-141}{2, p.~141. \Go{ref-4}{[4] Forsyth}, p.~22 (\emph{uniform}); \Go{ref-7}{[7] Harkness and Morley}, p.~14 (\emph{one-valued})}
\TermRow{37}{fonction multiforme; fonctions multiformes; multiforme}{many-valued function}{PO07a-16}{4, p.~16. \Go{ref-4}{[4] Forsyth}, p.~56 (\emph{multiform})}
\TermRow{38}{uniformisation}{uniformization}{PO07a-1}{4, p.~1}
\TermRow{39}{fonction analytique; fonctions analytiques}{analytic function}{PO07a-1}{4, p.~1. \Go{ref-15}{[15] Whittaker and Watson}, p.~83; \Go{ref-7}{[7] Harkness and Morley}, p.~101}
\TermRow{40}{fonction holomorphe; fonctions holomorphes; holomorphe}{holomorphic function}{PO98-167}{2, p.~167. \Go{ref-4}{[4] Forsyth}, p.~26; \Go{ref-7}{[7] Harkness and Morley}, p.~161}
\TermRow{41}{fonction méromorphe; fonctions méromorphes; méromorphe}{meromorphic function}{PO11-125}{6, p.~125. \Go{ref-4}{[4] Forsyth}, p.~27}
\TermRow{42}{fonction entière; fonctions entières}{entire function}{PO07a-22}{4, p.~22. \Go{ref-6}{[6] Goursat~II}, p.~21 (\emph{integral function}); \Go{ref-15}{[15] Whittaker and Watson}, p.~139 (\emph{integral function})}
\TermRow{43}{fonction rationnelle; fonctions rationnelles}{rational function}{PO98-137}{2, p.~137. \Go{ref-15}{[15] Whittaker and Watson}, p.~238; \Go{ref-7}{[7] Harkness and Morley}, p.~119}
\TermRow{44}{fonction algébrique; fonctions algébriques}{algebraic function}{PO98-149}{2, p.~149. \Go{ref-4}{[4] Forsyth}, p.~168}
\TermRow{45}{transcendantes; transcendante}{transcendental function}{PO87-459}{1, p.~459. \Go{ref-6}{[6] Goursat~II}, p.~18}
\TermRow{46}{polynôme entier; polynome entier; polynôme; polynome}{polynomial}{PO87-422}{1, p.~422. \Go{ref-15}{[15] Whittaker and Watson}, p.~95; \Go{ref-7}{[7] Harkness and Morley}, p.~101}
\TermRow{47}{point singulier; points singuliers; singularité}{singular point, singularity}{PO98-137}{2, p.~137. \Go{ref-15}{[15] Whittaker and Watson}, p.~83; \Go{ref-7}{[7] Harkness and Morley}, p.~106}
\TermRow{48}{pôle}{pole}{PO01-202}{3, p.~202. \Go{ref-15}{[15] Whittaker and Watson}, p.~138; \Go{ref-7}{[7] Harkness and Morley}, p.~23}
\TermRow{49}{résidu}{residue}{PO11-129}{6, p.~129. \Go{ref-15}{[15] Whittaker and Watson}, p.~139; \Go{ref-7}{[7] Harkness and Morley}, p.~181}
\TermRow{50}{partie réelle; partie imaginaire}{real part, imaginary part}{PO98-151}{2, p.~151. \Go{ref-15}{[15] Whittaker and Watson}, p.~25; \Go{ref-7}{[7] Harkness and Morley}, p.~400}
\TermRow{51}{imaginaires conjugués; imaginaires conjuguées; imaginaire conjuguée; imaginaire conjugué}{complex conjugate}{PO98-139}{2, p.~139}
\TermRow{52}{imaginaire}{complex; imaginary}{PO87-416}{1, p.~416. \emph{Imaginaire} was said of every number that is not real.}
\TermRow{53}{développement; développer; développable}{expansion, to expand}{PO98-144}{2, p.~144. \Go{ref-15}{[15] Whittaker and Watson}, p.~37; \Go{ref-7}{[7] Harkness and Morley}, p.~98}
\TermRow{54}{série convergente; convergente; convergence; divergente}{convergent series, convergence, divergent}{PO98-175}{2, p.~175. \Go{ref-15}{[15] Whittaker and Watson}, p.~18; \Go{ref-7}{[7] Harkness and Morley}, p.~62}
\TermRow{55}{uniformément convergente; convergence uniforme; converge uniformément; uniformément}{uniformly convergent, uniformly}{PO98-169}{2, p.~169. \Go{ref-15}{[15] Whittaker and Watson}, p.~46; \Go{ref-7}{[7] Harkness and Morley}, p.~70}
\TermRow{56}{cercle de convergence}{circle of convergence}{PO07a-3}{4, p.~3. \Go{ref-15}{[15] Whittaker and Watson}, p.~31; \Go{ref-4}{[4] Forsyth}, p.~54}
\TermRow{57}{voisinage}{neighborhood}{PO98-145}{2, p.~145. \Go{ref-6}{[6] Goursat~II}, p.~80}
\TermRow{58}{domaine}{domain}{PO01-194}{3, p.~194}
\TermRow{59}{aire; région}{region}{PO98-151}{2, p.~151}
\TermRow{60}{contour; frontière}{contour, boundary}{PO98-138}{2, p.~138}
\TermRow{61}{coupure}{cut}{PO98-230}{2, p.~230. \Go{ref-6}{[6] Goursat~II}, p.~14}
\TermRow{62}{simplement connexe; connexe}{simply connected, connected}{PO07a-2}{4, p.~2. \Go{ref-4}{[4] Forsyth}, p.~329; \Go{ref-7}{[7] Harkness and Morley}, p.~227}
\TermRow{63}{fois connexe}{-ply connected}{PO98-150}{2, p.~150. \Go{ref-7}{[7] Harkness and Morley}, p.~164}
\TermRow{64}{surface de Riemann; surfaces de Riemann}{Riemann surface}{PO98-149}{2, p.~149. \Go{ref-4}{[4] Forsyth}, p.~337 (\emph{Riemann's surface}); \Go{ref-7}{[7] Harkness and Morley}, p.~170}
\TermRow{65}{feuillet}{sheet}{PO98-149}{2, p.~149. \Go{ref-4}{[4] Forsyth}, p.~333; \Go{ref-7}{[7] Harkness and Morley}, p.~206}
\TermRow{66}{surface de Klein; surfaces de Klein}{Klein surface}{PO98-149}{2, p.~149. Poincaré's name for a closed surface in space whose points correspond to those of a complex curve. Today the name means something else.}
\TermRow{67}{représentation conforme}{conformal representation}{PO98-149}{2, p.~149. \Go{ref-4}{[4] Forsyth}, p.~57}
\TermRow{68}{problème local; problème étendu}{local problem, extended problem}{PO07b-185}{5, p.~185. Poincaré's words: the mapping of pieces of surfaces, and of whole domains.}
\TermRow{69}{hypersphère}{hypersphere}{PO07b-190}{5, p.~190}
\TermRow{70}{multiplicité}{manifold; multiplicity}{PO87-431}{1, p.~431}
\TermRow{71}{invariant}{invariant}{PO87-431}{1, p.~431}
\TermRow{72}{point à l’infini; point à l'infini; points à l'infini}{point at infinity}{PO98-151}{2, p.~151. \Go{ref-4}{[4] Forsyth}, p.~37; \Go{ref-6}{[6] Goursat~II}, p.~109}
\TermRow{73}{croissance}{growth}{PO98-201}{2, p.~201}
\TermRow{74}{limite supérieure; limite inférieure}{upper bound, lower bound; upper limit, lower limit}{PO98-161}{2, p.~161}
\TermRow{75}{limite}{limit; bound}{PO87-450}{1, p.~450. \Go{ref-15}{[15] Whittaker and Watson}, p.~13; \Go{ref-7}{[7] Harkness and Morley}, p.~42}
\Subhead{Potential and the equation \(\Delta u=e^{u}\)}
\TermRow{76}{balayage; méthode du balayage}{sweeping out, method of sweeping out}{PO07a-2}{4, p.~2. Poincaré's method: the masses inside a sphere are swept to its surface. English also keeps \emph{balayage}.}
\TermRow{77}{potentiel}{potential}{PO98-166}{2, p.~166. \Go{ref-15}{[15] Whittaker and Watson}, p.~387; \Go{ref-7}{[7] Harkness and Morley}, p.~375}
\TermRow{78}{masse; densité}{mass, density}{PO07a-9}{4, p.~9}
\TermRow{79}{masse attirante; attirantes; attraction}{attracting mass, attraction}{PO07a-36}{4, p.~36}
\TermRow{80}{fonction de Green; fonctions de Green}{Green's function}{PO98-166}{2, p.~166. \Go{ref-15}{[15] Whittaker and Watson}, p.~596}
\TermRow{81}{principe de Dirichlet; problème de Dirichlet}{Dirichlet's principle, Dirichlet problem}{PO07b-185}{5, p.~185. \Go{ref-7}{[7] Harkness and Morley}, p.~40}
\TermRow{82}{fonction harmonique; fonctions harmoniques; harmonique}{harmonic function, harmonic}{PO98-168}{2, p.~168}
\TermRow{83}{théorème de Harnack}{Harnack's theorem}{PO07a-2}{4, p.~2}
\Subhead{Arithmetic of curves}
\TermRow{84}{courbe algébrique; courbes algébriques}{algebraic curve}{PO98-149}{2, p.~149. \Go{ref-12}{[12] Salmon, curves}, p.~112}
\TermRow{85}{courbe unicursale; courbes unicursales; unicursale}{unicursal curve}{PO98-150}{2, p.~150. \Go{ref-12}{[12] Salmon, curves}, p.~30. A curve of genus 0.}
\TermRow{86}{point rationnel; points rationnels}{rational point}{PO01-162}{3, p.~162}
\TermRow{87}{groupe rationnel; groupes rationnels}{rational group}{PO01-166}{3, p.~166. A set of points whose symmetric functions are rational; no group in the sense of algebra.}
\TermRow{88}{couple; triplet}{pair, triplet}{PO98-228}{2, p.~228}
\TermRow{89}{cubique; quartique; conique}{cubic, quartic, conic}{PO01-163}{3, p.~163. \Go{ref-12}{[12] Salmon, curves}, p.~17; \Go{ref-11}{[11] Salmon, conics}, p.~131}
\TermRow{90}{tangente}{tangent, secant}{PO98-142}{2, p.~142}
\TermRow{91}{point double; points doubles}{double point}{PO98-142}{2, p.~142. \Go{ref-12}{[12] Salmon, curves}, p.~24}
\TermRow{92}{faisceau}{pencil}{PO01-167}{3, p.~167. \Go{ref-12}{[12] Salmon, curves}, p.~119; \Go{ref-11}{[11] Salmon, conics}, p.~55}
\TermRow{93}{argument elliptique; arguments elliptiques}{elliptic argument}{PO87-459}{1, p.~459}
\TermRow{94}{rang}{rank}{PO01-171}{3, p.~171. Poincaré's rank counts the fewest rational points from which all others follow by secants and tangents. It is not the rank of the group of the points.}
\TermRow{95}{transformation birationnelle; transformations birationnelles; birationnelle}{birational transformation}{PO01-161}{3, p.~161. \Go{ref-7}{[7] Harkness and Morley}, p.~233; \Go{ref-1}{[1] Baker}, p.~26}
\TermRow{96}{domaine de rationalité}{domain of rationality}{PO01-194}{3, p.~194. \Go{ref-3}{[3] Dickson, \emph{Equations}}, p.~43}
\TermRow{97}{branche; branche impaire; branche paire}{branch, odd branch, even branch}{PO98-143}{2, p.~143. \Go{ref-12}{[12] Salmon, curves}, p.~24}
\Subhead{The last geometric theorem}
\TermRow{98}{couronne; couronne circulaire}{annulus, circular annulus}{PO07a-3}{4, p.~3}
\TermRow{99}{invariant intégral}{integral invariant}{PO12-500}{7, p.~500}
\TermRow{100}{transformation}{transformation}{PO87-406}{1, p.~406}
\TermRow{101}{image rectifiée}{rectified image}{PO12-513}{7, p.~513. Poincaré's word for the annulus unrolled into a strip.}
\TermRow{102}{circonférence}{circle}{PO87-457}{1, p.~457}
\TermRow{103}{courbe fermée; courbes fermées}{closed curve}{PO98-161}{2, p.~161. \Go{ref-5}{[5] Goursat}, p.~187}
\TermRow{104}{solution périodique; solutions périodiques}{periodic solution}{PO12-499}{7, p.~499}
\TermRow{105}{problème des trois corps}{problem of three bodies}{PO12-499}{7, p.~499}
\Subhead{Linear differential equations}
\TermRow{106}{équation différentielle; équations différentielles; équations différentielles linéaires; équation différentielle linéaire}{differential equation, linear differential equation}{PO98-137}{2, p.~137. \Go{ref-5}{[5] Goursat}, p.~33}
\TermRow{107}{intégrale}{integral}{PO98-137}{2, p.~137. \Go{ref-4}{[4] Forsyth}, p.~25. Of a differential equation: a solution.}
\TermRow{108}{système fondamental; systèmes fondamentaux}{fundamental system}{PO01-171}{3, p.~171}
\TermRow{109}{fonction périodique; fonctions périodiques; périodique}{periodic coefficients, periodic function}{PO01-183}{3, p.~183. \Go{ref-15}{[15] Whittaker and Watson}, p.~596}
\TermRow{110}{fonction périodique de seconde espèce; fonctions périodiques de seconde espèce}{periodic function of the second kind}{PO01-225}{3, p.~225. \Go{ref-4}{[4] Forsyth}, p.~189. A function that is multiplied by a constant when a period is added.}
\TermRow{111}{doublement périodique; doublement périodiques}{doubly periodic}{PO01-183}{3, p.~183. \Go{ref-4}{[4] Forsyth}, p.~87 (\emph{doubly-periodic}); \Go{ref-15}{[15] Whittaker and Watson}, p.~459 (\emph{doubly-periodic})}
\TermRow{112}{période}{period}{PO87-459}{1, p.~459. \Go{ref-4}{[4] Forsyth}, p.~85; \Go{ref-15}{[15] Whittaker and Watson}, p.~72}
\TermRow{113}{ordre de multiplicité}{multiplicity, multiple root}{PO01-223}{3, p.~223}
\TermRow{114}{approximations successives}{successive approximations}{PO98-147}{2, p.~147. \Go{ref-5}{[5] Goursat}, p.~34}
\TermRow{115}{équation aux dérivées partielles; équations aux dérivées partielles}{partial differential equation}{PO07b-186}{5, p.~186. \Go{ref-5}{[5] Goursat}, p.~542}
\TermRow{116}{condition nécessaire et suffisante; conditions nécessaires et suffisantes; il faut et il suffit}{necessary and sufficient condition}{PO98-209}{2, p.~209}
\Subhead{Convex bodies and approximation}
\TermRow{117}{surface convexe; surfaces convexes; convexe}{convex body, convex surface}{PO12-503}{7, p.~503}
\TermRow{118}{plan tangent; plans tangents}{tangent plane}{PO12-503}{7, p.~503. \Go{ref-13}{[13] Salmon, space}, p.~47}
\TermRow{119}{approximation}{approximation}{PO98-147}{2, p.~147}
\Subhead{Words of general use}
\TermRow{120}{théorème; lemme; proposition}{theorem, lemma, proposition}{PO87-409}{1, p.~409}
\TermRow{121}{démonstration; démontrer}{proof, to prove}{PO98-138}{2, p.~138}
\TermRow{122}{premier membre; second membre; premiers membres; seconds membres}{left-hand side, right-hand side}{PO87-435}{1, p.~435}
\TermRow{123}{valeur}{value}{PO87-410}{1, p.~410}
\TermRow{124}{racine}{root}{PO87-407}{1, p.~407}
\TermRow{125}{dérivée}{derivative}{PO87-419}{1, p.~419. \Go{ref-15}{[15] Whittaker and Watson}, p.~439; \Go{ref-7}{[7] Harkness and Morley}, p.~13}
\TermRow{126}{suite}{sequence}{PO87-409}{1, p.~409}
\TermRow{127}{ensemble}{set; whole}{PO87-412}{1, p.~412}
\TermRow{128}{géomètre}{mathematician}{PO98-138}{2, p.~138. A mathematician of any kind.}
\TermRow{129}{affixe}{affix}{PO87-416}{1, p.~416. The complex number that belongs to a point of the plane.}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in these papers or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each paper; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here. Poincar\'e writes the image of \(z\) under a substitution \(S\) as \(zS\) and a substitution as the pair of the old and the new value, \(\left(z,\frac{az+b}{cz+d}\right)\). A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{Fuchsian functions and arithmetic}
\KSym{PO87-405}{1, p.~405}{\(F.S,\quad F.ST\)}{The form \(F\) after the substitution \(S\), and after \(S\) and then \(T\). A substitution of three variables is given by the table of its nine coefficients between two bars.}
\KSym{PO87-416}{1, p.~416}{\(\Phi,\quad \tau\)}{The form \(Y^{2}-XZ\), to which every indefinite form is brought, and the substitution with real coefficients that changes \(\Phi\) into \(F\).}
\KSym{PO87-416}{1, p.~416}{\(G\)}{A group of substitutions with integer coefficients. The \emph{principal group} of \(F\) consists of those that leave \(F\) unchanged; the Fuchsian group that belongs to it is the \emph{principal Fuchsian group}.}
\KSym{PO87-432}{1, p.~432}{\([S]\)}{The invariant of a substitution, \(\alpha+\delta\). It is now called the trace.}
\Subhead{The equation \(\Delta u=e^{u}\)}
\KSym{PO98-140}{2, p.~140}{\(Z,\quad Z_0\)}{A complex variable and its conjugate. The conjugate has the index \(0\), here and in the paper on two variables.}
\KSym{PO98-140}{2, p.~140}{\(ds\)}{The length of an arc in non-Euclidean geometry: \(\frac{|dz|}{1-|z|^{2}}\).}
\KSym{PO98-139}{2, p.~139}{\(\theta,\quad \Phi\)}{In the later sections: functions on the Riemann surface that stand on the right-hand side of the equation \(\Delta u=\theta e^{u}-\Phi\).}
\Subhead{Curves and rational points}
\KSym{PO01-171}{3, p.~171}{\(\alpha,\ \alpha_1,\ldots,\ \alpha_q\)}{The elliptic arguments of the rational points from which all others can be derived. Three points of a cubic lie on a straight line when the sum of their arguments is a period.}
\KSym{PO01-171}{3, p.~171}{\(q+1\)}{The rank of a cubic in the sense of this paper; see the \Go{after}{notes}.}
\KSym{PO01-171}{3, p.~171}{\(\omega,\quad \omega^{\prime}\)}{The real and the imaginary period of the cubic.}
\Subhead{Uniformization}
\KSym{PO07a-4}{4, p.~4}{\(D\)}{The domain of an analytic function: a surface with as many sheets as needed, made of the circles of convergence of its elements.}
\KSym{PO07a-12}{4, p.~12}{\(u\)}{Green's function of the domain \(D\), found by \emph{sweeping out} the masses from one circle after another.}
\KSym{PO07a-29}{4, p.~29}{\(u_n,\quad u_n^{\prime}\)}{The successive approximations to Green's function. The number below counts the steps.}
\Subhead{Modular functions}
\KSym{PO11-126}{6, p.~126}{\(\Theta,\quad m\)}{A thetafuchsian function of order \(m\): \(\Theta\left(\frac{\alpha z+\beta}{\gamma z+\delta}\right)=\Theta(z)(\gamma z+\delta)^{2m}\). It is now called a modular or automorphic form of weight \(2m\).}
\KSym{PO11-149}{6, p.~149}{\(\psi(p)\)}{The series \(\sum(\gamma z+\delta)^{-2m}e^{-2ip\pi\frac{\alpha z+\beta}{\gamma z+\delta}}\) over the modular group.}
\KSym{PO11-148}{6, p.~148}{\(J(m,x)\)}{A Bessel function as Poincar\'e normalizes it.}
\Subhead{The theorem of geometry}
\KSym{PO12-500}{7, p.~500}{\(T,\quad X,\ Y\)}{The transformation of the ring, and the polar coordinates of the image of the point \((x,y)\). Here \(x\) is the distance from the center and \(y\) the angle.}
\KSym{PO12-500}{7, p.~500}{\(a,\quad b\)}{The radii of the outer and of the inner circle.}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood 42 that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{1}{or-f-PO87-406}{1, p.~406}{autre substitution \Hl{linéraire}}{autre substitution \Hl{linéaire}}{}
\Mis{2}{or-f-PO87-410}{1, p.~410}{forme \(T_iS_k\) et \Hl{\(K\)} peut prendre \(n\)}{forme \(T_iS_k\) et \Hl{\(k\)} peut prendre \(n\)}{}
\Mis{3}{or-f-PO87-411}{1, p.~411}{\(\Hl{T^{(n)}}S_n\)}{\(\Hl{T_1^{(n)}}S_n\)}{so in the other entries of the row}
\Mis{4}{or-f-PO87-412}{1, p.~412}{Donc l'indice \(c\) par rapport au}{Donc l'indice \Hl{de }\(c\) par rapport au}{}
\MisW{5}{or-f-PO87-413}{1, p.~413}{autres. Cette \Hl{subdivistion} sera tout}{autres. Cette \Hl{subdivision} sera tout}{}
\MisW{6}{or-f-PO87-415}{1, p.~415}{réelles quelconques telles \Hl{que:}}{réelles quelconques telles \Hl{que:\(\alpha\delta-\beta\gamma=1\).}}{The condition has dropped out; so on p.~\Go{en-f-PO87-407}{407}.}
\Mis{7}{or-f-PO87-415}{1, p.~415}{\(\Phi S\tau T=\Hl{F_1}T\)}{\(\Phi S\tau T=\Hl{F}T\)}{\(F=\Phi S\tau\) just before}
\Mis{8}{or-f-PO87-415}{1, p.~415}{\(\Hl{T^{-1}T'}\)}{\(\Hl{T'T^{-1}}\)}{\(FT=FT'\) gives \(F=FT'T^{-1}\)}
\Mis{9}{or-f-PO87-417}{1, p.~417}{du \Hl{dernier plan} situé au-dessus}{du \Hl{demi-plan} situé au-dessus}{so in the next sentence}
\Mis{10}{or-f-PO87-418}{1, p.~418}{\(\displaystyle \begin{vmatrix} \cos^2\varphi & +\frac{1}{2}\sin^2\varphi & \sin^2\varphi \\ -\sin^2\varphi & \cos^2\varphi & \sin^2\varphi \\ \sin^2\varphi & -\frac{1}{2}\sin^2\varphi & \cos^2\varphi \end{vmatrix}\)}{\(\displaystyle \begin{vmatrix} \cos^2\varphi & +\frac{1}{2}\sin 2\varphi & \sin^2\varphi \\ -\sin 2\varphi & \cos 2\varphi & \sin 2\varphi \\ \sin^2\varphi & -\frac{1}{2}\sin 2\varphi & \cos^2\varphi \end{vmatrix}\)}{From the matrix of p.~\Go{en-f-PO87-407}{407}. As there, rows and columns must also be exchanged; only then is \(H\) unaltered.}
\Mis{11}{or-f-PO87-420}{1, p.~420}{\(g'T'^{-1}\tau^{-1}=\Hl{T'^{-1}gT'}\)}{\(g'T'^{-1}\tau^{-1}=\Hl{\tau g\tau^{-1}}\)}{from \(g'=T'^{-1}gT'\)}
\MisW{12}{or-f-PO87-425}{1, p.~425}{premières par la transformation \Hl{\(T\)}.}{premières par la transformation \Hl{\(T'\)}.}{\(F'=FT'\)}
\Mis{13}{or-f-PO87-426}{1, p.~426}{\(A\Hl{<}1\)}{\(A\Hl{>}1\)}{\(A\) is a positive integer other than 1}
\Mis{14}{or-f-PO87-430}{1, p.~430}{n'altérera pas \Hl{\(z\)}, ni par conséquent}{n'altérera pas \Hl{\(x\)}, ni par conséquent}{The unaltered form of p.~\Go{en-f-PO87-429}{429} is \(\alpha_1x+\beta_1y+\gamma_1z\), here the first variable.}
\Mis{15}{or-f-PO87-430}{1, p.~430}{\(\Hl{A_1x^2+A_2y^2}\)}{\(\Hl{A_2y^2+A_3z^2}\)}{the sum of two squares that is left when \(A_1x^2\) has been taken away}
\Mis{16}{or-f-PO87-431}{1, p.~431}{substitution \Hl{\(\lambda\)}; ces multiplicateurs}{substitution \Hl{\(S\)}; ces multiplicateurs}{}
\Mis{17}{or-f-PO87-439}{1, p.~439}{\(-\alpha\beta\beta''\Hl{\gamma''}-\alpha\beta'\beta''\gamma\)}{\(-\alpha\beta\beta''\Hl{\gamma'}-\alpha\beta'\beta''\gamma\)}{\(\beta\beta''\) goes with \(\gamma'\), as the neighbouring terms show; checked with numbers.}
\MisW{18}{or-f-PO87-440}{1, p.~440}{\Hl{\(T^{-1}ST\), transformée de \(S\) par \(T\)},}{\Hl{\(TST^{-1}\), transformée de \(S\) par \(T^{-1}\)},}{The first row of \(T\) is the unaltered form, so \(TST^{-1}\) leaves \(x\) unaltered.}
\Mis{19}{or-f-PO87-445}{1, p.~445}{\(\Hl{z}=z_1'+\beta x'\)}{\(\Hl{z'}=z_1'+\beta x'\)}{}
\Mis{20}{or-f-PO87-448}{1, p.~448}{\(\Hl{-0}\)}{\(\Hl{0}\)}{}
\Mis{21}{or-f-PO87-448}{1, p.~448}{\(a=d=\Hl{1}\)}{\(a=d=\Hl{-1}\)}{so \(2-a-d=4\)}
\Mis{22}{or-f-PO87-450}{1, p.~450}{\(A\Hl{x}+A'(y^2+z^2-xy-xz\)}{\(A\Hl{x^2}+A'(y^2+z^2-xy-xz\)}{the forms are quadratic; so on p.~\Go{en-f-PO87-453}{453}}
\Mis{23}{or-f-PO87-451}{1, p.~451}{celui de la \Hl{troisième} à \(3AB^2\) (en}{celui de la \Hl{cinquième} à \(3AB^2\) (en}{\(3AB^2\) is the determinant of \(Ax^2+2B(y^2+yz+z^2)\), the fifth form}
\Mis{24}{or-f-PO87-452}{1, p.~452}{\(y_1^2+\Hl{2B+y_1z_1}-(2B'\)}{\(y_1^2+\Hl{2By_1z_1}-(2B'\)}{from (1) with \(y=y_1+x_1\), \(z=z_1+x_1\), \(x=2x_1\)}
\Mis{25}{or-f-PO87-455}{1, p.~455}{\(\Hl{A}a^2+2B'b+2B''a=A'\)}{\(\Hl{A'}a^2+2B'b+2B''a=A'\)}{\(y^2\), with the coefficient \(A'\), becomes \((ax+y)^2\)}
\Mis{26}{or-f-PO87-459}{1, p.~459}{\(F(z\Hl{,} S)\)}{\(F(z S)\)}{the function of \(zS\), as the next sentence explains; so everywhere on pp.~\Go{en-f-PO87-459}{459} to \Go{en-f-PO87-462}{462}}
\MisW{27}{or-f-PO98-140}{2, p.~140}{l'arc \Hl{infiment} petit correspondant.}{l'arc \Hl{infiniment} petit correspondant.}{}
\Mis{28}{or-f-PO98-143}{2, p.~143}{\(\displaystyle \frac{dZ'}{\Hl{\partial z}}=0\)}{\(\displaystyle \frac{dZ'}{\Hl{dz}}=0\)}{so everywhere else}
\Mis{29}{or-f-PO98-143}{2, p.~143}{rapport à \Hl{\(Z'\)}, \(u''\) ne deviendra}{rapport à \Hl{\(Z\)}, \(u''\) ne deviendra}{\(u\) belongs to \(Z\), \(u'\) to \(Z'\); so on p.~\Go{en-f-PO98-144}{144}}
\Mis{30}{or-f-PO98-144}{2, p.~144}{correspondante de \Hl{\(z\)}, la fonction}{correspondante de \Hl{\(Z\)}, la fonction}{on p.~\Go{en-f-PO98-145}{145} \(Z-A\) begins with \((z-a)^n\)}
\Mis{31}{or-f-PO98-146}{2, p.~146}{\(\displaystyle =\frac{a}{z-a}+\frac{a_0}{\Hl{z-a_0}}+1\)}{\(\displaystyle =\frac{a}{z-a}+\frac{a_0}{\Hl{z_0-a_0}}+1\)}{from the left side, by calculation}
\MisW{32}{or-f-PO98-149}{2, p.~149}{surface est \Hl{telle} que la représentation}{surface est \Hl{tel} que la représentation}{agrees with "le mode"}
\Mis{33}{or-f-PO98-150}{2, p.~150}{\(\displaystyle \frac{df}{d\Hl{Z}}=0\)}{\(\displaystyle \frac{df}{d\Hl{Z'}}=0\)}{so on pp.~\Go{en-f-PO98-142}{142} and \Go{en-f-PO98-156}{156}; \(f=Z-Z'^2\) at the origin shows it. \(Z\) and \(Z'\) are exchanged in the next two conditions too}
\Mis{34}{or-f-PO98-152}{2, p.~152}{qui revient au \Hl{même} point \(Z\) et}{qui revient au \Hl{même au} point \(Z\) et}{so three lines below: "ou, ce qui revient au même, au point \(Z_1\)"}
\Mis{35}{or-f-PO98-156}{2, p.~156}{\(\displaystyle \log\frac{\Hl{d\Omega'}}{d\omega}=\infty\)}{\(\displaystyle \log\frac{\Hl{d\Omega''}}{d\omega}=\infty\)}{the condition concerns the functions \(Z''\)}
\Mis{36}{or-f-PO98-158}{2, p.~158}{\(\displaystyle U + \frac{2n-2}{\Hl{2}}\log\frac{\rho.MP}{\varepsilon}\)}{\(\displaystyle U + \frac{2n-2}{\Hl{n}}\log\frac{\rho.MP}{\varepsilon}\)}{so in the expression before}
\Mis{37}{or-f-PO98-161}{2, p.~161}{petites courbes \Hl{\(u\)} puisse prendre}{petites courbes \Hl{\(Du\)} puisse prendre}{the integral of \(Du\) is negative; so at the end of the sentence}
\Mis{38}{or-f-PO98-163}{2, p.~163}{D'autre part \Hl{\(U'\)}, étant fini,}{D'autre part \Hl{\(U\)}, étant fini,}{its maximum and minimum are \(U_1\) and \(U_0\)}
\Mis{39}{or-f-PO98-163}{2, p.~163}{que \(\Phi\) \Hl{soit} toujours positif,}{que \(\Phi\) \Hl{ne soit pas} toujours positif,}{the case where \(\Phi\) is always positive is settled before; so on p.~\Go{en-f-PO98-164}{164}}
\Mis{40}{or-f-PO98-164}{2, p.~164}{\(\Hl{\varphi} + D\eta\)}{\(\Hl{\Phi} + D\eta\)}{from the equation just before}
\Mis{41}{or-f-PO98-168}{2, p.~168}{\(\displaystyle \frac{df}{dZ} \Hl{=} 0\)}{\(\displaystyle \frac{df}{dZ} \Hl{\gtrless} 0\)}{\emph{Uncertain.} If both vanish the point is double, the case treated next; here \(\frac{df}{dZ}\) must not be zero. Which sign or words were meant is uncertain.}
\Mis{42}{or-f-PO98-175}{2, p.~175}{\(\displaystyle \lambda\int \eta(u_1+c_1) d\omega + \ldots = \Hl{0}\)}{\(\displaystyle \lambda\int \eta(u_1+c_1) d\omega + \ldots = \Hl{\int \psi d\omega}\)}{by (3) the first integral is \(\int\psi d\omega\), the others are zero; so the next equation can be solved}
\Mis{43}{or-f-PO98-176}{2, p.~176}{\(Du = \lambda\eta u - \Hl{\lambda\varphi} - \lambda\psi\)}{\(Du = \lambda\eta u - \Hl{\varphi} - \lambda\psi\)}{equation (1), p.~\Go{en-f-PO98-173}{173}}
\Mis{44}{or-f-PO98-182}{2, p.~182}{\(\displaystyle \frac{\lambda^{2}\log^{2}x}{1.2} + \ldots + \frac{\lambda^{n}\log^{n}x}{1.2\ldots n}\)}{\(\displaystyle \frac{\lambda^{2}\log^{2}x}{1.2} + \ldots + \frac{\lambda^{n}\log^{n}x}{1.2\ldots n}\Hl{+ \ldots}\)}{the series is infinite}
\Mis{45}{or-f-PO98-184}{2, p.~184}{\(\displaystyle  \zeta_1 < \beta'\frac{1}{KM_1^{2}|\log^{3}KM_1|}\)}{\(\displaystyle \begin{array}{@{}l@{}} |G| < \beta\left|\log\frac{MM_1}{KM_1}\right|, \\\zeta_1 < \beta'\frac{1}{KM_1^{2}|\log^{3}KM_1|}\end{array}\)}{\emph{Uncertain.} \(\beta\), used in \(b\), is defined nowhere; presumably this bound fell out. (It holds only up to a term of the order of \(MK\).)}
\Mis{46}{or-f-PO98-184}{2, p.~184}{\(b = \beta\beta'\Hl{\beta'}\)}{\(b = \beta\beta'\Hl{\beta''}\)}{\(\beta''\) comes from the bound for \(d\omega_1\)}
\MisW{47}{or-f-PO98-184}{2, p.~184}{\(M_1\), \Hl{l'intégrale} à l'intérieur}{\(M_1\), \Hl{l'intégrale sera étendue} à l'intérieur}{\emph{Uncertain.} The verb is missing; its wording is a guess}
\MisW{48}{or-f-PO98-184}{2, p.~184}{cercle de rayon \Hl{\(1\)}, et dont le centre}{cercle de rayon \Hl{\(R\)}, et dont le centre}{\(\rho\) goes from \(0\) to \(R\); so on p.~\Go{en-f-PO98-186}{186}}
\Mis{49}{or-f-PO98-185}{2, p.~185}{cercle de rayon \Hl{\(1\)} en deux régions,}{cercle de rayon \Hl{\(R\)} en deux régions,}{so on p.~\Go{en-f-PO98-184}{184} (limits of integration) and p.~\Go{en-f-PO98-186}{186}}
\Mis{50}{or-f-PO98-186}{2, p.~186}{\(\displaystyle \Hl{\int_{0}} = \int_{0}^{r} + \int_{r}^{R_0} + \int_{R_0}^{R}\)}{\(\displaystyle \Hl{\int_{0}^{R}} = \int_{0}^{r} + \int_{r}^{R_0} + \int_{R_0}^{R}\)}{the upper limit is missing}
\Mis{51}{or-f-PO98-186}{2, p.~186}{à la \Hl{troisième} intégrale prise}{à la \Hl{première} intégrale prise}{the integral from \(0\) to \(r\) is the first of the three}
\Mis{52}{or-f-PO98-187}{2, p.~187}{\(+ |\log MP_1| + \Hl{\log|KM_1|} + H\)}{\(+ |\log MP_1| + \Hl{|\log KM_1|} + H\)}{\(\log KM_1\) is negative when \(KM_1\) is small}
\MisW{53}{or-f-PO98-187}{2, p.~187}{\(KM_1\), nous \Hl{pouvons} ramener au}{\(KM_1\), nous \Hl{pouvons nous} ramener au}{the pronoun is missing}
\Mis{54}{or-f-PO98-187}{2, p.~187}{\(\displaystyle \int \Hl{\log|KM_1|}\zeta_1 d\omega_1\)}{\(\displaystyle \int \Hl{|\log KM_1|}\zeta_1 d\omega_1\)}{as in the bound for \(|G|\)}
\Mis{55}{or-f-PO98-188}{2, p.~188}{\(\displaystyle |u| < \Hl{\alpha}\gamma b'|\frac{\log MP_1}{\log MK}\)}{\(\displaystyle |u| < \gamma b'|\frac{\log MP_1}{\log MK}\)}{\(|u|<\gamma\int\zeta_1|G|d\omega_1\) (p.~\Go{en-f-PO98-183}{183}); the factor \(\alpha=b'\varepsilon\) comes in only with (4)}
\Mis{56}{or-f-PO98-189}{2, p.~189}{\(u_k| < \Hl{\beta\delta\gamma_k MK|\log MP_1|}\)}{\(\displaystyle u_k| < \Hl{b'\gamma_k\left|\frac{\log MP_1}{\log MK}\right|}\)}{from (3); \(\beta\delta\) is not defined, and \(u_k\) need not be of the order of \(MK\)}
\Mis{57}{or-f-PO98-190}{2, p.~190}{\(b'\), l'inégalité (\Hl{2}) pourra être}{\(b'\), l'inégalité (\Hl{3}) pourra être}{the bound with \(b'\) is (3), p.~\Go{en-f-PO98-188}{188}; no formula of this section is numbered (2)}
\Mis{58}{or-f-PO98-191}{2, p.~191}{\(\displaystyle \frac{\eta}{\zeta} \Hl{= \alpha}|\log MK|\)}{\(\displaystyle \frac{\eta}{\zeta} \Hl{< \frac{\alpha}{b'}}|\log MK|\)}{\emph{Uncertain.} An upper bound is meant. The next formula needs \(\frac{\alpha}{b'}\), as with \(\frac{\alpha}{b''}\) on p.~\Go{en-f-PO98-198}{198}; perhaps the author only meant \(<\alpha\).}
\Mis{59}{or-f-PO98-191}{2, p.~191}{sommet de \Hl{deuxième} espèce \(K\).}{sommet de \Hl{troisième} espèce \(K\).}{\(K\) is the vertex of the third kind, p.~\Go{en-f-PO98-182}{182}}
\Mis{60}{or-f-PO98-192}{2, p.~192}{sommets de \Hl{troisième} espèce, où}{sommets de \Hl{deuxième} espèce, où}{the only vertex of the third kind, \(K\), lies inside the curve}
\Mis{61}{or-f-PO98-195}{2, p.~195}{\(\Hl{\lambda\alpha<1}\)}{\(\Hl{\lambda(\alpha+\alpha'\varepsilon'')<1}\)}{the condition for (9) given above on this page}
\Mis{62}{or-f-PO98-197}{2, p.~197}{\(G(M,K_{1};M_{1},\Hl{P_{1}})d\omega_{1}\)}{\(G(M,K_{1};M_{1},\Hl{P_{2}})d\omega_{1}\)}{as printed it repeats the first integral; the four bounds below use \(K\), \(K_1\) with \(P_1\), \(P_2\)}
\Mis{63}{or-f-PO98-198}{2, p.~198}{\(\displaystyle \frac{\eta}{\zeta|\log MK\log \Hl{MK}|}\)}{\(\displaystyle \frac{\eta}{\zeta|\log MK\log \Hl{MK_{1}}|}\)}{so in the bound for \(|u|\) above and on p.~\Go{en-f-PO98-199}{199}}
\Mis{64}{or-f-PO98-199}{2, p.~199}{\(\Hl{\mu_{1}'}<c'\gamma_{0}\)}{\(\Hl{|\mu_{1}'|}<c'\gamma_{0}\)}{the bound is used for the absolute value on p.~\Go{en-f-PO98-200}{200}}
\Mis{65}{or-f-PO98-200}{2, p.~200}{\(\displaystyle h=\int\zeta_{1}\Hl{g}d\omega_{1}\)}{\(\displaystyle h=\int\zeta_{1}\Hl{|g|}d\omega_{1}\)}{\(g\) changes its sign; the bound for \(\int\varphi_1'gd\omega_1\) needs \(|g|\)}
\Mis{66}{or-f-PO98-200}{2, p.~200}{\(\displaystyle h'=\Hl{\int\psi_{1}gd\omega_{1}}\)}{\(\displaystyle h'=\Hl{\left|\int\psi_{1}gd\omega_{1}\right|}\)}{\emph{Uncertain.} \(h'\) may be negative, but the three bounds below need it positive; one may also write \(|h'|\) in each of them}
\Mis{67}{or-f-PO98-200}{2, p.~200}{\(\displaystyle \Hl{\mu_{1}\left|\frac{\psi}{\zeta}\right|+\mu_{1}'\left|\frac{\psi'}{\zeta}\right|}\)}{\(\displaystyle \Hl{\mu_{1}\frac{\psi}{\zeta}+\mu_{1}'\frac{\psi'}{\zeta}}\)}{from the equation for \(\zeta\varphi_0'\), p.~\Go{en-f-PO98-199}{199}}
\Mis{68}{or-f-PO98-200}{2, p.~200}{\(\displaystyle u_{k}|<\frac{b''\gamma_{k}}{|\log MK.\log MK_{1}|},\)}{\(\displaystyle \Hl{|}u_{k}|<\frac{b''\gamma_{k}}{|\log MK.\log MK_{1}|},\)}{the first stroke is not printed}
\Mis{69}{or-f-PO98-200}{2, p.~200}{\(\displaystyle \sum\Hl{\lambda_{k}}u_{k}\)}{\(\displaystyle \sum\Hl{\lambda^{k}}u_{k}\)}{}
\MisW{70}{or-f-PO98-201}{2, p.~201}{Enfin \(v\) est \Hl{partout} fini ainsi que}{Enfin \(v\) est \Hl{partout, sauf au point \(K\),} fini ainsi que}{so on p.~\Go{en-f-PO98-191}{191}}
\Mis{71}{or-f-PO98-205}{2, p.~205}{\([\varphi-\mu(Dv-\lambda\eta v)],\text{(\Hl{16})}\)}{\([\varphi-\mu(Dv-\lambda\eta v)],\text{(\Hl{17})}\)}{so called on p.~\Go{en-f-PO98-206}{206}; (16) stands on p.~\Go{en-f-PO98-204}{204}}
\Mis{72}{or-f-PO98-209}{2, p.~209}{trouver une fonction \Hl{\(u\)} telle que}{trouver une fonction \Hl{\(v\)} telle que}{the function is called \(v\) in all that follows}
\Mis{73}{or-f-PO98-209}{2, p.~209}{\(\Hl{Du}=-\Phi_{1}\)}{\(\Hl{Dv}=-\Phi_{1}\)}{the function is called \(v\) in all that follows}
\Mis{74}{or-f-PO98-215}{2, p.~215}{\(\Hl{C}=J+c\)}{\(\Hl{u}=J+c\)}{\(u\), \(J\), \(c\) are the sums of the three series}
\Mis{75}{or-f-PO98-216}{2, p.~216}{\(\displaystyle \left|\frac{\lambda}{\alpha}\max\left|\frac{\psi}{\theta}\right|\right|\Hl{>}\log 4-1\)}{\(\displaystyle \left|\frac{\lambda}{\alpha}\max\left|\frac{\psi}{\theta}\right|\right|\Hl{<}\log 4-1\)}{condition of convergence on p.~\Go{en-f-PO98-213}{213}; so also in the next formulas}
\Mis{76}{or-f-PO98-217}{2, p.~217}{espèces où \(\theta\) devient \Hl{iufini};}{espèces où \(\theta\) devient \Hl{infini};}{}
\Mis{77}{or-f-PO98-217}{2, p.~217}{\(\displaystyle \beta>\Hl{\frac{\psi}{\theta}}>\alpha\)}{\(\displaystyle \beta>\Hl{\frac{\varphi}{\theta}}>\alpha\)}{the line before speaks of \(\frac{\varphi}{\theta}\); \(\psi\) is introduced only afterwards}
\Mis{78}{or-f-PO98-222}{2, p.~222}{à l'axe des \Hl{\(Z\)}}{à l'axe des \Hl{\(Z'\)}}{the excluded points are those with \(\frac{dZ}{dZ'}=0\); so on p.~\Go{en-f-PO98-142}{142}}
\Mis{79}{or-f-PO98-222}{2, p.~222}{est parallèle à l'axe des \Hl{\(Z\)}, on a}{est parallèle à l'axe des \Hl{\(Z'\)}, on a}{\(\frac{dZ}{dZ'}=0\) means a tangent parallel to the axis of \(Z'\); so on p.~\Go{en-f-PO98-142}{142}}
\Mis{80}{or-f-PO98-225}{2, p.~225}{\(\displaystyle \log\Hl{\frac{d\Omega}{d\omega'}-\log\frac{d\Omega'}{d\Omega}}-h\)}{\(\displaystyle \log\Hl{\frac{d\Omega}{d\Omega'}-\log\frac{d\Omega'}{d\omega}}-h\)}{so in the formulas that follow on this page}
\Mis{81}{or-f-PO98-229}{2, p.~229}{\(\displaystyle =\Hl{\frac{1}{2}}(\frac{d^{2}u}{dX^{2}}+\frac{2d^{2}u}{idXdY}\)}{\(\displaystyle =\Hl{\frac{1}{4}}(\frac{d^{2}u}{dX^{2}}+\frac{2d^{2}u}{idXdY}\)}{the operation of the line before, done twice}
\Mis{82}{or-f-PO01-172}{3, p.~172}{\(\Hl{2}n\alpha+p_1(\alpha_1-\alpha)+\ldots+p_q\)}{\(\Hl{3}n\alpha+p_1(\alpha_1-\alpha)+\ldots+p_q\)}{differences of two values of (1), p.~\Go{en-f-PO01-170}{170}}
\Mis{83}{or-f-PO01-175}{3, p.~175}{\(-(\Hl{\alpha_1,}+\alpha_2+\ldots+\alpha_{m-1})\)}{\(-(\Hl{\alpha_1}+\alpha_2+\ldots+\alpha_{m-1})\)}{a sum, printed correctly at the foot of the page}
\MisW{84}{or-f-PO01-175}{3, p.~175}{\(\Hl{-\alpha_2+(\alpha_1-\alpha)=-\{-(m-2)\alpha-[-\alpha_2-\alpha_1-(m-3)\alpha]\}}\)}{\(\Hl{\alpha_2+(\alpha_1-\alpha)=-\{(m-2)\alpha+[-\alpha_2-\alpha_1-(m-3)\alpha]\}}\)}{three wrong signs: minus the sum of \(m-1\) rational arguments; for \(m=4\) the formula on p.~\Go{en-f-PO01-174}{174}}
\MisW{85}{or-f-PO01-178}{3, p.~178}{en vertu \Hl{du} raisonnement, et elle}{en vertu \Hl{du même} raisonnement, et elle}{\emph{Uncertain.} A word is missing; the reasoning is that of § II, quoted also on p.~\Go{en-f-PO01-176}{176}}
\Mis{86}{or-f-PO01-179}{3, p.~179}{un autre point \Hl{qni} est unique et}{un autre point \Hl{qui} est unique et}{}
\Mis{87}{or-f-PO01-179}{3, p.~179}{\(\Hl{p>3}\)}{\(\Hl{p\geqq 3}\)}{proved for \(p\geqq 3\); the case \(p=3\) is used just before}
\Mis{88}{or-f-PO01-180}{3, p.~180}{\(\Hl{\alpha'-\alpha}+k\)}{\(\Hl{\alpha'=\alpha}+k\)}{so \(\alpha_i'=\alpha_i+k\) on p.~\Go{en-f-PO01-181}{181}}
\Mis{89}{or-f-PO01-181}{3, p.~181}{\(\Hl{\alpha_9}\)}{\(\Hl{\alpha_q}\)}{the fundamental points are \(\alpha,\alpha_1,\ldots,\alpha_q\), pp.~\Go{en-f-PO01-171}{171}, \Go{en-f-PO01-174}{174}}
\Mis{90}{or-f-PO01-181}{3, p.~181}{\((i=1,2,\ldots,\Hl{9})\)}{\((i=1,2,\ldots,\Hl{q})\)}{as in \(\alpha_1,\ldots,\alpha_q\), pp.~\Go{en-f-PO01-171}{171}, \Go{en-f-PO01-174}{174}}
\Mis{91}{or-f-PO01-183}{3, p.~183}{points \(N_1\), \Hl{\(N_3\)}, \(N_3\) ayant pour}{points \(N_1\), \Hl{\(N_2\)}, \(N_3\) ayant pour}{}
\Mis{92}{or-f-PO01-183}{3, p.~183}{\(\Hl{N_2''}\)}{\(\Hl{N_2'}\)}{so in the next sentence}
\Mis{93}{or-f-PO01-183}{3, p.~183}{coefficients de \Hl{\(Y\)} étant entiers}{coefficients de \Hl{\(Y_1\)} étant entiers}{the conic is \(Y_1=0\); so \(X_1\) above}
\Mis{94}{or-f-PO01-183}{3, p.~183}{coefficients de \Hl{\(Z\)} étant entiers}{coefficients de \Hl{\(Z_1\)} étant entiers}{the conic is \(Z_1=0\); so \(X_1\) above}
\Mis{95}{or-f-PO01-189}{3, p.~189}{\(Z)+\gamma Z_0(X,Y,Z)=\Hl{D\eta}\)}{\(Z)+\gamma Z_0(X,Y,Z)=\Hl{D\eta'}\)}{from (6), p.~\Go{en-f-PO01-186}{186}; so used on p.~\Go{en-f-PO01-190}{190}}
\Mis{96}{or-f-PO01-192}{3, p.~192}{\(\Hl{-3k}\)}{\(\Hl{3k}\)}{\(\varepsilon_1+\varepsilon_2+\varepsilon_3=3k\) on p.~\Go{en-f-PO01-190}{190}}
\Mis{97}{or-f-PO01-192}{3, p.~192}{\(\Hl{-3k}\)}{\(\Hl{3k}\)}{base points with the sum \(3k\) give the shift \(k\), p.~\Go{en-f-PO01-190}{190}}
\Mis{98}{or-f-PO01-193}{3, p.~193}{\(\displaystyle \frac{\xi}{X}=\frac{\eta}{Y}=\frac{\Hl{\xi}}{Z}\)}{\(\displaystyle \frac{\xi}{X}=\frac{\eta}{Y}=\frac{\Hl{\zeta}}{Z}\)}{as in (1), p.~\Go{en-f-PO01-190}{190}}
\Mis{99}{or-f-PO01-194}{3, p.~194}{\(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\)\Hl{ \(u\)} et \(w\) je puis}{\(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\)\Hl{, \(v\)} et \(w\) je puis}{\(v\) and \(w\) are the rational pair; \(v+w=-u\) gives the sixth point \(u+3k\)}
\Mis{100}{or-f-PO01-195}{3, p.~195}{\(\alpha+\Hl{2}n\alpha+p_1(\alpha_1-\alpha)+p_2\)}{\(\alpha+\Hl{3}n\alpha+p_1(\alpha_1-\alpha)+p_2\)}{formula (1) on p.~\Go{en-f-PO01-170}{170}}
\MisW{101}{or-f-PO01-196}{3, p.~196}{période, de telle façon que pour \Hl{\(s<q\)}}{période, de telle façon que pour \Hl{\(s>h\)}}{the indices meant are \(h+1, h+2, \ldots, q\)}
\Mis{102}{or-f-PO01-197}{3, p.~197}{correspondant \Hl{de} second système,}{correspondant \Hl{du} second système,}{}
\Mis{103}{or-f-PO01-197}{3, p.~197}{\(\displaystyle =\frac{\mu\omega}{m_q}+\frac{\nu\omega}{3}=(\alpha_q-\alpha\)}{\(\displaystyle =\frac{\mu\omega}{m_q}+\frac{\nu\omega}{3}=\Hl{\mu}(\alpha_q-\alpha\)}{\(\frac{\omega}{m_q}=\alpha_q-\alpha\), so the first term is \(\mu(\alpha_q-\alpha)\)}
\Mis{104}{or-f-PO01-198}{3, p.~198}{\(y=x^2-zx+\Hl{x^2}=0\)}{\(y=x^2-zx+\Hl{z^2}=0\)}{\(x^3+z^3=0\) without the factor \(x+z\)}
\Mis{105}{or-f-PO01-198}{3, p.~198}{\(\displaystyle \frac{y}{\eta^2-\eta\zeta+\zeta^2}=\frac{z}{\zeta^2+\xi\zeta-\Hl{\zeta^2}}\)}{\(\displaystyle \frac{y}{\eta^2-\eta\zeta+\zeta^2}=\frac{z}{\zeta^2+\xi\zeta-\Hl{\eta^2}}\)}{recalculated from the transformation}
\Mis{106}{or-f-PO01-198}{3, p.~198}{\(\zeta^2-2\eta^2+2\eta\Hl{\xi})+\xi^2(\eta+\zeta\)}{\(\zeta^2-2\eta^2+2\eta\Hl{\zeta})+\xi^2(\eta+\zeta\)}{recalculated from the transformation}
\MisW{107}{or-f-PO01-203}{3, p.~203}{j'appelle \(C\), sera \Hl{lui même} rationnel.}{j'appelle \(C\), sera \Hl{lui-même} rationnel.}{}
\Mis{108}{or-f-PO01-204}{3, p.~204}{\(\Hl{C_1'}\)}{\(\Hl{C'}\)}{the image under \(T\) is \(C'\) in the next lines; \(C_1'\) is the image under \(T_1\)}
\Mis{109}{or-f-PO01-204}{3, p.~204}{quels cas \Hl{appartiendront-ils} à la}{quels cas \Hl{appartiendront-elles} à la}{the subject is "les deux cubiques"}
\Mis{110}{or-f-PO01-205}{3, p.~205}{\(\sum u'\), leurs \Hl{transformées} par \(T_1\)}{\(\sum u'\), leurs \Hl{transformés} par \(T_1\)}{of the points, as in the lines before and after}
\Mis{111}{or-f-PO01-206}{3, p.~206}{que la relation \Hl{(4')} a lieu si les}{que la relation \Hl{(4)} a lieu si les}{the relation is numbered (4) here and on p.~\Go{en-f-PO01-196}{196}}
\Mis{112}{or-f-PO01-207}{3, p.~207}{les valeurs \Hl{\(\frac{1}{2}\) et \(\frac{2}{2}\)} ne sont}{les valeurs \Hl{\(\frac{1}{3}\) et \(\frac{2}{3}\)} ne sont}{the \(p\) are thirds of integers, p.~\Go{en-f-PO01-206}{206}}
\Mis{113}{or-f-PO01-207}{3, p.~207}{\(\displaystyle p''-2p'=\frac{2}{3}-2\left(\Hl{\frac{2}{3}}\right)\)}{\(\displaystyle p''-2p'=\frac{2}{3}-2\left(\Hl{\frac{1}{3}}\right)\)}{with \(p'=\frac{1}{3}\), \(p''=\frac{2}{3}\); as printed the difference is not an integer}
\Mis{114}{or-f-PO01-209}{3, p.~209}{\(\Hl{p_n'}\equiv p_h''\)}{\(\Hl{p_h'}\equiv p_h''\)}{the two systems are \(p_h'\) and \(p_h''\) in the line before}
\Mis{115}{or-f-PO01-210}{3, p.~210}{\(\Hl{1}-\varepsilon\)}{\(\Hl{3}-\varepsilon\)}{a curve of order \(j+1\) meets the cubic in \(3j+3\) points}
\Mis{116}{or-f-PO01-210}{3, p.~210}{\(\Hl{3j+1=K+(1-\varepsilon)}\)}{\(\Hl{3j+3=K+(3-\varepsilon)}\)}{a curve of order \(j+1\) meets the cubic in \(3j+3\) points}
\Mis{117}{or-f-PO01-212}{3, p.~212}{substitutions dans \(X\), \(Y\), \(Z\)}{substitutions dans \Hl{\(A\),}\(X\), \(Y\), \(Z\)}{\(A_0\) is among the results; so on p.~\Go{en-f-PO01-218}{218}}
\Mis{118}{or-f-PO01-213}{3, p.~213}{\(b\) et \(\alpha\beta\gamma\); \Hl{\(\mu^3\)} celui de \(c\) et}{\(b\) et \(\alpha\beta\gamma\); \Hl{\(\mu_3\)} celui de \(c\) et}{}
\Mis{119}{or-f-PO01-213}{3, p.~213}{\(\displaystyle \Hl{A_3^0}=\delta^3(\mu_1\mu_2\mu_3)^3(\frac{\alpha\beta\gamma}{\mu_1\mu_2\mu_3}\)}{\(\displaystyle \Hl{A_0^3}=\delta^3(\mu_1\mu_2\mu_3)^3(\frac{\alpha\beta\gamma}{\mu_1\mu_2\mu_3}\)}{}
\Mis{120}{or-f-PO01-213}{3, p.~213}{\(Y_0=\Hl{\eta_0^2}\mu_2\alpha\gamma\delta\)}{\(Y_0=\Hl{\eta_0^3}\mu_2\alpha\gamma\delta\)}{\(\frac{b}{\mu_2}=\eta_0^3\); so on p.~\Go{en-f-PO01-214}{214}}
\Mis{121}{or-f-PO01-213}{3, p.~213}{\(A_0=\delta\mu_1\mu_2\mu_3\Hl{\omega}\xi_0\eta_0\zeta_0\)}{\(A_0=\delta\mu_1\mu_2\mu_3\Hl{\omega^2}\xi_0\eta_0\zeta_0\)}{cube root of \(\left(\frac{\alpha\beta\gamma}{\mu_1\mu_2\mu_3}\right)^2=\omega^6\)}
\Mis{122}{or-f-PO01-214}{3, p.~214}{point \(\xi_0\), \(\eta_0\), \Hl{\(\xi_0\)} sera un point}{point \(\xi_0\), \(\eta_0\), \Hl{\(\zeta_0\)} sera un point}{}
\Mis{123}{or-f-PO01-216}{3, p.~216}{\(\displaystyle \Hl{\frac{\omega_1}{3}}\)}{\(\displaystyle \Hl{\frac{\omega_1'}{3}}\)}{the three points \(\xi=0\)}
\Mis{124}{or-f-PO01-216}{3, p.~216}{\(\displaystyle u=\Hl{\frac{\omega_1}{2}}\)}{\(\displaystyle u=\Hl{\frac{\omega_1}{3}}\)}{the three points \(\eta=0\)}
\Mis{125}{or-f-PO01-216}{3, p.~216}{\(\displaystyle \Hl{\frac{\omega_1+\omega_1'}{3}}\)}{\(\displaystyle \Hl{\frac{2\omega_1+\omega_1'}{3}}\)}{the three points \(\zeta=0\)}
\Mis{126}{or-f-PO01-220}{3, p.~220}{\(Z_0=h_3\Hl{\zeta_3^0}\)}{\(Z_0=h_3\Hl{\zeta_0^3}\)}{}
\Mis{127}{or-f-PO01-220}{3, p.~220}{\(A_0=\Hl{h}\xi_0\eta_0\zeta_0\)}{\(A_0=\Hl{k}\xi_0\eta_0\zeta_0\)}{so in the next formulas and on p.~\Go{en-f-PO01-214}{214}}
\Mis{128}{or-f-PO01-220}{3, p.~220}{\(\displaystyle \mu_3\Hl{\sqrt[3]{\frac{\alpha\beta\gamma}{\mu_1\mu_2\mu_3}}}\)}{\(\displaystyle \mu_3\Hl{\lambda_1\lambda_2\lambda_3\sqrt[3]{\left(\frac{\alpha\beta\gamma}{\mu_1\mu_2\mu_3}\right)^2}}\)}{from \(A_0^3=X_0Y_0Z_0\), that is \(k^3=h_1h_2h_3\)}
\Mis{129}{or-f-PO01-222}{3, p.~222}{\Hl{fonction rationnelle} ordinaire.}{\Hl{quantité rationnelle} ordinaire.}{\emph{Uncertain.} \(U\) is a number, the product of four conjugates; the wording is uncertain, perhaps "un nombre rationnel"}
\Mis{130}{or-f-PO01-225}{3, p.~225}{degré de \Hl{\(\lambda\Big)\)} sont des fonctions}{degré de \Hl{\(Y\Big)\)} sont des fonctions}{\(\sum\lambda_i=nq\) is the degree of \(Y^n\)}
\Mis{131}{or-f-PO01-226}{3, p.~226}{\(\displaystyle \rho_i=\frac{2i\pi\beta_i'}{\Hl{n}}\)}{\(\displaystyle \rho_i=\frac{2i\pi\beta_i'}{\Hl{n\omega}}\)}{\(n\rho_i\omega=2i\pi\beta_i'\)}
\Mis{132}{or-f-PO01-226}{3, p.~226}{\(\displaystyle \frac{2i\pi\beta_i'}{n}\Hl{+}a'u+b'-a\)}{\(\displaystyle \frac{2i\pi\beta_i'}{n}\Hl{\quad\text{ou}\quad}a'u+b'-a\)}{two separate increments: the first term belongs to \(\omega\), all the rest to \(\omega'\)}
\Mis{133}{or-f-PO01-226}{3, p.~226}{\(\displaystyle w_i+\frac{2i\pi\beta_i'\omega'}{n\Hl{\omega'}}=a'\)}{\(\displaystyle w_i+\frac{2i\pi\beta_i'\omega'}{n\Hl{\omega}}=a'\)}{the term is \(\rho_i\omega'\)}
\Mis{134}{or-f-PO01-227}{3, p.~227}{\(\Hl{\gamma\beta_i+\gamma'\beta_i'}\)}{\(\Hl{\gamma\beta_i'-\gamma'\beta_i}\)}{by the increments at the foot of p.~\Go{en-f-PO01-226}{226}: \(\frac{2i\pi\beta_i'}{n}\) for \(\omega\), \(-\frac{2i\pi\beta_i}{n}\) for \(\omega'\)}
\Mis{135}{or-f-PO01-228}{3, p.~228}{\(\displaystyle Z_k'=\xi_k(\prod\xi_i^{\gamma_i})^{-\frac{\lambda_k}{\Hl{\mu}}}\)}{\(\displaystyle Z_k'=\xi_k(\prod\xi_i^{\gamma_i})^{-\frac{\lambda_k}{\Hl{\delta}}}\)}{\(\delta=\sum\gamma_i\lambda_i\), p.~\Go{en-f-PO01-227}{227}; only so do the \(\lambda\) cancel}
\Mis{136}{or-f-PO01-228}{3, p.~228}{\(X_1^{q_1}X_2^{q_2}\ldots X_p^{\Hl{q_n}}=Y^n\)}{\(X_1^{q_1}X_2^{q_2}\ldots X_p^{\Hl{q_p}}=Y^n\)}{there are \(p\) factors}
\Mis{137}{or-f-PO01-229}{3, p.~229}{\(q_1+q_2+q_3\Hl{=}0\)}{\(q_1+q_2+q_3\Hl{\equiv}0\)}{a congruence, as everywhere else on the page}
\Mis{138}{or-f-PO01-229}{3, p.~229}{\(\lambda_1=\lambda_2=\Hl{\lambda_2}\)}{\(\lambda_1=\lambda_2=\Hl{\lambda_3}\)}{as higher up on the page}
\Mis{139}{or-f-PO01-229}{3, p.~229}{(à moins d'être \Hl{d'une} période).}{(à moins d'être \Hl{une} période).}{the difference itself is then a period; so on p.~\Go{en-f-PO01-230}{230}}
\MisW{140}{or-f-PO07a-1}{4, p.~1}{Congrès des \Hl{Mathematiciens} de Paris}{Congrès des \Hl{Mathématiciens} de Paris}{}
\Mis{141}{or-f-PO07a-1}{4, p.~1}{le même \Hl{inconvenient}; c'est ce}{le même \Hl{inconvénient}; c'est ce}{}
\Mis{142}{or-f-PO07a-2}{4, p.~2}{par une \Hl{serie} qui converge quand}{par une \Hl{série} qui converge quand}{}
\Mis{143}{or-f-PO07a-2}{4, p.~2}{Dans \Hl{la} § 4, j'introduis la fonction}{Dans \Hl{le} § 4, j'introduis la fonction}{}
\MisW{144}{or-f-PO07a-2}{4, p.~2}{convergence de la \Hl{serie}; je montre que}{convergence de la \Hl{série}; je montre que}{}
\MisW{145}{or-f-PO07a-3}{4, p.~3}{mais en la \Hl{préséntant} de manière à}{mais en la \Hl{présentant} de manière à}{}
\Mis{146}{or-f-PO07a-3}{4, p.~3}{fait la \Hl{réprésentation}. Je donne}{fait la \Hl{représentation}. Je donne}{}
\MisW{147}{or-f-PO07a-3}{4, p.~3}{rapprochera des \Hl{critère} proposés par}{rapprochera des \Hl{critères} proposés par}{}
\Mis{148}{or-f-PO07a-4}{4, p.~4}{le \(2^{\text{d}}\) \(C'\), et ayant d'ailleurs}{le \(2^{\text{d}}\) \Hl{à }\(C'\), et ayant d'ailleurs}{}
\MisW{149}{or-f-PO07a-5}{4, p.~5}{ce qui \Hl{précéde}, énoncer les conditions}{ce qui \Hl{précède}, énoncer les conditions}{}
\MisW{150}{or-f-PO07a-5}{4, p.~5}{de l'un à autre par une \emph{chaîne} d'un}{de l'un à \Hl{l'}autre par une \emph{chaîne} d'un}{}
\Mis{151}{or-f-PO07a-5}{4, p.~5}{à un point \Hl{interieur} à l'autre.}{à un point \Hl{intérieur} à l'autre.}{}
\Mis{152}{or-f-PO07a-6}{4, p.~6}{définition qui \Hl{précéde}, une infinité}{définition qui \Hl{précède}, une infinité}{}
\Mis{153}{or-f-PO07a-6}{4, p.~6}{\(D_1\), \Hl{tandisque} la réciproque}{\(D_1\), \Hl{tandis que} la réciproque}{}
\Mis{154}{or-f-PO07a-7}{4, p.~7}{alors la \Hl{fonctions} \(\mathbf{F}\) possède}{alors la \Hl{fonction} \(\mathbf{F}\) possède}{}
\MisW{155}{or-f-PO07a-7}{4, p.~7}{nous \Hl{apellerons} des \emph{éléments polaires}}{nous \Hl{appellerons} des \emph{éléments polaires}}{}
\MisW{156}{or-f-PO07a-8}{4, p.~8}{auxquels ne \Hl{correspondent} aucun point}{auxquels ne \Hl{correspond} aucun point}{}
\Mis{157}{or-f-PO07a-9}{4, p.~9}{\(C_0\), nous \Hl{prendons} pour la valeur}{\(C_0\), nous \Hl{prendrons} pour la valeur}{}
\Mis{158}{or-f-PO07a-9}{4, p.~9}{circonférence \Hl{ce de} cercle; \(u_0\)}{circonférence \Hl{de ce} cercle; \(u_0\)}{}
\Mis{159}{or-f-PO07a-9}{4, p.~9}{masses \Hl{negatives} réparties sur}{masses \Hl{négatives} réparties sur}{}
\Mis{160}{or-f-PO07a-9}{4, p.~9}{à \(C_0\), \Hl{ou} aura partout \(u_0=0\).}{à \(C_0\), \Hl{on} aura partout \(u_0=0\).}{}
\Mis{161}{or-f-PO07a-10}{4, p.~10}{éléments \Hl{de toutes les lignes \(ds\)} de}{éléments \Hl{\(ds\) de toutes les lignes} de}{\(ds\) is an element, not a line}
\MisW{162}{or-f-PO07a-10}{4, p.~10}{\(C_k\) on aura \Hl{partont} \(u_{n+1}-u_n=0\).}{\(C_k\) on aura \Hl{partout} \(u_{n+1}-u_n=0\).}{}
\Mis{163}{or-f-PO07a-11}{4, p.~11}{de masse \Hl{génératice} de \(u_{n+1}\).}{de masse \Hl{génératrice} de \(u_{n+1}\).}{}
\MisW{164}{or-f-PO07a-13}{4, p.~13}{sera donc de \(u'-u_{n+1}\), même si}{sera donc \Hl{de même }de \(u'-u_{n+1}\), même si}{as in the sentence before}
\Mis{165}{or-f-PO07a-13}{4, p.~13}{donc encore à \Hl{l'interieur} de \(C_k\)}{donc encore à \Hl{l'intérieur} de \(C_k\)}{}
\Mis{166}{or-f-PO07a-14}{4, p.~14}{le long \Hl{det} lignes \(L'\) formées}{le long \Hl{des} lignes \(L'\) formées}{}
\Mis{167}{or-f-PO07a-14}{4, p.~14}{long de ces lignes \Hl{\(L\)}, il y a aussi}{long de ces lignes \Hl{\(L'\)}, il y a aussi}{the lines in the plane of \(M'\), just called \(L'\)}
\MisW{168}{or-f-PO07a-14}{4, p.~14}{dehors de \(C_k\) \Hl{ou} aura \(u_p=u_{p+1}\); de}{dehors de \(C_k\) \Hl{on} aura \(u_p=u_{p+1}\); de}{}
\Mis{169}{or-f-PO07a-15}{4, p.~15}{que le point \Hl{\(0\)}; et on pourra les}{que le point \Hl{\(O\)}; et on pourra les}{the point \(O\), not zero}
\Mis{170}{or-f-PO07a-15}{4, p.~15}{positive à \Hl{l'interieur} de ce cercle.}{positive à \Hl{l'intérieur} de ce cercle.}{}
\Mis{171}{or-f-PO07a-15}{4, p.~15}{Si donc la \Hl{serie} converge pour un}{Si donc la \Hl{série} converge pour un}{}
\Mis{172}{or-f-PO07a-16}{4, p.~16}{alors la \Hl{serie} converge pour \(D'\),}{alors la \Hl{série} converge pour \(D'\),}{}
\Mis{173}{or-f-PO07a-16}{4, p.~16}{domaine \Hl{intermediaire} \(D_1'\),}{domaine \Hl{intermédiaire} \(D_1'\),}{}
\MisW{174}{or-f-PO07a-17}{4, p.~17}{dans \(D_1\), \Hl{on} multiples d'un domaine}{dans \(D_1\), \Hl{ou} multiples d'un domaine}{}
\MisW{175}{or-f-PO07a-17}{4, p.~17}{désignée par la \Hl{mêm} lettre dans le}{désignée par la \Hl{même} lettre dans le}{}
\Mis{176}{or-f-PO07a-17}{4, p.~17}{dire qui \Hl{soient} l'inverse d'une}{dire qui \Hl{soit} l'inverse d'une}{refers to ``fonction''}
\Mis{177}{or-f-PO07a-18}{4, p.~18}{points pour \Hl{lesquelles} les \(p\)}{points pour \Hl{lesquels} les \(p\)}{refers to ``points''}
\Mis{178}{or-f-PO07a-18}{4, p.~18}{pour cette \Hl{onction} fuchsienne la}{pour cette \Hl{fonction} fuchsienne la}{}
\Mis{179}{or-f-PO07a-18}{4, p.~18}{fonction \(y_{p+1}\); il \Hl{en} sera plus de}{fonction \(y_{p+1}\); il \Hl{n'en} sera plus de}{the negation is missing: with algebraic elements these points belong to the domain}
\Mis{180}{or-f-PO07a-19}{4, p.~19}{points de \(\Delta\), \Hl{qui} j'appellerai}{points de \(\Delta\), \Hl{que} j'appellerai}{}
\Mis{181}{or-f-PO07a-20}{4, p.~20}{\(\Hl{\mathrm{M}'}\)}{\(\Hl{M'}\)}{the same point, printed in the wrong type}
\Mis{182}{or-f-PO07a-23}{4, p.~23}{\(\displaystyle =\Hl{\int}\log\frac{(x-\alpha)(A-\alpha')}{(x-\alpha')(A-\alpha)}\)}{\(\displaystyle =\Hl{-\int}\log\frac{(x-\alpha)(A-\alpha')}{(x-\alpha')(A-\alpha)}\)}{\emph{Uncertain.} \(|z_n|\) decreases and the logarithm is negative, so negative masses \(dm\) need a minus sign (compare p.~\Go{en-f-PO07a-10}{10}); uncertain whether he means their absolute value.}
\Mis{183}{or-f-PO07a-23}{4, p.~23}{\(\displaystyle \frac{(x-\alpha)(A-\alpha')}{(x-\alpha')(A-\alpha)}\Hl{dm'}\)}{\(\displaystyle \frac{(x-\alpha)(A-\alpha')}{(x-\alpha')(A-\alpha)}\Hl{dm}\)}{the mass is \(dm=m'\,ds\), and \(m'\) its density}
\Mis{184}{or-f-PO07a-23}{4, p.~23}{\(\Hl{dm'}\)}{\(\Hl{dm}\)}{the mass on \(ds\) is \(dm=m'\,ds\) at the top of the page}
\Mis{185}{or-f-PO07a-23}{4, p.~23}{\(\Hl{y_{n+1}}=z_n\)}{\(\Hl{z_{n+1}}=z_n\)}{as in the other cases}
\Mis{186}{or-f-PO07a-24}{4, p.~24}{cercle \(p^{\text{ple}}\), \Hl{ou} aura à l'extérieur}{cercle \(p^{\text{ple}}\), \Hl{on} aura à l'extérieur}{}
\Mis{187}{or-f-PO07a-24}{4, p.~24}{\Hl{Ou} voit qu'à cause des points \(A\)}{\Hl{On} voit qu'à cause des points \(A\)}{}
\MisW{188}{or-f-PO07a-24}{4, p.~24}{théorème de \textsc{Harnack} \Hl{le} suite des \(u_n\)}{théorème de \textsc{Harnack} \Hl{la} suite des \(u_n\)}{}
\MisW{189}{or-f-PO07a-25}{4, p.~25}{vont pas \Hl{nécessaire-} en croissant}{vont pas \Hl{nécessairement} en croissant}{the end of the divided word is missing}
\Mis{190}{or-f-PO07a-25}{4, p.~25}{\(\displaystyle \int\limits_{\Hl{PM}}(dv-dv_n)<s\lambda\)}{\(\displaystyle \int\limits_{\Hl{PN}}(dv-dv_n)<s\lambda\)}{\(s\) is the length of \(PN\); \(NM\) follows}
\Mis{191}{or-f-PO07a-25}{4, p.~25}{\(m\) située \Hl{á} l'intérieur d'un cercle}{\(m\) située \Hl{à} l'intérieur d'un cercle}{}
\Mis{192}{or-f-PO07a-26}{4, p.~26}{une limite \Hl{supérieure} à la distance}{une limite \Hl{inférieure} à la distance}{\(\frac{\delta}{m}\) becomes infinite only for \(AB=0\), so \(AB\) must stay above a bound}
\Mis{193}{or-f-PO07a-26}{4, p.~26}{limite \Hl{superieure} de \(\frac{\Sigma\delta}{\Sigma m}\),}{limite \Hl{supérieure} de \(\frac{\Sigma\delta}{\Sigma m}\),}{}
\Mis{194}{or-f-PO07a-26}{4, p.~26}{de discontinuité; \Hl{ou} verrait en}{de discontinuité; \Hl{on} verrait en}{}
\Mis{195}{or-f-PO07a-26}{4, p.~26}{est de l'ordre \Hl{de} logarithme de la}{est de l'ordre \Hl{du} logarithme de la}{}
\Mis{196}{or-f-PO07a-27}{4, p.~27}{le point \Hl{\(0\)}, la \(1^{\text{ere}}\) intégrale}{le point \Hl{\(O\)}, la \(1^{\text{ere}}\) intégrale}{the point \(O\), as earlier in the sentence}
\Mis{197}{or-f-PO07a-29}{4, p.~29}{\(d_1\) et non \Hl{par} sur sa frontière,}{\(d_1\) et non \Hl{pas} sur sa frontière,}{}
\Mis{198}{or-f-PO07a-29}{4, p.~29}{\(\Hl{d_1, d_2, \ldots, d_p} \ldots\)}{\(\Hl{d_0, d_1, \ldots, d_{p-1}} \ldots\)}{by p.~\Go{en-f-PO07a-28}{28} \(u_{1.0}\) belongs to \(d_0\), \(u_{2.0}\) to \(d_1\); so too on p.~\Go{en-f-PO07a-30}{30}}
\MisW{199}{or-f-PO07a-29}{4, p.~29}{l'intérieur du domaine \Hl{\(d_p\)}, de sorte que}{l'intérieur du domaine \Hl{\(d_{p-1}\)}, de sorte que}{by p.~\Go{en-f-PO07a-28}{28} \(u_{p.0}\) is harmonic in \(d_{p-1}\) and zero outside; so too on p.~\Go{en-f-PO07a-30}{30}}
\Mis{200}{or-f-PO07a-29}{4, p.~29}{le domaine \Hl{\(d_p\)}, (ce qui n'arrive}{le domaine \Hl{\(d_{p-1}\)}, (ce qui n'arrive}{by p.~\Go{en-f-PO07a-28}{28} \(u_{p.0}\) is harmonic in \(d_{p-1}\) only; so too on p.~\Go{en-f-PO07a-30}{30}}
\Mis{201}{or-f-PO07a-30}{4, p.~30}{\Hl{Derichlet}}{\Hl{Dirichlet}}{}
\Mis{202}{or-f-PO07a-33}{4, p.~33}{sera de la \Hl{\(3^{\text{e}}\)} famille); ce sera}{sera de la \Hl{\(2^{\text{e}}\)} famille); ce sera}{all vertices on the circle: second family, as on p.~\Go{en-f-PO07a-18}{18}; functions of the third exist outside the circle too}
\Mis{203}{or-f-PO07a-33}{4, p.~33}{côtés \Hl{conjuguées} soient adjacents}{côtés \Hl{conjugués} soient adjacents}{}
\Mis{204}{or-f-PO07a-33}{4, p.~33}{genre \(0\)); \Hl{quant} \(w\) se rapprochera}{genre \(0\)); \Hl{quand} \(w\) se rapprochera}{}
\Mis{205}{or-f-PO07a-34}{4, p.~34}{\Hl{Sois} alors \(e_n\) l'ensemble des}{\Hl{Soit} alors \(e_n\) l'ensemble des}{}
\MisW{206}{or-f-PO07a-35}{4, p.~35}{située au point \Hl{\(0\)}, et par des masses}{située au point \Hl{\(O\)}, et par des masses}{the centre \(O\), so on p.~\Go{en-f-PO07a-36}{36}}
\MisW{207}{or-f-PO07a-35}{4, p.~35}{située au point \Hl{\(0\)}, et par des masses}{située au point \Hl{\(O\)}, et par des masses}{the centre \(O\), so on p.~\Go{en-f-PO07a-36}{36}}
\Mis{208}{or-f-PO07a-35}{4, p.~35}{\Hl{\(3_0\)}. A un potentiel auxiliaire}{\Hl{\(3^{\circ}\)}. A un potentiel auxiliaire}{``3°'', as 1° and 2° before}
\Mis{209}{or-f-PO07a-36}{4, p.~36}{\Hl{La} potentiel \(w\) est alors dû aux}{\Hl{Le} potentiel \(w\) est alors dû aux}{}
\MisW{210}{or-f-PO07a-37}{4, p.~37}{de \(w\) en \Hl{\(0\)}. De même en l'appliquant}{de \(w\) en \Hl{\(O\)}. De même en l'appliquant}{the centre \(O\), so on p.~\Go{en-f-PO07a-36}{36}}
\Mis{211}{or-f-PO07a-38}{4, p.~38}{croît \Hl{indéfinement} la différence}{croît \Hl{indéfiniment} la différence}{}
\Mis{212}{or-f-PO07a-39}{4, p.~39}{aire \(A\) \Hl{peut-être} un des éléments}{aire \(A\) \Hl{peut être} un des éléments}{the verb, not ``perhaps''}
\Mis{213}{or-f-PO07a-39}{4, p.~39}{\(\Omega(\Hl{0})\)}{\(\Omega(\Hl{O})\)}{so further down on the page}
\Mis{214}{or-f-PO07a-39}{4, p.~39}{\(\Omega(C_n)\) coïncident \Hl{an} point de}{\(\Omega(C_n)\) coïncident \Hl{au} point de}{}
\MisW{215}{or-f-PO07a-39}{4, p.~39}{sont les \Hl{fonctons} de \textsc{Green} formées}{sont les \Hl{fonctions} de \textsc{Green} formées}{}
\Mis{216}{or-f-PO07a-40}{4, p.~40}{\(\Omega_k(M)]=\Hl{u_n^1}[\Omega_1(M)]\)}{\(\Omega_k(M)]=\Hl{u_n^{(1)}}[\Omega_1(M)]\)}{the function of the first sequence, not a power}
\Mis{217}{or-f-PO07a-41}{4, p.~41}{partie le point \Hl{\(0\)}. Alors le point}{partie le point \Hl{\(O\)}. Alors le point}{the point \(O\); a zero is printed}
\Mis{218}{or-f-PO07a-42}{4, p.~42}{\(\displaystyle \sum\nolimits_{k}u^{\Hl{k}}\)}{\(\displaystyle \sum\nolimits_{k}u^{\Hl{{(k)}}}\)}{the index \((k)\), as in the formula before}
\Mis{219}{or-f-PO07a-42}{4, p.~42}{\(U\) et \Hl{\(u^k\)} étant harmoniques et}{\(U\) et \Hl{\(u^{(k)}\)} étant harmoniques et}{the index \((k)\), as in the formulas that follow}
\Mis{220}{or-f-PO07a-43}{4, p.~43}{\(z[D', \Omega_1(\Hl{0})]\)}{\(z[D', \Omega_1(\Hl{O})]\)}{the point \(O\); a zero is printed}
\Mis{221}{or-f-PO07a-44}{4, p.~44}{\(\displaystyle O)=\sum\log|\frac{\alpha_kz+\beta_k}{\gamma_kz+\delta_k}\)}{\(\displaystyle O)=\Hl{-}\sum\log|\frac{\alpha_kz+\beta_k}{\gamma_kz+\delta_k}\)}{\(z=e^{-(u+iv)}\) (§ 5), so \(u=-\log|z|\)}
\Mis{222}{or-f-PO07a-44}{4, p.~44}{\(\displaystyle \frac{\Hl{z-z'}}{(\gamma z+\delta)(\alpha z'+\beta)}\)}{\(\displaystyle \frac{\Hl{z'-z}}{(\gamma z+\delta)(\alpha z'+\beta)}\)}{from the bracket before, with \(\alpha\delta-\beta\gamma=1\)}
\MisW{223}{or-f-PO07a-45}{4, p.~45}{n'est pas \Hl{alterée} par les substitutions}{n'est pas \Hl{altérée} par les substitutions}{}
\Mis{224}{or-f-PO07a-46}{4, p.~46}{\(1\) en valeur absolue; on a \Hl{done}:}{\(1\) en valeur absolue; on a \Hl{donc}:}{}
\Mis{225}{or-f-PO07a-46}{4, p.~46}{circonférence de \Hl{\(C_0\)} et si \(r_1\)}{circonférence de \Hl{\(C'_0\)} et si \(r_1\)}{the mean value is taken on the circle \(C'_0\) with centre \(O'\)}
\Mis{226}{or-f-PO07a-47}{4, p.~47}{la circonférence \Hl{\(C_0\)}. On aura}{la circonférence \Hl{\(C'_0\)}. On aura}{\(\delta\) is bounded by \(L_0\) and \(C'_0\)}
\Mis{227}{or-f-PO07a-49}{4, p.~49}{de telle façon que la \Hl{différenee}}{de telle façon que la \Hl{différence}}{}
\Mis{228}{or-f-PO07a-49}{4, p.~49}{\(u_n(D_2, \Hl{0})\)}{\(u_n(D_2, \Hl{O})\)}{the point \(O\); a zero is printed}
\Mis{229}{or-f-PO07a-51}{4, p.~51}{une limite \Hl{supérieure} au rapport}{une limite \Hl{inférieure} au rapport}{\emph{Uncertain.} \(1-V(M')\ne 0\) needs a lower limit, which Harnack's theorem also gives; perhaps the inverse quotient was meant}
\Mis{230}{or-f-PO07a-51}{4, p.~51}{\(-V(M')\)}{\(\Hl{1}-V(M')\)}{from the quotient before}
\Mis{231}{or-f-PO07a-51}{4, p.~51}{\(1\), sauf \Hl{peut être} aux points de}{\(1\), sauf \Hl{peut-être} aux points de}{}
\Mis{232}{or-f-PO07a-52}{4, p.~52}{les points \Hl{intérieures} à \(D_1\).}{les points \Hl{intérieurs} à \(D_1\).}{}
\Mis{233}{or-f-PO07a-52}{4, p.~52}{en partant de \Hl{\(V\)} et en balayant}{en partant de \Hl{\(V_0\)} et en balayant}{sweeping starts from \(V_0\) (p.~\Go{en-f-PO07a-50}{50}); \(V\) is already harmonic in \(D_1\)}
\Mis{234}{or-f-PO07a-52}{4, p.~52}{(en désignant par \Hl{\(W\)} et \(W'_n\) une}{(en désignant par \Hl{\(W'\)} et \(W'_n\) une}{\(W'\) is the derivative of \(W\), \(W'_n\) that of \(W_n\)}
\Mis{235}{or-f-PO07a-53}{4, p.~53}{de \(L_0\), \Hl{\(W\)} et \(W'_n\) augmentent}{de \(L_0\), \Hl{\(W'\)} et \(W'_n\) augmentent}{\(W\) is one-valued; \(W'\) has the period \(2\pi\)}
\Mis{236}{or-f-PO07a-53}{4, p.~53}{la \Hl{répresentation} conforme du}{la \Hl{représentation} conforme du}{}
\Mis{237}{or-f-PO07a-53}{4, p.~53}{\(Z\) ne peut \Hl{pendre} plus d'une fois}{\(Z\) ne peut \Hl{prendre} plus d'une fois}{}
\Mis{238}{or-f-PO07a-54}{4, p.~54}{circonférence \Hl{ce} rayon \(e^{-\frac{2\pi}{K}}\)}{circonférence \Hl{de} rayon \(e^{-\frac{2\pi}{K}}\)}{}
\Mis{239}{or-f-PO07a-54}{4, p.~54}{comme au \Hl{§} la fonction auxiliaire}{comme au \Hl{§8} la fonction auxiliaire}{the number is missing; Osgood's function stands in § 8, p.~\Go{en-f-PO07a-33}{33}}
\Mis{240}{or-f-PO07a-54}{4, p.~54}{c'est à dire que \Hl{\(W_n\)} le long de la}{c'est à dire que \Hl{\(W\)} le long de la}{\emph{Uncertain.} On this circle \(W=\frac{2\pi}{K}\), but \(W_n=\frac{2\pi}{K_n}\), which is smaller; the proof needs only \(t>W_n\)}
\Mis{241}{or-f-PO07a-54}{4, p.~54}{limite \Hl{interieurement} \(E\). Le}{limite \Hl{intérieurement} \(E\). Le}{}
\MisW{242}{or-f-PO07a-54}{4, p.~54}{raisonnement qui \Hl{précéde}, avons-nous été}{raisonnement qui \Hl{précède}, avons-nous été}{}
\Mis{243}{or-f-PO07a-55}{4, p.~55}{quelconque à \Hl{\(0'\)}. Considérons la}{quelconque à \Hl{\(O'\)}. Considérons la}{the centre \(O'\); a zero is printed}
\Mis{244}{or-f-PO07a-57}{4, p.~57}{\(u(D_1, \Hl{0})\)}{\(u(D_1, \Hl{O})\)}{the point \(O\); a zero is printed, here and in \(u(D_1,0)\), \(u(d_n,0)\) on pp.~\Go{en-f-PO07a-57}{57} to \Go{en-f-PO07a-63}{63}}
\Mis{245}{or-f-PO07a-57}{4, p.~57}{comporte \Hl{réguièrement}; posons:}{comporte \Hl{régulièrement}; posons:}{}
\Mis{246}{or-f-PO07a-57}{4, p.~57}{balayages ont \Hl{amenés} sur \(L\); la}{balayages ont \Hl{amenées} sur \(L\); la}{agrees with "masses"}
\Mis{247}{or-f-PO07a-57}{4, p.~57}{amenés sur \Hl{\(L\)}; la masse négative}{amenés sur \Hl{\(L_0\)}; la masse négative}{the integral \(H\) is taken along \(L_0\)}
\Mis{248}{or-f-PO07a-59}{4, p.~59}{constamment \Hl{eu} croissant, sauf}{constamment \Hl{en} croissant, sauf}{}
\Mis{249}{or-f-PO07a-59}{4, p.~59}{\(\displaystyle -\frac{d\Hl{(Vd_n)}}{dr}\)}{\(\displaystyle -\frac{d\Hl{V(d_n)}}{dr}\)}{so on pp.~\Go{en-f-PO07a-52}{52} and \Go{en-f-PO07a-58}{58}}
\Mis{250}{or-f-PO07a-59}{4, p.~59}{doublement \Hl{periodique} de \(3^{\text{e}}\)}{doublement \Hl{périodique} de \(3^{\text{e}}\)}{}
\Mis{251}{or-f-PO07a-60}{4, p.~60}{\(\displaystyle H_n=\Hl{-}\int\limits_{L_0}\frac{du(d_n,0)}{dr}\)}{\(\displaystyle H_n=\int\limits_{L_0}\frac{du(d_n,0)}{dr}\)}{\(H\) has no minus sign on p.~\Go{en-f-PO07a-57}{57}; only so \(2\pi\lambda=2\pi-H_n\) holds and \(\lambda\) tends to 0}
\MisW{252}{or-f-PO07a-61}{4, p.~61}{tendent vers \(u(D_1,0)\) et que celles}{tendent vers \Hl{celles de }\(u(D_1,0)\) et que celles}{the derivatives tend to the derivatives}
\Mis{253}{or-f-PO07a-61}{4, p.~61}{\(M\) du domaine \Hl{\(D\)}, et les valeurs}{\(M\) du domaine \Hl{\(D_1\)}, et les valeurs}{\(Y_n\) exists only in \(d_n\), a part of \(D_1\)}
\Mis{254}{or-f-PO07a-62}{4, p.~62}{partie de \(E_1\). \Hl{La} domaine \(E\) est}{partie de \(E_1\). \Hl{Le} domaine \(E\) est}{}
\Mis{255}{or-f-PO07a-63}{4, p.~63}{\Hl{Schwartz}}{\Hl{Schwarz}}{H. A. Schwarz; right on p.~\Go{en-f-PO07a-54}{54}.}
\Mis{256}{or-f-PO07a-63}{4, p.~63}{soit une sphère pointée}{soit \Hl{sur }une sphère pointée}{as in "soit sur un cercle" before}
\Mis{257}{or-f-PO07b-186}{5, p.~186}{déterminer les \Hl{fouctions} \(Z\) et}{déterminer les \Hl{fonctions} \(Z\) et}{}
\Mis{258}{or-f-PO07b-188}{5, p.~188}{\(f_0(z_0\Hl{\,}z'_0),f'_0(z_0\)}{\(f_0(z_0\Hl{,}z'_0),f'_0(z_0\)}{two arguments, as in the next lines}
\Mis{259}{or-f-PO07b-188}{5, p.~188}{'s \Hl{Theorie} of Finite Continuous}{'s \Hl{Theory} of Finite Continuous}{the English title of Campbell's book}
\Mis{260}{or-f-PO07b-190}{5, p.~190}{\(\theta=\theta'\)}{\(\theta=\theta'\Hl{=0}\)}{with \(\theta=\theta'\neq 0\) the factors \(e^{\pm i\theta}\) remain at \(A, A', D, D'\)}
\MisW{261}{or-f-PO07b-191}{5, p.~191}{conditions; quand on \Hl{connaitra} l'un de ces}{conditions; quand on \Hl{connaîtra} l'un de ces}{}
\Mis{262}{or-f-PO07b-192}{5, p.~192}{\(F\) quand on \Hl{chage} \(i\) en \(-i\) dans}{\(F\) quand on \Hl{change} \(i\) en \(-i\) dans}{}
\Mis{263}{or-f-PO07b-192}{5, p.~192}{\(z',z_0,\Hl{z_0})=F_0(z_0\)}{\(z',z_0,\Hl{z'_0})=F_0(z_0\)}{as in (5)}
\Mis{264}{or-f-PO07b-194}{5, p.~194}{\(\Hl{z=z^0,\quad z'=z_0}\)}{\(\Hl{z=z_0,\quad z'=z'_0}\)}{from the two determinants on p.~\Go{en-f-PO07b-193}{193}}
\Mis{265}{or-f-PO07b-196}{5, p.~196}{différentielles \Hl{\(C\)}. Ces relations}{différentielles \Hl{\(\delta C\)}. Ces relations}{}
\Mis{266}{or-f-PO07b-197}{5, p.~197}{relations distinctes \Hl{eutre} les \(A'\)}{relations distinctes \Hl{entre} les \(A'\)}{}
\MisW{267}{or-f-PO07b-198}{5, p.~198}{\Hl{derant} donc un point \(m_1\) quelconque}{\Hl{dérant} donc un point \(m_1\) quelconque}{the word is Considérant, broken after p.~\Go{en-f-PO07b-197}{197}}
\Mis{268}{or-f-PO07b-198}{5, p.~198}{équation \Hl{differentielle} entre}{équation \Hl{différentielle} entre}{}
\Mis{269}{or-f-PO07b-198}{5, p.~198}{également \Hl{s'ecrire} \(X=0\), nous}{également \Hl{s'écrire} \(X=0\), nous}{}
\Mis{270}{or-f-PO07b-200}{5, p.~200}{Mais \Hl{l'equation} \(\frac{dZ}{dz_0}=0\) équivaut}{Mais \Hl{l'équation} \(\frac{dZ}{dz_0}=0\) équivaut}{}
\Mis{271}{or-f-PO07b-200}{5, p.~200}{\(\displaystyle \frac{dZ}{\Hl{dz'}}=0\)}{\(\displaystyle \frac{dZ}{\Hl{dz'_0}}=0\)}{the two preceding equations say this; \(\frac{dZ}{dz'_0}=0\) was to be shown}
\Mis{272}{or-f-PO07b-200}{5, p.~200}{\(\displaystyle \frac{dZ}{\Hl{dz'}}\)}{\(\displaystyle \frac{dZ}{\Hl{dz'_0}}\)}{so at the top of the page}
\Mis{273}{or-f-PO07b-201}{5, p.~201}{\(\displaystyle \frac{dZ}{\Hl{dz'}}=0\)}{\(\displaystyle \frac{dZ}{\Hl{dz'_0}}=0\)}{as on p.~\Go{en-f-PO07b-200}{200}}
\Mis{274}{or-f-PO07b-201}{5, p.~201}{Dans ces \Hl{condictions} \(Z\) se trouve}{Dans ces \Hl{conditions} \(Z\) se trouve}{}
\Mis{275}{or-f-PO07b-201}{5, p.~201}{point \(m\), et \Hl{telle} que l'on ait}{point \(m\), et \Hl{telles} que l'on ait}{it refers to the functions (1)}
\Mis{276}{or-f-PO07b-202}{5, p.~202}{de la forme \Hl{(1)} où la fonction \(\psi\)}{de la forme \Hl{(2)} où la fonction \(\psi\)}{the identity with \(\psi\) is (2) on p.~\Go{en-f-PO07b-201}{201}}
\Mis{277}{or-f-PO07b-202}{5, p.~202}{à la condition \Hl{(1)}; il doit en être}{à la condition \Hl{(2)}; il doit en être}{the identity (2) on p.~\Go{en-f-PO07b-201}{201} is meant}
\Mis{278}{or-f-PO07b-202}{5, p.~202}{\(Z,Z',Z_0,\Hl{Z_0};F[Z,Z'\)}{\(Z,Z',Z_0,\Hl{Z'_0};F[Z,Z'\)}{}
\Mis{279}{or-f-PO07b-202}{5, p.~202}{\(F_0[\Hl{Z'_0},Z'_0],F'_0\)}{\(F_0[\Hl{Z_0},Z'_0],F'_0\)}{}
\Mis{280}{or-f-PO07b-206}{5, p.~206}{\(\Hl{y}=\eta'_2\)}{\(\Hl{y_1}=\eta'_2\)}{}
\Mis{281}{or-f-PO07b-206}{5, p.~206}{\(\Phi=0\), \Hl{entraine} \(\frac{d\Phi}{dy}=0\) aux}{\(\Phi=0\), \Hl{entraîne} \(\frac{d\Phi}{dy}=0\) aux}{}
\Mis{282}{or-f-PO07b-206}{5, p.~206}{l'entier \(n\) \Hl{ainsi} grand que l'on}{l'entier \(n\) \Hl{aussi} grand que l'on}{}
\Mis{283}{or-f-PO07b-206}{5, p.~206}{\(\Phi=0\) \Hl{entraine} \(\frac{d\Phi}{dy}=0\). Pour}{\(\Phi=0\) \Hl{entraîne} \(\frac{d\Phi}{dy}=0\). Pour}{}
\Mis{284}{or-f-PO07b-207}{5, p.~207}{\(\Hl{\xi_1}(\alpha x,0)=\alpha\xi_n(x,y)\)}{\(\Hl{\xi_n}(\alpha x,0)=\alpha\xi_n(x,y)\)}{terms of degree \(n\) in \(\xi(x_1,y_1)=F[\xi(x,y)]\)}
\Mis{285}{or-f-PO07b-208}{5, p.~208}{\(x_0)\psi_{\mu\mu}+\Hl{y_0}\psi_{\mu-1.\mu-1}\)}{\(x_0)\psi_{\mu\mu}+\Hl{yy_0}\psi_{\mu-1.\mu-1}\)}{from (6)}
\Mis{286}{or-f-PO07b-208}{5, p.~208}{\(\eta_{10}y_0+\Hl{\eta_{01}}y=yy_0\psi_{00}\)}{\(\eta_{10}y_0+\Hl{\eta_{01}^0}y=yy_0\psi_{00}\)}{as in the line for \(\mu-\nu=0\) above}
\Mis{287}{or-f-PO07b-209}{5, p.~209}{\(+\xi_0=(x+x_0)(\zeta\Hl{-}\zeta_0)\)}{\(+\xi_0=(x+x_0)(\zeta\Hl{+}\zeta_0)\)}{\(\psi_{00}=\zeta+\zeta_0\), p.~\Go{en-f-PO07b-208}{208}}
\Mis{288}{or-f-PO07b-209}{5, p.~209}{\(\Hl{\psi_{21}=(x+x_0)\psi_{43}+\psi_{32}}\)}{\(\Hl{yy_0\psi_{21}=(x+x_0)\psi_{43}+yy_0\psi_{32}}\)}{from (6)}
\Mis{289}{or-f-PO07b-210}{5, p.~210}{\(\eta=\Hl{1}\)}{\(\eta=\Hl{i}\)}{conjugate to \(\eta_0=-i\); so in (10 bis)}
\Mis{290}{or-f-PO07b-210}{5, p.~210}{\(x_0)\psi_{h+1.1}+yy_0\psi_{\Hl{hh0}}\)}{\(x_0)\psi_{h+1.1}+yy_0\psi_{\Hl{h0}}\)}{from (6) with \(\mu=h+1\), \(\nu=1\)}
\Mis{291}{or-f-PO07b-211}{5, p.~211}{\(\Hl{aA+bA'}=0\)}{\(\Hl{aB+bB'}=0\)}{\(\frac{dZ_1}{dz'}=aB+bB'\) is to vanish}
\Mis{292}{or-f-PO07b-212}{5, p.~212}{donc \(\Gamma\) en \Hl{lui-meme}. De même \(T\)}{donc \(\Gamma\) en \Hl{lui-même}. De même \(T\)}{}
\Mis{293}{or-f-PO07b-212}{5, p.~212}{\(a''z+\Hl{a''}z'+c''\)}{\(a''z+\Hl{b''}z'+c''\)}{as in (2)}
\MisW{294}{or-f-PO07b-212}{5, p.~212}{singularité \Hl{en dehors de} l'hypersphère.}{singularité \Hl{sur} l'hypersphère.}{the proof concerns the points of the hypersphere, and the condition \(A\) of p.~\Go{en-f-PO07b-203}{203} too; outside, the denominator can vanish}
\MisW{295}{or-f-PO07b-213}{5, p.~213}{L'ensemble de ces \Hl{valeur} de \(z'\) forment}{L'ensemble de ces \Hl{valeurs} de \(z'\) forment}{}
\MisW{296}{or-f-PO07b-214}{5, p.~214}{entier \Hl{positif} quelconque, intégrale}{entier \Hl{positif ou nul} quelconque, intégrale}{\(p=0\) is needed: for \(F=\frac{1}{z-a}\) all integrals with \(p>0\) vanish}
\Mis{297}{or-f-PO07b-215}{5, p.~215}{les 4 \Hl{derivées} partielles de \(X\)}{les 4 \Hl{dérivées} partielles de \(X\)}{}
\Mis{298}{or-f-PO07b-216}{5, p.~216}{\(d\) intérieur \Hl{a} l'hypersphère.}{\(d\) intérieur \Hl{à} l'hypersphère.}{}
\Mis{299}{or-f-PO07b-218}{5, p.~218}{\(\displaystyle z\frac{dY}{dz}+\Hl{z_0\frac{dY}{dz}}+Y\)}{\(\displaystyle z\frac{dY}{dz}+\Hl{z_0\frac{dY}{dz_0}}+Y\)}{from the formula for \(D_1(QR^k)\) on p.~\Go{en-f-PO07b-215}{215} with \(k=1\)}
\Mis{300}{or-f-PO07b-219}{5, p.~219}{\(W_3^{0}\), \(W_4^{0}\), \Hl{il} sont naturellement}{\(W_3^{0}\), \(W_4^{0}\), \Hl{ils} sont naturellement}{}
\Mis{301}{or-f-PO07b-219}{5, p.~219}{\(\displaystyle =\Hl{V_3}+U+z'\frac{dU}{dz'}+C_4\)}{\(\displaystyle =\Hl{V_4}+U+z'\frac{dU}{dz'}+C_4\)}{from (9); so in (10)}
\Mis{302}{or-f-PO11-126}{6, p.~126}{\(\beta\eta,\gamma\xi+\delta\eta)=\Theta(\Hl{\zeta},\eta)\)}{\(\beta\eta,\gamma\xi+\delta\eta)=\Theta(\Hl{\xi},\eta)\)}{}
\Mis{303}{or-f-PO11-127}{6, p.~127}{\(\displaystyle \sum H(\alpha\xi+\beta\eta,\gamma\Hl{\zeta}+\delta\eta)\)}{\(\displaystyle \sum H(\alpha\xi+\beta\eta,\gamma\Hl{\xi}+\delta\eta)\)}{}
\Mis{304}{or-f-PO11-127}{6, p.~127}{\(H(\Hl{\zeta},\eta)\)}{\(H(\Hl{\xi},\eta)\)}{}
\Mis{305}{or-f-PO11-128}{6, p.~128}{\(\displaystyle \left(z,\frac{\gamma z+\delta}{\alpha z+\beta}+\mu\right)\)}{\(\displaystyle \left(z,\Hl{-}\frac{\gamma z+\delta}{\alpha z+\beta}+\mu\right)\)}{With \(\alpha\delta-\beta\gamma=1\) the substitution as printed has determinant \(-1\) and is not in the group. Series (6) and the later formulas agree as they stand.}
\Mis{306}{or-f-PO11-129}{6, p.~129}{\(\beta\eta)+(p-\Hl{q_k})(\gamma\xi+\delta\eta)\)}{\(\beta\eta)+(p-\Hl{a_k})(\gamma\xi+\delta\eta)\)}{the pole is \(a_k\); so in (10) on p.~\Go{en-f-PO11-130}{130}}
\Mis{307}{or-f-PO11-130}{6, p.~130}{\(\text{(d'ailleurs }\lambda_p=\Hl{+}i\pi\text{ pour }\)}{\(\text{(d'ailleurs }\lambda_p=\Hl{-}i\pi\text{ pour }\)}{For small \(e^{2i\pi x}\), \(\pi\operatorname{cotg}\pi x=-i\pi-2i\pi e^{2i\pi x}-\ldots\); with this sign both developments are right.}
\Mis{308}{or-f-PO11-130}{6, p.~130}{\(\text{et }2i\pi\text{ pour }p>0)\)}{\(\text{et }\Hl{-}2i\pi\text{ pour }p>0)\)}{From the same development: \(\lambda_p=-2i\pi\) for \(p>0\).}
\MisW{309}{or-f-PO11-131}{6, p.~131}{leur partie \Hl{réelle} négative. Dans}{leur partie \Hl{imaginaire} négative. Dans}{by the criterion just before}
\Mis{310}{or-f-PO11-131}{6, p.~131}{\(\displaystyle M\sum p^{\Hl{2m-2}}\lambda_p e^{-2ip\pi a}\psi\)}{\(\displaystyle M\sum p^{\Hl{2m-1}}\lambda_p e^{-2ip\pi a}\psi\)}{From (11 bis) with \(q=2m\); so also \(\mu_p\) on p.~\Go{en-f-PO11-139}{139}. The conclusion does not change.}
\Mis{311}{or-f-PO11-132}{6, p.~132}{\(p^{\Hl{2m-2}}\)}{\(p^{\Hl{2m-1}}\)}{From (11 bis) with \(q=2m\); the same exponent is wrong in (12) on p.~\Go{en-f-PO11-131}{131}. The conclusion stands.}
\Mis{312}{or-f-PO11-132}{6, p.~132}{fonctions de \Hl{première} espèce, mais}{fonctions de \Hl{seconde} espèce, mais}{so in the lines after (12 bis); there are infinitely many functions of the first kind}
\Mis{313}{or-f-PO11-132}{6, p.~132}{en développant \Hl{\(x\)} suivant les}{en développant \Hl{\(\frac{1}{x}\)} suivant les}{by (1); the development of \(x\) itself begins with degree \(-1\)}
\Mis{314}{or-f-PO11-133}{6, p.~133}{\Hl{Nons} écrivons pour abréger \(\psi(p)\)}{\Hl{Nous} écrivons pour abréger \(\psi(p)\)}{}
\MisW{315}{or-f-PO11-133}{6, p.~133}{et (2), que \Hl{\(c\)} et \(\frac{dc}{da}\) sont développables}{et (2), que \Hl{\(\frac{1}{c}\)} et \(\frac{dc}{da}\) sont développables}{by (1); its development begins with degree 1, that of \(c\) with degree \(-1\)}
\MisW{316}{or-f-PO11-139}{6, p.~139}{termes du second \Hl{nombre} de (2) qui}{termes du second \Hl{membre} de (2) qui}{}
\Mis{317}{or-f-PO11-139}{6, p.~139}{\(\displaystyle (z,\Hl{\alpha_k})=\sum\frac{1}{(\gamma a_k+\delta)^{2m}}\)}{\(\displaystyle (z,\Hl{a_k})=\sum\frac{1}{(\gamma a_k+\delta)^{2m}}\)}{}
\Mis{318}{or-f-PO11-139}{6, p.~139}{\(\displaystyle \frac{da_k}{dc_k})^{m}c_k^{\lambda_1}(c_k-1)^{\Hl{\lambda}}\)}{\(\displaystyle \frac{da_k}{dc_k})^{m}c_k^{\lambda_1}(c_k-1)^{\Hl{\lambda_2}}\)}{}
\Mis{319}{or-f-PO11-141}{6, p.~141}{\(\displaystyle \Hl{x^{-\lambda_1}(x-1)^{-\lambda_2}}\sum\)}{\(\displaystyle \Hl{x^{\lambda_1}(x-1)^{\lambda_2}}\sum\)}{By the definition of \(\Lambda\) on p.~\Go{en-f-PO11-138}{138}; the value of \(A_k\) on p.~\Go{en-f-PO11-139}{139} has the right signs.}
\Mis{320}{or-f-PO11-141}{6, p.~141}{\(\Hl{x^{n-1-\lambda_1}(x-1)^{-\lambda_2}}\)}{\(\Hl{x^{n-1+\lambda_1}(x-1)^{\lambda_2}}\)}{From the definition of \(\Lambda\) on p.~\Go{en-f-PO11-138}{138}, with which p.~\Go{en-f-PO11-139}{139} and \Go{en-f-PO11-140}{140} agree; the exponents in the line for \(\Lambda\) above have the same wrong sign.}
\Mis{321}{or-f-PO11-144}{6, p.~144}{\(\displaystyle \sum A_k\Hl{\theta}(a_k)=0\)}{\(\displaystyle \sum A_k\Hl{\Theta}(a_k)=0\)}{}
\Mis{322}{or-f-PO11-145}{6, p.~145}{extérieurs \Hl{a} cercle fondamental}{extérieurs \Hl{au} cercle fondamental}{}
\MisW{323}{or-f-PO11-145}{6, p.~145}{série \Hl{tétafuchsienne} non seulement}{série \Hl{thétafuchsienne} non seulement}{}
\Mis{324}{or-f-PO11-147}{6, p.~147}{\(\displaystyle \frac{(-1)^{h-1}}{(2m+h-1)!}\)}{\(\displaystyle \frac{(-1)^{h-1}}{(2m+h-1)!}\Hl{\sum}\)}{the sum runs over \(j\)}
\Mis{325}{or-f-PO12-501}{7, p.~501}{Je supposerai, \Hl{et} général, pour}{Je supposerai, \Hl{en} général, pour}{}
\Mis{326}{or-f-PO12-503}{7, p.~503}{lignes \Hl{géométriques} des surfaces}{lignes \Hl{géodésiques} des surfaces}{the title of the paper of 1905}
\Mis{327}{or-f-PO12-505}{7, p.~505}{la circonférence \Hl{\(\alpha\)}; soit \(M\)}{la circonférence \Hl{\(\alpha'\)}; soit \(M\)}{\(\alpha'\) is the circumference of \(\beta'\)}
\Mis{328}{or-f-PO12-508}{7, p.~508}{\(\theta+\lambda+\Hl{b}=2k\pi\)}{\(\theta+\lambda+\Hl{h}=2k\pi\)}{}
\Mis{329}{or-f-PO12-509}{7, p.~509}{chacun de \Hl{ses} points correspond}{chacun de \Hl{ces} points correspond}{}
\Mis{330}{or-f-PO12-510}{7, p.~510}{\(\Hl{2\pi(\beta+n)}\)}{\(\Hl{y+2\pi(\beta+n)}\)}{by the next formula}
\Mis{331}{or-f-PO12-513}{7, p.~513}{courbes fermées au sens \Hl{étroit};}{courbes fermées au sens \Hl{large};}{by the definition on this page; so on p.~\Go{en-f-PO12-515}{515}}
\MisW{332}{or-f-PO12-514}{7, p.~514}{3° Les \Hl{courhes} fermées au sens étroit.}{3° Les \Hl{courbes} fermées au sens étroit.}{}
\MisW{333}{or-f-PO12-514}{7, p.~514}{est \Hl{maximum ou minimum}. La partie}{est \Hl{minimum ou maximum}. La partie}{a bottom is a minimum, a summit a maximum; so in all that follows}
\MisW{334}{or-f-PO12-514}{7, p.~514}{Si \(M\) un point de \(X=x\); son transformé}{Si \(M\) \Hl{est }un point de \(X=x\); son transformé}{}
\Mis{335}{or-f-PO12-515}{7, p.~515}{même altitude; toute branche de}{même altitude; \Hl{2°}toute branche de}{\emph{Uncertain.} On p.~\Go{en-f-PO12-514}{514} the consequences begin with 1°, and no 2° follows. This is the likeliest place.}
\MisW{336}{or-f-PO12-515}{7, p.~515}{d'intersection; elle \Hl{peu} évidemment être}{d'intersection; elle \Hl{peut} évidemment être}{}
\Mis{337}{or-f-PO12-515}{7, p.~515}{arcs \Hl{élementaires} seront \emph{extérieurs}}{arcs \Hl{élémentaires} seront \emph{extérieurs}}{}
\MisW{338}{or-f-PO12-516}{7, p.~516}{identiques, sinon l'image rectifiée, du}{identiques, sinon \Hl{sur }l'image rectifiée, du}{}
\Mis{339}{or-f-PO12-518}{7, p.~518}{différence des \Hl{numéros} des deux}{différence des \Hl{rangs} des deux}{\emph{Uncertain.} The numbers of the two ends always differ by 1, so the statement as printed says nothing; probably the ranks are meant.}
\MisW{340}{or-f-PO12-520}{7, p.~520}{que le signe \(x-c\), et les régions}{que le signe \Hl{de }\(x-c\), et les régions}{}
\MisW{341}{or-f-PO12-521}{7, p.~521}{sommet le plus \Hl{élévé} de notre courbe;}{sommet le plus \Hl{élevé} de notre courbe;}{}
\Mis{342}{or-f-PO12-521}{7, p.~521}{point le plus \Hl{élévé} du contour de}{point le plus \Hl{élevé} du contour de}{}
\Mis{343}{or-f-PO12-522}{7, p.~522}{dans l'ordre \Hl{ou} elle les rencontre,}{dans l'ordre \Hl{où} elle les rencontre,}{}
\MisW{344}{or-f-PO12-524}{7, p.~524}{c'est ce \Hl{que} justifie la dénomination}{c'est ce \Hl{qui} justifie la dénomination}{}
\MisW{345}{or-f-PO12-526}{7, p.~526}{de la \Hl{figure}; le contour \(B_{1}M_{1}A_{2}A_{2}'M_{1}'B_{1}'B_{1}\)}{de la \Hl{figure 3}; le contour \(B_{1}M_{1}A_{2}A_{2}'M_{1}'B_{1}'B_{1}\)}{the figure on p.~\Go{en-f-PO12-523}{523}}
\Mis{346}{or-f-PO12-528}{7, p.~528}{ont des \Hl{numéros} consécutifs au}{ont des \Hl{rangs} consécutifs au}{arcs whose ends have consecutive numbers are the elementary ones, already named; see the second example on p.~\Go{en-f-PO12-525}{525}}
\Mis{347}{or-f-PO12-528}{7, p.~528}{\Hl{3}}{\Hl{4}}{said on p.~\Go{en-f-PO12-514}{514}}
\Mis{348}{or-f-PO12-529}{7, p.~529}{\Hl{4}}{\Hl{5}}{defined on p.~\Go{en-f-PO12-515}{515}}
\MisW{349}{or-f-PO12-531}{7, p.~531}{les courbes \Hl{\(K\)} opaques; les courbes}{les courbes \Hl{\(K'\)} opaques; les courbes}{the contour \(C'\) consists of arcs of \(L'\) and \(K'\) and of horizontals}
\Mis{350}{or-f-PO12-531}{7, p.~531}{les courbes \Hl{\(L\)} sont lumineuses,}{les courbes \Hl{\(L'\)} sont lumineuses,}{the luminous curves are the \(L'\) just named}
\Mis{351}{or-f-PO12-536}{7, p.~536}{19, l'horizontale \Hl{10.13} qui va}{19, l'horizontale \Hl{12.13} qui va}{\emph{Uncertain.} In figure 19 it begins at the summit 11, 12 (so too for the next three 10). Uncertain whether text or figure is wrong.}
\Mis{352}{or-f-PO12-536}{7, p.~536}{arcs. Je \Hl{prendai} pour exemple la}{arcs. Je \Hl{prendrai} pour exemple la}{}
\Mis{353}{or-f-PO12-538}{7, p.~538}{\Hl{iles}}{\Hl{îles}}{}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in these papers, and where one can read about it.\par
\Subhead{Fuchsian functions and arithmetic, 1887}
\KSym{PO87-416}{1, p.~416}{Arithmetic groups}{The groups that Poincar\'e takes from indefinite quadratic forms with three variables are the first arithmetic Fuchsian groups besides the modular group and its subgroups. K.~Takeuchi described in 1975 which Fuchsian groups arise in this way, through the traces of their substitutions (\href{https://doi.org/10.2969/jmsj/02740600}{\emph{J.~Math.\ Soc.\ Japan} 27, 600--612}).}
\KSym{PO87-460}{1, p.~460}{When is there an algebraic relation?}{For an arithmetic Fuchsian function \(f\) there are infinitely many substitutions \(s\), not in its group, for which \(f(z)\) and \(f(z,s)\) are connected by an algebraic equation; they lie densely in the group of all substitutions. Poincar\'e finds the reason: the groups \(G\) and \(s^{-1}Gs\) have a subgroup of finite index in common. G.~A.~Margulis proved that this property belongs to the arithmetic groups alone (\href{https://doi.org/10.1007/978-3-642-51445-6}{\emph{Discrete Subgroups of Semisimple Lie Groups}}, Springer, 1991, chapter~IX). The equations between \(f(z)\) and \(f(z,s)\) are the correspondences from which Hecke's operators come.}
\Subhead{The equation \(\Delta u=e^{u}\), 1898}
\KSym{PO98-138}{2, p.~138}{What the equation is for}{A solution gives a metric of constant negative curvature on the Riemann surface, and with it the Fuchsian function that uniformizes the surface. J.~Liouville had integrated the equation in 1853. Poincar\'e solves it on every closed surface of genus greater than~1, also with given cone points and cusps. \'E.~Picard gave a further proof in 1905 (\href{https://doi.org/10.1515/crll.1905.130.243}{\emph{J.~reine angew.\ Math.} 130, 243--258}). Given curvature instead of a constant one leads to the problem of Kazdan and Warner.}
\Subhead{Rational points on curves, 1901}
\KSym{PO01-171}{3, p.~171}{A finite number of points is enough}{Poincar\'e takes it for granted that all rational points of a cubic can be derived from a finite number of them by drawing secants and tangents. L.~J.~Mordell proved it in 1922 (\emph{Proc.\ Cambridge Philos.\ Soc.}~21, 179--192), and A.~Weil extended it in 1928 to the groups of points on curves of any genus and to every number field (\href{https://doi.org/10.1007/bf02592688}{\emph{Acta Math.}~52, 281--315}).}
\KSym{PO01-173}{3, p.~173}{Which values can the rank have?}{His number \(q+1\) also counts the point from which one starts and points of finite order; what is called rank today counts only independent points of infinite order. Which finite groups occur, B.~Mazur found in 1977: there are fifteen (\href{https://doi.org/10.1007/bf02684339}{\emph{Publ.\ Math.\ IH\'ES} 47, 33--186}). How large the rank can be is not known; curves of rank at least~32 were found in 2026 (\href{https://arxiv.org/abs/2610.31925}{one of them is given here}). That it is equal to the order of the zero of the \(L\)-function at \(s=1\), as Birch and Swinnerton-Dyer had conjectured, was announced as proved by OpenAI in December 2026, with a formal proof (\href{https://math.mit.edu/~drew/openai-bsd/}{A.~Sutherland's check of it}).}
\KSym{PO01-233}{3, p.~233}{Curves of higher genus}{A curve of genus \(2\) or more has only finitely many rational points. Mordell conjectured it in 1922, and G.~Faltings proved it in 1983 (\href{https://doi.org/10.1007/bf01388432}{\emph{Invent.\ Math.} 73, 349--366}). Poincar\'e's rational groups of \(p\) points are the rational points of the Jacobian variety.}
\Subhead{Uniformization and two variables, 1907}
\KSym{PO07a-63}{4, p.~63}{The theorem of uniformization}{``Any simply connected domain admits a conformal representation either on a disk or on a punctured sphere.'' P.~Koebe proved the same theorem independently in the same year (\emph{Nachr.\ Ges.\ Wiss.\ G\"ottingen} 1907, 191--210) and in detail in 1910 (\href{https://doi.org/10.1515/crll.1910.138.192}{\emph{J.~reine angew.\ Math.} 138, 192--254}). It answers the twenty-second problem of Hilbert's address for functions of one variable.}
\KSym{PO07b-186}{5, p.~186}{The local problem}{In the space of two complex variables a surface of three real dimensions has invariants, and in general no analytic map takes one of two such surfaces into the other. \'E.~Cartan found all invariants in 1932 (\href{https://doi.org/10.1007/bf02417822}{\emph{Ann.\ Mat.\ Pura Appl.} 11, 17--90}), and S.~S.~Chern and J.~K.~Moser did so in 1974 for any number of variables (\href{https://doi.org/10.1007/bf02392146}{\emph{Acta Math.} 133, 219--271}). With this paper the geometry of real hypersurfaces in complex space begins.}
\KSym{PO07b-207}{5, p.~207}{The hypersphere}{Here Poincar\'e proves that every analytic map of the hypersphere into itself is linear and fractional. It follows that the ball cannot be mapped analytically onto the product of two disks, whose group is another one; so there is no theorem like Riemann's for two variables.}
\KSym{PO07b-185}{5, p.~185}{The extended problem}{C.~Fefferman proved in 1974 that an analytic map between two smoothly bounded strictly pseudoconvex domains extends smoothly to the boundary (\href{https://doi.org/10.1007/bf01406845}{\emph{Invent.\ Math.} 26, 1--65}). So the extended problem leads back to the local one.}
\Subhead{Modular functions, 1912}
\KSym{PO11-148}{6, p.~148}{Kloosterman's sums}{The coefficients of the series \(\psi(p)\) are sums over \(\gamma\) of a Bessel function times a sum \(\sum E\) of roots of unity, in which \(\delta\) and its reciprocal modulo \(\gamma\) both occur. These sums were studied by H.~D.~Kloosterman in 1926 (\href{https://doi.org/10.1007/bf02564120}{\emph{Acta Math.} 49, 407--464}) and bear his name. H.~Petersson worked out the coefficients anew in 1932 (\href{https://doi.org/10.1007/bf02547776}{\emph{Acta Math.} 58}). Poincar\'e had sent the paper to the press on 7~July 1912, ten days before he died.}
\Subhead{The last geometric theorem, 1912}
\KSym{PO12-500}{7, p.~500}{The theorem is true}{Poincar\'e could prove it in special cases only. G.~D.~Birkhoff proved it a few months later (\href{https://doi.org/10.1090/s0002-9947-1913-1500933-9}{\emph{Trans.\ Amer.\ Math.\ Soc.} 14 (1913), 14--22}) and took it up again in 1926 (\href{https://doi.org/10.1007/bf02559515}{\emph{Acta Math.} 47, 297--311}). It is now called the theorem of Poincar\'e and Birkhoff.}
\KSym{PO12-499}{7, p.~499}{Fixed points of area-preserving maps}{V.~I.~Arnold saw in the theorem the first case of a general one about maps that preserve a symplectic structure. C.~C.~Conley and E.~Zehnder proved Arnold's conjecture for the torus of every even dimension in 1983 (\href{https://doi.org/10.1007/bf01393824}{\emph{Invent.\ Math.} 73, 33--49}); out of it came A.~Floer's homology.}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{H.~F.~Baker, \emph{Abel’s Theorem and the Allied Theory Including the Theory of the Theta Functions} (Cambridge: University Press, 1897).\enspace\href{https://archive.org/details/abelstheoremalli00bakeuoft}{\sffamily\footnotesize [Online]}}{\Go{g-34}{34}, \Go{g-35}{35}, \Go{g-95}{95}}
\GRef{2}{George Chrystal, \emph{Algebra: An Elementary Text-Book}, part~II, second edition (London: Adam and Charles Black, 1900; reprint of 1906).\enspace\href{https://archive.org/details/algebraelementar02chryuoft}{\sffamily\footnotesize [Online]}}{\Go{g-22}{22}}
\GRef{3}{Leonard Eugene Dickson, \emph{Introduction to the Theory of Algebraic Equations} (New York: Wiley, 1903).\enspace\href{https://archive.org/details/introductiontoth00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-17}{17}, \Go{g-96}{96}}
\GRef{4}{A.~R.~Forsyth, \emph{Theory of Functions of a Complex Variable} (Cambridge: University Press, 1893).\enspace\href{https://archive.org/details/theoryoffunction00fors}{\sffamily\footnotesize [Online]}}{\Go{g-14}{14}, \Go{g-20}{20}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-31}{31}, \Go{g-33}{33}, \Go{g-35}{35}, \Go{g-36}{36}, \Go{g-37}{37}, \Go{g-40}{40}, \Go{g-41}{41}, \Go{g-44}{44}, \Go{g-56}{56}, \Go{g-62}{62}, \Go{g-64}{64}, \Go{g-65}{65}, \Go{g-67}{67}, \Go{g-72}{72}, \Go{g-107}{107}, \Go{g-110}{110}, \Go{g-111}{111}, \Go{g-112}{112}}
\GRef{5}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~I, translated by Earle Raymond Hedrick. Boston: Ginn, 1904.\enspace\href{https://archive.org/details/courseinmathemat03gouruoft}{\sffamily\footnotesize [Online]}}{\Go{g-103}{103}, \Go{g-106}{106}, \Go{g-114}{114}, \Go{g-115}{115}}
\GRef{6}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, \emph{Functions of a Complex Variable}, translated by Earle Raymond Hedrick and Otto Dunkel (Boston: Ginn, 1916).}{\Go{g-14}{14}, \Go{g-42}{42}, \Go{g-45}{45}, \Go{g-57}{57}, \Go{g-61}{61}, \Go{g-72}{72}}
\GRef{7}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions} (New York and London: Macmillan, 1893).\enspace\href{https://archive.org/details/treatiseontheory00harkuoft}{\sffamily\footnotesize [Online]}}{\Go{g-32}{32}, \Go{g-34}{34}, \Go{g-36}{36}, \Go{g-39}{39}, \Go{g-40}{40}, \Go{g-43}{43}, \Go{g-46}{46}, \Go{g-47}{47}, \Go{g-48}{48}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-53}{53}, \Go{g-54}{54}, \Go{g-55}{55}, \Go{g-62}{62}, \Go{g-63}{63}, \Go{g-64}{64}, \Go{g-65}{65}, \Go{g-75}{75}, \Go{g-77}{77}, \Go{g-81}{81}, \Go{g-95}{95}, \Go{g-125}{125}}
\GRef{8}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms, after Gauss and Dirichlet.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-9}{9}, \Go{g-10}{10}}
\GRef{9}{Eugen Netto, \emph{The Theory of Substitutions and its Applications to Algebra}, translated by F.~N.~Cole (Ann Arbor: Register Publishing Company, 1892).\enspace\href{https://archive.org/details/theoryofsubstitu00nettuoft}{\sffamily\footnotesize [Online]}}{\Go{g-17}{17}, \Go{g-18}{18}, \Go{g-22}{22}}
\GRef{10}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}, with an introduction by David Hilbert (New York: Macmillan, 1910). A textbook on ideals in quadratic fields; a field is a \emph{realm} there.}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-6}{6}}
\GRef{11}{George Salmon, \emph{A Treatise on Conic Sections}, fifth edition (London: Longmans, 1869).\enspace\href{https://archive.org/details/treatiseonconics00salm}{\sffamily\footnotesize [Online]}}{\Go{g-89}{89}, \Go{g-92}{92}}
\GRef{12}{George Salmon, \emph{A Treatise on the Higher Plane Curves}, third edition (Dublin: Hodges, Foster, and Figgis, 1879).\enspace\href{https://archive.org/details/treatisehigherpl00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-84}{84}, \Go{g-85}{85}, \Go{g-89}{89}, \Go{g-91}{91}, \Go{g-92}{92}, \Go{g-97}{97}}
\GRef{13}{George Salmon, \emph{A Treatise on the Analytic Geometry of Three Dimensions}, fourth edition (Dublin: Hodges, Figgis, 1882).\enspace\href{https://archive.org/details/treatiseanalytic00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-118}{118}}
\GRef{14}{Henry J.~S.~Smith, \emph{Report on the Theory of Numbers} (1859--1865), in \emph{The Collected Mathematical Papers}, volume~I (Oxford: Clarendon Press, 1894).\enspace\href{https://archive.org/details/collectedmathema01smituoft}{\sffamily\footnotesize [Online]}}{\Go{g-3}{3}, \Go{g-7}{7}, \Go{g-8}{8}, \Go{g-10}{10}}
\GRef{15}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-32}{32}, \Go{g-39}{39}, \Go{g-42}{42}, \Go{g-43}{43}, \Go{g-46}{46}, \Go{g-47}{47}, \Go{g-48}{48}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-53}{53}, \Go{g-54}{54}, \Go{g-55}{55}, \Go{g-56}{56}, \Go{g-75}{75}, \Go{g-77}{77}, \Go{g-80}{80}, \Go{g-109}{109}, \Go{g-111}{111}, \Go{g-112}{112}, \Go{g-125}{125}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This volume holds seven papers by Henri Poincar\'e from the years 1887 to 1912. Four of them belong to the theory of the Fuchsian functions, which he had founded in 1881: groups that come from quadratic forms, the equation \(\Delta u=e^{u}\), the uniformization of all analytic functions, and the coefficients of the series for modular functions, his last word on the subject. The paper of 1901 is the first on the rational points of curves in general. That of 1907 on two variables asks which surfaces can be mapped onto each other analytically. The last one, sent to Palermo a few months before his death, states a theorem that he believed and could not prove.\par
\Subhead{The author}
\noindent Henri Poincar\'e was born in Nancy on 29~April 1854. He studied at the \'Ecole polytechnique and at the \'Ecole des mines, taught in Caen and from 1881 in Paris, and wrote on nearly every part of mathematics, on celestial mechanics, on physics and on the philosophy of science. He died in Paris on 17~July 1912.\par
\Subhead{Earlier translations}
\noindent The three great papers of 1882 to 1884 on Fuchsian groups and Fuchsian functions, which stand in the first volumes of \emph{Acta mathematica} and are not in this book, were translated by J.~Stillwell (\emph{Papers on Fuchsian Functions}, Springer, 1985). Of the seven papers in this volume we have found no English version.\par
\Subhead{Reading the text}
\noindent The papers are numbered in the order of their dates. The \Go{list-1}{contents} give the page of each one in both languages. The words at the head of a page open the same paper in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words.\par
\noindent When Poincar\'e refers to a formula or a section of the same paper, the reference is a link.\par
\Subhead{The original text}
\noindent The text follows the first printings: the \emph{Journal de math\'ematiques pures et appliqu\'ees} for the papers of 1887, 1898 and 1901, \emph{Acta mathematica} and the \emph{Rendiconti del Circolo matematico di Palermo} for those of 1907, and the \emph{Annales de la Facult\'e des sciences de Toulouse} for the paper on modular functions. The theorem of geometry follows its reprint in volume~VI of the \emph{\OE uvres}, whose page numbers stand in the margin; it first appeared in the \emph{Rendiconti}, vol.~33 (1912), pp.~375--407.\par
\noindent The text is an AI transcription of 391 printed pages. Two AI models read each page independently of each other. On 335 pages the two readings were the same, apart from different ways of writing the same print; the 108 differences on the other 56 were decided on the photographs. At the end four runs of Claude Opus 5.6 at effort high read 48~pages of this volume and of five others, drawn at random, sign by sign against the photographs; a program had put 96~errors into them. They found all of them, and besides one difference from the print, in the spacing of a word. \par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections, 340 in all, and besides them 13 uncertain places.
\par
\noindent The figures of the last paper were drawn anew from the print. In the first of them the print lets the arc from 6 to 7 pass to the left of the circle \(x=b\); the arc has to pass between this circle and the arc 23, so that the curve goes round the circle, as the text requires. The drawing follows the print.\par
\noindent \emph{What was not checked.} Letters that look alike, such as \(a\) and \(\alpha\), can be mistaken for each other by both readers at once, and no special comparison of them was made. The misprints in the list are those that came to light; nobody went through all proofs.\par
\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition. The model was asked to let the reader hear Poincar\'e, who thinks aloud, says honestly when a way fails and speaks to the reader as to a companion. It had the glossary and the sentences in which the author explains his own words. The formulas were not given to the model to write: a program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph. In the text that these readers received, 44 words had been changed on purpose so that the sense was wrong; they found all of them. Titles of works stay in their own language, and so do quotations in a third language, with an English version at the foot of the page. The notes with a~Q are ours. The \Go{glossary}{glossary} names works in English that use the terms.\par
\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 29~December 2026. Claude Opus 5.6 at effort low, in ten runs, made the first reading, Claude Sonnet 5.6 at effort low, in ten runs, the second. Claude Opus 5.6 at effort medium decided the differences, in four runs. Claude Sonnet 5.6 at effort medium drew the figures in TikZ. OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated the text into English. Claude Opus 5.6 at effort medium, in eleven runs, read the English beside the original; besides the words changed on purpose these readers had 35 suggestions, of which 34 were taken in. Claude Opus 5.6 at effort high tested the notes on misprints in 14 runs. Claude Opus 5.6 at effort max wrote the programs, compiled the glossary, wrote the guide to the notation and the notes, looked through the results of the others and set the reader.\par\smallskip
\noindent The photographs come from \href{http://www.numdam.org}{Numdam}, the \href{https://archive.org}{Internet Archive} and the \href{https://gallica.bnf.fr}{Biblioth\`eque nationale de France}. The text was newly transcribed and typeset from them and the figures were drawn anew. No photographs are reproduced here. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/poincare-papers}{on GitHub}.\par\smallskip
\noindent The writings are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup